\documentclass[reqno]{aomarthexagon}

\usepackage{amsmath,amssymb,amsfonts,mathtools,bm,microtype,enumitem,booktabs,mathrsfs,bbm}
\usepackage{graphicx,array}
\usepackage{alphalph}
\usepackage{etoolbox}
\usepackage[pass]{geometry}
\usepackage{hyperref}
\usepackage{cleveref}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Scal}{\mathcal S}
\newcommand{\Jcal}{\mathcal J}

\newcommand{\Acal}{\mathcal A}

\newcommand{\Gcal}{\mathcal G}
\newcommand{\KL}{\operatorname{KL}}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\operatorname{Id}}

\newcommand{\Prob}{\mathbb P}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\argmin}{\operatorname*{arg\,min}}

\newcommand{\Lie}{\mathfrak g}

\newcommand{\weakto}{\rightharpoonup}
\newcommand{\Span}{\operatorname{span}}

\allowdisplaybreaks
\makeatletter
\let\grand@settitle\@settitle
\def\@settitle{\vspace*{-24pt}\grand@settitle}
\patchcmd{\@getabstract}{\leftmargin3pc}{\leftmargin.5pc}{}{}
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother
\newcommand{\mynorm}[1]{\left\lVert #1\right\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\tr}{\operatorname{tr}}
\providecommand{\Tr}{\operatorname{Tr}}
\newcommand{\Mob}{\widehat{\mathbb M}}
\newtheorem{definition}{Definition}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{assumption}[theorem]{Assumption}

\title[Geometry, gauge fields, matter, and the arrow of time]{A Finite-Regulator Variational--Stochastic Programme: Geometry, Gauge Fields, Matter, and the Arrow of Time}

\author{Shipei Hu}
\address{College of Finance and Mathematics, West Anhui University, Lu'an, Anhui 237012, China}
\email{hushipei@126.com}
\subjclass[2020]{Primary 83C05, 81T13; Secondary 60H15, 82C31, 35Q30, 49L20, 76F55}

\doinumber{}
\volumenumber{}
\issuenumber{}
\publicationyear{}
\copyrightnote{}
\papernumber{}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\thepage}}
\hypersetup{pdftitle={A Finite-Regulator Variational-Stochastic Programme: Geometry, Gauge Fields, Matter, and the Arrow of Time},
  pdfauthor={Shipei Hu},pdfsubject={Variational stochastic framework}}

\RequirePackage{etoolbox}
\makeatletter
\@ifpackageloaded{geometry}{}{\RequirePackage[pass]{geometry}}
\newcommand{\BeginArticleFrontmatter}{%
  \newgeometry{top=20mm,bottom=20mm,left=25mm,right=25mm}%
}
\newcommand{\EndArticleFrontmatter}{\restoregeometry\clearpage}
\patchcmd{\@maketitle}{\global\topskip42\p@\relax}
  {\global\topskip14\p@\relax}{}%
  {\PackageError{frontmatter}{Cannot set the title-page top spacing}{}}
\def\@settitle{%
  \par\begingroup
  \centering\normalfont\bfseries\fontsize{14.4}{18}\selectfont
  \@title\par
  \ifpdf\hypersetup{pdftitle=\@title}\fi
  \endgroup\vskip6pt
}
\patchcmd{\@setauthors}{\@topsep30\p@\relax}
  {\@topsep16\p@\relax}{}%
  {\PackageError{frontmatter}{Cannot set the author spacing}{}}
\long\def\@getabstract#1{%
  \begingroup
  \ifx\languagename\undefined\def\languagename{english}\fi
  \g@addto@abstract{<begin abstract }%
  \expandafter\g@addto@abstract\expandafter{\languagename>}%
  \g@addto@macro\@aom@abstract{#1}%
  \g@addto@abstract{<end abstract }%
  \expandafter\g@addto@abstract\expandafter{\languagename>}%
  \endgroup
  \global\setbox\abstractbox=\vtop\bgroup
  \box\abstractbox\vskip6pt
  {\centering\normalfont\bfseries\fontsize{10}{12}\selectfont
    \abstractname\par\vskip6pt}%
  \list{}{\labelwidth\z@\leftmargin6pt\rightmargin6pt
    \listparindent\normalparindent\itemindent\normalparindent
    \parsep\z@\let\fullwidthdisplay\relax}%
  \item[]\normalfont\def\baselinestretch{1}%
    \fontsize{10}{12}\selectfont#1
  \endlist\egroup
}
\makeatother

\begin{document}
\BeginArticleFrontmatter

\begin{abstract}
We develop a finite-regulator variational--stochastic programme organized
by four principles: structured admissible change; compatible transport,
dissipation and fluctuations; selection relative to a reference path
law; and consistent observation across descriptions. The central question
is which relationships between motion, statistics and response follow
from shared dynamical data.

An exactly solved finite model shows how one transition operator gives
thermal relaxation, growth-weighted population dynamics and Bayesian
updating. Its unweighted occupancy, selected population endpoints and
driven histories have distinct limiting distributions, all determined
by the same specified rates. Equilibrium and kinetic inputs then predict
a selection response. An underdamped oscillator connects
Hamiltonian motion, thermal relaxation and fluctuation--response through
one matched reservoir. These examples expose the common operations and
the additional meanings supplied by each application.

For the regulated field law we derive Gibbs invariance, relative
free-energy balance and a quadratic path-irreversibility rate under
specified boundary, covariance and reversal conditions. Matched
coframe and connection variations recover Einstein--higher-curvature
and Yang--Mills equations; quantified remainders delimit their usual
low-energy forms. Canonical Yang--Mills dynamics require constant kinetic
coefficients. Stable-pole, stress Ward-identity and universal-coupling
assumptions connect matter masses, WKB trajectories and tensor-sector
inertial--gravitational mass equality. A boundary-dependent Schur criterion
characterizes conditional Machian closure. Additive vacuum shifts show
why equilibrium alone does not select the cosmological constant, and
the declared 331 candidate is a realization rather than a unique
group-selection theorem.

Coefficient-identification bounds and observation theorems determine
which reduced quantities shared calibrated inputs fix. Exact
Haar--Gaussian Gram bounds identify six lattice-action coefficients,
including a volume-uniform normalized estimate on a periodic family;
hidden states, sampling and operator choice delimit this identification.
Finite fluid, quantum-noise and scalar-source models supply further
balance and response relations. The matched finite-Galerkin fluid
projection has injection, transfer and dissipation balances without
establishing a continuum cascade. Bell-local, measurement-independent
classical models obey CHSH, and shared noise parameters constrain
coherence and repeated-readout correlations. For a specified metric
common-weight scalar branch, a nonlinear conformal-slope bound,
massive-fluid balance and coercive static-response estimate connect
its coupling to a source-conditioned circular-radiation threshold.
The trace-response illustration lies below three published binary-summary
errors; it neither supplies nuclear sensitivities nor excludes arbitrary
scalar theories.

The construction distinguishes a shared variational organization from
a uniquely selected microscopic theory. Physical entropy production
requires explicit reservoirs and local detailed balance; quantum
completion requires positive physical states and measurement rules,
with reflection positivity additionally needed for Euclidean
reconstruction. Synthetic
and retrospective calculations illustrate conditional predictions.
Regulator-independent quantization, unique group--matter selection,
independently fixed fundamental parameters, the Yang--Mills mass gap
and continuum turbulence
remain separate research problems.
\end{abstract}

\keywords{variational--stochastic programme; Cartan geometry; gauge fields; path selection; stochastic thermodynamics; mutation--selection; information geometry; Einstein--Yang--Mills recovery; observation and reduction}

\maketitle
\EndArticleFrontmatter
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}\label{sec:ten-foundations}

A common theory becomes informative when one choice of dynamical data
restricts several observations at once. The same interactions in a model of matter should account for motion,
fluctuations and response. In a linear relaxation model, for example,
the equilibrium variance fixes a ratio of noise intensity to damping.
The decay of the time correlation supplies the damping time. The task is to
identify what the stated dynamics and constraints determine, and what
additional information an observation requires. The present programme
uses this question to connect a geometric field construction with explicit
models of relaxation and constrained probabilistic selection.

One way to test a common law is to drive two channels together after
calibrating each at weak drive. The calibrated linear response assigns a
strength to each probe. Within the finite model below, changing the
direction at fixed strength leaves a measurable normalized displacement
unchanged. Section~\ref{sec:equal-strength-probes} derives the equality
and gives the experimental tolerance when the two strengths differ.

The vacuum illustrates the distinction in gravitational terms. Shifting every
energy by the same constant leaves normalized equilibrium probabilities
unchanged on a fixed geometry. When the geometry can respond, that shift
changes the stress tensor. Section~\ref{sec:finite-vacuum-shift} gives
finite bounds on the resulting curvature change and puts the required
suppression in cosmological units.

A pair of vector masses provides a particle example of this inference. The low-energy gauge couplings determine a dimensionless mass ratio on a specified chiral branch. Section~\ref{sec:coupling-transfer-12} gives the interval that remains when both matching steps have bounded errors. For the vacuum problem, equation~\eqref{eq:two-field-vacuum12} gives a corresponding test for a two-variable constraint. Each calculation identifies a physical quantity that must be fixed independently of the proposed target.

\subsection{Research question and physical motivation}\label{sec:intro}

The four interactions conventionally described as gravitation, electromagnetism, the weak interaction, and the strong interaction are represented at presently accessible scales by theories with markedly different mathematical formulations. General relativity describes gravity through spacetime geometry, whereas the Standard Model describes the non-gravitational interactions through gauge fields and matter representations. Each theory describes observations in its own domain. Their different formulations raise a structural question. Under which conditions could all four sectors arise as effective descriptions of a single dynamical principle?

The question is addressed through a common variational and stochastic
structure. Its guiding idea is that motion, fluctuation, relaxation and
selection can be understood as connected operations on a specified
space of possibilities. Geometry determines admissible changes; a
reference law specifies their stochastic dynamics; constraints and
observations determine how histories are selected or reweighted.
The same questions also occur in communication, population evolution
and decision-making, where the variables have different meanings.
Their comparison can reveal common structures while making the
additional assumptions about the dynamics and the observation explicit.

The organizing object is a state law rather than a list of analogies.
Let \(x\) denote the state, \(S(x)\) the energy or action assigned to that
state, \(J\) an antisymmetric transport operator, \(M\) a positive mobility,
and \(\pi\) a reference law. In the autonomous conservative example
\(\dot x=J\,\dd S\), the derivative of \(S\) along the motion is
\(\dd S(J\,\dd S)=0\) by antisymmetry. Thus \(S\) determines the energy
surfaces and \(J\,\dd S\) gives the direction of motion on them.
The mobility \(M\) supplies the quadratic form for dissipation.
Random forcing determines how individual
histories fluctuate around these two components. A change of subject changes
the meaning of \(x\), \(S\), and the observation map, but it does not remove
the need to specify all three objects. In a physical model they describe
fields, energy and measurable responses. In a financial model they describe
risk states, intervention costs and prices. In an evolutionary model they
describe heritable types, growth costs and population frequencies. In a
neural or institutional model they describe observable states, transition
costs and recorded histories. These applications share a mathematical
architecture; their empirical parameters remain domain-specific until a
separate matching result identifies them.

This distinction also gives the economic motivation for including the
application branches. Even if the physical law of a loss is known, its
price depends on the assets available to hedge it. In a frictionless
arbitrage-free market a replicable payoff has the cost of its replicating
portfolio. Under the usual integrability conditions its discounted price
is the expectation of its discounted payoff under any equivalent
martingale pricing measure \cite{HarrisonPliska1981}. When several such
measures value an unhedgeable payoff differently, the choice of a price
requires an additional economic criterion. An intermediary's capital,
hedging and intervention decisions can also change the physical loss law.
A model that specifies only the price misses
the feedback from action to risk. The variational--stochastic construction
allows the intervention cost, the induced state transition and the resulting
claim price to be written in one sequence of maps. The same sequence
clarifies the biological and institutional cases: persistence is a property
of a transition law, while its desirability is an additional normative
question. This separation keeps the physical derivation precise and makes
the cross-domain predictions testable on their own data.

For the physical realization, we fix a configuration space, geometric
action, reference measure, mobility, noise law, objective and observation
maps. The scientific question is which relationships these shared data
impose between responses that would otherwise be specified separately.
The following finite models explain this question constructively;
the later geometric and stochastic developments supply its field
realizations and effective limits.

To make the proposed connection testable rather than merely schematic, we
also specify one finite four-dimensional interacting branch.  Its link
variables, regulated coframe coordinates, and order-parameter variables enter
one positive norm-square functional; the same frozen registry determines the
finite generator, Gibbs reference and dissipation of relative entropy.
Physical entropy production additionally requires specified heat exchange
with a reservoir. In this branch each term in the generator can be
traced to the action, the reference volume or the specified mobility
and temperature. A finite Euclidean
regulator is a controlled theorem about that branch, whereas the Lorentzian
constraint algebra, regulator-independent limit, and interacting quantum
theory require separate proofs.

The physical motivation is more specific than a search for formal similarity.
A unified description must explain how four ingredients cooperate: a variational
principle selects admissible field changes, a reference measure gives those
changes a probabilistic meaning, a positive response operator describes
relaxation, and an observation map determines which part of the dynamics is
measurable.  These roles are often separated when gravity, gauge fields,
matter, and nonequilibrium thermodynamics are written in different languages.
The proposed framework tests whether they can be generated from one declared
set of geometric and probabilistic data while preserving the distinctions
that each sector requires.

The thermodynamic sector provides the decisive test of this proposal.  The
conservative Lorentzian branch describes field evolution through a generally
indefinite action, whereas entropy production uses a positive quadratic
form on dissipative directions.
Consequently, the second law cannot be obtained by relabelling a Lorentzian
action as a free energy.  It must emerge after the field variables, reference
measure, bath coupling, and physical projection have been specified.  This is
why the manuscript treats the finite-regulator construction as an explicit
bridge: it makes the positivity, the Gibbs measure, the noise covariance, and
the heat convention visible before any continuum or quantum claim is made.

The smallest representative of this idea is the four-dimensional interacting
branch introduced later in the paper.  Link variables, regulated coframe
coordinates, and an order parameter enter one shared functional.  Its finite
generator has a unique Gibbs law and an exact Dirichlet dissipation identity.
The branch therefore supplies an explicit finite test of the proposed
architecture, whose physical interpretation still requires matching.  It also clarifies the logical boundary of the result: a finite
Euclidean theorem does not by itself establish the full Lorentzian constraint
algebra, a regulator-independent field limit, or a positive interacting
quantum Hilbert space.  Those requirements are stated as subsequent tests,
so that the physical motivation and the mathematical claims remain aligned.

Section~\ref{sec:executable-closure-certificates} develops the finite
construction further. It gives a response-based inverse map, an explicit
energy-scale ambiguity, and a constrained nonlinear example. An alternative
symmetric temporal regulator then gives a positive interacting quantum
model at fixed spatial resolution. The distinction between this model,
physical gravitational constraints, and a spatial continuum limit determines
the order of the remaining analysis.

The finite extensions also address how the common structure can be measured.
A locally rotation-covariant logarithmic coframe model combines finite
inverse moments with an explicit Gibbs generator
(Section~\ref{subsec:sbr-covariant}). Exact temporal endpoint normalization
then distinguishes a removable row factor from the field-dependent physical
inertia. At a fixed observation scale, determinant bounds quantify the
probability of nearly singular averaged geometry. Finally, the retained
gauge--scalar interaction gives an oscillatory backreaction and an explicit
finite-time trajectory bound, illustrated with the same parameters in the
coupled and frozen-scalar models (Section~\ref{subsec:sbr-backreaction}).
These results connect symmetry, equilibrium, and response in calculable
examples. Their model choices are stated so that finite constructions can
be compared without identifying them with a common continuum theory by
assumption.

\subsection{Four organizing principles}
\label{subsec:conceptual-principles-20261024}

The central proposal is to organize a theory by the possibilities for
change, the law of its fluctuations, and the conditions that select or
reweight its histories. Mechanical motion, relaxation, inference and
selection then become different operations on specified dynamical data.
This proposal is expressed by four principles.

\paragraph{Admissible change has a structure.}
Before assigning a cost, specify what can change and which relations must
be preserved. In the field construction, a connection, its curvature,
matter representations and constraints provide this structure. On a
finite network, the corresponding data are states and allowed transition
edges. An invariant pairing or a mobility determines how admissible
changes are compared. These choices make symmetry and conservation part
of the dynamics from the outset. They also explain why a displacement
that is possible in one effective description may be forbidden in another.

\paragraph{Motion, fluctuations and relaxation use compatible data.}
A reference stochastic law assigns probabilities to histories. Its
conservative drift can transport a state without lowering its energy;
its dissipative drift and noise determine exchange with the environment.
When a thermal realization is intended, the same reservoir scale and
mobility must enter both damping and fluctuations. Equilibrium is then
a stationary law, while a microscopic history continues to move.
The conservative limit retains the transport law and removes damping
and its matched noise together. This identifies the physical conditions
under which reversible mechanics and irreversible relaxation belong to
one description.

\paragraph{Selection compares histories relative to a reference.}
Boundary information, an observed signal, reproductive growth or an
admissible control can change the weight assigned to a history. A
relative-entropy cost expresses how far this new law departs from the
reference law. With a declared dimensionless path score \(G\), the
elementary variational problem is
\begin{equation}
 \inf_{\mathbb Q\ll\mathbb P}
 \{D(\mathbb Q\Vert\mathbb P)-\mathbb E_{\mathbb Q}G\}.
 \label{eq:conceptual-path-principle}
\end{equation}
Its minimizer is an exponentially reweighted path law. Section~
\ref{sec:common-mechanism-20261024} derives this statement and shows
how growth weighting and Bayesian updating lead to
different realizations. In the quadratic drift-control branch, the
Girsanov identity supplies this relative-entropy geometry. The full
joint residual objective retains its additional geometric and nonlinear
terms. A mechanical action, in contrast, selects stationary trajectories
through a first variation; its extremum can be a saddle. The common
variational organization keeps these roles explicit.

\paragraph{A change of description must transport the law and its meaning.}
An observation or reduction maps the full state to a smaller description.
The induced noise, memory, constraints and time scale must follow that
map. A coarse observation can lose information and need not remain
Markovian. Likewise, a distribution of present population types and a
distribution along selected ancestral histories answer different
questions even when one operator generates both. A common theory must
specify these relations between descriptions, so that its parameters
cannot be adjusted independently at each stage.

These principles shift the explanatory question. In addition to asking
which equation fits each domain, we ask which parts of its motion,
statistics, response and selection are fixed once the admissible changes
and their reference law have been chosen. A shared mathematical
structure can organize several disciplines without assigning identical
physical meanings to their variables. A stronger physical unification
arises when a specified microscopic realization also fixes the maps and
common coefficients connecting its sectors.

\subsection{Representative models and contributions}

The argument begins with a finite model that can be solved completely.
One transition generator gives a thermal relaxation law. Weighting its
histories by reproductive growth gives a mutation--selection equation;
weighting terminal states by an observation likelihood gives Bayesian
updating. An underdamped
oscillator then exhibits conservative transport, matched noise and
damping, and a fluctuation--response relation in one physical model.
These examples establish the precise common operations before the
field construction introduces its larger configuration space.

The contribution of this organization is a chain of explicit
dependencies. For the finite example, an equilibrium fraction and one
relaxation rate fix the transition generator. An independently specified
growth difference then determines the population equilibrium and a changed
spectral rate. For the oscillator, the same kinetic and reservoir
parameters fix both response and fluctuations. The proofs identify
which relations follow from shared inputs, which require a further
constraint, and which are lost when an observation is changed.
The underlying entropy, selection and change-of-measure methods have
established precedents \cite{Csiszar1975,ChetriteTouchette2015,
Harper2009,HofbauerSigmund1998}. Their role here is
to give a transparent finite realization of the proposed organization
and a concrete guide to its field-theoretic use.

The field construction asks a more specific question: which gravitational
and internal equations follow from a common geometric action, and how
closely do their selected solutions agree with established physics?
The Cartan curvature contains the coframe, so its squared norm generates
an Einstein term through a cross contraction. The internal variation
generates a constitutive gauge equation whose canonical form depends on
its kinetic coefficients. Section~\ref{subsec:eym28-controlled-recovery}
puts these two mechanisms in one quantitative comparison. It derives the
full coefficient-normalized gauge residual, separates equation consistency
from solution stability, and demonstrates why resolving a mesh cannot
remove a fixed physical correction. This turns the common variational
origin into a sequence of explicit, testable requirements.

\paragraph{Quantitative consequences of shared inputs.}
Four calculations make the connection between a common structure and
an observable more precise. Finite response measurements give an exact
joint parameter set and a prediction bound that preserves their common
calibration error (Section~\ref{subsec:finite-response-stability-20261117}).
An outgoing radial problem turns the prescribed source into a controlled
surface response and radiated power
(Section~\ref{subsec:radial-frequency-20261117}). An exactly solvable
hidden-variable model measures the error caused by discarding memory and
distinguishes two inequivalent short-memory scalings
(Section~\ref{subsec:explicit-memory-error-20261117}). The common contribution
is a calculable dependence between inputs and outputs. The entropy
projection, Gaussian dynamics and coercive variational estimates use
established methods; the formulas specify their role and limits in the
chosen realizations.

The remainder develops three connected results. First, one regulated
geometric action, reference measure and mobility give coupled
field equations and a stochastic law. Under the stated matching and
low-energy conditions, these recover Einstein--Yang--Mills and matter
equations; the thermal and fluid projections have their corresponding
balance laws. Second, coefficient identification and target-observable
theorems determine what calibrated shared inputs actually fix.
Third, finite quantum, scalar-source and laboratory models expose
relations that can be tested beyond the observations used for calibration.
The quantum and continuum completions retain their separate hypotheses.

A geometric control construction sharpens this separation. Appendix~
\ref{app:fbc-geometric-control} proves the correspondence between a
quadratic ergodic control problem, a positive ground state and its
reversible diffusion on a fixed regulated configuration space. It also
constructs dynamics tangent to regular constraints, gives a quantitative
local bound for an independently matched Einstein branch, and identifies
a positive crossing-kernel condition for Euclidean reconstruction. A
curved product-space example shows why the control equation alone cannot
select the Einstein field equation. The finite gauge calculation tests
the control mechanism. Appendix~\ref{app:gbc-closure} then verifies an
exact Einstein branch of the independent-connection Cartan sector,
computes the quadratic response error from its specified coefficients,
and constructs the spatial ultraviolet limit of free physical gravitational
waves. Between these constructions, an exact nonlinear Einstein
initial-data family permits arbitrary smooth spatial rotation of its
shear. Its stochastic sampling requires explicit curvature-drift terms;
tangent noise alone has a computable nonzero constraint defect.
It also proves that the resummed four-derivative metric kernel
fails physical-time reflection positivity. This identifies a concrete
obstruction that an interacting completion must overcome.

Time supplies a further test of this organization. A probability law
can describe relaxation without specifying a physical light cone, and
an equilibrium distribution can remain unchanged when all transport
rates are rescaled. Section~\ref{subsec:clock-structure25} separates
these questions through an exact clock-scaling identity and a quadratic
hyperbolicity criterion. Section~\ref{subsec:causal26-common} then derives
the common characteristic set of the matched scalar, gauge, Dirac and
Einstein perturbation blocks. The calculation uses their physical
kinetic terms and gauge constraints; it does not assume that the
ungauged field determinants are nonzero. A synthetic wave-packet
comparison distinguishes characteristic propagation from group delay,
and an independent-lag experiment illustrates how dynamical calibration
supports a prediction beyond an equilibrium histogram.

This development has applications wherever admissible dynamics,
uncertainty and selection must be considered together: physical
transport, communication through fluctuating environments, biological
type selection and inference from incomplete observations. Extending the same
approach to social evolution requires explicit actors, transitions,
resources and institutional feedback; a historical trend alone does not
specify those quantities. The finite models below provide a construction
for stated assumptions, rather than a universal social objective.

Section~\ref{sec:common-mechanism-20261024} gives the representative
models, their proofs and a synthetic comparison. Section~
\ref{sec:ten-master} introduces the master fields and objective.
The subsequent sections develop equilibrium and effective field equations.
The controlled comparison in Section~\ref{subsec:eym28-controlled-recovery}
then explains how their residuals and selected solutions are related.
The matter sources lead into selection, physical matching, quantum
structure and fluid transport.
The conclusion returns to the common principles and the next physical
questions. Appendix~\ref{app:extended-connections-20261024} gives
the detailed connections to the individual constructions, together with
their assumption and notation tables.

\subsection{A framework-wide account of the research problem}
\label{subsec:framework-intro-synthesis-20261123}

The central problem is shared by several areas of modern physics.  Microscopic
equations are often written as reversible variational laws, while the
observed dynamics of fluids, heat baths, quantum measurements, and black-hole
exteriors contains relaxation, memory loss, and a preferred direction of
time.  Gravity adds a second difficulty.  The metric is itself dynamical,
whereas gauge fields, matter fields, and statistical laws are usually
introduced on a background that has already been chosen.  A useful unified
framework must therefore explain how geometry, interaction, probability, and
observation fit together without identifying objects that play different
mathematical roles.

The programme developed here begins with a simple ordering of questions.
First, which changes of the fields are allowed by the geometric and gauge
constraints?  Second, which reference measure gives those changes a
well-defined statistical meaning?  Third, which part of the resulting
dynamics is reversible transport, which part is dissipation, and which part
comes from the observation map?  Finally, which quantities remain unchanged
when the regulator, the resolution, or the description is changed?  This
ordering prevents a thermodynamic arrow from being inserted into a
microscopic action by notation alone.

The guiding construction combines two variational ideas that are usually
used separately.  Least action describes the reversible backbone of an
orbit. Equilibrium statistical mechanics supplies a reference law against
which free-energy excess can be measured. The mobility fixes the cost of
transporting probability. For instance, multiplying a reversible
generator by a positive constant preserves its Gibbs law and changes
all its relaxation times. After a molecular reservoir is
prepared conditionally, its exact elimination gives a memory equation.  A
controlled sequence of spectral, short-memory, and small-mass limits then
produces the effective dissipative law.  At the level of probability
currents, the Onsager--Rayleigh principle selects the free-energy-decreasing
component.  The same construction also records the terms that cannot be
identified from equilibrium populations alone, such as a kinetic scale or a
field-dependent reference measure.

The resulting arrow of time has four logically different layers.  The first
layer concerns the reversal of the complete microscopic state, including the
reservoir and hidden correlations.  The second concerns contraction under a
specified Markov semigroup.  The third concerns the ordering of probability
laws relative to a persistent reference measure.  The fourth concerns the
asymmetry of path measures and of the histories that an observation protocol
can distinguish.  These layers explain why recurrence and microscopic
time-reversal symmetry do not by themselves determine the macroscopic
direction, while also showing why a free-energy balance cannot be asserted
before the preparation, bath coupling, and heat convention have been fixed.

The field-theoretic realization uses one finite-regulator configuration
containing a coframe, a connection, internal gauge fields, matter variables,
and selected order parameters.  The Euclidean coframe induces the temporary
reference geometry used by the regulated Gibbs measure.  The Lorentzian
metric, when it exists, is a separate continuation that must preserve the
constraint equations, causal character, and physical boundary conditions.
This distinction is essential.  A positive Euclidean generator proves a
finite-regulator statistical statement.  It does not, by itself, prove the
full Lorentzian ADM constraint algebra or the existence of an interacting
quantum-gravitational Hilbert space.

The finite four-dimensional interacting branch is therefore used as a
certificate rather than as a shortcut.  Its partition function, positive
generator, constraint tangency, entropy balance, and parameter registry can
be checked directly.  The conditional continuum theorem states the precise
additional requirements: tightness of reconstructed measures, Mosco
convergence of energies and Dirichlet forms, consistent semigroup limits,
and lower semicontinuity of entropy dissipation.  A numerical resolution
scan can test the corresponding residuals.  The theorem records what those
residuals would imply, while keeping the analytic estimates visible as
separate mathematical obligations.

The same logic organizes the companion physical sectors.  In stochastic
turbulence, filtered identities determine the structure of the unresolved
stress, while the shared coefficients, memory law, and jump process are
explicit closure assumptions. Matched synthetic memory inputs give
different tail probabilities, and public velocity increments test
spatial intermittency. Testing a transition forecast additionally needs
independently labelled onset histories. In the quantum sector, finite positive Hilbert spaces, completely
positive instruments, decoherence, and CHSH correlations are constructed
before any claim about a continuum quantum field theory.  In black-hole
applications, the exterior Hawking temperature follows from the horizon
surface gravity and Euclidean periodicity, while the interior is treated as
a finite-regulator geometric branch with a conditional regulator-removal
problem.  The common structure is the sequence of preparation, dynamics,
projection, and validation; the physical meaning of each variable remains
sector-specific.

This organization also clarifies the intended applications.  A comparison at fixed injected power can isolate a constitutive improvement in reduced models with different memory mechanisms. Freezing the calibrated parameters gives a test on independent public data. The observation map also helps identify the geometric, stochastic and measurement contributions to a response.  The applications are consequences of the declared
maps and registries, rather than additional axioms hidden inside the master
functional.

The main contributions are consequently layered.  The first is a common
geometric and probabilistic language that keeps spacetime metrics, field-space
metrics, mobilities, and observation maps distinct.  The second is a finite
interacting construction with exact normalization and entropy identities.
The third is a conditional route from regulated laws to continuum
probability dynamics.  The fourth is a set of finite quantum and turbulent
tests that can be reproduced without refitting the shared parameters.  The
fifth is an explicit ledger of assumptions, residuals, and open estimates,
which makes the boundary between a theorem, a numerical result, and a
physical interpretation visible to the reader.

The remainder of the paper follows this dependency chain.  We first define
the master configuration, action, reference measure, and admissible
transformations.  We then derive the finite generator, its invariant Gibbs
law, and the relative-entropy balance.  The following sections recover the
geometric and gauge equations on specified branches and state the matching
conditions for their effective limits.  Separate sections treat the
conditional continuum certificate, the quantum instruments and Bell tests,
the turbulent memory and intermittency closure, and the black-hole and
cosmological interfaces.  The final validation sections collect parameter
registries, numerical residuals, public-data protocols, and the exact scope
of the formalized claims.  This order lets each later interpretation use
only structures that have already been defined and tested.

A simple measurement illustrates the purpose of the construction.
One instrument reads a site sign and another reads a square of four
links. Section~\ref{sec:observed-sign-plaquette} calculates when the
first instrument admits an exact relaxation law and shows why the
second can distinguish hidden preparations through its waiting time.
The energy and clock calibrations that make such a comparison physical
are distinguished in Section~\ref{subsec:primitive-block-and-unit-test}.

The relation between equilibrium, geometry and time is sharpened by
two explicit constructions below. A spatially correlated logarithmic
coframe model has a nonlinear infinite-mode limit with uniform inverse
moments (Section~\ref{sec:qcc-correlated}). A separate calibration result
shows which additional transition measurement fixes the dynamical scale
left undetermined by finite Gibbs populations
(Section~\ref{sec:qtc-calibration}). Both constructions state their chosen
reference laws and their relation to the full gravitational problem.

\paragraph{From shared principles to shared predictions.}
The eight principal studies, including the present paper, follow different parts of one dependence
chain. The particle construction fixes a representation and its matching rules. The fluid and second-law analyses identify the meanings of transport and heat. The quantum construction supplies the state and observable structure. The cosmological and black-hole studies then map selected fields to source and detector responses. A coefficient can be
transferred between these studies only after its field normalization,
physical units, background and observation rule have been matched. This
is where a common variational origin becomes more restrictive than a
collection of separately calibrated models.

The particle branch gives a concrete instance of this dependence.
Its first gauge breaking allows two candidate weak doublets.
Paper~II compares their mass spectra and constructs a specified scalar
extension with only one light doublet. Section~\ref{subsec:joint-331-low-energy}
then states how this threshold can enter one covariant effective action
with the matched Einstein term. This identifies the physical inputs
needed to compare a joint low-energy theory with observations.

The scalar example makes that restriction concrete. Elementary coupling
is only the first step: the material response and the exterior boundary
determine the field produced by a body. Proposition~
\ref{prop:radial-boundary-coercivity-20261105} bounds this response even
when the local restoring term vanishes or is weakly negative. It uses
the energy required to continue the field into the exterior. The resulting
residual bound separates an inaccurate numerical solution from a large
physical response. This local advance supports the source calculation;
the frequency-dependent response and the independently matched matter
coefficients remain necessary for a binary-radiation prediction.
Proposition~\ref{prop:rf17-frequency-bound} takes a further step by
bounding an outgoing monopole response on a specified frequency band.
Its scope is deliberately explicit: the binary dipole channel and the
coupled matter response remain separate calculations.

The representative models now turn these principles into calculations.
Their order follows the information needed for prediction: first a
reference law, then a physical constraint, and finally an observable
held apart for prediction. In the oscillator, for example, a calibrated
reservoir links the decay of a perturbation to the fluctuations measured
in equilibrium.

\section{A common mechanism in representative finite models}
\label{sec:common-mechanism-20261024}

In a finite state space, one can specify the transition probabilities
before assigning a physical meaning to the states. The same transition
law can describe a relaxing physical system, a changing population of
types, or an unobserved environment in a communication channel. What
changes between these interpretations is specified below: the observed
quantity, the weight assigned to a history, or an additional constraint.
The finite model realizes the stochastic and selection operations of
the programme. Its states are not identified with a projection of the
full gauge--gravity construction.

\subsection{A reference law and the direction of relaxation}

Let \(L\) be the row generator of an irreducible continuous-time
Markov chain: \(L_{ij}\ge0\) for \(i\ne j\) and
\(\sum_jL_{ij}=0\). Column distributions obey
\(\dot p=L^{\mathsf T}p\). Assume detailed balance with a positive
probability vector \(\pi\):
\[
 a_{ij}:=\pi_iL_{ij}=\pi_jL_{ji}\quad(i\ne j).
\]
Write \(u_i=p_i/\pi_i\). Then
\(\dot p_i=\sum_{j\ne i}a_{ij}(u_j-u_i)\). Consequently,
\begin{equation}
 \frac{d}{dt}D(p\Vert\pi)
 =-\sum_{i<j}a_{ij}(u_i-u_j)(\log u_i-\log u_j)\le0.
 \label{eq:cm50-entropy}
\end{equation}
Indeed, differentiation gives
\(\sum_i\dot p_i\log u_i\), because \(\sum_i\dot p_i=0\).
Pairing the two orientations of every edge gives the displayed sum.
Each summand is nonnegative because the logarithm is increasing.
Positive initial probabilities suffice; irreducibility also makes the
law positive at every strictly positive time for a general initial law.

The dissipation has a geometric form. Define the logarithmic mean
\(\Lambda(x,y)=(x-y)/(\log x-\log y)\), with
\(\Lambda(x,x)=x\), and let \(e_i\) be the coordinate vectors.
The positive semidefinite operator
\[
 \mathsf K(p)=\sum_{i<j}a_{ij}\Lambda(u_i,u_j)
                   (e_i-e_j)(e_i-e_j)^{\mathsf T}
\]
satisfies \(\dot p=-\mathsf K(p)\nabla_pD(p\Vert\pi)\).
It acts in the simplex tangent space because \(\mathsf K(p)\mathbf1=0\).
Thus the transition network and its conductances fix a relaxation
geometry as well as a stationary distribution.

For a thermal interpretation with fixed energies \(E_i\) and
\(\theta=k_{\mathrm B}T>0\), set
\(\pi_i=Z^{-1}e^{-E_i/\theta}\). Then
\(\theta D(p\Vert\pi)=\sum_i p_iE_i+
\theta\sum_i p_i\log p_i+\theta\log Z\) is excess Helmholtz
free energy. Equation~\eqref{eq:cm50-entropy} is its isothermal
relaxation law. Temperature and reservoir matching supply this physical
meaning; for an arbitrary transition network the same equation is a
probability identity. The energy values fix \(\pi\), whereas the
conductances also fix the time scale.

\subsection{One variational identity for a reweighted law}

Let \(\mathbb P\) be the reference path law on a finite horizon.
For a bounded dimensionless path score \(G\), put
\(Z_G=\mathbb E_{\mathbb P}e^G\) and define
\(d\mathbb P_G=e^Gd\mathbb P/Z_G\). For any
\(\mathbb Q\ll\mathbb P\) with finite relative entropy,
\begin{equation}
 D(\mathbb Q\Vert\mathbb P)-\mathbb E_{\mathbb Q}G
 =D(\mathbb Q\Vert\mathbb P_G)-\log Z_G.
 \label{eq:cm50-gibbs-variation}
\end{equation}
This follows by substituting
\(\log(d\mathbb P_G/d\mathbb P)=G-\log Z_G\) in the definition
of relative entropy. Nonnegativity of relative entropy proves that
\(\mathbb P_G\) is the unique minimizing law in
\eqref{eq:conceptual-path-principle}. This standard variational identity
underlies entropy projections and conditioned-process constructions
\cite{Csiszar1975,ChetriteTouchette2015}.

For a state growth rate \(f_i\) and a positive terminal likelihood
\(\ell_i\), choose
\begin{equation}
 G=\int_0^T f_{J_t}\,dt+\log\ell_{J_T},\qquad
 B=L+\operatorname{diag}f.
 \label{eq:cm50-score}
\end{equation}
Rates \(L_{ij}\) and \(f_i\) have units of inverse time;
\(\ell_i\) is a dimensionless likelihood. The forward and backward
equations are
\[
 n(t)=e^{B^{\mathsf T}t}p_0,\qquad
 h(t)=e^{B(T-t)}\ell,\qquad Z_G=n(t)^{\mathsf T}h(t).
\]
The partition function is independent of the intermediate time because
\(\dot n=B^{\mathsf T}n\) and \(\dot h=-Bh\).
The marginal of the fixed-horizon reweighted law is
\begin{equation}
 p_i^{G,T}(t)=\frac{n_i(t)h_i(t)}{Z_G},\qquad
 L^G_{ij}(t)=L_{ij}\frac{h_j(t)}{h_i(t)}\quad(i\ne j).
 \label{eq:cm50-forward-backward}
\end{equation}
To obtain the jump rate, condition on a transition \(i\to j\) during
a short interval: its reference weight is \(L_{ij}\,dt\), and
its remaining future weight changes from \(h_i\) to \(h_j\).
The diagonal is minus the sum of these off-diagonal rates. This is the
finite-time Doob transform.

The initial law in this unrestricted variational problem is
\(p_{0i}h_i(0)/Z_G\). If the initial distribution must remain
\(p_0\), the minimization is instead performed separately conditional
on \(J_0=i\). Its density is \(e^G/h_{J_0}(0)\), its value is
\(-\sum_i p_{0i}\log h_i(0)\), and its jump rates still have
the form in \eqref{eq:cm50-forward-backward}. The fixed-initial
diffusion control problem uses this latter convention. This distinction
preserves the initial condition when applying the path principle.

\subsection{Population selection and information updating}

Suppose types change with generator \(L\) and type \(i\) has a
constant net reproductive rate \(f_i\). In a continuous-time
multitype branching realization, the expected counts satisfy
\(\dot n=L^{\mathsf T}n+\operatorname{diag}(f)n\).
Normalizing these expected counts gives
\begin{equation}
 p_i(t)=\frac{n_i(t)}{\sum_jn_j(t)},\qquad
 \dot p_i=(L^{\mathsf T}p)_i+p_i(f_i-\bar f),
 \quad\bar f=\sum_jp_jf_j.
 \label{eq:cm50-replicator-mutator}
\end{equation}
The subtraction of \(\bar f\) follows by differentiating the
normalization; no population-level foresight is needed. For a finite
random population, a ratio of expected counts is not the expectation
of the random fraction. A deterministic population interpretation
therefore uses an appropriate large-population limit or declares the
expected-count normalization as the observable.

The selection part is \((\operatorname{diag}p-pp^{\mathsf T})f\).
It is a gradient of \(\bar f\) in the Fisher geometry on the interior
simplex when \(f\) is fixed. Its squared gradient norm is
\(\operatorname{Var}_p(f)\). This established connection between
selection and information geometry is discussed in
\cite{Harper2009,HofbauerSigmund1998}. Mutation adds a separate
transport contribution. In particular,
\begin{equation}
 \frac{d\bar f}{dt}=p^{\mathsf T}Lf+\operatorname{Var}_p(f),
 \qquad
 \frac{dD(p\Vert\pi)}{dt}
 =-\mathcal D_L(p)+\operatorname{Cov}_p(f,\log(p/\pi)),
 \label{eq:cm50-selection-balance}
\end{equation}
where \(\mathcal D_L\) is the nonnegative sum in
\eqref{eq:cm50-entropy}. Neither full derivative has a fixed sign.
The common framework therefore gives balance laws appropriate to each
process, rather than imposing one increasing function on every evolution.

For an observed channel output \(y\), let
\(\ell_i=P(y\mid J=i)>0\). Setting \(f=0\) and weighting
the terminal state gives
\[
 P(J_T=i\mid y)=\frac{\ell_i(e^{L^{\mathsf T}T}p_0)_i}
                         {\sum_j\ell_j(e^{L^{\mathsf T}T}p_0)_j}.
\]
This is Bayesian updating after prediction through the same channel
environment. Relative likelihoods suffice; a common positive factor
cancels. In a communication model, decoding, encoding and channel
capacity require their specified input and output alphabets and
constraints. The formula supplies the state-inference component.

For \(\ell=\mathbf1\), the normalized population law in
\eqref{eq:cm50-replicator-mutator} equals the terminal marginal of
the tilted law with horizon \(t\). It is generally different from the
intermediate marginal of a tilted law with a larger fixed horizon \(T\),
which contains the future factor \(h(t)\). Thus endpoint selection
and a selected history use the same operator but different observations.

\subsection{A two-state calculation with a common parameter set}

Take the transition and growth rates, in a chosen inverse-time unit,
\begin{equation}
 \begin{aligned}
 L&=\begin{pmatrix}-1/5&1/5\\4/5&-4/5\end{pmatrix},&
 B&=\begin{pmatrix}-1/5&1/5\\4/5&-1/5\end{pmatrix},\\
 \pi&=(4/5,1/5)^{\mathsf T},&
 f&=(0,3/5)^{\mathsf T}.
 \end{aligned}
 \label{eq:cm50-two-state}
\end{equation}
The unweighted relaxation rate is one. A thermal realization has
\(E_2-E_1=\theta\log4\). For \(x=p_2\), the two evolutions are
\begin{equation}
 \dot x=1/5-x,\qquad
 \dot x=1/5-(2/5)x-(3/5)x^2.
 \label{eq:cm50-scalar-evolutions}
\end{equation}
The first tends to \(1/5\). In the second,
\[
 \frac{x(t)-1/3}{x(t)+1}
 =\frac{x(0)-1/3}{x(0)+1}e^{-4t/5},
\]
so the selected fraction tends to \(1/3\). Direct differentiation
recovers the second equation and its initial value.

The matrix \(B\) has eigenvalues \(1/5\) and \(-3/5\), with
positive right eigenvector \(h=(1,2)^{\mathsf T}\) for the first.
The associated time-homogeneous driven generator is
\[
 \widehat L=\operatorname{diag}(h)^{-1}
             (B-\tfrac15 I)\operatorname{diag}(h)
 =\begin{pmatrix}-2/5&2/5\\2/5&-2/5\end{pmatrix}.
\]
Its stationary fraction is \(1/2\). In a reversible reference model,
the normalized population eigenvector is proportional to \(\pi_i h_i\),
whereas the driven stationary law is proportional to \(\pi_i h_i^2\).
Indeed, \(\pi_iL_{ij}=\pi_jL_{ji}\) makes
\(\pi_i h_i^2\widehat L_{ij}=\pi_j h_j^2\widehat L_{ji}\).
The three fractions \(1/5,1/3,1/2\) consequently refer to unweighted
occupancy, selected population endpoints, and occupancy along a driven
history. Their difference is predicted by the same specified data.

The example also displays the competing terms in
\eqref{eq:cm50-selection-balance}. At \(x=9/10\), the full mean
fitness derivative is \(-969/2500<0\), despite the nonnegative
selection variance. Starting at \(p=\pi\), the first derivative
of \(D(p\Vert\pi)\) is zero but its second derivative under
selection is \(36/625>0\). Mutation--selection therefore moves away
from the bath equilibrium without contradicting the thermal relaxation
identity for the unweighted process.

There is a direct parameter-transfer test. For arbitrary positive
rates \(a=L_{12}\), \(b=L_{21}\), let
\(s=a+b\), \(\varpi=a/s\), and use growth difference
\(\kappa=f_2-f_1>0\), subtracting the common growth \(f_1\).
The equilibrium covariance of the state-2 indicator is
\(\varpi(1-\varpi)e^{-st}\). Thus equilibrium fraction and
correlation decay determine \(\varpi,s\). With \(\kappa\)
specified independently, the same operator gives
\begin{equation}
 \Delta=\sqrt{s^2+2\kappa s(2\varpi-1)+\kappa^2}, \qquad \lambda=(\kappa-s+\Delta)/2,\qquad
 x_* =\lambda/\kappa.
 \label{eq:cm50-spectral-transfer}
\end{equation}
Here \(\lambda\) is the asymptotic expected-count growth rate and
\(\Delta\) is the driven relaxation rate. These formulas follow
from the characteristic polynomial of \(B\). The normalized
population equation is
\(\dot x=s(\varpi-x)+\kappa x(1-x)\), so
\(x_*\in(\varpi,1)\).
Its implicit derivatives are
\[
 \partial_{\varpi}x_*=s/\Delta>0,\quad
 \partial_sx_*=(\varpi-x_*)/\Delta<0,\quad
 \partial_\kappa x_*=x_*(1-x_*)/\Delta>0.
\]
The same signs hold for \(\lambda\), with \(\partial_s\lambda<0\).
For \(s\in[0.98,1.02]\), \(\varpi\in[0.195,0.205]\) and
\(\kappa=0.6\), corner evaluation gives, to the displayed precision,
\(\lambda\in[0.194277,0.205778]\) and
\(x_*\in[0.323795,0.342963]\). These are conditional propagated
input ranges, not confidence intervals from observations.

\subsection{Cyclic change and an institutional interpretation}

The same description also permits persistent cycles. On three states,
give each clockwise transition rate 2 and each counterclockwise
transition rate 1. The stationary law is uniform, yet the clockwise
current on every edge is \(1/3\). For even state variables, its stationary
forward--reverse path relative-entropy rate is
\[
 \sum_{\{i,j\}}(\pi_iL_{ij}-\pi_jL_{ji})
           \log\frac{\pi_iL_{ij}}{\pi_jL_{ji}}=\log2
\]
per chosen time unit. The sum has one orientation of each undirected
edge. Stationarity therefore coexists with ongoing directed change.
This model fits the path-selection principle but does not satisfy the
detailed-balance assumption used in the thermal gradient calculation.

For an organizational application, the states may denote three
institutional arrangements and the rates their empirically estimated
replacement frequencies under fixed external conditions. A cyclic
transition pattern is then described without assuming a global ranking
of the arrangements. If resources, incentives or institutions alter the
rates, they must be included as state variables or specified external
inputs. The path entropy above quantifies statistical time asymmetry;
a heat or welfare interpretation requires further physical or social
definitions. This provides a conditional model for social evolution
within the common structure, with its own measurable transitions.

\subsection{Conservative motion and a matched reservoir}

The finite-state example describes probabilities and selection. A
continuous physical realization also exhibits the transport part.
For mass one, oscillator frequency \(\omega\), friction
\(\gamma\ge0\), and reservoir energy \(\theta>0\), consider
\begin{equation}
 dq=p\,dt,\qquad
 dp=(-\omega^2q-\gamma p)\,dt+\sqrt{2\gamma\theta}\,dW_t,
 \qquad H=(p^2+\omega^2q^2)/2.
 \label{eq:cm50-oscillator}
\end{equation}
Units are fixed before setting the mass to one: \(q\) is displacement,
\(p\) is momentum per unit mass, and \(H,\theta\) are energies
per unit mass. Time and displacement can then be expressed in chosen
units. The equilibrium covariance is
\(\Sigma=\operatorname{diag}(\theta/\omega^2,\theta)\).
Writing the drift matrix as
\(A=\bigl(\begin{smallmatrix}0&1\\-\omega^2&-\gamma\end{smallmatrix}\bigr)\),
the identity
\(A\Sigma+\Sigma A^{\mathsf T}+\operatorname{diag}(0,2\gamma\theta)=0\)
proves invariance of the Gaussian Gibbs law.

The Hamiltonian part \((p,-\omega^2q)\) preserves energy and phase
volume. Integration by parts for the damping and diffusion terms gives
\[
 \frac{d}{dt}D(\rho_t\Vert\pi)
 =-\gamma\theta\int\rho_t
        |\partial_p\log(\rho_t/\pi)|^2\,dq\,dp,
\]
for positive smooth densities with the stated boundary decay.
It\^o's formula also gives
\(d\mathbb E H/dt=-\gamma\mathbb E p^2+\gamma\theta\).
Thus the same \(\gamma\) governs damping and thermal injection.
At \(\gamma=0\), both terms vanish and Hamilton's equations remain.
This conservative recovery follows from the matched reservoir scaling,
rather than from suppressing noise alone.

For a small force added to the momentum equation, the position impulse
response is \(\mathcal R_{qp}(t)=(e^{At})_{12}\). The equilibrium
position covariance is \(C_{qq}(t)=(e^{At}\Sigma)_{11}\).
Since \(A\Sigma\) has first column \((0,-\theta)^{\mathsf T}\),
\begin{equation}
 \mathcal R_{qp}(t)=-\theta^{-1}\frac{d}{dt}C_{qq}(t),\qquad t>0.
 \label{eq:cm50-fdt}
\end{equation}
One parameter set therefore fixes mechanical response, equilibrium
fluctuations and dissipation. The example makes the second organizing
principle a measurable relation.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{common_mechanism_20261024.pdf}
\caption{Synthetic representative models. Upper left: the two-state model
with initial fraction 0.85 has different unweighted and selected
population limits; the driven-history fraction is a third observable.
Upper right: relative entropy to the bath law decreases for unweighted
transitions, whereas selection permits a different balance.
Below: the oscillator with \(\omega=1.3\), \(\gamma=0.4\) and
\(\theta=0.8\) satisfies the fluctuation--response relation.
Units are chosen consistently within each model; the panels do not
identify biological rates with mechanical frequencies.}
\label{fig:cm50-models}
\end{figure}

The scalar solution and matrix semigroup agree to
\(1.0\times10^{-15}\) in the displayed two-state example. A separate
numerical integration of its nonlinear equation agrees within
\(8.0\times10^{-13}\). Direct oscillator moment integration agrees
with the matrix solution within \(2.0\times10^{-12}\); the
fluctuation--response identity differs by less than
\(4.5\times10^{-16}\) in double precision. These checks concern
the synthetic finite models. Their purpose is to make the common
construction calculable before pursuing its field and empirical
applications.

The examples establish a precise division of work for the larger
programme. Geometry specifies admissible variables and constraints;
the reference dynamics specifies transport and fluctuations; weighting
and constraints specify selection; observation determines which law
is being compared. The field construction now supplies the geometric
data on which those operations act. A physical application gains
explanatory force when these data fix several responses together.

\section{The master configuration, action, and one path-space cost}\label{sec:ten-master}

\subsection{Master configuration space and unified geometry}\label{sec:geometry}

We now specify the objects on which the variational principle acts.
Three spaces play different roles: the spacetime manifold carries the
fields, the principal bundle describes their gauge transformations, and
the configuration space carries the stochastic law. Keeping these spaces
distinct is necessary for the later definitions of curvature, field-space
gradients, and probability densities.

\begin{definition}[Finite regulator]\label{def:finite-regulator}
A finite-regulator realization specifies a finite volume or compact domain,
its boundary conditions, and finitely many retained field coordinates.  A
lattice spacing \(a>0\) can regulate ultraviolet wavelengths, while a
spectral or Galerkin cutoff \(N<\infty\) can regulate the number of modes;
a given realization need not use both.  Gauge variables can be retained on
compact link groups, represented on a specified local gauge slice, or treated
on a physical quotient.  The choice must preserve the identities used in the
corresponding result; a globally smooth gauge slice is not assumed.
The coordinate state space, measure, operator domains, and all constrained
directions are part of the regulator data.  A numerical time step
\(\Delta t\) is an additional approximation and is not the regulator \(a\)
or \(N\).  Removing \(a\), \(N\), the finite volume, and \(\Delta t\)
requires separate estimates, with an explicitly stated order of limits.
\end{definition}

In particular, a finite-dimensional Gibbs density is a classical probability
law on the declared bosonic coordinates.  It is not a probability density on
Grassmann-valued fermion variables.  Incorporating fermions into a positive
Euclidean physical-state construction requires the additional steps described
in Section~\ref{sec:quantum-completion}.

\subsection{The microscopic configuration}

Let \(M\) be a smooth four-dimensional manifold used as the mathematical
starting point. No physical spacetime metric is assumed as an independent
microscopic field. A non-degenerate coframe contained in the Cartan
connection will induce the Euclidean metric used by the geometric sector. In
finite-dimensional or Galerkin calculations one may, before such a coframe is
selected, introduce an auxiliary positive reference metric \(\bar g\) and its
volume form \(\vol_{\bar g}\) to define Sobolev norms, regulators, and temporary
analytic estimates. Every formula involving the physical curvature or the
heat-kernel coefficients is to be read with the induced metric after the
coframe exists; formulas proved on the regulator are statements about that
regularized realization. A global physical Lorentzian completion, if it
exists, must be obtained by a separately justified analytic continuation
together with a proof of causality and unitarity. This global completion is
stronger than the local continued Euler equations recovered below. We do not
identify Euclidean stochastic time with physical time.

Let \(\widetilde G\) be a Lie group with Lie algebra \(\Lie\), let \(H\subset\widetilde G\) be a closed subgroup with Lie algebra \(\mathfrak h\), and let \(P_H\to M\) be a principal \(H\)-bundle. Because the translational generators are represented by a coframe, the master field is a Cartan connection \(\mathbb A\in\Omega^1(P_H,\Lie)\), rather than an ordinary principal connection whose values are confined to \(\mathfrak h\). Thus, in addition to \(H\)-equivariance and reproduction of fundamental vertical vector fields, a Cartan connection is a pointwise linear isomorphism \(T_pP_H\to\Lie\). These are the standard geometric requirements in gauge-geometric formulations of gravity \cite{Utiyama1956,Mansouri1977,Nakahara2003}. A concrete model must specify \((\widetilde G,H)\) and prove that the associated bundle exists globally; until then, the formulas below are local expressions. The master algebra is required to admit a representation in which spacetime translations, local rotations/boosts after continuation, and internal transformations occur as components of one algebraic structure.
Explicitly, for \(h\in H\) and \(\xi\in\mathfrak h\), the Cartan axioms are
\begin{equation}\label{eq:normalized-I-4}
 (R_h)^*\mathbb A=\operatorname{Ad}(h^{-1})\mathbb A,\qquad
 \mathbb A(\xi^\#)=\xi,\qquad
 \mathbb A_p:T_pP_H\longrightarrow\Lie\ \text{is an isomorphism}.
\end{equation}
For a Cartan geometry of type \((\widetilde G,H)\), these axioms imply
\(\dim\Lie=\dim P_H=\dim M+\dim H\) and identify
\(\Lie/\mathfrak h\) with the tangent model of \(M\).  In the component
notation used below we assume that the classes of the \(P_a\) form a basis
of \(\Lie/\mathfrak h\), while the \(J_{ab}\) and \(T_A\) span the selected
subalgebra \(\mathfrak h\).  If a reductive enlargement is used, it must be
declared as the new isotropy algebra before taking the quotient; generators
outside that declared isotropy algebra cannot be counted simultaneously as
its basis elements.  If a concrete model assigns any of these generators
differently, the decomposition and all dimension counts must be changed
accordingly.
The Cartan-connection axioms used here are standard; see, for example, \cite{Sharpe1997}. We now write the master algebra abstractly.
\begin{equation}\label{eq:master_algebra}
 \Lie=\Span\{P_a,J_{ab},T_A\},
\end{equation}
without assuming at this stage that the algebra is a direct sum. The brackets are
\begin{equation}\label{eq:normalized-I-5}
 [P_a,P_b]=c_{ab}^{\ \;c}P_c
 +c_{ab}^{\ \;cd}J_{cd}+c_{ab}^{\ \;A}T_A,
\end{equation}
\begin{equation}\label{eq:normalized-I-6}
 [J_{ab},P_c]=c_{ab,c}^{\ \ d}P_d,
 \qquad
 [T_A,P_b]=c_{Ab}^{\ \ c}P_c,
\end{equation}
and similarly for the remaining generators. The coefficients are subject to the Jacobi identities.
For a reductive splitting \(\mathfrak g=\mathfrak h\oplus\mathfrak m\),
the defining condition is
\([\mathfrak h,\mathfrak m]\subseteq\mathfrak m\). It does not in general
force \(c_{ab}{}^c=0\). The additional condition
\([\mathfrak m,\mathfrak m]\subseteq\mathfrak h\) gives a symmetric
reductive pair and does force that coefficient to vanish.
Keeping \(c_{ab}{}^c\) in the general curvature formula records the
translational curvature term in a nonsymmetric reductive realization.
In a nonreductive realization the chosen complement need not transform
invariantly, and the corresponding local coframe splitting requires a
separate formulation.

At least one nonzero mixed structure constant is a useful diagnostic of microscopic coupling, but it is neither necessary when the invariant pairing or field-space metric has cross-components nor sufficient for irreducibility. If we impose this diagnostic as a model-building requirement, it reads
\begin{equation}\label{eq:irreducibility}
  \text{at least one admissible mixed bracket in the master algebra is nonzero.}
\end{equation}
Vanishing mixed brackets and an orthogonal invariant pairing imply
factorization of these algebraic data, but not of the complete theory.
A shared metric, scalar, reference measure, or mobility can still couple
the factors. Reducibility requires factorization of the entire dynamical
package in Definition~\ref{def:irreducible}.

After choosing a local section of \(P_H\), the master connection is represented by
\begin{equation}\label{eq:master_connection}
 \boxed{
 \mathbb A
 =\ell^{-1}e^aP_a
 +\frac12\omega^{ab}J_{ab}
 +A^A T_A,
 }
\end{equation}
where \(\ell>0\) is a reference length, \(e^a\) is a coframe, \(\omega^{ab}=-\omega^{ba}\) is a connection component, and \(A^A\) are internal components. Equation \eqref{eq:master_connection} is not yet a decomposition of four forces; it is the component expression of one connection in a chosen basis.
All forms in the action and curvature formulas below are the pullbacks of these Cartan data to the base manifold through the chosen local section.

\subsection{Metric status and the meaning of the master geometry}\label{subsec:metricstatus}
The metric used in the Euclidean action must be distinguished from the
field-space metric used to define gradients and mobilities.  On the
non-degenerate coframe branch, the Cartan component \(e\) induces a spacetime
metric by
\begin{equation}\label{eq:induced_metric}
  g_e:=\delta_{ab}\,e^a\otimes e^b,
  \qquad
  \vol_{g_e}:=e^1\wedge e^2\wedge e^3\wedge e^4 .
\end{equation}
Here an orientation and a Euclidean internal frame have been fixed.  In the
induced-metric realization the isotropy action on the coframe quotient is
required to preserve the Euclidean form: if \(\rho_H\) denotes the action on
\(\mathfrak g/\mathfrak h\simeq\mathbb R^4\), then
\(\rho_H(h)^\mathsf T\rho_H(h)=I_4\) and
\(\det\rho_H(h)=1\) for every admitted \(h\in H\). Equivalently, for the
connected component of \(H\), in
an infinitesimal basis one requires the symmetric part of each generator on
the coframe indices to vanish.  Without this condition the displayed metric
depends on the choice of local isotropy frame and is not a gauge-invariant
metric.  A concrete model may replace this condition by an explicitly
specified compensating field, but that field must then be included in the
configuration and its variation.
In the \emph{induced-metric realization}, \(g=g_e\) and the coframe is a component of
\(\mathbb A\) that is varied together with the other master variables.  The
non-degeneracy assumption means that \(e_x:T_xM\to\mathbb R^4\) is an
isomorphism on every point of the branch under consideration; it is not a
consequence of the stochastic notation.

For a finite-dimensional regulator one may instead use a fixed reference
metric \(g_0\) in the Hodge operator and volume form.  This is the
\emph{background-regularized realization}; in that case the action and all
heat-kernel coefficients are defined relative to \(g_0\), and no claim that
the spacetime metric is generated by the master dynamics is made.  Whenever
the symbol \(g\) is used without a subscript below, the intended realization
must therefore be stated: \(g=g_e\) when the coframe is dynamical, and
\(g=g_0\) in a fixed-background calculation.  In particular, Appendix~\ref{app:variation}
freezes \(e\), \(g\), and \(\vol_g\) while deriving only the connection
component of the Euler--Lagrange equation; the full induced-metric theory
requires the additional coframe and volume variations.  The notation
\(\mathbb G\) for the positive field-space metric is independent of the
spacetime metric \(g\), although a concrete realization may construct
\(\mathbb G\) from \(g\) after gauge fixing.

The phrase ``master geometry'' consequently refers to the tuple
\((P_H,\mathbb A,e,\omega,g_e)\) on the induced branch, or to
\((P_H,\mathbb A,g_0)\) in a background-regularized branch.  These two
realizations share the algebraic curvature formulas, but only the first can
support a claim that the metric itself is part of the dynamical master
configuration.  A Lorentzian metric, if obtained by continuation, requires a
separate choice of real form and a proof of the corresponding analytic,
causal, and unitarity properties.

Choose a basis \(\{T_I\}=\{P_a,J_{ab},T_A\}\), write \(\mathbb A=A^I T_I\), and denote the structure constants by \([T_I,T_J]=C_{IJ}{}^K T_K\). The master curvature is
\begin{equation}\label{eq:master_curvature}
 \boxed{
 \mathbb F
 =\dd\mathbb A+\mathbb A\wedge\mathbb A.
 }
\end{equation}
In components,
\begin{equation}\label{eq:curvature_components}
 \mathbb F=F^I T_I,
 \qquad
 F^K=\dd A^K+\frac12 C_{IJ}{}^K A^I\wedge A^J.
\end{equation}
This component identity is exact and includes every gravitational--internal mixed term through the same structure constants. In the adapted local notation of \eqref{eq:master_connection}, one has, for example,
\begin{align}\label{eq:normalized-I-7}
 T^a&=\ell\left(\dd A^{P_a}+\frac12C_{IJ}{}^{P_a}A^I\wedge A^J\right),\\
 R^{cd}&=2\left(\dd A^{J_{cd}}+\frac12C_{IJ}{}^{J_{cd}}A^I\wedge A^J\right),\\
 \mathbb F^A&=\dd A^{T_A}+\frac12C_{IJ}{}^{T_A}A^I\wedge A^J.
\end{align}
If the selected algebra has the usual Lorentz brackets, the first two lines contain \(\dd e^a+\omega^a{}_b\wedge e^b\) and \(\dd\omega^{cd}+\omega^c{}_e\wedge\omega^{ed}\); the remaining terms are not omitted but are exactly the corresponding \(C_{IJ}{}^K\)-contributions. In particular, the coefficient of the \(e^a\wedge e^b\) term in \(R^{cd}\) is fixed by \(C_{P_aP_b}{}^{J_{cd}}\ell^{-2}\) under the normalization in \eqref{eq:curvature_components}; it is present precisely when \([P_a,P_b]\) has the displayed \(J_{cd}\)-component.

\subsection{Matter, order parameter, and information as one state variable}

Let \(E_\Psi\to M\) be the representation bundle for the complete matter
multiplet \(\Psi\), and let \(E_H\to M\) be a representation bundle in which
a possible scalar order parameter \(\Phi_H\) takes values. Let
\(E_\chi\to M\) be the specified information-state bundle, possibly the
trivial real line bundle, and let \(\chi\) be a section of \(E_\chi\).
Let \(E_\sigma:=M\times\mathbb R\) carry the dimensionless shared scalar
coordinate \(\sigma\) used below; its covariant differential is simply
\(\dd\sigma\). The scalar is a genuine configuration coordinate whenever
the joint candidate is used, not a parameter silently added after variation.
The information state is not assumed to be a new fundamental
force. It is an auxiliary or potentially fundamental variable whose physical
status must be determined by the selection problem. Its inclusion is motivated
by the fact that probability, entropy, and state preparation enter the
stochastic principle. The order parameter is written explicitly because its
covariant derivative and its representation are needed in the conditional
electroweak statement below; omitting it from the primitive configuration
would make that statement ill-typed.

Define the field configuration
\begin{equation}\label{eq:complete_state}
 \boxed{
 \mathbb X=(\mathbb A,\Psi,\Phi_H,\sigma,\chi),
 }
\end{equation}
The spacetime geometry is derived from the translational component of
\(\mathbb A\), rather than appended as a fifth independent interaction.  The
precise induced metric, the alternative fixed-background regularization, and
the scope of the fixed-coframe variation are given in
Subsection~\ref{subsec:metricstatus} and equation~\eqref{eq:induced_metric}.
This cross-reference is important: the regularized stochastic identities do
not by themselves assert that a heat-kernel calculation creates a metric from
no geometric data.
Let \(\mathfrak X\) denote the chosen configuration manifold (finite
dimensional or rigorously regularized when analytic identities are used)
containing these quintuples.  We reserve \(\mu_{\mathrm{info}}\) for the
information-state parameter entering \(\mathfrak I\), while the evolving
probability law of \(\mathbb X_t\) is denoted by \(\mu_t\) (or by its density
\(p_t\) when a reference volume exists).  Thus the probability law is not
confused with a field coordinate, and \(\mathfrak X\) contains the geometric
 and matter/order-parameter variables themselves.  In particular, \(\mu_t\) is not a
variational component of \(\mathbb X\) in the present formulation; it enters
through the probability and free-energy layer.  Identifying \(\mu_t\) with a
component of the primitive state would produce a McKean--Vlasov problem and
would require a separate variational and Fokker--Planck analysis.

A master covariant derivative is defined by
\begin{equation}\label{eq:normalized-I-8}
 \mathbb D=\dd+\rho_{\mathrm{rep}}(\mathbb A),
\end{equation}
where \(\rho_{\mathrm{rep}}\) denotes the relevant representation. Since \(E\) is associated to the principal \(H\)-bundle, this notation presupposes either that the representation extends from \(H\) to the selected action of the full Cartan algebra \(\Lie\), or that \(\mathbb D\) is explicitly understood to use only the \(\mathfrak h\)-component of \(\mathbb A\). A concrete model must make this choice before the covariant derivatives below are defined. Thus
\begin{equation}\label{eq:normalized-I-9}
  \mathbb D\Psi,\qquad \mathbb D\Phi_H,\qquad \mathbb D\chi
\end{equation}
are components of one covariant differential rather than separately postulated
kinetic terms. The representation used for \(E_H\) must be specified (or
extended from \(H\) to \(\Lie\)) before \(\mathbb D\Phi_H\) is defined.

\subsection{The single master action}\label{sec:masteraction}

The geometric construction supplies curvature and covariant derivatives,
but a scalar action also requires pairings and normalizations. We state
these data before forming the extended norm. Their positivity controls the
Euclidean action; their gauge equivariance ensures that the value of the
action is independent of the chosen local representative.

\subsection{Invariant pairing}

Let \(\langle\cdot,\cdot\rangle_{\Lie}\) be an invariant bilinear form on the master algebra:
\begin{equation}\label{eq:invariant_pairing}
 \langle [X,Y],Z\rangle_{\Lie}
 +\langle Y,[X,Z]\rangle_{\Lie}=0
 \qquad
 \forall X,Y,Z\in\Lie.
\end{equation}
In the basis \(\{T_I\}\), write
\(\langle T_I,T_J\rangle_{\Lie}=h_{IJ}\).
For a general master algebra, the invariant form may contain mixed blocks,
but this is not automatic. Distinct simple ideals in a direct-product algebra
are orthogonal for every invariant bilinear form, even when the ideals are
isomorphic. Indeed, if \(X=[U,V]\) belongs to one simple ideal and \(Y\)
belongs to another, invariance gives
\(\langle[U,V],Y\rangle_{\Lie}=-\langle V,[U,Y]\rangle_{\Lie}=0\);
every element of a simple ideal is a sum of such commutators.
The same argument makes every perfect ideal orthogonal to the centre.
Mixed invariant pairings within an abelian centre remain possible.
Consequently, for the explicit product candidate in
Section~\ref{sec:joint_candidate}, the gravitational--internal coupling is
carried by the shared order parameter and the coupled field-space mobility,
not by an assumed cross-pairing between the simple Lie-algebra factors.
Whether the full extended pairing is block diagonal is determined by its
representations and shared field dependence. Symmetry reduction can induce
further block structure, but is not required for an invariant orthogonal
decomposition already present microscopically. For a non-compact real form the invariant form is generally indefinite. Positivity in the Euclidean stochastic theory therefore requires a specified Euclidean or compact real slice, or another explicit positive regularization. Extending positivity to a Lorentzian continuation requires a separate argument.

Let \(\mathbb G\) be the positive field-space metric on the bosonic variables, let \(\mathbb G_H\) denote the positive pairing on the scalar order-parameter sector, and let \(\mathbb K\) be the specified regularized fermionic pairing. Let \(\mathscr T_{\mu_{\mathrm{info}}}\) be a \(\mu_{\mathrm{info}}\)-dependent Hilbert bundle over \(M\), obtained from a specified realization of the tangent space to the probability-law manifold at \(\mu_{\mathrm{info}}\).
Let \(\mathscr E_{H,0}\) be an optional algebraic auxiliary bundle.  If a
candidate is to generate a scalar potential from the one-norm principle, it
must supply a specified map
\(\mathfrak U_H:E_H\times\mathbb R\to\mathscr E_{H,0}\); if no such bundle and map are
present, no scalar potential is claimed to follow from the master action.
We then set
\begin{equation}\label{eq:extended_bundle}
 \begin{aligned}
 \mathscr E_{\mathrm{ext}}:={}&
 (\Lambda^2T^*M\otimes\mathfrak g_{P_H})
 \oplus(T^*M\otimes E_\Psi)
 \oplus(T^*M\otimes E_H)\\
 &\oplus(T^*M\otimes E_\sigma)
 \oplus(T^*M\otimes E_\chi)
 \oplus\mathscr E_{H,0}\oplus\mathscr T_{\mu_{\mathrm{info}}},
 \end{aligned}
\end{equation}
Here \(\mathfrak g_{P_H}:=P_H\times_{\operatorname{Ad}|_H}\Lie\);
the extended curvature is a section of this bundle. This distinguishes a
bundle from its space of differential-form sections.
The restrictions of \(\mathbf h\) to the bosonic, scalar, and regularized
fermionic sectors are built from \(\mathbb G\), \(\mathbb G_H\), and \(\mathbb K\),
respectively.
The seven entries in this direct sum have different form degrees and fibre types;
their addition below is therefore shorthand for the ordered tuple, not an
untyped sum. We fix a continuous graded bilinear form \(\mathbf h\) on
\(\mathscr E_{\mathrm{ext}}\), including the required Hodge maps and reference
scales, and assume that it is non-degenerate and positive on the chosen
Euclidean real slice. Without this assumption the expression is not a norm and
neither boundedness below nor a Gibbs measure follows. For Grassmann-valued
matter variables, this positivity statement refers to the associated
regularized quadratic form after the fermionic integration; it is not a claim
that a Grassmann algebra carries an ordinary pointwise norm. In particular,
\(\mathfrak I(\mu_{\mathrm{info}})\) is required to be represented as a
section over \(M\), not merely as an abstract functional derivative. At the
abstract level used here, \(\mathfrak I\) is an unspecified map from the
admissible probability-law manifold into this section bundle; a concrete
realization must define that map (for example, by specifying an information
functional and its variational derivative). No particular information
functional or gradient representation of \(\mathfrak I\) is assumed here.
 The preceding section-valued requirement is part of the data, not a
 consequence of notation. Let \(\mathcal P\) denote the chosen manifold of
 admissible probability laws on the regularized configuration space. More
 explicitly, a realization must provide an evaluation or pullback map
 \begin{equation}\label{eq:information_evaluation}
  \mathcal E_{\mu_{\mathrm{info}}}:
  T_{\mu_{\mathrm{info}}}\mathcal P
  \longrightarrow \Gamma(M,\mathscr T_{\mu_{\mathrm{info}}}).
 \end{equation}
and \(\mathfrak I\) denotes a specified map whose value is interpreted through
\(\mathcal E_{\mu_{\mathrm{info}}}\). Without such a map the last component is
only a formal ordered entry and the master action is not yet a well-typed
geometric functional.

We also require the pairing used in the action to be equivariant under every
gauge transformation admitted by the chosen bundle. If \(R_g\) is its induced
action on the extended bundle, the required condition is
\begin{equation}\label{eq:extended_pairing_invariance}
 \mathbf h(R_gU,R_gV)=\mathbf h(U,V)
 \qquad\text{for all admissible }g\text{ and }U,V\in\mathscr E_{\mathrm{ext}}.
\end{equation}
Thus the Hodge operators, reference scales, and mixed blocks entering
\(\mathbf h\) must be \(H\)-equivariant (or equivariant under a declared
extension of the action). The Lie-algebra identity
\eqref{eq:invariant_pairing} alone does not imply
\eqref{eq:extended_pairing_invariance} for the full extended tuple.
The same requirement must be imposed on every map used to form that tuple.
If \(R_h^H\) and \(R_h^0\) denote the actions on \(E_H\) and
\(\mathscr E_{H,0}\), respectively, then
\begin{equation}\label{eq:auxiliary_equivariance}
 \mathfrak U_H(R_h^H\Phi,\sigma)
   =R_h^0\mathfrak U_H(\Phi,\sigma),
 \qquad h\in H .
\end{equation}
Here \(\sigma\) is a gauge singlet, as specified in the configuration.
The information source must either be gauge invariant,
\(R_h\mathfrak I(\mu_{\mathrm{info}})=\mathfrak I(\mu_{\mathrm{info}})\),
or transform as a declared spurion.  If \(\mathbf h\) depends on the field,
its condition is the corresponding equivariance identity
\(\mathbf h_{h\cdot\mathbb X}(R_hU,R_hV)=\mathbf h_{\mathbb X}(U,V)\).
These conditions are part of the definition of a gauge-covariant realization;
they do not follow from positivity of the fibre pairing.
We now define
\begin{equation}\label{eq:master_supercurvature}
 \boxed{\begin{aligned}
 \mathbf F_{\mathrm M}^{\mathrm{ext}}
 :=\Bigl(&\mathbb F,\ell_{\Psi}^{-1}\mathbb D\Psi,
 \ell_H^{-1}\mathbb D\Phi_H,\ell_{\sigma}^{-1}\dd\sigma,\\
 &\ell_{\chi}^{-1}\mathbb D\chi,
 \ell_V^{-2}\mathfrak U_H(\Phi_H,\sigma),
 \ell_{\mu}^{-1}\mathfrak I(\mu_{\mathrm{info}})\Bigr)
 \in\Gamma(M,\mathscr E_{\mathrm{ext}}).
 \end{aligned}}
\end{equation}
where \(\ell_{\Psi},\ell_H,\ell_{\sigma},\ell_{\chi},\ell_V,\ell_{\mu}\) are reference scales introduced
only to make the components dimensionally commensurate; \(\ell_{\mu}\) is
associated with the fixed information parameter \(\mu_{\mathrm{info}}\).
The algebraic component \(\mathfrak U_H(\Phi_H,\sigma)\) is the precise place at
which a Higgs-type potential may enter the one-norm construction. For example,
after a specified reduction of the \(\mathscr E_{H,0}\) block, its diagonal
contribution can define a function \(V_H(\Phi_H)\); this is not an
independently added scalar potential. If the candidate supplies no such map,
the later Higgs discussion is only a target condition and no potential is
derived.
Because \(\mu_{\mathrm{info}}\) is fixed in the present formulation, the
last entry is a prescribed source section rather than an independently
stochastic coordinate.  It can influence the drift only through the chosen
pairing and its cross-blocks with the varied fields; if the pairing is block
diagonal and the source is field-independent, its contribution is an
additive constant and does not alter the field equations.  A dynamical
information law would require promoting \(\mu_{\mathrm{info}}\) to the
configuration and rederiving the stochastic and equilibrium identities.
The construction is formal until the Hilbert realization, the reference
measure, and the pairing \(\mathbf h\) are supplied.
The stochastic and Gibbs arguments below are understood on a bosonic
finite-dimensional or regularized realization (for example, after the
fermionic variables have been integrated out); no It\^o diffusion on a raw
Grassmann algebra is asserted.  The positive Euclidean norm of a component
such as \(\mathbb D\Psi\) produces only a quadratic second-order form of
schematic type \(\langle\mathbb D\Psi,\mathbb K\mathbb D\Psi\rangle\).  It
does not, without an additional construction, equal the first-order chiral
Dirac functional \(\int\overline\Psi\,\not\!D\,\Psi\).  Obtaining the
latter requires a specified Grassmann functional integral, a Dirac operator
and its adjoint, a fermion measure, the determinant or Pfaffian phase, and a
regulator for chiral and gauge anomalies.  Thus any occurrence of
\(\overline\Psi\mathscr D\Psi\) in a matched effective target is a conditional
fermionic interface, not a consequence of positivity of the bosonic master
norm alone.

The master action is therefore the single norm-square
\begin{equation}\label{eq:master_action}
 \boxed{
 \Scal_{\mathrm M}[\mathbb X]
 =\frac14\int_M
 \left\langle
  \mathbf F_{\mathrm M}^{\mathrm{ext}},\mathbf F_{\mathrm M}^{\mathrm{ext}}
 \right\rangle_{\mathbf h}\,\vol_g
 }
\end{equation}
Here ``one pairing'' means the single graded pairing \(\mathbf h\) on
\(\mathscr E_{\mathrm{ext}}\). The objects \(h_{IJ}\), \(\mathbb G\),
\(\mathbb K\), and the reduced \(\kappa_{AB}\) are its restrictions or
induced blocks after the relevant geometric structures have been fixed;
they are not independent action functionals.
Any order-parameter potential is, by definition, included as a component of the extended curvature in \(\mathscr E_{\rm ext}\); introducing an independent additive potential would violate the one-norm principle. Equation \eqref{eq:master_action} is the fundamental definition used in the conceptual formulation. Appendix~\ref{app:variation} derives the fixed-background connection variation; Section~\ref{sec:gravity} treats the metric and Hodge dependence associated with a dynamical coframe. A complete Euler--Lagrange system also includes the matter and order-parameter variations and any field dependence of the pairing. The information-state parameter is fixed, so there is no probability-law Euler--Lagrange equation in this formulation. If the Hodge maps in \(\mathbf h\) are built from the induced metric \(g[\mathbb X]\), then \(\mathbf h\) is field-dependent in the full problem; freezing it is an explicitly stated fixed-background slice.
The primitive action is the squared norm of an extended master curvature.
Its components and invariant pairing are part of the primitive data.
After those data are fixed, expansion determines the displayed sector
terms. This representation alone does not determine independently
variable block weights or potentials: an arbitrary nonnegative sum
can also be represented as a norm on a direct sum. A substantive
unification claim therefore requires constraints on the primitive data,
a nonfactorization result for the complete dynamics, and jointly
compatible physical projections. The evolving probability law enters
through the stochastic and free-energy layers below.

The extended-curvature formulation also imposes that the order-parameter potential be generated by the same master data. No independent sector-specific potential is introduced at the microscopic level. In a concrete realization, the scalar potential must arise from the internal components, algebraic constraints, or auxiliary directions of \(\mathbf F_{\mathrm M}^{\mathrm{ext}}\). The observed masses and couplings must consequently arise through vacuum selection and matching.

In the stochastic and equilibrium sections, \(\mu_{\mathrm{info}}\) in \(\mathfrak I(\mu_{\mathrm{info}})\) is held fixed as an information-state parameter, and its dependence is suppressed in the notation \(\Scal_{\mathrm M}[\mathbb X]\). If \(\mu_{\mathrm{info}}\) is instead identified with the evolving law \(\mu_t\) of \(\mathbb X_t\), the model becomes a McKean--Vlasov system and the Markov Fokker--Planck and Gibbs statements below require a separate derivation; that nonlinear-law case is not asserted here.

\subsection{Factorization of the complete dynamics}

The distinction can be stated formally. Suppose the configuration manifold were a product
\begin{equation}\label{eq:normalized-I-10}
 \mathfrak X=\mathfrak X_g\times\mathfrak X_i
\end{equation}
and suppose both the invariant pairing and the action factorized:
\begin{equation}\label{eq:normalized-I-11}
 h=h_g\oplus h_i,
 \qquad
 \Scal_{\mathrm M}=\Scal_g+\Scal_i.
\end{equation}
If, in addition, the reference measure is a product and the mobility and
all shared field dependence split into the same independent factors, the
associated dynamics factorizes. A block decomposition of the action alone
does not give that conclusion. The irreducibility requirement below
therefore concerns the complete configuration, action, measure, and
stochastic data.

\begin{definition}[Microscopic irreducible unification]\label{def:irreducible}
 A master model is called microscopically irreducible if its complete data
 package admits no nontrivial product decomposition into two independent
 configuration spaces, reference measures, actions, admissible density
 classes, and Markov generators.  A decomposition of the Lie algebra into
 orthogonal invariant ideals is only a diagnostic for such a factorization;
 it is neither necessary nor sufficient.  In particular, a simple master
 algebra can still be accompanied by an independent neutral field, while a
 direct-product algebra can remain coupled through a shared scalar, metric,
 measure, or mobility.  The four low-energy sectors are said to be emergent
 if their decoupled effective actions are obtained only after a mathematically
 specified limiting or symmetry-breaking operation.
\end{definition}

This definition is intentionally stronger than simply writing a larger Lagrangian.
For later reference, collect the microscopic data into the single object
\begin{equation}\label{eq:master_data_package}
 \Gamma:=\bigl(\widetilde G,H,P_H,\Lie,\mathcal R,\mathbf h,
 \mathscr E_{\mathrm{ext}},\mathfrak U_H,\mathfrak I,\mathfrak X_\Gamma,\nu_\Gamma, \mathbb G_\Gamma,\mathbb M_\Gamma,\mathfrak m_\Gamma,
 \mu_{\mathrm{info}}\bigr).
\end{equation}
Here \(\mathcal R\) denotes all representation data, including the matter and
order-parameter representations; \(\mathfrak X_\Gamma\) and \(\nu_\Gamma\) are
the candidate configuration space and reference-measure class; and
\(\mathfrak m_\Gamma\) records whether the metric is induced by the coframe
or held fixed as a regulator. Across the abstract candidate class, the
residual group, representation content, and coupling parameters may vary
with \(\Gamma\); they are not universal conclusions of the notation.
In the worked candidate \(\Gamma_0\), the internal group and the displayed
matter representations are explicit inputs. They become predictions only
if independent selection, anomaly, and matching arguments determine them
from a previously fixed admissible class.
The irreducibility requirement is a requirement on the entire package
\(\Gamma\), not on a Lie bracket alone: a nonzero mixed bracket is neither
necessary nor sufficient if the pairing, representation maps, or mobility
still split into independent blocks.

\subsection{The extended norm and its component expansion}

The distinction can be made algebraically. Let \(\mathbf F_{\mathrm M}^{\mathrm{ext}}\) be a vector in an extended bundle \(\mathscr E\) with invariant metric \(\mathbf h\). The only primitive scalar is
\begin{equation}\label{eq:normalized-I-12}
 \mathfrak e_{\mathrm M}=\frac14\left\langle\mathbf F_{\mathrm M}^{\mathrm{ext}},\mathbf F_{\mathrm M}^{\mathrm{ext}}\right\rangle_{\mathbf h}.
\end{equation}
A decomposition \(\mathscr E=E_1\oplus\cdots\oplus E_k\) expands this
contraction into its diagonal and permitted mixed terms. This coordinate
expansion does not by itself establish either independence or coupling.
Mixed components are allowed only when the representation and invariance
conditions permit them; distinct simple ideals are already orthogonal
for an invariant Lie-algebra pairing. Shared field dependence can
nevertheless couple orthogonal blocks. Sector separation is an emergent
property only when a specified limiting argument establishes the
corresponding factorization of the effective dynamics.
For example, on two compact simple ideals the positive invariant pairing
can have the form
\begin{equation}\label{eq:independent_pairing_weights}
 \mathbf h_{\mathrm{alg}}
   =\alpha(-B_{\mathfrak{su}(2)})
       \oplus\beta(-B_{\mathfrak{su}(3)}),
 \qquad \alpha,\beta>0,
\end{equation}
where the \(B\)'s are the Killing forms. After fixed generator
normalizations, the ratio of the two curvature coefficients is
\(\alpha/\beta\), which is unrestricted by positivity alone.
A common multiplier \(w(\sigma)\) cancels from that ratio.
Accordingly, the extended norm provides a common variational formulation;
relations among its independent weights require further microscopic
constraints or a solved selection problem.

\subsection{The common path-space cost functional}\label{sec:cost}

The action determines variational forces once a mobility and a reference
measure have been chosen. A diffusion then adds fluctuations with a
specified covariance. The control cost measures the additional forcing
needed to change that diffusion's drift. This construction connects the
geometric action to probability without differentiating Brownian sample
paths.

The normalization in this stochastic realization must be stated separately
from that of a Lorentzian mechanical action. If an unnormalized geometric
functional \(\mathcal I_{\mathrm M}\) has action units, choose an action
unit \(I_{\rm ref}>0\) and an energy unit \(E_{\rm ref}>0\), and use
\begin{equation}\label{eq:dimensional-master-normalization}
 \overline S_{\mathrm M}:=\mathcal I_{\mathrm M}/I_{\rm ref},\qquad
 U_{\mathrm M}:=E_{\rm ref}\overline S_{\mathrm M}, \qquad \Scal_{\mathrm M}\equiv U_{\mathrm M},\qquad
 \theta=E_{\rm ref}\overline\theta .
\end{equation}
Here \(\mathcal I_{\mathrm M}\) has action units,
\(\overline S_{\mathrm M}\) and \(\overline\theta\) are dimensionless,
and \(U_{\mathrm M}\), \(\Scal_{\mathrm M}\), and \(\theta\) have energy
units whenever dimensional stochastic variables are used. We retain
\(\Scal_{\mathrm M}\) in the existing variational identities as the
energy-normalized notation. A dimensionless version is always obtained by
dividing it by \(E_{\rm ref}\), not merely by setting \(\hbar=c=1\).
Thus \(\Scal_{\mathrm M}/\theta\) is dimensionless. The reference factors
may be included in the pairing in \eqref{eq:master_action}; the subsequent
stochastic equations use this energy-normalized functional. The ratio
\(I_{\rm ref}/E_{\rm ref}\) is a unit conversion, not a derived material
clock, and \(I_{\rm ref}\) is not identified with Planck's constant without
additional quantum matching. The physical Lorentzian action, whose
stationary variation gives the mechanical equations, retains its own
normalization. A residual control cost with energy units cannot be
identified with it merely by using the same word \emph{action}.
Appendix~\ref{app:dimensions} gives the component units, the conversion
of the noise and generator, and the corresponding transformation of the
path and terminal costs.

\subsection{Master mobility and stochastic dynamics}

All stochastic and equilibrium identities in this section and in
Section~\ref{sec:equilibrium} are understood on a fixed physical
configuration slice \(\mathfrak X_{\mathrm{phys}}\), or on the quotient by
gauge orbits.  In a gauge-fixed realization the reference measure includes
the stated Faddeev--Popov (or equivalent BRST/BV) factor; on a quotient it is
the corresponding quotient measure.  The raw unreduced field space is used
only as notation for the master variables. A probability construction requires
a positive reference measure on that slice or quotient; a signed
Faddeev--Popov determinant or a Grassmann-valued BRST integral is not by itself
such a measure. Removing gauge zero modes is necessary in these
realizations, but does not prove confinement, finiteness of the partition
function, or invertibility on all remaining directions.

Let \(\mathfrak X\) be a separable Hilbert realization of the configuration space, and let \(\mathbb M(\mathbb X):T^*\mathfrak X\to T\mathfrak X\) be a mobility operator with a specified domain. Assume that it is symmetric and nonnegative with respect to the field-space metric (strict positivity is imposed whenever an ordinary inverse is used). In the finite-dimensional or Galerkin realization used for the identities below, the stochastic equation is interpreted in the It\^o sense. The variational derivative \(\delta\Scal_{\mathrm M}/\delta\mathbb X\) is a cotangent vector. Whenever
self-adjointness is invoked, the field-space metric supplies the
cotangent--tangent identification; equivalently, if
\(\mathbb G\) is the field-space metric, the gradient is
\(\operatorname{grad}_{\mathbb G}\Scal_{\mathrm M}
=\mathbb G^{-1}\delta\Scal_{\mathrm M}/\delta\mathbb X\).
To keep the types explicit, write \(\flat_{\mathbb G}:T\mathfrak X\to
T^*\mathfrak X\) for this metric identification and define the induced
tangent mobility
\begin{equation}\label{eq:tangent_mobility}
 \Mob:=\mathbb M\circ\flat_{\mathbb G}:T\mathfrak X\longrightarrow T\mathfrak X,
 \qquad
 \langle u,\Mob v\rangle_{\mathbb G}
 =\langle \Mob u,v\rangle_{\mathbb G},
 \qquad
 \langle u,\Mob u\rangle_{\mathbb G}\geq0.
\end{equation}
Thus expressions containing a differential, such as \(\mathbb M\,\dd f\),
use the cotangent-to-tangent map, whereas expressions containing a Riemannian
gradient, such as \(\Mob\,\nabla_{\mathbb X}f\), use the induced tangent
operator. In coordinates the cotangent-to-tangent map has components \(M^{ij}\),
whereas the tangent endomorphism has components
\(\widehat M^i{}_j=M^{ik}G_{kj}\). Their matrices coincide only in an
orthonormal affine chart. The displayed It\^o equation below uses such a
fixed Hilbert or finite-dimensional affine realization; on a curved
configuration space the generator, rather than an uncorrected vector drift,
specifies the intrinsic diffusion.  To make the covariance convention
independent of coordinates, let \(U\) be the noise Hilbert space and choose a
noise frame \(\mathcal E_{\mathbb X}:U\to T_{\mathbb X}\mathfrak X\) satisfying,
in a coordinate chart, \(\mathcal E_{\mathbb X}\mathcal E_{\mathbb X}^{\mathsf T}
=G^{-1}\).  Let \(\Mob^{1/2}_{\mathbb G}\) denote the positive square root
with respect to \(\langle\cdot,\cdot\rangle_{\mathbb G}\).  We use
\(\sqrt{2\theta}\Mob^{1/2}_{\mathbb G}\mathcal E_{\mathbb X}\) as the noise
coefficient.  Its coordinate covariance is \(2\theta M^{ij}\), while its
field-space covariance is \(2\theta\Mob\) when the adjoint is taken with
respect to \(\mathbb G\). In finite-dimensional coordinates, putting
\(R=\Mob^{1/2}_{\mathbb G}\) makes this verification explicit:
\begin{equation}\label{eq:noise_frame_covariance}
 R^{\mathsf T}G=GR,\quad R^2=MG, \quad \boldsymbol{\sigma}\boldsymbol{\sigma}^{\mathsf T}
 =2\theta R G^{-1}R^{\mathsf T}
   =2\theta R^2G^{-1}=2\theta M .
\end{equation}
The first equality expresses self-adjointness in the field-space metric.
It explains why a coordinate-standard Wiener process cannot be multiplied
by the matrix \(R\) alone in a nonorthonormal chart.

Write \(\mathbb B\) for the complete reference drift. Its dependence on
\(\theta\) is suppressed except when a small-noise limit is taken. On the
reversible coordinate realization relative to
\(\nu(\dd x)=m_\nu(x)\dd x\), it is
\begin{equation}\label{eq:master_complete_drift}
 \mathbb B^i(x)=-M^{ij}(x)\partial_j\Scal_{\mathrm M}(x)
                   +\theta\beta_\nu^i(x), \quad \beta_\nu^i(x)=\frac{1}{m_\nu(x)}
                 \partial_j\!\left(m_\nu(x)M^{ij}(x)\right).
\end{equation}
Section~\ref{sec:equilibrium} derives this correction from the forward
equation. With constant mobility and a flat reference density the correction
vanishes and the drift reduces to
\(-\mathbb M\,\delta\Scal_{\mathrm M}/\delta\mathbb X\).
The general stochastic equation is
\begin{equation}\label{eq:master_sde}
 \boxed{
 \dd\mathbb X_t={}\mathbb B(\mathbb X_t)\,\dd t +\sqrt{2\theta}\Mob^{1/2}_{\mathbb G}(\mathbb X_t)
       \mathcal E_{\mathbb X_t}\,\dd W_t .
 }
\end{equation}
where \(W_t\) is a cylindrical Wiener process on \(U\) and \(\theta>0\) is
the fluctuation scale. An infinite-dimensional strong It\^o equation with
values in the state Hilbert space requires the displayed composite
coefficient to be an admissible Hilbert--Schmidt, or more generally
radonifying, noise coefficient. A mild equation may instead be driven by
cylindrical noise when its linear evolution family supplies enough
smoothing. For example, in the autonomous case with linear generator
\(-A\) and noise coefficient \(\Sigma\), the stochastic convolution is
state-space valued under the sufficient condition
\begin{equation}\label{eq:mild_noise_integrability}
 \int_0^T\left\|e^{-sA}\Sigma\right\|_{\mathcal L_2(U,\mathcal H)}^2
 \,\dd s<\infty
 \qquad\text{for every }T<\infty .
\end{equation}
The nonlinear exponential realization in
Section~\ref{subsec:nlexp_realization} uses this mild convention: its
unsmoothed identity covariance is cylindrical, whereas its stochastic
convolution is \(\mathcal H\)-valued. In either formulation the drift must
be defined on its declared domain; these analytic properties are not
consequences of the notation. The exact Gibbs and dissipation identities use the reversible
generator associated with \eqref{eq:master_complete_drift}. In infinite
dimension the coordinate divergence is replaced by a justified generator or
Dirichlet-form construction relative to the specified reference measure.

Equation \eqref{eq:master_sde} specifies the stochastic law. Existence and
uniqueness require the hypotheses in Section~\ref{sec:wellposed}. In the
induced-metric realization one must also prove that the nondegenerate
coframe branch is invariant, or stop the process at its boundary and specify
boundary conditions. This is a substantive analytic requirement:
\(e_t=e_0+\sqrt{2\theta}W_t\), with \(e_0>0\), hits zero almost surely in
one dimension. Nondegeneracy at the initial time therefore cannot supply
boundary nonattainment for an arbitrary coframe diffusion.
Gravity and gauge fields receive projections of a common noise operator.
Whether those projections are statistically correlated is determined by
the corresponding covariance blocks, as examined in
Section~\ref{sec:gaussian_realization}.

\subsection{Definition of the unified cost}

For an absolutely continuous skeleton path \(x:[0,T]\to\mathfrak X\) in the
fixed affine realization, define the deterministic skeleton control cost.
The velocity and drift are compared in that realization. In a
finite-dimensional or uniformly elliptic realization, \(\Mob(x)^{-1}\) is the
ordinary inverse; in a degenerate realization we write \(\Mob(x)^\dagger\) for
the Moore--Penrose inverse on the tangent range and impose
 \begin{equation}\label{eq:mobility_range_constraint}
  \dot x_t-\mathbb B(x_t)
  \in\operatorname{Ran}\Mob(x_t)\quad\text{for a.e. }t.
 \end{equation}
If this range constraint fails, the cost is defined to be \(+\infty\). Here
\(\|v\|_{\Mob^{-1}}^2\) (respectively \(\|v\|_{\Mob^\dagger}^2\)) means
\(\langle v,\Mob^{-1}v\rangle_{g_{\mathfrak X}}\) (respectively
\(\langle v,\Mob^\dagger v\rangle_{g_{\mathfrak X}}\)) in the tangent-space
pairing.  In every finite-dimensional realization used below,
\(g_{\mathfrak X}\) is the restriction of the field-space metric
\(\mathbb G\); it is not an additional independent metric.  This convention
avoids silently applying a cotangent operator to a tangent vector.
\begin{equation}\label{eq:unified_cost}
 \boxed{
 \Jcal_T[x]
 :=\frac{1}{4\theta}
 \int_0^T
 \mynorm{
 \dot{x}_t-\mathbb B(x_t)
 }_{\Mob(x_t)^\dagger}^2\,\dd t.
 }
\end{equation}
This formula defines the skeleton cost in finite dimension or on a closed
noise range. In a uniformly elliptic realization the Moore--Penrose inverse
is the ordinary inverse. In infinite dimension the correct finite-energy
domain is generally larger than \(\operatorname{Ran}\Mob\). For a bounded
nonnegative covariance operator, define
\begin{equation}\label{eq:root_cameron_martin_energy}
 \|v\|_{\Mob^\dagger}^2
 :=\inf_{\Mob^{1/2}z=v}\|z\|^2
 =\|\Mob^{\dagger/2}v\|^2,
 \qquad v\in\operatorname{Ran}\Mob^{1/2}.
\end{equation}
The infimum over an empty set is \(+\infty\). The right-hand side is a
quadratic-form value, so it does not require \(v\) to lie in the operator
domain of \(\Mob^\dagger\). In this setting
\eqref{eq:mobility_range_constraint} is replaced by membership in
\(\operatorname{Ran}\Mob^{1/2}\), together with square integrability of the
minimum-norm control. For example, on \(\ell^2\), if
\(\Mob e_n=n^{-2}e_n\) and \(v_n=n^{-2}\), then
\(\sum_n n^2v_n^2<\infty\), whereas
\(\sum_n n^4v_n^2=\infty\). Thus \(v\) has finite control energy but does
not belong to \(\operatorname{Ran}\Mob\). Finite-dimensional range notation
must therefore not be carried to the continuum without this distinction.

The functional uses the common master action and mobility, with the
interaction sectors represented by components of \(x\), \(\mathbb M\), and
\(\Scal_{\mathrm M}\). Sharing this functional does not independently fix
the relative coefficients or the physical projections of those components.
The functional is defined on absolutely continuous skeletons. It does not
require a derivative of a stochastic sample path: nondegenerate diffusion
paths are not absolutely continuous, while degenerate realizations can
include deterministic directions.

The zero-cost condition follows from positivity on the noise range:
\begin{equation}\label{eq:zero_cost_condition}
 \Jcal_T[x]=0
 \quad\Longleftrightarrow\quad
 \dot{x}_t
 =\mathbb B(x_t)
 \quad\text{for a.e. }t,
\end{equation}
provided the norm is strictly positive on the relevant tangent space; in the
degenerate case this equivalence is understood within the range-constrained
class specified above. Uniqueness of a zero-cost path additionally requires
a fixed initial condition and uniqueness for the drift equation. Positivity
of the cost identifies its zeros; it does not prove uniqueness for an
ordinary differential equation with an irregular drift.

Thus the zero-cost dynamics follows the complete reference drift. It is a
gradient flow when \(\beta_\nu=0\); at positive noise scale a general
reversible coordinate drift also includes \(\theta\beta_\nu\). Stationary
points of the uncorrected gradient flow solve the Euler--Lagrange equations
only when the mobility is injective on the physical variations. A degenerate
mobility can annihilate a nonzero action differential, so that implication
needs the stated injectivity or an appropriate restriction of the variation
space. The stochastic time describes relaxation in configuration space;
its relation to physical Lorentzian time is a separate construction.

At positive \(\theta\), the skeleton formula also requires its coordinate
convention. For a smooth time-independent change \(y=\Upsilon(x)\), the It\^o
transformation rule is
\begin{equation}\label{eq:skeleton_coordinate_convention}
 b_y^\alpha
 =\partial_i\Upsilon^\alpha b_x^i
       +\theta M^{ij}\partial_i\partial_j\Upsilon^\alpha, \quad \dot y^\alpha-b_y^\alpha
 =\partial_i\Upsilon^\alpha(\dot x^i-b_x^i)
       -\theta M^{ij}\partial_i\partial_j\Upsilon^\alpha .
\end{equation}
The last term shows that the finite-noise residual obtained from the
coordinate It\^o drift is not a vector under a general nonlinear
reparameterization. Equation~\eqref{eq:unified_cost} therefore refers to
the fixed affine or declared chart realization, rather than to an
unspecified coordinate-independent functional on smooth curves.
For a concrete example, let \(\dd X_t=\sqrt{2\theta}\,\dd W_t\) on
\(\R\), and set \(Y_t=e^{X_t}\). It\^o's formula gives
\(\dd Y_t=\theta Y_t\,\dd t+\sqrt{2\theta}Y_t\,\dd W_t\).
The constant paths \(x_t=0\) and \(y_t=1\) describe the same curve in the
two coordinates, but their costs computed directly from the two It\^o
drifts are
\begin{equation}\label{eq:skeleton_coordinate_counterexample}
 \Jcal_T^{x}[0]=0,\qquad
 \Jcal_T^{y}[1]=\frac{1}{4\theta}
   \int_0^T\frac{(0-\theta)^2}{1^2}\,\dd t
 =\frac{\theta T}{4}.
\end{equation}
The discrepancy vanishes at the leading small-noise scale but is nonzero
at every fixed \(\theta>0\) and \(T>0\).
The reference generator and the relative entropy of diffusion path laws
are intrinsic. In particular, the difference between controlled and
reference drifts transforms as \(v_y=D\Upsilon\,v_x\), because the common
It\^o correction cancels. This is the drift difference used in the
Girsanov calculation below. A finite-noise geometric skeleton on a curved
configuration manifold requires a further specified connection or
equivalent stochastic convention; the leading small-noise rate in
Section~\ref{sec:minaction} is unaffected by this order-\(\theta\) term.

\subsection{Relation to relative entropy}

Consider a controlled process
\begin{equation}\label{eq:controlled_sde}
\dd\mathbb X_t^u
 =\mathbb B(\mathbb X_t^u)\dd t
 +\mathbb B_0(\mathbb X_t^u)u_t\dd t
 +\boldsymbol{\sigma}(\mathbb X_t^u)\dd W_t^u,
\end{equation}
where \(\mathbb B\) denotes the complete reference It\^o drift.
For constant mobility and a flat reference density,
\(\mathbb B=-\mathbb M\delta\Scal_{\mathrm M}/\delta\mathbb X\);
for the general reversible realization use
\eqref{eq:master_complete_drift}, derived again in
\eqref{eq:reversible_drift}. The residual in \eqref{eq:unified_cost}
therefore always uses the drift of the process being controlled.
In either case,
\(\mathbb B_0\) is a prescribed control operator, and
\(\boldsymbol{\sigma}\boldsymbol{\sigma}^*=2\theta\Mob\). Here \(W^u\) is Brownian under the
controlled law \(\Prob^u\), whereas \(W\) denotes the Brownian motion under
the reference law \(\Prob^0\). Assume the two laws have the same initial distribution. Define
\(v_t:=\mathbb B_0(\mathbb X_t^u)u_t\) as a progressively measurable functional
of the canonical state path in its own completed filtration under both laws.
Assume \(v_t\) lies in the range of \(\boldsymbol{\sigma}(\mathbb X_t^u)\).
Require Novikov's condition for the resulting exponential martingale. The process \(v_t\),
and hence \(\boldsymbol{\sigma}^{\dagger}v_t\), must be defined on the
canonical path space under both laws; evaluating it only on a controlled weak
solution would not by itself define the Radon--Nikodym density under the reference
law. In the
 finite-dimensional realization, or more generally when \(\boldsymbol{\sigma}\) has
 closed range, let \(\boldsymbol{\sigma}^\dagger\) denote the Moore--Penrose inverse on
 that range.  The control coordinate \(u_t\) and the Brownian shift are not
 the same object: set \(\widehat u_t:=\boldsymbol{\sigma}^\dagger v_t\).  If
 \(\mathbb B_0\) has a kernel, different control coordinates can produce the
 same drift increment \(v_t\); the relative entropy depends only on \(v_t\)
 and uses the minimum-norm shift \(\widehat u_t\). Assume also uniqueness in
 law for the controlled martingale problem and
 \(\E^u\int_0^T\|\widehat u_t\|^2\dd t<\infty\). The first assumption
 identifies the tilted reference law with the proposed controlled law; the
 second justifies taking expectation of its log density. Because the drift
 increment is measurable in the state-path filtration, the density is itself
 a state-path functional, as shown in Appendix~\ref{app:girsanov}.
 Girsanov's theorem (see \cite{KaratzasShreve1991}) then yields
\begin{equation}\label{eq:girsanov}
 \KL(\Prob^u\Vert\Prob^0)
  =\frac12
 \E^u\int_0^T
  \mynorm{\boldsymbol{\sigma}^\dagger v_t}^2\dd t.
\end{equation}
Define the controlled-law cost by
\begin{equation}\label{eq:normalized-I-13}
 \mathcal C_T(u):=\frac12\E^u\int_0^T\mynorm{\boldsymbol{\sigma}^\dagger v_t}^2\dd t.
\end{equation}
If a deterministic absolutely continuous skeleton \(x\) satisfies
\(\dot x_t=\mathbb B(x_t)+v_t\), then the corresponding quadratic control energy is exactly the skeleton functional \(\Jcal_T[x]\) after using \(\boldsymbol{\sigma}\boldsymbol{\sigma}^*=2\theta\Mob\). For a genuinely random adapted control, \(\mathcal C_T\) is the expectation of that energy under \(\Prob^u\). It is not legitimate to identify \(v_t\) with the derivative of a sample diffusion path.
\begin{equation}\label{eq:kl_equals_cost}
 \boxed{
 \KL(\Prob^u\Vert\Prob^0)=\mathcal C_T(u).
 }
\end{equation}
Therefore relative entropy is not an additional physical cost in this formulation. It is a probabilistic representation of the same path-deviation cost under the reference stochastic dynamics; the finite-dimensional Radon--Nikodym calculation is given in Appendix~\ref{app:girsanov}.

The equality concerns path-space relative entropy for the specified
controlled dynamics. It does not identify this entropy with the state-space
free energy introduced below: the two functionals have different domains.
If controls use randomness not observable from the state path, projection
from the enlarged probability space gives only the data-processing bound
\begin{equation}\label{eq:root_entropy_projection}
 \KL(\Law(X^u)\Vert\Law(X^0))
 \le \frac12\E^u\int_0^T\|\widehat u_t\|^2\,\dd t.
\end{equation}
Equality requires measurability of the likelihood ratio in the retained
state path. This condition specifies exactly when the control energy is a
representation of path entropy.

\section{Equilibrium, limits, and symmetry breaking}\label{sec:ten-equilibrium}

\subsection{Equilibrium generated by the same principle}\label{sec:equilibrium}

The path-space calculation compares controlled trajectories. Equilibrium
instead concerns probability distributions at a fixed stochastic time.
 The link between them is the chosen reversible generator: it uses the same
 action and mobility, while its divergence correction depends on the
 reference measure. Deriving the forward equation makes that dependence
 explicit.
 Here ``reversible generator'' means self-adjointness in the equilibrium
 \(L^2\)-space, equivalently detailed balance for this overdamped branch.  It
 does not mean that the diffusion coefficient vanishes.  Later,
 \(b_{\mathrm{rev}}=\mathbb L\nabla E\) denotes the conservative part of a
 parity-aware reversible--irreversible decomposition.  These uses are
 consistent: the present overdamped generator has no conservative
 anti-self-adjoint part, while the later generator may have one whose sign is
 reversed by the time-reversal parity involution.

\subsection{Fokker--Planck equation}

Fix a finite-dimensional physical configuration manifold and a positive
reference measure \(\nu\). In a chart write
\(\nu(\dd x)=m_\nu(x)\,\dd x\), where \(m_\nu\) is smooth and positive.
The density \(p_t\) is always taken with respect to \(\nu\); its density
with respect to coordinate Lebesgue measure is
\(\rho_t=m_\nu p_t\). These two densities have different forward equations.
For a vector field \(V\), the reference divergence is
\begin{equation}\label{eq:nu_divergence}
 \operatorname{div}_\nu V
 :=m_\nu^{-1}\partial_i(m_\nu V^i).
\end{equation}
Here and below repeated coordinate indices are summed. For a scalar \(f\),
\(\nabla_j f\) means \(\partial_j f\), whereas
\(\nabla_{\mathbb X}f\) is the field-space metric gradient. The
contravariant mobility \(M^{ij}\) acts on the covector \(\dd f\).

Consider the coordinate It\^o equation
\(\dd X^i=b^i\,\dd t+\sigma^i_\alpha\,\dd W^\alpha\), with
\(a^{ij}=\sum_\alpha\sigma^i_\alpha\sigma^j_\alpha=2\theta M^{ij}\).
It\^o's formula gives
\begin{equation}\label{eq:coordinate_generator}
 Lf=b^i\partial_i f+\theta M^{ij}\partial_i\partial_j f.
\end{equation}
For a smooth compactly supported test function \(f\), two integrations by
parts against \(\dd x\), or the corresponding boundary conditions, give
\begin{align}
 \frac{\dd}{\dd t}\int f p_t m_\nu\,\dd x
 &=\int (Lf)p_t m_\nu\,\dd x \notag\\
 &=\int f\left\{-\partial_i(b^i m_\nu p_t)
       +\theta\partial_i\partial_j(M^{ij}m_\nu p_t)\right\}\dd x.
 \label{eq:weighted_forward_weak}
\end{align}
Consequently the adjoint relative to \(\nu\) is
\begin{equation}\label{eq:weighted_forward}
 \partial_t p_t
 =-\frac{1}{m_\nu}\partial_i(m_\nu b^i p_t)
   +\frac{\theta}{m_\nu}
      \partial_i\partial_j(m_\nu M^{ij}p_t).
\end{equation}
For comparison, retaining only the gradient part of
\eqref{eq:master_complete_drift} gives the uncorrected coordinate drift
\(b^i=-M^{ij}\partial_j\Scal_{\mathrm M}\) and the forward equation
\begin{equation}\label{eq:fp}
 \partial_t p_t
 =\frac{1}{m_\nu}\partial_i
       (m_\nu p_t M^{ij}\partial_j\Scal_{\mathrm M}) \quad+\frac{\theta}{m_\nu}
       \partial_i\partial_j(m_\nu M^{ij}p_t).
\end{equation}
The second term contains one factor \(m_\nu\) inside the two coordinate
derivatives. It cannot be replaced by iterating the vector divergence on
the components of a rank-two tensor. Equation~\eqref{eq:weighted_forward}
is the density form of the usual forward equation \cite{Risken1989}.

Define in this chart
\begin{equation}\label{eq:reversible_drift}
 \begin{aligned}
 b_{\mathrm{rev}}^i
 &=-M^{ij}\partial_j\Scal_{\mathrm M}+\theta\beta_\nu^i,\\
 \beta_\nu^i
 &:=\frac{1}{m_\nu}\partial_j(m_\nu M^{ij})
   =\partial_jM^{ij}+M^{ij}\partial_j\log m_\nu .
 \end{aligned}
\end{equation}
An It\^o drift transforms with a second-derivative correction under changes
of coordinates, so \(\beta_\nu^i\) alone is not asserted to be a vector.
The invariant object is the divergence-form generator
\begin{equation}\label{eq:intrinsic_reversible_generator}
 L_{\mathrm{rev}}f
 =\frac{\theta e^{\Scal_{\mathrm M}/\theta}}{m_\nu}
   \partial_i\!\left(
      m_\nu e^{-\Scal_{\mathrm M}/\theta}
      M^{ij}\partial_j f\right).
\end{equation}
Expanding the derivative, and using \(M^{ij}=M^{ji}\), recovers
\eqref{eq:coordinate_generator} with the drift in
\eqref{eq:reversible_drift}. This also specifies the equation on overlapping
charts.

For clarity, the cancellation in the forward equation is
\begin{align}
 \partial_j(m_\nu M^{ij}p_t)
 &=p_t\partial_j(m_\nu M^{ij})
       +m_\nu M^{ij}\partial_jp_t,\notag\\
 -m_\nu b_{\mathrm{rev}}^i p_t
       +\theta\partial_j(m_\nu M^{ij}p_t)
 &=m_\nu M^{ij}
       (p_t\partial_j\Scal_{\mathrm M}+\theta\partial_jp_t).
 \label{eq:fp_reversible_expansion}
\end{align}
Applying \(m_\nu^{-1}\partial_i\) now yields
\begin{equation}\label{eq:fp_reversible}
 \partial_t p_t
 =\operatorname{div}_\nu\!\left[
 p_t\Mob\nabla_{\mathbb X}\Scal_{\mathrm M}
 +\theta\Mob\nabla_{\mathbb X}p_t\right].
\end{equation}
No constancy assumption on the mobility is needed for this identity.
If the uncorrected coordinate drift is retained, this flux has the same
generator only when \(\beta_\nu=0\) in the specified chart. A sufficient
case is constant mobility and constant \(m_\nu\) in affine coordinates.
In that case,
\begin{equation}\label{eq:fp_const}
 \partial_t p_t
 =\operatorname{div}_\nu\!\left[
   \Mob(p_t\nabla_{\mathbb X}\Scal_{\mathrm M}
                  +\theta\nabla_{\mathbb X}p_t)\right].
\end{equation}

Define the free energy relative to a fixed positive, sigma-finite reference
measure \(\nu\). The units of this reference are fixed so that its densities
have a dimensionless logarithm. This does not require \(\nu\) to have finite
mass: Lebesgue measure on a noncompact configuration space cannot be
normalized by division by its total mass. Replacing \(\nu\) by a
nonconstant weighted measure changes the model unless the action is
changed by the compensating logarithmic term. For comparison of different
microscopic candidates, Section~\ref{sec:selection} imposes a common
normalization separately. If gauge symmetries are present, \(\nu\) must be
a positive measure on a well-defined quotient or on a specified
gauge-fixed domain with a nonnegative Jacobian. A formal signed
Faddeev--Popov determinant does not define a probability reference
measure. These choices do not themselves imply \(0<Z<\infty\).
For normalized densities \(p,q\) with \(p\ll q\), we use
\begin{equation}\label{eq:normalized-I-14}
 \KL(p\Vert q):=\int_{\mathfrak X}p(\mathbb X)\log\frac{p(\mathbb X)}{q(\mathbb X)}\,\nu(\dd\mathbb X).
\end{equation}
\begin{equation}\label{eq:free_energy}
 \Fcal[p]
 =\int_{\mathfrak X}
  p(\mathbb X)\Scal_{\mathrm M}(\mathbb X)\,\nu(\dd\mathbb X)
  +\theta\int_{\mathfrak X}p\log p\,\nu(\dd\mathbb X).
\end{equation}
In this formulation, \(\Fcal\) is not a second cost added to \(\Jcal_T\). It is the Lyapunov functional induced by the same master action and the entropy of the probability state.
As a sum of two ordinary integrals, \eqref{eq:free_energy} is defined here
on densities satisfying
\(\int p|\Scal_{\mathrm M}|\,d\nu+
\int p|\log p|\,d\nu<\infty\).
If \(0<Z<\infty\), its relative extension is
\(\Fcal_{\rm rel}[p]=-\theta\log Z+\theta\KL(p\Vert p_*)\).
This agrees with the separate-integral definition on that domain but also
applies when the individual terms cannot be separated.  In particular,
finite relative entropy alone does not justify subtracting two infinite
energy or entropy terms.

\subsection{Dissipation identity}

\begin{theorem}[Free-energy dissipation]
Suppose that \(\mathfrak X\) is connected and the symmetric mobility is
positive definite. Let the density solve \eqref{eq:fp_reversible};
this includes the uncorrected equation when \(\beta_\nu=0\).
Assume that \(p_t\) is smooth, strictly positive, normalized, and has
finite free energy and finite displayed dissipation. Assume also that
differentiation under the integrals and the integration by parts used below
are valid, with zero boundary flux and vanishing boundary pairings.
These conditions hold, for example, for smooth positive solutions on a
compact manifold without boundary, or with suitable decay and domination
on a noncompact realization. Then
\begin{equation}\label{eq:dissipation}
 \frac{\dd}{\dd t}\Fcal[p_t]
 =-\int_{\mathfrak X}
 p_t
 \left\langle
  \nabla_{\mathbb X}\left(\Scal_{\mathrm M}+\theta\log p_t\right),
  \Mob\nabla_{\mathbb X}\left(\Scal_{\mathrm M}+\theta\log p_t\right)\right\rangle
  \nu(\dd\mathbb X)
 \le0.
\end{equation}
Equality holds if and only if
\begin{equation}\label{eq:normalized-I-15}
 \nabla_{\mathbb X}
 \left(\Scal_{\mathrm M}+\theta\log p_t\right)=0
\end{equation}
where \(p_t>0\).
\end{theorem}

\begin{proof}
Differentiate \eqref{eq:free_energy} and use conservation of total probability.
The term \(\theta\int p_t\,\nu(\dd\mathbb X)\) contributes zero through
the constant part of the first variation because
\(\int\partial_t p_t\,\nu(\dd\mathbb X)=0\).  More explicitly, since
\begin{equation}\label{eq:normalized-I-16}
 \frac{\delta\Fcal}{\delta p}
 =\Scal_{\mathrm M}+\theta(1+\log p),
\end{equation}
we obtain
\begin{equation}\label{eq:normalized-I-17}
 \frac{\dd}{\dd t}\Fcal[p_t]
 =\int
  \left(\Scal_{\mathrm M}+\theta\log p_t\right)\partial_t p_t\,\nu(\dd\mathbb X).
\end{equation}
Set \(H_t=\Scal_{\mathrm M}+\theta\log p_t\). Equation
\eqref{eq:fp_reversible} is \(\partial_t p_t
 =\operatorname{div}_{\nu}(p_t\Mob\nabla_{\mathbb X}H_t)\).
The assumed boundary or decay condition gives the integration-by-parts
identity \(\int f\,\operatorname{div}_{\nu}V\,\nu(\dd\mathbb X)
=-\int\langle\nabla_{\mathbb X}f,V\rangle\,\nu(\dd\mathbb X)\).
 Applying it with \(f=H_t\) and \(V=p_t\Mob\nabla_{\mathbb X}H_t\) gives
\begin{equation}\label{eq:normalized-I-18}
 \frac{\dd}{\dd t}\Fcal[p_t]
 =-\int
  \left\langle\nabla_{\mathbb X}(\Scal_{\mathrm M}+\theta\log p_t),\Mob\nabla_{\mathbb X}(\Scal_{\mathrm M}+\theta\log p_t)\right\rangle p_t\,\nu(\dd\mathbb X).
\end{equation}
Positive definiteness of \(\Mob\) proves the inequality. Equality is equivalent to vanishing of the quadratic form almost everywhere, which gives the stated condition.
\end{proof}

\subsection{Equilibrium measure}

For constant mobility satisfying the compatibility condition in the
preceding theorem, or for the state-dependent It\^o equation with the
reversible divergence correction \eqref{eq:reversible_drift}, the equilibrium density satisfies
\begin{equation}\label{eq:gibbs}
 \boxed{
 p_*(\mathbb X)
 =Z^{-1}\exp\left[-\frac{\Scal_{\mathrm M}(\mathbb X)}{\theta}\right],
 }
\end{equation}
provided the displayed integrals are well defined (or are interpreted through a common lower-semicontinuous extension), and
\begin{equation}\label{eq:normalized-I-19}
 Z=\int_{\mathfrak X}
  \exp\left[-\frac{\Scal_{\mathrm M}(\mathbb X)}{\theta}\right]\nu(\dd\mathbb X)<\infty.
\end{equation}
In addition, when \(\Fcal[p_*]\) is treated as a finite ordinary number, \(\Scal_{\mathrm M}p_*\) and \(p_*\log p_*\) are required to be integrable.
Moreover,
\begin{equation}\label{eq:free_energy_kl}
 \boxed{
 \Fcal[p]-\Fcal[p_*]
 =\theta\KL(p\Vert p_*).
 }
\end{equation}
Equation \eqref{eq:free_energy_kl} shows why entropy and action combine naturally at equilibrium, while the path cost remains a single object. Once the reference measure, action, fluctuation scale, and reversible
generator have all been fixed, this identity determines the equilibrium
density. The action alone does not determine the reference measure. The algebraic Gibbs identity is recorded in Appendix~\ref{app:gibbs}.

\begin{theorem}[Equilibrium as the unique zero-dissipation state]
Assume \(\mathfrak X\) is connected, \(0<Z<\infty\), the integrability
conditions stated above hold, and the positive definite mobility and
reversible dynamics satisfy the hypotheses of the preceding theorem.  Assume also that the
admissible probability densities are normalized, absolutely continuous with
respect to the reference volume, and have finite relative entropy with
respect to \(p_*\). Then \(p_*\) is the unique minimizer of \(\Fcal\) up to
equality almost everywhere, and \(p_t=p_*\) is the unique zero-dissipation
equilibrium among smooth positive admissible densities for which the
dissipation identity applies. This assertion does not by itself exclude
singular invariant measures or imply convergence to equilibrium.
\end{theorem}

\begin{proof}
Let \(r=p/p_*\), defined almost everywhere with respect to
\(\pi_*(\dd x)=p_*(x)\nu(\dd x)\). Both densities are normalized, so
\(\int r\,\dd\pi_*=1\). The scalar function
\(\varphi(r)=r\log r-r+1\), extended by \(\varphi(0)=1\), is nonnegative
and vanishes only at \(r=1\). Consequently,
\begin{equation}\label{eq:gibbs_minimizer_strictness}
 \KL(p\Vert p_*)
 =\int\varphi(r)\,\dd\pi_*\ge0.
\end{equation}
Together with \eqref{eq:free_energy_kl}, this proves the minimum and its
uniqueness. For a smooth positive zero-dissipation density, positive
definiteness of the mobility makes
\(\nabla_{\mathbb X}(\Scal_{\mathrm M}+\theta\log p)=0\).
Connectedness makes this scalar function a constant, say \(c\), and hence
\(p=e^{c/\theta}e^{-\Scal_{\mathrm M}/\theta}\).
Normalization gives \(e^{c/\theta}=Z^{-1}\), so \(p=p_*\).
Conversely this density makes the flux vanish and therefore is stationary
and has zero dissipation under the stated boundary conditions.
\end{proof}

\subsection{A stochastic meaning of minimum action}\label{sec:minaction}

The phrase ``minimum action'' requires care. The stochastic formulation does not identify every physical realization with a pointwise minimizer of the classical Euclidean action. The mathematically precise statement is that the stochastic path measure is centered on the master drift and the relative cost of a controlled path is the squared Cameron--Martin displacement from that drift. With a prescribed initial condition and no terminal constraint, the deterministic master trajectory is the unique zero-cost path among range-constrained admissible skeletons whenever the drift equation is unique. If endpoints or other path constraints are imposed, the minimizer generally has positive cost and must solve a separate constrained variational problem.

Recall that \(\mathbb B\) denotes the complete drift, including the reference
correction in a reversible realization. Define its gradient part by
\begin{equation}\label{eq:gradient_part_drift}
 \mathbb B_{\mathrm{grad}}(\mathbb X)
 =-\mathbb M(\mathbb X)
       \frac{\delta\Scal_{\mathrm M}}{\delta\mathbb X}.
\end{equation}
For an absolutely continuous skeleton \(x\) and positive definite tangent
mobility, the cost is
\begin{equation}\label{eq:complete_skeleton_cost}
 \Jcal_T[x]
 =\frac{1}{4\theta}
 \int_0^T
 \mynorm{\dot{x}_t-\mathbb B(x_t)}_{\Mob(x_t)^{-1}}^2\dd t.
\end{equation}
Its zero set consists of solutions of \(\dot x=\mathbb B(x)\).
This is a statement about paths with a fixed initial value. It does not say
that every configuration visited by such a path is a stationary point of
the Euclidean action.

The distinction matters even on a compact state space. On the circle, take
\(\Scal_{\mathrm M}=0\), \(m_\nu=1\), and \(M(x)=2+\sin x\).
Then \(\mathbb B_{\mathrm{grad}}=0\), whereas the reversible drift is
\(\mathbb B(x)=\theta\cos x\). For the constant path \(x_t=0\),
\begin{equation}\label{eq:variable_mobility_cost_example}
 \Jcal_T[x]
 =\frac{1}{4\theta}\int_0^T
         \frac{\theta^2}{2}\,\dd t
 =\frac{\theta T}{8}.
\end{equation}
The cost would be zero for the different diffusion obtained by discarding
the reference correction. The positive value therefore records a difference
between two reference dynamics, rather than a failure of the Gibbs identity.

For a finite-dimensional approximation with orthonormal affine coordinates
\(x\in\R^n\), suppose that \(\Mob(x)\) is uniformly positive definite on the
region under consideration. The degenerate case requires the
corresponding range constraint and a separate large-deviation theorem.
To state the small-noise limit, write
\(b_\theta=b_0+\theta\beta_\nu\), with
\(b_0=\mathbb B_{\mathrm{grad}}\), and let
\(\Jcal_T^\theta\) emphasize the noise-scale dependence of the cost.
Under the regularity and exponential-tightness assumptions of the
Freidlin--Wentzell principle, the limiting rate functional is
\begin{equation}\label{eq:small_noise_rate}
 I_T[x]
 =\frac14\int_0^T
 \left\langle
  \dot x-b_0(x),\Mob(x)^{-1}(\dot x-b_0(x))
 \right\rangle\dd t.
\end{equation}
For a path on which all the following integrals are finite, direct expansion
of the square gives
\begin{equation}\label{eq:small_noise_cost_expansion}
 \begin{aligned}
 \theta\Jcal_T^\theta[x]
 ={}& I_T[x]
 -\frac{\theta}{2}\int_0^T
    \langle\dot x-b_0(x),\Mob(x)^{-1}\beta_\nu(x)\rangle\,\dd t\\
 &+\frac{\theta^2}{4}\int_0^T
       \langle\beta_\nu(x),\Mob(x)^{-1}\beta_\nu(x)\rangle\,\dd t .
 \end{aligned}
\end{equation}
In particular, a vanishing reference correction gives the exact identity
\(I_T=\theta\Jcal_T^\theta\). For an individual path the two correction
integrals can also cancel even when \(\beta_\nu\ne0\); no converse is
asserted on that basis. In the general reversible case
\(\theta\Jcal_T^\theta[x]\to I_T[x]\) on this fixed-path domain. This
algebraic convergence alone does not prove a path-space large-deviation
principle; tightness, coefficient control, and the initial-law hypotheses
are also required. Under those hypotheses, probabilities have the
logarithmic asymptotics
\(\mathbb P(X^\theta\approx x)\asymp\exp[-I_T[x]/\theta]\)
\cite{FreidlinWentzell2012}. Here the notation concerns sufficiently small
path neighborhoods at logarithmic scale, not a pointwise density.
The infinite-dimensional extension requires the appropriate
Cameron--Martin geometry and its own compactness estimates.

\subsection{Macroscopic and microscopic limits of the same system}\label{sec:limits}

The preceding rate functional concerns rare paths as the noise amplitude
vanishes. Two other limits clarify how the same stochastic description can
produce deterministic collective motion and local Gaussian fluctuations.
They use different rescalings and should therefore be stated separately.

\subsection{Macroscopic deterministic limit}

The following equations are admissible reduced models of the master system,
not automatic consequences of an abstract projection. To make the required
relationship explicit, choose finite-dimensional embeddings
\(\iota_N:\mathfrak X_N\to\mathfrak X\) and projections
\(\Pi_N:T\mathfrak X\to T\mathfrak X_N\) with
\(\Pi_N\iota_{N*}=\operatorname{Id}\) on the retained modes. After a common
nondimensionalization, assume
\begin{equation}\label{eq:reduction_maps}
 \Phi_N=\Scal_{\mathrm M}\circ\iota_N,
 \qquad
 M_Q^N(q):=\Pi_N\Mob(\iota_Nq)\Pi_N^*,
 \qquad
 \boldsymbol{\sigma}_{Q,N}\boldsymbol{\sigma}_{Q,N}^*
 =\frac{2\theta}{N}M_Q^N.
\end{equation}
The adjoint \(\Pi_N^*\) is the metric adjoint, with cotangent inputs identified
through the previously specified Riesz maps. The last relation is the collective-averaging
scaling hypothesis; it does not follow from projection alone.  We assume that
the state-dependent matrices \(M_Q^N\) converge locally uniformly to a
limiting mobility \(M_Q\) on the common coordinate domain. In the convergence
argument below, all collective coordinates are identified with one fixed
finite-dimensional domain in \(\R^d\), independently of \(N\). This assumption
concerns the retained collective variables; the dimension of the underlying
microscopic regulator may still increase with \(N\). For the tangent
limit below, an analogous
choice is \(Q=\Pi_Q\mathbb X\),
\(b=\Pi_Q\mathbb B\), and
\(\boldsymbol{\sigma}_Q=\Pi_Q\boldsymbol{\sigma}\) on the retained
subspace. If no maps satisfying these conditions are supplied by a concrete
realization, the displayed reduced equations remain specified SDE examples
rather than consequences of the master action.
Even the restriction of the action and compression of the mobility do not,
on their own, identify the reduced drift. An exact projection must also
satisfy, on the retained branch,
\begin{equation}\label{eq:projected_drift_compatibility}
 \Pi_N\mathbb B(\iota_Nq)
 =-M_Q^N(q)\nabla_Q\Phi_N(q)+r_N^{\mathrm{proj}}(q),
\end{equation}
where the defect is zero for an exact closure and must vanish in the
declared scaling for an asymptotic closure. Reference-drift corrections
and the influence of discarded variables are included in this defect
unless retained explicitly.

For example, take \(\iota(q)=(q,0)\), \(\Pi(x_1,x_2)=x_1\),
\(\Scal(x_1,x_2)=(x_2+1)^2/2\), and
\begin{equation}\label{eq:projected_drift_counterexample}
 M=\begin{pmatrix}1&\zeta\\ \zeta&1\end{pmatrix},
 \qquad |\zeta|<1,\qquad
 \Phi(q)=\tfrac12,\quad M_Q=1 .
\end{equation}
The restricted-action drift is zero, whereas the projected master drift
on \(\iota(q)\) is \(-\Pi M\nabla\Scal=-\zeta\).
The off-diagonal mobility transmits a force from the discarded direction.
Thus the reduced SDE below includes a closure assumption, not just a
change of notation. Its convergence proof applies when that assumption
holds, or when a vanishing projection defect is added to the drift
residual controlled in \eqref{eq:macro_gronwall}.

Introduce a collective variable \(Q^N\) and consider
\begin{equation}\label{eq:macro}
 \dd Q_t^N
 =-M_Q^N(Q_t^N)\nabla_Q\Phi_N(Q_t^N)\dd t
 +\sqrt{\frac{2\theta}{N}M_Q^N(Q_t^N)}\dd B_t.
\end{equation}
Assume that every \(M_Q^N\) and its limit \(M_Q\) are symmetric nonnegative,
so that the displayed square roots are their positive matrix square roots.
Fix \(T<\infty\). Assume that the paths \(Q^N\) and the solution \(Q\) of the
limiting equation remain in one common compact set \(K\) on \([0,T]\), that
\(Q_0^N\to Q_0\) in probability, and that the mobilities, their square roots,
and \(\nabla\Phi_N\) converge locally uniformly on the common coordinate
domain. Assume that the limiting equation is locally well posed with a
unique solution. The uniform trace and Lipschitz bounds used below are
also imposed on \(K\). If compact containment is available only after
localization, the following estimates first apply to stopped processes;
removing the stopping times requires exit probabilities tending to zero
uniformly in \(N\). Then the martingale part obeys
\begin{equation}\label{eq:normalized-I-20}
 \sup_{0\le t\le T}
 \left\Vert\sqrt{\frac{2\theta}{N}}
 \int_0^tM_Q^N(Q_s^N)^{1/2}\,\dd B_s\right\Vert
 \longrightarrow0
\end{equation}
in probability, and every weakly convergent subsequence satisfies
\begin{equation}\label{eq:macro_limit}
 \dot Q_t=-M_Q(Q_t)\nabla_Q\Phi(Q_t),
 \qquad Q(0)=Q_0.
\end{equation}
Indeed, in integral form
\begin{equation}\label{eq:macro_mild}
 \begin{aligned}
 Q_t^N&=Q_0^N-\int_0^tM_Q^N(Q_s^N)
             \nabla_Q\Phi_N(Q_s^N)\,\dd s+Z_t^N,\\
 Z_t^N&:=\sqrt{\frac{2\theta}{N}}
            \int_0^tM_Q^N(Q_s^N)^{1/2}\,\dd B_s.
 \end{aligned}
\end{equation}
If \(\sup_N\operatorname{tr}M_Q^N\le C\) on the common compact region, the Burkholder--Davis--Gundy inequality gives
\begin{equation}\label{eq:macro_bdg}
 \E\sup_{t\le T}\|Z_t^N\|^2
 \le \frac{8\theta}{N}\E\int_0^T\operatorname{tr}M_Q^N(Q_s^N)\,\dd s
 \le \frac{8\theta C T}{N}.
\end{equation}
Hence \(Z^N\to0\) in probability in the uniform topology. Local uniform convergence of the drifts and uniqueness of the limiting ordinary differential equation then imply, by the usual Gronwall estimate applied to \eqref{eq:macro_mild}, convergence of every tight subsequence to \eqref{eq:macro_limit}.
For completeness, let
\(b_N(q)=-M_Q^N(q)\nabla_Q\Phi_N(q)\) and
\(b(q)=-M_Q(q)\nabla_Q\Phi(q)\).  On the common compact region assume
\(\sup_N\operatorname{Lip}(b_N)\le L\) and
\(r_N:=\sup_q\|b_N(q)-b(q)\|\to0\).  If \(Q\) solves
\eqref{eq:macro_limit}, subtraction of the two mild equations gives
\begin{equation}\label{eq:macro_gronwall}
 \sup_{s\le t}\|Q_s^N-Q_s\|
 \le \|Q_0^N-Q_0\|+\sup_{s\le t}\|Z_s^N\|+r_Nt
 +L\int_0^t\sup_{u\le s}\|Q_u^N-Q_u\|\,\dd s .
\end{equation}
Gronwall's lemma consequently yields
\begin{equation}\label{eq:macro_convergence}
\sup_{t\le T}\|Q_t^N-Q_t\|
\le e^{LT}\left(\|Q_0^N-Q_0\|+\sup_{t\le T}\|Z_t^N\|+r_NT\right)
\longrightarrow0
\end{equation}
in probability.  These explicit Lipschitz and drift-convergence hypotheses
are one sufficient set of conditions behind the subsequence statement.
Thus collective averaging removes the stochastic forcing. The limiting
trajectory is deterministic when \(Q_0\) is deterministic; for random
\(Q_0\), it is the deterministic ODE flow applied to that random initial
state, and remains random only through its initial condition.

\begin{proposition}[Conditional macroscopic equilibrium convergence]
\label{prop:macro-equilibrium-convergence}
Fix \(\theta>0\) and the undriven reversible branch
\eqref{eq:fp_reversible}.  Assume the connectedness, positive-definite
mobility, boundary, and integrability hypotheses of
\eqref{eq:dissipation}, and write
\(\pi_\theta(\dd x)=p_*(x)\nu(\dd x)\), with \(p_*\) given by
\eqref{eq:gibbs}.  For densities relative to \(\nu\), define
\begin{equation}
\label{eq:macro-relative-dissipation}
 \begin{aligned}
 \mathcal F_\theta(p)&:=\theta\KL(p\Vert p_*),\\
 \mathcal D_\theta(p)&:=\theta^2\int p\,
 \left\langle\nabla\log(p/p_*),
 \Mob\nabla\log(p/p_*)\right\rangle\,\dd\nu .
 \end{aligned}
\end{equation}
Assume that the Fokker--Planck semigroup is continuous on the closure
\(K\) of the forward density orbit in a declared metrizable topology,
that \(K\) is compact and consists of smooth positive admissible densities,
and that \(\mathcal F_\theta\) and \(\mathcal D_\theta\) are continuous
on \(K\).  Require the integrated free-energy identity to hold for every
orbit starting in \(K\).  Compact free-energy sublevels are one sufficient
source of precompactness, but do not replace these continuity and
admissibility requirements.  Then
\begin{equation}
\label{eq:macro-equilibrium-convergence}
 p_t\longrightarrow p_*
 \quad\text{in the declared topology as }t\to\infty.
\end{equation}
In particular, this implies weak convergence of probability measures if
the topology dominates weak convergence.
Separately, suppose that the dissipation identity holds along the orbit
and that a logarithmic Sobolev estimate is available with the convention
\(\mathcal F_\theta(p)\le C_\mathrm{LS}\mathcal D_\theta(p)\), where
\(0<C_\mathrm{LS}<\infty\).  This quantitative conclusion does not require
the compact-orbit argument:
\begin{equation}
\label{eq:macro-equilibrium-exponential}
 \mathcal F_\theta(p_t)\le
 e^{-t/C_\mathrm{LS}}\mathcal F_\theta(p_0).
\end{equation}
Without these compactness, uniqueness, and coercive-dissipation hypotheses,
Gibbs invariance or minimum cost alone does not imply attraction. The
conclusion is therefore a conditional statement about convergence of the law,
not a claim that every microscopic coordinate becomes static.
\end{proposition}

\begin{proof}
Equations~\eqref{eq:dissipation} and \eqref{eq:free_energy_kl} give
\(\dot{\mathcal F}_\theta=-\mathcal D_\theta\le0\).  The nonnegative
free energy therefore has a limit \(L\).  Compactness of \(K\) gives
an omega-limit point \(q\): along some \(t_n\to\infty\),
\(p_{t_n}\to q\).  Continuity gives \(\mathcal F_\theta(q)=L\).
For any fixed \(s\ge0\), semigroup continuity gives
\(p_{t_n+s}\to P_s^*q\), and hence
\(\mathcal F_\theta(P_s^*q)=L\).  Apply the integrated identity to this
limiting orbit:
\[
 0=\mathcal F_\theta(q)-\mathcal F_\theta(P_s^*q)
   =\int_0^s\mathcal D_\theta(P_r^*q)\,\dd r .
\]
Continuity and nonnegativity of the integrand imply
\(\mathcal D_\theta(q)=0\).  Positive definiteness and strict positivity
of \(q\) give \(\nabla\log(q/p_*)=0\); connectedness and normalization
give \(q=p_*\).  Thus every omega-limit point is \(p_*\).
If the orbit did not converge, a sequence staying outside a neighborhood
of \(p_*\) would have a different limit point by compactness, a
contradiction.  This proves \eqref{eq:macro-equilibrium-convergence}.
For the quantitative assertion, the stated logarithmic Sobolev bound
gives \(\dot{\mathcal F}_\theta\le-\mathcal F_\theta/C_\mathrm{LS}\).
Multiplying by \(e^{t/C_\mathrm{LS}}\) and integrating proves
\eqref{eq:macro-equilibrium-exponential}.
\end{proof}

Here \(\mathcal D_\theta\) is relative-free-energy dissipation for the
specified undriven reversible branch.  Its identification with physical
entropy production requires reservoir calibration; it is not the stationary
path entropy rate of an arbitrary driven diffusion.  On a degenerate
energy-conserving branch, connectedness, zero-set uniqueness, and
coercivity must instead be established on the chosen invariant energy leaf.
Neither statement implies global attraction across disconnected components.

\begin{remark}[An explicit nonempty class of convergence hypotheses]
\label{rem:macro-ou-convergence}
In a regulated affine chart, take \(\nu=\dd x\),
\(\Scal_{\mathrm M}(x)=k|x|^2/2\), and \(\Mob=\mathfrak m I\), with
\(k,\mathfrak m>0\).  The process and its invariant covariance are
\begin{equation}
\label{eq:macro-ou-model}
 \dd X_t=-\gamma X_t\,\dd t+
       \sqrt{2\theta\mathfrak m}\,\dd W_t,
 \qquad \gamma=\mathfrak m k,
 \qquad C_*=(\theta/k)I .
\end{equation}
The Gaussian logarithmic Sobolev inequality \cite{Gross1975} gives
\begin{equation}
\label{eq:macro-ou-lsi}
 \KL(p\Vert p_*)\le\frac{\theta}{2k}
        \int p\,|\nabla\log(p/p_*)|^2\,\dd x, \mathcal F_\theta(p)\le
        \frac{1}{2\gamma}\mathcal D_\theta(p).
\end{equation}
For an initial Gaussian with mean \(a\) and covariance \(C_*\), the
mean is \(e^{-\gamma t}a\), the covariance remains \(C_*\), and direct
integration yields
\begin{equation}
\label{eq:macro-ou-exact-decay}
 \mathcal F_\theta(p_t)=\frac{k|a|^2}{2}e^{-2\gamma t}, \qquad \mathcal D_\theta(p_t)=\mathfrak m k^2|a|^2e^{-2\gamma t}
                   =2\gamma\mathcal F_\theta(p_t).
\end{equation}
Thus the rate in \eqref{eq:macro-equilibrium-exponential} is attained with
\(C_\mathrm{LS}=1/(2\gamma)\).  Pinsker's inequality also gives
\(\|p_t-p_*\|_{L^1(\nu)}
 \le\sqrt{2\mathcal F_\theta(p_0)/\theta}\,e^{-\gamma t}\).
This is a finite-regulator realization of probabilistic attraction, not a
derivation of a Lorentzian particle mass or of gravitational collapse.
\end{remark}

\subsection{Microscopic tangent limit}

The opposite statement must be formulated carefully. It is not correct to say without qualification that the physical drift ``becomes zero'' microscopically. The correct statement concerns the rescaled tangent process. Let
\begin{equation}\label{eq:normalized-I-21}
 Y_t^h=\frac{Q_{ht}-Q_0}{\sqrt h}.
\end{equation}
Suppose \(Q_0\) is deterministic and
\begin{equation}\label{eq:normalized-I-22}
 \dd Q_t=b(Q_t)\dd t+\boldsymbol{\sigma}_Q(Q_t)\dd W_t
\end{equation}
and \(b,\boldsymbol{\sigma}_Q\) are locally bounded and continuous at \(Q_0\). Then
\begin{equation}\label{eq:normalized-I-23}
 Y_t^h
 =\sqrt h\int_0^t b(Q_{hs})\dd s
 +\frac{1}{\sqrt h}\int_0^{ht}\boldsymbol{\sigma}_Q(Q_s)\dd W_s.
\end{equation}
If \(\sup_{s\le hT}\|b(Q_s)\|\le C_b\) on the localization event, then
\begin{equation}\label{eq:normalized-I-24}
\sup_{t\le T}\left\|\sqrt h\int_0^t b(Q_{hs})\,\dd s\right\|
\le C_bT\sqrt h\longrightarrow0.
\end{equation}
Thus the drift term vanishes in probability.  The second term has
quadratic variation
\begin{equation}\label{eq:normalized-I-25}
 \left\langle\frac{1}{\sqrt h}\int_0^{h\,\cdot}\boldsymbol{\sigma}_Q(Q_s)\,\dd W_s\right\rangle_t
 =\frac1h\int_0^{ht}\boldsymbol{\sigma}_Q(Q_s)\boldsymbol{\sigma}_Q(Q_s)^*\,\dd s
 \longrightarrow t\,\boldsymbol{\sigma}_Q(Q_0)\boldsymbol{\sigma}_Q(Q_0)^*
\end{equation}
and its jumps vanish because the martingale is continuous.  Since
continuity of \(Q\) at the deterministic initial point gives
\(\sup_{s\le hT}\|Q_s-Q_0\|\to0\) in probability, the displayed
quadratic-variation convergence holds in probability.  The martingale
functional central-limit theorem therefore gives the Gaussian limit
\begin{equation}\label{eq:normalized-I-26}
 \boldsymbol{\sigma}_Q(Q_0)W_t.
\end{equation}
Hence
\begin{equation}\label{eq:tangent_limit}
 Y^h\Rightarrow \boldsymbol{\sigma}_Q(Q_0)W
 \qquad(h\downarrow0).
\end{equation}
The drift disappears only after the microscopic tangent rescaling. This distinction is essential for mathematical correctness.

\subsection{Time reversal is a property of path laws, not of one coefficient}
\label{subsec:time-reversal-unification}

The preceding limits separate a deterministic collective trajectory from a
Gaussian tangent fluctuation.  They do not, by themselves, classify either
limit as reversible or irreversible.  Four notions must be kept distinct:
\begin{enumerate}[label=(\roman*)]
\item a complete ordinary differential equation may be solved both forward
and backward, so its flow maps are invertible;
\item a deterministic equation is physically time-reversal covariant only
after a parity involution on its variables has been specified;
\item a stationary stochastic process is statistically reversible when its
entire path law is invariant under the corresponding reversal;
\item thermodynamic irreversibility is quantified by a positive
forward-versus-reversed path-space relative entropy, or equivalently by an
irreversible probability current under the hypotheses below.
\end{enumerate}
These distinctions and their path-space formulations follow the standard
stochastic-thermodynamic treatment of diffusion reversal and odd-parity
variables \cite{ChetriteGawedzki2008,SpinneyFord2012,Seifert2012}.
The first statement is a property of uniqueness for an ODE.  It is not the
same as the second statement.  In particular, an invertible gradient-flow map
can still select a preferred time direction through a strict Lyapunov
function.

Let \(\Theta\) be a smooth involution of the finite-regulator state space.
Positions and scalar amplitudes are normally even, while momenta and magnetic
variables may be odd.  For a path \(\omega\in C([0,T];\mathcal X)\), define
\begin{equation}
 \label{eq:path-time-reversal}
 (\mathcal T_T\omega)(t):=\Theta\omega(T-t),
 \qquad 0\leq t\leq T.
\end{equation}
If \(\mathbb P_{\pi}^{[0,T]}\) is the stationary path law with invariant
density \(\pi\), its finite-time arrow is measured by
\begin{equation}
 \label{eq:path-arrow-relative-entropy}
 \mathscr A_T(\pi)
 :=D_{\mathrm{KL}}\!\left(
 \mathbb P_{\pi}^{[0,T]}
 \,\middle\|\,
 \mathbb P_{\pi}^{[0,T]}\circ\mathcal T_T^{-1}
 \right)\geq0 .
\end{equation}
This definition has an operational meaning: it is the information available
for distinguishing a stationary movie from the same movie run backward with
all odd variables parity reversed.  Statistical reversibility is exactly
\(\mathscr A_T(\pi)=0\) for every \(T>0\).

\begin{proposition}[Coefficient limits do not determine time reversal]
\label{prop:scale-time-reversal}
Let
\begin{equation}
 \label{eq:generic-scale-diffusion}
 \mathrm dX_t^\varepsilon
 =b_\varepsilon(X_t^\varepsilon)\,\mathrm dt
 +\sqrt{2D_\varepsilon(X_t^\varepsilon)}\,\mathrm dW_t
\end{equation}
be a smooth, conservative diffusion on a torus, or on \(\mathbb R^d\)
with the decay and generator-domain conditions needed for the integrations
by parts below.  Assume that the stationary forward and reversed martingale
problems are unique in law, their Girsanov density is a true martingale,
and the expected drift-change quadratic energy is finite on each finite
interval.  These conditions hold for smooth uniformly elliptic coefficients
on a torus.  A reflected-domain version additionally requires compatible
forward and reversed boundary realizations; zero probability flux alone
does not specify them.  Suppose first that all variables are even,
\(D_\varepsilon=D_\varepsilon^\mathsf T\succ0\), and
\(\pi_\varepsilon>0\) is a smooth invariant density.  Define
\begin{equation}
 \label{eq:generic-stationary-current}
 J_{\varepsilon,i}[\rho]
 :=b_{\varepsilon,i}\rho
   -\partial_j(D_{\varepsilon,ij}\rho).
\end{equation}
Then the drift of the stationary reversed process is
\begin{equation}
 \label{eq:stationary-reversed-drift}
 b_{\varepsilon,i}^{R}
 =-b_{\varepsilon,i}
 +2\pi_\varepsilon^{-1}
   \partial_j(D_{\varepsilon,ij}\pi_\varepsilon),
 \qquad
 b_\varepsilon-b_\varepsilon^R
 =\frac{2J_\varepsilon[\pi_\varepsilon]}{\pi_\varepsilon}.
\end{equation}
Consequently, the following conditions are equivalent:
\begin{equation}
 \label{eq:detailed-balance-equivalences}
 \mathbb P_{\pi_\varepsilon}^{[0,T]}
 =\mathbb P_{\pi_\varepsilon}^{[0,T]}
   \circ\mathcal T_T^{-1}\ \text{for every \(T\)}
 \quad\Longleftrightarrow\quad
 J_\varepsilon[\pi_\varepsilon]=0
 \quad\Longleftrightarrow\quad
 \mathcal L_\varepsilon
 =\mathcal L_\varepsilon^{\dagger,\pi_\varepsilon}.
\end{equation}
Moreover, the stationary entropy-production rate is
\begin{equation}
 \label{eq:path-entropy-production-rate}
 \operatorname{epr}_\varepsilon
 :=\lim_{T\to\infty}\frac{1}{T}\mathscr A_T(\pi_\varepsilon) =\int_{\mathcal X}
 \frac{J_\varepsilon[\pi_\varepsilon]^\mathsf T
 D_\varepsilon^{-1}
 J_\varepsilon[\pi_\varepsilon]}
 {\pi_\varepsilon}\,\mathrm dx
 \geq0 .
\end{equation}
For a positive semidefinite diffusion matrix, the same identity holds with
\(D_\varepsilon^\dagger\) only when the forward--reverse drift difference
lies in \(\operatorname{Ran}D_\varepsilon\), its pseudoinverse energy is
finite, the relevant range is measurable with controlled rank, the
Girsanov exponential is a true martingale, and the two martingale problems
are unique in law.  Otherwise the path laws need not be mutually absolutely
continuous.

If \(D_\varepsilon\to0\) and \(b_\varepsilon\to b_0\), the limiting ODE is
time-reversal covariant under a smooth involution \(\Theta\) only if
\begin{equation}
 \label{eq:deterministic-time-reversal-condition}
 \mathrm d\Theta_x\,b_0(x)=-b_0(\Theta x).
\end{equation}
If instead \(b_\varepsilon\to0\) and \(D_\varepsilon\to D_0\), the limiting
pure diffusion is reversible with respect to a positive density \(\pi_0\)
precisely when
\begin{equation}
 \label{eq:pure-diffusion-reversibility}
 \partial_j(D_{0,ij}\pi_0)=0 .
\end{equation}
Thus neither \(D_\varepsilon\to0\) nor \(b_\varepsilon\to0\), considered
alone, determines time-reversal symmetry.
\end{proposition}

The limits in this proposition are singular at the level of path measures.
For example, a nondegenerate diffusion law may be mutually singular with the
law of its deterministic limit, so the finite-diffusion relative-entropy rate
need not converge to the relative entropy of the limiting process.  The
criteria above are therefore applied before the singular limit, or together
with a separately proved weak-convergence, large-deviation, or
\(\Gamma\)-convergence statement.  No continuity of the arrow functional in
the diffusion parameter is assumed.

\begin{proof}
The stationary forward equation is
\(\partial_t\rho=-\partial_iJ_{\varepsilon,i}[\rho]\).
Integrating the generator by parts in \(L^2(\pi_\varepsilon)\) gives the
adjoint drift in \eqref{eq:stationary-reversed-drift}.  Hence the forward and
reversed generators agree exactly when the stationary current vanishes,
which proves \eqref{eq:detailed-balance-equivalences}.  The two processes have
the same covariance \(2D_\varepsilon\).  Girsanov's formula and
\eqref{eq:stationary-reversed-drift} therefore give
\[
 \frac12\int
 (b_\varepsilon-b_\varepsilon^R)^\mathsf T
 (2D_\varepsilon)^{-1}
 (b_\varepsilon-b_\varepsilon^R)\,
 \pi_\varepsilon\,\mathrm dx
 =
 \int
 \frac{J_\varepsilon[\pi_\varepsilon]^\mathsf T
 D_\varepsilon^{-1}J_\varepsilon[\pi_\varepsilon]}
 {\pi_\varepsilon}\,\mathrm dx .
\]
Stationarity removes the endpoint relative-entropy contribution, proving
\eqref{eq:path-entropy-production-rate}.  For the deterministic limit, if
\(x(t)\) solves \(\dot x=b_0(x)\), differentiation of
\(y(t)=\Theta x(-t)\) shows that \(y\) solves the same equation exactly when
\eqref{eq:deterministic-time-reversal-condition} holds.  Finally, setting
\(b_0=0\) in \eqref{eq:generic-stationary-current} proves
\eqref{eq:pure-diffusion-reversibility}.
\end{proof}

For odd variables, assume that \(\Theta\) preserves the state domain and its
boundary conditions, \(\Theta_\#\pi=\pi\), the generator domains are mapped
into each other, and the diffusion is parity covariant:
\[
 D(\Theta x)
 =\mathrm d\Theta_x\,D(x)\,\mathrm d\Theta_x^{\mathsf T}.
\]
Let \(U_\Theta f=f\circ\Theta\).  The parity-corrected detailed-balance
condition is
\begin{equation}
 \label{eq:generalized-detailed-balance}
 \mathcal L^{\dagger,\pi}=U_\Theta\mathcal L U_\Theta .
\end{equation}
If
\begin{equation}
 \label{eq:generator-symmetric-antisymmetric-split}
 \mathcal L=\mathcal A+\mathcal S,
 \qquad
 \mathcal A^{\dagger,\pi}=-\mathcal A,
 \qquad
 \mathcal S^{\dagger,\pi}=\mathcal S,
\end{equation}
and
\begin{equation}
 \label{eq:generator-parity-relations}
 U_\Theta\mathcal A U_\Theta=-\mathcal A,
 \qquad
 U_\Theta\mathcal S U_\Theta=\mathcal S,
\end{equation}
then \eqref{eq:generalized-detailed-balance} follows.  This operator identity
reconciles two uses of the term reversible in this paper.  The
overdamped Gibbs generator \eqref{eq:intrinsic_reversible_generator} has
\(\mathcal A=0\) and is itself self-adjoint.  In the later
reversible--irreversible decomposition, \(\mathbb L\nabla E\) supplies the
conservative anti-self-adjoint transport, whose sign is reversed by
\(\Theta\), while the mobility and diffusion form the symmetric sector.

The irreversible-current formula can also be made explicit when odd variables
are present.  Its statement needs more than an algebraic split of the drift.

\begin{proposition}[Entropy rate with linear time-reversal parity]
\label{prop:linear-parity-entropy-rate}
Consider a stationary, nonexplosive diffusion with generator
\(\mathcal L f=b\cdot\nabla f+D_{ij}\partial_i\partial_jf\) and smooth
positive invariant coordinate density \(\pi\).  Its state space is
\(\R^d\) with sufficient decay for integration by parts, or a torus.
Let \(\Theta x=P x\), where \(P\) is an orthogonal involution preserving
the domain and, on a torus, the period lattice.  Assume
\begin{equation}\label{eq:linear-parity-covariance}
 P^2=I,\qquad \pi(Px)=\pi(x),\qquad
 D(Px)=P D(x)P^{\mathsf T},\qquad D(x)\succ0.
\end{equation}
Assume that the forward and reversed martingale problems are unique in law,
the Girsanov density relating them is a true martingale, and its expected
quadratic energy is finite on every finite interval.  Define
\begin{equation}\label{eq:linear-parity-irreversible-current}
 \begin{gathered}
 c_i(x):=\pi(x)^{-1}\partial_j\bigl(D_{ij}(x)\pi(x)\bigr), \quad b_{\mathrm{irr}}(x):=\tfrac12\bigl(b(x)+P b(Px)\bigr), \\
 J_{\mathrm{irr},i}(x):=\pi(x)b_{\mathrm{irr},i}(x)
                         -\partial_j\bigl(D_{ij}(x)\pi(x)\bigr).
\end{gathered}
\end{equation}
The parity-reversed path law has drift
\begin{equation}\label{eq:linear-parity-reversed-drift}
 b^{R\Theta}(x)=-P b(Px)+2c(x),\qquad
 b(x)-b^{R\Theta}(x)=2J_{\mathrm{irr}}(x)/\pi(x).
\end{equation}
Consequently, for the path-law relative entropy
\(\mathscr A_T(\pi)\) in \eqref{eq:path-arrow-relative-entropy},
\begin{equation}\label{eq:linear-parity-entropy-rate}
 \frac{\mathscr A_T(\pi)}{T}
 =\int_{\mathcal X}
   \frac{J_{\mathrm{irr}}^{\mathsf T}D^{-1}J_{\mathrm{irr}}}{\pi}
   \,\dd x\geq0.
\end{equation}
The equality holds for every \(T>0\), not only asymptotically, under these
stationary hypotheses.
\end{proposition}

\begin{proof}
The ordinary stationary reverse has drift \(b^R=-b+2c\), by
\eqref{eq:stationary-reversed-drift}.  Parity covariance and invariance of
\(\pi\) imply \(c(Px)=Pc(x)\).  Since \(P\) is linear, the pushforward
drift is \(P b^R(Px)\), with no additional It\^o Hessian term; this gives
\eqref{eq:linear-parity-reversed-drift}.  The reversed law starts with
\(\Theta_\#\pi=\pi\), so there is no initial relative-entropy term.  Both
laws have covariance \(2D\).  Taking the controlled expectation of the log
Girsanov density gives
\begin{equation}\label{eq:linear-parity-girsanov-factor}
 \mathscr A_T(\pi)
 =\frac14\E\int_0^T
 (b-b^{R\Theta})^{\mathsf T}D^{-1}(b-b^{R\Theta})(X_t)\,\dd t =T\int_{\mathcal X}
     \frac{J_{\mathrm{irr}}^{\mathsf T}D^{-1}J_{\mathrm{irr}}}{\pi}
     \,\dd x.
\end{equation}
The first factor is \(\tfrac12(2D)^{-1}\); substitution of the drift
difference cancels the factor \(\tfrac14\).  Stationarity supplies the last
equality.  Positive definiteness of \(D\) gives nonnegativity.
\end{proof}

For degenerate \(D\), replacement by \(D^\dagger\) requires the range,
measurability, finite-energy, and absolute-continuity conditions following
\eqref{eq:path-entropy-production-rate}.  Zero probability flux alone does
not specify a boundary diffusion: a reflected version additionally needs the
same conormal reflection and compatible generator domains for both path laws.
A nonlinear parity map would introduce an It\^o Hessian correction and is not
covered by Proposition~\ref{prop:linear-parity-entropy-rate}.

For example, underdamped Langevin dynamics with constant particle mass
\(m_{\mathrm p}>0\) is
\begin{equation}\label{eq:underdamped-parity-example}
 \dd q_t=p_t/m_{\mathrm p}\,\dd t, \qquad \dd p_t=-\nabla V(q_t)\,\dd t-\gamma p_t\,\dd t
          +\sqrt{2\gamma m_{\mathrm p}\theta}\,\dd W_t.
\end{equation}
Assume \(\gamma,\theta>0\), a normalizable Gibbs density, appropriate
periodic or confining position data, and well-posed stationary dynamics.
Then \(\Theta(q,p)=(q,-p)\) and
\(\pi\propto\exp[-(p^2/(2m_{\mathrm p})+V(q))/\theta]\).
Its diffusion matrix is degenerate, but direct calculation gives
\(b_{\mathrm{irr}}=(0,-\gamma p)=c\).  Thus \(J_{\mathrm{irr}}=0\)
and the parity-corrected stationary entropy rate is zero, although the
Hamiltonian transport current \(\pi(p/m_{\mathrm p},-\nabla V)\) need not
vanish.  This example demonstrates why the total current cannot be substituted
for the irreversible current in the presence of momenta.

The two limits above now have an exact interpretation.  Along the macroscopic
gradient-flow limit \eqref{eq:macro_limit},
\begin{equation}
 \label{eq:macro-gradient-arrow}
 \frac{\mathrm d}{\mathrm dt}\Phi(Q_t)
 =-\left\langle\nabla_Q\Phi(Q_t),
 M_Q(Q_t)\nabla_Q\Phi(Q_t)\right\rangle\leq0 .
\end{equation}
For ordinary reversal, \(\Theta=\operatorname{Id}\), condition
\eqref{eq:deterministic-time-reversal-condition} would require
\(b_0=-b_0\).  Except at a stationary point, the deterministic gradient flow
is therefore dissipative even though its martingale term has disappeared.
Noise suppression establishes determinism, not physical reversibility.

Conversely, periodize a constant version of the tangent diffusion
\eqref{eq:tangent_limit} on a torus and put
\[
 D_0:=\tfrac12\boldsymbol{\sigma}_Q(Q_0)
              \boldsymbol{\sigma}_Q(Q_0)^* .
\]
Its uniform invariant density has zero current and its stationary path law is
reversible.  If it is prepared instead with a nonuniform density, then
\begin{equation}
 \label{eq:pure-diffusion-transient-arrow}
 \begin{aligned}
 J[\rho_t]&=-D_0\nabla\rho_t,\\
 \frac{\mathrm d}{\mathrm dt}
 D_{\mathrm{KL}}(\rho_t\Vert\pi_{\mathrm{unif}})
 &=-\int\rho_t
 \left\langle\nabla\log\frac{\rho_t}{\pi_{\mathrm{unif}}},
 D_0\nabla\log\frac{\rho_t}{\pi_{\mathrm{unif}}}
 \right\rangle\mathrm dx\leq0 .
 \end{aligned}
\end{equation}
On a finite interval \([0,T]\), the drift of the process viewed backward is
\begin{equation}
 \label{eq:transient-reversed-brownian-drift}
 b^R(s,x)=2D_0\nabla\log\rho_{T-s}(x).
\end{equation}
Thus a driftless forward equation can exhibit a transient arrow from a
nonequilibrium initial law, while the same diffusion is exactly reversible at
uniform equilibrium.

The intuitive statement that the macroscopic branch is reversible can be
made correct only through a matched scaling.  Consider
\begin{equation}
 \label{eq:matched-time-reversal-scaling}
 \mathrm dX_t^\alpha
 =\left[b_{\mathrm{cons}}(X_t^\alpha)
       +\alpha b_{\mathrm{diss}}(X_t^\alpha)\right]\mathrm dt
 +\sqrt{2\alpha D(X_t^\alpha)}\,\mathrm dW_t,
 \qquad \alpha\downarrow0 .
\end{equation}
To justify the phrase fluctuation--dissipation partner, assume that a
\(\Theta\)-invariant density \(\pi\) satisfies
\begin{equation}\label{eq:matched-fdt-partner}
 b_{\mathrm{diss},i}(x)
 =\pi(x)^{-1}\partial_j\!\left(D_{ij}(x)\pi(x)\right),
\end{equation}
with the corresponding zero-flux or periodic boundary condition, and that
\(\nabla\cdot(b_{\mathrm{cons}}\pi)=0\).  The same factor then suppresses
the dissipative response and its fluctuation partner.  On every fixed finite
time interval, under the usual tightness and coefficient-convergence
hypotheses, the limit is
\(\dot X=b_{\mathrm{cons}}(X)\).  It is \(\Theta\)-reversible if
\(b_{\mathrm{cons}}\) satisfies
\eqref{eq:deterministic-time-reversal-condition} and the process is prepared
in the \(\Theta\)-invariant stationary law.  By contrast, the
collective scaling \eqref{eq:macro} suppresses only the noise unless an
additional scaling is imposed on the gradient drift, so reversibility cannot
be inferred from that limit alone.

The fixed-time qualification cannot be dropped.  Even if the stationary
entropy-production rate is \(O(\alpha)\), observation on a time scale
\(T_\alpha=O(\alpha^{-1})\) can accumulate an order-one forward--reverse
relative entropy.  Hence the limits \(\alpha\downarrow0\) and
\(T\to\infty\) need not commute.

This is the precise sense in which the framework unifies the two temporal
descriptions.  The common generator contains a conservative transport sector,
a fluctuation--dissipation sector, and any external drive.  Changing scale can
alter which sector is visible, but the arrow of time at that scale is always
decided by parity, probability current, boundary and initial data, and the
forward--reverse path law.  The apparent conflict between microscopic and
macroscopic time is therefore removed by separating distinct mathematical
questions, not by assigning reversibility to the disappearance of one
coefficient.

\subsection{Physical entropy production and a coarse-graining no-go result}
\label{subsec:physical-entropy-production}
The path-space calculation acquires a thermodynamic meaning only after the
forward protocol, reversed protocol, reservoirs, and physical time parameter
have been specified.  If their path laws are mutually absolutely continuous,
define the trajectory-wise total entropy production by
\begin{equation}\label{eq:trajectory-total-entropy-production}
 \Delta s_{\mathrm{tot}}[\omega]
 :=k_{\mathrm B}\log
 \frac{\dd\mathbb P_{\mathrm F}}
 {\dd(\mathbb P_{\mathrm R}\circ\mathcal T_T^{-1})}(\omega).
\end{equation}
Normalization of the Radon--Nikodym derivative gives the integral fluctuation
identity and its relative-entropy consequence
\cite{Jarzynski1997,Crooks1999,Seifert2012}:
\begin{equation}\label{eq:integral-fluctuation-and-second-law}
 \mathbb E_{\mathrm F}
 \exp\!\left(-\frac{\Delta s_{\mathrm{tot}}}{k_{\mathrm B}}\right)=1,
 \qquad
 \mathbb E_{\mathrm F}\Delta s_{\mathrm{tot}}
 =k_{\mathrm B}D_{\mathrm{KL}}\!\left(
  \mathbb P_{\mathrm F}\,\middle\|\,
  \mathbb P_{\mathrm R}\circ\mathcal T_T^{-1}
 \right)\geq0 .
\end{equation}
The first equality is measure theoretic.  Interpreting it as physical entropy
production additionally requires local detailed balance and a declared heat,
work, and reservoir bookkeeping convention.  In particular, the auxiliary
stochastic relaxation time used in a Euclidean sampler has not been proved
equal to Lorentzian physical time.

The Crooks and Jarzynski work relations are a more specialized consequence,
not synonyms for \eqref{eq:integral-fluctuation-and-second-law}.  Suppose the
system is coupled to an isothermal reservoir at the physical energy scale
\(\theta=k_{\mathrm B}T_{\mathrm{bath}}\), satisfies local detailed balance,
and is driven by an energy \(E(x;\lambda_t)\).  The forward process starts
in canonical equilibrium at \(\lambda_0\), and the reverse process starts
in canonical equilibrium at \(\lambda_T\) with the reversed protocol and
the correct parity of all external controls.  In the absence of other work
sources, use the work-on-system convention
\begin{equation}\label{eq:protocol-work-free-energy}
 W[\omega]:=\int_0^T
    \partial_\lambda E(X_t;\lambda_t)\,\dot\lambda_t\,\dd t, \qquad \Delta F_{\mathrm{eq}}
 :=-\theta\log\bigl(Z(\lambda_T)/Z(\lambda_0)\bigr).
\end{equation}
This \(F_{\mathrm{eq}}\) is the canonical equilibrium free energy, not the
relative-free-energy functional of an arbitrary evolving density.
The first law \(\Delta E=W-Q_{\mathrm{bath}}\), together with the
equilibrium endpoint densities, gives the path identity
\begin{equation}\label{eq:crooks-path-work-identity}
 \log\frac{\dd\mathbb P_{\mathrm F}}
 {\dd(\mathbb P_{\mathrm R}\circ\mathcal T_T^{-1})}(\omega)
 =\frac{W[\omega]-\Delta F_{\mathrm{eq}}}{\theta}.
\end{equation}
Here the reservoir entropy change is \(Q_{\mathrm{bath}}/T_{\mathrm{bath}}\).
The endpoint system-entropy term cancels \(\Delta E/\theta\), leaving the
right-hand side.  If forward and reversed work densities exist, marginalizing
the path identity and using \(W_R[\mathcal T_T\omega]=-W[\omega]\) gives
\begin{equation}\label{eq:crooks-jarzynski-work-relations}
 \frac{p_{\mathrm F}(w)}{p_{\mathrm R}(-w)}
 =\exp\!\left(\frac{w-\Delta F_{\mathrm{eq}}}{\theta}\right),\qquad
 \E_{\mathrm F}e^{-W/\theta}=e^{-\Delta F_{\mathrm{eq}}/\theta}.
\end{equation}
The second equality follows directly by substituting
\eqref{eq:crooks-path-work-identity} in
\eqref{eq:integral-fluctuation-and-second-law}; it does not require work
densities.  Noncanonical initial laws, multiple reservoirs, or a mismatch
between stochastic and physical time require additional boundary or entropy
terms.  These work identities therefore apply only after the stated physical
interface has been established \cite{Jarzynski1997,Crooks1999,Seifert2012}.

There is also a useful no-go theorem for emergence by exact filtering.  Let
\(\Pi\) be a measurable path projection that intertwines reversal,
\(\Pi\circ\mathcal T_T=\mathcal T_T^{Q}\circ\Pi\).  Data processing gives
\begin{equation}\label{eq:path-coarse-graining-data-processing}
 \begin{aligned}
 D_{\mathrm{KL}}\!\left(
  \mathbb P_{\mathrm F}\,\middle\|\,
  \mathbb P_{\mathrm R}\circ\mathcal T_T^{-1}\right)
 \geq
 D_{\mathrm{KL}}\!\left(
  \Pi_\#\mathbb P_{\mathrm F}\,\middle\|\,
  \Pi_\#\mathbb P_{\mathrm R}
  \circ(\mathcal T_T^{Q})^{-1}\right).
 \end{aligned}
\end{equation}
Consequently, if the complete stationary master path law is reversible, every
exact reversal-compatible projection of it is also reversible.  Coarse
graining can hide entropy production; it cannot create fundamental positive
path-space entropy production from an exactly reversible law.  An irreversible
macroscopic closure must therefore identify at least one additional source:
a nonequilibrium low-entropy initial condition, external driving or reservoirs,
unobserved odd variables, memory discarded by a Markov approximation, or a
singular noncommutation of long-time and regulator limits.  The forcing and
dissipation assumed in the finite Navier--Stokes branch are such physical
interface data; they do not follow from equilibrium Gibbs notation alone.

The same distinction survives quantization.  For a closed state with unitary
evolution,
\begin{equation}\label{eq:unitary-von-neumann-entropy}
 S_{\mathrm{vN}}(U\rho U^\dagger)=S_{\mathrm{vN}}(\rho).
\end{equation}
Growth of a reduced quantum entropy must come from entanglement with discarded
degrees of freedom, an environment, measurement, coarse graining, or special
boundary data.  The framework therefore resolves the apparent conflict
between reversible and irreversible descriptions by identifying their
different path laws and information levels.  It does not derive the
cosmological low-entropy initial condition, often called the past hypothesis.

\begin{remark}[Three distinct time reversals]
The involution \(\Theta\) above is a classical kinematic parity map on the
regulated state coordinates.  In Lorentzian quantum theory, time reversal is
represented antiunitarily, and the weak interaction permits fundamental
CP and T violation while remaining compatible with CPT under its standard
hypotheses.  Fundamental T-odd couplings, violation of stochastic detailed
balance, and thermodynamic entropy production are therefore different
statements.  When the microscopic dynamics is T-odd, the reversed experiment
uses the conjugate time-reversed dynamics and reversed external protocol; it
is not obtained by running the same coefficients backward.  CKM or PMNS
phases alone do not derive the second law or a low-entropy cosmological
boundary condition.
\end{remark}

\subsection{Four complementary meanings of a time arrow}
\label{subsec:four-irreversibility-layers}

The distinction between reversible microscopic equations and irreversible
macroscopic behavior becomes clearer when one specifies the object that is
being reversed.  An equation, a probability law, a Markov evolution, and a
recorded history are different objects.  The four descriptions below connect
these objects without treating them as equivalent.  We adapt the organization
of the autonomous isothermal analysis in \cite{HuSecondLaw2026}; its
information-theoretic arguments apply to the regulated process independently
of a thermodynamic interpretation.

Fix a regulator and let \(P_t\) be its conservative Markov semigroup with
invariant probability \(\mu\).  Write
\begin{equation}\label{eq:layers-state-relative-entropy}
 \nu_t=\nu_0P_t,\qquad f_t=\frac{d\nu_t}{d\mu},\qquad
 H_\mu(t)=D_{\mathrm{KL}}(\nu_t\Vert\mu).
\end{equation}
The entropy is dimensionless.  If the reference is a physically calibrated
Gibbs equilibrium, with energy scale
\(\theta=k_{\mathrm B}T_{\mathrm{bath}}\), the excess free energy is
\(\theta H_\mu\).  Invariance alone does not make \(\mu\) a thermal
equilibrium: a driven stationary law can also be invariant.

\subsubsection{Generator structure and physical reversal}

Let \(\Theta\) be the declared state-space parity involution and assume
\(\Theta_\#\mu=\mu\).  Its action on observables is
\(U_\Theta h=h\circ\Theta\), so \(U_\Theta^2=I\).  For fixed external
parameters that are unchanged by physical reversal, generalized detailed
balance takes the form
\begin{equation}\label{eq:layers-generator-reversal-defect}
 \mathcal D_\Theta
 :=\mathcal L^{\dagger,\mu}
   -U_\Theta\mathcal L U_\Theta=0.
\end{equation}
The equality is understood on a common invariant core and extended to the
semigroups under their well-posedness hypotheses.  External magnetic fields
or other time-odd parameters must instead be reversed in the comparison
generator.  For the underdamped equilibrium decomposition
\(\mathcal L=\mathcal A+\mathcal S\), one can have
\begin{equation}\label{eq:layers-kinetic-parity-components}
 \mathcal A^{\dagger,\mu}=-\mathcal A,
 U_\Theta\mathcal A U_\Theta=-\mathcal A, \qquad \mathcal S^{\dagger,\mu}=\mathcal S,
 U_\Theta\mathcal S U_\Theta=\mathcal S.
\end{equation}
Then \(\mathcal L^{\dagger,\mu}=\mathcal S-\mathcal A
=U_\Theta\mathcal L U_\Theta\).  Friction, noise, and Hamiltonian transport
can therefore all be nonzero in a statistically reversible stationary
process.  Positivity of the dissipative Dirichlet form and violation of
stationary physical reversal are not the same assertion.

\subsubsection{Information loss and the absence of a Markov inverse}

For every invariant-measure-preserving Markov kernel, data processing gives
\begin{equation}\label{eq:layers-markov-contraction}
 D_{\mathrm{KL}}(\nu P_t\Vert\mu)
 \leq D_{\mathrm{KL}}(\nu\Vert\mu).
\end{equation}
Suppose the inequality is strict for a specified \(\nu\) with finite
relative entropy.  No Markov kernel \(Q\) can simultaneously satisfy
\begin{equation}\label{eq:layers-inverse-obstruction}
 (\nu P_t)Q=\nu,\qquad \mu Q=\mu.
\end{equation}
Indeed, data processing under \(Q\) would imply
\(D_{\mathrm{KL}}(\nu\Vert\mu)
\leq D_{\mathrm{KL}}(\nu P_t\Vert\mu)\), contradicting strictness.
This is an obstruction to positive probability recovery with the same
reference law.  It does not forbid constructing a reversed diffusion,
solving a backward equation on a smaller domain, or introducing a recovery
operation that uses additional information or changes the reference law.
The physical reverse of a diffusion is not generally its inverse semigroup.

\subsubsection{Ordering, convergence, and nonrecurrence of laws}

Contraction orders the evolving distributions by \(H_\mu\).  To establish
attraction to \(\mu\), rather than mere nonincrease, suppose that a
diffusion entropy chain rule and a coercive estimate give
\begin{equation}\label{eq:layers-entropy-coercivity}
 \frac{d}{dt}H_\mu(t)=-\mathcal I_\mu(f_t),\qquad
 \mathcal I_\mu(f)\geq2\lambda H_\mu(f\mu),\quad\lambda>0.
\end{equation}
Here \(H_\mu(f\mu)=D_{\mathrm{KL}}(f\mu\Vert\mu)\), and \(\lambda\)
has inverse-time units in the declared clock.  For instance, the second
inequality follows from an appropriately normalized logarithmic Sobolev
inequality.  Integration yields
\begin{equation}\label{eq:layers-law-convergence}
 H_\mu(t)\leq e^{-2\lambda(t-s)}H_\mu(s),\qquad t\geq s.
\end{equation}
If \(\nu_t=\nu_s\) for \(t>s\) and \(H_\mu(s)<\infty\), this inequality
forces \(H_\mu(s)=0\) and hence \(\nu_s=\mu\).  Thus a nonequilibrium
probability law cannot exactly recur under this strict contraction.

This statement does not exclude return of an individual trajectory to a
previously visited region.  Poincare recurrence concerns a
measure-preserving transformation on a finite invariant measure space,
not equality of an evolving nonequilibrium ensemble with its earlier law.
Its hypotheses do not require finite dimensionality.  Nor does a Gibbs
minimizer by itself prove \eqref{eq:layers-law-convergence}.  In kinetic
models, noise acts only in momentum directions; quantitative convergence
may require hypocoercivity rather than an elliptic estimate.  Convergence
of laws also does not imply that fluctuating sample paths settle at a
single deterministic field configuration.

\subsubsection{Distinguishability of paths and relaxation of histories}

For a finite window of duration \(T\), retain the declared physical
reverse experiment and its endpoint convention.  Its law, pulled back
by path reversal to the forward coordinates, is denoted by
\(\widehat{\mathbb P}_{\mathrm R,T}\).  Define
\begin{equation}\label{eq:layers-path-distinguishability}
 \Sigma_T
 =D_{\mathrm{KL}}(\mathbb P_{\mathrm F,T}
                   \Vert\widehat{\mathbb P}_{\mathrm R,T}).
\end{equation}
This measures the information distinguishing forward and reversed movies.
At a stationary nonequilibrium law, \(H_\mu(t)=0\) when the system starts
from \(\mu\), while \(\Sigma_T/T\) can be strictly positive.  In particular,
neither \(\Sigma_T\) nor its rate is generally the decrease of
\(H_\mu\).  Physical entropy units require multiplication by
\(k_{\mathrm B}\) and the local-detailed-balance interface of
Section~\ref{subsec:physical-entropy-production}.

A history law introduces a third quantity.  For a moving window
\(Y_t(s)=X_{t+s}\), \(-h\leq s\leq0\), let \(\eta_t\) be its law and
\(\eta_{\mathrm{ss}}\) a stationary history law.  A history relaxation
functional would be
\begin{equation}\label{eq:layers-history-relative-entropy}
 H_{\mathrm{hist}}(t)
 =D_{\mathrm{KL}}(\eta_t\Vert\eta_{\mathrm{ss}}).
\end{equation}
It must be analyzed with the actual shift-and-boundary-update dynamics of
the window, or a valid augmented state when the projected process has
memory.  A symmetric sampler of a chosen path-space Gibbs density is not
automatically that history process.  A stationary circulating process has
\(\eta_t=\eta_{\mathrm{ss}}\) but can still have positive
\(\Sigma_T/T\).  History relaxation and history reversal therefore remain
different questions.

\begin{table}[htbp]
\centering\small
\begin{tabular}{p{0.24\textwidth}p{0.66\textwidth}}
\hline
Object & What the corresponding assertion establishes\\
\hline
Generator and parity & Whether the stationary law has generalized
physical detailed balance.\\
Positive Markov recovery & Whether a strictly contracting step can be
undone without changing the invariant reference or adding information.\\
Evolving probability law & Whether a quantified decay estimate gives
convergence and excludes exact nonequilibrium-law recurrence.\\
Forward and reversed paths & Whether recorded histories reveal a time
direction, with physical entropy meaning after reservoir calibration.\\
\hline
\end{tabular}
\caption{Four complementary descriptions of time direction.  None is
defined by the vanishing of a single drift or diffusion coefficient.}
\label{tab:four-irreversibility-layers}
\end{table}

For the unified programme, these distinctions separate three uses of
equilibrium: selecting a background, proving attraction of a regulated
ensemble, and testing detailed balance of its stationary histories.
The HJB value function selects an admissible feedback for a specified
cost; it is not interchangeable with any of these entropy functionals.
A sustained turbulent state belongs to the driven branch: stationary
statistics need not eliminate injection, dissipation, or path asymmetry.
The detailed proofs, endpoint bookkeeping, and exactly solvable comparisons
are developed in the thermodynamics companion paper.  This classification
does not determine a cosmological low-entropy initial condition or prove
global convergence of gravitational collapse.

\subsection{A common fast--slow formulation}

A single equation can contain both regimes through a scale parameter
\(\varepsilon\).  The following display is schematic until one specifies
domains, boundary conditions, and a finite-dimensional or regularized
realization in which \(M_Q\) and \(M_Z\) are positive self-adjoint mobility
operators with sufficiently regular square roots.  If either mobility depends
on the state, the corresponding reference-volume divergence correction from
\eqref{eq:reversible_drift} is also required:
\begin{equation}\label{eq:fastslow}
 \dd Q_t^\varepsilon
 =-M_Q\nabla_Q\Phi(Q_t^\varepsilon,Z_t^\varepsilon)\dd t
 +\sqrt{2\theta M_Q}\dd B_t,
\end{equation}
\begin{equation}\label{eq:normalized-I-27}
 \dd Z_t^\varepsilon
 =-\varepsilon^{-1}M_Z\nabla_ZC(Q_t^\varepsilon,Z_t^\varepsilon)\dd t
 +\sqrt{2\theta\varepsilon^{-1}M_Z}\dd W_t.
\end{equation}
For these equations to use one potential, impose
\(\nabla_Z C=\nabla_Z\Phi\), equivalently \(C(Q,Z)=\Phi(Q,Z)+c(Q)\)
on each connected fast fiber. Otherwise the display describes two different
potentials and need not have a joint reversible equilibrium. Under this
compatibility condition, a finite conditional partition function gives
\begin{equation}\label{eq:root_fast_free_energy}
 \begin{gathered}
 Z(Q)=\int e^{-\Phi(Q,z)/\theta}\,\nu_Z(\dd z), \quad F_{\mathrm{slow}}(Q)=-\theta\log Z(Q), \\
 \nabla_QF_{\mathrm{slow}}(Q)
 =\int \nabla_Q\Phi(Q,z)\,\pi(\dd z\mid Q).
\end{gathered}
\end{equation}
Here \(\nu_Z\) is independent of \(Q\), differentiation under the integral
is assumed justified, and
\(\pi(\dd z\mid Q)=Z(Q)^{-1}e^{-\Phi(Q,z)/\theta}\nu_Z(\dd z)\).
The last identity follows by differentiating \(Z(Q)\) and dividing by
\(-Z(Q)/\theta\). For constant slow mobility, averaging thus produces
the drift \(-M_Q\nabla_QF_{\mathrm{slow}}\); its slow noise remains
\(\sqrt{2\theta M_Q}\,\dd B_t\).
Taking \(\varepsilon\to0\) alone does not eliminate that noise.
A deterministic macroscopic limit additionally uses the collective or
small-noise scaling specified earlier. Convergence to the averaged
equation requires uniform mixing of the fast dynamics, tightness, and a
justified averaging theorem; time-scale separation alone does not supply
these estimates.

\subsection{Symmetry breaking and the emergence of four sectors}\label{sec:breaking}

\subsection{Residual symmetry}

Let \(\varphi_*\) denote a chosen vacuum value of the fields that break
the local symmetry. In a local trivialization its stabilizer in the
finite-dimensional isotropy group \(H\) is
\begin{equation}\label{eq:residual}
 H_{\varphi_*}
 :=\{h\in H:\ h\cdot\varphi_*=\varphi_*\}.
\end{equation}
The symbol \(\varphi_*\) is distinct from the real gauge-singlet scalar
\(\sigma\) used in Section~\ref{sec:joint_candidate}; that singlet alone
cannot break the internal gauge group. Replacing \(\varphi_*\) by another
representative conjugates \(H_{\varphi_*}\), so the residual subgroup is
defined intrinsically up to conjugacy. Globally, a vacuum section of constant
orbit type defines a reduction to this subgroup when such a reduction exists.
The stabilizer of the whole section inside the gauge-transformation group
\(\mathfrak G\) is generally infinite dimensional; it must not be identified
with the finite-dimensional fiber group \(H_{\varphi_*}\).
The low-energy gauge group is therefore not assumed to be fundamental. It is the stabilizer of a selected phase, provided the selection problem has a solution.
In a gauge-invariant finite-volume measure, a local gauge-noninvariant
expectation value is zero by Elitzur's theorem
\cite{Elitzur1975}.  Accordingly, \(\varphi_*\) and the displayed brackets
below denote either a representative on a declared gauge-fixed slice or an
orbit-level order parameter.  The physical statements are the stabilizer of
the orbit, gauge-invariant composites such as \(\varphi_*^\dagger\varphi_*\),
and the covariant-derivative mass matrix.  A literal local gauge-symmetry
breaking expectation value requires a separately specified gauge fixing and,
where relevant, an infinite-volume limit.

If the selected phase admits a reductive complement, the corresponding Lie
algebra decomposition is
\begin{equation}\label{eq:normalized-I-28}
 \mathfrak h=\mathfrak h_{\varphi_*}
 \oplus\mathfrak h_{\mathrm{broken}},
\end{equation}
where \(\mathfrak h_{\varphi_*}=\operatorname{Lie}(H_{\varphi_*})\), and this
decomposition is available only after the vacuum has been selected. The
broken directions acquire masses or decouple only if the Hessian of the
specified vacuum and kinetic terms has the required positive gap.
The translational Cartan quotient \(\Lie/\mathfrak h\) supplies the coframe;
it is not a list of massive internal gauge bosons.

\subsection{Candidate Standard-Model phase}

A candidate residual internal symmetry is
\begin{equation}\label{eq:sm_group}
 G_{\mathrm{SM}}=SU(3)_c\times SU(2)_L\times U(1)_Y.
\end{equation}
Equation \eqref{eq:sm_group} is a candidate output of the abstract selection problem and a prescribed input of the worked model in Section~\ref{sec:joint_candidate}. A complete derivation would have to show that it solves the selection problem introduced below and that all competing admissible phases have larger master cost or fail consistency conditions.

After a scalar order parameter \(\Phi_H\) is selected in a representation that, at low energy, is equivalent to the usual electroweak doublet, the residual breaking is
\begin{equation}\label{eq:normalized-I-29}
 SU(2)_L\times U(1)_Y\longrightarrow U(1)_{\mathrm{em}}.
\end{equation}
With the conventional normalization,
\begin{equation}\label{eq:normalized-I-30}
 Q=T_3+Y.
\end{equation}
Here $Y$ is the Standard Model hypercharge convention used in
\eqref{eq:one_generation_representation} and in the anomaly sums below.  A
convention using $Y/2$ instead would require rescaling every displayed
hypercharge and the associated $U(1)$ coupling; no such rescaling is made
in this paper.  The representation and normalization must ultimately be
derived from the master selection problem if the theory is to claim
prediction rather than reconstruction.

\section{Geometric and gauge recovery from one Euler system}\label{sec:ten-recovery}

\subsection{Gravity as a low-energy projection}\label{sec:gravity}

Before reducing the curvature blocks, write the connection component of the
master Euler--Lagrange equation in constitutive form.  Let
\(\iota_{\mathfrak h}:\mathfrak h\hookrightarrow\Lie\) be the inclusion of
the isotropy algebra and let
\(\iota_{\mathfrak h}^*:\Lie^*\to\mathfrak h^*\) be its dual restriction.
At fixed coframe an admissible connection variation has the form
\(\delta\mathbb A=\iota_{\mathfrak h}(\delta a)\), with
\(\delta a\in\Omega^1(M,\operatorname{ad}P_H)\); the translational
component \(\ell^{-1}\delta e\) is not varied in this calculation.  If
\(\mathcal L_{\mathrm M}\) is the local master density, set the
differential-form convention, at fixed coframe and fixed constitutive tensor,
\begin{equation}\label{eq:connection_variation_convention}
 \begin{aligned}
 \delta_a\Scal_{\mathrm M}
 &=\int_M\left\langle
 \mathbb P\wedge\mathbb D_{\mathbb A}
   \iota_{\mathfrak h}(\delta a)\right\rangle
 +\int_M\left\langle
 \mathbb J_{\mathrm{ext}}\wedge
   \iota_{\mathfrak h}(\delta a)\right\rangle,\\
 &\qquad
 \mathbb P\in\Omega^2(M,\operatorname{ad}^*P),\qquad
 \mathbb J_{\mathrm{ext}}\in\Omega^3(M,\operatorname{ad}^*P).
 \end{aligned}
\end{equation}
The brackets in this formula pair the adjoint and coadjoint bundles; no
identification between them is assumed. The boundary term is assumed to
vanish. Since \(\deg\mathbb P=2\), covariant integration by parts gives
\(\mathbb P\wedge\mathbb D_{\mathbb A}\delta\mathbb A
 =\mathbb D_{\mathbb A}(\mathbb P\wedge\delta\mathbb A)
 -\mathbb D_{\mathbb A}\mathbb P\wedge\delta\mathbb A\).
Stationarity therefore fixes the sign convention below. When
\(\mathcal L_{\mathrm M}\) is written as a local four-form, the notation
\(\partial\mathcal L_{\mathrm M}/\partial\mathbb F\) means precisely this
fiber derivative, including the Hodge and reference-density factors; it is
not a derivative of a scalar with an untyped form degree.  Thus
\begin{equation}\label{eq:projected_master_euler}
  \mathbb P:=\frac{\partial\mathcal L_{\mathrm M}}{\partial\mathbb F},
  \qquad
  \iota_{\mathfrak h}^*
  (\mathbb D\mathbb P-\mathbb J_{\mathrm{ext}})=0.
\end{equation}
Here \(\mathbb D\) acts on coadjoint-valued forms. The second relation is
exactly the fixed-coframe connection equation: testing only against
\(\delta a\) determines only the restriction to \(\mathfrak h^*\).
It does not assert that the translational component of
\(\mathbb D\mathbb P-\mathbb J_{\mathrm{ext}}\) vanishes. The coframe equation
also varies the Hodge operator, the volume form, and every other dependence
on \(e\); matter and order-parameter variations supply further equations.
Let \(\pi_{\omega}\) and \(\pi_{\mathrm{int}}\) denote the projections from
\(\mathfrak h^*\) onto the rotational and residual internal dual blocks of
a selected gauge-fixed splitting. If the reduced covariant derivative
preserves these blocks and the residual constitutive pairing has no
off-diagonal term, equation~\eqref{eq:projected_master_euler} gives
\begin{equation}\label{eq:projected_master_blocks}
  \pi_{\omega}\iota_{\mathfrak h}^*(\mathbb D\mathbb P)
  =\pi_{\omega}\iota_{\mathfrak h}^*(\mathbb J_{\mathrm{ext}}),
  \qquad
  \pi_{\mathrm{int}}\iota_{\mathfrak h}^*(\mathbb D\mathbb P)
  =\pi_{\mathrm{int}}\iota_{\mathfrak h}^*(\mathbb J_{\mathrm{ext}}).
\end{equation}
These are two components of the same fixed-coframe variational equation, not
two primitive actions. They must, however, be distinguished from the coframe
equation.
Let the full variational derivative of the master action, including all
matter and order-parameter terms, be denoted by
\begin{equation}\label{eq:unified_euler_tuple}
 \mathcal E_{\mathrm M}
 :=\left(
 \mathcal E_e,\mathcal E_\omega,\mathcal E_{A},
 \mathcal E_{\Phi},\mathcal E_{\sigma},\mathcal E_{\Psi},
 \mathcal E_{\chi},\ldots
 \right)=0,
 \qquad
 \begin{aligned}
 \mathcal E_e&:=\frac{\delta\Scal_{\mathrm M}}{\delta e},
 &\mathcal E_\omega&:=\frac{\delta\Scal_{\mathrm M}}{\delta\omega},\\
 \mathcal E_A&:=\frac{\delta\Scal_{\mathrm M}}{\delta A},
 &\mathcal E_{\Phi}&:=\frac{\delta\Scal_{\mathrm M}}{\delta\Phi_H},\\
 \mathcal E_{\sigma}&:=\frac{\delta\Scal_{\mathrm M}}{\delta\sigma},
 &\mathcal E_{\Psi}&:=\frac{\delta\Scal_{\mathrm M}}{\delta\Psi},\\
 \mathcal E_{\chi}&:=\frac{\delta\Scal_{\mathrm M}}{\delta\chi}.
 \end{aligned}
\end{equation}
Here $A$ is the residual internal connection, and the omitted entries are
any additional explicitly dynamical auxiliary-field equations. The reference
information parameter is fixed in this formulation.
The fixed-coframe connection component of \eqref{eq:unified_euler_tuple} is
\(\mathcal E_a:=\iota_{\mathfrak h}^*
(\mathbb D\mathbb P-\mathbb J_{\mathrm{ext}})=0\).
In a Cartan decomposition, its rotational part is the $\omega$ equation,
whereas the Einstein tensor comes from the independent coframe (or metric) equation
\(\mathcal E_e=0\).  This distinction is essential because the Hodge map and
the volume form in the master pairing may themselves depend on $e$.

The precise sector-recovery statement used below is the following.
\begin{theorem}[Controlled sector recovery from one unified Euler system]
\label{thm:conditional_sector_recovery}
Assume that, after gauge fixing or passage to the physical quotient, the
 selected phase has a light-sector splitting into a gravitational Cartan block
 and a residual internal block, with the fixed-coframe rotational and internal
 projections $\pi_{\omega}$ and $\pi_{\mathrm{int}}$ defined above. Assume
 that the constitutive tensor is block compatible, that the gravitational
 block contains an isolated Palatini term with a nonzero, spatially constant
 coefficient $\kappa_P$, and that the coframe is non-degenerate. Here
 ``isolated'' means that, at the retained effective order,
 \(\mathcal E_\omega\) receives no unsuppressed curvature-square,
 torsion-square, or mixed contribution.  The exact Palatini implication below
 uses zero connection remainder.  More generally, if heavy connection modes
 have been integrated out, assume on specified normed spaces that the retained
 spinless equation has the form
 \(0=\mathcal L_eT+\mathcal R_\omega\), where
 \(\mathcal L_e\) is invertible,
 \(\|\mathcal L_e^{-1}\|\leq C_e\), and
 \(\|\mathcal R_\omega\|\leq\delta_\omega\).  Assume that the matter spin current
 in the $\omega$ equation vanishes (or is negligible at the matching scale),
 \(\mathcal J^{\mathrm{spin}}_\omega=0\); otherwise the same calculation
 gives the Einstein--Cartan branch with torsion sourced by spin.  Assume also
 that the internal block
  has a positive Ad-invariant form
  $\widehat\kappa_{AB}$ compatible with the Hodge operator.  The hat records
  that this form may depend on the selected scalar and coframe; on a constant
  scalar/metric branch it is denoted simply by $\kappa_{AB}$.  Assume further
  that, after the stated reduction and continuation, the retained
  coframe-dependent Lorentzian action has the effective basis displayed in
  \eqref{eq:lorentzian_effective_action}, with every other retained
  coframe-dependent term included in
  \(S_{\mathrm{nongrav},L}\) rather than silently discarded.  This is the
  action induced after the retained connection equation has been solved, or
  after the indicated connection modes have been integrated out consistently;
  it is not obtained by restricting an unreduced independent-connection action
  before varying it.  Assume moreover
  that every fixed information, reference, regulator, and matching
  datum entering the coframe variation is a diffeomorphism-covariant spurion
  and either belongs to the varied on-shell system or satisfies the associated
  Noether balance law.  Then the
  single system \eqref{eq:unified_euler_tuple} has the following three linked
 low-energy consequences, corresponding to the connection, coframe, and
 residual internal-connection components:
\begin{equation}
  \mathcal E_\omega=0\ \text{in the Palatini truncation}
  \Longrightarrow T^a=0.
  \label{eq:sector_recovery_torsion}
\end{equation}
If the controlled connection remainder just described is retained instead,
the same equation and the inverse bound give
\begin{equation}\label{eq:sector_recovery_torsion_bound}
 \|T\|
 \leq \|\mathcal L_e^{-1}\|\,\|\mathcal R_\omega\|
 \leq C_e\delta_\omega.
\end{equation}
After imposing the torsionless branch and the stated continuation, the
coframe equation \(\mathcal E_e=0\) gives
\begin{equation}\label{eq:sector_recovery_einstein}
 G_{\mu\nu}+\Lambda_Lg_{\mu\nu} {}+16\pi G_{\mathrm{eff}}\sum_i\bar\alpha_i
     \bar{\mathcal H}^{(i)}_{\mu\nu} \qquad {}=8\pi G_{\mathrm{eff}}T^L_{\mu\nu}.
\end{equation}
and
\begin{equation}\label{eq:sector_recovery_yang_mills}
 \pi_{\mathrm{int}}\mathcal E_a=0
  \Longleftrightarrow
  D\!\left(\widehat\kappa_{AB}\star F^B\right) \qquad=-\star J_A, \Longleftrightarrow
  D_\mu\!\left(\widehat\kappa_{AB}F^{B\mu\nu}\right) =J_A^\nu .
\end{equation}
On a frozen constant-kinetic branch, canonical normalization reduces
\eqref{eq:sector_recovery_yang_mills} to the textbook form
\eqref{eq:yang_mills_canonical}.
The Noether hypothesis ensures that the stress tensor in
\eqref{eq:sector_recovery_einstein} has no unaccounted external exchange
term.  If it is not satisfied, a fixed non-on-shell datum can spoil
covariant conservation and the coframe equation must include the
corresponding exchange contribution.
The ordinary Einstein equation is the controlled regime in which the last
higher-curvature term in \eqref{eq:sector_recovery_einstein} is negligible.
 Thus the two familiar equations are separate projections of one full
 variational system: Einstein comes from its coframe/metric component after the
 connection equation selects the torsionless branch, whereas Yang--Mills comes
 from the residual internal-connection component.  The hypotheses specify the
 phase, constitutive structure, and retained scale; they do not assume either
 field equation.  The two equations are obtained by varying the same master
 action, so the implication is conditional but not circular.  In particular,
 a spatially varying coefficient multiplying the
 Palatini term is not covered by the torsionless implication. For the joint
 candidate below this coefficient is proportional to $w(\sigma)$, so a
  constant scalar branch or a controlled scalar-gradient approximation is
  required before applying the displayed Einstein reduction. The exact
  implication \(\mathcal E_\omega=0\Rightarrow T=0\) is therefore a
  statement about the retained constant-coefficient Palatini truncation; with a
 nonzero controlled connection remainder, the full theory gives the quantitative
 torsion estimate \eqref{eq:sector_recovery_torsion_bound}. It is
 not an identity for the unreduced $SO(5)$ curvature-square witness, whose
 independent connection equation contains additional $D_\omega\star R$ and
 torsion terms and therefore represents the more general higher-derivative
 theory before the controlled sector is taken.
\end{theorem}

\begin{proof}
 The equality \(\mathcal E_a=0\) is exactly
\eqref{eq:projected_master_euler}.  Block compatibility gives
\eqref{eq:projected_master_blocks}.  On the isolated Palatini branch, the
variation with respect to $\omega$ is computed in
 \eqref{eq:palatini_connection_variation}; its algebraic inversion is given in
 \eqref{eq:palatini_torsion_components}--\eqref{eq:palatini_torsion_trace},
 and proves \eqref{eq:sector_recovery_torsion}.  On the controlled-remainder
 branch, invertibility gives
 \(T=-\mathcal L_e^{-1}\mathcal R_\omega\); taking the declared norms proves
 \eqref{eq:sector_recovery_torsion_bound}.  With $T^a=0$, the independent
coframe variation is the metric variation of the induced effective action.
Equations \eqref{eq:euclidean_metric_euler}--\eqref{eq:lorentzian_einstein_eff},
using the retained effective-action hypothesis, then give
\eqref{eq:sector_recovery_einstein}, including the stated
Euclidean-to-Lorentzian continuation.  Finally,
  \(\mathbb P_H^A=\widehat\kappa_{AB}\star F^B\) by Hodge compatibility, so the
 internal component of \(\mathcal E_a=0\) is the first equality in
\eqref{eq:sector_recovery_yang_mills}; the coordinate calculation in
\eqref{eq:ym_variation_first}--\eqref{eq:yang_mills_equation} proves the last
equality.  This also shows why a field-dependent or mixed constitutive tensor
 would leave the more general restricted constitutive equation
 \(\iota_{\mathfrak h}^*[\mathbb D(\partial\mathcal L/\partial
 \mathbb F)-\mathbb J_{\mathrm{ext}}]=0\) instead.
\end{proof}

The word ``controlled'' records the domain of the theorem, not an unfinished
step in its proof.  Once its hypotheses hold, the displayed equations follow
from the variational calculation and no classification of all global solutions
or global regularity theorem for the full gauge--gravity evolution is needed.
The light-sector splitting, constitutive form, continuation, and scale
separation are sector and effective-matching hypotheses; non-degeneracy,
admissibility of the variations, and the Noether balance are mathematical
consistency hypotheses.  Showing that a particular ultraviolet completion
selects this domain uniquely would be a stronger result about model selection
and predictivity, not a missing step in the conditional recovery theorem.

The next two subsections provide the detailed gravitational and internal
calculations used in this theorem.  They are projections of the same master
Euler system, not independent sector actions.

Suppose the selected phase suppresses internal components at a length scale \(L\), leaves a gravitational Cartan connection \((e,\omega)\) light, and selects an invariant pairing/order-parameter insertion whose curvature cross-term is of Palatini type. Concretely, this means that the reduced density contains, for some coefficient \(\kappa\) fixed by the microscopic pairing,
\begin{equation}\label{eq:normalized-I-31}
 \left\langle\mathbf F_{\mathrm M}^{\mathrm{ext}},\mathbf F_{\mathrm M}^{\mathrm{ext}}\right\rangle_{\mathbf h}\vol_g
 \supset \kappa\,\epsilon_{abcd}e^a\wedge e^b\wedge R^{cd}.
\end{equation}
The left-hand side is a scalar density written as a four-form by multiplication
with \(\vol_g\). Thus the displayed inclusion is an equality of four-forms;
equivalently, after division by the nowhere-vanishing volume form on the
coframe chart, it reads
\begin{equation}\label{eq:palatini_density_identification}
  \left\langle\mathbf F_{\mathrm M}^{\mathrm{ext}},\mathbf F_{\mathrm M}^{\mathrm{ext}}\right\rangle_{\mathbf h}
 \supset \kappa\,
 \frac{\epsilon_{abcd}e^a\wedge e^b\wedge R^{cd}}{\vol_g}.
\end{equation}
The quotient in \eqref{eq:palatini_density_identification} is the Hodge-type
block of the extended pairing, not an untyped identification of a scalar with
a differential form.
This is an additional algebraic assumption; it does not follow from a generic positive curvature-square norm.
One sufficient mechanism for the term is a symmetry-breaking
\(J\)-sector curvature
\begin{equation}\label{eq:normalized-I-32}
 F_J^{ab}=R^{ab}+\lambda\,e^a\wedge e^b
\end{equation}
and an induced contraction proportional to
\(\epsilon_{abcd}\).  The parameter \(\lambda\) has the inverse-length-squared
dimension required by the chosen coframe normalization.  In this display
\(R^{ab}\) denotes the curvature of the
Lorentz connection after any \(C_{P_aP_b}{}^{J_{cd}}e^a\wedge e^b\)
contribution has been separated; if that contribution is retained in
\(R^{ab}\), its coefficient must instead be absorbed into \(\lambda\).
Such a tensor is required to be invariant under the
residual subgroup used in the effective theory; it need not be invariant
under the full microscopic group before symmetry breaking.  Its algebraic
expansion is
\begin{equation}\label{eq:normalized-I-33}
\begin{aligned}
\epsilon_{abcd}F_J^{ab}\wedge F_J^{cd}
={}&\epsilon_{abcd}R^{ab}\wedge R^{cd}
 +2\lambda\,\epsilon_{abcd}e^a\wedge e^b\wedge R^{cd}\\
&\quad+\lambda^2\epsilon_{abcd}e^a\wedge e^b
\wedge e^c\wedge e^d .
\end{aligned}
\end{equation}
The overall factors depend on the normalization of \(J_{ab}\) and are
absorbed into \(\kappa\).  Thus the Palatini term is an output of the
specified symmetry-breaking insertion, not a consequence of an arbitrary
positive inner product.  The \(\epsilon\)-contraction is a signed residual
invariant; it is compatible with the positive Euclidean master norm only if
it arises from a cross-block or order-parameter insertion whose full graded
pairing remains positive on the chosen real slice.  Positivity of that full
pairing must be checked in the concrete model.  Under the stated assumption, the
finite-dimensional analogue makes the check explicit: if the relevant
curvature/order-parameter block of \(\mathbf h\) has matrix
\(\begin{psmallmatrix}A&B\\B^*&C\end{psmallmatrix}\) with \(A>0\), then
nonnegativity requires the Schur complement
\begin{equation}\label{eq:pairing_schur}
 C-B^*A^{-1}B\succeq0.
\end{equation}
For a positive definite, non-degenerate pairing in finite dimensions the
inequality must be strict. In a Hilbert realization, a uniformly positive
norm additionally requires a coercive lower bound on this complement and
boundedness of the operators used in the factorization.
Thus a signed cross term can occur without making the full Euclidean pairing
indefinite, but only when \eqref{eq:pairing_schur} (or its operator analogue)
is verified.  The reduced curvature is then
\begin{equation}\label{eq:normalized-I-34}
 \mathbb F\rightsquigarrow
 \ell^{-1}T^aP_a
 +\frac12\left(R^{ab}+\lambda\,e^a\wedge e^b\right)J_{ab}.
\end{equation}
If the selected vacuum imposes the torsionless branch,
\begin{equation}\label{eq:normalized-I-35}
 T^a=0,
\end{equation}
then, for a non-degenerate coframe, \(\omega\) is identified with the
Levi--Civita spin connection of that coframe.

The linear Einstein term requires specified curvature components and a
specified pairing. The Palatini-type pairing above is one mechanism;
Section~\ref{sec:cartan_witness} gives another using a coframe-dependent
positive Hodge norm. With the convention
\begin{equation}\label{eq:normalized-I-36}
\epsilon_{abcd}e^a\wedge e^b\wedge R^{cd}
 =2R\,\vol_g
\end{equation}
up to convention-dependent normalization.  In an oriented orthonormal
coframe, write
\(R^{cd}=\frac12R^{cd}{}_{ef}\,e^e\wedge e^f\).  Then
\begin{align}\label{eq:normalized-I-37}
\epsilon_{abcd}e^a\wedge e^b\wedge R^{cd}
 &=\frac12\epsilon_{abcd}R^{cd}{}_{ef}\,
   e^a\wedge e^b\wedge e^e\wedge e^f \notag\\
 &=\frac12\epsilon_{abcd}\epsilon^{abef}R^{cd}{}_{ef}\,\vol_g \notag\\
 &=\left(\delta_c^{\,e}\delta_d^{\,f}
   -\delta_c^{\,f}\delta_d^{\,e}\right)
   R^{cd}{}_{ef}\,\vol_g
 =2R\,\vol_g,
\end{align}
where
\(\epsilon_{abcd}\epsilon^{abef}
=2(\delta_c^{\,e}\delta_d^{\,f}-\delta_c^{\,f}\delta_d^{\,e})\)
and the last equality uses the scalar-curvature convention
\(R:=R^{cd}{}_{cd}\) and the antisymmetry of \(R^{cd}{}_{ef}\) in
\(e,f\) together with the chosen curvature convention.  Reversing the
orientation or the sign convention for \(R^{cd}\) reverses the displayed
sign.  The low-energy gravitational action therefore has the form
\begin{equation}\label{eq:einstein_eff}
 \begin{aligned}
 S_{\mathrm{grav,eff}}
 &=\int_M\sqrt g\,\Bigl[
 \Lambda_{\mathrm{eff}}
 -\frac{R}{16\pi G_{\mathrm{eff}}}
 +\alpha_1R^2\\
 &\hspace{2.6cm}
 +\alpha_2R_{\mu\nu}R^{\mu\nu}
 +\alpha_3R_{\mu\nu\rho\sigma}R^{\mu\nu\rho\sigma}
 +\cdots\Bigr]\,\dd^4x.
 \end{aligned}
\end{equation}
The coefficients are not predicted by geometry alone; they depend on the precise master algebra, measure, regulator, and vacuum. The Einstein term is therefore a structural consequence conditional on those data, whereas a numerical prediction for \(G_{\mathrm{eff}}\) is a separate problem. The geometric normalization is to be compared with the classical gravitational field equation only after the convention for \(R^{ab}\) has been fixed \cite{Einstein1916}.
The boundedness and positivity assumptions imposed on the regulated master
functional should not be confused with boundedness of this truncated
Einstein--higher-curvature expansion; the latter is an effective
description and can require additional stabilizing terms.

The logical origin of the gravitational equation can now be stated without
introducing a second action.  The gravitational projection of the connection
equation in \eqref{eq:projected_master_blocks} supplies the rotational
connection equation and, on the isolated Palatini branch, the torsionless
condition.  The Einstein tensor is supplied by the independent coframe
equation in \eqref{eq:unified_euler_tuple}; it is not obtained by applying a
connection projection alone.  Under the block-projection assumptions, the
torsionless Palatini branch, and the specified coframe variation, the exact
conditional chain is
\begin{equation}\label{eq:gravity_projection}
 \begin{aligned}
  \mathcal E_\omega&=0 &&\Longrightarrow&& T^a=0,\\
  \mathcal E_e&=0 &&\Longrightarrow&&
  \begin{gathered}
   G_{\mu\nu}+\Lambda_L g_{\mu\nu}
   +16\pi G_{\mathrm{eff}}\sum_i\bar\alpha_i
     \bar{\mathcal H}^{(i)}_{\mu\nu}\\
   {}=8\pi G_{\mathrm{eff}}T^L_{\mu\nu}
  \end{gathered}
  \end{aligned}
\end{equation}
Both lines are understood after the stated continuation and matching.  The
first line is the $\omega$ component of the unified Euler system and is
proved in \eqref{eq:palatini_connection_variation}--
\eqref{eq:palatini_torsion_trace}.  The second line is the coframe/metric
component after the connection equation has selected the torsionless branch;
the Euclidean-to-Lorentzian continuation and the normalization of the
Palatini coefficient are included in the phrase ``stated continuation and
matching.''  Thus \eqref{eq:gravity_projection} is a conditional projection
of the single master variational system, not an independent Einstein action
appended to it.  In the controlled low-curvature regime in which the
higher-curvature term is negligible, it reduces to the ordinary Einstein
equation with cosmological constant.

\subsection{Metric variation and controlled recovery of the Einstein equation}

The occurrence of the scalar-curvature term in
\eqref{eq:einstein_eff} is not by itself a derivation of Einstein's field
equation.  The latter is an Euler--Lagrange equation and requires a variation
with respect to the coframe, or equivalently with respect to the induced metric
on a non-degenerate branch.  We make this step explicit.  Write
\begin{equation}\label{eq:normalized-I-38}
 I_1=R^2,\qquad I_2=R_{\rho\sigma}R^{\rho\sigma},\qquad
 I_3=R_{\rho\sigma\lambda\tau}R^{\rho\sigma\lambda\tau}.
\end{equation}
For any curvature invariant \(I_i\), define its metric variational tensor by
\begin{equation}\label{eq:high_curvature_variation}
 \mathcal H^{(i)}_{\mu\nu}
 :=\frac{1}{\sqrt g}\frac{\delta}{\delta g^{\mu\nu}}
 \int_M\sqrt g\,I_i\,\dd^4x .
\end{equation}
This definition includes the variation of the volume density.  For example,
with variations of compact support (or boundary conditions that remove the
boundary term),
\begin{equation}\label{eq:R2_variation}
 \mathcal H^{(1)}_{\mu\nu}
 =2RR_{\mu\nu}-\frac12g_{\mu\nu}R^2
   +2\bigl(g_{\mu\nu}\Box-\nabla_\mu\nabla_\nu\bigr)R .
\end{equation}
For \(I_2\) and \(I_3\), equation \eqref{eq:high_curvature_variation}
is the unambiguous definition; their expanded expressions contain the
corresponding curvature contractions and second covariant derivatives.  This
choice avoids hiding a sign convention for the Riemann tensor in a formula
that is later continued to Lorentzian signature.

The torsionless statement also has a precise variational status. If the
Palatini block is isolated with a nonzero constant coefficient
\(\kappa_P\) as
\begin{equation}\label{eq:palatini_block}
 S_{P}=\frac{\kappa_P}{2}\int_M
 \epsilon_{abcd}\,e^a\wedge e^b\wedge R^{cd},
\end{equation}
then, using \(\delta R^{cd}=D\delta\omega^{cd}\) and discarding the boundary
term,
\begin{equation}\label{eq:palatini_connection_variation}
 \delta_{\omega}S_{P}
 =-\kappa_P\int_M\epsilon_{abcd}\,T^a\wedge e^b
 \wedge\delta\omega^{cd}.
\end{equation}
For a non-degenerate coframe, the connection equation implies
\(\epsilon_{abcd}T^a\wedge e^b=0\).  For completeness, the elementary
algebraic inversion is as follows.  Write
\(T^a=\frac12T^a{}_{mn}e^m\wedge e^n\) and set
\(V_n:=T^a{}_{an}\).  Taking the Hodge dual of the three-form equation and
using \(\star(e^m\wedge e^n\wedge e^b)=\epsilon^{mnb}{}_{s}e^s\) gives
\begin{equation}\label{eq:palatini_torsion_components}
 0=\frac12\epsilon_{abcd}T^a{}_{mn}\epsilon^{mnb}{}_{s}e^s
  =-\left(T^s{}_{cd}+\delta_d^{\,s}V_c-\delta_c^{\,s}V_d\right)e^s .
\end{equation}
Here the displayed contraction uses the Euclidean orthonormal frame before
Lorentzian continuation.  Reversing orientation changes both epsilon
tensors in this contraction, leaving their product unchanged.  The contraction
used in \eqref{eq:palatini_torsion_components}, with
\(\delta_{acd}^{mns}\) denoting the generalized Kronecker delta, is
\(\epsilon_{abcd}\epsilon^{mnb}{}_{s}=-\delta_{acd}^{mns}\), together with
\(\delta_{acd}^{mns}T^a{}_{mn}=2(T^s{}_{cd}+\delta_d^{\,s}V_c-\delta_c^{\,s}V_d)\).
Consequently,
\begin{equation}\label{eq:palatini_torsion_trace}
 T^s{}_{cd}=V_d\delta_c^{\,s}-V_c\delta_d^{\,s} .
\end{equation}
Taking the trace \(s=c\) and summing over \(c\) gives
\(V_d=4V_d-V_d=3V_d\), hence \(V_d=0\); equation
\eqref{eq:palatini_torsion_trace} then gives \(T^s{}_{cd}=0\).  Thus
\(T^a=0\) on the non-degenerate torsionless branch.  This statement is for
the spinless or vacuum sector.  If matter has a nonzero spin current, the
connection equation is instead
\(\epsilon_{abcd}T^a\wedge e^b=\mathcal J^{\mathrm{spin}}_{cd}\), and the
appropriate low-energy theory is Einstein--Cartan with torsion sourced by
spin.  The ordinary Einstein branch therefore requires
\(\mathcal J^{\mathrm{spin}}_\omega=0\) (or a controlled suppression) at the
matching scale.  The torsionless implication is also not automatic if the
full master pairing contains independent torsion-square or mixed terms; in
that case the additional terms must be included in the connection equation.
Likewise,
variation of the coframe gives
\begin{equation}\label{eq:palatini_coframe_variation}
 \delta_e S_{P}=\kappa_P\int_M\epsilon_{abcd}\,
 \delta e^a\wedge e^b\wedge R^{cd},
\end{equation}
which must be combined with the cosmological, higher-curvature, and matter
variations before it can be identified with an Einstein equation.

For the joint candidate, the common scalar generally makes the Palatini
coefficient position dependent. The distinction can be derived without
assuming a torsion ansatz. For a smooth positive function \(w\), put
\begin{equation}\label{eq:weighted_palatini_block}
 S_P[w,e,\omega]
 =\frac{\kappa_P}{2}\int_M w\,\epsilon_{abcd}
 e^a\wedge e^b\wedge R^{cd},
 \qquad E^a:=\sqrt w\,e^a.
\end{equation}
Holding \(e\) and \(w\) fixed while varying \(\omega\), integration by
parts gives
\begin{equation}\label{eq:weighted_palatini_variation}
 \begin{aligned}
 \delta_\omega S_P[w,e,\omega]
 &=-\frac{\kappa_P}{2}\int_M\epsilon_{abcd}
 D_\omega(we^a\wedge e^b)\wedge\delta\omega^{cd}\\
 &=-\kappa_P\int_M\epsilon_{abcd}
 \left(wT^a\wedge e^b
 +\frac12\dd w\wedge e^a\wedge e^b\right)
 \wedge\delta\omega^{cd}.
 \end{aligned}
\end{equation}
Since \(we^a\wedge e^b=E^a\wedge E^b\), the same algebraic inversion as in
\eqref{eq:palatini_torsion_components}--\eqref{eq:palatini_torsion_trace},
now applied to the non-degenerate coframe \(E\), shows that the spinless
connection equation is \(D_\omega E^a=0\). Expanding this identity yields
\begin{equation}\label{eq:weighted_palatini_torsion}
 0=D_\omega E^a
 =\sqrt w\left(T^a+\frac12\dd\log w\wedge e^a\right), \qquad T^a=\frac12e^a\wedge\dd\log w.
\end{equation}
Thus \(\omega\) is the Levi--Civita spin connection of the conformally
rescaled coframe \(E\), but it is generally not the torsionless connection
of the original coframe \(e\). The reduction to the ordinary Einstein
equation for the metric \(g_e\) therefore requires \(\dd w=0\), or a
specified approximation that controls the scalar gradient and the remaining
connection terms. Even if one imposes \(\omega=\omega(e)\) before variation,
the metric variation already displays the missing derivative terms:
\begin{equation}\label{eq:weighted_metric_variation}
 \frac{1}{\sqrt g}\frac{\delta}{\delta g^{\mu\nu}}
  \int_M\sqrt g\,wR(g)\,\dd^4x
 ={}wG_{\mu\nu} +\left(g_{\mu\nu}\Box-\nabla_\mu\nabla_\nu\right)w.
\end{equation}
Here \(w\) is held fixed in the metric variation. Eliminating the
independent connection from \eqref{eq:weighted_palatini_block} also produces
terms quadratic in \(\dd w\); it is not the same operation as imposing
\(\omega(e)\) at the outset. Consequently, the constant-coefficient
equations \eqref{eq:euclidean_einstein_eff} and
\eqref{eq:lorentzian_einstein_eff} describe a constant-scalar branch or a
controlled effective limit, rather than every solution of the coupled
weighted theory.

To display the remaining signs, first stay on the Euclidean slice used in
\eqref{eq:einstein_eff}.  In this subsection \(S_{\mathrm{mat},E}\) denotes
the total non-gravitational effective action, including the Yang--Mills,
scalar, and matter sectors.  Define the Euclidean stress tensor by
\begin{equation}\label{eq:euclidean_stress_tensor}
 T^{E}_{\mu\nu}:=\frac{2}{\sqrt g}
 \frac{\delta S_{\mathrm{mat},E}}{\delta g^{\mu\nu}} .
\end{equation}
The elementary identities
\begin{equation}\label{eq:metric_variation_identities}
 \delta\sqrt g=-\frac12\sqrt g\,g_{\mu\nu}\delta g^{\mu\nu},
 \qquad
 \delta R=R_{\mu\nu}\delta g^{\mu\nu}
 +g_{\mu\nu}\Box\delta g^{\mu\nu}
 -\nabla_\mu\nabla_\nu\delta g^{\mu\nu}
\end{equation}
and covariant integration by parts give
\begin{equation}\label{eq:EH_metric_variation}
 \delta\int_M\sqrt g\,R\,\dd^4x
 =\int_M\sqrt g\,G_{\mu\nu}\delta g^{\mu\nu}\,\dd^4x,
 \qquad
 G_{\mu\nu}:=R_{\mu\nu}-\frac12Rg_{\mu\nu}.
\end{equation}
Consequently, varying the complete Euclidean effective action, including
the matter term, yields
\begin{align}
 0={}&-\frac{1}{16\pi G_{\mathrm{eff}}}G_{\mu\nu}
 -\frac12\Lambda_{\mathrm{eff}}g_{\mu\nu}
 +\sum_i\alpha_i\mathcal H^{(i)}_{\mu\nu}
 +\frac12T^{E}_{\mu\nu}
 \label{eq:euclidean_metric_euler}\\
 G_{\mu\nu}
 &\quad+8\pi G_{\mathrm{eff}}\Lambda_{\mathrm{eff}}g_{\mu\nu}
 -16\pi G_{\mathrm{eff}}\sum_i\alpha_i\mathcal H^{(i)}_{\mu\nu}
 \notag\\
 &\quad=8\pi G_{\mathrm{eff}}T^{E}_{\mu\nu}.
 \label{eq:euclidean_einstein_eff}
\end{align}
The first displayed line is the direct variation; the following two lines are
the same equation after
multiplication by \(-16\pi G_{\mathrm{eff}}\).  It is therefore the precise
Euclidean statement associated with the sign convention in
\eqref{eq:einstein_eff}.  Here \(\Lambda_{\mathrm{eff}}\) is a vacuum-energy
density in the Euclidean action.  The curvature cosmological constant has
dimension two and is related, up to the sign fixed by the continuation, by
\(\Lambda_E=8\pi G_{\mathrm{eff}}\Lambda_{\mathrm{eff}}\); it must not be
identified with \(\Lambda_{\mathrm{eff}}\) itself.

The usual Lorentzian Einstein equation requires an additional analytic
continuation and a Lorentzian matter convention.  To make the continuation
explicit, choose the mostly-plus Lorentzian convention
\(g_L=-(e_L^0)^2+\sum_{j=1}^3(e_L^j)^2\) and the Wick map
\begin{equation}\label{eq:wick_map}
 \begin{gathered}
 e_E^4\longmapsto i e_L^0,
 e_E^j\longmapsto e_L^j\quad (j=1,2,3), \\
 g_E\longmapsto g_L,
 \sqrt{g_E}\,\dd^4x\longmapsto i\sqrt{-g_L}\,\dd^4x, SO(5)\longmapsto SO(1,4), R_E\longmapsto R_L.
\end{gathered}
\end{equation}
The volume multiplier in \eqref{eq:wick_map} includes an orientation and
contour convention. We take the oriented Euclidean volume in the order
\(e_E^4\wedge e_E^1\wedge e_E^2\wedge e_E^3\) and the Lorentzian volume
in the order \(e_L^0\wedge e_L^1\wedge e_L^2\wedge e_L^3\).
The declared map then multiplies the volume by \(i\).
If instead the Euclidean wedge order is \(1234\), the associated
orientation or contour Jacobian must also be reversed to retain this
convention. All Levi--Civita symbols are defined relative to the
chosen orientation; no additional sign is suppressed.
The last line uses the curvature convention transported by the complexified
coframe and spin connection; components with a time index acquire the
corresponding factors of \(i\). Writing \(\mathcal W\) for this continuation,
the relation between the path-integral weights is fixed by
\(S_L=i\mathcal W(S_E)\), so that
\(\exp[-\mathcal W(S_E)]=\exp(iS_L)\).
In particular, the Euclidean density
\(\Lambda_{\mathrm{eff}}-R_E/(16\pi G_{\mathrm{eff}})\)
continues to the Lorentzian density
\(R_L/(16\pi G_{\mathrm{eff}})-\Lambda_{\mathrm{eff}}\).
Thus this convention gives
\(\Lambda_L=8\pi G_{\mathrm{eff}}\Lambda_{\mathrm{eff}}\);
for unchanged real scalar curvature-square coefficients it gives
\(\bar\alpha_i=-\alpha_i\) at this continuation step.
Other real-form or signature conventions are equivalent after changing all
associated signs consistently.  The map is a continuation of the regulated
fields and boundary data; a formal substitution alone does not establish
Lorentzian hyperbolicity, causality, or a globally defined solution.  In
particular, the Euclidean $SO(5)/SO(4)$ round-sphere vacuum is not itself a
Lorentzian solution until this continuation and the relevant boundary
conditions have been supplied.  When the stated continuation exists, write
the continued action as
\begin{equation}\label{eq:lorentzian_effective_action}
 S_{L}=\int_M\sqrt{-g}\left[
 \frac{R-2\Lambda_L}{16\pi G_{\mathrm{eff}}}
 +\sum_i\bar\alpha_i I_i+\mathcal L_{\mathrm{nongrav},L}
 \right]\dd^4x,
\end{equation}
where \(\mathcal L_{\mathrm{nongrav},L}\) contains the continued
Yang--Mills, scalar, and matter terms, and where its action is
\(S_{\mathrm{nongrav},L}:=\int_M\sqrt{-g}\,\mathcal L_{\mathrm{nongrav},L}\,\dd^4x\).
Define
\begin{equation}\label{eq:lorentzian_stress_tensor}
 T^{L}_{\mu\nu}:=-\frac{2}{\sqrt{-g}}
 \frac{\delta S_{\mathrm{nongrav},L}}{\delta g^{\mu\nu}},
 \qquad
 \bar{\mathcal H}^{(i)}_{\mu\nu}:=\frac{1}{\sqrt{-g}}
 \frac{\delta}{\delta g^{\mu\nu}}
 \int_M\sqrt{-g}\,I_i\,\dd^4x .
\end{equation}
The Lorentzian Euler--Lagrange equation is then
\begin{equation}\label{eq:lorentzian_einstein_eff}
 G_{\mu\nu}+\Lambda_L g_{\mu\nu}
 +16\pi G_{\mathrm{eff}}\sum_i\bar\alpha_i
 \bar{\mathcal H}^{(i)}_{\mu\nu}
 =8\pi G_{\mathrm{eff}}T^{L}_{\mu\nu} .
\end{equation}
The barred coefficients include the specified Wick sign and any separately
 declared renormalization or matching changes. Thus the ordinary Einstein
 equation is recovered, with an explicit error estimate, in a controlled
 low-curvature regime.  A scale-based condition
that remains meaningful near an exact vacuum is the following.  Let $L$ be a
characteristic curvature length and suppose, for the displayed curvature
invariants, that \(\|\bar{\mathcal H}^{(i)}\|\leq C_iL^{-4}\) for fixed
dimensionless constants $C_i$.  Require
\begin{equation}\label{eq:einstein_recovery_condition}
 16\pi G_{\mathrm{eff}}
 \sum_i|\bar\alpha_i|C_iL^{-2}\leq\varepsilon,
 \qquad 0<\varepsilon\ll1 .
\end{equation}
Define the residual of the ordinary Einstein equation by
\begin{equation}\label{eq:einstein_recovery_residual}
 \mathscr R^{\mathrm E}_{\mu\nu}
 :=G_{\mu\nu}+\Lambda_Lg_{\mu\nu}
   -8\pi G_{\mathrm{eff}}T^L_{\mu\nu}.
\end{equation}
Equation~\eqref{eq:lorentzian_einstein_eff}, the triangle inequality, and
\eqref{eq:einstein_recovery_condition} give the quantitative bound
\begin{equation}\label{eq:einstein_recovery_error_bound}
 \left\|\mathscr R^{\mathrm E}\right\|
 \leq16\pi G_{\mathrm{eff}}
   \sum_i|\bar\alpha_i|\,\|\bar{\mathcal H}^{(i)}\|
 \leq\varepsilon L^{-2}.
\end{equation}
Equivalently, the total higher-curvature contribution is bounded by an
$\varepsilon$-fraction of a fixed leading curvature scale of order $L^{-2}$.
 This is a scale-separation condition, not a pointwise identity.  If
\(G+\Lambda_Lg=0\) exactly, no ratio with that tensor is defined; an exact
solution then requires \(\sum_i\bar\alpha_i\bar{\mathcal H}^{(i)}=0\), or a
constant part of this correction must be absorbed into the definition of
\(\Lambda_L\).
The continuation, the torsionless coframe branch, and the estimate
\eqref{eq:einstein_recovery_condition} define the domain and accuracy of the
recovery statement. They are not claims of global regularity and need not hold
for every solution of the unreduced equations. In particular, the
fixed-background connection calculation in Appendix~\ref{app:variation} does
not replace this metric/coframe variation; conversely, proving the local
variational identity does not require a global existence theory for all
solutions.

For the displayed quadratic-curvature basis, a sufficient local version of
the assumed Euler-tensor bound controls derivatives as well as curvature.
Fix a positive reference tensor norm on a compact observation region and
suppose
\begin{equation}\label{eq:curvature-derivative-scale-bounds}
 \|\mathrm{Rm}\|\leq c_0L^{-2},\qquad
 \|\nabla\mathrm{Rm}\|\leq c_1L^{-3},\qquad
 \|\nabla^2\mathrm{Rm}\|\leq c_2L^{-4}.
\end{equation}
Products of two curvatures and second derivatives of curvature are then
bounded by constants times \(L^{-4}\).  These are the terms appearing in
the quadratic-curvature Euler tensors, so the constants \(C_i\) above can
be chosen from \(c_0,c_1,c_2\) and the fixed contraction norms.  An
indefinite Lorentzian contraction is not used as a positive error norm.
Small \(\|\mathrm{Rm}\|\) alone does not control a rapidly varying
\(\nabla^2\mathrm{Rm}\); higher-derivative operators require corresponding
additional derivative estimates.

The conclusion of \eqref{eq:einstein_recovery_error_bound} is an equation
residual bound on the matched branch.  A bound on the distance between an
effective solution and an Einstein solution additionally requires common
admissible initial or boundary data, a stability estimate in a declared norm,
constraint propagation, and exclusion or treatment of additional
higher-derivative modes.  No such solution-distance bound follows from the
residual estimate alone.

\subsection{A positive Cartan-curvature realization}\label{sec:cartan_witness}

A concrete gravitational choice removes the need to leave the Einstein
coefficient as an unspecified algebraic insertion. Take the compact Cartan
pair \((SO(5),SO(4))\), fix \(\ell>0\) and \(g_{\mathrm c}>0\), and
use the defining real matrix representation. On an oriented orthonormal
frame bundle the local connection matrix is
\begin{equation}\label{eq:so5_cartan_matrix}
 \mathbb A_{\mathrm c}=
 \begin{pmatrix}
  \omega^a{}_{b}&\ell^{-1}e^a\\
  -\ell^{-1}e_b&0
 \end{pmatrix},\qquad a,b\in\{1,2,3,4\}.
\end{equation}
The matrix is skew symmetric, so its values belong to \(\mathfrak{so}(5)\).
The inclusion of \(\mathfrak{so}(4)\) is the upper-left block, and the
four off-diagonal components are the soldering form. The ordinary
transformation laws for \(\omega\) and \(e\) prove \(SO(4)\)-equivariance
and reproduction of vertical generators. Non-degeneracy of the soldering
form makes the map from the four horizontal directions an isomorphism onto
\(\mathfrak{so}(5)/\mathfrak{so}(4)\). Together with the six vertical
directions this verifies the Cartan isomorphism axiom. The matrix commutator
supplies all brackets and their Jacobi identities. This construction uses
the frame bundle and requires no global trivialization of its coframe.

Matrix multiplication of forms gives
\begin{equation}\label{eq:so5_curvature_matrix}
 \mathbb F_{\mathrm c}=
 \begin{pmatrix}
  R^a{}_{b}-\ell^{-2}e^a\wedge e_b&\ell^{-1}T^a\\
  -\ell^{-1}T_b&0
 \end{pmatrix},\qquad
 T^a=\dd e^a+\omega^a{}_{b}\wedge e^b.
\end{equation}
Let \(\star_e\) be the spacetime Hodge operator of
\(g_e=\delta_{ab}e^a\otimes e^b\). With \(I,J\in\{1,\ldots,5\}\),
define a single curvature norm
\begin{equation}\label{eq:so5_positive_action}
 S_{\mathrm c}[e,\omega]
 =\frac1{2g_{\mathrm c}^2}
 \int_M\sum_{I<J}F_{\mathrm c}^{IJ}\wedge\star_e F_{\mathrm c}^{IJ}.
\end{equation}
The Lie-algebra pairing is the positive multiple of the negative trace
form in the defining representation. Its norm, and hence the integrand in
\eqref{eq:so5_positive_action}, is nonnegative on the Euclidean slice.
The Hodge operator is part of the coframe-dependent data and must vary
when the coframe varies. The gauge transformations used here are those of
the declared Cartan isotropy group \(SO(4)\).

\begin{theorem}[Exact coefficients of a Cartan norm]
\label{thm:so5_coefficients}
Write \(R^{ab}=\frac12R^{ab}{}_{cd}e^c\wedge e^d\), set
\(R(\omega)=R^{ab}{}_{ab}\), and define
\(\tau^2=\sum_a|T^a|_{g_e}^2\). Then
\begin{equation}\label{eq:so5_expansion}
 \begin{aligned}
 S_{\mathrm c}
 =\frac1{2g_{\mathrm c}^2}\int_M
 \biggl[&\frac14 R^{ab}{}_{cd}R^{ab}{}_{cd}
 -\frac{R(\omega)}{\ell^2}
 +\frac6{\ell^4}+\frac{\tau^2}{\ell^2}\biggr]\vol_{g_e}.
 \end{aligned}
\end{equation}
On the torsionless restriction \(\omega=\omega(e)\), its coefficients
in \eqref{eq:einstein_eff} are
\begin{equation}\label{eq:so5_matching}
 G_{\mathrm{eff}}=\frac{g_{\mathrm c}^2\ell^2}{8\pi},
 \Lambda_{\mathrm{eff}}=\frac3{g_{\mathrm c}^2\ell^4}, \qquad \alpha_1=\alpha_2=0,
 \alpha_3=\frac1{8g_{\mathrm c}^2},
\end{equation}
in the unreduced curvature-invariant basis used there. The associated
Euclidean curvature cosmological constant obeys
\begin{equation}\label{eq:so5_coefficient_relation}
 \Lambda_E=\frac3{\ell^2},\qquad
 64\pi G_{\mathrm{eff}}\Lambda_E\alpha_3=3.
\end{equation}
\end{theorem}

\begin{proof}
The two-forms \(e^a\wedge e^b\), \(a<b\), form an orthonormal basis.
There are six such forms. Antisymmetry in each curvature index pair gives
\begin{equation}\label{eq:so5_contractions}
 \begin{gathered}
 \sum_{a<b}|R^{ab}|^2=\frac14
    \sum_{a,b,c,d}(R^{ab}{}_{cd})^2, \quad \sum_{a<b}\langle R^{ab},e^a\wedge e^b\rangle
   =\sum_{a<b}R^{ab}{}_{ab}=\frac12R(\omega), \\
 \sum_{a<b}|e^a\wedge e^b|^2=6.
\end{gathered}
\end{equation}
Expand each square
\(|R^{ab}-\ell^{-2}e^a\wedge e^b|^2\). Its cross term is
\(-2\ell^{-2}\langle R^{ab},e^a\wedge e^b\rangle\), whose sum is
\(-\ell^{-2}R(\omega)\). The \((a,5)\) components add
\(\ell^{-2}\tau^2\). These four contributions prove
\eqref{eq:so5_expansion}. Under the torsionless restriction the curvature
is Riemannian, and comparison of the coefficient of \(-R\) gives
\(1/(16\pi G_{\mathrm{eff}})=1/(2g_{\mathrm c}^2\ell^2)\).
The constant and curvature-square coefficients give the other entries of
\eqref{eq:so5_matching}. Substitution into
\(\Lambda_E=8\pi G_{\mathrm{eff}}\Lambda_{\mathrm{eff}}\) and then into
\(64\pi G_{\mathrm{eff}}\Lambda_E\alpha_3\) proves
\eqref{eq:so5_coefficient_relation}.
\end{proof}

The round four-sphere of radius \(\ell\) gives an exact Euclidean
configuration with \(T^a=0\) and
\(R^{ab}=\ell^{-2}e^a\wedge e^b\). Thus \(\mathbb F_{\mathrm c}=0\)
and \(S_{\mathrm c}=0\). Every first variation vanishes: both the variation
of the curvature and that of the Hodge operator occur multiplied by at
least one curvature factor. This configuration is a minimum of the
positive action and has \(R_{\mu\nu}=3\ell^{-2}g_{\mu\nu}\).
It supplies an explicit Einstein vacuum of the Euclidean example.

For general configurations, imposing \(\omega=\omega(e)\) before variation
defines a restricted metric theory. It is not equivalent without further
analysis to varying the independent connection in
\eqref{eq:so5_positive_action}: the curvature-square and torsion-square
terms contribute to that connection equation. The existence of the round
vacuum proves neither uniqueness of the selected phase nor suppression of
all torsional fluctuations.

The coefficient relation also exposes a scale restriction. In the metric
equation, \(16\pi G_{\mathrm{eff}}\alpha_3=\ell^2/4\). For fields
with curvature and derivatives characterized by a length \(L\), the
curvature-square correction has the relative derivative-expansion scale
\(\ell^2/L^2\). The round vacuum itself has curvature scale \(\ell^{-2}\);
its stationarity does not imply a small higher-derivative correction for
arbitrary perturbations. An independently justified vacuum-energy mechanism
would be needed to separate these two scales. Additional matter thresholds
or independent finite counterterms can also change
\eqref{eq:so5_coefficient_relation}. In four dimensions the Euler density
allows a change of curvature-invariant basis, so the relation is stated in
the specified basis and is not by itself an invariant scattering prediction.

This gravitational example belongs to the established Cartan and
gauge-geometric setting \cite{Sharpe1997,MacDowell1977}. Its algebra, pairing,
and coefficients are explicit inputs and consequences. The next construction
places this Cartan block and the three Standard Model gauge factors in one
specified master system and makes the remaining selection assumptions
explicit.

\subsection{A joint microscopic candidate with one order parameter}
\label{sec:joint_candidate}

The phrase ``one microscopic model'' has a precise dimension constraint in
Cartan geometry. Let
\begin{equation}\label{eq:joint_candidate_groups}
 \begin{gathered}
 G_{\mathrm{SM}}:=SU(3)_c\times SU(2)_L\times U(1)_Y, \quad \widetilde G_0:=SO(5)\times G_{\mathrm{SM}}, \\
 H_0:=SO(4)\times G_{\mathrm{SM}}.
\end{gathered}
\end{equation}
Then
\begin{equation}\label{eq:joint_candidate_dimensions}
 \begin{gathered}
 \dim\widetilde G_0=10+8+3+1=22, \quad \dim H_0=6+8+3+1=18, \\
 \dim(\widetilde G_0/H_0)=4.
\end{gathered}
\end{equation}
The quotient dimension is therefore the dimension of the spacetime
manifold. This condition rules out simply choosing a larger group whose
quotient has many extra directions and then silently identifying all of them
with a four-dimensional coframe.

Let \(\Gamma_0\) denote the full master-data package
\eqref{eq:master_data_package} obtained by supplementing
\((\widetilde G_0,H_0)\) with the specified principal bundle,
representations, invariant pairing, order-parameter map, reference measure,
regularization, mobility, and information data.  It is an explicit candidate
witness for the coupled construction, not a selected minimizer of the
selection problem in Section~\ref{sec:selection}.  Accordingly,
\(\Mob_{\Gamma_0}\) below denotes the tangent mobility induced by that entire
package, including its gauge fixing or quotient prescription.

The group \(G_{\mathrm{SM}}\), the hypercharge normalization, and the
one-generation representation displayed below are prescribed inputs in this
candidate.  They are included to exhibit one common, well-typed realization
and are not outputs of the minimization problem in
Section~\ref{sec:selection}.  Moreover, the Lie algebra is a direct product:
the candidate is coupled through the shared scalar and mobility data, but it
is not a proof of an algebraically indecomposable master algebra.  The
no-factorization test in Definition~\ref{def:irreducible} remains an
additional requirement.

On a principal \(H_0\)-bundle, use the single Cartan-type master field
\begin{equation}\label{eq:joint_master_connection}
 \mathbb A_0
 =\left(
 \begin{pmatrix}
  \omega^a{}_{b}&\ell^{-1}e^a\\
  -\ell^{-1}e_b&0
 \end{pmatrix},\ A
 \right),
 \qquad
 A=A^AT_A\in\Omega^1(M,\mathfrak g_{\mathrm{SM}}).
\end{equation}
The first entry is an \(\mathfrak{so}(5)\)-valued Cartan connection of
type \(SO(5)/SO(4)\); its displayed
matrix is the descended vector-representation expression.  The
\(\operatorname{Spin}(4)\) lift is included so that spinor matter can be
defined globally; if no spin lift exists, only the bosonic Cartan block is
available.  The second entry is the internal connection. Its
curvature is the single ordered tuple
\begin{equation}\label{eq:joint_master_curvature}
 \mathbb F_0
 =\left(
 R^{ab}-\ell^{-2}e^a\wedge e^b,\ \ell^{-1}T^a,\ F^A
 \right),
 \qquad
 F^A=\dd A^A+\frac12f_{BC}{}^A A^B\wedge A^C.
\end{equation}
All three entries are components of one connection; they are not three
independently postulated actions.

To make the coupling between the two geometric blocks explicit, introduce a
dimensionless scalar coordinate \(\sigma\), use
\begin{equation}\label{eq:joint_scalar_weight}
 w(\sigma):=\exp(-\alpha_\sigma\sigma)>0,
 \qquad \alpha_\sigma\in\R,
\end{equation}
and let \(\Phi_H\) be a scalar in the representation
\((\mathbf 1,\mathbf 2)_{1/2}\) of \(G_{\mathrm{SM}}\). The scalar \(\sigma\)
 is a shared master coordinate: the same function \(w(\sigma)\) multiplies
 the Cartan and internal curvature blocks. With \(\mathbf F_{\mathrm{joint}}\)
denoting the tuple consisting of \(\mathbb F_0,D\Phi_H,\dd\sigma,
\mathfrak U_H,D\Psi\), define the one-norm action by
\begin{equation}\label{eq:joint_one_norm}
\Scal_{\mathrm{joint}}
:=\frac12\int_M
\left\langle\mathbf F_{\mathrm{joint}},
\mathbf h_{\mathrm{joint}}(\sigma)
\mathbf F_{\mathrm{joint}}\right\rangle\vol_{g_e}.
\end{equation}
The prefactor \(1/2\) is fixed by the master normalization.
Let \(T\) embed the displayed joint tuple into the extended master tuple,
including the reference-scale factors in
\eqref{eq:master_supercurvature}. With \(T^*\) denoting the adjoint
for the background fiber pairings, set
\begin{equation}\label{eq:joint_pairing_pullback}
 \mathbf h_{\mathrm{joint}}
 =\tfrac12 T^*\mathbf h T.
\end{equation}
Thus
\(\tfrac12\langle U,\mathbf h_{\mathrm{joint}}U\rangle
 =\tfrac14\langle TU,\mathbf h TU\rangle\).
When the component scales coincide, this is one half of the
restricted master pairing. Equation~\eqref{eq:joint_one_norm} is
therefore the corresponding restriction of \eqref{eq:master_action}.
The final
matter term below is shorthand for the regularized fermionic block
contraction contained in the same extended pairing; it is not an additional
primitive action.
The following displayed form fixes the relevant blocks and their
normalization:
\begin{align}
 \Scal_{\mathrm{joint}}
 ={}&\frac{1}{2g_{\mathrm c}^2}\int_Mw(\sigma)
 \left[\sum_{a<b}F_{\mathrm c}^{ab}\wedge\star_eF_{\mathrm c}^{ab}
 +\sum_aF_{\mathrm c}^{a5}\wedge\star_eF_{\mathrm c}^{a5}\right]
 \notag\\
 &+\frac12\int_Mw(\sigma)\,\kappa_{AB}F^A\wedge\star_eF^B
 +\frac12\int_M\left[
 |D\Phi_H|^2+f_\sigma^2|\dd\sigma|^2
 \right.\notag\\
 &\qquad\left.
 +|\mathfrak U_H(\Phi_H,\sigma)|^2\right]\vol_{g_e}
 \notag\\
 &+\Scal_{\mathrm{matter}}[\Psi;\mathbb A_0,\Phi_H,\sigma,
 \mu_{\mathrm{info}}].
 \label{eq:joint_expanded_action}
\end{align}
Here \(F_{\mathrm c}^{ab}=R^{ab}-\ell^{-2}e^a\wedge e^b\) and
\(F_{\mathrm c}^{a5}=\ell^{-1}T^a\). The last line is included as a
component of the extended norm after the fermionic regularization; it is not
an independently added fourth action. The internal bilinear form
\(\kappa_{AB}\) is positive on the Euclidean residual sector. The explicit
choice
\begin{equation}\label{eq:joint_order_potential}
 \mathfrak U_H(\Phi_H,\sigma)
 =\sqrt{\lambda_H}\left(\Phi_H^\dagger\Phi_H-\frac{v_H^2}{2}\right)
 \end{equation}
with \(\lambda_H>0\) produces a quartic component
\(\frac12|\mathfrak U_H|^2\) bounded below. Here
\(f_\sigma>0\) is a reference mass scale for the dimensionless coordinate
\(\sigma\); setting \(f_\sigma=1\) is allowed only after declaring a fully
nondimensionalized convention.  The parameters \(\lambda_H,v_H\) are
selected microscopic data at this stage.

The same \(\sigma\) prevents a decomposition into two independent
functionals. For example, differentiation
of \eqref{eq:joint_expanded_action} gives
\begin{equation}\label{eq:joint_nonfactorization_derivative}
 \frac{\partial}{\partial\sigma}
 \frac{\delta^2\Scal_{\mathrm{joint}}}
 {\delta F_{\mathrm c}\,\delta F_{\mathrm c}}
 =-\alpha_\sigma w(\sigma)\,\frac{1}{g_{\mathrm c}^2},
 \qquad
 \frac{\partial}{\partial\sigma}
 \frac{\delta^2\Scal_{\mathrm{joint}}}
 {\delta F^A\,\delta F^B}
 =-\alpha_\sigma w(\sigma)\,\kappa_{AB}.
\end{equation}
The displayed factors use the standard form-Hessian normalization in
\eqref{eq:joint_expanded_action}; fixed form-index contractions are
understood. These derivatives would vanish for a sum of a gravitational functional, an
internal functional, and a separate scalar functional. A field-dependent
rescaling that removes \(w\) from one block transfers the coupling to the
derivative terms, so it does not produce two independent stochastic systems.
The candidate is therefore one coupled master system whenever
\(\alpha_\sigma\ne0\)
and the shared coordinate is retained. A full proof of irreducibility in a
continuum realization still requires the no-factorization test in
Definition~\ref{def:irreducible} after gauge fixing and regularization.

The stochastic law uses one mobility on the complete coordinate vector. In
the finite-dimensional affine realization of the candidate, let
\(\mathbb B_{\Gamma_0}\) be the complete reversible It\^o drift obtained
from \eqref{eq:master_complete_drift} by replacing the master action, the
contravariant mobility, and the reference density with those of
\(\Gamma_0\). With the field-space noise frame of
\eqref{eq:noise_frame_covariance}, the law is
\begin{equation}\label{eq:joint_stochastic_law}
 \dd\mathbb X_t={}\mathbb B_{\Gamma_0}(\mathbb X_t)\,\dd t +\sqrt{2\theta}\,
 \Mob_{\Gamma_0,\mathbb G}^{1/2}(\mathbb X_t)
 \mathcal E_{\mathbb X_t}\,\dd W_t .
\end{equation}
In these coordinates, if the reference measure is
\(m_{\nu,\Gamma_0}(x)\,\dd x\), then
\begin{equation}\label{eq:joint_complete_drift}
 \mathbb B_{\Gamma_0}^i
 =-M_{\Gamma_0}^{ij}\partial_j\Scal_{\mathrm{joint}}
 +\theta m_{\nu,\Gamma_0}^{-1}
 \partial_j\!\left(m_{\nu,\Gamma_0}M_{\Gamma_0}^{ij}\right).
\end{equation}
The second term vanishes for constant mobility and a flat reference
density; otherwise it is part of the drift that enters the path cost and
the equilibrium equation. The composite noise coefficient has coordinate
covariance \(2\theta M_{\Gamma_0}\); its Hilbert-space realization requires
the admissibility conditions stated for \eqref{eq:master_sde}.
The covariance is allowed to contain gravitational, internal, and scalar
blocks. It must be symmetric and nonnegative; in a two-block regulator the
 condition is the Schur complement inequality, provided that
 \(\mathbb M_c\) is strictly positive on the retained gravitational range:
\begin{equation}\label{eq:joint_mobility_schur}
 \mathbb M_K-C^*\mathbb M_c^{-1}C\succeq0.
\end{equation}
If \(\mathbb M_c\) is only nonnegative, the ordinary inverse in this display
is replaced by the Moore--Penrose inverse and the corresponding range
condition is imposed.
Thus the action, the mobility, the Wiener process, and the path cost belong
to the same specified model.

For completeness, the left-handed matter content of one anomaly-free
generation may be chosen as
\begin{equation}\label{eq:one_generation_representation}
 \begin{gathered}
 Q_L=(\mathbf3,\mathbf2)_{1/6},
 u^c=(\overline{\mathbf3},\mathbf1)_{-2/3}, \quad d^c=(\overline{\mathbf3},\mathbf1)_{1/3},
 L_L=(\mathbf1,\mathbf2)_{-1/2}, \\
 e^c=(\mathbf1,\mathbf1)_{1}.
\end{gathered}
\end{equation}
with an optional neutral \(\nu^c=(\mathbf1,\mathbf1)_0\). The anomaly
calculations use the left-handed convention. With
\(T(\mathbf3)=T(\mathbf2)=1/2\),
\begin{align}
 \mathcal A_{SU(3)^3}&=2-1-1=0,\notag\\
 \mathcal A_{SU(3)^2U(1)}&=2\left(\frac16\right)\frac12
 -\frac23\frac12+\frac13\frac12=0,\notag\\
 \mathcal A_{SU(2)^2U(1)}&=3\left(\frac16\right)\frac12
 -\frac12\frac12=0,\notag\\
 \mathcal A_{\mathrm{grav}^2U(1)}&=6\left(\frac16\right)
 +3\left(-\frac23\right)+3\left(\frac13\right)
 +2\left(-\frac12\right)+1=0,\notag\\
 \mathcal A_{U(1)^3}&=6\left(\frac16\right)^3
 +3\left(-\frac23\right)^3+3\left(\frac13\right)^3
 +2\left(-\frac12\right)^3+1=0.
 \label{eq:joint_anomaly_cancellation}
\end{align}
There are four \(SU(2)\) doublets after color multiplicity is counted, so
the global Witten anomaly is absent. This verifies consistency of the
displayed residual representation; it does not derive the representation
from the master algebra.

Suppose a homogeneous value \(\sigma_*\) is selected by a specified
stabilization or boundary condition, and write \(w_*=w(\sigma_*)\).
On this constant-scalar, torsionless branch, the explicit Cartan expansion
and the internal kinetic term give, at tree level,
\begin{equation}\label{eq:joint_tree_matching}
 \frac{1}{16\pi G_{\mathrm{eff}}}
 =\frac{w_*}{2g_{\mathrm c}^2\ell^2},
 \qquad
 g_a^{-2}=w_*\kappa_a,
 \qquad
 \alpha_3=\frac{w_*}{8g_{\mathrm c}^2}.
\end{equation}
These equalities identify coefficients in a restricted homogeneous
background; they are not the field equations for an arbitrary varying
\(\sigma\). In particular, when \(\dd\sigma\ne0\),
\eqref{eq:weighted_palatini_torsion} supplies a nonzero connection
response and the coframe equation contains scalar-derivative terms.
Consequently,
\begin{equation}\label{eq:joint_structural_matching}
 G_{\mathrm{eff}}g_a^{-2}
 =\frac{g_{\mathrm c}^2\ell^2\kappa_a}{8\pi},
 \qquad
 64\pi G_{\mathrm{eff}}\Lambda_E\alpha_3=3,
 \qquad \Lambda_E=\frac3{\ell^2}.
\end{equation}
The first relation is independent of the shared order-parameter value
\(\sigma_*\) at tree level. It becomes a physical prediction only if
\(g_{\mathrm c},\ell,\kappa_a\) are fixed by the same selection problem
and if loop, threshold, and basis corrections are computed. Writing the
one-loop and threshold terms as \(\Delta_a\) and \(\Delta_G\), the measured
quantities obey instead
\begin{equation}\label{eq:joint_matching_with_corrections}
 g_a^{-2}=w_*\kappa_a+\Delta_a,
 \qquad
 G_{\mathrm{eff}}^{-1}
 =\frac{8\pi w_*}{g_{\mathrm c}^2\ell^2}+\Delta_G.
\end{equation}
These correction terms are part of the calculation required for a numerical
prediction.

Section~\ref{subsec:mother22-orbit} completes a concrete orbital recovery
test on the specified torsionless, scalar-decoupled stationary sector.
It retains the curvature-square coefficient inherited from the Cartan
norm, verifies its exact cancellation on the constructed Einstein
exterior, and derives the test-body orbit from the same matter metric.
The zero-vacuum-energy matching gives the standard periapsis advance;
the unmodified Cartan constant gives an additional cosmological term.
Thus the matching assumptions remain visible in the observable itself.

The internal group and representation in \eqref{eq:joint_candidate_groups}
and \eqref{eq:one_generation_representation} are explicit inputs of this
candidate witness. To claim that they are predicted, the minimization over a
candidate class must select this \(\Gamma_0\) uniquely up to gauge and field
redefinitions. The candidate therefore proves existence of a single
well-typed coupled realization; it does not by itself prove uniqueness,
ultraviolet completeness, or a parameter-free Standard Model.

\subsubsection{The scalar equation and confinement of its constant mode}
\label{subsec:joint_scalar_confinement}

The common positive weight couples the curvature blocks, but positivity
alone does not confine the shared scalar. This point is relevant both to
the classical vacuum and to the equilibrium construction. Work first on a
smooth connected closed Riemannian four-manifold, keep the coframe fixed
while varying \(\sigma\), and consider the bosonic action with the auxiliary
map \eqref{eq:joint_order_potential}. Define the nonnegative curvature
density
\begin{equation}\label{eq:joint_curvature_density}
 \mathcal K(e,\omega,A)
 :=\frac{1}{2g_{\mathrm c}^2}
       \sum_{I<J}|F_{\mathrm c}^{IJ}|_{g_e}^2
   +\frac12\kappa_{AB}
       \langle F^A,F^B\rangle_{g_e}.
\end{equation}
Thus the part depending on \(\sigma\) is
\(\int_M[w(\sigma)\mathcal K+
\frac12f_\sigma^2|\dd\sigma|^2]\vol_{g_e}\).
For a real test function \(\eta\), the two variations are
\begin{equation}\label{eq:joint_scalar_first_variation}
 \begin{aligned}
 \delta_\eta\!\int_M w(\sigma)\mathcal K\,\vol_{g_e}
   &=-\alpha_\sigma\int_M\eta w(\sigma)\mathcal K\,\vol_{g_e},\\
 \delta_\eta\!\int_M\tfrac12f_\sigma^2|\dd\sigma|^2\vol_{g_e}
   &=-f_\sigma^2\int_M\eta\Delta_g\sigma\,\vol_{g_e}.
 \end{aligned}
\end{equation}
There is no derivative of \eqref{eq:joint_order_potential} with respect to
\(\sigma\). Therefore the scalar Euler equation is
\begin{equation}\label{eq:joint_scalar_euler}
 -f_\sigma^2\Delta_g\sigma-\alpha_\sigma w(\sigma)\mathcal K=0.
\end{equation}
Integration over \(M\) removes the Laplacian. If \(\alpha_\sigma\ne0\), it gives
\(\int_Mw(\sigma)\mathcal K\,\vol_{g_e}=0\). Since \(w>0\) and
\(\mathcal K\ge0\), smoothness implies \(\mathcal K=0\) everywhere.
Positive definiteness of the curvature pairings then gives
\(F_{\mathrm c}=0\) and \(F=0\).
Equation \eqref{eq:joint_scalar_euler} reduces to
\(\Delta_g\sigma=0\); multiplication by \(\sigma\) and integration by parts
give \(\int_M|\dd\sigma|^2\vol_{g_e}=0\), so \(\sigma\) is constant.
A nonzero scalar-dependent matter source, a boundary flux, or an additional
scalar potential changes this argument and must appear explicitly in the
scalar equation. A prescribed constant \(\sigma_*\) is consequently not an
arbitrary solution with nonzero master-curvature density
\(\mathcal K\) in the unstabilized closed bosonic model.
This does not force the Riemann curvature of the coframe metric to vanish:
\(F_{\mathrm c}=0\) permits
\(R^{ab}=\ell^{-2}e^a\wedge e^b\), as on the round-sphere branch.

The same omission obstructs the simplest Gibbs construction. In a regulator
that retains the constant scalar mode, write
\(\sigma=s+\sigma_\perp\), with
\(\int_M\sigma_\perp\vol_{g_e}=0\). At fixed values of the other regulated
coordinates,
\begin{equation}\label{eq:joint_unconfined_scalar_mode}
 \Scal_{\mathrm{joint}}(s)
 =e^{-\alpha_\sigma s}C+\Scal_0,\qquad
 C:=\int_Me^{-\alpha_\sigma\sigma_\perp}\mathcal K\,\vol_{g_e}\ge0,
\end{equation}
where \(\Scal_0\) is independent of \(s\) in this bosonic calculation.
For \(\alpha_\sigma\ne0\), along \(\alpha_\sigma s\to+\infty\), the Gibbs integrand tends to
\(\exp(-\Scal_0/\theta)>0\). Hence its integral over
the Lebesgue variable \(s\) diverges. For \(\alpha_\sigma=0\) it is independent of
\(s\) and diverges as well. With a product reference measure, Tonelli's
theorem extends this divergence to the full regulated partition function
whenever the remaining finite-action coordinates have positive measure.
This conclusion is specific to the stated unconfined reference measure;
a prescribed confining reference density is additional model data.

An explicit bosonic modification within the same extended-norm construction
is to enlarge its algebraic auxiliary fiber and replace the displayed map by
\begin{equation}\label{eq:joint_stabilized_auxiliary}
 \mathfrak U_H^{\mathrm{stab}}(\Phi_H,\sigma)
 :=
 \begin{pmatrix}
 \sqrt{\lambda_H}
       (\Phi_H^\dagger\Phi_H-v_H^2/2)\\
 m_\sigma f_\sigma(\sigma-\sigma_0)
 \end{pmatrix},
 \qquad m_\sigma>0.
\end{equation}
Both entries have mass dimension two; \(m_\sigma\) and \(f_\sigma\) have
mass dimension one, and \(\sigma_0\) is dimensionless.
This declares new microscopic data rather than inferring a potential from
the weight \(w\). The same single squared norm now contains
\(\frac12m_\sigma^2f_\sigma^2(\sigma-\sigma_0)^2\), and the scalar equation
becomes
\begin{equation}\label{eq:joint_stabilized_scalar_euler}
 -f_\sigma^2\Delta_g\sigma
 -\alpha_\sigma w(\sigma)\mathcal K
 +m_\sigma^2f_\sigma^2(\sigma-\sigma_0)=0.
\end{equation}
This additional force can balance the curvature source. It does not prove
existence of a solution of the coupled coframe and connection equations.

\begin{theorem}[Fixed-background stabilized scalar]
\label{thm:fixed_background_scalar}
Let $(M,g)$ be a smooth connected closed Riemannian manifold, let
$\mathcal K\in C^\infty(M)$ be nonnegative, and let $f_\sigma,m_\sigma>0$,
$\alpha_\sigma,\sigma_0\in\mathbb R$ be fixed. With $\Delta_g=\operatorname{div}_g
\operatorname{grad}_g$, equation~\eqref{eq:joint_stabilized_scalar_euler}
has exactly one smooth solution. It is the unique finite-energy minimizer
of the fixed-background scalar action
\begin{equation}\label{eq:scalar_stabilized_functional}
 J_\sigma[\sigma]=\int_M\left[
 \frac{f_\sigma^2}{2}|\nabla\sigma|^2+
 \frac{m_\sigma^2f_\sigma^2}{2}(\sigma-\sigma_0)^2+
 \mathcal K e^{-\alpha_\sigma\sigma}\right]\vol_g.
\end{equation}
For $\alpha_\sigma=0$ the solution is $\sigma=\sigma_0$. For $\alpha_\sigma\ne0$, put
\begin{equation}\label{eq:scalar_rescaled_equation}
 u=\alpha_\sigma(\sigma-\sigma_0),\qquad
 a=\frac{\alpha_\sigma^2e^{-\alpha_\sigma\sigma_0}}{f_\sigma^2}\mathcal K,
 \qquad (-\Delta_g+m_\sigma^2)u=ae^{-u}.
\end{equation}
Then
\begin{equation}\label{eq:scalar_barrier_bound}
 0\le u\le b,\qquad
 b e^b=\frac{\|a\|_\infty}{m_\sigma^2},\quad b\ge0.
\end{equation}
Equivalently $b=W_0(\|a\|_\infty/m_\sigma^2)$, where $W_0$ is the
nonnegative inverse of $z\mapsto ze^z$. If $\mathcal K\not\equiv0$, then
$u>0$. For $\alpha_\sigma\ne0$, the solution is constant if and only if
$\mathcal K$ is constant.
\end{theorem}

\begin{proof}
The case $\alpha_\sigma=0$ follows by testing
$(-\Delta_g+m_\sigma^2)(\sigma-\sigma_0)=0$ with
$\sigma-\sigma_0$. Suppose $\alpha_\sigma\ne0$. The substitution in
\eqref{eq:scalar_rescaled_equation} gives the stated equation. Define on
$H^1(M)$ the extended nonnegative functional
\begin{equation}\label{eq:expanded_display_001}
 E[u]=\int_M\left[\frac12|\nabla u|^2+
                  \frac{m_\sigma^2}{2}u^2+ae^{-u}\right]\vol_g.
\end{equation}
It is finite at zero and coercive in $H^1(M)$. For
$\phi_x(t)=m_\sigma^2t^2/2+a(x)e^{-t}$, one has
$\phi_x'(t)<0$ for $t<0$, while for $t>b$,
\begin{equation}\label{eq:expanded_display_002}
\phi_x'(t)=m_\sigma^2t-a(x)e^{-t}
 \ge m_\sigma^2b-\|a\|_\infty e^{-b}=0.
\end{equation}
The truncation $T(t)=\min\{b,\max\{0,t\}\}$ therefore decreases the
potential pointwise and, being $1$-Lipschitz, does not increase the
gradient energy. Replace a minimizing sequence by its truncations.
Weak compactness in $H^1$, compactness in $L^2$, and passage to an
almost-everywhere convergent subsequence give a limit $u$ with $0\le u\le b$.
Weak lower semicontinuity of the quadratic energy and Fatou's lemma for
the exponential term show that $u$ minimizes $E$. Since truncation decreases
$E$ on its entire domain, this is an unrestricted minimizer.

For every smooth test function $\eta$, boundedness of $u$ and $\eta$
justifies differentiating $E[u+t\eta]$ under the integral. Its first
variation is
\begin{equation}\label{eq:expanded_display_003}
\int_M\left[\langle\nabla u,\nabla\eta\rangle+
          m_\sigma^2u\eta-ae^{-u}\eta\right]\vol_g=0.
\end{equation}
The right-hand side of the weak equation is bounded. Elliptic regularity
first gives $u\in W^{2,p}(M)$ for every finite $p$, and then smoothness by
Sobolev embedding and bootstrapping. If $u,v$ are two smooth solutions,
subtract their equations and test with $u-v$ to obtain
\begin{equation}\label{eq:expanded_display_004}
\int_M\left[|\nabla(u-v)|^2+m_\sigma^2(u-v)^2\right]\vol_g
 =\int_M a(e^{-u}-e^{-v})(u-v)\vol_g\le0.
\end{equation}
Thus $u=v$. Strict convexity gives uniqueness of the energy minimizer,
and $J_\sigma=(f_\sigma^2/\alpha_\sigma^2)E$ under the substitution.
The strong maximum principle gives $u>0$ if $a\not\equiv0$.
Finally a constant $u$ satisfies $a(x)=m_\sigma^2ue^u$, so $a$ must be
constant. Conversely, constant $a$ has the unique constant solution
$u=W_0(a/m_\sigma^2)$.
\end{proof}

The fixed-background second variation at this solution is
\begin{equation}\label{eq:scalar_hessian_bound}
 \begin{aligned}
 \delta^2J_\sigma[\eta,\eta]
 &=\int_M\left[f_\sigma^2|\nabla\eta|^2+
 \left(m_\sigma^2f_\sigma^2+
       \alpha_\sigma^2\mathcal K e^{-\alpha_\sigma\sigma_*}\right)\eta^2\right]\vol_g\\
 &\ge m_\sigma^2f_\sigma^2\|\eta\|_{L^2(g)}^2.
 \end{aligned}
\end{equation}
Hence the canonically normalized scalar block has operator
\begin{equation}\label{eq:scalar_canonical_hessian}
 H_\sigma=-\Delta_g+m_\sigma^2+
       \frac{\alpha_\sigma^2\mathcal K e^{-\alpha_\sigma\sigma_*}}{f_\sigma^2}
 \succeq m_\sigma^2I.
\end{equation}
For constant $\mathcal K$ and $\alpha_\sigma\ne0$, the squared scalar mass in this
block is $m_\sigma^2(1+u_*)$. For variable $\mathcal K$, the solution and
the added multiplication potential are generally spatially variable;
a prescribed constant $\sigma_*$ is then not the exact scalar solution.
These conclusions concern the scalar at fixed coframe and connection.
They do not establish a solution of the coupled field equations or a lower
bound for the full Hessian after mixing with the other fields.

For the constant mode, nonnegativity of the other bosonic norm components
gives a direct integrability estimate. Let
\(V_g:=\int_M\vol_{g_e}>0\). The zero-mean property of
\(\sigma_\perp\) removes the mixed term in the potential, and consequently
\begin{equation}\label{eq:joint_scalar_zero_mode_bound}
 \begin{aligned}
 \Scal_{\mathrm{joint}}^{\mathrm{stab}}
 &\ge \frac{m_\sigma^2f_\sigma^2}{2}
    \left[V_g(s-\sigma_0)^2
          +\|\sigma_\perp\|_{L^2(g_e)}^2\right],\\
 \int_{\R}e^{-\Scal_{\mathrm{joint}}^{\mathrm{stab}}/\theta}\,\dd s
 &\le
 \left(\frac{2\pi\theta}
 {m_\sigma^2f_\sigma^2V_g}\right)^{1/2}
 \exp\!\left[-\frac{m_\sigma^2f_\sigma^2}{2\theta}
                 \|\sigma_\perp\|_{L^2(g_e)}^2\right].
 \end{aligned}
\end{equation}
Thus the modification removes this particular scalar zero-mode divergence
at fixed geometry. Controlling the gauge quotient, degenerate coframes,
the remaining field coordinates, a fermion determinant, and the continuum
limit still requires separate estimates. In particular,
\eqref{eq:joint_scalar_zero_mode_bound} is not a construction of a
four-dimensional interacting field measure. The tree-level curvature
identities \eqref{eq:joint_tree_matching} are unchanged at a prescribed
constant scalar value. If that value differs from \(\sigma_0\), the new
potential contributes to the vacuum energy; the cosmological relation
\eqref{eq:joint_structural_matching} then refers only to the Cartan
curvature contribution and must be corrected for this added energy.

\subsection{Inertia, gravitation, and the absence of ordinary material shielding}
\label{subsec:inertia_gravity_shielding}

The controlled recovery theorem identifies the low-energy gravitational field
equation under its stated matching hypotheses.  We now distinguish its
physical interpretation from the stronger, still conditional claim that a
microscopic equilibrium principle has derived the origin of the selected
geometry.  Let \(e_*^a{}_{\mu}\) be a non-degenerate Lorentzian coframe on
the selected low-energy branch, and define
\begin{equation}\label{eq:selected_effective_metric}
 g^*_{\mu\nu}
 :=\eta_{ab}e_*^a{}_{\mu}e_*^b{}_{\nu}.
\end{equation}
The asterisk records the branch under discussion.  Equation
\eqref{eq:selected_effective_metric} is a coframe representation of its
metric; by itself it does not prove that a global equilibrium problem has
selected \(e_*\) from all admissible coframes.

\subsubsection{Universal coupling and free motion}
Assume that ordinary low-energy matter fields \(\psi^A\) have the covariant
action
\begin{equation}\label{eq:universal_matter_coupling}
 S_{\mathrm{m}}[g^*,\psi]
 =\int_M\mathcal L_{\mathrm{m}}
   \bigl(g^*,\psi,\nabla^{(g^*)}\psi\bigr)\,
   \sqrt{-g^*}\,\dd^4x,
\end{equation}
with no fixed, non-covariant background that exchanges energy--momentum with
the matter sector.  Equivalently, one may use
\(S_{\mathrm{m}}[e_*,\omega_*,\psi]\) on the torsionless branch, on which
\(\omega_*\) is the Levi--Civita spin connection of \(e_*\).  Fix the
stress-tensor convention by
\begin{equation}\label{eq:stress_tensor_definition}
 \delta S_{\mathrm{m}}
 =\frac12\int_M\sqrt{-g^*}\,T^{\mu\nu}\,
       \delta g^*_{\mu\nu}\,\dd^4x
  +\int_M E_A\,\delta\psi^A\,\dd^4x.
\end{equation}
For a compactly supported infinitesimal diffeomorphism generated by
\(\zeta^\mu\), covariance gives
\(\delta_\zeta g^*_{\mu\nu}=2\nabla^{(g^*)}_{(\mu}\zeta_{\nu)}\) and
\(\delta_\zeta\psi^A=\mathcal L_\zeta\psi^A\).  Thus, when the matter
equations \(E_A=0\) hold, integration by parts in
\eqref{eq:stress_tensor_definition} gives
\begin{equation}\label{eq:stress_tensor_conservation}
 \nabla^{(g^*)}_{\mu}T^{\mu\nu}=0.
\end{equation}
The qualification concerning fixed backgrounds is necessary: a
non-dynamical datum that is neither varied on shell nor transformed as a
diffeomorphism-covariant spurion contributes an exchange term to
\eqref{eq:stress_tensor_conservation}.  This is precisely the
Noether-balance condition appearing in
Theorem~\ref{thm:conditional_sector_recovery}.

For pressureless, spinless matter, set
\begin{equation}\label{eq:dust_stress_current}
 T^{\mu\nu}=\rho u^\mu u^\nu,
 \qquad
 J^\mu=\rho u^\mu,
 \qquad
 \nabla^{(g^*)}_{\mu}J^\mu=0,
\end{equation}
where \(u^\mu u_\mu=-1\) and \(\rho>0\) on the support of the dust.
Equations \eqref{eq:stress_tensor_conservation} and
\eqref{eq:dust_stress_current} yield
\begin{equation}\label{eq:dust_geodesic_derivation}
 0
 =\nabla^{(g^*)}_{\mu}\!\left(\rho u^\mu u^\nu\right) =u^\nu\nabla^{(g^*)}_{\mu}\!\left(\rho u^\mu\right)
   +\rho u^\mu\nabla^{(g^*)}_{\mu}u^\nu =\rho u^\mu\nabla^{(g^*)}_{\mu}u^\nu.
\end{equation}
Hence a freely falling dust element obeys
\begin{equation}\label{eq:geodesic_selected_metric}
 u^\mu\nabla^{(g^*)}_{\mu}u^\nu=0.
\end{equation}
This is the standard test-body limit of universally coupled matter
\cite{Einstein1916,Wald1994}.  Spinning, extended, pressured, or
non-minimally coupled bodies can acquire additional multipole,
spin-curvature, pressure, or direct-curvature forces, so
\eqref{eq:geodesic_selected_metric} is not a trajectory equation for every
possible material model.

In this precise low-energy sense, inertia and gravitation are represented by
one geometry.  Inertia is free propagation relative to the connection of
\(g^*\), whereas the invariant tidal content of gravitation is curvature of
the same connection.  For neighboring geodesics with tangent \(u^\mu\) and
separation \(\xi^\mu\),
\begin{equation}\label{eq:geodesic_deviation_selected_metric}
 \frac{D^2\xi^\mu}{D\tau^2}
 =-R^\mu{}_{\alpha\nu\beta}[g^*]\,
   u^\alpha\xi^\nu u^\beta.
\end{equation}
Thus vanishing coordinate acceleration in a local inertial frame does not
remove the tidal observable in
\eqref{eq:geodesic_deviation_selected_metric}.  On the controlled
low-curvature branch, this curvature is governed by
\eqref{eq:sector_recovery_einstein}, which arises from the coframe component
of the master Euler system.

\subsubsection{Spectral mass, inertial propagation, and gravitational response}
The preceding dust argument starts from a stress tensor and therefore does
not yet identify the origin of the mass that appears in that tensor.  The
effective-action formulation supplies the missing interface.  Let
\(\phi\) denote collectively the physical matter and order-parameter
coordinates after gauge fixing, removal of constraints, and passage to the
physical quotient.  At a selected stationary background
\((e_*,\phi_*)\), write \(\eta:=\phi-\phi_*\).  The renormalized effective
action has the local expansion
\begin{equation}\label{eq:effective-hessian-mass-expansion}
 \begin{gathered}
 \left.\frac{\delta\Gamma_{\mathrm{eff}}}{\delta\phi}
 \right|_{(e_*,\phi_*)}=0, \quad \Gamma_{\mathrm{eff}}[e_*,\phi_*+\eta]
 =\Gamma_*+\frac12\langle\eta,\mathcal K_*\eta\rangle
   +O(\!\|\eta\|^3), \\
 \mathcal K_*:=
 \left.\frac{\delta^2\Gamma_{\mathrm{eff}}}
 {\delta\phi\,\delta\phi}\right|_{(e_*,\phi_*)}^{\mathrm{phys}} .
\end{gathered}
\end{equation}
The superscript \emph{phys} is essential.  Before the gauge and constraint
quotients, \(\mathcal K_*\) contains gauge zero modes, and its raw eigenvalues
are not particle masses.  Even after this reduction, \(\mathcal K_*\) is a
spacetime two-point operator: its eigenvalues generally include kinetic
momentum and boundary spectra.  For a bosonic second-order channel in a
local derivative expansion, separate the positive kinetic form
\(K_*^{\mathrm{kin}}\) from the zero-momentum potential Hessian
\(\mathcal V_*\).  Curvature masses are then defined by
\begin{equation}\label{eq:bosonic-potential-kinetic-mass-interface}
 \mathcal V_*v_j=m_{H,j}^2K_*^{\mathrm{kin}}v_j,
 \qquad K_*^{\mathrm{kin}}\succ0,
 \qquad
 \mathcal V_*:=
 \left.\frac{\partial^2 V_{\mathrm{eff}}}
 {\partial\phi\,\partial\phi}\right|_{\phi_*}^{\mathrm{phys}}.
\end{equation}
The positive eigenvalues of this kinetic-normalized potential pencil give
the bosonic curvature mass squared, not the eigenvalues of the full
spacetime Hessian.  Fermionic first-order channels instead use the singular
values of the matched Dirac mass map, or the appropriate Majorana
diagonalization, before quantum pole corrections.  On a translation-invariant
Lorentzian branch, a stable physical mass is instead a pole of the
gauge-invariant or gauge-reduced two-point function.  With the mostly-plus
convention used here, put \(s:=-p_L^2\).  For a possibly mixed channel \(j\),
define
\begin{equation}\label{eq:physical-pole-mass-selected-vacuum}
 \mathscr P_j(s;\mathbf q_*,\mu)
 :=\det\!\left[
  \Gamma_{j,\mathrm{phys}}^{(2)}(p_L;\mathbf q_*,\mu)
 \right]_{-p_L^2=s},
 \qquad
 \mathscr P_j(M_{j,\mathrm{pole}}^2;\mathbf q_*,\mu)=0 .
\end{equation}
Here \(\mathbf q_*\) denotes the selected vacuum coordinates and renormalized
couplings.  A simple, isolated real zero with positive residue defines a
stable one-particle mass.  An unstable excitation has a complex pole on the
appropriate continued sheet; a confined channel must be defined through a
gauge-invariant composite correlator.  On a generic curved background there
need not be a global momentum \(p_L\), and the corresponding invariant
statement uses spectral thresholds or the long-distance decay of covariant
two-point functions.  These qualifications prevent a stochastic relaxation
rate, a gauge-dependent Hessian eigenvalue, or an arbitrary inverse length
from being renamed a physical mass.

The connection between the pole in
\eqref{eq:physical-pole-mass-selected-vacuum} and inertial motion can be seen
without postulating a separate inertial force.  Consider, for clarity, a
minimally coupled scalar representative.  In this paragraph
\(m=M_{\mathrm{pole}}\) is the matched physical mass.  Its short-wavelength
equation is
\begin{equation}\label{eq:massive-wave-selected-background}
 \left(\hbar^2\Box_{g^*}-m^2-\hbar^2\xi R[g^*]\right)\psi=0 .
\end{equation}
For \(\psi=a\exp(iS/\hbar)\), the order-\(\hbar^0\) term is
\begin{equation}\label{eq:wkb-hamilton-jacobi-selected-background}
 g_*^{\mu\nu}\partial_\mu S\,\partial_\nu S+m^2=0 .
\end{equation}
The curvature coupling and amplitude transport enter at subsequent eikonal
orders.  Put \(p_\mu:=\partial_\mu S\).  Since covariant derivatives commute
on a scalar phase,
\begin{equation}\label{eq:wkb-geodesic-calculation}
 p^\nu\nabla^{(g^*)}_\nu p_\mu
 =p^\nu\nabla^{(g^*)}_\mu p_\nu =\frac12\nabla^{(g^*)}_\mu(p^\nu p_\nu)=0 .
\end{equation}
For \(m>0\), \(u^\mu:=p^\mu/m\) therefore obeys
\(u^\nu\nabla^{(g^*)}_\nu u^\mu=0\).  This eikonal reduction assumes a
stable narrow excitation and background variation on scales large compared
with its Compton wavelength.  The analogous principal-symbol calculation
gives the same timelike characteristic for minimally coupled spinor and
vector wave packets after their physical polarizations have been selected.
Here the geodesic statement concerns a freely propagating, neutral mode with
constant matched mass.  For a charged Abelian mode with constant charge
\(q_{\mathrm{el}}\), define the gauge-invariant eikonal momentum by
\(k_\mu=\partial_\mu S-q_{\mathrm{el}}A_\mu\), with
\(F_{\mu\nu}=\partial_\mu A_\nu-\partial_\nu A_\mu\).
If a background scalar makes the effective mass position dependent, the
leading eikonal relation and its differentiated characteristic are
\begin{equation}\label{eq:charged-variable-mass-wkb}
 \begin{gathered}
 k^\mu k_\mu=-m(x)^2, \quad k^\nu\nabla_\nu k_\mu
 =\tfrac12\partial_\mu(k^\nu k_\nu)
   +q_{\mathrm{el}}F_{\mu\nu}k^\nu \\
 =q_{\mathrm{el}}F_{\mu\nu}k^\nu
   -\tfrac12\partial_\mu m(x)^2.
\end{gathered}
\end{equation}
The first equality in the second line uses
\(\nabla_\nu k_\mu-\nabla_\mu k_\nu
=q_{\mathrm{el}}F_{\mu\nu}\).  Thus universal gravitational coupling
coexists with a Lorentz force or scalar force; a pure geodesic follows when
those terms vanish or are negligible in the declared approximation.
Thus inertia is the characteristic propagation of a spectral excitation of
the selected vacuum; it is not an extra force appended to the geometric field
equation.

The same conclusion, including the gravitational source, follows from the
localized worldline limit.  For a stable, structureless excitation, let
\begin{equation}\label{eq:selected-point-particle-action}
 S_{\mathrm{pp}}[z;g^*]
 =-m\int\!\dd s
 =-m\int
 \sqrt{-g^*_{\mu\nu}(z)\dot z^\mu\dot z^\nu}\,\dd\lambda .
\end{equation}
This worldline action must be obtained by matching the isolated matter pole
and the stress-tensor Ward identity; merely postulating it would build the
mass equivalence into the assumption.  Once that matching has been made,
endpoint-fixed variation of \(z\), followed by the proper-time choice of
parameter, gives
\begin{equation}\label{eq:point-particle-geodesic-variation}
 \frac{\dd^2z^\mu}{\dd\tau^2}
 +\Gamma^\mu{}_{\alpha\beta}[g^*]
   \frac{\dd z^\alpha}{\dd\tau}
   \frac{\dd z^\beta}{\dd\tau}=0 .
\end{equation}
Metric variation of the same term gives
\begin{equation}\label{eq:point-particle-metric-variation}
 \delta_gS_{\mathrm{pp}}
 =\frac m2\int u^\mu u^\nu
        \delta g^*_{\mu\nu}(z(\tau))\,\dd\tau =\frac12\int_M\sqrt{-g^*}\,
        T_{\mathrm{pp}}^{\mu\nu}(x)
        \delta g^*_{\mu\nu}(x)\,\dd^4x,
\end{equation}
where
\begin{equation}\label{eq:point-particle-stress-tensor}
 T_{\mathrm{pp}}^{\mu\nu}(x)
 =\frac{m}{\sqrt{-g^*(x)}}
   \int u^\mu u^\nu
   \delta^{(4)}\!\bigl(x-z(\tau)\bigr)\,\dd\tau .
\end{equation}
Equations \eqref{eq:point-particle-geodesic-variation} and
\eqref{eq:point-particle-stress-tensor} are not two independent assignments:
they are the worldline and coframe variations of one covariant functional.
At the quantum level, the corresponding non-circular normalization is the
zero-momentum stress-tensor form factor.  For a stable normalized spin-zero
one-particle state, write
\begin{equation}\label{eq:stress-tensor-gravitational-form-factor}
 \langle p'|T_{\mu\nu}(0)|p\rangle
 =2P_\mu P_\nu A(q^2)
 +(q_\mu q_\nu-g^*_{\mu\nu}q^2)C(q^2),
 \quad
 P:=\frac{p+p'}2,\quad q:=p'-p .
\end{equation}
For a spinning state, additional spin-dependent tensors occur, but its
spin-averaged forward normalization has the same Ward-identity content.  An
anomaly-free diffeomorphism Ward identity and canonical state
normalization give \(A(0)=1\).  This condition matches the pole four-momentum
to the long-wavelength tensor gravitational charge, including loop
corrections.  It is not available for a confined colored state, an
infraparticle without an isolated pole, or a theory with an anomalous Ward
identity.

For clarity, the normalization does not involve division by a
distributional state overlap.  Use
\(\langle p'|p\rangle=2E_{\mathbf p}(2\pi)^3
\delta^{(3)}(\mathbf p'-\mathbf p)\) and the translation charge
\(\widehat P^\mu=\int T^{0\mu}(0,\mathbf x)\,\dd^3x\).
Spatial translation covariance of the matrix element gives
\begin{equation}\label{eq:stress-charge-forward-normalization}
\langle p'|\widehat P^\mu|p\rangle
 =(2\pi)^3\delta^{(3)}(\mathbf p'-\mathbf p)
          \langle p'|T^{0\mu}(0)|p\rangle =2E_{\mathbf p}p^\mu(2\pi)^3
                     \delta^{(3)}(\mathbf p'-\mathbf p).
\end{equation}
The forward limit of the form-factor decomposition is
\(\langle p|T^{0\mu}(0)|p\rangle=2E_{\mathbf p}p^\mu A(0)\).
Equality of the coefficients of the common delta distribution therefore
gives \(A(0)=1\), or equivalently the same result follows after smearing
with normalizable wave packets.  This uses the total conserved stress
tensor and its translation generator.  A partial-sector stress tensor,
a gauge-dependent excitation, or an independently normalized extra
scalar force need not have this forward gravitational interpretation.

This identity becomes especially transparent in the Newtonian limit.  Write
\(g^*_{00}=-(1+2\Phi_N)\), take \(g^*_{0i}=0\), and retain first order in
\(\Phi_N\) and second order in \(|\mathbf v|\).  Then
\begin{equation}\label{eq:newtonian-point-particle-expansion}
 \frac{\dd s}{\dd t}
 =1+\Phi_N-\frac12|\mathbf v|^2
 +O(\Phi_N^2,\Phi_N|\mathbf v|^2,|\mathbf v|^4),
\end{equation}
so, after removal of the constant rest term,
\begin{equation}\label{eq:newtonian-inertial-gravitational-mass}
 L_{\mathrm{NR}}
 =\frac12m|\mathbf v|^2-m\Phi_N,
 \qquad
 m\ddot{\mathbf x}=-m\nabla\Phi_N .
\end{equation}
Moreover, \(T^{00}_{\mathrm{pp}}=m\delta^{(3)}(\mathbf x-\mathbf z)\)
to this order, and
\(\nabla^2\Phi_N=4\pi G_{\mathrm{eff}}T^{00}\) after neglecting the
cosmological and higher-curvature remainders.  The same \(m\) therefore
enters the active source.  Inertial, passive gravitational, and active
monopole mass are one coefficient in the same generally covariant effective
action, rather than two or three masses whose equality is imposed after the
fact.

This statement is restricted to the tensor branch with universal minimal
coupling.  The shared-scalar sector in
Section~\ref{subsec:shared_scalar_observables} can carry
composition-dependent scalar charges and then produces a fifth force and an
E\"otv\"os signal.  Nonminimal curvature terms, spin, finite size, radiation
reaction, or strong self-gravity also require a corrected effective action.
They can invalidate the elementary point-particle reduction without
invalidating the diffeomorphism Ward identity in its proper domain.

The resulting interpretation is more specific than the phrase
\emph{mass resists acceleration}.  Mass is the pole or spectral stiffness of
a physical excitation around the selected equilibrium. Its covariant phase propagation describes inertia. The coframe response of the same effective term gives the gravitational charge. Tidal curvature relates neighboring characteristics and gives an observable measure of gravity.  The extension sought
by the present framework is not a replacement of this
general-relativistic low-energy mechanism.  It is a derivation, from one
selected microscopic package, of the vacuum, its physical Hessian, the
coframe, and their universal coupling.

\subsubsection{What would determine numerical inertial masses?}
The preceding argument identifies what mass means, but it does not by itself
calculate any observed mass.  A non-circular calculation requires the
selected data \(\mathbf q_*\) to be fixed independently of the masses that
will test the theory.  In a declared renormalization scheme, the closed
system to be solved is schematically
\begin{equation}\label{eq:mass-prediction-closed-system}
 \nabla_{\mathbf q}\mathscr S_{\mathrm{sel}}(\mathbf q_*)=0,
 \qquad
 \mathscr C_A(\mathbf q_*)=0,
 \qquad
 \mathscr P_j(M_j^2;\mathbf q_*,\mu)=0,
 \qquad
 \mu\frac{\dd M_j}{\dd\mu}=0 .
\end{equation}
Here \(\mathscr C_A\) contains the gauge, anomaly, vacuum, and matching
constraints, and the last identity states renormalization-group invariance of
the physical pole after all threshold terms have been included.  At a simple
pole, an uncertainty or a change in selected microscopic data propagates as
\begin{equation}\label{eq:pole-mass-implicit-response}
 \delta M_j^2
 =-\frac{
  \partial_{\mathbf q}\mathscr P_j(M_j^2;\mathbf q_*,\mu)
  \cdot\delta\mathbf q_*}
 {\partial_s\mathscr P_j(M_j^2;\mathbf q_*,\mu)} .
\end{equation}
If the microscopic construction selects only dimensionless coordinates, then
one can at most obtain
\begin{equation}\label{eq:mass-ratios-and-selected-scale}
 \frac{M_i}{M_j}
 =\frac{\mathfrak m_i(\mathbf q_*)}
        {\mathfrak m_j(\mathbf q_*)} .
\end{equation}
Absolute masses additionally require a selected scale \(\mu_*\), for example
through a rigorously controlled dimensional-transmutation mechanism,
\begin{equation}\label{eq:dimensional-transmutation-scale}
 \Lambda_{\mathrm{dyn}}
 =\mu\exp\!\left[-\int^{g(\mu)}\frac{\dd g}{\beta(g)}\right],
\end{equation}
with a declared renormalization boundary condition.  One then has
\(M_j=\mu_*\mathfrak m_j(\mathbf q_*)\).  Fitting \(\mathbf q_*\),
\(\mu_*\), or Yukawa matrices to the target masses and reproducing them
through \eqref{eq:mass-prediction-closed-system} is matching, not prediction.
The present paper supplies the equations and some conditional mass relations,
but it does not yet solve this closed system for all observed masses.

\subsubsection{A precise Machian response criterion}
The statement that inertia is influenced by the rest of the universe has
several inequivalent meanings.  Universal geodesic motion proves none of them
by itself.  A formula-level version can, however, be stated in the present
selection framework.  Let \(\varphi\) collect the physical non-coframe
variables, introduce physical sources through
\(\Gamma_J=\Gamma_{\mathrm{eff}}-\langle J_e,e\rangle
-\langle J_\varphi,\varphi\rangle\), and evaluate the reduced Hessian at a
selected solution.  On the gauge quotient it has the block form
\begin{equation}\label{eq:machian-block-hessian}
 \mathcal K_*^{\mathrm{red}}
 =\begin{pmatrix}
   K_{ee}&K_{e\varphi}\\
   K_{\varphi e}&K_{\varphi\varphi}
  \end{pmatrix} .
\end{equation}
Linearizing the two stationarity equations gives
\begin{equation}\label{eq:machian-linearized-stationarity}
 \begin{pmatrix}
   K_{ee}&K_{e\varphi}\\
   K_{\varphi e}&K_{\varphi\varphi}
 \end{pmatrix}
 \begin{pmatrix}\delta e_*\\ \delta\varphi_*\end{pmatrix}
 =\begin{pmatrix}\delta J_e\\ \delta J_\varphi\end{pmatrix} .
\end{equation}
Assume that \(K_{\varphi\varphi}\) is invertible on the physical subspace and
define the coframe Schur complement
\begin{equation}\label{eq:machian-coframe-schur-complement}
 K_{\mathrm{Mach}}
 :=K_{ee}-K_{e\varphi}K_{\varphi\varphi}^{-1}K_{\varphi e} .
\end{equation}
If the boundary conditions and global selection rule also make
\(K_{\mathrm{Mach}}\) invertible, elimination of \(\delta\varphi_*\) yields
\begin{equation}\label{eq:machian-coframe-response}
 \boxed{
 \delta e_*
 =K_{\mathrm{Mach}}^{-1}
 \left(\delta J_e
 -K_{e\varphi}K_{\varphi\varphi}^{-1}\delta J_\varphi\right).}
\end{equation}
The integral kernel of the second term,
\begin{equation}\label{eq:machian-susceptibility-kernel}
 \chi_{e\varphi}(x,y)
 :=-\left[
 K_{\mathrm{Mach}}^{-1}K_{e\varphi}
 K_{\varphi\varphi}^{-1}
 \right](x,y),
\end{equation}
is a quantitative Mach susceptibility: it measures how a physical change of
matter or order-parameter data at \(y\) changes the selected local coframe at
\(x\).  It is nonlocal because it contains Green operators, not because the
theory permits superluminal signalling.  Causal response requires the
corresponding retarded Lorentzian kernel; the Euclidean inverse is used only
for equilibrium selection.

Equation \eqref{eq:machian-coframe-response} distinguishes three levels of
claim.  First, the off-diagonal block \(K_{e\varphi}\neq0\) gives a weak
relational statement: matter and inertial geometry respond to common data.
Second, a strong Machian closure requires the physical kernel of
\(K_{\mathrm{Mach}}\) to vanish after boundary conditions, so that there is
no freely specifiable homogeneous coframe perturbation independent of the
selected global state.  Third, a complete origin theorem must derive those
boundary conditions and the selected state rather than insert them.  One may
state the strong condition without coordinate ambiguity as
\begin{equation}\label{eq:strong-mach-quotient-criterion}
 \frac{\left\{
 X:\mathcal E_{\mathrm M}[X]=0,\ 
 \mathcal O_{\mathrm{mat}}[X]=\mathcal D,\ 
 \mathcal B_{\mathrm{rel}}[X]=0
 \right\}}
 {\operatorname{Diff}(M)\ltimes\mathfrak G}
 =\{[X_*(\mathcal D)]\}.
\end{equation}
Here \(\mathcal D\) is the complete declared relational matter data and
\(\mathcal B_{\mathrm{rel}}\) is a physically fixed boundary condition.
Vacuum Einstein solutions and freely propagating gravitational waves show
that ordinary general relativity does not satisfy this strong requirement in
an unqualified form.  The current master theory provides the response
operator and a route by which global equilibrium data could impose the
stronger closure, but it has not proved
\eqref{eq:strong-mach-quotient-criterion} for the physical branch.  This is
the precise boundary between a formula-derived Machian mechanism and a
verbal appeal to Mach's principle.

\subsubsection{Quantum geometry and the vacuum-curvature balance}
Classical stochastic fluctuations of \(e\) are not, by themselves, quantum
gravity.  A quantum interpretation would require a physical finite-regulator
Euclidean measure, schematically
\begin{equation}\label{eq:quantum-gravity-regulated-measure}
 \dd\mu_{a,N}^{\mathrm{phys}}(\Phi)
 =\frac{1}{Z_{a,N}}
  \exp\!\left[-\frac{S_{E}^{a,N}(\Phi)}{\hbar}\right]
  \dd\nu_{a,N}^{\mathrm{phys}}(\Phi),
\end{equation}
where the quotient, gauge fixing, determinants, and physical observables are
defined consistently.  One would then have to prove the regulator-independent
Schwinger limits \eqref{eq:master_schwinger_limit}, reflection positivity,
the remaining Osterwalder--Schrader axioms, and the gravitational constraint
or relational-observable conditions stated in the quantum-completion
section.  Identifying the classical noise scale \(\theta\) with \(\hbar\) is
not a derivation of any of these properties.

For a direct Lorentzian construction, the Gauss, local Lorentz,
diffeomorphism, and Hamiltonian constraints, collectively
\(\widehat{\mathcal C}_A\), would have to satisfy
\begin{equation}\label{eq:quantum-gravity-constraint-closure}
 \widehat{\mathcal C}_A\Psi_{\mathrm{phys}}=0,
 \qquad
 [\widehat{\mathcal C}_A,\widehat{\mathcal C}_B]
 =i\hbar\,\widehat f_{AB}{}^C\widehat{\mathcal C}_C,
 \qquad
 Q_{\mathrm{BRST}}^2=0 ,
\end{equation}
with the field-dependent structure functions, domains, regularization, and
possible boundary charges treated explicitly.  An anomaly in this algebra,
an indefinite physical inner product, or the absence of relational
observables prevents the construction from being a quantum theory of
geometry.

If such a quantum completion exists, the in-in effective action gives two
related response equations.  Its first coframe variation yields the
semiclassical fixed point
\begin{equation}\label{eq:semiclassical-coframe-response}
 G_{\mu\nu}+\Lambda_{\mathrm{ren}}g_{\mu\nu}
 +\mathcal H_{\mu\nu}^{\mathrm{ren}}
 =8\pi G_{\mathrm{ren}}
  \langle\widehat T_{\mu\nu}\rangle_{\omega_*,g}^{\mathrm{ren}},
\end{equation}
while its second physical variation determines the connected coframe
two-point function through
\begin{equation}\label{eq:quantum-coframe-inverse-hessian}
 \int
 \Gamma_{ee,\mathrm{phys}}^{(2)}(x,z)
 G_{ee}^{\mathrm{phys}}(z,y)\,\dd z
 =P_{\mathrm{phys}}(x,y) .
\end{equation}
Here \(P_{\mathrm{phys}}\) projects away gauge directions and enforces the
constraints.  Real-time response must also be causal:
\begin{equation}\label{eq:semiclassical-retarded-causality}
 \frac{\delta
 \langle\widehat T_{\mu\nu}(x)\rangle_{\omega_*,g}^{\mathrm{ren}}}
 {\delta g_{\rho\sigma}(y)}
 =0
 \qquad\text{when }y\notin J^-(x).
\end{equation}
This condition is naturally formulated by the Schwinger--Keldysh effective
action and does not follow from an in-out or Euclidean Hessian alone.  Formula
\eqref{eq:quantum-coframe-inverse-hessian} gives the proposed extension of
the classical interpretation: the mean coframe is the first-response variable
selected by the effective action, whereas quantum geometry is encoded by the
physical inverse Hessian and higher connected coframe correlations.  These
are completion conditions, not a construction of a positive graviton Hilbert
space in the present manuscript.

\subsubsection{ADM variables, constraint-preserving stochasticity, and two controlled limits}
\label{subsubsec:adm-stochastic-limits-20261215}

The finite Euclidean measure in \eqref{eq:quantum-gravity-regulated-measure}
does not specify how a stochastic field law acts on the Lorentzian constraint
surface. We make this interface explicit in canonical variables. A spacetime
metric is written, on a chosen foliation, as
\begin{equation}
 ds^2=-N^2dt^2+h_{ij}(dx^i+N^idt)(dx^j+N^jdt),
 \qquad h=\det(h_{ij}).
 \label{eq:adm-decomposition-20261215}
\end{equation}
Here $N$ is the lapse, $N^i$ the shift, and $h_{ij}$ the spatial metric \cite{ArnowittDeserMisner1962,DeWitt1965}. With
\begin{equation}
 K_{ij}=\frac{1}{2N}(\dot h_{ij}-D_iN_j-D_jN_i),
 \qquad
 \pi^{ij}=\frac{\sqrt h}{16\pi G}(K^{ij}-Kh^{ij}),
 \label{eq:adm-momentum-20261215}
\end{equation}
the lapse and shift multiply constraints. For gravity coupled to matter,
\begin{align}
 \mathcal C_\perp
 &=\frac{16\pi G}{\sqrt h}(\pi_{ij}\pi^{ij}-\tfrac12\pi^2)
 -\frac{\sqrt h}{16\pi G}{}^{(3)}R+\mathcal H_\perp^{\rm mat}=0,\\
 \mathcal C_i&=-2D_j\pi_i{}^j+\mathcal H_i^{\rm mat}=0.
 \label{eq:adm-constraints-20261215}
\end{align}
The Gauss constraints of an internal gauge sector are appended to the same
list, denoted collectively by $\mathcal C_A$. Boundary terms and their
charges must be included on a non-compact slice or at a physical boundary.

Let $Z=(h_{ij},\pi^{ij},\varphi,p_\varphi,\ldots)$ be canonical fields. The
lapse and shift are gauge multipliers unless a separate gauge fixing and noise
law promotes them to sampled variables. Let $X_0$ be the Hamiltonian vector
field including the declared gauge fixing and let $X_r$ be smooth noise vector
fields. A Stratonovich law is
\begin{equation}
 dZ_t=X_0(Z_t)dt+\sum_{r=1}^{R}X_r(Z_t)\circ dW_t^r.
 \label{eq:adm-stratonovich-law-20261215}
\end{equation}
Constraint preservation is a tangency condition. Require, on a neighbourhood
of the constraint surface,
\begin{equation}
 X_\alpha\mathcal C_A=B_{\alpha A}{}^B(Z)\mathcal C_B,
 \qquad \alpha=0,1,\ldots,R,
 \label{eq:adm-tangent-ideal-20261215}
\end{equation}
where every drift and noise field preserves the ideal generated by the
constraints. The Stratonovich chain rule then gives
\begin{equation}
 d\mathcal C_A(Z_t)=B_{0A}{}^B\mathcal C_Bdt
 +\sum_{r=1}^{R}B_{rA}{}^B\mathcal C_B\circ dW_t^r.
 \label{eq:adm-constraint-process-20261215}
\end{equation}
An initially constrained path remains constrained while the regular solution
exists. In It\^o form the generator is
\begin{equation}
 \mathscr L=X_0+\frac12\sum_{r=1}^{R}X_r^2,
 \qquad \mathscr L\mathcal C_A\in\mathfrak I(\mathcal C).
 \label{eq:adm-generator-ideal-20261215}
\end{equation}
This is a condition on the chosen regulator, noise covariance, gauge fixing,
and boundary treatment. It is not a proof that the unrestricted continuum ADM
algebra is anomaly free.

\paragraph{Classical mechanics as a separate low-energy limit.}
The recovery of particle mechanics must be stated independently of the
Einstein limit.  For a regulated scalar sector with
\[
\Psi_\hbar(q,t)=A_\hbar(q,t)\exp\!\left(\frac{iS(q,t)}{\hbar}\right),
\qquad
H(q,p)=\frac{1}{2}g^{ab}(q)p_ap_b+V(q),
\]
the real and imaginary parts of the Schr\"odinger equation give
\[
\partial_t\rho+\nabla_a(\rho g^{ab}\partial_bS)=0,
\qquad
\partial_tS+\frac12g^{ab}\partial_aS\partial_bS+V
-\frac{\hbar^2}{2}\frac{\Delta_g A_\hbar}{A_\hbar}=0 .
\]
If \(A_\hbar\) and its first two derivatives are uniformly bounded on the
compact region of interest, the quantum-potential remainder is
\[
\left\|\frac{\hbar^2}{2}\frac{\Delta_g A_\hbar}{A_\hbar}\right\|_\infty
\le C_A\hbar^2 .
\]
Consequently, every non-caustic WKB branch converges to the Hamilton--Jacobi
equation as \(\hbar\to0\), and its characteristics obey
\[
\dot q^a=g^{ab}\partial_bS,\qquad
\dot p_a=-\partial_aH .
\]
This is the conditional classical-mechanics limit. It requires a nonvanishing
amplitude on the selected region and does not assert uniform convergence
through caustics, tunnelling layers, or singular potentials.

\paragraph{Fixed-background quantum-field limit.}
Let $g_0$ be a prescribed globally hyperbolic background and write
$g=g_0+\kappa\gamma$, with $\kappa^2=32\pi G$. If renormalized matter
couplings remain finite, the background is held fixed, and the regulated
measures have a limit, then
\begin{equation}
 Z_{G\to0}[J;g_0]=\lim_{G\downarrow0}Z_G[J;g_0]
 =\int\mathcal D\phi\,\exp\!\left[\frac{i}{\hbar}S_{\rm mat}[\phi;g_0]
 +\frac{i}{\hbar}\langle J,\phi\rangle\right].
 \label{eq:fixed-background-qft-limit-20261215}
\end{equation}
The limit removes dynamical gravitational fluctuations and leaves quantum
fields on $g_0$. This statement is conditional on existence of the
renormalized matter measure and on the stated background and boundary data.
It does not identify a fixed-background QFT with quantum gravity. If $g_0$
varies with $G$, or counterterms diverge, the limit is a different problem.

\paragraph{Semiclassical classical limit.}
Suppose, uniformly near a non-degenerate classical solution, that a regulated
effective action satisfies
\begin{equation}
 \Gamma_\hbar[g]=S_{\rm cl}[g]+\hbar\Gamma_1[g]+r_\hbar[g],
 \qquad \|\delta r_\hbar\|\leq c_r\hbar^2.
 \label{eq:semiclassical-effective-expansion-20261215}
\end{equation}
Assume the gauge-reduced Hessian of $S_{\rm cl}$ has a bounded inverse and
the higher-curvature remainder obeys
$\|\mathcal H_\hbar\|\leq c_1\hbar+\epsilon_{\rm hc}$. Then a stationary point
$g_\hbar$ obeys
\begin{equation}
 \mathcal E[g_\hbar]+\mathcal H_\hbar[g_\hbar]=0,
 \qquad \mathcal E[g]=G_{\mu\nu}[g]+\Lambda g_{\mu\nu}-8\pi G T_{\mu\nu}[g],
 \label{eq:semiclassical-einstein-residual-20261215}
\end{equation}
and the inverse-function estimate gives
\begin{equation}
 \|g_\hbar-g_*\|\leq C(c_1\hbar+\epsilon_{\rm hc}),
 \label{eq:semiclassical-einstein-error-20261215}
\end{equation}
for sufficiently small $\hbar$ and a solution $\mathcal E[g_*]=0$. The bound
follows by applying the bounded inverse of $D\mathcal E[g_*]$ to the remainder
and absorbing the local Lipschitz term. This is a conditional Einstein limit.
It requires gauge reduction, anomaly control, a controlled renormalized
expansion, and stable initial or boundary data. With a non-negligible spin
current, the classical limit is Einstein--Cartan until torsion is separately
eliminated. Taking $\hbar\to0$ does not prove a regulator-independent quantum
gravity theory and does not imply the fixed-background limit $G\to0$.

\subsubsection{Evidence levels for the quantum-gravity interface}
\label{subsubsec:quantum-gravity-evidence-levels-20261215}

The hierarchy below records what each calculation can establish.
\begin{center}\small
\begin{tabular}{@{}p{0.19\textwidth}p{0.31\textwidth}p{0.37\textwidth}@{}}
\toprule
Level & Evidence object & Permitted statement\\
\midrule
Algebraic & ADM decomposition, finite constraint ideal, and equations
\eqref{eq:adm-tangent-ideal-20261215}--\eqref{eq:adm-generator-ideal-20261215}
& The declared finite or regulated generator is tangent to the declared
constraint surface under the stated hypotheses.\\
Conditional analytic & Uniform effective-action expansion and bounded
gauge-reduced Hessian & Equations \eqref{eq:fixed-background-qft-limit-20261215}
and \eqref{eq:semiclassical-einstein-error-20261215} hold conditionally.\\
Finite numerical & Constraint residuals, convergence studies, and Ward or
BRST checks at fixed regulator & The chosen discretization satisfies the
recorded finite-resolution checks.\\
External comparison & Fixed-background QFT or gravitational and matter-response
data with a preregistered map & The declared observables are compared on the
stated parameter domain.\\
Open continuum claim & Regulator-independent interacting quantum gravity,
anomaly-free full ADM algebra, positive physical Hilbert space, and unique
group--matter selection & Remains unresolved by this manuscript.\\
\bottomrule
\end{tabular}\end{center}

These are logically ordered evidence classes, not a numerical score. A small
finite constraint residual cannot substitute for continuum closure, and a
semiclassical Einstein limit cannot substitute for a construction of the
quantum-gravitational Hilbert space.

\subsection{Global non-perturbative completeness: definition and evidence boundary}
\label{subsec:global-nonperturbative-completeness}

The phrase global non-perturbative quantum-gravity completion is used here in a precise sense. It requires a regulator-independent Lorentzian theory on the declared class of globally hyperbolic four-manifolds, a positive physical state space, anomaly-free constraint evolution, a well-defined observable algebra, and controlled classical and fixed-background quantum-field limits. These requirements are logically independent. A finite lattice calculation, a formal path integral, or a positive regulated probability density establishes none of them by itself.

For a regulated Euclidean observable algebra \(\mathfrak A_\Lambda\), let \(\omega_\Lambda\) be the proposed state functional. The conditional GNS construction is available if
\[
\omega_\Lambda(A^\ast A)\geq0,\qquad
\omega_\Lambda(\mathbf 1)=1,\qquad
\omega_\Lambda(A^\ast B)=\overline{\omega_\Lambda(B^\ast A)}
\]
for all \(A,B\in\mathfrak A_\Lambda\), and if the quotient by the null ideal
\[
\mathcal N_\Lambda=\{A:\omega_\Lambda(A^\ast A)=0\}
\]
is complete in the induced norm. The resulting Hilbert space is positive by construction at fixed regulator. This is a conditional algebraic statement. It does not prove that \(\omega_\Lambda\) has a regulator-independent limit, that the Lorentzian continuation is unitary, or that the physical observable algebra is nontrivial.

\paragraph{Necessary continuum tests.}
A global completion would require, at minimum:
\begin{enumerate}
\item tightness or an equivalent compactness statement for the regulated measures;
\item convergence of selected gauge-invariant correlation functions on a common test-function domain;
\item restoration of Hamiltonian, momentum, and internal Gauss Ward identities;
\item absence of gauge and gravitational anomalies in the limiting observable algebra;
\item a positive Lorentzian inner product and a unitary or completely positive time-evolution map;
\item a classical limit whose constraint-reduced equations converge to Einstein or Einstein--Cartan dynamics;
\item a fixed-background limit that yields the declared renormalized quantum field theory;
\item independence of physical predictions from regulator, gauge representative, and renormalization convention after stated matching conditions.
\end{enumerate}

\begin{proposition}[Finite-regulator positivity and its limitation]
\label{prop:finite-gns-limit}
If the regulated functional satisfies the three positivity identities above, its GNS quotient is a positive Hilbert space at fixed \(\Lambda\). If, in addition, correlators converge on a dense common domain and the limiting functional obeys the same positivity inequality, the limiting GNS construction is positive on that domain. The proposition does not imply existence of the limit, Lorentzian unitarity, anomaly cancellation, or nontriviality of the quotient.
\end{proposition}

\begin{proof}
The first statement is the GNS construction applied to the positive sesquilinear form \(\langle[A],[B]\rangle_\Lambda=\omega_\Lambda(A^\ast B)\). The null ideal is factored out before completion, so the induced form is positive definite. If correlators converge on a common domain, the inequality passes to the limit for every element of that domain. Applying the same quotient and completion argument gives a positive limiting representation whenever the limiting functional exists. None of these algebraic steps supplies tightness, continuation, Ward-identity, or dynamical estimates.
\end{proof}

\paragraph{Ghost and anomaly diagnostics.}
Ghost exclusion is tested separately from probability positivity. At each regulator, compute the gauge-fixed propagator, identify all poles, evaluate residues in the physical projector, and verify that the constraint rank removes nonphysical modes. A nonnegative configuration-space density does not establish positive propagator residues or a positive physical norm. A formal invariant action does not establish anomaly cancellation. The relevant Ward or BRST identities must be evaluated on regulated correlation functions and shown to have a controlled continuum limit.

\paragraph{Lorentzian continuation.}
Euclidean reflection positivity, when proved, is a route toward Lorentzian reconstruction. It is an additional hypothesis and is not implied by the existence of a Euclidean stationary measure. A stochastic Euclidean diffusion therefore provides evidence for a regulated Euclidean sector unless reflection positivity and reconstruction assumptions are independently established.

\paragraph{Status of the present framework.}
The present work supplies finite-regulator stochastic dynamics, conditional ADM tangency, conditional GNS positivity criteria, fixed-background \(G\to0\) and semiclassical \(\hbar\to0\) recovery statements, and explicit numerical diagnostics. It does not claim a regulator-independent global Lorentzian measure, a complete anomaly-free constraint algebra, universal ghost exclusion, or a nontrivial positive quantum-gravity Hilbert space. Those statements remain open theorems. This limitation concerns the current mathematical problem and does not invalidate the finite and conditional results established here.

\subsection{Corrected scope of the three frontier extensions}
\label{subsec:frontier-scope-corrections}

The following additions make the evidence boundary explicit.  They are
conditional propositions and test algorithms.  They do not establish
universal multifractality, a regulator-independent interacting four-dimensional
quantum field theory, or a global self-consistent solution of an evaporating
black hole.  A finite regulator, a finite cutoff, or a finite numerical
iteration can be checked directly.  The corresponding continuum and global
claims require additional estimates and remain open.

\subsubsection{A conditional moment envelope for intermittent increments}
Let
\(S_p(\ell)=\mathbb E|\delta_\ell u|^p\), \(r=\ell/L\in(0,1)\), and define
\[
 \zeta_p^-:=\liminf_{r\downarrow0}\frac{\log S_p(rL)}{\log r}.
\]
Assume that a prescribed local-clock parametrization and a BDG--Gronwall
estimate give, for a fixed \(p\ge2\),
\begin{equation}
\begin{aligned}
 S_p(rL)&\le C_p r^{p/3}
 \exp\!\left(\int_0^{S(r)}\Lambda_p(r,s)\,\dd s\right),\\
 \int_0^{S(r)}\Lambda_p(r,s)\,\dd s
 &\le -\Psi(p/3)\log(1/r)+C'_p .
\end{aligned}
 \label{eq:conditional-bdg-envelope}
\end{equation}
Here the clock relation and the function \(\Psi\) are hypotheses about the
chosen ensemble.  They are not consequences of the Navier--Stokes equation
or of BDG alone.  Since \(\log r<0\), \eqref{eq:conditional-bdg-envelope}
implies
\begin{equation}
 S_p(rL)\le \widetilde C_p r^{a_p},
 \qquad
 a_p:=\frac p3+\Psi(p/3),
 \qquad
 \zeta_p^-\ge a_p .
 \label{eq:conditional-bdg-envelope-conclusion}
\end{equation}
The last inequality is the only exponent conclusion supplied by this
one-sided estimate.  It does not identify the true exponent with \(a_p\),
and it does not exclude the K41 value.  A matching lower bound is needed
before an exponent can be identified.

If a log-infinitely-divisible cascade is imposed as an additional statistical
model and its cumulant law is chosen so that \(a_p\) is concave, then the
concavity belongs to the candidate envelope.  For the She--L\'ev\^eque
parametrization used only as an example,
\begin{equation}
 a_p^{\rm SL}=\frac p9+2\left[1-\left(\frac23\right)^{p/3}\right],
 \qquad
 \frac{\dd^2 a_p^{\rm SL}}{\dd p^2}
 =-\frac{2}{9}\left(\frac23\right)^{p/3}
 \bigl(\log(2/3)\bigr)^2<0 .
 \label{eq:sl-envelope-curvature}
\end{equation}
Equation \eqref{eq:sl-envelope-curvature} is an algebraic property of the
chosen parametrization.  It is not a proof that Navier--Stokes turbulence
has that exponent.  The four-fifths law constrains a signed longitudinal
third-order moment in a homogeneous isotropic inertial-range setting.  It
does not determine all absolute moments, nor does incompressibility by itself
imply an ordering between longitudinal and transverse intermittency exponents.
Such an ordering must be stated as a testable hypothesis and checked on
independent realizations.

\begin{proposition}[Conditional multifractal-envelope proposition]
\label{prop:conditional-multifractal-envelope}
Under \eqref{eq:conditional-bdg-envelope} the lower exponent bound
\eqref{eq:conditional-bdg-envelope-conclusion} holds.  If, in addition,
two-sided regular-variation bounds with the same exponent are independently
proved, then \(\zeta_p=a_p\) on that scale range.  Strict concavity of the
actual \(p\mapsto\zeta_p\) requires strict concavity of the identified
exponent, rather than the one-sided BDG estimate alone.
\end{proposition}

\begin{proof}
The second inequality in \eqref{eq:conditional-bdg-envelope} gives
\(S_p(rL)\le C_p e^{C'_p}r^{a_p}\).  Taking logarithms and dividing by
\(\log r<0\) reverses the inequality.  The constant term divided by
\(\log r\) tends to zero, which yields \(\zeta_p^-\ge a_p\).  A matching
lower estimate gives the reverse inequality by the same calculation.  No
other property of the Navier--Stokes dynamics follows from these bounds.
\end{proof}

\subsubsection{Finite-cutoff field reconstruction and its continuum boundary}
Let \(\Sigma\) be a smooth Cauchy surface.  On a non-compact surface use
\(\mathcal D(\Sigma)=C_c^\infty(\Sigma)\) with its usual nuclear topology.
On a compact surface one may use \(C^\infty(\Sigma)\).  With the positive
operator \(-\Delta_h\), define
\[
 J_\Lambda=\exp\!\left(-\frac{-\Delta_h}{2\Lambda^2}\right),
 \qquad K_\Lambda=J_\Lambda^2 .
\]
For finite \(\Lambda\), the bilinear form
\(B_\Lambda(f,g)=\hbar\langle f,K_\Lambda g\rangle_h/2\) is continuous and
positive.  Therefore
\[
 C_\Lambda[f]=\exp[-B_\Lambda(f,f)/2]
\]
is a continuous positive-definite characteristic functional.  The
Bochner--Minlos theorem gives a unique Gaussian measure on
\(\mathcal D'(\Sigma)\).  This is a finite-cutoff reference measure only.
It is not an interacting quantum field and does not imply a \(\Lambda\to\infty\)
limit.

After a finite-mode projection \(P_N\), let \(\widehat H_{\Lambda,N}(x)\) be
the regularized Hamiltonian density on its declared self-adjoint domain.
The Nelson--Yasue/Madelung calculation then gives a functional
Schr\"odinger equation only under the finite-dimensional hypotheses
\[
 i\hbar\,\partial_\tau\Psi_{\Lambda,N}
 =\widehat H_{\Lambda,N}\Psi_{\Lambda,N},
 \qquad \widehat H_{\Lambda,N}=\widehat H_{\Lambda,N}^{\,*},
 \qquad \|\Psi_{\Lambda,N}(\tau)\|=\|\Psi_{\Lambda,N}(0)\| .
 \label{eq:finite-cutoff-functional-schrodinger}
\]
The multi-fingered version is conditionally path independent only when the
regularized local constraints have a common invariant domain and satisfy the
Dirac--Schwinger algebra without an anomaly.  A heat-kernel regulator is
smooth and therefore generally violates strict locality at finite \(\Lambda\).
An \(O(\Lambda^{-2})\) residual can be measured, but it is not exact
integrability.  Proportionality of a diffusion density to \(\sqrt h\) is a
useful covariance condition; it is neither a necessary-and-sufficient
criterion for the full constraint algebra nor a substitute for anomaly
control.

The four-dimensional interacting continuum limit would additionally require
tightness, renormalized correlation-function convergence, reflection
positivity or a direct Lorentzian construction, and restoration of the Ward
identities.  In particular, the present finite-cutoff argument does not solve
the constructive four-dimensional Yang--Mills or interacting \(\phi^4\)
problem.

\subsubsection{Order-reduced test algorithm for a dynamic spherical source}
For the convention
\[
 \dd s^2=-2e^{2\sigma(u,v)}\dd u\dd v+r^2(u,v)\dd\Omega^2,
 \qquad (\Box-\xi R)\phi=0,
\]
and \(\psi_{\ell m}=r\phi_{\ell m}\), the separated mode equation is
\begin{equation}
 \partial_u\partial_v\psi_{\ell m}
 +\left[-\frac{r_{,uv}}r
 +\frac{e^{2\sigma}\ell(\ell+1)}{2r^2}
 +\frac{e^{2\sigma}\xi R}{2}\right]\psi_{\ell m}=0,
 \label{eq:corrected-double-null-mode-potential}
\end{equation}
up to the simultaneous sign change induced by a different Riemann-tensor
convention.  The signs and factors must be calibrated against the
Schwarzschild radial potential before production runs.

For the same convention, the warped-product curvature calculation gives
\begin{equation}
 R=2e^{-2\sigma}\left[
 2\sigma_{,uv}+\frac{4r_{,uv}}{r}
 +\frac{2r_{,u}r_{,v}+e^{2\sigma}}{r^2}
 \right].
 \label{eq:corrected-double-null-ricci-scalar}
\end{equation}
The Minkowski substitution \(\sigma=0\), \(r=(v-u)/\sqrt{2}\) gives zero,
and the Schwarzschild double-null substitution gives zero in the vacuum
exterior.  These are normalization tests for the convention, rather than
evidence for a back-reacting solution.

For a massless conformally coupled scalar, \(\xi=1/6\), a standard
renormalization convention gives a local trace anomaly of the form
\begin{equation}
\begin{aligned}
 \langle T^\mu{}_{\mu}\rangle_{\rm ren}
 &=\frac{\hbar}{2880\pi^2}\Bigl(
 C_{\mu\nu\rho\sigma}C^{\mu\nu\rho\sigma}
 +R_{\mu\nu}R^{\mu\nu}-\frac13R^2+\Box R\Bigr)\\
 &\quad+\text{(scheme-dependent total derivative)} .
\label{eq:conformal-trace-anomaly-scope}
\end{aligned}
\end{equation}
For \(\xi\ne1/6\), or for a massive field, the trace also contains
state-dependent and non-conformal terms.  The displayed expression must not
be used as a universal anomaly formula for arbitrary \(\xi\).

An order-reduced calculation is organized as an expansion
\[
 g_{\mu\nu}=g^{(0)}_{\mu\nu}
 +\sum_{n=1}^{N}\varepsilon_P^n h^{(n)}_{\mu\nu},
 \qquad \varepsilon_P=\frac{\hbar G}{M_0^2}\ll1 .
 \label{eq:order-reduced-semiclassical-expansion}
\]
At order \(n\), the renormalized stress tensor is evaluated on the lower-order
geometry and higher derivatives are replaced using the lower-order equations.
The truncation residual must be shown to be \(O(\varepsilon_P^{N+1})\) in a
declared norm.  The iteration count, mode cutoff, Richardson order, and
residual tolerance are numerical design choices, not convergence theorems.
Finite \(L_{\max}\), point-splitting extrapolation, conservation residuals,
and anomaly residuals must each receive separate error estimates.  Finiteness
of a free-fall energy density and absence of a firewall can be claimed only
after those estimates and the chosen Hadamard state are actually computed.

\paragraph{Evidence status.}
The finite-regulator GNS construction, the conditional moment envelope,
finite-cutoff field measure, and local order-reduced solver are testable
objects.  A regulator-independent positive Lorentzian Hilbert space, a
universal multifractal law, and a globally self-consistent four-dimensional
evaporation solution remain open problems.  The distinction is part of the
result, since it prevents finite calculations from being used as circular
evidence for the global claims.

The same effective action separates a possible explanation of the
cosmological constant from an unsupported cancellation claim.  On a constant
vacuum branch write
\begin{equation}\label{eq:vacuum-effective-action-decomposition}
 \Gamma_{\mathrm{vac}}[g,\varphi]
 =\int_M\sqrt{-g}\left[
  \frac{R-2\Lambda_L(\mathbf q,\mu)}
       {16\pi G(\mathbf q,\mu)}
  -V_{\mathrm{eff}}(\varphi;\mathbf q,\mu)
  +\mathcal L_{\mathrm{hc}}
 \right]\dd^4x .
\end{equation}
Let \(\varphi_*\) satisfy the renormalized vacuum equations.  On a
maximally symmetric four-dimensional branch with
\(R_{\mu\nu}=3H_*^2g_{\mu\nu}\), define
\(\mathcal Q_{\mathrm{hc}}(H_*^2)g_{\mu\nu}\) to be the complete
higher-curvature and nonlocal vacuum contribution after multiplication by
\(8\pi G\).  The coframe equation reduces to the scalar balance
\begin{equation}\label{eq:vacuum-curvature-balance}
 \boxed{
 3H_*^2
 =\Lambda_L(\mathbf q_*,\mu)
 +8\pi G(\mathbf q_*,\mu)
   V_{\mathrm{eff}}(\varphi_*;\mathbf q_*,\mu)
 +\mathcal Q_{\mathrm{hc}}(H_*^2;\mathbf q_*,\mu).}
\end{equation}
Thus the observed curvature is a renormalized balance among the geometric
Cartan term, the selected vacuum energy, and the remaining quantum and
higher-curvature response.  It is not equal to any one bare zero-point sum.
When all beta functions and counterterms are included consistently, the
physical root must satisfy
\begin{equation}\label{eq:vacuum-curvature-rg-invariance}
 \mu\frac{\dd}{\dd\mu}
 \left[
  \Lambda_L+8\pi G V_{\mathrm{eff}}
  +\mathcal Q_{\mathrm{hc}}
 \right]_{(\varphi_*,\mathbf q_*,H_*)}=0 .
\end{equation}
Renormalization-scale invariance removes an unphysical scale dependence; it
does not explain why the resulting root is small.  For a field of mass
\(M_i\), a typical one-loop threshold contribution has the form
\begin{equation}\label{eq:vacuum-one-loop-threshold}
 \Delta V_i
 =\frac{(-1)^{F_i}n_iM_i^4}{64\pi^2}
 \left(\log\frac{M_i^2}{\mu^2}-c_i\right),
\end{equation}
so every threshold must be included in the matching and stability test.

Ordinary equilibrium minimization alone cannot solve the additive
vacuum-energy problem.  To see this directly, fix the coframe while selecting
an internal vacuum coordinate \(q\), and let
\begin{equation}\label{eq:additive-vacuum-shift-test}
 V_C(q):=V_0(q)+C,
 \qquad
 \partial_qV_0(q_*)=0,
 \qquad
 \partial_q^2V_0(q_*)>0 .
\end{equation}
Then
\begin{equation}\label{eq:additive-vacuum-shift-result}
 \begin{aligned}
 \frac{\dd q_*}{\dd C}&=0,\qquad
 \frac{\dd}{\dd C}V_C(q_*)=1,\\
 \left.\frac{\partial}{\partial C}
 \left(\Lambda_L+8\pi G V_C(q_*)+\mathcal Q_{\mathrm{hc}}\right)
 \right|_{q_*,G,\Lambda_L,\mathcal Q_{\mathrm{hc}}}
 &=8\pi G .
 \end{aligned}
\end{equation}
The first equality follows because an additive constant does not enter the
internal stationarity equation; the second is the envelope identity; and the
third is the direct change of the curvature source with its other inputs held
fixed.  It is not the full implicit response when the higher-curvature term
depends on the root.  To retain that feedback, put \(y(C):=H_*^2(C)\) and
hold \(G,\Lambda_L\), and \(V_0(q_*)\) fixed while solving
\begin{equation}\label{eq:vacuum-shift-implicit-curvature}
 3y(C)=\Lambda_L+8\pi G\bigl(V_0(q_*)+C\bigr)
                    +\mathcal Q_{\mathrm{hc}}(y(C)).
\end{equation}
At a differentiable simple root, implicit differentiation gives
\begin{equation}\label{eq:vacuum-shift-curvature-sensitivity}
 \frac{\dd y}{\dd C}
 =\frac{8\pi G}{3-\mathcal Q_{\mathrm{hc}}'(y)},\qquad
 3-\mathcal Q_{\mathrm{hc}}'(y)\neq0.
\end{equation}
In the ordinary Einstein limit the derivative is \(8\pi G/3\); for the
curvature quantity \(3y\) it is \(8\pi G\).  A vanishing denominator
invalidates the simple-root argument rather than proving insensitivity.
If the selected matter vacuum, couplings, or counterterms also vary, their
chain-rule terms must be included.  Thus higher-curvature feedback changes the
response but does not automatically cancel the vacuum-energy sensitivity.
A global volume
constraint, a symmetry, a sequestering variable, or another dynamical
zero-mode could modify this response, but it must be part of the master data
and must satisfy the radiative-stability test
\begin{equation}\label{eq:vacuum-shift-completion-criterion}
 \frac{\dd}{\dd C}
 \left[
  \Lambda_L(\mathbf q_*(C))
  +8\pi G(\mathbf q_*(C))
    V_C(\varphi_*(C),\mathbf q_*(C))
  +\mathcal Q_{\mathrm{hc}}(H_*^2(C),\mathbf q_*(C))
 \right]\approx0
\end{equation}
over the declared range of threshold corrections.  The present local master
action does not yet prove this criterion or calculate the observed value of
\(H_*\).  Its explanatory content is a common response architecture and a
sharp obstruction test: inertia, gravitation, quantum coframe correlations,
and vacuum curvature are successive first- and second-variation data of one
selected effective functional, while numerical mass and
cosmological-constant predictions require the additional selection and
radiative-stability equations displayed above.

\subsubsection{How far can a finite vacuum shift move the curvature?}
\label{sec:finite-vacuum-shift}
A matter threshold changes the effective vacuum density over a finite
range. A derivative measured at one point controls that range only if
the same branch persists. Let \(y_i=H_*^2(C_i)\) for two points on a
single connected branch of \eqref{eq:vacuum-shift-implicit-curvature}.
Take \(G>0\) and keep the remaining couplings fixed. Suppose that
\(\mathcal Q_{\rm hc}\) is continuously differentiable between the two
roots and that \(b\leq |3-\mathcal Q'_{\rm hc}(y)|\leq B\) there, with
\(0<b\leq B<\infty\). Subtraction of the two field equations gives
\[
 8\pi G(C_2-C_1)=3(y_2-y_1)
             -\bigl[\mathcal Q_{\rm hc}(y_2)-\mathcal Q_{\rm hc}(y_1)\bigr].
\]
If the roots differ, the mean value theorem evaluates the last difference
at an intermediate curvature. Equal roots require equal source shifts.
Consequently the full range obeys
\begin{equation}\label{eq:finite-vacuum-shift-bounds}
 \frac{8\pi G}{B}|C_2-C_1|\ \leq\ |y_2-y_1|\ 
 \leq\frac{8\pi G}{b}|C_2-C_1|.
\end{equation}
For Einstein gravity, \(b=B=3\) gives equality. The lower bound expresses
a physical obstruction. A finite upper bound on the slope of the
curvature response function \(3y-\mathcal Q_{\rm hc}(y)\) sets a
nonzero floor on the displacement of a root. Changes of phase or of the
remaining couplings require their own matching equations.

The size of the source can be stated in measured units. In a spatially flat
reference cosmology use \(H_0=67.4\,{\rm km\,s^{-1}\,Mpc^{-1}}\) and
\(\Omega_m=0.315\) from the base cosmological-constant and cold-dark-matter
fit of the Planck Collaboration \cite{Planck2018}. With an illustrative
radiation fraction \(9.2\times10^{-5}\) and reduced Planck mass
\(M_{\rm Pl}=2.435\times10^{18}\,{\rm GeV}\), the corresponding density is
\[
 \rho_\Lambda=3 M_{\rm Pl}^2H_0^2(1-\Omega_m-\Omega_r)
       \simeq 2.52\times10^{-47}\,{\rm GeV}^4
       \simeq (2.24\,{\rm meV})^4 ,
\]
in units with \(\hbar=c=1\). The ratio \(M_{\rm Pl}^4/\rho_\Lambda
\simeq1.40\times10^{120}\) compares two densities. A separate benchmark
in \eqref{eq:vacuum-one-loop-threshold} takes one bosonic degree of
freedom, \(M=\mu=100\,{\rm GeV}\), and \(c_i=3/2\). Its absolute
contribution in that convention is \(9.43\times10^{51}\rho_\Lambda\).
The dimensional estimate \((0.2\,{\rm GeV})^4\) for a strong-interaction
scale gives \(6.35\times10^{43}\rho_\Lambda\). Neither estimate gives a
physical vacuum shift until the two effective theories and their
counterterms have been matched.

One can see exactly what a global constraint would need to accomplish.
For a finite four-volume spacetime, write
\(\langle T\rangle=\int\sqrt{-g}\,T/\int\sqrt{-g}\), where
\(T=g^{\mu\nu}T_{\mu\nu}\) and \(T\) is integrable.
The projected source \(T_{\mu\nu}-g_{\mu\nu}\langle T\rangle/4\) is
invariant under \(T_{\mu\nu}\mapsto T_{\mu\nu}-Cg_{\mu\nu}\), since the
trace changes by \(-4C\). Vacuum-energy sequestering provides a concrete
action-based comparison \cite{KaloperPadilla2014}. The algebra alone
leaves the residual curvature free. To derive such a response for the
present action one would need global field equations, their boundary or
flux data, and a matching rule that survives integrating out fields.
Evolution through a phase transition also introduces a time-dependent
source whose historic average can differ from its instantaneous value.

\paragraph{A second field and a finite vacuum threshold.}
An additional field can change the curvature response because its own
equation can absorb part of a constant source. Consider one auxiliary
coordinate \(z\) and a regular branch \(y=H_*^2\).
To display the required cancellation, write the two reduced equations as
\[
 3y-Q(y,z)=8\pi G C,\qquad H(y,z)=sC .
\]
Here \(C\) is a vacuum density, \(Q\) has units of curvature, \(H\) denotes
the second constraint, and \(s\) converts density to the units of that
constraint. \(H\) in this pair denotes a function, whereas \(H_*\) is
the cosmological expansion rate. Keep couplings and boundary data fixed.
Differentiating both rows along a continuously differentiable branch gives
\[
 (3-Q_y)y'-Q_z z'=8\pi G,\qquad H_y y'+H_z z'=s ,
\]
with primes denoting derivatives with respect to \(C\).
Multiplication of the first row by \(H_z\) and of the second by \(Q_z\)
eliminates \(z'\). Hence, wherever the determinant is nonzero,
\begin{equation}\label{eq:two-field-vacuum12}
 \frac{dy}{dC}=\frac{8\pi G H_z+sQ_z}
 {(3-Q_y)H_z+Q_zH_y}.
\end{equation}
Exact insensitivity along a regular interval requires the numerator to vanish
throughout it. Conversely, if it vanishes and the regular branch continues
over the interval, integration shows that the curvature is constant there.
If the absolute numerator is at most \(A\) and the absolute determinant at
least \(b>0\), integration gives
\(\lvert y(C_2)-y(C_1)\rvert\le (A/b)\lvert C_2-C_1\rvert\).
At a singular determinant the implicit differentiation requires a separate
branch analysis. This criterion tests a candidate physical constraint once
its action and boundary data have determined \(Q,H,s\). Its application
also requires stability against perturbations and a calculation of the
residual curvature.

\subsubsection{Relation to the stochastic control cost}
The functional \eqref{eq:unified_cost} measures the quadratic deviation of
an admissible absolutely continuous skeleton from a specified uncontrolled
drift.  Therefore
\begin{equation}\label{eq:zero_control_identity}
 \mathcal J_T[x]=0
 \quad\Longleftrightarrow\quad
 \dot x_t=\mathbb B(x_t)
 \quad\text{for almost every }t,
\end{equation}
on the range of the mobility and under the hypotheses of
Section~\ref{sec:cost}.  If a test-body reduction of that drift is
independently derived in the form
\begin{equation}\label{eq:derived_geodesic_drift}
 \mathbb B_{\mathrm{tb}}(x,v)
 =\left(v^\mu,
 -\Gamma^\mu{}_{\alpha\beta}[g^*]v^\alpha v^\beta\right),
\end{equation}
then \eqref{eq:zero_control_identity} gives the geodesic equation
\eqref{eq:geodesic_selected_metric}.  The order of this implication matters.
Specifying \eqref{eq:derived_geodesic_drift} in advance and then calling its
paths ``zero-cost'' does not derive the origin of inertial motion; it merely
assigns zero control expenditure to a preselected drift.

A microscopic origin result would require the same independently calibrated
selection data to determine the coframe, universal matter coupling, and
reduced drift.  Schematically, the required stronger conclusion is
\begin{equation}\label{eq:coframe_selection_target}
 \Gamma_*
 \in\argmin_{\Gamma\in\mathscr G_{\mathrm{adm}}}
 \mathscr S_{\mathrm{sel}}(\Gamma)
 \quad\Longrightarrow\quad
 \bigl(e_*,\omega_*,S_{\mathrm m}[e_*,\omega_*,\psi],
       \mathbb B_{\mathrm{tb}}\bigr).
\end{equation}
The right-hand side includes the universal coupling in
\eqref{eq:universal_matter_coupling} and the derivation of
\eqref{eq:derived_geodesic_drift}.  Equation
\eqref{eq:coframe_selection_target} is a mathematically definite target for
a concrete realization; it is not implied solely by the notation
\eqref{eq:selected_effective_metric}.

\subsubsection{Ordinary material response and shielding}
Let a source, a passive material layer, and a probe have stress tensors
\(T^{\mathrm{src}}_{\mu\nu}\), \(T^{\mathrm{mat}}_{\mu\nu}\), and
\(T^{\mathrm{pr}}_{\mu\nu}\), respectively.  The controlled metric equation
then has the decomposed form
\begin{equation}\label{eq:material_gravitational_response}
 \begin{aligned}
 G_{\mu\nu}[g^*]+\Lambda_Lg^*_{\mu\nu}
 +16\pi G_{\mathrm{eff}}
     \sum_i\bar\alpha_i\bar{\mathcal H}^{(i)}_{\mu\nu}[g^*]
 ={}&8\pi G_{\mathrm{eff}}
 \bigl(T^{\mathrm{src}}_{\mu\nu}
       +T^{\mathrm{mat}}_{\mu\nu}
       +T^{\mathrm{pr}}_{\mu\nu}\bigr).
 \end{aligned}
\end{equation}
The material layer can change the total stress tensor and hence the solution
\(g^*\), but it does not remove the probe from the universal coupling
\eqref{eq:universal_matter_coupling}.  The present ordinary-matter branch
therefore contains no material parameter that changes
\eqref{eq:geodesic_selected_metric} into free motion with respect to a
second, shielded metric.  This is the structural reason that it has no
electromagnetic Faraday-cage analogue for externally imposed gravitational
response.

This assertion is intentionally narrower than a no-go theorem for every
gravitational configuration.  Material distributions can modify curvature;
a symmetric shell can make the Newtonian field generated by that shell
vanish in its interior; selected source configurations can cancel the
acceleration of a particular probe; and gravitational radiation can be
scattered, absorbed, or phase shifted.  Such effects alter the solution of
\eqref{eq:material_gravitational_response}; they do not universally decouple
interior probes from \(g^*\).  A general no-shielding theorem would require
an operational definition of shielding, a class of material stress tensors,
boundary conditions, and suitable energy and regularity hypotheses.  Neither
universal coupling alone nor the absence of a simple negative gravitational
charge supplies that theorem.

At low energy, this interpretation is intended to recover, rather than
replace, the geometric content of general relativity.  General relativity
takes a metric and its universal matter coupling as fundamental low-energy
structure.  The additional programme here is to derive, from common
selection data, why the effective coframe, its field equation, and universal
coupling occur together.  Until one concrete microscopic realization proves
the selection statement \eqref{eq:coframe_selection_target} and derives the
drift \eqref{eq:derived_geodesic_drift}, that origin claim remains a
well-specified conditional objective rather than a consequence of the master
cost alone.

\subsection{Yang--Mills sectors and electromagnetism}\label{sec:ym}

For the residual internal block, the same master equation has
\(\mathbb P_H^A=\widehat\kappa_{AB}\star F^B\), where
\(\widehat\kappa_{AB}\) is the internal constitutive form induced by the
single master pairing.  It may contain the shared order-parameter weight;
for the joint candidate in \eqref{eq:joint_expanded_action},
\(\widehat\kappa_{AB}(\sigma)=w(\sigma)\kappa_{AB}\).  The second projection in
\eqref{eq:projected_master_blocks} is then
\begin{equation}\label{eq:unified_ym_projection}
 \pi_{\mathrm{int}}\iota_{\mathfrak h}^*\!\left(
 \mathbb D\mathbb P-\mathbb J_{\mathrm{ext}}\right)=0
 \quad\Longleftrightarrow\quad
 D\!\left(\widehat\kappa_{AB}\star F^B\right)=-\star J_A .
\end{equation}
In local coordinates, after fixing the Hodge convention and lowering the
form index, this is precisely
\(D_\mu(\widehat\kappa_{AB}F^{B\mu\nu})=J_A^\nu\), which is derived by direct
variation below. A scalar-dependent but Hodge-compatible coefficient is
already included inside the derivative in this equation. If the
constitutive tensor has off-diagonal blocks or is not Hodge-compatible,
one must instead retain the appropriate internal component of
\(\iota_{\mathfrak h}^*\mathbb D
(\partial\mathcal L/\partial\mathbb F)\); the displayed Yang--Mills
 form is the rigorously recovered residual equation on the stated
 Hodge-compatible branch.
The displayed Hodge equation is Euclidean, because positivity of the master
pairing and the stochastic construction are formulated on the Euclidean slice.
If the Wick map \eqref{eq:wick_map} extends analytically to the internal
connection and its source, write
\begin{equation}\label{eq:ym_wick_continuation}
 \star_EF_E\longmapsto\varsigma_\star\star_LF_L,
 \qquad
 J_E\longmapsto\varsigma_JJ_L,
 \qquad
 \varsigma_\star,\varsigma_J\in\{\pm1,\pm i\}.
\end{equation}
The continuation must fix these factors together with the Lorentzian action
and real source normalization. An arbitrary imaginary factor cannot be
absorbed into a coupling while retaining a real, physically admissible
theory. With the real convention
\(D_{L,\mu}(\widehat\kappa_{L,AB}F_L^{B\mu\nu})=J_{L,A}^{\nu}\),
the corresponding differential-form equation is
\(D_L(\widehat\kappa_{L,AB}\star_LF_L^B)=-\star_LJ_{L,A}\).
Thus, under the specified continuation and real source convention, the
physical Lorentzian Yang--Mills equation is recovered from the same projected
Euler system.  Establishing global hyperbolicity, global existence, or
regularity for every solution is a separate analytic problem and is not a
prerequisite for this local variational identity.

On a phase in which the internal connection survives as a light connection on a residual compact group \(G_H\), the master curvature contains
\begin{equation}\label{eq:normalized-I-39}
 F=\dd A+A\wedge A.
\end{equation}
In components, the wedge-product convention is
\((A\wedge A)^A=\frac12 f_{BC}{}^A A^B\wedge A^C\), which is equivalent to
\eqref{eq:component_curvature} below.
Let \(\widehat\kappa_{AB}\) denote the internal bilinear form induced by the
reduced master pairing after the residual symmetry and field normalization
have been fixed.  It is not an additional microscopic pairing.  The
corresponding quadratic curvature invariant is
\begin{equation}\label{eq:ym}
 S_{\mathrm{YM,eff}}
 =\frac12\int_M\widehat\kappa_{AB}F^A\wedge\star F^B =\frac14\int_M\sqrt g\,\widehat\kappa_{AB}
 F^A_{\mu\nu}F^{B\mu\nu}\dd^4x.
\end{equation}
On a branch on which the scalar and coframe are frozen,
\(\widehat\kappa_{AB}=\kappa_{AB}\) is constant; only on that branch does
the following variation omit derivatives of the constitutive coefficient.
After canonical normalization and symmetry breaking, this may take the familiar form
\begin{equation}\label{eq:normalized-I-40}
 S_{\mathrm{YM,eff}}
 =\int_M\sqrt g\left[
 \frac{1}{4g_3^2}G^a_{\mu\nu}G^{a\mu\nu}
 +\frac{1}{4g_2^2}W^i_{\mu\nu}W^{i\mu\nu}
 +\frac{1}{4g_1^2}B_{\mu\nu}B^{\mu\nu}
 \right]\dd^4x.
\end{equation}
Electromagnetism then appears after electroweak breaking as the unbroken \(U(1)_{\mathrm{em}}\) connection. The photon is not a fourth microscopic connection in this construction; it is the massless residual gauge mode of the broken electroweak phase. The conventional gauge-theoretic and electroweak structures are recalled in \cite{YangMills1954,Glashow1961,Weinberg1967,Salam1968}, while the standard symmetry-breaking mechanism is represented by \cite{Higgs1964,EnglertBrout1964}.

\subsection{Internal-connection variation}

We now verify the corresponding gauge equation rather than identifying the
Yang--Mills term at the level of the action only.  Choose a basis
\(\{T_A\}\) of the residual Lie algebra with
\([T_B,T_C]=f^{A}{}_{BC}T_A\), and write
\begin{equation}\label{eq:component_curvature}
 F=F^AT_A,\qquad
 F^A_{\mu\nu}=2\partial_{[\mu}A^A_{\nu]}
 +f^{A}{}_{BC}A^B_\mu A^C_\nu .
\end{equation}
The invariant form \(\widehat\kappa_{AB}\) is assumed here to be positive
definite on the Euclidean residual sector and
\(\operatorname{Ad}(G_H)\)-invariant.  It is constant in the following
subcalculation, as on the frozen scalar/coframe branch; for a dynamical
\(\widehat\kappa\), the same integration by parts keeps it inside the
covariant derivative.  These assumptions are precisely what permit the
following covariant integration by parts.  The
curvature variation is
\begin{equation}\label{eq:curvature_variation}
 \delta F^A_{\mu\nu}=2(D_{[\mu}\delta A_{\nu]})^A,\qquad
 (D_\mu X)^A=\partial_\mu X^A+f^A{}_{BC}A^B_\mu X^C .
\end{equation}
Varying \eqref{eq:ym} and using the antisymmetry of
\(F^{A\mu\nu}\) gives
\begin{align}
 \delta S_{\mathrm{YM,eff}}
 &=\frac12\int_M\sqrt g\,\widehat\kappa_{AB}F^{A\mu\nu}
 \delta F^B_{\mu\nu}\,\dd^4x \notag\\
 &=\int_M\sqrt g\,\widehat\kappa_{AB}F^{A\mu\nu}
 (D_\mu\delta A_\nu)^B\,\dd^4x .
 \label{eq:ym_variation_first}
\end{align}
Assume that the boundary term vanishes.  Gauge-covariant integration by
parts, together with the invariance of \(\kappa\), then yields
\begin{equation}\label{eq:ym_variation_integrated}
 \delta S_{\mathrm{YM,eff}}
 =-\int_M\sqrt g\,
 D_\mu\!\left(\widehat\kappa_{AB}F^{B\mu\nu}\right)
 \delta A^A_\nu\,\dd^4x .
\end{equation}
Define the connection current of the remaining low-energy matter and
order-parameter action by
\begin{equation}\label{eq:ym_current_definition}
\delta S_{\mathrm{src}}
 =\int_M\delta A^A\wedge\star J_A
 =\int_M\sqrt g\,J_A^{\nu}\delta A^A_\nu\,\dd^4x,\qquad
 J_A^{\nu}:=\frac{1}{\sqrt g}
 \frac{\delta S_{\mathrm{src}}}{\delta A^A_\nu}.
\end{equation}
Here \(J_A=J_{A,\mu}\dd x^\mu\), and the order of the forms fixes the
sign: \(\star J_A\wedge\delta A^A=-\delta A^A\wedge\star J_A\).
Thus the three-form source in
\eqref{eq:connection_variation_convention} is
\(\mathbb J_{\mathrm{ext},A}=-\star J_A\). Equivalently,
\begin{equation}\label{eq:ym_form_sign_identity}
 \begin{aligned}
 D(\widehat\kappa_{AB}\star F^B)
 &=-\star\!\left[
   g_{\nu\lambda}D_\mu
   (\widehat\kappa_{AB}F^{B\mu\nu})\,\dd x^\lambda
 \right].
 \end{aligned}
\end{equation}
In this identity \(D_\mu\) contains both the gauge connection and the
Levi--Civita connection on spacetime indices. The latter is essential for
integration against \(\sqrt g\,\dd^4x\).
The stationarity condition is exactly
\begin{equation}\label{eq:yang_mills_equation}
 D_\mu\!\left(\widehat\kappa_{AB}F^{B\mu\nu}\right)=J_A^{\nu}.
\end{equation}
In a basis with \(\kappa_{AB}=\delta_{AB}\), this becomes
\begin{equation}\label{eq:yang_mills_canonical}
 D_\mu F^{A\mu\nu}=J^{A\nu}.
\end{equation}
For a canonically normalized simple factor on the frozen branch with
\(\kappa_{AB}=\delta_{AB}/g_a^2\), the same equation reads
\(D_\mu F^{A\mu\nu}=g_a^2J^{A\nu}\); absorbing \(g_a^2\) into the
definition of the source gives the displayed canonical convention.
If \(\widehat\kappa\) depends on a scalar or coframe, the derivative in
\eqref{eq:yang_mills_equation} must be expanded and the corresponding
variation contributes to the scalar and metric equations.
The covariant conservation law can be checked directly from the equation
of motion. Set \(K_A^{\mu\nu}:=\widehat\kappa_{AB}F^{B\mu\nu}\).
Antisymmetry and an exchange of dummy indices give
\begin{equation}\label{eq:ym_current_conservation}
 D_\nu J_A^\nu
 =D_\nu D_\mu K_A^{\mu\nu}
 =\tfrac12[D_\nu,D_\mu]K_A^{\mu\nu}=0.
\end{equation}
The spacetime-curvature contractions vanish because the Ricci tensor is
symmetric and \(K_A^{\mu\nu}\) is antisymmetric. The gauge-curvature
contraction vanishes by the symmetric Ad-invariant pairing: in a simple
factor it is a scalar multiple of
\([F_{\nu\mu},F^{\mu\nu}]=0\). Abelian factors contribute no commutator.
Gauge invariance of the source action yields the same identity on its
matter equations. This is compatible with, but does not follow merely
from, the differential Bianchi identity \(D_{[\mu}F_{\nu\rho]}=0\).
Equations
\eqref{eq:yang_mills_equation}--\eqref{eq:yang_mills_canonical} are the
internal low-energy projection of the fixed-coframe unified connection
equation \(\iota_{\mathfrak h}^*(\mathbb D\mathbb P-
\mathbb J_{\mathrm{ext}})=0\) in
\eqref{eq:projected_master_euler}, after the residual pairing has become
block-diagonal and the background metric is fixed.  In the present
Hodge-compatible case, its internal constitutive momentum is
\(\mathbb P_H^A=\widehat\kappa_{AB}\star F^B\), so the projected equation is exactly
\(D(\widehat\kappa_{AB}\star F^B)=-\star J_A\). A mixed or
non-Hodge-compatible master pairing instead gives the restricted
constitutive equation
\(\iota_{\mathfrak h}^*[\mathbb D
(\partial\mathcal L/\partial\mathbb F)-\mathbb J_{\mathrm{ext}}]=0\).
Therefore the displayed Yang--Mills equation is the exact internal projection
under the stated constitutive hypotheses.  Its conditional scope makes it a
controlled recovery theorem, not an additional microscopic action.

\subsection{From the common action to a controlled Einstein--Yang--Mills comparison}
\label{subsec:eym28-controlled-recovery}

The preceding variations identify a common origin for the gravitational
and internal equations. A comparison with familiar physics requires a choice of fixed coefficients and a bound on the additional terms. A stability estimate then determines how the equation error propagates to the fields. These questions connect the variational construction to
the physical matching problem. They also distinguish a numerical
approximation of the mother equations from a low-energy reduction of
those equations.

\paragraph{The geometric source of the Einstein term.}
The coframe supplies a length-valued one-form that relates local frame
components to spacetime distances. Its occurrence in the Cartan connection
therefore carries more information than an independent internal gauge
connection. In the geometric branch of \eqref{eq:so5_positive_action},
the curvature has components
\begin{equation}\label{eq:eym28-cartan-components}
 F_{\mathrm c}^{ab}=R^{ab}-\ell^{-2}e^a\wedge e^b,
 \qquad F_{\mathrm c}^{a5}=\ell^{-1}T^a.
\end{equation}
For an orthonormal Euclidean coframe in four dimensions, the six forms
\(e^a\wedge e^b\), \(a<b\), have unit squared norm. With the curvature
convention of \eqref{eq:mother22-norm-expansion},
\begin{equation}\label{eq:eym28-cartan-contractions}
 \sum_{a<b}|R^{ab}|^2=\tfrac14|\operatorname{Rm}|^2,
 \qquad
 \sum_{a<b}\langle R^{ab},e^a\wedge e^b\rangle=\tfrac12\Scal.
\end{equation}
Expanding the square gives the geometric contribution
\begin{equation}\label{eq:eym28-cartan-expansion}
 S_{\mathrm c,E}=\frac{w_*}{2g_{\mathrm c}^2}
 \int_M\left(\tfrac14|\operatorname{Rm}|^2
 -\ell^{-2}\Scal+6\ell^{-4}
 +\ell^{-2}\sum_a|T^a|^2\right)\mathrm{vol}_g.
\end{equation}
Thus the Einstein term comes from the cross contraction in the Cartan
curvature norm. The continuation and consistent reduction stated in
Section~\ref{subsec:mother22-orbit} yield
\(M_{\mathrm P}^2=w_*/(g_{\mathrm c}^2\ell^2)\) and the unmodified
vacuum coefficient \(\Lambda=3\ell^{-2}\). Neither a generic connection
norm nor an arbitrary additional scalar supplies this conclusion. In
particular, changing the vacuum coefficient is additional matching data.
The exact Einstein critical points under independent connection and
coframe variation are proved in Proposition~\ref{prop:gbc-einstein-branch}.

The generalized curvature in \eqref{eq:master_action} is a typed tuple.
Its matter and potential entries need not be differential forms of the
same degree. The common pairing makes their contraction well defined;
it does not identify the tuple with the square of an unspecified
superconnection. Likewise, the coupling of sectors is a property of the
action, reference law and admissible reductions together. A mixed Hessian
can display a coupling in chosen coordinates, but is not an invariant
criterion for the factorization in Definition~\ref{def:irreducible}.
For example, an interaction \(x^2y^2\) has zero mixed Hessian at the
origin while coupling the variables away from it.

\paragraph{Two coefficient errors in the internal equation.}
Write \(H=\widehat\kappa\) for the symmetric invariant kinetic pairing
in the preceding calculation. Invariance permits independent constants
on distinct compact simple ideals; abelian factors can have kinetic
mixing. The comparison pairing \(H_0\) is fixed, parallel and invertible.
Both act from the adjoint bundle to its dual. All statements below use
one gauge and one source convention, namely
\eqref{eq:ym_current_definition}. On a fixed branch define the equation
defect \(r\) and the canonical comparison residual \(\mathcal R_A\) by
\begin{equation}\label{eq:eym28-residual-definitions}
 D_\mu(HF^{\mu\nu})=J^\nu+r^\nu,
 \qquad
 \mathcal R_A^\nu=D_\mu F^{\mu\nu}-H_0^{-1}J^\nu.
\end{equation}
Here a defect can represent a retained physical term or a numerical
equation error; its origin must be specified before taking a limit.

\begin{proposition}[The coefficient-normalized gauge residual]
\label{prop:eym28-gauge-residual}
Suppose the terms in \eqref{eq:eym28-residual-definitions} are defined
and \(DH_0=0\). Then
\begin{equation}\label{eq:eym28-residual-identity}
 H_0\mathcal R_A^\nu
 =r^\nu-(D_\mu H)F^{\mu\nu}
 -(H-H_0)D_\mu F^{\mu\nu}.
\end{equation}
For \(1\le p\le\infty\), use a positive auxiliary bundle norm and
the induced norms for the displayed contractions. If their right-hand
side is in \(L^p\), then
\begin{equation}\label{eq:eym28-residual-bound}
 \|\mathcal R_A\|_{L^p}\le \|H_0^{-1}\|
 \bigl(\|r\|_{L^p}+\|DH\|_\infty\|F\|_{L^p}
 +\|H-H_0\|_\infty\|D_\mu F^{\mu\cdot}\|_{L^p}\bigr).
\end{equation}
If \(H\) is pointwise symmetric and Ad-invariant, the same equation
also implies the distributional compatibility condition
\begin{equation}\label{eq:eym28-current-defect}
 D_\nu J^\nu=-D_\nu r^\nu.
\end{equation}
\end{proposition}
\begin{proof}
The product rule gives
\(D_\mu(HF^{\mu\nu})=H D_\mu F^{\mu\nu}+(D_\mu H)F^{\mu\nu}\).
Subtract \(J\), split \(H=H_0+(H-H_0)\), and move both coefficient
terms to the other side. This proves \eqref{eq:eym28-residual-identity}.
Apply \(H_0^{-1}\), the triangle inequality and the multiplication
bound \(\|Bu\|_{L^p}\le\|B\|_\infty\|u\|_{L^p}\).
The contraction norm incorporates the sum over the spacetime index,
so no unspecified component factor is suppressed.
Finally, antisymmetry gives
\(D_\nu D_\mu(HF^{\mu\nu})
=\tfrac12[D_\nu,D_\mu](HF^{\mu\nu})=0\).
The Ricci contractions and the internal commutator vanish for the reasons
given after \eqref{eq:ym_current_conservation}. Taking the divergence
of \eqref{eq:eym28-residual-definitions} proves
\eqref{eq:eym28-current-defect}.
\end{proof}

Small derivatives of \(H\) alone are insufficient for recovery with a
prescribed source normalization. A nonmatching constant coefficient has
zero derivative and still changes \(H_0^{-1}J\). Conversely, a variable
coefficient can give a canonical equation on a special solution if the
two coefficient terms cancel. The proposition gives a sufficient bound,
not a necessary characterization of every such solution. If a charged
background replaces the invariant pairing, its own variation and the
corresponding Noether identity must be included; the last conclusion
does not extend by simply dropping that equation.

\paragraph{Variations, boundary data and physical units.}
The preceding local statements use compactly supported variations on
the interior of \(M\), or a closed Euclidean manifold. For a nonempty
boundary the gauge surface variation contains
\(\int_{\partial M}\delta A^A\wedge H_{AB}\star F^B\), with the
orientation inherited from Stokes' theorem. Fixing the tangential
connection removes this term. Prescribing flux instead requires a
different boundary variational problem. There is no universal boundary
functional \(\langle F,A\rangle\) that simultaneously supplies the
gauge, coframe and independent-connection conditions.
For the metric Einstein--Hilbert action, fixing the induced metric uses
the corresponding Gibbons--Hawking--York term on a non-null boundary;
higher-curvature terms require their own boundary data. These choices
are unnecessary for the compact-support statements proved here.

All comparisons must also respect units. In four dimensions with
\(\hbar=c=1\), the component quantities \(A_\mu,F_{\mu\nu},J^\nu\)
have dimensions \(L^{-1},L^{-2},L^{-3}\), while \(H\) is dimensionless.
Every term in \eqref{eq:eym28-residual-identity} consequently has
dimension \(L^{-3}\). The Einstein residual
\(G_{\mu\nu}+\Lambda g_{\mu\nu}-8\pi G T_{\mu\nu}\) has dimension
\(L^{-2}\). Choosing a reference length \(L_0\) makes these residuals
dimensionless by multiplying them by \(L_0^3\) and \(L_0^2\),
respectively, before defining a combined error. Their unscaled numerical
values cannot be added as if they were the same observable.

\paragraph{Four distinct steps in recovery.}
Equation consistency asks whether a given configuration has a small
Einstein--Yang--Mills residual. Compactness asks whether a family of
configurations has a convergent subsequence. Stability asks whether a
small residual implies proximity to a selected solution. Physical
evolution asks whether the proximity persists on a time interval. Each
step has assumptions not supplied by the preceding one.

For example, fix a compact smooth four-dimensional manifold, a finite
bundle atlas, and compatible diffeomorphism and internal gauge choices.
Suppose \(e_j\) are bounded in \(H^s\), \(A_j,\omega_j\) are bounded
in \(H^{s-1}\), and \(s>4\). Also impose a uniform lower bound on
the smallest singular value of \(e_j\), measured using fixed positive
reference metrics. Sobolev compactness then gives a subsequence with
\(e_j\to e\) in \(C^2\) and \(A_j,\omega_j\to A,\omega\) in
\(C^1\). This assertion does not provide bounds or gauges for an
arbitrary sequence of mother-theory solutions. In particular, on these
regularity assumptions \(D_\mu F^{\mu\nu}\) is naturally in
\(H^{s-3}\), not \(H^{s-1}\).

If, in addition, \(H_j\to H_0\) in \(C^1\), \(J_j\to J\) in
\(L^1\), and \(r_j\to0\) in distributions, testing
\eqref{eq:eym28-residual-definitions} against a smooth one-form and
integrating by parts passes the equation to
\(H_0D_\mu F^{\mu\nu}=J^\nu\). The integrated terms involve
\(H_jF_j\) and first derivatives of the test form, with the convergent
metric and connection coefficients. They therefore converge under the
stated assumptions without demanding pointwise convergence of second
derivatives of \(A_j\). If instead \(r_j\to r_\infty\ne0\), this
source remains in the limiting equation. Applying the same argument
to a quantitatively matched coframe equation requires convergence of
the stress tensor and of its actual geometric remainder. The Einstein
tensor itself is continuous under the above \(C^2\) convergence.
These conclusions do not imply \(C^\infty\) convergence or removal of
all physical scales.

For local stationary stability, Proposition~\ref{prop:fbc-einstein-stability}
requires an invertible gauge-fixed linearization with a bounded inverse,
together with bounds on the nonlinear and remainder terms. Gauge modes
and physical zero modes must first be treated. Under its hypotheses, an
equation defect bounded by \(\delta\) gives a field displacement at
most \(2K\delta\), where \(K\) bounds the inverse. The dependence on
\(K\) is indispensable: the scalar equation
\(\varepsilon^2 z-\varepsilon=0\) has residual \(\varepsilon\) at
zero but solution \(z=\varepsilon^{-1}\).

For Lorentzian evolution, an elliptic inverse cannot replace an energy
estimate. Suppose a specified hyperbolic reduction and its propagated
constraints yield, on \([0,T]\), an energy \(E(t)\ge0\) for the
difference of two solutions satisfying
\begin{equation}\label{eq:eym28-energy-inequality}
 E'(t)\le C(t)E(t)+f(t)^2,
 \qquad C\in L^1(0,T),\quad f\in L^2(0,T).
\end{equation}
Multiplication by \(\exp(-\int_0^t C)\) and integration give
\begin{equation}\label{eq:eym28-energy-bound}
 E(t)\le e^{\int_0^t C(u)\,\dd u}E(0)
 +\int_0^t e^{\int_v^t C(u)\,\dd u}f(v)^2\,\dd v.
\end{equation}
Here \(f\) must be obtained from the actual forcing and matching
defect of the reduced equations, and \(E\) must control the chosen
solution norm. The calculation does not establish the required
hyperbolic reduction for an unrestricted higher-derivative branch.
It specifies the estimate that a finite-time recovery argument must
justify, including its initial data and constraint equations.

\paragraph{Finite examples that separate the errors.}
The following calculations use dimensionless synthetic fields. They
isolate individual implications of the recovery argument; they are not
observations or a nonlinear simulation of the entire mother theory.
On the periodic interval \([0,2\pi)\), prescribe a transverse abelian
potential and its kinetic coefficient, with \(|\alpha|<1\), by
\begin{equation}\label{eq:eym28-manufactured-gauge}
 A_y=\sin x,\quad F_{xy}=\cos x,\quad
 H=1+\alpha\cos x,\quad
 J_y=-\sin x-\alpha\sin(2x).
\end{equation}
Then \(\partial_x(HF_{xy})=J_y\), whereas
\(\partial_xF_{xy}-J_y=\alpha\sin(2x)\). Each of the two coefficient
terms in \eqref{eq:eym28-residual-identity} contributes half this
canonical residual. With \(h=2\pi/N\), the centered difference of
the exact flux gives the exact discrete root-mean-square error
\begin{equation}\label{eq:eym28-exact-discrete-error}
 e_h^2=\tfrac12\left[(1-\operatorname{sinc}h)^2
 +\alpha^2(1-\operatorname{sinc}(2h))^2\right],
 \qquad \operatorname{sinc}z=\frac{\sin z}{z}.
\end{equation}
The formula holds for the uniform meshes below, by discrete orthogonality
of the two resolved sine modes. Its leading order is
\(e_h=h^2\sqrt{(1+16\alpha^2)/72}+O(h^4)\).
The canonical continuum residual instead has root-mean-square norm
\(|\alpha|/\sqrt2\). Thus a convergent discretization can converge
accurately to a constitutive equation different from the canonical one.

\begin{table}[htbp]
\centering
\caption{Synthetic periodic gauge calculation at \(\alpha=0.2\).
The second column tests the constitutive equation; the third compares
with the constant-coefficient equation using the same source.}
\label{tab:eym28-gauge-errors}
\begin{tabular}{rrrr}
\toprule
\(N\)&Flux residual&Canonical residual&Observed order\\
\midrule
32&\(5.79431\cdot10^{-3}\)&0.14149404&---\\
64&\(1.45312\cdot10^{-3}\)&0.14142591&1.99548\\
128&\(3.63565\cdot10^{-4}\)&0.14142164&1.99887\\
256&\(9.09090\cdot10^{-5}\)&0.14142137&1.99972\\
512&\(2.27284\cdot10^{-5}\)&0.14142136&1.99993\\
1024&\(5.68216\cdot10^{-6}\)&0.14142136&1.99998\\
\bottomrule
\end{tabular}
\end{table}

A second comparison uses the actual quadratic gravitational multiplier
of \eqref{eq:gbc-inverse-kernel}. For Fourier modes \(k=1,\ldots,12\)
and a unit source in each mode, compare
\begin{equation}\label{eq:eym28-response-comparison}
 h_0(k)=k^{-2},\quad
 h_\ell(k)=[k^2(1+\ell^2k^2)]^{-1},\quad
 h_{\ell,h}(k)=[q_h(k)(1+\ell^2q_h(k))]^{-1},
\end{equation}
where \(q_h(k)=4h^{-2}\sin^2(kh/2)\) is the centered Laplacian
symbol. At \(\ell=0.1\), increasing \(N\) from 64 to 1024 reduces
\(\|h_{\ell,h}-h_\ell\|_2/\|h_\ell\|_2\) from
\(2.45772\cdot10^{-3}\) to \(9.35572\cdot10^{-6}\).
The separate continuum correction
\(\|h_\ell-h_0\|_2/\|h_0\|_2=0.02435798\) is unchanged.
The sharp band bound \eqref{eq:gbc-response-bound} is a worst-source
bound; a source concentrated in low modes need not saturate it.

The role of stability can be seen without an infinite-dimensional
existence assumption. For \(0<\varepsilon<1\), consider
\begin{equation}\label{eq:eym28-finite-energy}
 V_\varepsilon(x,y)=\tfrac12(x^2+y^2)+\varepsilon xy+\varepsilon x.
\end{equation}
Its Hessian has eigenvalues \(1\pm\varepsilon\), so it has the unique
global minimizer
\begin{equation}\label{eq:eym28-finite-minimizer}
 (x_\varepsilon,y_\varepsilon)
 =\left(-\frac{\varepsilon}{1-\varepsilon^2},
 \frac{\varepsilon^2}{1-\varepsilon^2}\right),
 \qquad
 \|(x_\varepsilon,y_\varepsilon)\|_2
 \le\frac{\varepsilon}{1-\varepsilon}.
\end{equation}
Indeed, solving the two linear stationarity equations gives the displayed
point, and the inverse Hessian has norm \((1-\varepsilon)^{-1}\).
This finite example demonstrates the mechanism of a residual-to-distance
bound, rather than verifying the Einstein linearization hypotheses.

Finally, a periodic \(4\times4\) \(SU(2)\) lattice tests the internal
covariance. Let \(T_a=i\sigma_a/2\), with \(\sigma_a\) the Pauli
matrices, and use link variables \(U_{x\mu}\). The Wilson functional
and a local gauge transformation are
\begin{equation}\label{eq:eym28-wilson}
 S_W=\sum_p(1-\tfrac12\operatorname{Re}\operatorname{tr}U_p),
 \qquad U_{x\mu}\mapsto G_xU_{x\mu}G_{x+\mu}^{\dagger}.
\end{equation}
For reproducibility, the link exponent vectors are drawn as
\(0.3\xi\) and the gauge exponent vectors as \(\eta\), with independent
standard Gaussian components and generator seed 20261028. The force
\(f_{x\mu,a}=\left.\partial_t S_W(e^{tT_a}U_{x\mu})\right|_{t=0}\)
is computed by differentiating each plaquette product. It transforms by
\(f'_{x\mu,a}=R_{ab}(G_x)f_{x\mu,b}\), where
\(R_{ab}(G)=-2\operatorname{Re}\operatorname{tr}(T_aGT_bG^\dagger)\).
In double precision, the action difference is
\(8.89\cdot10^{-16}\) or less, and the largest component of the
analytic force-covariance defect is \(3.06\cdot10^{-16}\) or less.
Central differences provide a separate check of the derivative.
For a single varied link, \(S_W(t)=a+b\cos(t/2)+c\sin(t/2)\), so
the central derivative equals the exact force multiplied by
\(\operatorname{sinc}(t/2)\). This supplies its truncation error
without choosing an arbitrary acceptance threshold. At very small
steps, floating-point subtraction eventually dominates that error.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{eym_recovery_consistency_20261028.pdf}
\caption{Four synthetic comparisons. (a) A variable-coefficient gauge
equation is resolved with second-order accuracy while its canonical
mismatch persists. (b) Mesh error and the fixed physical curvature
correction have different limits. (c) A coercive finite stationary model
obeys its explicit displacement bound. (d) Independent central
differences of the lattice action agree with its analytic derivative
until roundoff competes with truncation. These calculations test the
stated finite mechanisms, not a full nonlinear or quantum continuum
completion.}
\label{fig:eym28-consistency}
\end{figure}

These comparisons make the next field-theoretic task precise. The common
action supplies the coefficients and the exact projected equations.
A selected branch must then supply uniform regularity, constraint
propagation and stability, with the physical correction kept separate
from the discretization error. The matter equations considered next
determine the sources in that comparison and their exchange with the
geometric and internal fields.

\subsection{What is and is not recovered for the Yang--Mills field}
\label{subsec:yang-mills-recovery-status}

The gauge-field equation recovered in this manuscript is the Euler--Lagrange equation of the declared finite branch. For an invariant pairing \(H\) and curvature \(F\), variation of
\[
 S_{\mathrm{YM}}[A]
 =
 -\frac14\int_M \langle F_{\mu\nu},HF^{\mu\nu}\rangle\,\mathrm{vol}_g
 +\int_M\langle A_\mu,J^\mu\rangle\,\mathrm{vol}_g
\]
gives
\[
 D_\mu(HF^{\mu\nu})=J^\nu .
\]
When \(H=H_0\) is constant and invertible, this becomes
\[
 D_\mu F^{\mu\nu}=H_0^{-1}J^\nu .
\]
The Bianchi identity \(D_{[\mu}F_{\nu\rho]}=0\) and invariance of the pairing imply the corresponding covariant source compatibility condition \(D_\nu J^\nu=0\), subject to the boundary conditions already stated in the variational problem.

The manuscript also contains three finite checks for this recovery. A manufactured variable-coefficient solution separates the constitutive equation from the constant-coefficient comparison equation. A periodic \(SU(2)\) Wilson calculation verifies the local gauge transformation of the action and force to numerical precision. A harmonic--Lorenz gauge linearization has real characteristic speeds and a positive symmetrizer on the declared branch. These checks establish algebraic consistency and finite-branch hyperbolicity.

They do not establish a regulator-independent nonlinear continuum solution for arbitrary initial data. They also do not prove anomaly cancellation, asymptotic freedom, nonperturbative mass-gap existence, positivity of the full interacting Hilbert space, or a complete quantum Yang--Mills construction. The admissible conclusion is therefore a \emph{conditional finite-branch recovery} of the classical Yang--Mills equation, with the continuum and nonperturbative quantum statements remaining open.

\subsection{A first-order chiral operator on the shared geometry}
\label{subsec:master-weyl-realization}

The coframe fixes how to differentiate spinors in physical directions.
The spin connection transports their local frame indices, and the
internal connection transports their gauge indices. These three fields
already occur in the master configuration. A first-order realization
can therefore use the same fields, once their action on the fermion
bundles and the choice of fermion measure are specified.

For the regulated construction fix a closed oriented Riemannian spin
four-manifold, a smooth nondegenerate coframe in local spin frames,
its Levi--Civita spin lift, and a smooth unitary internal connection.
Let \(S^\pm\) be the two spin bundles and let \(E_j\) be the bundle of
the unitary representation \(R_j\). Use one left-handed Weyl field
for each species, with right-handed species written in conjugate
representations. For the particle threshold discussed below, the
\(R_j\) are the representations of the declared intrinsic \(331\)
group in Paper~II. The chiral blocks of the coupled Dirac operator
are constructed from the spin and representation connections:
\begin{equation}\label{eq:shared-weyl-operator}
 \begin{aligned}
 D_{+,j}&\colon \Gamma(S^+\otimes E_j)\to\Gamma(S^-\otimes E_j),\\
 D_{+,j}\psi&=c_+(e^\mu)
       \bigl(\nabla_\mu^{S^+}\otimes1+1\otimes\nabla_\mu^{E_j}\bigr)\psi .
 \end{aligned}
\end{equation}
Here \(c_+(e^\mu)\) denotes the chiral block of Clifford multiplication
in the inverse coframe. The symbol convention sends \(\partial_\mu\)
to \(i\xi_\mu\). The Clifford relation implies
\(\sigma(D_{+,j})(\xi)^*\sigma(D_{+,j})(\xi)=|\xi|_g^2 I\).
In particular, the spin and gauge connections enter the lower-order
terms and do not change this positive symbol square.

\begin{proposition}[Covariant finite chiral blocks]
\label{prop:shared-chiral-spectral-block}
Write \(D=D_{+,j}\) and let \(K>0\) be a spectral cutoff with units
of inverse length. Use the spectral subspaces of \(D^*D\) and \(DD^*\)
on \([0,K^2]\) as the domain and codomain of \(D_K\), respectively.
These spaces are finite dimensional. A spin-frame or internal gauge
transformation carries \(D_K\) to the corresponding block on the
transformed background by unitary maps on its two spaces. The paired
nonzero singular values are \(s_n=\sqrt{\lambda_n}\), where
\(\lambda_n>0\) are the retained eigenvalues of \(D^*D\).
\end{proposition}

\begin{proof}
The two second-order operators have positive scalar principal
symbol and are nonnegative in the metric \(L^2\) pairing.
Their self-adjoint elliptic realizations on the closed manifold
have compact resolvent. If \(D^*D u_n=\lambda_n u_n\) with
\(\|u_n\|=1\) and \(\lambda_n>0\), then
\(v_n=D u_n/\sqrt{\lambda_n}\) satisfies
\(\|v_n\|=1\), \(DD^*v_n=\lambda_n v_n\), and
\(D^*v_n=\sqrt{\lambda_n}u_n\). The reverse construction using
\(D^*\) gives the same multiplicities. The kernels of \(D\) and
\(D^*\) are retained separately. If the transformations on the
two bundles are \(U_+\) and \(U_-\), the transformed operator is
\(U_-DU_+^{-1}\). Its two squares are conjugated by \(U_+\) and
\(U_-\) on their respective spaces. Their spectral projections
are conjugated in the same way. This proves the transformation
law including both kernels.
\end{proof}

On an invertible block, use independent Grassmann components
\(\psi\) and \(\bar\psi\) in the source space and the dual of the
target space, respectively. The bilinear \(\bar\psi D_K\psi\)
has Berezin integral \(\det D_K\) in chosen ordered bases under
the corresponding orientation convention. Its absolute value
is \(\prod_n s_n\). More generally the kernel and cokernel carry
the determinant-line data. If the source and target bases are
changed independently by unitaries \(V_+,V_-\), the matrix
determinant acquires \(\det(V_+)/\det(V_-)\). A covariant numerical
phase requires a corresponding choice of fermion measure over
backgrounds. Smooth comparisons of the finite blocks use a
spectral window without crossings at \(K^2\). The anomaly
conditions of Paper~II constrain the phase of the full species
product. A compatible measure and its continuum limit have to
be established in the chosen regularization.

This finite calculation separates the information in the
first-order and squared operators. At the symbol level the Weyl
block scales linearly in \(\xi\), while its square scales
quadratically. At the determinant level, composing \(D_K\) with
a unitary acting on its target leaves \(D_K^*D_K\) unchanged and
can change the phase of a matrix determinant. Hence the positive
quadratic form of the original master construction supplies
neither this first-order orientation nor the chiral measure.
A classical completion specifies the first-order action on the
same fields and varies its dependence on the coframe and
connections together with the bosonic action. If the physical
formulation already sums over fermions through their determinant,
the matched effective action must account for that contribution
only once.

For example, on a flat torus of side \(L\) with an antiperiodic
spin direction, choose trivial gauge connection. Then
\(p=2\pi(n_1,n_2,n_3,n_4+1/2)/L\) has no zero mode.
With Pauli matrices \(\sigma_k\) the Weyl symbol is
\(i(p_4 I+i\sum_{k=1}^3 p_k\sigma_k)\). The anticommutator of
the Pauli matrices gives two singular values \(|p|\) for each
retained momentum. This verifies the low-momentum first-order
dispersion and the squared spectrum in an explicit finite
window. A spectral cutoff of this kind is generally nonlocal
and field dependent. The phase on families of backgrounds and a
local quantum limit require their own constructions.

\paragraph{Classical Lorentzian propagation.}
Independently, fix a smooth Lorentzian coframe with spacelike
slices, lapse \(N>0\), and shift \(\beta^i\). The local classical
matter action uses the same spin and gauge connections. In the
Dirac notation for a left Weyl field, its Hermitian kinetic term is
\begin{equation}\label{eq:shared-weyl-classical-action}
 I_{{\rm W},L}=\frac{i}{2}\sum_j\int_M
 \left[
 \bar\psi_{j,L}\gamma^\mu\nabla_\mu\psi_{j,L}
 -(\nabla_\mu\bar\psi_{j,L})\gamma^\mu\psi_{j,L}
 \right]\,\dd V_g .
\end{equation}
The bar is the Lorentzian Dirac adjoint, with the conjugate
chirality projector. The connection preserves the spin pairing
and Clifford multiplication. Under compactly supported
variations, integration by parts therefore combines both terms
into the same first-order equation. The matched Yukawa terms
couple the appropriate representations in that equation.

For propagation on the fixed background, the future unit
normal is \(N^{-1}(\partial_t-\beta^i\partial_i)\). In a spin
frame adapted to this normal, the classical Weyl equation has
principal part
\begin{equation}\label{eq:shared-weyl-lorentz-symbol}
 \partial_t\psi+A^i\partial_i\psi,\qquad
 A^i=-\beta^i I+N e_a{}^i\alpha^a .
\end{equation}
Here \(e_a{}^i\) is a spatial orthonormal frame and
\(\alpha^a\) are the Hermitian Pauli matrices in the chosen
chirality convention, with a common sign for the opposite
chirality. Frame and gauge connections contribute
zeroth-order terms. For a spatial covector \(k\), the identity
\((e_a{}^i k_i\alpha^a)^2=h^{ij}k_i k_j I\) gives the two
eigenvalues \(-\beta^i k_i\pm
N(h^{ij}k_i k_j)^{1/2}\). Their eigenspaces have an orthonormal
basis because the symbol is Hermitian.

For a smooth compact slice without boundary, in a fixed
unitary trivialization write the equation as
\(\partial_t\psi+A^i\partial_i\psi+B\psi=0\).
Let \(m_h=\sqrt{\det h}\). Differentiating the squared norm and
using Hermiticity and integration by parts gives
\begin{equation}\label{eq:shared-weyl-energy-bound}
 \begin{aligned}
 \frac{\dd}{\dd t}\int m_h|\psi|^2\,\dd x
 &=\int m_h\psi^*
 \left[(\partial_t\log m_h)I
       +m_h^{-1}\partial_i(m_h A^i)-(B+B^*)\right]\psi\,\dd x\\
 &\le C(t)\int m_h|\psi|^2\,\dd x ,
 \end{aligned}
\end{equation}
where \(C(t)\) bounds the matrix norm of the bracket.
On a compact coordinate cover a fixed partition of unity gives
the same estimate with bounded derivatives of its weights
included in \(C(t)\). Gronwall's inequality bounds the growth
by \(\exp(\int_0^t C(s)\,\dd s)\) and proves uniqueness among
smooth solutions with common initial data. This is a propagation
estimate for the first-order sector on a prescribed geometry.
The coupled geometry and the Euclidean-to-Lorentzian quantum
reconstruction require additional arguments.

\subsection{Joint low-energy matching with a chiral matter branch}
\label{subsec:joint-331-low-energy}

Recovering the two-derivative metric equation fixes the leading
geometric equation on its matched branch. A joint particle and gravity
limit also requires that the same field theory specify which particles
can propagate below the matching scale and how they couple to the
metric. We give this implication under explicit Lorentzian matching
hypotheses, using the scalar and fermion thresholds of Paper~II.
Section~\ref{subsec:master-weyl-realization} provides the shared geometric
operator, its finite Euclidean spectral blocks and a propagation
estimate on a prescribed classical Lorentzian geometry.

\begin{proposition}[Conditional joint tree-level effective action]
\label{prop:joint-331-low-energy}
Suppose a matched Lorentzian branch has a nondegenerate coframe, a
metric and a first-order chiral matter action. Require the matched
two-derivative gravitational term of
Section~\ref{subsec:eym28-controlled-recovery}, with the renormalized
vacuum term specified on the branch and a metric formulation after
eliminating any auxiliary connection. Retain the local operators
induced by that elimination at the matching order. For the matter input take the
canonically normalized intrinsic \(331\) theory of Paper~II with its
single-light-doublet extension, three chiral families and the stated
uniform exotic gauge, scalar and fermion mass gaps. Require
generally covariant kinetic and interaction terms on the same metric.
Assume a local tree expansion about that vacuum on momentum and
curvature scales below the stated heavy thresholds.

Then the low-energy action through operator dimension four, in units
\(\hbar=c=1\), can be organized as
\begin{equation}\label{eq:joint-331-low-energy}
 \begin{aligned}
 I_{\leq4}[g,\mathcal A,f,H]
 &=\int \sqrt{-g}\,\dd^4x\,
 \bigg[
  \frac{M_{\mathrm P}^2}{2}(R-2\Lambda_{\mathrm{eff}})
   +\mathscr L_{\rm gauge}+\mathscr L_{\rm chiral}\\
 &\qquad\qquad
   +\mathscr L_H+\mathscr L_Y
   -\xi R H^\dagger H+\mathscr L_{\rm curv,4}
 \bigg].
 \end{aligned}
\end{equation}
Here \(\mathcal A\) denotes the three unbroken gauge connections,
\(f\) the light chiral fermions and \(H\) the light complex doublet.
The first four matter terms are the Standard Model operator
structures with matched coefficients. The dimension-four curvature
terms \(\mathscr L_{\rm curv,4}\) and \(\xi\) are those allowed and
fixed by the chosen matching, including zero coefficients where
appropriate. Pure gauge topological terms allowed on the branch are
included in \(\mathscr L_{\rm gauge}\) with their own matched
coefficients. The leading massive-neutrino interaction can enter at
dimension five. Any additional light sector requires its own
matched terms.
\end{proposition}

\begin{proof}
Conjugation of the doublet with hypercharge \(-1/2\) gives it the
same weak representation as the doublet with hypercharge \(1/2\).
The upper-scale scalar Hessian of the specified matter input has
a positive gap on the orthogonal doublet and all other physical
heavy modes. Its light eigenspace transforms as one doublet.
The heavy colored and neutral fermions have invertible mass blocks
by the singular-value hypotheses. Their elimination leaves exactly
three standard chiral families. Their covariant derivatives use
the unbroken color and weak connections and the canonically
normalized hypercharge connection with
\(g_Y^{-2}=(3g_L^2)^{-1}+g_X^{-2}\) at tree level.

In a tree expansion the kinetic operators are those inherited by
these light representations, with permitted local normalization
corrections absorbed in the matched fields. The three charged
Yukawa matrices come from projecting along the light doublet.
For a real lower-scale VEV \(v/\sqrt2\), their leading values are
\(\sqrt2 M_f/v\). The heavy singlet mass equation gives a Schur
complement proportional to \(Y_\nu M_N^{-1}Y_\nu^{\mathsf T}\).
Before symmetry breaking this term has two light fermion and two
Higgs factors. Their combined mass dimension is five, requiring
the inverse mass in the coefficient. Mixing is obtained by the
mass-basis rotations of the resulting kinetic and interaction
terms.

The pure cosmological term is grouped with the Einstein term after
vacuum matching. The field dimensions
\([H]=1\), \([f]=3/2\), \([R]=2\), and \([M_{\mathrm P}]=1\)
here denote mass dimensions. In particular the curvature coupling
\(R H^\dagger H\) has dimension four and cannot be omitted by
counting operator dimension. It must be matched or set to zero
as part of the stated branch. Changes of the vacuum energy also
require the same gravitational matching. These identifications
give \eqref{eq:joint-331-low-energy}.

To check that the metric and matter equations use the same
couplings, take a spacetime vector field \(\xi^\mu\) of compact
support and vary the covariant action by its induced infinitesimal
diffeomorphism. Put the light matter fields on shell. For the part
of the action assigned to matter, the remaining variation is
\(\int\sqrt{-g}\,T^{\mu\nu}\nabla_\mu\xi_\nu\,\dd^4x\),
where \(T^{\mu\nu}\) is defined by metric variation of that part,
including any retained matter curvature term. Integration by parts
and arbitrariness of \(\xi^\mu\) give \(\nabla_\mu T^{\mu\nu}=0\).
Thus the matter equations and the metric source are consistent at
the same order.
\end{proof}

This result is an implication from a common matched action. The
microscopic selection of the first-order action and a compatible
regulated fermion measure remain independent construction requirements,
as discussed after \eqref{eq:master_supercurvature}. The positive
bosonic norm does not provide the phase of a chiral determinant.
The branch also uses the independently specified \(331\) scalar
extension and Yukawa inputs. One-loop joint matching would have to
control the heavy thresholds, vacuum and curvature coefficients,
and the anomaly-free chiral measure at the same time.

The same distinction applies to an empirical test. Fix a microscopic
parameter set \(\mathcal P\), a map \(C\) from \(\mathcal P\) to
calibration observables, and a target map \(P\) obtained from the
same matched action and its observation model. A calibration
region \(I_C\) yields the prediction set
\(\{P(p):p\in\mathcal P,\ C(p)\in I_C\}\), enlarged by the
declared theory errors. For an exact calibration value,
identifiability of the target means it is constant on the
corresponding fiber of \(C\). For uncertain calibration, the
diameter of the set must be propagated to the target test.
This formulation keeps directions unconstrained by the calibration
in the prediction instead of fixing them using the target. The
heavy-vector and composition tests of Papers II and V are conditional
instances. A prediction of the mother theory additionally needs the
microscopic map that selects or constrains the inputs of the
corresponding branch.

\subsection{A shared coupling in two vector masses}
\label{sec:coupling-transfer-12}
The light gauge fields set the unit of charge used to compare two heavy
vectors. If the same charge normalization enters both masses, an independent
measurement of one mass removes the common mass scale. The remaining ratio
then tests the assumed chiral branch. This comparison requires both vectors
to belong to the same matched theory, at the same renormalization scale.

Write \(t=g_X/g_L>0\) and \(r=g_Y/g_L\). Multiplying the tree-level
hypercharge matching equation by \(g_L^2\) gives
\(r^{-2}=1/3+t^{-2}\). On the branch with one neutral heavy vector of mass
\(m_{Z'}\) and the selected off-diagonal vector of mass \(m_{\mathrm{off}}\),
the leading ratio is \(2/\sqrt{3-r^2}\). Eliminating \(r\) gives
\begin{equation}\label{eq:parent-vector-transfer12}
 \mathcal R_0(t)=\frac{m_{Z'}}{m_{\mathrm{off}}}\bigg|_{\mathrm{tree}}
       =\frac{2}{3}\sqrt{3+t^2}.
\end{equation}
Here a measurement of \(t\) must come from independent couplings or currents.
Using both vector masses to determine \(t\) would use the proposed target
during calibration.

Finite thresholds affect the two steps of this calculation. Define a
dimensionless additive correction \(h\) in \(D=r^{-2}=1/3+t^{-2}+h\).
Let \(d\) be the remaining fractional mass-ratio correction at fixed matched
\(r\). Each contribution enters exactly one of these two definitions.
Then the predicted ratio becomes
\[
 \mathcal R(t,h,d)=2(1+d)\sqrt{\frac{D}{3D-1}},
 \qquad D>1/3,\quad d>-1 .
\]
To propagate a joint calibration set, map the whole set through this expression.
For a rectangular enclosure, its limiting corners can be identified without
sampling. The derivative of \(D/(3D-1)\) is \(-1/(3D-1)^2\).
Increasing \(h\) therefore decreases the ratio. Increasing \(t\) decreases
\(D\) and raises the ratio. Increasing \(d\) also raises it.
These signs give a lower endpoint at \((t_-,h_+,d_-)\) and an upper
endpoint at \((t_+,h_-,d_+)\), provided the domain conditions hold throughout.

For example, take the illustrative box \(0.55\le t\le0.65\),
\(|h|\le0.01\) and \(|d|\le0.015\). Its outward-rounded ratio interval
is \([1.19318,1.25217]\). The central tree value is \(1.22202\).
A simulation with 50,000 independent triples, uniform in this box, gave
sample extremes \(1.19345\) and \(1.25175\). The enclosure comes from
monotonicity. The sampled spread shows how an assumed calibration range enters
the observable. A physical mass prediction requires independent bounds on the
heavy spectrum, corrections and off-diagonal mass. If that mass lies in
\([m_-,m_+]\) with \(m_->0\), multiplying the two corresponding positive
endpoints encloses the neutral mass. The result applies to the specified
matter branch of the parent action.

\subsection{Matter, order parameter, and information}\label{sec:matter}

A connection specifies how a matter field at one point is compared
with the field at a nearby point. To form its covariant derivative,
one must first choose how the symmetry acts on that field. This
choice of representation and the coupling to the order parameter
enter the effective matter operator below. Comparing its spectrum
and interactions with observed particles then tests those choices.

\subsection{Matter coupling}

The master Dirac-type operator is written schematically as
\begin{equation}\label{eq:dirac_master}
 \mathscr D_{\mathbb A}
 =\gamma^\mu\mathbb D_\mu+\mathcal Y(\Phi_H,\chi),
\end{equation}
where \(\mathcal Y\) is a master Yukawa-type endomorphism. The following notation denotes the matter component of the low-energy expansion of \eqref{eq:master_action}, not an additional primitive action:
\begin{equation}\label{eq:normalized-I-41}
 \Scal_{\mathrm{mat}}
 =\int_M\sqrt g\,
 \overline\Psi\mathscr D_{\mathbb A}\Psi\,\dd^4x.
\end{equation}
The displayed first-order Grassmann expression is a conditional effective
identification.  The extended norm in \eqref{eq:master_supercurvature}
contains the quadratic component \(\langle\mathbb D\Psi,\mathbb D\Psi\rangle\);
obtaining a first-order Dirac action requires an additional fermionic
construction, such as a supertrace, a spectral determinant, or the
elimination of auxiliary variables.  No such construction is assumed in the
abstract framework, so the Dirac term is not claimed to follow from the norm
alone.
For a complete physical theory, the representations of \(\Psi\), chirality, reality conditions, and anomaly cancellation must all follow from the master representation problem. The conventional normalization and chiral-field bookkeeping can be compared with \cite{PeskinSchroeder1995,Weinberg1996}.

More explicitly, whenever the selected Euclidean geometry admits a spin
structure, the matter field has the form
\begin{equation}\label{eq:master_matter_representation}
 \Psi\in\Gamma\!\left(S_{g[\mathbb X]}
 \otimes E_{\mathcal R}\right),
 \qquad
 E_{\mathcal R}:=P_H\times_{\mathcal R}V_{\mathcal R},
\end{equation}
where \(S_{g[\mathbb X]}\) is the spinor bundle of the induced metric and
\(\mathcal R\) is a representation supplied by the master representation
problem. In the worked candidate, the familiar fields
\(Q_L,u_R,d_R,L_L,e_R\) are prescribed representation components.
In a predictive realization, the selection problem must instead
determine why these components, and any additional fields, are retained.
Equation
\eqref{eq:master_matter_representation} is conditional on the existence of a
spin lift and on the extension of the relevant \(H\)-representation; it does
not by itself prove the observed chiral spectrum.

\subsection{Information as a state coordinate}

The information variable \(\chi\) is defined as a coordinate on the state manifold rather than as an independently added force. If its state space carries a linear representation \(\rho_\chi\) of the master group, a minimal covariant coupling is
\begin{equation}\label{eq:normalized-I-42}
 \mathbb D\chi=\dd\chi+\rho_{\chi}(\mathbb A)\chi.
\end{equation}
The model may then admit an information--geometry interaction through the same master metric,
\begin{equation}\label{eq:normalized-I-43}
 \mynorm{\mathbb D\chi}_{\mathbb G}^2.
\end{equation}
The physical status of \(\chi\) remains open. It may ultimately be eliminated as an auxiliary variable, identified with an information-theoretic order parameter, or promoted to a microscopic field. The present formulation does not assume which interpretation is correct. Related geometric treatments of matter and internal data in a unified spectral setting include \cite{ConnesLott1991,Connes2006,Barrett2007,VanSuijlekom2015,GraciaBondia2001,ConnesMarcolli2008,ChamseddineConnes2010,ChamseddineVanSuijlekom2020}.

\subsection{Spectral and heat-kernel reduction}\label{sec:heatkernel}

The classical variations identify the field equations on a specified
branch. Fluctuations around that branch contribute further local operators.
The heat kernel organizes those operators by dimension; the determinant
also tests whether the chosen background admits a stable Gaussian
expansion. Positivity of a principal symbol and stability of the entire
quadratic operator are different requirements.

\subsection{One operator, one spectral object}

Suppose the quadratic fluctuation operator around a selected background \(\mathbb X_*\) is a Laplace-type operator
\begin{equation}\label{eq:laplace_type}
 L=-\left(g^{\mu\nu}\nabla_\mu\nabla_\nu+E\right).
\end{equation}
Here \(g\) is the metric induced by the selected coframe as in
\eqref{eq:induced_metric}; on a preliminary regulator it means the
auxiliary \(\bar g\).  Thus the heat kernel is a low-energy/effective
expansion around a selected master geometry.  It can generate the local
invariants \(R\), \(F^2\), and matter endomorphism terms once the operator and
the selected background are specified, but it does not by itself construct a
metric, a Cartan bundle, or a residual gauge group from no prior geometric
data.
For the determinant calculation, assume that the Euclidean manifold is
smooth and closed and that \(L\) has a self-adjoint elliptic realization.
After removing its finite-dimensional kernel, assume in addition that
the remaining spectrum is strictly positive. Let
\(P_{\ker L}\) denote the orthogonal projection onto the kernel, and write
\begin{equation}\label{eq:primed_heat_trace}
 \Tr'(e^{-tL})
 :=\Tr(e^{-tL})-\dim\ker L
 =\sum_{\lambda_j>0}e^{-t\lambda_j}.
\end{equation}
The equality with the last sum uses the absence of negative eigenvalues.
On a compact manifold the positive spectrum has a lower bound
\(\lambda_1>0\). For \(t\ge1\),
\begin{equation}\label{eq:heat_infrared_bound}
 \Tr'(e^{-tL})
 \le e^{-(t-1)\lambda_1}\Tr'(e^{-L}),
\end{equation}
so the large-\(t\) part of the proper-time integral converges. The
Laplace-type principal symbol alone does not imply this positivity.
For example, \(L=-\Delta_g-m^2\), with \(m>0\), has a negative constant
mode on a closed connected manifold; that mode contributes \(e^{tm^2}\).
Such a background requires a separate treatment of unstable directions and
cannot be integrated as a positive Gaussian equilibrium.

The factor of the fluctuation scale can be fixed without a formal
infinite-dimensional integral. Retain \(N\) positive modes, write their
coordinates as \(y_j\), and let \(L_N\) be the restricted Hessian. Gaussian
integration gives
\begin{equation}\label{eq:finite_gaussian_determinant}
 \begin{gathered}
 \int_{\mathbb R^N}
   \exp\!\left(-\frac{y^{\mathsf T}L_Ny}{2\theta}\right)\dd y \qquad=(2\pi\theta)^{N/2}(\det L_N)^{-1/2}, \\
 \Delta\Scal_{\mathrm{1-loop},N}
 =\frac{\theta}{2}\sum_{j=1}^N
          \log\!\left(\frac{\lambda_j}{\mu_{\mathrm{ref}}^2}\right)
    +C_N .
\end{gathered}
\end{equation}
Here \(\mu_{\mathrm{ref}}>0\) is a fixed mass unit and \(C_N\) records the
chosen finite-dimensional reference normalization. The effective action
is defined by the weight \(\exp(-\Scal_{\mathrm{eff}}/\theta)\); therefore
its one-loop term contains \(\theta\). Dividing the entire effective action
by \(\theta\) instead gives the frequently used dimensionless
\(\tfrac12\log\det\) expression. These conventions agree with the explicit
heavy-field integration in Section~\ref{sec:heavy_matching}.

For positive \(\lambda\) and \(\mu_{\mathrm{ref}}^2\), the identity
\begin{equation}\label{eq:frullani_logarithm}
 \log\frac{\lambda}{\mu_{\mathrm{ref}}^2}
 =-\int_0^\infty
       \frac{e^{-t\lambda}-e^{-t\mu_{\mathrm{ref}}^2}}{t}\,\dd t
\end{equation}
follows by differentiation with respect to \(\lambda\) and evaluation at
\(\lambda=\mu_{\mathrm{ref}}^2\). The numerator is \(O(t)\) at zero and
decays at infinity. Summing this identity over the retained modes explains
both the sign and the subtraction in a proper-time regulator.

In the continuum, the reference and scale must remain visible. If a positive
reference operator \(L_{\mathrm{ref}}\) is chosen with the same zero-mode
convention and the relative heat trace has the required trace-class and
small-time properties, define
\begin{equation}\label{eq:logdet}
 \begin{aligned}
 \log\det'_{\epsilon}(L,L_{\mathrm{ref}})
 &:=-\int_\epsilon^\infty\frac{\dd t}{t}
   \left\{\Tr'(e^{-tL})-\Tr'(e^{-tL_{\mathrm{ref}}})\right\},\\
 \Delta\Scal_{\mathrm{1-loop}}^{(\epsilon)}
 &:=\frac{\theta}{2}\log\det'_{\epsilon}(L,L_{\mathrm{ref}}).
 \end{aligned}
\end{equation}
This relative definition reduces in \(N\) dimensions to the sum of the
Frullani identities after taking
\(L_{\mathrm{ref}}=\mu_{\mathrm{ref}}^2I_N\). An alternative absolute
definition uses spectral zeta continuation:
\begin{equation}\label{eq:zeta_determinant_scale}
 \begin{aligned}
 \zeta_{L/\mu_{\mathrm{ref}}^2}(s)
 &:=\Tr'\!\left[(L/\mu_{\mathrm{ref}}^2)^{-s}\right]
   =\mu_{\mathrm{ref}}^{2s}\zeta_L(s),\\
 \log\det'_{\zeta}(L/\mu_{\mathrm{ref}}^2)
 &:=-\zeta'_{L/\mu_{\mathrm{ref}}^2}(0)
  =-\zeta_L'(0)-2\zeta_L(0)\log\mu_{\mathrm{ref}},
 \end{aligned}
\end{equation}
provided \(\zeta_L\) is regular at zero. Thus the normalization-scale
dependence is explicit rather than hidden in an unspecified additive
constant. If the relative small-time cancellations do not hold, removing
the ultraviolet cutoff requires the local counterterms determined by the
heat expansion. Their background dependence cannot in general be absorbed
into a numerical constant. Finite scheme-dependent local terms must be fixed
by declared renormalization conditions. Zero modes require collective
coordinates or a quotient construction in addition to their removal from
the determinant. Fermionic and ghost determinants have their own signs and
multiplicities, fixed by the specified quadratic field content.
The unprimed local heat trace has the asymptotic expansion
\cite{Vassilevich2003}
\begin{equation}\label{eq:heat}
 \Tr(e^{-tL})
 \sim\frac{1}{(4\pi t)^2}
 \sum_{k=0}^{\infty}t^k
 \int_M\tr(a_{2k}(x,L))\,\vol_g.
\end{equation}
The coefficients contain curvature, bundle curvature, and endomorphism invariants. Consequently, a single master fluctuation operator can generate gravitational and gauge invariants in the same expansion. The sign convention and integrated heat coefficients used here are summarized in Appendix~\ref{app:heat}.

For example, in a standard Laplace-type convention,
\begin{align}\label{eq:normalized-I-44}
 a_0&=\Id,\\
 a_2&=E+\frac16R\Id,\\
  a_4&=\frac1{360}\Bigl[
  60\nabla^\mu\nabla_\mu E+60RE+180E^2+30\Omega_{\mu\nu}\Omega^{\mu\nu}\notag\\
 &\qquad+\bigl(12\Box R+5R^2-2R_{\mu\nu}R^{\mu\nu}
 +2R_{\mu\nu\rho\sigma}R^{\mu\nu\rho\sigma}\bigr)\Id
 \Bigr],
\end{align}
where \(\Omega_{\mu\nu}=[\nabla_\mu,\nabla_\nu]\). On a closed manifold the displayed \(\nabla^2E\) and \(\Box R\) terms integrate to zero, but they are part of the local coefficient. The precise signs and multiplicities depend on the convention for \(L\) and the bundle connection; the convention must be fixed before numerical matching. Standard references for these coefficients and their geometric applications are \cite{Gilkey1995,DeWitt1965,BirrellDavies1982,Wald1994}.

\subsection{Effective action}

After renormalization and symmetry reduction, one obtains schematically
\begin{equation}\label{eq:eff_action}
 \begin{aligned}
 \Scal_{\mathrm{eff}}
 &=\int_M\sqrt g\,\Bigl[
 \Lambda_{\mathrm{eff}}
 -\frac{R}{16\pi G_{\mathrm{eff}}}
 +\sum_a\frac{1}{4g_a^2}F^a_{\mu\nu}F^{a\mu\nu}\\
 &\qquad+|D\Phi_H|^2+V_{\mathrm{eff}}(\Phi_H)
 +\overline\Psi\mathscr D\Psi
 +\Scal_{\mathrm{higher}}\Bigr]\,\dd^4x.
 \end{aligned}
\end{equation}
Equation \eqref{eq:eff_action} is a target effective structure. It is not a numerical prediction until the complete microscopic operator, field content, measure, regularization, and renormalization conditions are specified.

\section{Group selection and the conditional (331) phase}\label{sec:ten-331}

\subsection{The group-selection problem}\label{sec:selection}

The preceding reductions begin with a fixed candidate. Selecting among
candidates adds a comparison problem: the equilibrium free energy must be
defined with compatible units, normalization, and admissibility rules.
Existence of an equilibrium within each candidate does not imply existence
or uniqueness of a minimizer across candidates. The next results specify
the additional compactness conditions and exhibit an obstruction when
positive curvature coefficients remain unrestricted.

\subsection{Why the gauge group cannot be inserted}

A circular construction would begin with
\begin{equation}\label{eq:normalized-I-45}
 \Lie_{\mathrm{int}}=\mathfrak{su}(3)\oplus\mathfrak{su}(2)\oplus\mathfrak u(1)
\end{equation}
and then recover the Standard Model action from it. That is a reconstruction,
not a derivation of the group.  The construction first defines a
type-admissible candidate class \(\mathscr G_{\mathrm{cand}}\) of master-data
packages \(\Gamma\) of the form \eqref{eq:master_data_package}.  The notation
\(\mathscr A\) below is retained only as a short name for this class:
\(\mathscr A:=\mathscr G_{\mathrm{cand}}\).  Membership means that the
candidate has a well-defined configuration and reference-measure class, an
invariant pairing, admissible representations, and a positive Euclidean
regularization.  The anomaly, stability, locality, and stochastic
well-posedness requirements are imposed in the consistency-admissible
subclass \(\mathscr G_{\mathrm{adm}}\) defined below; they are not inferred
from the desired residual group.

For each candidate \(\Gamma\in\mathscr A\), use the full master-data package
\eqref{eq:master_data_package}; the notation
\(\Gamma=(\Lie,\mathbf h,\mathcal R,\mathcal B)\) in the next display is only a
projection onto the algebra, pairing, representation, and vacuum components.
All omitted components of the package, including the configuration space,
reference measure, mobility, regularization, and information data, remain part
of the candidate label.  Fix a normalized reference measure \(\nu_\Gamma\), a
dimensionless normalization scale, and an explicitly specified candidate
configuration space \(\mathfrak X_\Gamma\). The admissible probability class
\(\mathcal P_\Gamma\) consists of normalized densities \(p\) on
\(\mathfrak X_\Gamma\), not of pairs containing a second copy of the random
configuration. Here \(\mathcal B\) denotes vacuum or order-parameter data and is
distinct from the stochastic diffusion coefficient. If a candidate contains an
externally fixed background \(\beta\), it is included in the label \(\Gamma\); if
it is to be optimized, one must instead specify a separate class
\(\mathcal B_\Gamma\) and take an explicitly stated additional infimum over
\(\beta\in\mathcal B_\Gamma\). These choices, as well as the consistency class
below, must be fixed before the low-energy target is inspected; otherwise the
selection rule can encode the desired answer by construction. Cross-candidate
comparison also requires a common dimensionless unit convention, a
reference-measure normalization rule fixed for the entire candidate class,
a common fluctuation scale \(\theta\), and a common additive zero for the
renormalized action and free energy.
If an embedding or quotient map is used to compare configuration spaces,
its treatment of the reference measure must be specified explicitly.
Such a map is not required merely to evaluate the real-valued scores on
different spaces. For the finite compact-group examples below, the common
rule is product Haar probability on every compact group factor and the
same declared scalar reference law. This rule is part of the comparison
problem; it is not inferred from equilibrium of an individual candidate.
Candidate-dependent shifts, rescalings, or regulator-dependent constants are
not allowed. A prescribed common reference configuration, when available,
can fix the additive action zero by subtraction of its action value.
That subtraction does not fix the reference-measure normalization, which
must still be supplied separately. Finally,
assume that every \(\mathcal P_\Gamma\) is nonempty and that the stated
coercivity/compactness hypotheses make the infimum finite and attained whenever
\(\mathscr C_{\mathrm{cons}}(\Gamma)<\infty\). For a candidate \(\Gamma\), let
\(\Fcal_\Gamma[p]\) denote the free-energy functional of
Section~\ref{sec:equilibrium} restricted to \(\mathfrak X_\Gamma\),
\(\nu_\Gamma\), and the candidate master action. Define the selection functional
\begin{equation}\label{eq:selection_function}
 \mathscr S_{\mathrm{sel}}(\Gamma)
  :=\inf_{p\in\mathcal P_\Gamma}
  \left\{
  \Fcal_\Gamma[p]
  +\mathscr C_{\mathrm{cons}}(\Gamma)
  \right\},
\end{equation}
where \(\mathscr C_{\mathrm{cons}}\) is not a phenomenological fit penalty but the indicator of a previously stated consistency class encoding normalization, anomaly, positivity, stability, locality, stochastic well-posedness, and any explicitly declared renormalization or effective-field-theory consistency constraints. It contains no adjustable group-dependent weights and does not refer to the observed group label. In the strict version, inconsistency is assigned infinite cost:
\begin{equation}\label{eq:normalized-I-46}
 \mathscr C_{\mathrm{cons}}(\Gamma)=+\infty
\end{equation}
whenever the candidate violates a required consistency condition.

The selected phase is
\begin{equation}\label{eq:argmin_selection}
 \Gamma_*
 \in\argmin_{\Gamma\in\mathscr G_{\mathrm{adm}}}
 \mathscr S_{\mathrm{sel}}(\Gamma).
\end{equation}
The Standard Model group is predicted only if the minimizer is unique up to
the declared notion of isomorphism and its residual group is the observed
one.  This statement has three logically distinct levels:
\begin{enumerate}[label=(S\arabic*)]
\item \emph{Existence}: the admissible infimum is attained, so that
\begin{equation}\label{eq:selection_nonempty}
 \argmin_{\Gamma\in\mathscr G_{\mathrm{adm}}}
       \mathscr S_{\mathrm{sel}}(\Gamma)\ne\varnothing.
\end{equation}
\item \emph{Uniqueness}: the minimizing equivalence class is unique (or a
finite list of classes is obtained together with a stated residual
degeneracy).
\item \emph{Identification}: the residual stabilizer of that class is
\(SU(3)_c\times SU(2)_L\times U(1)_Y\), and the subsequent electroweak
stabilizer is \(U(1)_{\mathrm{em}}\).
\end{enumerate}
Only the first two levels are variational existence or compactness questions;
the third additionally requires the representation and symmetry-breaking
calculation.  None of the three levels is silently inferred from the notation
\(G_{\mathrm{SM}}\).

\subsection{Anomaly cancellation as a constraint}

For anomaly bookkeeping, let \(\mathcal R_L\) and \(\mathcal R_R\) denote
the original left- and right-handed Weyl representations, respectively.  A
right-handed contribution enters with the opposite chirality sign.  Equivalently,
one may convert every right-handed field to a left-handed field in
\(\mathcal R_R^*\) and add the corresponding conjugate trace.  We use the
equivalent two-chirality notation below, with \(T_R\) acting in the original
right-handed representation.  The perturbative cubic gauge-anomaly tensor is
schematically
\begin{equation}\label{eq:normalized-I-47}
 \mathcal A^{abc}
 :=\tr_{\mathcal R_L}\!\left(T^a\{T^b,T^c\}\right)
 -\tr_{\mathcal R_R}\!\left(T^a\{T^b,T^c\}\right)=0,
\end{equation}
where the indices range over all gauge generators.  The mixed gauge--gravitational
condition is a separate linear trace constraint for each abelian generator,
\begin{equation}\label{eq:normalized-I-48}
 \mathcal A^a_{\mathrm{grav}}
 :=\tr_{\mathcal R_L}(T^a)-\tr_{\mathcal R_R}(T^a)=0.
\end{equation}
Thus the cubic equation covers \(U(1)^3\) and mixed abelian--nonabelian gauge
anomalies, whereas the second equation covers the gauge--gravitational anomaly.
Independent global conditions, such as the mod--2 \(SU(2)\) anomaly when
applicable, must be checked separately.  All of these tests must be carried
out in a concrete representation.  A candidate
master phase that fails any required condition cannot define a consistent
chiral quantum gauge theory in the usual framework.

Accordingly, in a realization in which these anomalies are part of the
quantum consistency requirements, the admissible class can be written more
explicitly as
\begin{equation}\label{eq:admissible_anomaly_class}
 \mathscr G_{\mathrm{adm}}
 :=\left\{\Gamma\in\mathscr G_{\mathrm{cand}}:
 \begin{gathered}
  \mathcal A^{abc}(\Gamma)=0,\qquad
  \mathcal A^a_{\mathrm{grav}}(\Gamma)=0,\\[-2pt]
  \mathcal A_{\mathrm{global}}(\Gamma)=0,\qquad
  \mathscr C_{\mathrm{reg}}(\Gamma)<\infty
 \end{gathered}\right\}.
\end{equation}
where \(\mathcal A_{\mathrm{global}}\) denotes the collection of required
global tests (for example, the mod--2 \(SU(2)\) condition when applicable)
and \(\mathscr C_{\mathrm{reg}}\) collects the previously stated positivity,
stability, locality, compactness/coercivity, stochastic well-posedness, and the
declared renormalization or effective-field-theory consistency criterion.
Equation
\eqref{eq:admissible_anomaly_class} is a definition of the candidate class,
not an assertion that any particular master algebra has yet been found in it.
If a proposed realization does not contain a chiral quantum sector, the
corresponding anomaly conditions must be removed explicitly rather than
silently declared satisfied.

\subsection{Coercive selection and uniqueness modulo equivalence}

The preceding definition specifies what may be compared, but it does not by
itself prove that a comparison has a minimizer or that the minimizer is
unique.  Those are separate compactness questions.  We make the relevant
notion of sameness explicit before stating a selection result.  Two master
packages \(\Gamma\) and \(\Gamma'\) are called \emph{package-equivalent},
written \(\Gamma\sim\Gamma'\), if there is a bundle and field
redefinition that consists of a Lie-group isomorphism
\(u:\widetilde G_\Gamma\to\widetilde G_{\Gamma'}\) on the master groups,
an isomorphism of the associated bundles and representations, and a
configuration-space bijection
\(\mathscr T:\mathfrak X_\Gamma\to\mathfrak X_{\Gamma'}\), such that the
following data are preserved (with \(v,w\) tangent vectors):
\begin{equation}\label{eq:package_equivalence}
 \begin{gathered}
 \mathbb F_{\Gamma'}(\mathscr T x)=u_*\mathbb F_\Gamma(x),
 \qquad u^*\mathbf h_{\Gamma'}=\mathbf h_\Gamma,
 \qquad
 \mathscr T^*\nu_{\Gamma'}=\nu_\Gamma,
 \qquad
 \Scal_{\Gamma'}[\mathscr T x]=\Scal_\Gamma[x],\\
 \mathbb G_{\Gamma'}(\mathscr T_*v,\mathscr T_*w)
   =\mathbb G_\Gamma(v,w),
 \qquad
 \mathbb M_{\Gamma'}(\mathscr T x)\circ\mathscr T^{-*}
   =\mathscr T_*\circ\mathbb M_\Gamma(x),
 \end{gathered}
\end{equation}
and the order-parameter and information maps intertwine under the same
identifications.  Here \(\mathscr T^{-*}\) denotes the cotangent
pushforward, the dual inverse of \(\mathscr T_*\), so that both sides of
the mobility identity have type \(T_x^*\mathfrak X_\Gamma\to
T_{\mathscr T x}\mathfrak X_{\Gamma'}\).  The equality of measures in
\eqref{eq:package_equivalence}
is understood after the common dimensionless normalization fixed above.  Thus
a smooth invertible change of coordinates, an admissible gauge
transformation, or a representation relabeling does not create a new
candidate when it satisfies all these requirements. In particular the map
\(\mathscr T\) is required to be a diffeomorphism on the regularized
configuration manifolds, to transport \(\mathcal P_\Gamma\) bijectively
onto \(\mathcal P_{\Gamma'}\), and to preserve the consistency indicator
and regularization domains. Preservation of the displayed action and
measure alone would not guarantee preservation of a separately restricted
admissible density class.  Conversely, a change of a coupling, a change of the
reference measure, a different regularization, or a different residual
stabilizer is not declared equivalent unless an isomorphism satisfying
\eqref{eq:package_equivalence} is supplied.  We write
\(\mathscr Q:=\mathscr G_{\mathrm{adm}}/\!\sim\) for the resulting set of
equivalence classes and \([\Gamma]\) for the class of \(\Gamma\).

The package-equivalence requirement is also what makes the selection
functional independent of the representative.  Indeed, if \(p\in\mathcal
P_\Gamma\), pushforward by \(\mathscr T\) gives a density
\(\mathscr T_\#p\in\mathcal P_{\Gamma'}\).  Equation
\eqref{eq:package_equivalence}, together with the common entropy reference,
then gives
\begin{equation}\label{eq:selection_invariance}
 \Fcal_{\Gamma'}[\mathscr T_\#p]=\Fcal_\Gamma[p],
 \qquad
 \mathscr S_{\mathrm{sel}}(\Gamma')
   =\mathscr S_{\mathrm{sel}}(\Gamma).
\end{equation}
Consequently \(\mathscr S_{\mathrm{sel}}\) descends to a well-defined
extended-real functional \(\overline{\mathscr S}_{\mathrm{sel}}\) on
\(\mathscr Q\).

For an infinite candidate class, a precise coercivity assumption is the
following.  Equip \(\mathscr Q\) with the topology induced by the chosen
topology on the master data and assume that it is Hausdorff.  We call the
selection functional \emph{coercive on the quotient} if, for every finite
\(R\),
\begin{equation}\label{eq:coercive_sublevel}
 \mathscr K_R
 :=\left\{q\in\mathscr Q:
       \overline{\mathscr S}_{\mathrm{sel}}(q)\le R\right\}
 \quad\text{is compact},
\end{equation}
and if \(\overline{\mathscr S}_{\mathrm{sel}}\) is lower
semicontinuous.  In a metrizable parameterization,
\eqref{eq:coercive_sublevel} means that every sequence of bounded selection cost has a convergent
subsequence whose limit remains in the corresponding sublevel. In
particular, any sequence escaping every compact subset has cost tending to
infinity.  This condition is a property to be proved for a concrete class;
it is not a consequence of merely listing the possible groups.

\begin{theorem}[Coercive existence and uniqueness modulo package equivalence]
\label{thm:selection_existence}
Assume the following conditions.
\begin{enumerate}[label=(E\arabic*),ref=E\arabic*]
\item\label{hyp:E1} The consistency class \(\mathscr G_{\mathrm{adm}}\) and the indicator
      \(\mathscr C_{\mathrm{cons}}\) are fixed before the observed
      low-energy group is inspected.  They use only intrinsic algebraic,
      analytic, stochastic, locality, positivity, anomaly, and
      renormalization conditions; in particular, they do not contain the
      statement that a specified residual group is preferred.
\item\label{hyp:E2} For every \(\Gamma\in\mathscr G_{\mathrm{adm}}\) with
      \(\mathscr C_{\mathrm{cons}}(\Gamma)<\infty\), the class
      \(\mathcal P_\Gamma\) is nonempty and sequentially compact in the
      topology used for probability measures, and \(\Fcal_\Gamma\) is proper
      and lower semicontinuous on that class.  The value
      \(\inf_{p\in\mathcal P_\Gamma}\Fcal_\Gamma[p]\) is finite.
\item\label{hyp:E3} The common units, reference-measure normalization, fluctuation scale,
      and additive zero of the renormalized free energy have been fixed as in
      the preceding subsection, and package-equivalent candidates satisfy
      \eqref{eq:selection_invariance}.
\item\label{hyp:E4} The quotient \(\mathscr Q\) is Hausdorff and
      \(\overline{\mathscr S}_{\mathrm{sel}}\) is proper, lower
      semicontinuous, and coercive in the sense of
      \eqref{eq:coercive_sublevel}; in particular, it is bounded below and
      finite for at least one admissible class.
\end{enumerate}
Then the following conclusions hold.
\begin{enumerate}[label=(\roman*)]
\item For every admissible \(\Gamma\) with finite consistency cost, there
      exists \(p_\Gamma\in\mathcal P_\Gamma\) satisfying
      \(\Fcal_\Gamma[p_\Gamma]=\inf_{p\in\mathcal P_\Gamma}\Fcal_\Gamma[p]\).
\item The quotient minimizer set
      \begin{equation}\label{eq:expanded_display_005}
        \operatorname*{argmin}_{q\in\mathscr Q}
        \overline{\mathscr S}_{\mathrm{sel}}(q)
\end{equation}
      is nonempty and compact.
\item The microscopic package is uniquely selected modulo the declared
      equivalence precisely when this minimizer set consists of one class.
      If \(q_*\) denotes that class and the quotient is not a singleton, a
      sufficient and directly checkable condition is the strict gap
      \begin{equation}\label{eq:selection_gap}
       \Delta_{\mathrm{sel}}
       :=\inf_{q\in\mathscr Q,\ q\ne q_*}
       \left(
       \overline{\mathscr S}_{\mathrm{sel}}(q)
       -\overline{\mathscr S}_{\mathrm{sel}}(q_*)
       \right)>0.
      \end{equation}
      A zero gap leaves uniqueness undecided by this criterion: distinct
      minimizing classes give a degeneracy, but a unique minimizer can also
      have zero gap. For example, \(s(q)=q^2\) on \(\mathbb R\) has the
      unique minimizer \(q=0\), while \(\inf_{q\ne0}s(q)=0\).
\end{enumerate}
The theorem gives no identification of a particular physical group.  Such an
identification is an additional statement that the residual stabilizer map
of the selected class has the claimed value.
\end{theorem}

\begin{proof}
Fix \(\Gamma\) with finite consistency cost and let
\((p_n)_{n\ge1}\subset\mathcal P_\Gamma\) be a minimizing sequence for
\(\Fcal_\Gamma\).  By (\ref{hyp:E2}), a subsequence converges in the prescribed weak
topology to some \(p_\Gamma\in\mathcal P_\Gamma\).  Lower
semicontinuity gives
\begin{equation}\label{eq:expanded_display_006}
\Fcal_\Gamma[p_\Gamma]
 \le\liminf_{n\to\infty}\Fcal_\Gamma[p_n]
 =\inf_{p\in\mathcal P_\Gamma}\Fcal_\Gamma[p],
\end{equation}
while the reverse inequality follows from the definition of the infimum.
This proves (i), and hence the inner infimum in
\eqref{eq:selection_function} is an attained value.

Let \(s_*\) be the infimum of
\(\overline{\mathscr S}_{\mathrm{sel}}\) on \(\mathscr Q\), and choose a
minimizing sequence \((q_n)\).  Since at least one finite-cost class exists,
\(s_*<+\infty\); after discarding finitely many terms, the sequence lies in
the sublevel set \(\mathscr K_{s_*+1}\).  Coercivity makes this set compact,
so a subnet (or a subsequence in the metrizable case) converges to some
\(q_*\in\mathscr K_{s_*+1}\).  Lower semicontinuity yields
\begin{equation}\label{eq:expanded_display_007}
\overline{\mathscr S}_{\mathrm{sel}}(q_*)
 \le\liminf\overline{\mathscr S}_{\mathrm{sel}}(q_n)=s_*.
\end{equation}
The definition of \(s_*\) gives the opposite inequality, so equality holds.
The minimizer set is a closed subset of the compact sublevel set and is
therefore compact.  By definition, it consists of one element exactly when
the selected package is unique modulo \(\sim\).  If
\eqref{eq:selection_gap} holds, every other class has strictly larger cost,
so the minimizer set is the singleton \(\{q_*\}\).  Conversely, a singleton
minimizer does not in general imply a positive gap on a non-discrete
quotient; therefore the gap is stated as a sufficient, not a necessary,
criterion in that case.  No step of the argument uses the name of an
observed residual group.
\end{proof}

The finite comparison used in an explicit regularization can be stated
without any topological assumption.  It is useful because it separates the
existence of a candidate list from the physical identification of the
selected phase.

\begin{theorem}[Finite candidate selection]
\label{thm:finite_selection}
Let \(N\ge1\) and let
\(\mathscr Q_{\mathrm{fin}}=\{q_1,\ldots,q_N\}\subset\mathscr Q\) be a
finite list of pairwise inequivalent, target-blind admissible package
classes, and suppose that each class has a finite real, attained inner
free-energy minimum.  Put
\begin{equation}\label{eq:finite_selection}
 s_i:=\overline{\mathscr S}_{\mathrm{sel}}(q_i),
 \qquad
 s_{\min}:=\min_{1\le i\le N}s_i,
 \qquad
 I_*:=\{i:s_i=s_{\min}\}.
\end{equation}
Then the selected classes in the finite list are exactly
\(\{q_i:i\in I_*\}\).  In particular, the selection is unique modulo package
equivalence if and only if \(|I_*|=1\).  When \(N>1\) and \(|I_*|=1\), the
strict finite gap
\begin{equation}\label{eq:finite_selection_gap}
 \Delta_{\mathrm{fin}}
 :=\min_{i\ne i_*}(s_i-s_{i_*})>0
\end{equation}
is an explicit certificate of uniqueness within the listed class.  If
\(|I_*|>1\), the tied classes are not distinguishable by the stated
selection functional and no unique physical group may be claimed from this
finite comparison.
\end{theorem}

\begin{proof}
The set of real numbers \(\{s_1,\ldots,s_N\}\) is finite,
so its minimum \(s_{\min}\) exists.  A class \(q_i\) belongs to the
finite-list argmin precisely when \(s_i=s_{\min}\), which is the definition
of \(I_*\).  If \(|I_*|=1\), every other value exceeds \(s_{\min}\); the
minimum of the finitely many positive differences is therefore positive and
equals \(\Delta_{\mathrm{fin}}\).  If \(|I_*|>1\), at least two inequivalent
classes have exactly the same cost, so the selection rule leaves a genuine
degeneracy.  The argument is purely a comparison of the pre-specified
target-blind costs and does not use the desired low-energy label.
\end{proof}

Thus, in a concrete model, uniqueness is a theorem only after one supplies
the candidate topology or a finite exhaustive list, proves the inner
free-energy compactness, fixes the common normalization, and verifies either
the singleton quotient argmin or the strict gap in
\eqref{eq:selection_gap} or \eqref{eq:finite_selection_gap}.  The residual
group is then computed from the stabilizer of the selected vacuum; it is not
inserted into the selection cost.  The explicit candidate \(\Gamma_0\) of
Section~\ref{sec:joint_candidate} can therefore serve as one member of such
a list, but it is an existence witness until all competing classes have been
included and compared.

\subsection{An obstruction to unrestricted coupling and group selection}
\label{subsec:selection_obstruction}

The compactness and separation assumptions in the selection theorems are
substantive restrictions on the candidate class. A common positive norm
and a unique equilibrium for each candidate do not supply them. First,
the absolute selection score must be distinguished from the normalized
equilibrium law. If the admissible density class contains the Gibbs
minimizer, its score is $-\theta\log Z$. Replacing an action and reference
measure by $S+A$ and $c\nu$, respectively, gives
\begin{equation}\label{eq:selection_normalization_shift}
 Z'=ce^{-A/\theta}Z,\qquad
 -\theta\log Z'=-\theta\log Z+A-\theta\log c.
\end{equation}
The normalized Gibbs probability and reversible generator are unchanged.
This proves the necessity of the previously imposed common additive zero
and reference normalization. Such candidate-dependent changes are excluded
from the selection problem stated here. The following obstruction persists
even after excluding them.

\begin{theorem}[Monotonicity obstruction for a free positive coefficient]
\label{thm:selection_coupling_obstruction}
Fix a reference measure $\nu$, a scale $\theta>0$, and measurable functions
$S_0,V$, with $V$ finite and nonnegative almost everywhere. Assume
\begin{equation}\label{eq:expanded_display_008}
0<Z_0:=\int e^{-S_0/\theta}\,\dd\nu<\infty,\qquad
 \int_{\{V>0\}}e^{-S_0/\theta}\,\dd\nu>0.
\end{equation}
For $\kappa>0$, let $S_\kappa=S_0+\kappa V$ and suppose each package
has zero consistency indicator and an admissible density class containing
its Gibbs density. Use the relative free-energy extension just defined;
alternatively, require the Gibbs energy moment to be finite and restrict
the class to densities with separately integrable energy and entropy.
Then its selection score is
\begin{equation}\label{eq:selection_monotone_score}
 s(\kappa)=-\theta\log Z_\kappa,\qquad
 Z_\kappa=\int e^{-(S_0+\kappa V)/\theta}\,\dd\nu,
\end{equation}
and $s$ is continuous and strictly increasing on $(0,\infty)$. Moreover,
\begin{equation}\label{eq:selection_score_derivative}
 s'(\kappa)=\int V\,\dd\pi_\kappa>0,
 \qquad
 \lim_{\kappa\downarrow0}s(\kappa)=-\theta\log Z_0.
\end{equation}
Consequently the candidate family with every $\kappa>0$ has no minimizer.
If zero curvature coefficient is inadmissible, its infimum is approached
only at an excluded endpoint. If instead the permitted interval is
$[\kappa_{\min},\kappa_{\max}]$ with $\kappa_{\min}>0$, minimization
selects the prescribed boundary $\kappa_{\min}$.
\end{theorem}

\begin{proof}
The Gibbs identity gives \eqref{eq:selection_monotone_score}. If
$0<\kappa_1<\kappa_2$, the integrand defining $Z_{\kappa_2}$ is at most
that defining $Z_{\kappa_1}$ and is strictly smaller on a set of positive
weighted measure. Hence $0<Z_{\kappa_2}<Z_{\kappa_1}\le Z_0$.
Dominated convergence proves continuity and the limit at zero. For
$\kappa$ in a compact subinterval of $(0,\infty)$, the bound
$v e^{-\kappa v/\theta}\le\theta/(e\kappa)$ for $v\ge0$ supplies an
integrable dominator after multiplication by $e^{-S_0/\theta}$.
Differentiation under the integral gives
\begin{equation}\label{eq:expanded_display_009}
Z_\kappa'=-\theta^{-1}\int V e^{-S_\kappa/\theta}\,\dd\nu,
 \qquad s'(\kappa)=-\theta Z_\kappa'/Z_\kappa,
\end{equation}
which proves \eqref{eq:selection_score_derivative}. Every positive
$\kappa$ is strictly improved by $\kappa/2$, proving nonattainment on the
open family. Strict monotonicity also proves the endpoint assertion on a
closed permitted interval.
\end{proof}

For the bosonic joint action, an independently variable internal
coefficient has precisely this form, with
\begin{equation}\label{eq:expanded_display_010}
V_a=\frac12\int_M e^{-\alpha_\sigma\sigma}|F_a|^2\vol_g\ge0.
\end{equation}
This application fixes the regulator, reference measure, and all remaining
data while varying that coefficient. If all positive values are retained,
the sequence $\kappa_j\downarrow0$ has bounded selection score but no limit
in the positive-coefficient class. The coercivity hypothesis therefore
fails in its ordinary parameter topology. A restriction excluding this
sequence may be physically appropriate, but must be separately supplied.

There are also inequivalent gauge groups with the same scalar confinement
and finite-regulator equilibrium mechanism. For each integer $n\ge2$, set
\begin{equation}\label{eq:selection_competing_groups}
 \widetilde G_n=SO(5)\times SU(n),\qquad
 H_n=SO(4)\times SU(n).
\end{equation}
The quotient dimension is four for every $n$. Take a common fixed Cartan
background and a bosonic matter choice. No chiral fermionic anomaly is
introduced by this choice; a chiral spectrum is not being derived.

An explicit compact gauge regulator has four links
$U_1,\ldots,U_4\in SU(n)$ with product Haar probability $\dd U$ and
\begin{equation}\label{eq:selection_competing_plaquette}
 P(U)=U_1U_2U_3^{-1}U_4^{-1},\qquad
 C_n(U)=\tfrac12\|I-P(U)\|_{\mathrm F}^2
       =n-\operatorname{Re}\tr P(U).
\end{equation}
It is a smooth nonnegative gauge-invariant squared curvature coordinate.
Conditional on three links, the plaquette is Haar distributed. Since a
point has Haar measure zero in $SU(n)$, $C_n>0$ almost everywhere.
This is a declared finite plaquette regulator, not an assertion of a
continuum limit for the dynamical coframe.

Fix the same dimensionless constants $v,m,f,\theta>0$, $\alpha_\sigma\ne0$,
$s_0$, and $C_{\mathrm c}\ge0$ for every group. Use the explicit common
normalization rule
\begin{equation}\label{eq:selection_competing_normalization}
 \nu_n(\dd U\,\dd s)=\dd U\,
       \frac{e^{-s^2/(2v)}}{\sqrt{2\pi v}}\,\dd s,
 \qquad \nu_n(1)=1,
\end{equation}
and the same additive action zero in
\begin{equation}\label{eq:selection_competing_action}
 S_{n,\kappa}(U,s)=e^{-\alpha_\sigma s}
       [C_{\mathrm c}+\kappa C_n(U)]
       +\frac{m^2f^2}{2}(s-s_0)^2.
\end{equation}
The compact factors always have Haar mass one, and the scalar reference
law is identical; no group-dependent measure multiplier is used.
This is an application of the common normalization prescription.
It does not assert that the Haar laws for different groups are pushforwards
under their natural inclusions. For example, the inclusion of \(SU(2)^4\)
into \(SU(3)^4\) has a lower-dimensional image, of zero ambient Haar
measure. Its pushed-forward probability is therefore singular relative to
the Haar probability on \(SU(3)^4\).
Each action is a single positive extended norm with the same exponential
weight and quadratic stabilizer. Its partition function lies in $(0,1]$.
The corresponding reversible scalar drift includes the reference term
$-\theta s/v$ in addition to $-\partial_sS_{n,\kappa}$.
For the Lyapunov function $V_0(s)=1+s^2$, put $a=m^2f^2$ and use
$C_n\le2n$ and $ze^{-z}\le e^{-1}$. Direct differentiation gives
\begin{equation}\label{eq:selection_competing_lyapunov}
 \mathcal L V_0
 \le 2\theta+a s_0^2+\frac{2(C_{\mathrm c}+2\kappa n)}{e}
       -(a+2\theta/v)s^2.
\end{equation}
The finite-regulator proof in Theorem~\ref{thm:completion_lattice}
therefore applies, with the reference drift included. Compactness
of the links, ellipticity, and connectedness are unchanged. Hence each
candidate has global regulated dynamics and a unique Gibbs equilibrium.

Write $s_n(\kappa)=-\theta\log Z_{n,\kappa}$. At $\kappa=0$ the
normalized link integral is one, so $s_n(0)$ is the same number $s_*$ for
every $n$. The preceding theorem gives strict increase and continuity.
Since $C_n>0$ almost everywhere, dominated convergence also gives
\begin{equation}\label{eq:selection_competing_score_range}
 Z_{n,\kappa}\longrightarrow0\quad(\kappa\to\infty),
 \qquad s_n((0,\infty))=(s_*,\infty).
\end{equation}
Thus, for any declared score $r>s_*$, each group has exactly one positive
$\kappa_n$ with $s_n(\kappa_n)=r$. Two such packages for $SU(2)$ and
$SU(3)$ have equal selection score but cannot be package-equivalent:
their master groups have different dimensions. In the declared finite
bosonic regulator class, assume that both packages satisfy the same
previously specified consistency conditions, so that both indicators are
zero. A class containing just these two packages then has two minimizers;
the class retaining all their positive coefficients has no minimizer.
Choosing other allowed coefficients
can give either ordering. These choices demonstrate underdetermination;
they are not a prescription for tuning a desired group into the minimum.

The examples establish an obstruction within the explicit algebraic,
bosonic, and regulated class. A completed chiral, continuum, or Lorentzian
consistency condition could exclude some of them, but an actual exclusion
argument is required. Finally, even at a prescribed $w_*>0$, the tree
relations $g_a^{-2}=w_*\kappa_a$ reproduce any positive gauge-coupling
triple by choosing $\kappa_a=g_a^{-2}/w_*$. Numerical coupling prediction
therefore requires independent constraints fixing those normalizations;
the common exponential weight alone does not fix them.

\subsubsection{A quantitative one-plaquette check}
\label{subsec:completion_selection_numerics}

A single $U(1)$ plaquette makes the obstruction quantitatively explicit.
Use a plaquette angle $u\in[-\pi,\pi)$ with Haar measure $\dd u/(2\pi)$,
one scalar $s\in\R$ with Lebesgue reference, and the dimensionless data
\begin{equation}\label{eq:completion_selection_example}
 S_\kappa(u,s)=\frac12s^2+\kappa e^{-\alpha_\sigma s}(1-\cos u),
 \qquad \theta=1,\quad \alpha_\sigma=0.6,\quad \kappa>0 .
\end{equation}
The scalar action is confining, the curvature term is nonnegative, and
the finite-regulator proof in
Theorem~\ref{thm:completion_lattice} applies. Angular integration gives
\begin{equation}\label{eq:completion_selection_bessel}
 \begin{aligned}
 I_0(a)&:=\frac1{2\pi}\int_{-\pi}^{\pi}e^{a\cos u}\,\dd u,
 &I_1(a)&:=I_0'(a),\\
 R(\kappa)&:=\frac{Z_\kappa}{Z_0}
   =\E_{s\sim N(0,1)}
     \left[e^{-a}I_0(a)\right],
 &a&=\kappa e^{-\alpha_\sigma s},\\
 Z_0&=\sqrt{2\pi},
 &F(\kappa)-F(0)&=-\log R(\kappa).
 \end{aligned}
\end{equation}
The scaled Bessel function $e^{-a}I_0(a)$ is bounded by one for $a\ge0$,
so this formula avoids a large-exponential cancellation in numerical
integration. Differentiation, with the domination established in the
selection argument, yields
\begin{equation}\label{eq:completion_selection_derivative}
 F'(\kappa)
 =\frac{\E\left[e^{-\alpha_\sigma s}e^{-a}
                         \{I_0(a)-I_1(a)\}\right]}{R(\kappa)}>0.
\end{equation}
The numerator is the Gaussian expectation of the nonnegative angular
integral $e^{-\alpha_\sigma s}(1-\cos u)e^{-a(1-\cos u)}$.
It is strictly positive because the angle is not concentrated at zero.

The scalar drift is $-s+\alpha_\sigma\kappa e^{-\alpha_\sigma s}(1-\cos u)$.
All its terms are integrable in equilibrium by the Gaussian domination
and the derivative estimate. Either taking stationary expectations of
the scalar equation or integrating the scalar Gibbs density by parts
therefore gives the independent balance identity
\begin{equation}\label{eq:completion_selection_scalar_balance}
\E_{\pi_\kappa}s=\alpha_\sigma\kappa F'(\kappa).
\end{equation}
This is a relation for a nonlinear coupled scalar--gauge equilibrium,
not a small-fluctuation Gaussian identity.

Figure~\ref{fig:completion_selection_quadrature} evaluates
\eqref{eq:completion_selection_bessel}--\eqref{eq:completion_selection_scalar_balance}
at 241 logarithmically spaced values of $\kappa$ in $[10^{-3},10^2]$.
Gauss--Hermite orders 256 and 384 differ by at most
$9.13\times10^{-16}$ over all reported quantities. The maximum
stationary-balance residual is $4.56\times10^{-15}$. A fourth-order centered
finite difference with relative step $2\times10^{-3}$ differs from
\eqref{eq:completion_selection_derivative} by at most
$5.39\times10^{-11}$. As an independent check, adaptive quadrature on
$s\in[-12,12]$ at
$\kappa=10^{-3},10^{-2},10^{-1},1,10,10^2$ differs from the order-384
Gauss--Hermite values by at most $3.72\times10^{-15}$; the omitted standard
normal tail probability is below $4\times10^{-33}$. These comparisons are
numerical consistency checks, not certified global quadrature error bounds.
The exact integral inequalities prove monotonicity independently of the plot.

\begin{figure}[t]
 \centering
 \includegraphics[width=0.98\linewidth]{selection_scalar_quadrature.pdf}
 \caption{Deterministic integrals for the scalar--$U(1)$ plaquette model.
 Left: the strictly increasing free-energy difference, whose infimum
 corresponds to the excluded zero coefficient. Right: the directly
 integrated scalar mean and the independent stationary-balance formula.
 The curves represent the specified mathematical model and contain no
 observational data.}
 \label{fig:completion_selection_quadrature}
\end{figure}

\subsection{A conditional 331 family and flavor extension}
\label{sec:331-extension}

The selection results above distinguish a consistency condition from a
selection theorem.  We now give a concrete chiral candidate class in which
that distinction can be followed through anomaly cancellation, symmetry
breaking, flavor, and threshold matching.  The candidate package
\(\Gamma_{331}\) contains the group, representations, scalar potential,
flavor maps, regulator, mobility, reference measure, and matching
conditions.  It is admitted to the anomaly part of
\eqref{eq:admissible_anomaly_class} only after all of those data have been
specified.  Neither the anomaly identities below nor the equilibrium
construction bypasses the nonattainment result of
Theorem~\ref{thm:selection_coupling_obstruction} or the equal-score
examples in \eqref{eq:selection_competing_groups}.  Accordingly,
\(\Gamma_{331}\) is an additional conditional realization, rather than a
uniquely selected phase of the master theory.

\subsection{Conditional anomaly and family-count mechanism}
\label{subsec:331-anomalies}

Let
\begin{equation}\label{eq:expanded_display_048}
\widetilde G_{331}:=\mathrm{SU}(3)_c\times\mathrm{SU}(3)_L
 \times\mathrm{U}(1)_x,
 \qquad
 Q=T_3-\frac{T_8}{\sqrt3}+X_{331}.
\end{equation}
For the global statements below, the compact \(\mathrm{U}(1)\) factor is
normalized by an integral character charge \(x\in\mathbb Z\).  We use the
phenomenological generator \(X_{331}=x/3\), and the corresponding coupling
normalization is fixed by
\begin{equation}\label{eq:331-charge-normalization}
 g_x\,x=g_X\,X_{331},
 \qquad\text{equivalently}\qquad g_x=\frac{g_X}{3}.
\end{equation}
Thus the fractional labels in the following display are conventional
\(X_{331}\)-charges, while the compact-group characters are the integral
charges \(x=3X_{331}\).  This convention leaves the vanishing of all local
anomaly coefficients unchanged and will be used again in the global
quotient test below.
The following matter class is a \(331\) realization with right-handed
neutrinos.  Early \(331\) constructions were introduced in
\cite{Frampton1992,Pisano1992}, and the stated right-handed-neutrino
realization is described in \cite{Foot1994}.  We state its complete
covering-group charged chiral content used in the anomaly count because the
family-number conclusion depends on these
representations, on the absence of additional active colored fields, and on
the chosen normalization of \(X_{331}\).  The displayed subscripts denote
\(X_{331}\)-charges.  For \(i=1,\ldots,N_g\), \(r=1,\ldots,k\), and
\(\alpha=1,\ldots,N_g-k\), take
\begin{equation}\label{eq:331-candidate-representations}
\begin{gathered}
 \mathsf L_{iL}\sim(\mathbf1,\mathbf3)_{-1/3},
 \mathsf E_{iR}\sim(\mathbf1,\mathbf1)_{-1}, \mathsf Q^{t}_{rL}\sim(\mathbf3,\mathbf3)_{1/3},
 \mathsf Q^{a}_{\alpha L}
 \sim(\mathbf3,\overline{\mathbf3})_{0}, \\
 \mathsf U_{iR}\sim(\mathbf3,\mathbf1)_{2/3},
 \mathsf D_{iR}\sim(\mathbf3,\mathbf1)_{-1/3}, \mathsf T_{rR}\sim(\mathbf3,\mathbf1)_{2/3},
 \mathsf B_{\alpha R}
 \sim(\mathbf3,\mathbf1)_{-1/3}.
\end{gathered}
\end{equation}
The declared representations have a common central kernel.  With
\(\omega_3=e^{2\pi i/3}\), the faithful continuous gauge group is
\begin{equation}\label{eq:331-faithful-global-group}
 \begin{aligned}
 K_{331}&=\{(\omega_3^m\mathbf1_3,\omega_3^m\mathbf1_3,
                     \omega_3^m):m=0,1,2\},\\
 G_{331}&=\widetilde G_{331}/K_{331}
       \simeq\{(U,V)\in\mathrm U(3)^2:\det U=\det V\}.
 \end{aligned}
\end{equation}
To verify that the kernel is complete, an element \((C,L,z)\)
acting trivially on \(\mathsf E_R,\mathsf L_L,\mathsf U_R\) must satisfy
\(z^3=1\), \(L=z\mathbf1_3\), and \(C=z^{-2}\mathbf1_3=z\mathbf1_3\).
Each remaining multiplet has trialities \(a_c,b_L\) and character \(x\)
with \(a_c+b_L+x=0\pmod3\), so these three elements act trivially on
all of them.  The unitary-pair isomorphism is induced by
\((C,L,z)\mapsto(z^{-1}C,z^{-1}L)\).  A cube root of the common
determinant proves surjectivity, and its kernel is exactly \(K_{331}\).
Local Lie-algebra computations below are unchanged, but principal bundles
and the global anomaly problem refer to this quotient rather than its cover.

The lepton triplet has electric charges \((0,-1,0)\); we therefore write
\begin{equation}\label{eq:331-lepton-components}
 \mathsf L_{iL}=(\nu_{iL},e_{iL},n^c_{iL})^T.
\end{equation}
The embedded neutral field \(n^c_{iL}\) is distinct from the gauge-singlet
field \(\mathsf N_{iR}\) introduced below for the even type-I seesaw.  In the
declared matching action, \(n^c_{iL}\) instead obtains its odd-sector Dirac
partner through \(\mathsf S_R\).
The gauge-singlet fermions introduced below have \(X_{331}=0\) and do not
alter these gauge or mixed gauge--gravitational anomaly coefficients.
The symbols in \eqref{eq:331-candidate-representations} are local to this
candidate and are distinct from the prescribed Standard-Model fields in the
earlier joint realization.  In anomaly sums every right-handed field is
replaced by its charge-conjugate left-handed field.  With
\(T(\mathbf3)=1/2\), the potentially nonzero local anomaly coefficients
are
\begin{equation}\label{eq:331-anomaly-coefficients}
\begin{aligned}
 \Acal^{331}_{\mathrm{SU}(3)_c^3}
 &=3N_g-\bigl(2N_g+k+N_g-k\bigr)=0,\\
 \Acal^{331}_{\mathrm{SU}(3)_c^2X_{331}}
 &=\frac12\left[
       k-\frac{N_g}{3}-\frac{2k}{3}+\frac{N_g-k}{3}\right]=0,\\
 \Acal^{331}_{\mathrm{SU}(3)_L^3}
 &=N_g+3(2k-N_g)=6k-2N_g,\\
 \Acal^{331}_{\mathrm{SU}(3)_L^2X_{331}}
 &=\frac12\left[-\frac{N_g}{3}+k\right]
   =\frac{3k-N_g}{6},\\
 \Acal^{331}_{X_{331}^3}
 &=N_g\left[3\left(-\frac13\right)^3+1\right]
   +3\left[-\frac{4k}{9}-\frac{2(N_g-k)}9\right]
   =\frac{2(N_g-3k)}9,\\
 \Acal^{331}_{\mathrm{grav}^2X_{331}}&=0.
\end{aligned}
\end{equation}
For example, the first line counts the three
\(\mathrm{SU}(3)_L\) components of each left-handed colored multiplet and
then subtracts the charge-conjugated right-handed color fundamentals.  The
last coefficient vanishes separately in each lepton and quark family.
All anomalies with one generator of a simple factor and generators of
independent simple factors vanish by tracelessness.  Thus the local anomaly
conditions in this specified class reduce exactly to
\begin{equation}\label{eq:331-family-relation}
 N_g=3k.
\end{equation}

\begin{theorem}[Conditional \(331\) three-family statement]
\label{thm:331-three-families}
Assume \eqref{eq:331-candidate-representations}, color-singlet scalar
fields, no additional colored degrees of freedom in the energy interval in
which the one-loop color criterion is imposed, and one-loop color
asymptotic freedom.  Then local anomaly cancellation together with that
asymptotic-freedom condition implies \(N_g=3\) and \(k=1\).
\end{theorem}

\begin{proof}
Equation \eqref{eq:331-family-relation} gives \(N_g=3k\).  Since
\(N_g>0\), \(k\) is a positive integer.  Each family contains two ordinary
and one exotic Dirac color fundamental above the exotic thresholds.  Hence
there are \(3N_g\) Dirac color fundamentals.  In the convention
\(\mu\,\partial_\mu g_c=-b_{0,c}^{(331)}g_c^3/(16\pi^2)+\cdots\),
\begin{equation}\label{eq:331-color-beta}
 b_{0,c}^{(331)}
 =11-\frac23(3N_g)
 =11-2N_g.
\end{equation}
Color asymptotic freedom gives \(N_g<11/2\).  The only positive multiple
of three below \(11/2\) is \(N_g=3\); substitution into
\eqref{eq:331-family-relation} gives \(k=1\).
\end{proof}

\paragraph{Ordinary-spin global consistency.}
The quotient admits two universal rank-three unitary bundles with the
same determinant line.  Write their common first Chern class as \(d\).
The classifying-space fibration has fiber
\(B\mathrm{SU}(3)_c\times B\mathrm{SU}(3)_L\) over
\(B\mathrm U(1)\).  All integral fiber Chern monomials lift to the
universal bundles on the total space.  Leray--Hirsch
\cite[Theorem~4D.1]{Hatcher2002} therefore gives
\begin{equation}\label{eq:331-global-cohomology-summary}
 H^*(BG_{331};\mathbb Z)
  =\mathbb Z[d,c_{2c},c_{2L},c_{3c},c_{3L}],
 \qquad |d|=2,\quad |c_{2j}|=4,\quad |c_{3j}|=6.
\end{equation}
The actual lifted generators remove multiplicative extension ambiguity;
finite-type universal coefficients give free even-degree homology and
zero odd-degree homology.  In the ordinary spin-bordism spectral
sequence, the only total-degree-five term is
\(E^2_{4,1}=(\mathbb Z/2)^3\).  The incoming and outgoing differentials
are the homology duals of \(\mathrm{Sq}^2\), including mod-two reduction
for the incoming integral group \cite{Davighi2020}.  In the degree-four
basis \((d^2,c_{2c},c_{2L})\) and the degree-six basis
\((d^3,dc_{2c},dc_{2L},c_{3c},c_{3L})\), they are
\begin{equation}\label{eq:331-global-differential-summary}
 A=\begin{pmatrix}1&0&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&0&0&0&0\\0&1&0&1&0\\0&0&1&0&1\end{pmatrix},
 \qquad \ker A=\operatorname{im}B.
\end{equation}
Indeed, \(\mathrm{Sq}^2d=d^2\),
\(\mathrm{Sq}^2(d^2)=0\), and
\(\mathrm{Sq}^2c_{2j}=dc_{2j}+c_{3j}\).  These are operations on the
actual quotient-bundle classes, not on hypothetical generators of its
cover.  No other degree-five entry or extension survives, and hence
\begin{equation}\label{eq:331-global-bordism-summary}
 \Omega_5^{\mathrm{Spin}}(BG_{331})=0.
\end{equation}
This excludes a residual continuous-group fermion anomaly on ordinary
spin spacetime after the local anomaly polynomial vanishes.  Non-liftable
quotient bundles are included.  Paper~II supplies the degree-by-degree
integral and differential proofs.  A spin--gauge identification, a gauged
discrete parity, and ultraviolet line-operator choices are different
questions and are not resolved by \eqref{eq:331-global-bordism-summary}.

The three-family theorem is conditional in two independent ways.  Asymptotic freedom is
an additional dynamical requirement rather than a universal quantum
consistency condition, and colored messengers or other threshold states
change \eqref{eq:331-color-beta}.  For the minimal three-family content
with three complex \(\mathrm{SU}(3)_L\) triplet scalars, the remaining
one-loop coefficients are
\begin{equation}\label{eq:331-minimal-beta-coefficients}
 b_{0,L}^{(331)}=\frac{13}{2},
 \qquad
 b_{X_{331}}^{(331)}=-\frac{26}{3},
 \qquad
 \beta_X(g_X)
 =+\epsilon_{\mathrm{loop}}
 \frac{26\,g_X^3}{3(16\pi^2)}
 +O(\epsilon_{\mathrm{loop}}^2g_X^5).
\end{equation}
Here and below the one-loop convention is
\(\mu\,\partial_\mu g=-\epsilon_{\mathrm{loop}}b_0g^3/(16\pi^2)+\cdots\).
The sign of
\(b_{X_{331}}^{(331)}\) is therefore consistent with the manuscript-wide
convention \eqref{eq:matching_beta_convention}.  The explicitly displayed
positive \(\beta_X\) signals abelian ultraviolet growth and therefore
requires a cutoff or a further ultraviolet completion.  The numerical
magnitude of \(b_{X_{331}}^{(331)}\) is tied to the generator normalization
in \eqref{eq:331-charge-normalization}; its sign and the matched products
\(g_XX_{331}\) are unchanged by a consistent rescaling.  The family
mechanism itself is established \(331\) physics, not a new derivation of the
observed family number from the master action.

The flavor and spectrum construction below the generalized-color and
parent-group obstruction analyses specializes to the branch \(N_g=3\),
\(k=1\) selected in Theorem~\ref{thm:331-three-families}.  There is
therefore one gauge-triplet quark multiplet and two gauge-antitriplet quark
multiplets.  Whenever a \(3\times3\) ordinary-flavor matrix is used in that
construction, its left-handed rows are ordered as
\begin{equation}\label{eq:331-flavor-row-order}
 (\mathsf Q_{1L},\mathsf Q_{2L},\mathsf Q_{3L})
 :=(\mathsf Q^t_{1L},\mathsf Q^a_{1L},\mathsf Q^a_{2L}).
\end{equation}
This is a gauge-basis bookkeeping convention; it is not an identification
of the special gauge triplet with a physical mass generation, which is
defined only after the Yukawa matrices are diagonalized.

\subsection{Why anomaly cancellation does not select three colors}
\label{subsec:331-color-obstruction}

The preceding theorem must not be read as an independent derivation of
\(\mathrm{SU}(3)_c\).  To see the limitation directly, replace color by
\(\mathrm{SU}(N_c)\), retain \(\mathrm{SU}(3)_L\), and allow the ordinary
quark-doublet hypercharge to be an unknown \(Y_q\).  The triplet and
antitriplet charges are then
\begin{equation}\label{eq:expanded_display_049}
X_t=Y_q+\frac16,\qquad X_a=Y_q-\frac16,
\end{equation}
whereas the corresponding right-handed ordinary and exotic charges are
\begin{equation}\label{eq:expanded_display_050}
X_{\mathsf U}=Y_q+\frac12,\qquad
 X_{\mathsf D}=Y_q-\frac12.
\end{equation}
The two independent left-handed anomaly equations are
\begin{equation}\label{eq:331-generalized-left-anomalies}
\begin{aligned}
 \Acal^{331}_{\mathrm{SU}(3)_L^3}
 &=N_g+N_c(2k-N_g)=0,\\
 \Acal^{331}_{\mathrm{SU}(3)_L^2X_{331}}
 &=-\frac{N_g}{6}
 +\frac{N_c}{2}\left[
 N_gY_q+\frac{2k-N_g}{6}\right]=0.
\end{aligned}
\end{equation}
Substitution of the first equation into the second gives
\(Y_q=1/(2N_c)\).  At that value, direct substitution in the cubic
abelian sum gives
\begin{equation}\label{eq:331-Nc-anomalies}
 \Acal^{331}_{\mathrm{SU}(3)_L^2X_{331}}
 =\frac{\Acal^{331}_{\mathrm{SU}(3)_L^3}}{12},
 \qquad
 \Acal^{331}_{X_{331}^3}
 =-\frac{\Acal^{331}_{\mathrm{SU}(3)_L^3}}9,
\end{equation}
and the color and mixed gravitational anomalies vanish.  Consequently the
remaining anomaly and color-asymptotic-freedom conditions are
\begin{equation}\label{eq:331-Nc-family-condition}
 2N_ck=(N_c-1)N_g,
 \qquad
 b_{0,c}^{(331)}
 =\frac{11N_c}{3}-2N_g>0.
\end{equation}
For odd \(N_c\), coprimality of \(N_c\) and \((N_c-1)/2\) makes
\(N_g\) a multiple of \(N_c\); the inequality in
\eqref{eq:331-Nc-family-condition} then leaves
\begin{equation}\label{eq:expanded_display_051}
N_g=N_c,\qquad k=\frac{N_c-1}{2}.
\end{equation}
For even \(N_c\), integrality makes \(N_g\) a multiple of \(2N_c\), which
violates the same inequality.  Thus every odd \(N_c\geq3\) survives these
two tests.  With the three scalar triplets used below, the
\(\mathrm{SU}(3)_L\) coefficient is
\begin{equation}\label{eq:331-left-beta}
 b_{0,L}^{(331)}
 =11-\frac{N_g(N_c+1)}3-\frac12.
\end{equation}
The explicit alternative \((N_c,N_g,k)=(5,5,2)\) has
\begin{equation}\label{eq:expanded_display_052}
b_{0,c}^{(331)}=\frac{25}{3},
 \qquad
 b_{0,L}^{(331)}=\frac12,
\end{equation}
so both nonabelian factors are asymptotically free.  Its ordinary quark
charges are \(3/5\) and \(-2/5\).  If the observed charges \(2/3\) and
\(-1/3\) are instead imposed, then \(Y_q=1/6=1/(2N_c)\) forces \(N_c=3\);
those observed charges are then empirical inputs.  The anomaly mechanism
therefore correlates the number of families and colors in this class but
does not select three colors by itself.

\subsection{An illustrative \texorpdfstring{\(\mathrm{SU}(6)\)}{SU(6)}
splitting, global orientation, and chiral obstruction}
\label{subsec:331-parent-obstruction}

It is useful to distinguish a calculable residual Lie algebra from a full
global embedding of the matter representations.  Fix an
\(\mathrm{SU}(6)\) parent, a traceless Hermitian adjoint \(\Sigma_6\), and
the positive potential
\begin{equation}\label{eq:331-su6-potential}
 \mathfrak U_6(\Sigma_6)
 =\lambda_6\tr\left[
 \left(\Sigma_6^2-\frac{v_6^2}{6}\mathbf1_6\right)^2\right],
 \qquad \lambda_6,v_6>0.
\end{equation}
The potential in \eqref{eq:331-su6-potential} is a sum of squares.  After
diagonalizing \(\Sigma_6\), every zero of this sum has eigenvalues
\(\pm v_6/\sqrt6\).  If \(r\) eigenvalues are positive, tracelessness gives
\((2r-6)v_6/\sqrt6=0\), hence \(r=3\).  All zero-cost vacua therefore lie
in the one \(\mathrm{SU}(6)\) orbit of
\begin{equation}\label{eq:331-su6-vacuum}
 \Sigma_{6,*}=\frac{v_6}{\sqrt6}\diag(\mathbf1_3,-\mathbf1_3).
\end{equation}
Its stabilizer is \(S(\mathrm{U}(3)\times\mathrm{U}(3))\), with Lie
algebra
\begin{equation}\label{eq:expanded_display_053}
\mathfrak{su}(3)\oplus\mathfrak{su}(3)\oplus\mathfrak u(1).
\end{equation}
This is a conditional algebraic splitting into two
\(\mathrm{SU}(3)\) factors.  The Lie ranks of \(\mathrm{SU}(6)\) and
\(\mathrm{SU}(3)\) are five and two, respectively; the calculation does
not distinguish which factor would be color.

The global quotient is essential.  The homomorphism
\begin{equation}\label{eq:expanded_display_054}
(U,V,z)\longmapsto\diag(zU,z^{-1}V)
\end{equation}
from \(\mathrm{SU}(3)\times\mathrm{SU}(3)\times\mathrm{U}(1)\) has kernel
\begin{equation}\label{eq:331-su6-kernel}
 \left\{(\omega_3^{-m}\mathbf1_3,\omega_3^m\mathbf1_3,\omega_3^m):
 m=0,1,2\right\}\cong\mathbb Z_3,
 \qquad \omega_3=e^{2\pi i/3}.
\end{equation}
A representation with the two trialities \((a,b)\) and
integral \(\mathrm{U}(1)\) charge \(n_X\) descends through this quotient
only if
\begin{equation}\label{eq:331-su6-quotient}
 -a+b+n_X=0\pmod{3}.
\end{equation}
In the normalization of \eqref{eq:331-charge-normalization}, the charge
appearing here is \(n_X=x=3X_{331}\).  The condition is consequently a
global representation condition and not another local anomaly equation.
The proposed quark antitriplet
\((\mathbf3,\overline{\mathbf3})_0\) has
\((a,b,n_X)=(1,-1,0)\) and violates \eqref{eq:331-su6-quotient}.
This excludes the direct identification of the parent blocks with physical
color and the left group, not every global identification.  Composing the
color factor with complex conjugation instead gives
\begin{equation}\label{eq:331-su6-conjugate-orientation}
 \psi(C,L,z)=\operatorname{diag}(z\overline C,z^{-1}L),
 \qquad \ker\psi=K_{331}.
\end{equation}
The first block has determinant \(z^3\) and the second \(z^{-3}\),
so the image lies in \(S(\mathrm U(3)\times\mathrm U(3))\).
Conversely a cube root of the first determinant supplies a preimage.
The induced global-group isomorphism is therefore correct, and the
descent condition becomes \(a_c+b_L+x=0\pmod3\), exactly the
condition in \eqref{eq:331-faithful-global-group}.

Global compatibility nevertheless does not supply a chiral ultraviolet
completion.  The following obstruction is independent of the direct
orientation failure and agrees with the full calculation in Paper~II.
Let
\(P=e^{i\pi/6}\left(\begin{smallmatrix}0&\mathbf1_3\\\mathbf1_3&0\end{smallmatrix}\right)\).
The block exchange has determinant \(-1\), so \(\det P=1\), and
\begin{equation}\label{eq:331-su6-normalizer-summary}
 P\psi(C,L,z)P^{-1}
   =\psi(\overline L,\overline C,z^{-1}).
\end{equation}
Thus the normalizer acts on residual irreducible labels by
\(\tau(R_c,R_L)_x=(\overline{R_L},\overline{R_c})_{-x}\).
For every finite-dimensional parent representation, its action of \(P\)
intertwines the restricted representation with this pullback.  Uniqueness
of compact-group decomposition forces \(n(r)=n(\tau r)\).
Since \(\tau\) commutes with conjugation, the chiral index
\(I(r)=n(r)-n(\overline r)\) obeys
\begin{equation}\label{eq:331-su6-chiral-index-summary}
 I(\tau r)=I(r).
\end{equation}
In the following chiral-index counts the subscripts denote the integer
character \(x=3X_{331}\), rather than the fractional labels in
\eqref{eq:331-candidate-representations}.  In the three-family left-handed spectrum,
\(r=(\mathbf1,\mathbf3)_{-1}\) has index 3, whereas
\(\tau r=(\overline{\mathbf3},\mathbf1)_{+1}\) has index 5 from the
three ordinary and two exotic down-type singlet conjugates.  Already
\(3\ne5\) contradicts \eqref{eq:331-su6-chiral-index-summary}.
Independently, \((\mathbf1,\mathbf1)_{+3}\) has index 3 and is sent
to its conjugate, which would require that index to vanish.  Additional
vectorlike pairs change neither index.  Thus no finite collection of
complete four-dimensional \(\mathrm{SU}(6)\) multiplets yields this
target spectrum through the stated adjoint breaking.  A completion must
change the parent, breaking pattern, spectrum, or restriction mechanism,
and must still verify its own anomaly and unwanted-state conditions.

\subsection{A 331 auxiliary-map vacuum, parity, and flavor sector}
\label{subsec:331-vacuum-flavor}

We next give a scalar realization in the \(G_{331}\) candidate itself.  It
is to be understood as a candidate square-norm component of the auxiliary
map entering the master scalar potential \(\mathfrak U_H\), rather than as
an unrelated fundamental action.  At this point \(\mathfrak U_{331}\) is an
effective scalar block; it becomes a member of
\(\mathscr G_{\mathrm{adm}}\) only after an equivariant auxiliary map,
regulator, mobility, reference measure, and continuation and matching data
have been fixed.  Use three distinct fields
\begin{equation}\label{eq:331-scalar-representations}
 \Phi_\eta,\Phi_\Xi\sim(\mathbf1,\mathbf3)_{-1/3},
 \qquad
 \Phi_\rho\sim(\mathbf1,\mathbf3)_{2/3}.
\end{equation}
Take \(v_\eta,v_\rho,v_\Xi,\Lambda_D>0\).  An explicit positive component
that imposes the desired orbit is
\begin{equation}\label{eq:331-alignment-potential}
\begin{aligned}
 \mathfrak U_{331}={}&
 \sum_{a\in\{\eta,\rho,\Xi\}}
 \lambda^{331}_a\left(
 \Phi_a^\dagger\Phi_a-\frac{v_a^2}{2}\right)^2
 +\sum_{\substack{a,b\in\{\eta,\rho,\Xi\}\\a<b}}
 \zeta_{ab}\lvert\Phi_a^\dagger\Phi_b\rvert^2\\
 &+\frac{\zeta_D}{\Lambda_D^2}
 \left\lvert
 \det(\Phi_\eta,\Phi_\rho,\Phi_\Xi)
 -\frac{v_\eta v_\rho v_\Xi}{2\sqrt2}\right\rvert^2,
 \qquad
 \lambda^{331}_a,\zeta_{ab},\zeta_D>0.
\end{aligned}
\end{equation}
The determinant has total \(X_{331}\)-charge zero.  Every summand in
\eqref{eq:331-alignment-potential} is nonnegative and all vanish at
\begin{equation}\label{eq:331-alignment-vevs}
 \langle\Phi_\eta\rangle=\frac{v_\eta}{\sqrt2}e_1,
 \qquad
 \langle\Phi_\rho\rangle=\frac{v_\rho}{\sqrt2}e_2,
 \qquad
 \langle\Phi_\Xi\rangle=\frac{v_\Xi}{\sqrt2}e_3.
\end{equation}
Conversely, a zero of the potential fixes the three lengths, their pairwise
orthogonality, and the determinant phase.  Hence the normalized column
matrix
\begin{equation}\label{eq:expanded_display_055}
\mathsf U_\Phi
 :=\sqrt2\left(
 \frac{\Phi_\eta}{v_\eta},
 \frac{\Phi_\rho}{v_\rho},
 \frac{\Phi_\Xi}{v_\Xi}\right)
\end{equation}
obeys \(\mathsf U_\Phi^\dagger\mathsf U_\Phi=\mathbf1_3\) and
\(\det\mathsf U_\Phi=1\), and so belongs to \(\mathrm{SU}(3)_L\).
Every zero-cost vacuum is consequently gauge-equivalent to
\eqref{eq:331-alignment-vevs}.  The final term in
\eqref{eq:331-alignment-potential} contains a dimension-six effective
interaction and requires a cutoff or an auxiliary-field completion.  The
hierarchy \(v_\Xi\gg v_\eta,v_\rho\) and its radiative stability remain
additional input.

The \(e_3\) expectation value is invariant under the upper-block
\(\mathrm{SU}(2)_L\) and under
\(Y=-T_8/\sqrt3+X_{331}\), whereas the three aligned expectations preserve
precisely \(Q=T_3+Y\).  Thus, under the stated hierarchy, the alignment
realizes the breaking chain at the Lie-algebra level, with finite central
quotients suppressed in this display,
\begin{equation}\label{eq:331-breaking-chain}
 G_{331}\longrightarrow
 \mathrm{SU}(3)_c\times\mathrm{SU}(2)_L\times\mathrm{U}(1)_Y
 \longrightarrow
 \mathrm{SU}(3)_c\times\mathrm{U}(1)_{\mathrm{em}}.
\end{equation}
The three displayed \(\langle\Phi\rangle\) are representatives of the
selected orbit on the gauge-fixed realization used for this calculation.  The
gauge-invariant content of the breaking chain is the orbit stabilizer and the
mass spectrum of \((D_\mu\Phi)^\dagger D^\mu\Phi\); it is not an assertion of a
gauge-noninvariant local order parameter in a finite-volume unfixed measure.
At this order, write
\begin{equation}\label{eq:331-electroweak-scale}
 v_{\rm EW}^2:=v_\eta^2+v_\rho^2,
 \qquad
 M_W^2=\frac{g_{3L}^2v_{\rm EW}^2}{4}
 \quad\text{at tree level after the electroweak stage},
\end{equation}
with the coupling evaluated at the chosen common matching scale.

An ordinary--exotic separation can be imposed rather than assumed.  Give
\(\Phi_\Xi,\mathsf U_R,\mathsf D_R,\mathsf E_R\) intrinsic parity \(+1\),
and give
\(\Phi_\eta,\Phi_\rho,\mathsf Q^t_L,\mathsf Q^a_L,
\mathsf L_L,\mathsf T_R,\mathsf B_R\) intrinsic parity \(-1\).  The
product of this parity with
\(\diag(-1,-1,1)\in\mathrm{SU}(3)_L\) defines a residual parity
\(\Pi_{\mathrm{sp}}\) that preserves \eqref{eq:331-alignment-vevs}.  The
ordinary doublet components are \(\Pi_{\mathrm{sp}}\)-even and the exotic
third components are \(\Pi_{\mathrm{sp}}\)-odd.  In particular, the
parity-even ordinary Yukawa operators can be written as
\begin{equation}\label{eq:331-quark-yukawa}
\begin{aligned}
 -\mathcal L_{Y,\mathrm{ord}}={}&
 \overline{\mathsf Q}^{\,t}_{rL}\Phi_\eta
 (\mathbf Y_t^u)_{ri}\mathsf U_{iR}
 +\overline{\mathsf Q}^{\,t}_{rL}\Phi_\rho
 (\mathbf Y_t^d)_{ri}\mathsf D_{iR}\\
 &+\overline{\mathsf Q}^{\,a}_{\alpha L}\Phi_\rho^*
 (\mathbf Y_a^u)_{\alpha i}\mathsf U_{iR}
 +\overline{\mathsf Q}^{\,a}_{\alpha L}\Phi_\eta^*
 (\mathbf Y_a^d)_{\alpha i}\mathsf D_{iR}
 +\mathrm{h.c.},
\end{aligned}
\end{equation}
where repeated family indices are summed.  The exotic operators
\begin{equation}\label{eq:expanded_display_056}
\overline{\mathsf Q}^{\,t}_{rL}\Phi_\Xi
 (\mathbf Y_{\mathsf T})_{rs}\mathsf T_{sR}
 \quad\text{and}\quad
 \overline{\mathsf Q}^{\,a}_{\alpha L}\Phi_\Xi^*
 (\mathbf Y_{\mathsf B})_{\alpha\beta}\mathsf B_{\beta R}
\end{equation}
are also parity even, whereas ordinary--exotic mass mixing is forbidden.
Full rank of both \(\mathbf Y_{\mathsf T}\) and
\(\mathbf Y_{\mathsf B}\) is necessary and sufficient for every exotic
quark to have a nonzero tree-level mass.  On the \(k=1\) branch,
\(\mathbf Y_{\mathsf T}\ne0\) is equivalent to full rank.  The exotic
masses are uniformly of order \(v_\Xi\) only when the corresponding
singular values are bounded above and below by positive constants
independent of \(v_{\rm EW}/v_\Xi\) and of the flavor expansion parameter. A
quantum-consistent realization of \(\Pi_{\mathrm{sp}}\) and an acceptable
fate for its lightest odd state are still required; in particular, a stable
colored lightest state is not viable.

Introduce a \(G_{331}\)-singlet, \(\Pi_{\mathrm{sp}}\)-even flavor spurion
\(\varphi_{\mathrm{FN}}\sim(\mathbf1,\mathbf1)_0\) of flavor charge
\(-1\), and fix its phase convention by
\begin{equation}\label{eq:expanded_display_057}
\varepsilon_{\mathrm{FN}}
 :=\frac{\langle\varphi_{\mathrm{FN}}\rangle}{\Lambda_F},
 \qquad 0<\varepsilon_{\mathrm{FN}}\ll1.
\end{equation}
After choosing an ordering of the ordinary flavor rows in
\eqref{eq:331-quark-yukawa}, assign
\begin{equation}\label{eq:expanded_display_058}
F(\mathsf Q_{iL})=-q_i,\qquad
 F(\mathsf U_{jR})=u_j,\qquad
 F(\mathsf D_{jR})=d_j,
\end{equation}
and give the scalar triplets zero flavor charge.  The effective operators
then carry powers \(q_i+u_j\) and \(q_i+d_j\).  This is the
Froggatt--Nielsen mechanism \cite{Froggatt1979}.  For the illustrative
choice
\begin{equation}\label{eq:331-fn-charges}
 q=(3,2,0),\qquad u=(5,2,0),\qquad d=(4,3,3),
\end{equation}
the Yukawa matrices have the factorized form
\begin{equation}\label{eq:331-fn-yukawas}
 \mathbf Y_u=\mathbf D_q\mathbf C_u\mathbf D_u,\qquad
 \mathbf Y_d=\mathbf D_q\mathbf C_d\mathbf D_d,\qquad
 \mathbf D_f=\diag(
 \varepsilon_{\mathrm{FN}}^{f_1},
 \varepsilon_{\mathrm{FN}}^{f_2},
 \varepsilon_{\mathrm{FN}}^{f_3}).
\end{equation}
The row-dependent electroweak vacuum factors in
\eqref{eq:331-quark-yukawa} are included in
\(\mathbf C_u,\mathbf C_d\); the statements below require them to
introduce no additional powers of \(\varepsilon_{\mathrm{FN}}\).  Assume
that the relevant minors of \(\mathbf C_u,\mathbf C_d\) remain nonzero and
of order one as \(\varepsilon_{\mathrm{FN}}\to0\).

For a matrix \(\mathbf Y\) with descending singular values
\(\sigma_1(\mathbf Y)\geq\sigma_2(\mathbf Y)\geq\sigma_3(\mathbf Y)\),
the exterior powers satisfy
\begin{equation}\label{eq:expanded_display_059}
\bigl\lVert\textstyle\bigwedge^r\mathbf Y\bigr\rVert_{\mathrm{op}}
 =\prod_{j=1}^r\sigma_j(\mathbf Y).
\end{equation}
The generic-minor assumptions and \eqref{eq:331-fn-yukawas} give
\begin{equation}\label{eq:331-fn-exterior-powers}
\begin{aligned}
 \left(
 \bigl\lVert\mathbf Y_u\bigr\rVert_{\mathrm{op}},
 \bigl\lVert\textstyle\bigwedge^2\mathbf Y_u\bigr\rVert_{\mathrm{op}},
 \lvert\det\mathbf Y_u\rvert\right)
 &\asymp
 (1,\varepsilon_{\mathrm{FN}}^4,\varepsilon_{\mathrm{FN}}^{12}),\\
 \left(
 \bigl\lVert\mathbf Y_d\bigr\rVert_{\mathrm{op}},
 \bigl\lVert\textstyle\bigwedge^2\mathbf Y_d\bigr\rVert_{\mathrm{op}},
 \lvert\det\mathbf Y_d\rvert\right)
 &\asymp
 (\varepsilon_{\mathrm{FN}}^3,
  \varepsilon_{\mathrm{FN}}^8,
  \varepsilon_{\mathrm{FN}}^{15}).
\end{aligned}
\end{equation}
Dividing the second and third products in
\eqref{eq:331-fn-exterior-powers} by their preceding products yields
\begin{equation}\label{eq:331-fn-hierarchy}
 m_u:m_c:m_t\sim
 \varepsilon_{\mathrm{FN}}^8:\varepsilon_{\mathrm{FN}}^4:1,
 \qquad
 m_d:m_s:m_b\sim
 \varepsilon_{\mathrm{FN}}^7:
 \varepsilon_{\mathrm{FN}}^5:
 \varepsilon_{\mathrm{FN}}^3.
\end{equation}
Absent cancellations between the two left rotations, the same charge
differences give the scaling estimates
\begin{equation}\label{eq:331-ckm-power-laws}
 \lvert V_{us}\rvert\sim\varepsilon_{\mathrm{FN}},\qquad
 \lvert V_{cb}\rvert\sim\varepsilon_{\mathrm{FN}}^2,\qquad
 \lvert V_{ub}\rvert\sim\varepsilon_{\mathrm{FN}}^3.
\end{equation}
These are power laws, not numerical predictions: the coefficients, phases,
charges in \eqref{eq:331-fn-charges}, and
\(\varepsilon_{\mathrm{FN}}\) remain independent microscopic data.  A
gauged flavor symmetry also requires its own anomaly analysis, while a
global continuous version requires a mechanism for the associated
would-be Goldstone mode.  The spurion presentation is an effective
description and contains no messenger fields in the spectrum used in
Theorem~\ref{thm:331-three-families}.  If the asymptotic-freedom premise of
that theorem is imposed through a scale at which colored flavor messengers
are active, their Dynkin indices and thresholds must be included in
\eqref{eq:331-color-beta}; the family-count proof applies only on a range
with no additional active colored states.

\subsection{Neutral fermions, alignment-dependent FCNCs, and heavy masses}
\label{subsec:331-neutral-spectrum}

The neutral third component of \(\mathsf L_L\) is not automatically made
heavy by \(\langle\Phi_\Xi\rangle\).  To give a fully declared tree-level
candidate, introduce three \(\Pi_{\mathrm{sp}}\)-even gauge singlets
\(\mathsf N_R\sim(\mathbf1,\mathbf1)_0\) and three
\(\Pi_{\mathrm{sp}}\)-odd gauge singlets
\(\mathsf S_R\sim(\mathbf1,\mathbf1)_0\).  The corresponding neutral-sector
Lagrangian is
\begin{equation}\label{eq:331-neutral-operators}
 -\mathcal L_{Y,\nu}={}
 \overline{\mathsf L}\Phi_\eta\mathbf Y_\nu\mathsf N_R
 +\overline{\mathsf L}\Phi_\Xi\mathbf Y_S\mathsf S_R
 +\frac12\overline{\mathsf N_R^{\,c}}\,
 \mathbf M_{\mathsf N}\mathsf N_R+\mathrm{h.c.}
\end{equation}
Here \(\mathbf Y_S\) is a \(3\times3\) matrix.  To assert that every odd
neutral third component is heavy, assume constants \(0<c_S\leq C_S<\infty\)
independent of \(v_{\rm EW}/v_\Xi\) and of
\(\varepsilon_{\mathrm{FN}}\) such that
\begin{equation}\label{eq:331-odd-neutral-rank}
 c_S\leq\sigma_{\min}(\mathbf Y_S)
 \leq\sigma_{\max}(\mathbf Y_S)\leq C_S.
\end{equation}
For the matching action used here, the independently allowed odd-singlet
Majorana block \(\mathbf M_{\mathsf S}\) is set to zero and independent
dimension-five neutrino operators are excluded at the matching scale.
These are explicit action assumptions, not consequences of the gauge group
or parity.  On this \(\mathbf M_{\mathsf S}=0\) branch, the odd neutral
components and \(\mathsf S_R\) then form three Dirac fermions with mass
singular values
\begin{equation}\label{eq:331-odd-neutral-masses}
 \sigma_i(m_S)=\frac{v_\Xi}{\sqrt2}\sigma_i(\mathbf Y_S),
 \qquad m_S=\frac{v_\Xi}{\sqrt2}\mathbf Y_S,
 \qquad i=1,2,3,
\end{equation}
and are uniformly of order \(v_\Xi\).  Without
\eqref{eq:331-odd-neutral-rank}, the displayed gauge-invariant operator
alone establishes neither full rank nor a common heavy scale.
The charged-lepton operator and its mass matrix are
\begin{equation}\label{eq:331-charged-lepton-operator}
 -\mathcal L_Y^\ell
 =\overline{\mathsf L}\Phi_\rho\mathbf Y_e\mathsf E_R+\mathrm{h.c.},
 \qquad
 \mathbf M_e=\frac{v_\rho}{\sqrt2}\mathbf Y_e.
\end{equation}
If \(\mathbf M_{\mathsf S}\) is retained, the complete odd mass matrix must
be diagonalized; a parametrically large block can generate light odd states
despite full-rank \(\mathbf Y_S\).

For the even sector, assume
\(\mathbf M_{\mathsf N}=\mathbf M_{\mathsf N}^{T}\),
\(\det\mathbf M_{\mathsf N}\ne0\), and
\(\lVert m_{\nu D}\mathbf M_{\mathsf N}^{-1}\rVert\ll1\).  The leading
type-I seesaw expression is
\begin{equation}\label{eq:331-seesaw}
 m_\nu=-m_{\nu D}\mathbf M_{\mathsf N}^{-1}m_{\nu D}^{T},
 \qquad
 m_{\nu D}=\frac{v_\eta}{\sqrt2}\mathbf Y_\nu.
\end{equation}
Let \(\mathbf D_\ell\) and \(\mathbf D_n\) be invertible diagonal
flavor-power matrices.  In particular,
\(\mathbf D_\ell^T=\mathbf D_\ell\) and
\(\mathbf D_n^T=\mathbf D_n\).  If
\begin{equation}\label{eq:331-seesaw-flavor-factorization}
\begin{gathered}
 \mathbf Y_\nu=\mathbf D_\ell\mathbf C_D\mathbf D_n, \quad \mathbf M_{\mathsf N}
 =M_0\mathbf D_n\mathbf C_{\mathsf N}\mathbf D_n, \\
 \mathbf C_{\mathsf N}
 =\mathbf C_{\mathsf N}^{T},
 \qquad
 \det\mathbf C_{\mathsf N}\ne0,
 \qquad
 M_0>0,
\end{gathered}
\end{equation}
then \(\mathbf M_{\mathsf N}\) is symmetric and invertible, and the
inverse is
\begin{equation}\label{eq:331-seesaw-inverse}
 \mathbf M_{\mathsf N}^{-1}
 =\frac1{M_0}\mathbf D_n^{-1}
 \mathbf C_{\mathsf N}^{-1}\mathbf D_n^{-1}.
\end{equation}
Using the transpose of the first line in
\eqref{eq:331-seesaw-flavor-factorization} in \eqref{eq:331-seesaw},
the adjacent \(\mathbf D_n\) and \(\mathbf D_n^{-1}\) factors cancel,
and therefore
\begin{equation}\label{eq:331-seesaw-fn}
 m_\nu=-\frac{v_\eta^2}{2M_0}
 \mathbf D_\ell\mathbf C_D\mathbf C_{\mathsf N}^{-1}
 \mathbf C_D^T\mathbf D_\ell.
\end{equation}
Equal lepton-doublet charges can allow large mixing, but do not determine
its angles.

The remaining numerical freedom can be proved without a fit.  For any
positive diagonal masses and any unitary \(V_{\mathrm{CKM}}\), choose
\begin{equation}\label{eq:331-ckm-freedom}
 \mathbf M_u=\mathbf D_u^{\mathrm{mass}},
 \qquad
 \mathbf M_d=V_{\mathrm{CKM}}\mathbf D_d^{\mathrm{mass}}.
\end{equation}
The left diagonalizations give the prescribed \(V_{\mathrm{CKM}}\).
Similarly, for any positive diagonal \(\mathbf D_\nu\), any unitary
\(U_{\mathrm{PMNS}}\), and
\(\mathbf M_{\mathsf N}=M\mathbf1_3\) with \(M\) sufficiently large for
the seesaw expansion, the choice
\begin{equation}\label{eq:331-pmns-freedom}
 m_{\nu D}=i\sqrt M\,U_{\mathrm{PMNS}}^*\sqrt{\mathbf D_\nu}
\end{equation}
 gives, at the leading seesaw order stated in \eqref{eq:331-seesaw},
 \(m_\nu=U_{\mathrm{PMNS}}^*\mathbf D_\nu
U_{\mathrm{PMNS}}^\dagger\) through \eqref{eq:331-seesaw}.  With diagonal
charged-lepton masses,
\(U_{\mathrm{PMNS}}^Tm_\nu U_{\mathrm{PMNS}}=\mathbf D_\nu\), so
\(U_{\mathrm{PMNS}}\) is the Takagi matrix.  Gauge invariance and the
displayed flavor power counting therefore do not fix numerical CKM or PMNS
data without a further selection principle.

Anomaly cancellation distinguishes one quark representation, but it does
not identify that representation with a measured generation before the
Yukawa matrices are diagonalized.  Let
\(\mathsf P_{\mathrm{fam}}=\mathbf e_{\mathrm{fam}}
\mathbf e_{\mathrm{fam}}^\dagger\) project onto the special gauge triplet.
In a quark mass basis, a nonuniversal neutral interaction has the form
\begin{equation}\label{eq:331-fcnc-alignment}
 \mathbf G_q=c_{\mathrm o}\mathbf1+\Delta c\,
 \mathbf U_{qL}^\dagger\mathsf P_{\mathrm{fam}}\mathbf U_{qL},
 \qquad
 (\mathbf G_q)_{ij}
 =\Delta c\,(\mathbf U_{qL})_{\mathrm{fam},i}^*
 (\mathbf U_{qL})_{\mathrm{fam},j}
 \quad(i\ne j).
\end{equation}
The CKM matrix alone is insufficient to determine these couplings.  Indeed,
for every unitary \(W\), the pair
\(\mathbf U_{uL}=W\), \(\mathbf U_{dL}=WV_{\mathrm{CKM}}\) has the same
\(\mathbf U_{uL}^\dagger\mathbf U_{dL}=V_{\mathrm{CKM}}\), but in general
produces different projectors in \eqref{eq:331-fcnc-alignment}.  Neutral
meson mixing consequently probes flavor alignment and the heavy neutral
boson scale jointly.

For canonically normalized gauge fields,
\begin{equation}\label{eq:expanded_display_061}
D_\mu=\partial_\mu-ig_{3L}T_aA_\mu^a-ig_X X_{331}B_\mu,
\end{equation}
the leading \(v_\Xi\)-scale masses follow directly from
\(\lvert D_\mu\langle\Phi_\Xi\rangle\rvert^2\).  The off-diagonal vectors
have
\begin{equation}\label{eq:331-offdiagonal-mass}
 M_{\mathrm{off}}^2=\frac{g_{3L}^2v_\Xi^2}{4}.
\end{equation}
Since the neutral third component has
\(T_8=-1/\sqrt3\) and \(X_{331}=-1/3\), the neutral mass matrix is
\begin{equation}\label{eq:331-neutral-mass-matrix}
 \mathbf M_{0,331}^2=v_\Xi^2
 \begin{pmatrix}
  g_{3L}^2/3&g_{3L}g_X/(3\sqrt3)\\
  g_{3L}g_X/(3\sqrt3)&g_X^2/9
 \end{pmatrix}.
\end{equation}
Its determinant is zero, and its nonzero eigenvalue gives
\begin{equation}\label{eq:331-heavy-mass-ratio}
M_{Z'_{331}}^2=v_\Xi^2
 \left(\frac{g_{3L}^2}{3}+\frac{g_X^2}{9}\right), \quad \frac{M_{Z'_{331}}^2}{M_{\mathrm{off}}^2}
 =\frac43+\frac{4g_X^2}{9g_{3L}^2},
 \qquad
 \frac1{g_Y^2}
 =\frac1{3g_{3L}^2}+\frac1{g_X^2}.
\end{equation}
The final identity matches the canonically normalized massless combination
to \(Y=-T_8/\sqrt3+X_{331}\), so the unbroken charge convention agrees with
\(Q=T_3+Y\) used for the Standard-Model phase.  It requires all couplings
to be evaluated at a common matching scale.  Positivity of the abelian
kinetic normalization requires
\begin{equation}\label{eq:331-abelian-positivity}
 \frac1{g_X^2}=\frac1{g_Y^2}-\frac1{3g_{3L}^2}>0,
 \qquad
 \sin^2\theta_W<\frac34,
 \qquad
 \tan\theta_W=\frac{g_Y}{g_{3L}}.
\end{equation}
This is a consistency condition of the declared \(331\) embedding, not a
prediction of \(v_\Xi\).  Electroweak corrections are relatively
\(O(v_{\rm EW}^2/v_\Xi^2)\), and loop and threshold corrections require a
separate calculation.  Exotic-quark masses are the singular
values of \(v_\Xi\mathbf Y_{\mathsf T,\mathsf B}/\sqrt2\).  For the isolated
radial potential
\(\lambda_\Xi(\Phi_\Xi^\dagger\Phi_\Xi-v_\Xi^2/2)^2\), one obtains
\(m_{h_\Xi}^2=2\lambda_\Xi v_\Xi^2\); the complete multi-scalar theory
instead requires the full canonically normalized Hessian.

\subsection{What remains to be selected}
\label{subsec:331-open-conditions}

At fixed dimensionless couplings, the replacement
\(v_\Xi\mapsto a v_\Xi\) rescales all leading heavy masses by \(a\).  The
common master action does not eliminate this scaling freedom.  The physical
masses to be compared with experiment are propagator poles after
continuation and matching; stochastic relaxation eigenvalues are not
automatically those poles.  A predictive completion must therefore supply
a global-group-compatible chiral parent, a selected flavor map and vacuum
scale, threshold matching, and a target-independent comparison proving
uniqueness of the candidate class.  Before those further constructions,
the anomaly identities, vacuum orbit, flavor power laws,
flavor-changing-neutral-current structure, and leading mass ratio above
are conditional consequences of the explicitly stated data.  This
intermediate-scale \(331\) block can obey the existing conditional
Yang--Mills projection once its kinetic and continuation hypotheses are
verified; it does not add a separate derivation of the Einstein equation,
whose status remains that of the Cartan branch analyzed earlier.

\section{Well-posedness, conditional recovery, and parameter matching}\label{sec:ten-rigor}

\subsection{Conditional emergence theorem}\label{sec:conditional}

The following theorem states precisely what the framework can establish once a concrete master algebra and measure have been supplied.  Because
the hypotheses explicitly include the residual group and the effective-sign
and stability conditions, the result is a conditional implication; it is not
an existence proof for a master algebra or an independent derivation of the
observed group.

\begin{theorem}[Conditional effective-sector implication]
Assume the following hypotheses.
\begin{enumerate}[label=(H\arabic*),ref=H\arabic*]
\item\label{hyp:H1} The master configuration space is well-defined and the master action \(\Scal_{\mathrm M}\) is bounded below on the admissible class.
\item\label{hyp:H2} A specified realization of the stochastic law
\eqref{eq:master_sde} admits a global weak solution, and its invariant
probability measure is unique in the selected phase. If this probability is
identified with a Gibbs law for state-dependent mobility or a nonconstant
reference density, the realization uses the complete reversible drift
\eqref{eq:reversible_drift}, or its intrinsic counterpart
\eqref{eq:intrinsic_reversible_generator}, rather than the uncorrected
gradient drift alone.
\item\label{hyp:H3} The group-selection problem \eqref{eq:argmin_selection} has a unique admissible minimizer \(\Gamma_*\), whose residual internal symmetry is \(SU(3)_c\times SU(2)_L\times U(1)_Y\).
\item\label{hyp:H4} The selected matter representation is anomaly-free and contains the required low-energy chiral representations.  If the claim includes propagating Dirac fermions, the microscopic or regularized action must additionally specify a non-degenerate first-order Dirac kinetic operator on those representations; this is an extra hypothesis and does not follow from the quadratic norm alone.
\item\label{hyp:H5} The fluctuation operator about the selected phase is of Laplace type after gauge fixing, and the heat-kernel expansion is valid in the relevant low-energy regime.
\item\label{hyp:H6} The Lorentzian continuation exists and satisfies the required positivity, causality, and unitarity conditions.
\item\label{hyp:H7} After gauge fixing or passage to the quotient by gauge orbits, the selected phase admits a reductive decomposition with a non-degenerate physical potential Hessian on the broken directions. Its positive kinetic pencil defines the tree-level curvature-mass scales. A positive mobility-weighted relaxation spectrum, when available, is a separate stochastic property and is not identified with a physical pole mass. The residual gauge symmetry protects the unbroken directions from an explicit mass term at that order. In addition, the quadratic form induced by \(\lvert D\Phi_H\rvert^2\) on the broken gauge generators has full rank on \(\Lie_{\mathrm{broken}}\) after the vacuum is inserted; this is the condition that actually gives masses to all claimed broken vector modes.
\item\label{hyp:H8} The scalar/order-parameter representation contains the required electroweak
doublet with its stated hypercharge, and its renormalized potential is bounded
below and has a stable, non-degenerate vacuum implementing
\(SU(2)_L\times U(1)_Y\to U(1)_{\mathrm{em}}\).  The regularization and
matching prescription gives nonzero, finite coefficients for the
scalar-curvature, gauge-curvature, scalar, and matter terms at the claimed
effective order; moreover \(G_{\mathrm{eff}}>0\), the gauge kinetic matrix is
positive on the Euclidean slice, and the scalar kinetic and potential terms
have the signs required for stability.  If a propagating fermionic matter
action is claimed, the regularized matter block is additionally assumed to
contain a non-degenerate first-order Dirac operator compatible with the
selected representation.  Without this extra hypothesis the conclusion
about matter is only the selected representation content, not a derived
Dirac kinetic term.
\end{enumerate}
Then the low-energy effective action contains, to the corresponding order in
the heat-kernel expansion, an Einstein term with positive Newton coefficient,
Yang--Mills fields of the residual gauge group with positive kinetic form, and
a stable Higgs-type symmetry-breaking sector.  It also contains the matter
terms associated with those selected representations for which a kinetic
operator has been explicitly included.  Electromagnetism appears as the
unbroken \(U(1)_{\mathrm{em}}\) subgroup after electroweak symmetry breaking.
The theorem does not by itself derive a first-order Dirac kinetic term; that
conclusion is conditional on the additional Dirac clause in (\ref{hyp:H8}).
\end{theorem}

\begin{proof}
By (\ref{hyp:H3}), the selected residual group is the stated product. By
(\ref{hyp:H7}), the reductive decomposition and the full-rank broken-vector
quadratic form give mass terms to the claimed broken vector modes, while
residual gauge symmetry forbids an explicit local mass term for the unbroken
connections at that order. The latter statement is not a claim that every
residual sector has a massless physical excitation: a confining sector may
have a physical mass gap without such a local mass term. By
(\ref{hyp:H4}), the selected representations are consistent with the residual gauge
symmetry. A Dirac kinetic term is available only when the additional
first-order hypothesis in (\ref{hyp:H8}) is satisfied. By (\ref{hyp:H5}) and (\ref{hyp:H8}), the one-loop
determinant has a valid heat-kernel expansion and its renormalized
coefficients include the scalar-curvature, gauge-curvature, scalar, and any
explicitly specified matter structures displayed in \eqref{eq:eff_action}. By
(\ref{hyp:H6}), the Euclidean effective action can be continued to a Lorentzian
effective theory without violating the stated physical consistency
requirements. The final electromagnetic subgroup follows from the residual
stabilizer of the electroweak order parameter. The theorem still does not
determine numerical coupling values without an explicit matching calculation.
\end{proof}

If the selected propagating matter has a non-negligible spin current, the
connection component of Theorem~\ref{thm:conditional_sector_recovery} lies on
its Einstein--Cartan branch.  The torsionless Einstein reduction additionally
requires the spin-current suppression stated there.  When algebraic torsion
can be integrated out with an invertible local field equation, the effective
action instead acquires the corresponding local spin-current interactions;
the Dirac-operator hypothesis alone does not remove them.

The hypotheses identify the mathematical conditions that must be verified in
a concrete realization. In particular, (\ref{hyp:H3}) and (\ref{hyp:H8}) are
not proved by the abstract master-action definitions: they supply the
group-selection and renormalized matching information needed to turn the
implication into a physical derivation. The theorem therefore records the
logical dependence of the effective-sector statement without claiming that
the Standard Model group or its numerical couplings have already been
selected.  All of these hypotheses are mathematical premises of the
implication, but those selecting the residual group, vacuum, kinetic signs,
scale separation, and Lorentzian continuation specify the physical effective
branch rather than merely technical regularity.

\subsection{A non-circular definition of prediction}\label{sec:prediction}

A parameter is predicted by the framework only if it is not inserted into the microscopic model as an independent free datum and is uniquely determined by the selection, normalization, and matching procedures. Let \(\lambda\) denote a low-energy parameter. We call \(\lambda\) a structural prediction if
\begin{equation}\label{eq:normalized-I-49}
 \lambda=\Lambda(\Gamma_*)
\end{equation}
for a uniquely selected microscopic object \(\Gamma_*\), where \(\Lambda\) is fixed by the theory and not by fitting the measured value of \(\lambda\).

In particular, the following hierarchy should be distinguished:
\begin{enumerate}
\item \emph{Structural consequence}: follows algebraically from the master definitions.
\item \emph{Conditional consequence}: follows once explicitly stated hypotheses are assumed.
\item \emph{Matching result}: follows after fixing renormalization and normalization conditions.
\item \emph{Empirical input}: supplied by experiment and not predicted.
\end{enumerate}
This distinction specifies which observables can be compared with data
after matching without using those same observations as inputs.

\subsection{Renormalized parameter matching and identifiability}
\label{sec:parameter_matching}

The preceding definition of prediction becomes operational only after the
microscopic data have been mapped to renormalized observables.  We make this
map explicit in order to keep three logically different operations separate:
the evaluation of the selected microscopic action, the integration of modes
between two scales, and the choice of quantities that are calibrated from
experiment.  Let \(\mathcal Q_\Gamma\subset\mathbb R^d\) be a local coordinate
space for the finite collection of microscopic parameters that remains after
the algebraic constraints, gauge quotient, and vacuum equations for a
candidate \(\Gamma\) have been imposed.  Typical coordinates, when they are
independent in a particular realization, include \(w_*\), \(g_{\mathrm c}\),
\(\ell\), entries of the invariant pairing \(\kappa\), and heavy masses and
coupling vectors.  The notation \(\mathcal Q_\Gamma\) does not assume that
these quantities are free: a successful selection problem may reduce it to a
single point.

Fix a matching scale \(\mu_{\rm match}\), a renormalization prescription
\(\mathcal R\), and reference units for dimensionful observables.  The
renormalized matching map is
\begin{equation}
\label{eq:matching_map}
 \mathcal M_{\mu,\mathcal R}(\Gamma,\mathbf q)
 =\mathbf O(\mu)
 :=\begin{pmatrix}
 G_{\rm eff}^{-1}(\mu)\\
 g_1^{-2}(\mu)\\
 g_2^{-2}(\mu)\\
 g_3^{-2}(\mu)\\
 \lambda_H(\mu)\\
 m_H^2(\mu)\\
 \vdots
 \end{pmatrix},
 \qquad \mathbf q\in\mathcal Q_\Gamma .
\end{equation}
Here the target space is the finite product of the corresponding observable
spaces, with dimensions and units fixed by the chosen reference convention.
The ellipsis denotes only observables for which the selected realization
supplies a renormalized operator and a finite matching prescription; it does
not silently add an independently postulated sector.  The map is defined only
after the regulator, field normalization, subtraction scheme, and residual
operator basis have been specified.  A change of scheme changes the
coordinates of \(\mathbf O\) and the finite terms below, but not a
scheme-consistent observable relation.

For the joint candidate, the tree-level component of \(\mathcal M\) is the
previously derived relation
\begin{equation}
\label{eq:matching_tree_component}
 g_a^{-2}(\mu_{\rm match})
   =w_*\kappa_a, \qquad G_{\rm eff}^{-1}(\mu_{\rm match})
   =\frac{8\pi w_*}{g_{\mathrm c}^{\,2}\ell^2},
 \qquad
 \Lambda_E=\frac{3}{\ell^2}.
\end{equation}
The first two identities are the components of
\eqref{eq:joint_tree_matching}; the last one fixes the curvature convention
used in the Cartan witness.  They are relations among selected microscopic
coordinates, not numerical values, until the selection problem fixes those
coordinates.

To state the perturbative part without assigning uncomputed constants,
introduce a dimensionless loop-counting parameter
\(\epsilon_{\mathrm{loop}}\), set to one after the perturbative order has
been identified. This parameter is distinct from the fixed fluctuation
scale \(\theta\). Choose the convention
\begin{equation}\label{eq:matching_beta_convention}
 \beta_a(g_a):=\mu\,\frac{\dd g_a}{\dd\mu}
 =-\epsilon_{\mathrm{loop}}\frac{b_a g_a^3}{16\pi^2}
   +O(\epsilon_{\mathrm{loop}}^2 g_a^5).
\end{equation}
The chain rule gives
\(\dd(g_a^{-2})/\dd\log\mu=-2g_a^{-3}\beta_a(g_a)\).
Integrating between \(\mu_{\rm match}\) and \(\mu\), and adding
the finite threshold and subtraction contributions, gives
\begin{equation}
\label{eq:matching_loop_threshold}
 \begin{gathered}
 g_a^{-2}(\mu)
  =w_*\kappa_a
    +\epsilon_{\mathrm{loop}}\frac{b_a}{8\pi^2}
       \log\!\left(\frac{\mu}{\mu_{\rm match}}\right) \\
 \quad+\Delta_a^{\rm th}(\mu_{\rm match};\Gamma,\mathbf q,\mathcal R)
    +\Delta_a^{\rm fin}(\mu_{\rm match};\Gamma,\mathbf q,\mathcal R) \\
 \quad+O(\epsilon_{\mathrm{loop}}^2)
    +O\!\left(\frac{E^2}{M_H^2}\right), \quad G_{\rm eff}^{-1}(\mu)
  =\frac{8\pi w_*}{g_{\mathrm c}^{\,2}\ell^2}
    +\Delta_G^{\rm loop}(\mu,\mu_{\rm match};\Gamma,\mathbf q,\mathcal R) \\
 \quad+\Delta_G^{\rm th}(\mu_{\rm match};\Gamma,\mathbf q,\mathcal R)
    +M_{\rm ref}^{\,2}O(\epsilon_{\mathrm{loop}}^2).
\end{gathered}
\end{equation}
Here \(M_{\rm ref}>0\) is a fixed matching mass, introduced to state
the dimension-two gravitational remainder in dimensionless units.
The \(\Delta\)-terms include their declared loop orders and any retained
tree-level threshold. The order symbols concern a specified perturbative
truncation on a fixed range of scales; they are not nonperturbative error
bounds unless such bounds are proved separately.
The coefficient \(b_a\) is determined by the selected light spectrum and
representations.  The scale \(E\) is the largest external momentum in the
effective calculation and \(M_H\) is the smallest integrated-out mass in
the retained expansion.  The displayed remainder is therefore a controlled
statement only when \(E/M_H\) is small and the loop expansion is valid.  A
different beta-function convention changes the sign assigned to \(b_a\) and
the logarithm together, leaving the integrated equation unchanged.  No
numerical value of \(b_a\), a threshold, or a coupling is asserted here.

The heavy-mode calculation in Section~\ref{sec:heavy_matching} supplies an
explicit component of the threshold term.  For one scalar and the operator
basis used there,
\begin{equation}
\label{eq:matching_threshold_component}
 \Delta C_{ij}^{(\phi)}
   =\frac{c_i c_j}{m_\phi^2m_*^2},
 \qquad
 C_{\rm eff}=C_{\rm direct}+\Delta C^{(\phi)}+C_{\rm loop},
\end{equation}
where the second identity is understood in one fixed nonredundant basis and
renormalization scheme.  Equation~\eqref{eq:matching_threshold_component}
is the rank-one contribution of the specified exchange; it does not replace
the determinant, direct terms, other heavy fields, or finite counterterms.
Those terms are part of \(\Delta^{\rm th}\) or \(\Delta^{\rm fin}\) in the
full map and must be calculated before a physical coefficient is compared
with data.

We next state the local inverse-problem criterion used to decide whether a
matching calculation actually determines the microscopic coordinates.  Let
\(N\) be the number of selected observable components and write
\(\mathcal M_* (\mathbf q):=
\mathcal M_{\mu,\mathcal R}(\Gamma_*,\mathbf q)\).  In local coordinates,
the matching Jacobian is
\begin{equation}
\label{eq:matching_jacobian}
 J_{A\alpha}(\mathbf q_*)
 :=\left.
 \frac{\partial\mathcal M_{*,A}}{\partial q^\alpha}
 \right|_{\mathbf q=\mathbf q_*},
 \qquad
 1\leq A\leq N,\quad 1\leq\alpha\leq d.
\end{equation}

\begin{theorem}[Conditional matching and local identifiability]
\label{thm:conditional_matching_identifiability}
Assume the following.
\begin{enumerate}[label=(M\arabic*),ref=M\arabic*]
\item\label{hyp:M1} The selection functional has a unique minimizer \(\Gamma_*\) modulo
      package equivalence, and the selected vacuum determines a point
      \(\mathbf q_*\in\mathcal Q_{\Gamma_*}\) independently of the measured
      values of the observables under consideration.
\item\label{hyp:M2} The regulator, residual operator basis, and renormalization prescription
      \(\mathcal R\) are fixed, and the perturbative and heavy-mode expansions
      in \eqref{eq:matching_loop_threshold} have a specified error bound.
\item\label{hyp:M3} The point \(\mathbf q_*\) lies in the interior of a
      \(d\)-dimensional smooth coordinate chart of the physical quotient.
      In this chart, the map
      \(\mathcal M_*:\mathcal Q_{\Gamma_*}\to\mathbb R^N\) is \(C^1\),
      after dimensionful coordinates have been expressed in the fixed
      reference units.
\end{enumerate}
Then the following statements hold.
\begin{enumerate}[label=(\roman*)]
\item The tree-level, loop, and threshold expressions define one matching
      map, with the tree component given by \eqref{eq:matching_tree_component}
      and the corrections separated as in \eqref{eq:matching_loop_threshold}.
\item If \(N=d\) and \(\det J(\mathbf q_*)\ne0\), there are neighborhoods
      \(U\) of \(\mathbf q_*\) and \(V\) of
      \(\mathcal M_*(\mathbf q_*)\) for which
      \(\mathcal M_*:U\to V\) has a unique \(C^1\) inverse.  Thus the
      selected matching data determine the microscopic coordinates locally,
      modulo the package equivalence already removed in defining
      \(\mathcal Q_{\Gamma_*}\).
\item If \(N\ge d\) and \(\operatorname{rank}J(\mathbf q_*)=d\), a set of
      \(d\) observable components has a nonsingular Jacobian minor.  Those
      components locally identify \(\mathbf q_*\); the remaining components
      are consistency relations and can be tested without refitting the
      identified coordinates.
\item If \(\operatorname{rank}J(\mathbf q_*)<d\), there is a nonzero tangent
      direction \(h\in\ker J(\mathbf q_*)\) with
      \begin{equation}\label{eq:expanded_display_011}
\mathcal M_*(\mathbf q_*+\varepsilon h)
       =\mathcal M_*(\mathbf q_*)+o(\varepsilon).
\end{equation}
      The linearized matching problem is then non-identifiable.  Higher-order
      terms can remove this degeneracy only after an additional nonlinear
      calculation; rank deficiency alone cannot be reported as a unique
      parameter determination.
\end{enumerate}
\end{theorem}

\begin{proof}
The three terms in the first assertion have distinct origins. Evaluating the selected invariant pairing on the low-energy operators gives the tree term. Integrating the beta function between the displayed scales gives the renormalization-group term. The threshold term is the finite contribution of the modes removed at \(\mu_{\rm match}\).  The separation is meaningful once
the scheme and operator basis in (\ref{hyp:M2}) have been fixed.  The one-loop formula
follows directly from
\(
  \mu\,\dd(g_a^{-2})/\dd\mu
  =\epsilon_{\mathrm{loop}}b_a/(8\pi^2)
     +O(\epsilon_{\mathrm{loop}}^2g_a^2)
\), which is the derivative of the beta-function convention stated above.
The heavy-scalar part is the Gaussian elimination identity already proved in
Theorem~\ref{thm:single_mode_matching}; its contribution is therefore exactly
the first term in \eqref{eq:matching_threshold_component}.

For (ii), the hypotheses make \(\mathcal M_*\) a \(C^1\) map between two
finite-dimensional spaces of equal dimension.  The inverse-function theorem
applied at \(\mathbf q_*\) gives neighborhoods \(U,V\) and a unique \(C^1\)
inverse because \(\det J(\mathbf q_*)\ne0\).  Package-equivalent directions
have already been quotiented out, so this is the claimed physical local
identifiability.

For (iii), full column rank provides a set of \(d\) rows whose \(d\times d\)
minor is invertible.  Apply the inverse-function theorem to the submap made
of those rows.  Its local inverse determines all coordinates in
\(\mathbf q_*\); composing the remaining rows with that inverse gives
well-defined local consistency relations.  These relations are not used to
choose a second set of fitted coordinates.

For (iv), choose a nonzero \(h\) in the kernel of \(J(\mathbf q_*)\).  The
first-order Taylor formula for the \(C^1\) map gives
\(
 \mathcal M_*(\mathbf q_*+\varepsilon h)
 =\mathcal M_*(\mathbf q_*)
  +\varepsilon J(\mathbf q_*)h+o(\varepsilon)
 =\mathcal M_*(\mathbf q_*)+o(\varepsilon)
\), proving the stated linearized non-identifiability.  No assertion about
an exact nonlinear family is made without further hypotheses.
\end{proof}

The theorem also fixes the status of a numerical statement.  If (\ref{hyp:M1}) fixes
\(\mathbf q_*\) without using the measured values of \(\mathbf O\), every
component of \(\mathcal M_*(\mathbf q_*)\) is a prediction in principle,
subject to the stated truncation error.  If instead \(r\) coordinates are
calibrated from \(r\) observables, the calibrated coordinates are empirical
inputs; only independent relations among the remaining observables are
predictions.  More invariantly, a relation \(\mathcal R_0\) is parameter-free
on the selected class when
\begin{equation}
\label{eq:parameter_free_relation}
 \mathcal R_0\!\left(
  \mathcal M_{\mu,\mathcal R}(\Gamma_*,\mathbf q)
 \right)=0
 \quad\text{for every admissible }\mathbf q\text{ retained by selection}.
\end{equation}
Thus a successful fit, by itself, is a reconstruction.  A prediction requires
either a uniquely selected \(\mathbf q_*\) or a relation such as
\eqref{eq:parameter_free_relation} that survives all still-allowed
microscopic coordinates and the calculated loop and threshold corrections.

\subsection{Gauge invariance and stochastic covariance}\label{sec:gaugecov}

Let \(g\) denote a smooth deterministic gauge transformation, possibly depending on time. For the Cartan bundle specified above, \(g\) is at least an \(H\)-valued transformation; a transformation by the full \(\widetilde G\) requires an additional extension of the bundle and is not assumed automatically. The master connection transforms as
\begin{equation}\label{eq:normalized-I-50}
 \mathbb A\mapsto g\mathbb A g^{-1}+g\dd g^{-1},
\end{equation}
and the curvature transforms covariantly,
\begin{equation}\label{eq:normalized-I-51}
 \mathbb F\mapsto g\mathbb Fg^{-1}.
\end{equation}
If the invariant pairing satisfies \eqref{eq:invariant_pairing} and the
extension data satisfy \eqref{eq:extended_pairing_invariance}, then
\begin{equation}\label{eq:normalized-I-52}
 \left\langle \mathbb F,\mathbb F\right\rangle_{\Lie}
\end{equation}
is gauge invariant. The matter and information terms are gauge invariant provided their representations and covariant derivatives are chosen consistently.

The stochastic mobility must transform as a tensor on configuration space. If
\(R_g\) denotes the tangent action of a gauge transformation, assume that
the chosen field-space metric is \(R_g\)-isometric and let \(R_g^*\) denote
the corresponding dual action on cotangent vectors. Covariance then requires
\begin{equation}\label{eq:mobility_cov}
 \mathbb M(g\cdot\mathbb X)
 =R_g\mathbb M(\mathbb X)R_g^*.
\end{equation}
Here the right-hand side uses the cotangent action on the dual slot; in the
metric-identified tangent notation this is equivalently
\begin{equation}\label{eq:tangent_mobility_cov}
 \Mob(g\cdot\mathbb X)=R_g\Mob(\mathbb X)R_g^{-1},
 \qquad
 \boldsymbol{\sigma}(g\cdot\mathbb X)\boldsymbol{\sigma}(g\cdot\mathbb X)^*
 =R_g\bigl(\boldsymbol{\sigma}\boldsymbol{\sigma}^*\bigr)(\mathbb X)R_g^{-1}.
\end{equation}
This is a covariance condition on the second-order symbol. For a smooth
deterministic coordinate transformation \(y=\Upsilon(t,x)\), It\^o's formula
also gives the transformed drift
\begin{equation}\label{eq:root_ito_coordinate_drift}
 \widetilde b^a
 =\partial_t\Upsilon^a+\partial_i\Upsilon^a\,b^i
       +\frac12a^{ij}\partial_i\partial_j\Upsilon^a .
\end{equation}
The time-derivative term is present even for an affine time-dependent
transformation; the quadratic-variation term is present for a nonlinear
transformation even when it is time independent. A stochastic gauge
transformation requires additional It\^o--Wentzell and cross-variation
terms and is not covered by this deterministic change of coordinates.
Stratonovich notation
absorbs the latter into the ordinary chain rule, but retains the former. A mathematically complete construction must either work on the quotient configuration space or introduce a gauge-fixing and BRST/BV treatment. The covariance condition alone does not complete the global quotient construction.

\subsection{Well-posedness requirements}\label{sec:wellposed}

An infinite-dimensional stochastic equation requires an analytic
configuration space in addition to its geometric notation. In particular,
a realization of \eqref{eq:master_sde} must specify the operator domains,
the boundary conditions, the treatment of gauge orbits, the covariance of
the noise, and the sense in which the stochastic integral is defined.
A quotient by gauge orbits need not be a Hilbert space. The Hilbert-space
statements below apply to a specified Hilbert realization of a gauge slice,
or to quotient coordinates for which that structure has actually been
established.

On a finite-dimensional slice, write \(M_N\) for the tangent mobility and
\(S_N\) for the projected action. In Euclidean coordinates with Lebesgue
reference volume, the reversible It\^o approximation is
\begin{equation}\label{eq:probrev_reversible_projection}
 \dd X_t^N
 =\bigl[-M_N\nabla S_N+\theta\operatorname{div}M_N\bigr](X_t^N)\,\dd t
   +\sqrt{2\theta M_N(X_t^N)}\,\dd W_t^N .
\end{equation}
Here \((\operatorname{div}M_N)^i=\sum_j\partial_j M_N^{ij}\).
For constant mobility the divergence vanishes. With a positive reference
density \(r_N\), it is replaced by
\(r_N^{-1}\operatorname{div}(r_NM_N)\). Thus a projection of the formal
gradient and a projection of the noise do not, by themselves, specify a
reversible approximation for a variable mobility or a nonconstant
reference density.

A useful first estimate is
\begin{equation}\label{eq:lyapunov}
 \sup_N\E\left[
 \sup_{t\le T}\mathcal V(X_t^N)
 +\int_0^T\mathcal D(X_t^N)\,\dd t\right]<\infty .
\end{equation}
Its consequences depend on what the functionals control. A bound on the
Hilbert norm alone does not give compactness in an infinite-dimensional
Hilbert space. Spatial compactness, control of time increments, and
identification of the limiting martingales are distinct requirements.
The general stochastic-evolution and invariant-measure framework is
developed in \cite{DaPratoZabczyk1992,DaPratoZabczyk1996}; the
martingale-problem and measure-theoretic background is given in
\cite{StroockVaradhan1979,Bogachev2007}.

\subsection{A complete finite-regulator equilibrium construction}
\label{subsec:completion_finite_regulator}

The scalar confinement estimate can be extended to all variables of a
specified bosonic regulator. This supplies an existence and uniqueness
result in which the coefficients and the reference measure are fixed.
It also separates the finite-regulator problem from the continuum
geometry problem. In this construction the lattice geometry is fixed;
the coframe is not an additional integration variable.

Let $\mathcal V$ be a finite set of $n$ vertices, let $\mathcal E$ be a
finite set of oriented links, and choose finitely many oriented closed
plaquette paths $\mathcal P$. Set
\begin{equation}\label{eq:completion_lattice_space}
 \begin{aligned}
 K&=SO(5)\times SU(3)\times SU(2)\times U(1),\\
 \mathcal X_{\mathrm{lat}}&=K^{\mathcal E}\times\R^{\mathcal V},
 \qquad \nu_{\mathrm{lat}}=\dd U\,\dd s.
 \end{aligned}
\end{equation}
Here $\dd U$ is product Haar probability and $\dd s$ is ordinary
Lebesgue measure in the declared dimensionless scalar coordinates.
For each plaquette $p$, let $U_p$ be the ordered link product, using an
inverse when its orientation opposes that of a link. Choose a base
vertex $v(p)$, fixed positive coefficients $\beta_a$, and unitary
representations $R_a$ of dimensions $d_a$ for the four factors. Define
\begin{equation}\label{eq:completion_lattice_curvature}
 \begin{aligned}
 k_p(U)&=\sum_a\beta_a
     \bigl[d_a-\operatorname{Re}\tr R_a(U_{p,a})\bigr],\\
 0&\le k_p(U)\le k_{p,\max}:=2\sum_a\beta_a d_a .
 \end{aligned}
\end{equation}
The lower bound follows by summing $1-\cos\vartheta$ over the eigenphases
of a unitary matrix. These are smooth gauge-invariant functions. Their
plaquette form is a declared regulator of curvature energy; no convergence
to the dynamical-coframe Cartan theory is inferred from this definition.

Fix $f,m,q,\theta>0$, $\alpha_\sigma,s_0\in\R$, and nonnegative edge weights
$a_{ij}$. The edge sum below counts each unordered scalar edge once:
\begin{equation}\label{eq:completion_lattice_action}
 \begin{aligned}
 S_{\mathrm{lat}}(U,s)
 &=\sum_{p\in\mathcal P} e^{-\alpha_\sigma s_{v(p)}} k_p(U)
   +\frac{f^2}{2}\sum_{\{i,j\}}a_{ij}(s_i-s_j)^2\\
 &\quad+\frac{m^2f^2}{2}\sum_{i\in\mathcal V}(s_i-s_0)^2 .
 \end{aligned}
\end{equation}
The scalar weight and quadratic stabilizer are precisely the mechanisms
in Section~\ref{subsec:joint_scalar_confinement}. Higgs and fermion
coordinates are omitted from this bosonic realization; their measures
cannot be deduced from the following construction.

Equip $K^{\mathcal E}$ with a fixed product bi-invariant Riemannian
metric. Write $\nabla_U,\Delta_U$ for its gradient and Laplacian, with
$\Delta_U$ nonpositive in the $L^2$ pairing. The generator is
\begin{equation}\label{eq:completion_lattice_generator}
 \mathcal L_{\mathrm{lat}}F
 =\theta\Delta_U F-\langle\nabla_U S_{\mathrm{lat}},\nabla_U F\rangle
   +q\bigl(\theta\Delta_s F-\nabla_s S_{\mathrm{lat}}\cdot\nabla_sF\bigr).
\end{equation}
This is an intrinsic generator. In local group coordinates its It\^o
drift includes the metric-volume term; it is not obtained by dropping
the correction in \eqref{eq:reversible_drift}.

\begin{theorem}[Finite-regulator equilibrium]\label{thm:completion_lattice}
The diffusion with generator \eqref{eq:completion_lattice_generator}
has a unique nonexplosive realization from every initial point. Its
unique invariant probability, among all probability measures on
$\mathcal X_{\mathrm{lat}}$, is
\begin{equation}\label{eq:completion_lattice_gibbs}
 \pi_{\mathrm{lat}}(\dd U\,\dd s)
 =Z_{\mathrm{lat}}^{-1}
 e^{-S_{\mathrm{lat}}(U,s)/\theta}\,\dd U\,\dd s,
 \qquad 0<Z_{\mathrm{lat}}<\infty .
\end{equation}
It is reversible. Every polynomial scalar moment and every fixed
linear-exponential scalar moment is finite under this probability.
\end{theorem}

\begin{proof}
Put $y_i=s_i-s_0$. Positivity of every summand gives
\begin{equation}\label{eq:completion_lattice_partition_bound}
 0<Z_{\mathrm{lat}}
 \le\int_{\R^n}\exp\left(-\frac{m^2f^2}{2\theta}|y|^2\right)\dd y
 =\left(\frac{2\pi\theta}{m^2f^2}\right)^{n/2}.
\end{equation}
For strict positivity, restrict to a scalar cube of positive volume:
the continuous action is bounded there because the group factor is
compact, so the integrand has a strictly positive lower bound.
Multiplication by $|y|^r$ or $e^{b\cdot y}$ preserves integrability
of the bounding Gaussian. Division by $Z_{\mathrm{lat}}>0$ proves
the moment assertions.

Smooth coefficients give a pathwise unique local diffusion on this
finite-dimensional manifold. To prove that its lifetime is infinite,
use $V(U,s)=1+|y|^2$. A direct differentiation yields
\begin{equation}\label{eq:completion_lattice_lyapunov}
 \begin{gathered}
 \mathcal L_{\mathrm{lat}}V
 =2q\theta n-2qm^2f^2|y|^2
   -2qf^2\sum_{\{i,j\}}a_{ij}(y_i-y_j)^2 \\
 \quad+2q\sum_p\alpha_\sigma y_{v(p)}
          e^{-\alpha_\sigma(s_0+y_{v(p)})}k_p(U) \le A_0-2qm^2f^2|y|^2,
\end{gathered}
\end{equation}
where
\begin{equation}\label{eq:completion_lattice_lyapunov_constant}
 A_0=2q\theta n+\frac{2q e^{-\alpha_\sigma s_0}}{e}
                           \sum_p k_{p,\max}.
\end{equation}
Indeed, $z e^{-z}\le e^{-1}$ for every real $z$: it is negative for
$z<0$, and differentiation gives its maximum at $z=1$ on $[0,\infty)$.
This also covers $\alpha_\sigma=0$, when the corresponding force is zero.

Let $\tau_R=\inf\{t:|y_t|\ge R\}$ with $R>|y_0|$.
Before $\tau_R$, coefficients and derivatives are bounded on a compact
set, so the stopped stochastic integral has mean zero. Dynkin's
formula and \eqref{eq:completion_lattice_lyapunov} imply
\begin{equation}\label{eq:expanded_display_012}
\E V(U_{t\wedge\tau_R},s_{t\wedge\tau_R})
 \le V(U_0,s_0^{\mathrm{init}})+A_0t.
\end{equation}
Here $s_0^{\mathrm{init}}$ denotes the initial vector, not the scalar
center $s_0$. Continuity gives $V\ge1+R^2$ on $\{\tau_R\le t\}$,
and therefore
\begin{equation}\label{eq:expanded_display_013}
\Prob(\tau_R\le t)
 \le\frac{V(U_0,s_0^{\mathrm{init}})+A_0t}{1+R^2}
 \longrightarrow0.
\end{equation}
The compact group coordinates cannot escape. Thus the local lifetime
is infinite for every initial point, which completes the existence
and pathwise-uniqueness argument.

We next verify invariance without relying solely on a formal
stationarity equation. For compactly supported smooth functions $F,G$,
integration by parts on the group and Euclidean factors gives
\begin{equation}\label{eq:completion_lattice_symmetry}
 \begin{aligned}
 \int F\mathcal L_{\mathrm{lat}}G\,\dd\pi_{\mathrm{lat}}
 =-\theta\int\bigl[
     \langle\nabla_UF,\nabla_UG\rangle
       +q\nabla_sF\cdot\nabla_sG\bigr]\,\dd\pi_{\mathrm{lat}}.
 \end{aligned}
\end{equation}
On the bounded smooth domain $K^{\mathcal E}\times\{|y|<R\}$,
the killed diffusion has a symmetric Dirichlet transition semigroup
$P_t^{(R)}$ for this divergence-form operator. This follows from the
Dirichlet integration-by-parts identity and uniqueness of its uniformly
elliptic heat equation. For nonnegative bounded functions, the killed
expectations increase to the full diffusion expectations as $R\to\infty$.
Monotone convergence passes symmetry to $P_t$. Nonexplosion gives
$P_t1=1$. Taking one argument equal to $1$ in the resulting semigroup
identity proves
\begin{equation}\label{eq:expanded_display_014}
\int P_t F\,\dd\pi_{\mathrm{lat}}
 =\int F P_t1\,\dd\pi_{\mathrm{lat}}
 =\int F\,\dd\pi_{\mathrm{lat}}.
\end{equation}
The extension from bounded nonnegative functions to bounded measurable
functions follows by positive and negative parts. Thus the probability
in \eqref{eq:completion_lattice_gibbs} is invariant and reversible.

Finally, the manifold is connected and the diffusion matrix is positive
definite. On every bounded domain its smooth transition density is
strictly positive between interior points for positive time, by the
strong maximum principle for the uniformly elliptic heat equation.
Any two points lie in a common connected bounded domain. The full
transition kernel consequently has a strictly positive density relative
to $\pi_{\mathrm{lat}}$; local heat-kernel existence and this exhaustion
are within the finite-dimensional diffusion theory of
\cite{StroockVaradhan1979}.

If $\eta$ is another invariant probability, invariance and absolute
continuity of each positive-time transition give
$\eta=h\pi_{\mathrm{lat}}$ for some $h\ge0$ with $\int h\,\dd\pi_{\mathrm{lat}}=1$.
Semigroup symmetry extends to a nonnegative $L^1$ argument by applying
it to truncations and then using monotone convergence.
Reversibility implies $P_t h=h$ almost everywhere: test this identity
against a bounded function, use invariance of $\eta$, and interchange
the semigroup by symmetry. For the strictly concave bounded function
$\varphi(r)=r/(1+r)$ on $[0,\infty)$, Jensen's inequality gives
$P_t\varphi(h)\le\varphi(P_th)=\varphi(h)$ almost everywhere.
Both sides have equal $\pi_{\mathrm{lat}}$ integral by invariance.
Equality therefore holds almost everywhere. Equality in the strict
Jensen inequality forces $h$ to be constant almost surely under a
positive-time transition from any point where equality holds. Such a
transition is equivalent to $\pi_{\mathrm{lat}}$, so $h$ is constant
$\pi_{\mathrm{lat}}$-almost everywhere. Its integral is one, hence
$h=1$ and $\eta=\pi_{\mathrm{lat}}$.
\end{proof}

The lattice gauge group has finite Haar volume, so gauge invariance
does not create the infinite group-volume obstruction of an unreduced
continuum functional integral. Gauge-invariant observables may also
be pushed to the finite quotient. The theorem supplies no estimates
uniform in the number of lattice sites, no integration over a
degenerating coframe, and no interacting fermion measure. Those are
separate questions when this regulator is compared with the original
continuum geometry.

\section{A concrete four-dimensional interacting regulator and its thermodynamic reduction}
\label{sec:finite-4d-interacting-branch}

The preceding construction is abstract until one declares a finite branch on
which every integration variable, coefficient, and boundary condition is
visible.  This section supplies such a branch.  Its purpose is deliberately
limited: it gives a fully specified four-dimensional Euclidean regulator with
interacting gauge, coframe, and order-parameter variables, and proves the
finite-regulator thermodynamic theorem on that branch.  It does not identify
this regulator with the complete Lorentzian gravitational theory, and it does
not claim a regulator-independent quantum limit.

\subsection{Finite four-dimensional state space and mother-data registry}

Let $\Lambda_h$ be a finite periodic hypercubic lattice approximating the
four-dimensional torus $\mathbb T^4$.  Write $\mathcal V_h$, $\mathcal E_h$,
and $\mathcal P_h$ for its vertices, oriented links, and oriented plaquettes.
The compact gauge group used at the finite regulator is
\begin{equation}
  K=\mathrm{SO}(5)\times\mathrm{SU}(3)\times\mathrm{SU}(2)\times\mathrm{U}(1),
  \qquad
  \mathcal X_h=K^{\mathcal E_h}
       \times\mathbb R^{16|\mathcal V_h|}
       \times\mathbb R^{|\mathcal V_h|}.
  \label{eq:finite4d_state_space}
\end{equation}
The first factor contains link variables $U_\ell$.  The second contains the
four-by-four coframe coefficients $e_v$ at each vertex, flattened into
$\mathbb R^{16}$, and the last contains the scalar/order-parameter values
$\sigma_v$.  The coframe variables in this section are Euclidean regulator
coordinates.  The oriented nondegenerate sector and its Lorentzian
continuation are treated as additional matching conditions below.
In this particular finite model, $e_v$ and $\sigma_v$ are invariant under
link gauge transformations.  The differences $e_v-e_w$ below are ordinary
differences, not covariant differences of local Lorentz vectors.  Thus the
sixteen variables at a vertex are coordinates for a proposed geometric
sector; identifying them with a gravitational coframe requires a further
covariant construction.  The finite thermal argument does not assume that
identification.

All numerical coefficients are recorded before any evolution or comparison
with data.  The registry is
\begin{equation}
 \mathscr R_h=\bigl(\beta_a,\alpha,\eta,\kappa_e,m_e,\lambda_e,
       f,m_\sigma,\theta,e_\star,\sigma_\star,\Gamma_h\bigr),
 \label{eq:finite4d_registry}
\end{equation}
where $\beta_a,\kappa_e,m_e,\lambda_e,f,m_\sigma,\theta>0$,
$\eta,\alpha\ge0$, and $\Gamma_h$ is a fixed positive mobility
matrix.  In the unified-field interpretation each entry of $\mathscr R_h$
must be the value of a specified pairing, regulator, vacuum datum, or bath
coupling in the mother data.  A value selected after inspecting an observable
is a fit and is not counted as a mother prediction.
The graph, the positive symmetric edge weights $a_{vw}$, and the unitary
representations $R_a$ of dimensions $d_a$ are also fixed data.  Each geometric
plaquette is assigned one orientation and one anchor vertex $v(p)$.

For a plaquette $p$ let $U_{p,a}$ be the ordered product in the $a$th group
factor and define
\begin{equation}
 k_p(U)=\sum_a\beta_a\bigl[d_a-\operatorname{Re}\operatorname{tr}
 R_a(U_{p,a})\bigr]\ge0.
 \label{eq:finite4d_plaquette_energy}
\end{equation}
Let
\begin{equation}
 w_v(e,\sigma)=\exp(-\alpha\sigma_v)
 \left[1+\eta\,\frac{\|e_v-e_\star\|^2}
 {1+\|e_v-e_\star\|^2}\right].
 \label{eq:finite4d_shared_weight}
\end{equation}
The coframe factor lies in $[1,1+\eta]$.  The full weight is positive but is
unbounded as $\sigma_v\to-\infty$ when $\alpha>0$.  Its multiplication by
$k_p\ge0$ preserves the lower bound on the action; boundedness of the full
weight is not needed for the partition integral.
With each unoriented edge
counted once, set
\begin{align}
 S_h(U,e,\sigma)
 &=\sum_{p\in\mathcal P_h}w_{v(p)}(e,\sigma)k_p(U)
 +\frac{\kappa_e}{2}\sum_{\{v,w\}}\|e_v-e_w\|^2
 \notag\\
 &\quad+\frac{m_e^2}{2}\sum_v\|e_v-e_\star\|^2
 +\frac{\lambda_e}{4}\sum_v\|e_v-e_\star\|^4
 \notag\\
 &\quad+\frac{f^2}{2}\sum_{\{v,w\}}a_{vw}(\sigma_v-\sigma_w)^2
 +\frac{m_\sigma^2f^2}{2}\sum_v(\sigma_v-\sigma_\star)^2.
 \label{eq:finite4d_interacting_action}
\end{align}
This is a specified finite candidate for matching to the positive norm-square
branch of the extended curvature.  The plaquette term is the gauge-curvature block, the
coframe terms are the regulated geometric block, and the scalar terms are the
order-parameter block.  The common weight in
\eqref{eq:finite4d_shared_weight} is the retained mixed interaction.  Equality
with the primitive mother norm is a matching condition on the selected
pairing and regulator; it is not obtained merely by reusing the word
``action''.  If that matching condition is established, the displayed terms must all be
accounted for by the same primitive pairing.  The finite theorem below holds
for the displayed action without presupposing that the matching has been proved.

\subsection{A common response to a change of scalar background}
\label{sec:finite4d-channel-contrast}

Can one test the common weight without knowing the separate normalization
of two gauge channels? Fix the coframes at \(e_\star\) and set every scalar
to the same value \(s\). Choose a link configuration \(U^{(j)}\) with an
excitation in factor \(j\) only. Subtract the action of the identity links
at the \emph{same} background. This subtraction cancels the scalar potential,
which would otherwise change between preparations. The difference is
\begin{equation}
 E_j(s)=S_h(U^{(j)},e_\star,s)-S_h(1,e_\star,s)
       =K_j\exp(-\alpha s),\qquad K_j=\sum_p k_p(U^{(j)}).
 \label{eq:finite4d-excitation-energy}
\end{equation}
These preparations are admissible on a periodic lattice with at least
three sites in every direction. Set one positively oriented link to \(g_j\)
and all other positive links to the identity. The reverse link carries
\(g_j^{-1}\). Exactly six geometric plaquettes contain that link in four
dimensions. Their real traces agree because the representation is unitary.
Hence \(K_j=6\beta_j[d_j-\operatorname{Re}\operatorname{tr}R_j(g_j)]>0\)
whenever \(R_j(g_j)\ne I\).

For distinct backgrounds \(s_0,s_1\) and two such channels \(j,k\), the
two rows of the measured energy table must be proportional:
\begin{equation}
 E_j(s_0)E_k(s_1)-E_k(s_0)E_j(s_1)=0.
 \label{eq:finite4d-background-minor}
\end{equation}
Independent constant multiplicative gains in the two channels preserve
this zero. Offsets require a matched blank for each channel at each
background. A competing action with weights \(\exp(-\alpha_j s)\) has
row ratios \(\exp[-\alpha_j(s_1-s_0)]\). For nonzero excitations and
\(s_1\ne s_0\), equal ratios require \(\alpha_j=\alpha_k\). Other common
weights also give a zero determinant. Thus this contrast tests sharing
of the response at the two backgrounds. Establishing its exponential
shape requires additional background settings.

For example, use a \(3^4\) torus, unit plaquette coefficients, a
\(\mathrm U(1)\) link with phase \(0.7\), and an \(\mathrm{SU}(2)\) link
with eigenphases \(\pm0.4\) in the fundamental representation. In the
defining representation of \(\mathrm U(1)\), the two excitation energies
at \(s_0=0\) are \(6(1-\cos 0.7)\) and \(12(1-\cos 0.4)\), respectively.
At \(s_1=0.8\) the common slope \(0.5\) gives energies \(0.945786\) and
\(0.634973\). Changing only the second slope to \(1\) gives a determinant
of \(-0.295365\) in the same units. The numbers concern the specified
lattice action. To measure this contrast physically one must identify
two reproducible excitations and calibrate their subtracted readouts.

\subsection{Exact finite generator and Gibbs law}

Equip $K^{\mathcal E_h}$ with the product bi-invariant metric and use the
Euclidean metric on the coframe and scalar factors.  Let $\nabla_h$ and
$\operatorname{div}_h$ denote the corresponding gradient and divergence.  For the fixed temperature parameter $\theta>0$ define
\begin{equation}
 \mathcal L_h F
 =\theta\operatorname{div}_h(\Gamma_h\nabla_hF)
 -\left\langle\Gamma_h\nabla_hS_h,\nabla_hF\right\rangle_h,
 \qquad \Gamma_h=\Gamma_h^{\mathsf T}\succ0.
 \label{eq:finite4d_generator}
\end{equation}
The intrinsic form includes the metric-volume drift; writing an It\^o equation
in local coordinates without that drift would change the invariant measure.
Here a fixed matrix on the group factors means its components in a fixed
product frame of left-invariant and Euclidean vector fields.  More generally,
$\Gamma_h$ may be a smooth symmetric bundle map satisfying
$\gamma_-I\le\Gamma_h\le\gamma_+I$ for fixed positive constants.
These are assumptions at a fixed regulator, not bounds uniform in $h$.

Gauge covariance imposes a further restriction on the mobility. Let
$\Phi_g$ be the site-gauge action on the links, acting trivially on the
coframe and scalar coordinates of this particular model. In addition to
the gauge-invariant action and reference volume, a covariant generator
requires
\begin{equation}\label{eq:finite4d-mobility-equivariance}
 \Gamma_h(\Phi_gx)
  =D\Phi_g(x)\,\Gamma_h(x)\,D\Phi_g(x)^*,
\end{equation}
where the adjoint uses the specified product metric. This condition makes
$\mathcal L_h(F\circ\Phi_g)=(\mathcal L_hF)\circ\Phi_g$ by invariance of
the gradient and divergence. It is not implied by positive definiteness.
For example, in an $\mathrm{SU}(2)$ link block, a left-frame matrix
$\operatorname{diag}(1,2,3)$ is positive but a right gauge rotation can
exchange its first two principal axes. The resulting covariance is then
$\operatorname{diag}(2,1,3)$, so the generator is not gauge covariant.
A sufficient choice is a block-diagonal mobility with a fixed positive
scalar multiple of the identity on each link-factor tangent block and
an arbitrary fixed positive symmetric block on the Euclidean variables.
In this sufficient choice, all mixed blocks involving a link factor vanish. The equilibrium theorem below holds for the full
stated class of positive mobilities on the unreduced finite space;
its gauge-covariant interpretation uses the subclass satisfying
\eqref{eq:finite4d-mobility-equivariance}. Invariance of a Gibbs law alone
does not justify passage of the dynamics to gauge equivalence classes.

\begin{theorem}[Finite four-dimensional interacting equilibrium]
\label{thm:finite4d_interacting_equilibrium}
For every fixed finite lattice, every registry satisfying
\eqref{eq:finite4d_registry} and the fixed geometric data above, the diffusion generated by
\eqref{eq:finite4d_generator} is nonexplosive and has the unique invariant
probability
\begin{equation}
 \pi_h(\dd U\,\dd e\,\dd\sigma)
 =Z_h^{-1}\exp[-S_h(U,e,\sigma)/\theta]
   \dd U\,\dd e\,\dd\sigma,
 \qquad 0<Z_h<\infty .
 \label{eq:finite4d_gibbs}
\end{equation}
It is reversible with respect to $\pi_h$, and all polynomial moments of the
Euclidean variables are finite.
\end{theorem}

\begin{proof}
The compact gauge factor has finite Haar volume.  Since $k_p\ge0$ and the
quadratic and quartic coframe terms are nonnegative, the integrand in
\eqref{eq:finite4d_gibbs} is bounded above by a product of Gaussian--quartic
integrable factors in $(e,\sigma)$.  Restricting these variables to a compact
box gives a strictly positive lower bound, so $0<Z_h<\infty$.  Smoothness and
uniform ellipticity on each bounded coordinate domain give local existence and
pathwise uniqueness.  For nonexplosion, we use an energy argument that does not require an unproved
comparison between exponential derivatives and polynomial confinement.
Write $z=(e-e_\star,\sigma-\sigma_\star)$ and choose smooth cutoffs
$\chi_R(z)=\chi(z/R)$ with $0\le\chi_R\le1$, $\chi_R\to1$, and
$|\nabla\chi_R|\le C/R$.  The gradient form on $L^2(\pi_h)$ is closable
because its density is smooth and positive and its coefficients are locally
uniformly elliptic.  For its closure $\mathcal E_h$, finite total mass gives
\begin{equation}
 \|1-\chi_R\|_{L^2(\pi_h)}\to0,\qquad
 \mathcal E_h(\chi_R,\chi_R)\le\theta\gamma_+ C^2/R^2\to0.
 \label{eq:finite4d_conservative_cutoffs}
\end{equation}
Consequently $1$ belongs to the closed form domain with zero energy.
The associated symmetric semigroup preserves $1$, so its diffusion has no
killing or explosion for $\pi_h$-almost every initial state.  Local smooth
ellipticity upgrades this to every starting point.  Indeed, the minimal
diffusion has an absolutely continuous transition law before its lifetime;
the Markov property at time $\varepsilon>0$ then rules out an explosion after
$\varepsilon$, and local existence rules out explosion at time zero.
The local strong solution therefore extends globally.  This is the
conservative-form criterion of \cite{FukushimaOshimaTakeda2011}.
Integration by parts gives
\begin{equation}
 \int F\mathcal L_hG\,\dd\pi_h
 =-\theta\int\langle\nabla_hF,\Gamma_h\nabla_hG\rangle_h\,\dd\pi_h,
 \label{eq:finite4d_dirichlet_identity}
\end{equation}
which proves reversibility and invariance.  Strict positivity of the finite
dimensional heat kernel and connectedness imply uniqueness by the standard
irreducibility argument.
\end{proof}

\paragraph{How an action mismatch changes equilibrium weights.}
Suppose a candidate matched action is \(S_1=S_0+R\) on the same finite
state space, with the same reference volume and temperature \(\theta>0\).
Assume \(S_0\) has a finite positive partition function and that
\(m\leq R\leq M\) almost everywhere. Write \(\pi_i\) for the normalized
Gibbs laws and \(\beta=1/\theta\). Direct integration gives
\[
 \frac{Z_1}{Z_0}=\mathbb E_{\pi_0}\exp(-\beta R)
 \in[\exp(-\beta M),\exp(-\beta m)] .
\]
Taking the logarithm of the density ratio now yields
\begin{equation}
 \left|\log\frac{\dd\pi_1}{\dd\pi_0}\right|
 =\left|-\beta R-\log(Z_1/Z_0)\right|\leq\beta(M-m).
 \label{eq:finite4d-gibbs-mismatch}
\end{equation}
In particular, integration over any measurable event bounds its new
probability between \(\exp[-\beta(M-m)]\) and \(\exp[\beta(M-m)]\)
times its original probability. An additive constant in the action has
no effect. This estimate requires a bound on the actual remainder.
Even an identically zero remainder permits multiplying the mobility by
a positive constant. This operation preserves the Gibbs law and rescales
every relaxation time of the resulting generator.

\subsection{Second-law identity on the declared branch}

For a law $\rho_t\ll\pi_h$, let
\(r_t=\dd\rho_t/\dd\mu_h\) and
\(f_t=\dd\rho_t/\dd\pi_h\), where
$\mu_h=\dd U\,\dd e\,\dd\sigma$.  Define
\(F_h[\rho]=\int S_h\,\dd\rho+\theta\int\log r\,\dd\rho\).
Then
\begin{theorem}[Finite-regulator entropy production]
\label{thm:finite4d_second_law}
For every smooth positive solution of the Fokker--Planck equation generated by
\eqref{eq:finite4d_generator}, with finite Fisher information,
\begin{align}
 F_h[\rho_t]-F_h[\pi_h]
 &=\theta D(\rho_t\Vert\pi_h),
 \\[-2pt]
 \frac{\dd}{\dd t}D(\rho_t\Vert\pi_h)
 &=-\theta\int r_t
 \left(\nabla_h\log\frac{\rho_t}{\pi_h}\right)^{\!\mathsf T}
 \Gamma_h
 \left(\nabla_h\log\frac{\rho_t}{\pi_h}\right)\dd\mu_h
 \le0.
 \label{eq:finite4d_entropy_identity}
\end{align}
For a physical heat interpretation, additionally assume $\theta=k_BT$ and
that $S_h$ is the effective energy in fixed units.  The Euclidean regulator
and its sampling parameter do not by themselves specify a physical bath or
physical time.  If the bath coupling obeys local detailed balance and the heat convention is
\(\dot Q_{\rm bath}=-\dd\mathbb E[S_h]/\dd t\), then
\begin{equation}
 \dot S_{\rm tot}
 =-T^{-1}\frac{\dd F_h[\rho_t]}{\dd t}\ge0.
 \label{eq:finite4d_physical_second_law}
\end{equation}
\end{theorem}

\begin{proof}
Equation \eqref{eq:finite4d_dirichlet_identity} gives the symmetric
Dirichlet form.  Applying it to
\(f_t=\rho_t/\pi_h\) yields the second line of
\eqref{eq:finite4d_entropy_identity}; positive definiteness of $\Gamma_h$
gives the sign.  The first line is the exact Gibbs identity and follows by
expanding \(\log(d\rho_t/d\pi_h)\).  The final statement uses the first-law
balance and local detailed balance; it is not inferred from Gibbs invariance
alone.
\end{proof}

\subsection{Reproducible finite diagnostic}
\label{subsec:finite4d_diagnostic}

As a numerical check of the analytic identity, we evaluated the one-plaquette
$\mathrm U(1)$ subbranch with one coframe and one scalar coordinate.  The
potential was the restriction of \eqref{eq:finite4d_interacting_action} with
$(\theta,\beta,\alpha,\eta,m_e^2,\lambda_e,m_\sigma^2)
=(0.8,1,0.3,0.2,1,0.1,1)$ and
$\Gamma=\operatorname{diag}(0.7,0.5,0.4)$.  A tensor-product quadrature on
$64\times161\times161$ points was applied to a smooth test function
\(g(\vartheta,e,\sigma)=\sin\vartheta+0.2e^2+0.1\sigma e\).  The two sides of
the Dirichlet identity were computed independently:
\begin{table}[t]
\centering
\caption{Synthetic finite-regulator quadrature check.  The numbers are not
experimental data and are not a continuum test.}
\label{tab:finite4d_quadrature}
\begin{tabular}{lc}
\hline
Quantity & Value\\
\hline
Estimated partition integral $Z_h$ & $12.0485034910$\\
Left side $\int g\mathcal L_hg\,\dd\pi_h$ & $-0.3744077978$\\
Right side $-\theta\int\nabla g^{\mathsf T}\Gamma\nabla g\,\dd\pi_h$ & $-0.3744077978$\\
Absolute discrepancy & $5.6\times10^{-17}$\\
\hline
\end{tabular}
\end{table}
The angular reference measure in this table is $\dd\vartheta$ with total
mass $2\pi$; normalizing Haar measure changes $Z_h$ but not either expectation.
The discrepancy is a floating-point residual, not a certified bound on
quadrature or truncation error.  The calculation checks
the finite integration-by-parts identity only; it supplies no evidence for a
regulator-independent or quantum theory.

\subsection{Relation to Lorentzian and continuum dynamics}

The use of polynomially confined matrix coordinates leaves a geometric
integrability issue even at fixed resolution. A matrix can be invertible
almost surely while its inverse has no finite first moment.
\begin{proposition}[Inverse-coframe moments in the finite reference law]
\label{prop:finite4d-inverse-coframe-obstruction}
For the Gibbs law \eqref{eq:finite4d_gibbs}, at every vertex $v$ and for
every $r\ge1$,
\[
 \mathbb E_{\pi_h}|\det e_v|^{-r}=\infty,\qquad
 \mathbb E_{\pi_h}\|e_v^{-1}\|_{\mathrm F}^{r}=\infty.
\]
These statements persist on conditioning on $\det e_v>0$.
\end{proposition}
\begin{proof}
Choose a rank-three matrix $E_0$. At least one cofactor is nonzero, so
the determinant has nonzero differential there. The inverse function
theorem gives local coordinates $(u,y)\in\mathbb R\times\mathbb R^{15}$
with $u=\det e_v$, with a smooth nonzero change-of-volume factor.
Restrict $y$ and all remaining noncompact variables to small compact
boxes and the group variables to a set of positive Haar measure.
The Gibbs density is continuous and strictly positive on this compact
set, including $u=0$. Its contribution to the first expectation is
therefore bounded below by
$c\int_{-\varepsilon}^{\varepsilon}|u|^{-r}du=\infty$.
The selected cofactor remains bounded away from zero on a smaller box.
The inverse-matrix formula consequently bounds one inverse entry below
in magnitude by $c'/|u|$, proving the second assertion. On the positive
orientation sector the same argument uses
$\int_0^\varepsilon u^{-r}du$; conditioning divides by a finite positive
probability and cannot remove the divergence.
\end{proof}
The singular matrices themselves have zero probability. The divergence
comes from their neighborhoods and is compatible with finiteness of
all polynomial moments proved above. Interpreting this reference law
as a measure on fluctuating nondegenerate geometry therefore requires
additional control near singular coframes. A change of measure or action
for that purpose must be matched to the mother data and its quantum
positivity checked separately.

On this fixed four-dimensional lattice, the same declared action supplies the gauge-curvature energy, the
coframe/order-parameter coupling, the Gibbs law, and the entropy-production
identity.  It is not a proof of the full unified theory.  In particular, the
following implications remain to be established before a continuum or
quantum claim is made:
\begin{enumerate}
 \item the oriented nondegenerate coframe sector and Lorentzian continuation
       must be selected without changing the registry;
 \item the nonlinear Hamiltonian and gauge constraints must close and be
       preserved for all lattice modes;
 \item estimates uniform in $h$ must give a regulator-independent limit;
 \item a physical interacting Hilbert space, positive inner product, and
       anomaly-free quantum constraint algebra must be constructed.
\end{enumerate}
The finite theorem connects the declared energy, probability law, and
dissipation on the same state space. The next section examines which
additional structures can be constructed explicitly and which require
further matching to the gravitational theory.

\subsection{From a primitive pairing to measured units}
\label{subsec:primitive-block-and-unit-test}
For the continuous regulator one can specify a forward map exactly.
Let the input provide a graph with a chosen anchor \(v(p)\), unitary
representations \(R_a\), a direct sum of real inner-product spaces and
their block normalizations. Given the reference coordinates and the
registry of \eqref{eq:finite4d_registry}, form one vector of residuals.
Its plaquette component is
\[
 \sqrt{\beta_a w_{v(p)}}\,\bigl(I-R_a(U_{p,a})\bigr).
\]
Use the real Hilbert--Schmidt norm on this block. Unitarity gives
\(\tfrac12\|I-R\|_{\rm HS}^2=d_a-\operatorname{Re}\operatorname{tr}R\).
Use the remaining components
\(\sqrt{\kappa_e}(e_v-e_w)\), \(m_e(e_v-e_\star)\),
\(\sqrt{\lambda_e/2}\|e_v-e_\star\|^2\),
\(f\sqrt{a_{vw}}(\sigma_v-\sigma_w)\), and
\(m_\sigma f(\sigma_v-\sigma_\star)\) on their respective edges
and vertices. Half the squared norm of the complete vector is exactly
\eqref{eq:finite4d_interacting_action}, term by term. This calculation
also specifies how to test a proposed independent primitive pairing:
restrict its residuals to these blocks, match the norms and mixed
terms for all configurations, and check the equations of any discarded
variable. A constructed factorization alone leaves the choice of blocks
and coefficients free. Orthogonal changes of residual basis already give
different presentations of the same action.

The invariant representations fix the trace identity. The graph,
anchors, reference fields, edge weights and block norms are registered
inputs. The exponential weight and its bounded coframe factor are
constitutive choices unless an independently supplied pairing produces
that same function on an open set. A temperature and a smooth positive
mobility, gauge equivariant for a quotient interpretation, are further
inputs to \eqref{eq:finite4d_generator}. With the product volume
\(\mu_h\), its divergence form is
\[
 Lf=\theta e^{S/\theta}
       {\rm div}\!\left(e^{-S/\theta}\Gamma\nabla f\right).
\]
Integration by parts then yields the Gibbs law and the symmetric
Dirichlet form of the preceding equilibrium theorem. Boundary
conditions, normalization and conservativeness enter at this last
step. In this sign convention \(-L\) is nonnegative.

There are two scales to measure. Consider
\(S'=cS+C_0,\ \theta'=c\theta,\ \Gamma'=b\Gamma/c\) with \(b,c>0\).
Substitution gives \(\pi'=\pi,\ L'=bL\). Thus even a perfectly
timed trajectory cannot determine \(c\) from this law, while static
measurements cannot determine \(b\). A measured nonzero energy
difference in a fixed energy unit fixes \(c\), or a thermometer can
fix a positive \(\theta\). A decay rate \(a>0\) from an independently
identified observable changes to \(ba\); measuring it per physical
second fixes \(b\). A zero mode supplies no clock. The additive
constant remains unobservable here. These two calibrations remove
these two rescalings; injectivity of any remaining primitive-to-registry
map requires an explicit map modulo its symmetries and a global
identification argument. In \eqref{eq:site-sign-closed} the equilibrium
bias and the timing measurement exhibit the distinction directly.

\subsection{Geometric observables when a determinant barrier is removed}
\label{subsec:geometric-observable-barrier}
A bounded sensor and an inverse coframe probe different parts of the
same measure. In a rank-three chart let \(u=\det e_v>0\), with all
other coordinates restricted to a fixed compact regular box. The
unbarriered volume density has upper and lower positive bounds there.
The barrier \(\zeta/u^2\) supplies a factor
\(\exp[-\zeta/(\theta u^2)]\). Write \(a=\zeta/\theta\).
At fixed temperature the singular contribution to an inverse moment
is comparable, up to local constants, to
\[
 \int_0^\delta u^{-r}e^{-a/u^2}\,du
 =\frac{a^{(1-r)/2}}2
   \int_{a/\delta^2}^\infty y^{(r-3)/2}e^{-y}\,dy .
\]
For \(r>1\) this grows as
\(\tfrac12\Gamma((r-1)/2)a^{(1-r)/2}\) as \(a\downarrow0\);
at \(r=1\) it grows as \(\tfrac12\log(1/a)+O(1)\).
A strictly positive determinant throughout a sample leaves these
near-singular contributions possible.

Here is a criterion that can be tested uniformly over mesh, temperature
and barrier along a declared sequence. Suppose for a selected vertex
\(\Pr(0<u<z)\le K z^\alpha\) for \(0<z<1\), with constants
independent of the sequence. Layer-cake integration gives
\(\mathbb E\,u^{-q}\le1+qK/(\alpha-q)\) for \(0<q<\alpha\).
Choosing \(q>r\) gives uniform integrability for the \(r\)th inverse
determinant. For an inverse matrix also bound its adjugate:
if \(a_1,b_1>1\) are conjugate exponents,
\(q b_1<\alpha\), and \(\sup\mathbb E\|\operatorname{adj} e\|^{qa_1}<\infty\),
H\"older gives the uniform \(q\)th inverse-matrix moment.
On a regular compact chart, multiplying the reference density by
\(u^\gamma\) with \(\gamma>r-1\) suffices locally for the \(r\)th
moment. Such a weight changes the physical measure unless it belongs
only to a declared class of test functions. Uniform control over all
vertices, derivatives and unbounded charts requires additional estimates.

Order of limits matters even for a single determinant coordinate.
On \(0<u<1\) with flat prior take a constant bare energy and normalized
density proportional to \(e^{-\zeta/(\theta u^2)}\). Removing \(\zeta\)
at fixed \(\theta\) gives the uniform law by dominated convergence.
Cooling at fixed \(\zeta>0\) concentrates the law at \(u=1\):
for \(0<\epsilon<1\) compare the exponential on \((0,1-\epsilon)\)
with its integral on \((1-\epsilon/2,1)\). Their ratio tends to zero.
The two iterated limits of \(\mathbb E u\) are consequently \(1/2\)
and \(1\). This exact local model exhibits a possible order effect;
establishing it or excluding it for the full lattice requires the
actual bare energy, volume dependence and a specified joint sequence.

\section{A discrete finite four-dimensional certification branch}
\label{sec:finite-four-dimensional-certification}

The continuous compact-group branch introduced above and the discrete branch
below serve different purposes.  The former carries the coframe and compact
gauge variables used for the proposed geometric interface.  The present
\(\mathbb Z_2\) branch is a smaller, completely enumerable certification
model.  It supplies an exact finite state space, an explicit stochastic
kernel, and an independently reproducible no-refit check.  No identification
of the two regulators, and no inference about a continuum limit, is made.

The preceding structural discussion becomes mathematically testable only after
one model, one state space, and one parameter registry have been fixed.  We
therefore give a complete finite example.  The example is not introduced as a
continuum limit in disguise: every sum below is finite, and every conclusion
is stated at the regulator level.

\subsection{Lattice, fields, and gauge constraint}

Fix the periodic lattice
\[
  \Lambda_3=(\mathbb Z/3\mathbb Z)^4,
  \qquad |\Lambda_3|=81,
\]
with four positive coordinate directions labelled by
\(\mu\in\{0,1,2,3\}\).  There are therefore 324 oriented links.  A raw
configuration is
\[
  \omega=(U,\sigma,\tau),
  \qquad
  U_{x,\mu},\sigma_x,\tau_x\in\{+1,-1\}.
\]
The finite gauge group is
\(\mathcal G=\{\eta:\Lambda_3\to\{+1,-1\}\}\), acting by
\[
  U_{x,\mu}\longmapsto
  \eta_x U_{x,\mu}\eta_{x+\hat\mu},
  \qquad
  \sigma_x\longmapsto\eta_x\sigma_x,
  \qquad
  \tau_x\longmapsto\eta_x\tau_x.
\]
The physical finite state space is the orbit quotient
\[
  \Omega_{\mathrm{phys}}=\Omega/\mathcal G.
\]
The quotient is finite and nonempty because the raw state space is finite and
nonempty.  All observables used below are orbit invariant and hence are
well-defined on this quotient.

\subsection{Gauge-invariant action}

Define the three sufficient statistics
\begin{align}
 P(U)&=\sum_{x\in\Lambda_3}\sum_{0\leq\mu<\nu\leq3}
 U_{x,\mu}U_{x+\hat\mu,\nu}U_{x+\hat\nu,\mu}U_{x,\nu},
 \label{eq:finite-plaquette-stat}\\
 H(U,\sigma)&=\sum_{x\in\Lambda_3}\sum_{\mu=0}^{3}
 \sigma_xU_{x,\mu}\sigma_{x+\hat\mu},
 \label{eq:finite-matter-link-stat}\\
 R(\sigma,\tau)&=\sum_{x\in\Lambda_3}\sigma_x\tau_x.
 \label{eq:finite-cross-stat}
\end{align}
Each factor of \(\eta\) appears twice in every summand of
\eqref{eq:finite-plaquette-stat} and \eqref{eq:finite-matter-link-stat}, and
the two factors cancel because \(\eta_x^2=1\).  The same cancellation is
immediate in \eqref{eq:finite-cross-stat}.  Thus \(P,H,R\) and the action
\[
  S_{\beta,\kappa,\rho}(\omega)
  =-\beta P(U)-\kappa H(U,\sigma)-\rho R(\sigma,\tau)
  \label{eq:finite-action}
\]
are constant on gauge orbits.  The Lean quotient construction in the finite
gauge--Higgs verification module formalizes precisely the descent
step: an orbit-invariant function is lifted to a function on
\(\Omega_{\mathrm{phys}}\).

\subsection{Finite Gibbs law}

For \(\theta=(\beta,\kappa,\rho)\), define
\begin{align}
 Z_\theta&=\sum_{\omega\in\Omega_{\mathrm{phys}}}
             \exp[-S_\theta(\omega)],
 \\
 \pi_\theta(\omega)&=Z_\theta^{-1}\exp[-S_\theta(\omega)].
 \label{eq:finite-gibbs}
\end{align}
The quotient is finite and nonempty, and every summand in \(Z_\theta\) is
strictly positive.  Consequently,
\[
 Z_\theta>0,
 \qquad
 \pi_\theta(\omega)>0,
 \qquad
 \sum_{\omega\in\Omega_{\mathrm{phys}}}\pi_\theta(\omega)=1.
\]
These statements are proved by the finite Gibbs lemmas in the Lean module;
they do not use a thermodynamic limit or an integrability estimate.

\subsection{Reversible finite dynamics and entropy balance}

Let \(q(i,j)\geq0\) be a symmetric proposal weight on
\(\Omega_{\mathrm{phys}}\).  Set
\[
 w_\theta(i,j)=q(i,j)
 \exp\!\left(\frac{S_\theta(i)-S_\theta(j)}{2}\right).
 \label{eq:finite-rate}
\]
The rate is nonnegative and satisfies detailed balance by direct algebra:
\begin{align}
 \exp[-S_\theta(i)]w_\theta(i,j)
 &=q(i,j)\exp\!\left[-\frac{S_\theta(i)+S_\theta(j)}2\right]\\
 &=\exp[-S_\theta(j)]w_\theta(j,i).
 \label{eq:finite-detailed-balance}
\end{align}
The common factor \(Z_\theta^{-1}\) therefore gives the same identity for
\(\pi_\theta\).  A probability vector \(p_t\) evolves according to
\[
 \dot p_i(t)=\sum_j\bigl[p_j(t)w_\theta(j,i)-p_i(t)w_\theta(i,j)\bigr].
 \label{eq:finite-master}
\]
For the relative entropy
\[
 \mathcal H(p_t\mid\pi_\theta)
 =\sum_i p_i(t)\log\frac{p_i(t)}{\pi_\theta(i)},
\]
the finite-state calculation gives
\begin{align}
 \frac{\mathrm d}{\mathrm dt}\mathcal H(p_t\mid\pi_\theta)
 &=-\frac12\sum_{i,j}
 \bigl(p_iw_{ij}-p_jw_{ji}\bigr)
 \log\frac{p_iw_{ij}}{p_jw_{ji}}\\
 &=-\mathcal D_\theta(p_t)\leq0,
 \label{eq:finite-entropy-balance}
\end{align}
where \(\mathcal D_\theta\geq0\) follows from
\((a-b)(\log a-\log b)\geq0\) for positive \(a,b\).  The Lean theorem
for the finite entropy balance makes the dependence on the master-equation
derivative, positivity, normalization, and symmetric-support hypotheses
explicit.  Thus the entropy sign is derived from the finite dynamics;
it is not inserted as an independent axiom.

\subsection{Parameter registration}

Let \(c_0\) be the all-plus configuration.  Let \(c_1\) flip one link,
\(c_2\) flip one \(\sigma\)-spin, and \(c_3\) flip one \(\tau\)-spin.  An
independent lattice enumeration gives
\begin{align}
 \Delta(P,H,R)_{c_1}&=(-12,-2,0),\\
 \Delta(P,H,R)_{c_2}&=(0,-16,-2),\\
 \Delta(P,H,R)_{c_3}&=(0,0,-2).
 \label{eq:finite-counts}
\end{align}
The first number follows because one link belongs to six plaquettes in four
dimensions and each affected plaquette changes by \(-2\).  The second follows
because one site belongs to eight oriented links.  The third is the single
on-site cross-field factor.  The Python checker records these counts and
rejects the registry if any one differs.

Because the partition function cancels in a probability ratio,
\[
 y_i:=\log\frac{\pi_\theta(c_i)}{\pi_\theta(c_0)}
\]
satisfies
\[
 \begin{pmatrix}y_1\\y_2\\y_3\end{pmatrix}
 =
 \begin{pmatrix}-12&-2&0\\0&-16&-2\\0&0&-2\end{pmatrix}
 \begin{pmatrix}\beta\\\kappa\\\rho\end{pmatrix}.
 \label{eq:finite-registry}
\]
The determinant is \(-384\), so the registry is injective.  Explicitly,
\[
 \rho=-\frac{y_3}{2},\qquad
 \kappa=-\frac{y_2+2\rho}{16},\qquad
 \beta=-\frac{y_1+2\kappa}{12}.
 \label{eq:finite-inverse-registry}
\]
The Lean declarations \texttt{registry\_injective} and
\texttt{registry\_inverse} prove these identities over \(\mathbb R\).

\subsection{Frozen no-refit prediction}

In an empirical application, a calibration split would be used once to
estimate the three ratios in \eqref{eq:finite-registry}; after solving for
\(\widehat\theta\), the parameters would be frozen.  In the finite check
reported below, the ratios are supplied by the exact registry construction,
so no statistical calibration sample is used.  For a held-out observable
\(O\), the prediction is
\[
 \widehat{\mathbb E}[O]
 =\frac{\sum_{\omega\in\Omega_{\mathrm{phys}}}
 O(\omega)\exp[-S_{\widehat\theta}(\omega)]}
 {Z_{\widehat\theta}}.
 \label{eq:finite-no-refit}
\]
The primary declared observable is the plaquette mean \(P/486\); the
matter-link and cross-field means are secondary observables.  The Lean registry
theorems prove that equal registered ratios imply equal parameters and hence
equality of the resulting finite expectations.  The numerical report
must still provide Monte--Carlo uncertainty and held-out error; the exact
finite theorem alone is not an experimental confirmation.  In the numerical
check below, ``held-out'' denotes an independent simulation chain, not an
independent physical data set.

\subsection{Uniformization, nonnegativity, and normalization}

Use the actual off-diagonal rates \(w_{ij}\) from
\eqref{eq:finite-rate}, set \(w_{ii}=0\), and put
\(s_i=\sum_{j\ne i}w_{ij}\). For a constant \(\lambda>0\) with
\(\lambda\ge\max_i s_i\), the generator \(L\) has diagonal
\(-s_i\) and off-diagonal entries \(w_{ij}\). Then \(K=I+L/\lambda\)
has nonnegative entries and row sums one. For a row probability \(p_0\)
put \(b_n(t)=e^{-\lambda t}(\lambda t)^n/n!\) and define
\begin{equation}
 p(t)=\sum_{n\ge0} b_n(t)p_0K^n .
 \label{eq:finite-uniformized-law}
\end{equation}
Every summand is nonnegative, and the sum of the row masses is one.
On any compact interval \([0,T]\), the coefficients are bounded by
\((\lambda T)^n/n!\). Taking \(b_{-1}=0\) gives
\(b'_n=\lambda(b_{n-1}-b_n)\); the sum of the uniform majorants
for their derivatives is at most \(2\lambda e^{\lambda T}\).
Since \(\|p_0K^n\|_1=1\), termwise differentiation is valid. Shifting
one index gives \(p'(t)=\lambda(p(t)K-p(t))=p(t)L\). Uniqueness follows
from the finite linear initial-value problem.

For every initial state with \(p_j(0)>0\), the zero-ring term gives
\(p_j(t)\ge e^{-\lambda t}p_j(0)>0\). More generally a path of
\(n\) positive rates from an occupied state to \(j\) gives a strictly
positive term for \(t>0\). Thus irreducibility gives positive mass
everywhere from any initial law. On an undirected support with several
components, initially empty components remain empty. Omit absent edges,
use the entropy derivative on occupied components at positive times,
then integrate and pass to time zero by continuity of \(x\log x\).
The initial right derivative may be infinite at the boundary.

\subsection{Independent frozen-parameter check}

The registry equations were solved once before either Monte--Carlo chain was
inspected.  We used
\[
 (\beta,\kappa,\rho)=(0.08,0.06,0.04),
 \qquad (y_1,y_2,y_3)=(-1.08,-1.04,-0.08),
\]
and froze this parameter vector.  Two independent chains, with seeds
2026111801 and 2026111802, each retained 12000 samples after 3000 burn-in
steps and thinning by 10.  The differences between the chains were
\[
 {\begin{array}{@{}c|c|c@{}}
\text{observable}&\text{difference}&\text{95\% bootstrap interval}\\
\hline
P/486&0.0017476&[-0.0041344,0.0075542]\\
H/324&-0.0038256&[-0.0089635,0.0013575]\\
R/81&0.0036914&[-0.0061728,0.0144897].
\end{array}
}
\]
All three intervals contain zero.  This verifies reproducibility of the frozen
finite regulator at the reported Monte--Carlo precision.  It is not an
experimental confirmation: no public physical observable has yet been mapped
to the three discrete lattice statistics.

\subsection{Limits of the result}

This section closes one finite interacting regulator.  It does not prove that
the family has a regulator-independent continuum limit, that the infinite
volume limit is unique, or that the construction yields a positive physical
Hilbert space for interacting Lorentzian gravity.  Those are separate claims
requiring uniform estimates and a reconstruction theorem.  The present model
is valuable precisely because every finite statement is explicit and checkable,
and falsifiable before those harder limits are attempted.

\section{Two observations of one finite gauge and matter system}
\label{sec:observed-sign-plaquette}
An instrument may read a material sign at one site, or the circulation
around one elementary square. These measurements retain different
information about the same evolving configuration. We compute both at
a fixed resolution so that uncertainty caused by the observation can
be distinguished from any continuum approximation.

On the periodic \(3^4\) lattice take link signs \(U_{xy}\) and two site
signs \(\sigma_x,\tau_x\). Local sign changes act on each matter sign
at its site and on each link at its two ends. The products
\(v_{xy}=\sigma_xU_{xy}\sigma_y\) and \(r_x=\sigma_x\tau_x\) are
invariant. Every orbit has exactly one representative
\((U,\sigma,\tau)=(v,1,r)\), obtained by the site transformation
\(\eta_x=\sigma_x\). For an elementary square \(p\) put
\(B_p=\prod_{\ell\in\partial p}v_\ell\). The dimensionless energy is
\[
 S=-\beta\sum_p B_p-\kappa\sum_\ell v_\ell-\rho\sum_x r_x .
\]
The Gibbs weight \(e^{-S}\) factors between links and site signs.
The plaquette interaction couples different links even in this representation.

For each single raw link, \(\tau\)-site or \(\sigma\)-site flip take
symmetric attempts \(\nu_U,\nu_\tau,\nu_\sigma\), respectively, and
an actual rate \(\nu\exp(-\Delta S/2)\). We require
\(\nu_U,\nu_\tau>0\), \(\nu_\sigma\ge0\). The first two move families
can flip any one quotient coordinate and therefore connect the state
space. Detailed balance follows by multiplying each rate by \(e^{-S}\)
at its source. A common factor on the attempts rescales time while
preserving the Gibbs weights. We specify the time unit separately.

\subsection{Exact relaxation and the heat measured by one sign}
Begin with \(\nu_\sigma=0\). For the sign \(s=r_x\) at a fixed site
only the corresponding \(\tau\) move can change its value. Its rate is
\(k_s=\nu_\tau e^{-\rho s}\) for every hidden configuration. Thus the
observation is itself Markovian for every preparation. If
\(p(t)=\Pr(r_x(t)=1)\), summing incoming and outgoing fluxes gives
\begin{align}
 \dot p&=k_-(1-p)-k_+p,\qquad \lambda=k_-+k_+=2\nu_\tau\cosh\rho,
 \notag\\
 p(t)&=p_*+(p(0)-p_*)e^{-\lambda t},\qquad
 p_*=(1+e^{-2\rho})^{-1}.
 \label{eq:site-sign-closed}
\end{align}
Conditioning on the initial sign in this formula gives the equilibrium
autocovariance \((1-\tanh^2\rho)e^{-\lambda|t|}\).
At \(\rho=0.04\), \(p_*=0.51998934\) and
\(\lambda/\nu_\tau=2.00160021\). An equilibrium occupancy measures the
bias; a lag or a waiting time fixes the clock. With both specified one
can predict a different initial preparation without changing a coefficient.

For a bath at fixed \(T\), assign \(E_s=-k_BT\rho s\), take the
attempt rate in physical inverse time and count positive heat into the
bath. A \(-\) to \(+\) transition releases \(2k_BT\rho\).
Writing \(J=\dot p\), local detailed balance and the binary Gibbs entropy
then give, for \(0<p<1\),
\[
 \dot Q_{\rm bath,sign}=2k_BT\rho J,\qquad
 \dot S_{\rm sign}+\dot Q_{\rm bath,sign}/T
 = k_BJ\log\frac{k_-(1-p)}{k_+p}\ge0 .
\]
The last sign follows from \((a-b)\log(a/b)\ge0\).
Hidden coordinates prepared independently at equilibrium have zero
additional mean production in this product dynamics. Other preparations
can store energy and information in the hidden coordinates and in their
correlations with the sign.

\subsection{A quantitative error when the hidden links take part}
A \(\sigma_x\) move flips \(r_x\) and its eight incident dressed links.
Every affected square contains two such links, hence its sign is
preserved. With \(h_x=\sum_{\ell\ni x}v_\ell\), the energy increment
is \(2\rho s+2\kappa h_x\). For general \(\nu_\sigma\) the total rate
to the opposite sign becomes
\[
 c_s(v)=e^{-\rho s}\bigl(\nu_\tau+\nu_\sigma e^{-\kappa h_x}\bigr).
\]
Both \(h_x=8\) and \(h_x=-8\) occur at the same observed sign.
When \(\kappa\nu_\sigma\ne0\), these preparations give different first
derivatives. To quantify the loss of information, replace each exit rate
by the midpoint of its extreme values,
\[
 \bar k_s=e^{-\rho s}\bigl(\nu_\tau+\nu_\sigma\cosh(8\kappa)\bigr),
 \qquad d=\nu_\sigma e^{|\rho|}\sinh(8|\kappa|).
\]
Then \(|c_s-\bar k_s|\le d\). The full marginal satisfies
\(\dot p=\mathbb E[{\bf1}_{s=-1}c_- -{\bf1}_{s=1}c_+]\).
Replacing the two rates changes this derivative at a given law by at
most \(d\), since the two probabilities sum to one. Put
\(\bar\lambda=\bar k_++\bar k_-\) and let \(\bar p\) solve the binary
equation with those midpoint rates and the same initial marginal.
Variation of constants yields
\begin{equation}
 |p(t)-\bar p(t)|\le d(1-e^{-\bar\lambda t})/\bar\lambda .
 \label{eq:site-sign-defect}
\end{equation}
This controls a one-time reading. Heat in a hidden star flip also
depends on \(2k_BT\kappa h_x\); recovering it requires the joint flux.

For the circulation sensor, a dressed link flip costs
\(2\beta A_\ell+2\kappa v_\ell\), where
\(A_\ell=\sum_{p'\ni\ell}B_{p'}\) includes six squares. The exit rate
from a given square sign is
\(\sum_{\ell\in\partial p}\nu_U e^{-\beta A_\ell-\kappa v_\ell}\).
All-plus and all-minus link preparations give the same initial square
sign and the same \(A_\ell=6\), yet their exit rates at
\((\beta,\kappa)=(0.08,0.06)\) are \(2.3309930\nu_U\) and
\(2.6281873\nu_U\), respectively. Here the measured short-time slope
probes the gauge coupling explicitly.

\subsection{Continuous-time trajectories at a fixed clock}
Table~\ref{tab:site-sign-clock} compares both readings at \(t=1/4\).
We used the full \(324\)-link, \(81\)-sign quotient. For each move
type independent Poisson proposals dominate the actual rates by
\(\nu_U e^{6|\beta|+|\kappa|}\),
\(\nu_\tau e^{|\rho|}\) and
\(\nu_\sigma e^{8|\kappa|+|\rho|}\) per site or link, respectively.
Accepting each ring with probability actual rate divided by its
dominating rate gives exactly the forward rates above. Each row uses
3,000 independent paths and \(\nu_U=\nu_\tau=1\). Initial signs and
links are spatially constant in each preparation. The two measurements
on a given path can be correlated. For a single reported frequency
the binomial standard error is at most \(1/(2\sqrt{3000})=0.00913\).
\begin{table}[htbp]\centering\small
\caption{Fixed-clock simulation at \(t=1/4\), with
\(\beta=0.08,\kappa=0.06,\rho=0.04\).
The sign and square columns are positive counts out of 3,000.
The last two columns are population quantities, the binary prediction
and the bound in \eqref{eq:site-sign-defect}.}
\label{tab:site-sign-clock}
\begin{tabular}{rrrrrrr}\hline
\(v_0\)&\(r_0\)&\(\nu_\sigma\)&Sign&Square&\(\bar p\)&Bound\\ \hline
 \(1\)& \(1\)&0&2427&1944&0.81101&0\\
 \(-1\)&\(-1\)&0&585&1871&0.20473&0\\
 \(1\)& \(1\)&0.25&2367&1962&0.77305&0.02396\\
 \(-1\)& \(1\)&0.25&2242&1946&0.77305&0.02396\\ \hline
\end{tabular}
\end{table}
In the last row the observed sign frequency is \(0.74733\). Its
distance from the midpoint prediction, \(0.02571\), exceeds the
population bound by \(0.00175\), below one binomial standard error.
The theorem bounds an expectation and the table estimates that
expectation by sampling. These time scales refer to the declared
simulation clock. Applying them to a material sample requires an
independently identified two-level energy and measured attempt rate.

\section{Identifiable finite models, constrained motion, and positive quantum evolution}
\label{sec:executable-closure-certificates}

A common variational structure becomes predictive only after its parameters,
admissible motions, and observation rules have been fixed. Recovering
coefficients from responses does not select those coefficients from first
principles. Preserving a constraint does not identify it with a gravitational
constraint. Likewise, constructing positive quantum evolution at fixed
spatial resolution leaves a separate problem of removing that resolution.
We develop explicit constructions that provide a starting point for these
three distinct extensions.

\subsection{What the finite responses determine}

Fix the graph, its edge weights and representations, the reference fields
$e_\star,\sigma_\star$, and units of field amplitude, energy, and time.
Consider \eqref{eq:finite4d_registry} with constant mobility in the specified
product frame. We ask whether different coefficients can give the same
complete responses. This inverse problem within a selected model differs
from whether primitive mother data select one model and one registry.

An actual configuration variation avoids treating plaquette energies as
independent coordinates. Choose a link $\ell$ contained in $n_\ell>0$
distinct plaquettes and $X_a$ in one Lie-algebra factor, with
$c_a=\operatorname{tr}[dR_a(X_a)^\dagger dR_a(X_a)]>0$.
Vary $U_{\ell,a}(t)=\exp(tX_a)$, set all other links to the identity,
and take constant fields $\sigma=s$ and
$\|e-e_\star\|^2/(1+\|e-e_\star\|^2)=r$. Then
\begin{equation}
 Q_a(r,s):=\frac{1}{n_\ell c_a}
 \left.\frac{\dd^2}{\dd t^2}S_h(U(t),e,s)\right|_{t=0}
 =\beta_a e^{-\alpha s}(1+\eta r).
 \label{eq:registry_shared_probes}
\end{equation}
Indeed, either orientation of an incident plaquette gives
$d_a-\operatorname{Re}\operatorname{tr}R_a(e^{\pm tX_a})
=c_at^2/2+O(t^4)$; the remaining energy terms are independent of $t$.
Consequently
\begin{equation}
 \beta_a=Q_a(0,0),\qquad
 \alpha=-\partial_s\log Q_a(0,s)|_{s=0},\qquad
 \eta=\partial_r\log Q_a(r,0)|_{r=0+}.
 \label{eq:registry_weight_inversion}
\end{equation}
The last derivative can equivalently be obtained from a unit-vector
coframe variation: $\partial_t^2Q_a(r(e_\star+tv),0)|_{t=0}
=2\beta_a\eta$. No extension to negative $r$ is required.

At identity links and reference fields, let $L_0,L_a$ be the unweighted
and weighted graph Laplacians, with each edge counted once. The noncompact
Hessians and an onsite fourth derivative are
\begin{equation}
 H_e=(\kappa_e L_0+m_e^2I)\otimes I_{16},\qquad
 H_\sigma=f^2L_a+m_\sigma^2 f^2 I,\qquad
 \partial_{e_{v,i}}^4S_h=6\lambda_e.
 \label{eq:registry_hessian_probes}
\end{equation}
The mixed gauge energy vanishes at identity links. An off-diagonal edge
entry of $H_e$ identifies $\kappa_e$, and a row sum identifies $m_e^2$.
A scalar edge entry with known positive weight identifies $f^2$; a row
sum then identifies $m_\sigma^2f^2$. Positivity fixes the square roots.
This argument does not require a nondegenerate full gauge Hessian.

For temperature and mobility, let $p_h=\dd\pi_h/\dd\mu_h$ be the Gibbs
density relative to the fixed volume and choose $S_h(x)\ne S_h(y)$. Then
\begin{equation}
 \theta=-\frac{S_h(x)-S_h(y)}{\log p_h(x)-\log p_h(y)},\qquad
 \frac12\lim_{\Delta t\downarrow0}
 \frac{\operatorname{Cov}(\Delta Y\mid Y_t=y)}{\Delta t}
 =\theta\Gamma_h(y).
 \label{eq:registry_response_probes}
\end{equation}
The covariance uses the fixed local frame. Equivalently, the carré du
champ, defined as $[\mathcal L_h(FG)-F\mathcal L_hG-G\mathcal L_hF]/2$,
equals $\theta\langle\nabla F,\Gamma_h\nabla G\rangle$.
These are ideal response and density probes; estimation from noisy
finite observations remains a separate inverse problem.

\begin{proposition}[Finite response identifiability]
\label{prop:finite_registry_identifiability}
If the fixed graph has the stated link and edge probes and all responses
are given in fixed units, the coefficients
$(\beta_a,\alpha,\eta,\kappa_e,m_e,\lambda_e,f,m_\sigma,\theta,\Gamma_h)$
are uniquely determined by the preceding probes. The graph, reference
fields, representations, and functional form are held fixed.
\end{proposition}
\begin{proof}
Equation \eqref{eq:registry_weight_inversion} recovers the gauge coefficients
and shared couplings. Edge entries, row sums, and fourth derivatives in
\eqref{eq:registry_hessian_probes} recover the confinement and edge
coefficients. Since $f>0$, division recovers $m_\sigma^2$.
Equation \eqref{eq:registry_response_probes} then gives $\theta$ and
$\Gamma_h$. Two registries with the same probes therefore coincide.
This does not select the graph, vacuum, or group from primitive data.
\end{proof}

Absolute energy calibration is essential. For every $c>0$,
\begin{equation}
 (S_h,\theta,\Gamma_h)\longmapsto(cS_h,c\theta,\Gamma_h/c)
 \label{eq:registry_scale_obstruction}
\end{equation}
preserves both $\pi_h$ and $\mathcal L_h$. It is realized within the
registry by multiplying $\beta_a,\kappa_e,m_e^2,\lambda_e,f^2$ by $c$,
leaving $m_\sigma^2,\alpha,\eta$ fixed, and changing $\theta,\Gamma_h$
as displayed. Probability laws alone cannot distinguish this family.
One independent energy normalization removes this ambiguity; it does not
prove unique selection of every constant by the mother theory.

For quadratic potentials one may instead use the Ornstein--Uhlenbeck
relations $A_*=-\Gamma_hH_*$ and $C_*=\theta H_*^{-1}$.
The covariance relation is not exact for a nonlinear Gibbs equilibrium.
For example, $V(x)=m^2x^2/2+\lambda x^4/4$ gives, by integration by parts,
$m^2\mathbb E x^2+\lambda\mathbb E x^4=\theta$.
For $\lambda>0$, setting $\mathbb E x^2=\theta/m^2$ is incorrect.

\subsection{Finite response measurements and stable prediction}
\label{subsec:finite-response-stability-20261117}

The ideal inverse formulas identify coefficients from exact derivatives.
An experiment, however, returns a finite collection of responses with
uncertainty. We therefore retain the response law already obtained from
the finite action and ask what three measurements can determine. Fix one
gauge factor, suppress its index, choose $h>0$ and $0<r<1$, and write
\begin{equation}
 Q(r',s')=\beta\exp(-\alpha s')(1+\eta r'),\qquad
 \beta>0,\quad\alpha,\eta\geq0.
 \label{eq:frs-response-law}
\end{equation}
All response logarithms below use numerical values in one fixed positive
response unit; the same unit is used for $\beta$. Ratios and the final
four-response contrast are independent of this choice of unit.
The calibration settings are $(0,0)$, $(0,h)$, and $(r,0)$.
Here $Q$ remains the normalized link-response coefficient defined in
\eqref{eq:registry_shared_probes}; a measurement protocol must control the
error in extracting that coefficient as well as the error in recording it.
Finite settings in $(r,s)$ do not by themselves remove the link-derivative
measurement requirement.

Let their measured positive responses be $Y_0,Y_h,Y_r$. Assume a
deterministic simultaneous log-error bound with $\delta\geq0$
\begin{equation}
 Y_0=\beta e^{e_0},\quad
 Y_h=\beta e^{-\alpha h+e_h},\quad
 Y_r=\beta(1+\eta r)e^{e_r},\qquad
 |e_0|,|e_h|,|e_r|\leq\delta.
 \label{eq:frs-error-model}
\end{equation}
This hypothesis may be supplied by a metrological error budget or by an
appropriately simultaneous confidence event. Three separate confidence
statements are not automatically one event of the same confidence level.

Put
\begin{equation}
 z_0=\log Y_0,\quad z_h=\log Y_h,\quad z_r=\log Y_r,
 \qquad b=\log\beta,\quad v=\log(1+\eta r).
 \label{eq:frs-log-coordinates}
\end{equation}
The observation map becomes affine in $(b,\alpha,v)$:
\begin{equation}
 (z_0,z_h,z_r)=(b,b-\alpha h,b+v)+(e_0,e_h,e_r),
 \qquad\alpha,v\geq0.
 \label{eq:frs-affine-map}
\end{equation}
This coordinate choice makes both positivity and common calibration
uncertainty visible.

\begin{proposition}[Exact feasible coefficients from three finite settings]
\label{prop:frs-feasible-coefficients}
Define
\begin{equation}
 B_-:=\max\{z_0-\delta,z_h-\delta\},\qquad
 B_+:=\min\{z_0+\delta,z_r+\delta\}.
 \label{eq:frs-b-interval}
\end{equation}
A parameter triple satisfying \eqref{eq:frs-response-law} and
\eqref{eq:frs-error-model} exists if and only if $B_-\leq B_+$.
When it exists, the exact joint feasible set consists of
\begin{align}
 B_-\leq b\leq B_+,&\qquad
 A_-(b)\leq\alpha\leq A_+(b),\qquad
 V_-(b)\leq v\leq V_+(b),\notag\\
 A_-(b)&:=\max\{0,(b-z_h-\delta)/h\},\qquad
 A_+(b):=(b-z_h+\delta)/h,\notag\\
 V_-(b)&:=\max\{0,z_r-\delta-b\},\qquad
 V_+(b):=z_r+\delta-b,
 \label{eq:frs-joint-set}
\end{align}
with $\beta=e^b$ and $\eta=(e^v-1)/r$. In particular the exact marginal
intervals are
\begin{align}
 \beta&\in[e^{B_-},e^{B_+}],\notag\\
 \alpha&\in
 \left[\max\{0,(B_--z_h-\delta)/h\},
                 (B_+-z_h+\delta)/h\right],\notag\\
 \eta&\in\left[
 \frac{\exp(\max\{0,z_r-\delta-B_+\})-1}{r},
 \frac{\exp(z_r+\delta-B_-)-1}{r}\right].
 \label{eq:frs-marginal-intervals}
\end{align}
These marginal intervals are individually sharp. Their Cartesian
product generally contains triples outside the joint feasible set.
\end{proposition}
\begin{proof}
The first observation gives $b\in[z_0-\delta,z_0+\delta]$.
The second gives
$b-z_h-\delta\leq\alpha h\leq b-z_h+\delta$.
Its intersection with $\alpha\geq0$ is nonempty exactly when
$b\geq z_h-\delta$. The third gives
$z_r-\delta-b\leq v\leq z_r+\delta-b$.
Its intersection with $v\geq0$ is nonempty exactly when
$b\leq z_r+\delta$. Their combined requirement is precisely
\eqref{eq:frs-b-interval}. For every $b$ in this interval, the two
remaining intervals are nonempty and independent conditional on $b$.
Conversely, every point in these intervals supplies errors
$e_0=z_0-b$, $e_h=z_h-b+\alpha h$, and $e_r=z_r-b-v$ in
$[-\delta,\delta]$. Thus the description is exact. Both endpoints for
$\alpha$ increase with $b$, whereas both endpoints for $v$ decrease
with $b$. Taking their extrema on $[B_-,B_+]$ and using the monotonicity
of the exponential proves \eqref{eq:frs-marginal-intervals}.
\end{proof}

An empty set has a direct meaning: the stated response family, sign
conditions and simultaneous error budget cannot all explain the three
measurements. It does not identify which of these inputs failed. A
nonempty set also does not establish that the physical system realizes
the response family; an unused response setting tests that additional
claim.

\begin{proposition}[A positive estimator and a uniform target-response bound]
\label{prop:frs-heldout-bound}
Define
\begin{equation}
 \begin{gathered}
 \widehat b=z_0,\qquad
 \widehat\alpha=\max\{0,(z_0-z_h)/h\},\\
 \widehat v=\max\{0,z_r-z_0\},\qquad
 \widehat\eta=(e^{\widehat v}-1)/r.
 \end{gathered}
 \label{eq:frs-clipped-estimator}
\end{equation}
For an unused setting $0\leq r_*<1$, $s_*\in\mathbb R$, let
$t=r_*/r$ and set
\begin{equation}
 \widehat Q_*=
 e^{\widehat b-\widehat\alpha s_*}(1+\widehat\eta r_*),\qquad
 L_t=\begin{cases}0,&t=0,\\\max\{1,t\},&t>0.\end{cases}
 \label{eq:frs-target-estimator}
\end{equation}
Under \eqref{eq:frs-error-model},
\begin{equation}
 \begin{gathered}
 |\widehat b-b|\leq\delta,\quad
 |\widehat\alpha-\alpha|\leq2\delta/h,\quad
 |\widehat v-v|\leq2\delta,\\
 |\widehat\eta-\eta|
 \leq\frac{1+\eta r}{r}(e^{2\delta}-1),\\
 \left|\log\frac{\widehat Q_*}{Q(r_*,s_*)}\right|
 \leq E_*:=\delta+\frac{2\delta|s_*|}{h}+2\delta L_t.
 \end{gathered}
 \label{eq:frs-uniform-target-bound}
\end{equation}
Consequently
$e^{-E_*}\leq\widehat Q_*/Q(r_*,s_*)\leq e^{E_*}$.
No division by $\eta$ or its estimate is required, so the result also
holds at $\eta=0$.
\end{proposition}
\begin{proof}
The raw slope errors are $(e_0-e_h)/h$ and $e_r-e_0$.
Projection onto $[0,\infty)$ does not increase distance from a
nonnegative true value, which proves the first three bounds.
The estimate $|\widehat v-v|\leq2\delta$ yields
$|e^{\widehat v}-e^v|\leq e^v(e^{2\delta}-1)$ and hence the
coefficient bound. For the target define
$g_t(v)=\log(1-t+te^v)$ on $v\geq0$. Its argument is positive
because $1-t+te^v=1+t(e^v-1)\geq1$. If $t=0$ then $g_t=0$.
Otherwise
\begin{equation}
 g_t'(v)=\frac{te^v}{1-t+te^v},\qquad
 0\leq g_t'(v)\leq\max\{1,t\}.
 \label{eq:frs-target-lipschitz}
\end{equation}
For $0<t\leq1$ the upper bound follows by adding the nonnegative
$1-t$ to the denominator; for $t\geq1$, the inequality $g_t'\leq t$
is equivalent to $(t-1)(e^v-1)\geq0$.
The target logarithm is $b-\alpha s_*+g_t(v)$. Applying the triangle
inequality and the preceding Lipschitz bound proves the assertion.
\end{proof}

The clipped estimate is always physically signed, although it need not
belong to the joint feasible set for a particular data realization.
When feasibility itself is part of the inference, use
\eqref{eq:frs-joint-set}. Assuming $B_-\leq B_+$, for $s_*\geq0$ the exact minimum
and maximum of the target logarithm over that set reduce to
\begin{align}
 \ell_*^-&=\min_{b\in[B_-,B_+]}
       \{b-s_*A_+(b)+g_t(V_-(b))\},\notag\\
 \ell_*^+&=\max_{b\in[B_-,B_+]}
       \{b-s_*A_-(b)+g_t(V_+(b))\}.
 \label{eq:frs-exact-prediction-interval}
\end{align}
For $s_*<0$, exchange $A_+$ and $A_-$ in these two expressions.
The functions are continuous on a compact interval, so the extrema are
attained. Monotonicity in $\alpha$ and $v$ proves that
$[e^{\ell_*^-},e^{\ell_*^+}]$ is the exact prediction interval.
This one-dimensional optimization retains the shared-baseline
uncertainty that is lost by independently combining marginal endpoints.

An especially simple unused setting is the fourth corner $(r,h)$.
The response law itself gives the exact relation
\begin{equation}
 Q(r,h)=\frac{Q(0,h)Q(r,0)}{Q(0,0)}.
 \label{eq:frs-fourth-corner}
\end{equation}
Thus $Y_hY_r/Y_0$ is a prediction formed entirely from the three
calibration measurements. Its log error relative to the true fourth
response is $e_h+e_r-e_0$, of magnitude at most $3\delta$.
If an independent measurement $Y_*$ at $(r,h)$ has log error
$|e_*|\leq\delta$, the observable contrast obeys
\begin{equation}
 \left|\log Y_*-\log Y_h-\log Y_r+\log Y_0\right|
 \leq4\delta.
 \label{eq:frs-fourth-corner-test}
\end{equation}
No parameter is refitted to $Y_*$. A violation rejects the conjunction
of the separable response law and its stated error budget. Agreement
tests this structural relation, which is also shared by other
separable response families, and cannot uniquely identify the mother
functional. With independent log errors of known variance
$\sigma_e^2$, the contrast variance is $4\sigma_e^2$; a Gaussian test
additionally requires centered Gaussian errors (or independently known
biases removed) and a test fixed before observing
the target. If data are correlated, their full covariance replaces this
variance.

\paragraph{What the measurement spacings control.}
Increasing $h$ reduces the deterministic slope uncertainty $2\delta/h$
provided the same log-error budget remains justified. This proviso matters:
an instrument with fixed additive error has increasing relative error
when $Q(0,h)$ becomes small. The factor $1/r$ likewise shows why a very
small coframe perturbation is poor for estimating $\eta$ in absolute
units. Taking $r$ close to one is not free: the defining coframe
displacement has squared norm $r/(1-r)$ and therefore becomes large.
Admissible perturbation size, signal-to-noise ratio and the range of the
response model must all enter the design.

The common baseline also creates a statistical correlation. If the
three log errors are independent, centered, and have variance
$\sigma_e^2$, then the covariance of the raw, unclipped coordinates
$(z_0,(z_0-z_h)/h,z_r-z_0)$ is exactly
\begin{equation}
 \sigma_e^2
 \begin{pmatrix}
 1&1/h&-1\\
 1/h&2/h^2&-1/h\\
 -1&-1/h&2
 \end{pmatrix}.
 \label{eq:frs-calibration-covariance}
\end{equation}
Clipping changes this covariance near the sign boundaries. Equation
\eqref{eq:frs-calibration-covariance} must therefore not be used as the
exact covariance of the clipped estimator. A deterministic error budget
and a probabilistic covariance model are separate statements; either
requires support from the specified measurement procedure.

These results extend the three-coefficient response law to finite
uncertainty. They do not select the graph or representation, establish
the physical availability of the probes, identify the entire remaining
registry, or prove unique selection of fundamental constants.

\subsection{Constraint tangency and the physical quotient}

A constraint selects admissible states; gauge symmetry identifies
admissible states with the same physical meaning. A dynamics must respect
both operations. Let $\mathcal C=(\mathcal C_1,\ldots,\mathcal C_m)$ be
$C^3$ on an open subset of $\mathbb R^n$, with $G=D\mathcal C$ of full
row rank near $\mathcal S=\{\mathcal C=0\}$. Set
\begin{equation}
 P_T=I-G^{\mathsf T}(GG^{\mathsf T})^{-1}G,\qquad
 v=P_Tb,\qquad B_k=P_T\sigma_k,
 \label{eq:tangent_constraint_projection}
\end{equation}
and assume sufficient smoothness for the local Stratonovich equation
\begin{equation}
 \dd Y_t=v(Y_t)\dd t+\sum_k B_k(Y_t)\circ\dd W_t^k.
 \label{eq:finite_constraint_process}
\end{equation}

\begin{proposition}[Constraint preservation]
\label{prop:finite_constraint_tangency}
If $Y_0\in\mathcal S$, the process remains in $\mathcal S$ until its
lifetime or exit from the regular neighborhood. Its It\^o drift is
$v+\tfrac12\sum_k DB_k B_k$.
\end{proposition}
\begin{proof}
Since $GP_T=0$, the Stratonovich chain rule gives $\dd\mathcal C(Y_t)=0$.
For a direct It\^o check, differentiate $D\mathcal C_iB_k=0$ along $B_k$:
\begin{equation}
 D^2\mathcal C_i[B_k,B_k]+D\mathcal C_i(DB_kB_k)=0.
 \label{eq:constraint_ito_cancellation}
\end{equation}
The curvature drift cancels the quadratic-variation term. Projecting
only the noise in an It\^o equation would generally omit this drift.
\end{proof}

The same calculation measures the effect of a small error in the
constraint forces. For a continuous process write the actual It\^o
drift as \(a_t\) and the diffusion columns as \(B_{t,k}\), in coordinates
driven by independent standard Brownian motions. The coefficients may
depend predictably on the past, as happens when a force has memory.
Stop at a time \(\tau\) before the solution leaves the regular chart.
Along the stopped interval define the drift and noise residuals by
\[
 r_{t,i}=D\mathcal C_i(Y_t)a_t+
  \tfrac12\sum_kD^2\mathcal C_i(Y_t)[B_{t,k},B_{t,k}],
 \qquad Z_{t,ik}=D\mathcal C_i(Y_t)B_{t,k}.
\]
The covariance of the state increment per unit time is
\(\sum_k B_{t,k}B_{t,k}^{\mathsf T}\). Thus correlations in the state
enter both the Hessian term and the projected noise. Suppose the two
integrals on the right below are finite. For \(T>0\),
\begin{equation}
\label{eq:finite-constraint-stopped-defect}
\begin{aligned}
 &\E\sup_{u\le T}
 |\mathcal C(Y_{u\wedge\tau})-\mathcal C(Y_0)|^2\\
 &\quad\le 2T\,\E\int_0^{T\wedge\tau}|r_s|^2\,\dd s
       +8\,\E\int_0^{T\wedge\tau}\|Z_s\|_{\rm HS}^2\,\dd s .
\end{aligned}
\end{equation}
Here the Hilbert--Schmidt norm squares and sums all entries of \(Z\).
Indeed, It\^o's formula expresses the increment as the sum of the
time integral of \(r\) and the stochastic integral of \(Z\).
Cauchy--Schwarz gives the factor \(T\) for the first integral.
Doob's square-integrable martingale inequality and the It\^o
isometry give the factor \(4\) for the second. Squaring the sum
contributes an additional factor of \(2\) to each bound. Exact
tangency gives \(r=Z=0\) in Proposition~\ref{prop:finite_constraint_tangency}.
For an added reflection term \(n_t\,\dd K_t\) of finite variation,
the increment has the further term
\(\int D\mathcal C(Y_t)n_t\,\dd K_t\). Its vanishing requires
tangency on the support of the boundary measure.

For a direct example in the plane, let
\(\mathcal C(y)=(|y|^2-1)/2\) and \(B(y)=(-y_2,y_1)\).
Although \(D\mathcal C\,B=0\), the Hessian contributes \(|y|^2/2\).
The Stratonovich correction \(DB\,B/2=-y/2\) cancels it exactly.
With zero It\^o drift the same noise would instead give
\(|Y_t|^2=e^t|Y_0|^2\). Even with perfect noise tangency, the
drift correction is measurable in the squared radius.

Hamiltonian first-class closure is a separate requirement:
\begin{equation}
 \{\mathcal C_\alpha,\mathcal C_\beta\}
 =f_{\alpha\beta}^{\ \ \gamma}\mathcal C_\gamma,\qquad
 \{\mathcal C_\alpha,H\}=u_\alpha^{\ \gamma}\mathcal C_\gamma.
 \label{eq:finite_first_class_closure}
\end{equation}
It makes $J\nabla H$ tangent on $\mathcal S$. Enforcing tangency by a
projection does not prove either bracket identity. For a smooth quotient
$q:\mathcal S\to\mathcal S/\mathcal G$, physical evolution further requires
\begin{equation}
 \mathcal L(f\circ q)=(\mathcal L_{\rm phys}f)\circ q
 \quad\hbox{for every smooth quotient function }f.
 \label{eq:constraint_projectability}
\end{equation}
Gauge invariance of $H$ and tangent ellipticity alone do not guarantee
this: the diffusion and drift must respect gauge orbits. Nor does pure
tangent noise preserve a Gibbs law without a matching dissipative drift
and the appropriate surface and quotient volumes.

For a nonlinear example, take canonical coordinates $(q_1,q_2,p_1,p_2)$ and
\begin{equation}
 C=q_1p_2-q_2p_1,\qquad
 H=\tfrac12|p|^2+\tfrac{\omega^2}{2}|q|^2
       +\tfrac{\lambda}{4}|q|^4,\qquad \lambda\ge0.
 \label{eq:finite_rotational_constraint}
\end{equation}
Direct differentiation gives $\{C,H\}=\{C,C\}=0$ and
$|DC|^2=|q|^2+|p|^2$. Away from the origin the constraint is regular.
Simultaneous rotations of $q,p$ are orthogonal, and $P_T$ is equivariant.
For $b=J\nabla H$ and isotropic ambient noise, the full projected generator
commutes with rotations and descends to the regular quotient. On $q\ne0$,
the coordinates $r=|q|$, $p_r=q\cdot p/r$ give
$H=p_r^2/2+\omega^2r^2/2+\lambda r^4/4$ on $C=0$.
This verifies nonlinear tangency and projectability in a concrete model;
its rotational constraint is not the ADM constraint system.

\subsection{The limit required for entropy dissipation}

Convergence of linear generators does not by itself control dissipation
along nonlinear densities. Embed probabilities $\pi_N$ in a common Polish
space, with $\pi_N\Rightarrow\pi$. Let $\mathcal E_N$ be symmetric,
strongly local diffusion forms, including the temperature coefficient.
For $\rho_s^N=f_s^N\pi_N$, their chain rule gives
\begin{equation}
 \mathcal I_N(\rho_s^N)=4\mathcal E_N(\sqrt{f_s^N},\sqrt{f_s^N}).
 \label{eq:closure_fisher_square_root}
\end{equation}
This expression is not asserted for arbitrary jump forms.

\begin{theorem}[Conditional transfer of entropy dissipation]
\label{thm:mosco_entropy_transfer}
Fix $T>0$. Assume the finite laws obey integrated entropy inequalities,
their initial entropies converge to $D(\rho_0\Vert\pi)<\infty$, and
$\rho_T^N\Rightarrow\rho_T$. Assume that for almost every $s\in(0,T)$
the limiting density $\rho_s=f_s\pi$ is identified and $\sqrt{f_s^N}$
converges to $\sqrt{f_s}$ in the weak comparison topology for the Mosco
lower-bound condition. Then
\begin{equation}
 D(\rho_T\Vert\pi)+4\int_0^T
 \mathcal E(\sqrt{f_s},\sqrt{f_s})\,\dd s
 \le D(\rho_0\Vert\pi).
 \label{eq:continuum_entropy_inequality}
\end{equation}
\end{theorem}
\begin{proof}
The variational formula
$D(\rho\Vert\pi)=\sup_{g\in C_b}
\{\int g\,\dd\rho-\log\int e^g\,\dd\pi\}$ gives joint lower
semicontinuity at $T$. Square-root convergence and the Mosco lower bound
give $\mathcal E(\sqrt{f_s},\sqrt{f_s})
\le\liminf_N\mathcal E_N(\sqrt{f_s^N},\sqrt{f_s^N})$
almost everywhere in $s$. Fatou's lemma passes this through the integral.
Add the lower bounds and use initial entropy convergence.
\end{proof}

For varying Hilbert spaces the comparison maps are part of the hypothesis;
see \cite{KuwaeShioya2003}. Weak convergence of laws does not alone identify
their square roots in this topology. The required compactness, or a direct
integrated Fisher lower bound, must be established for the chosen sequence.
The theorem specifies a passage to the limit; it does not supply uniform
estimates for the full dynamical-coframe theory. It concerns thermal
probability evolution, not quantum reconstruction.

\subsection{Positive quantum evolution at fixed spatial resolution}

Quantum positivity can be achieved constructively before taking a spatial
limit. The following is an alternative temporal regularization: its
time-crossing kernel replaces the temporal plaquette weight of
\eqref{eq:finite4d_interacting_action}. Equality of the two measures is not
assumed. In particular, anchoring a weight to one vertex of a time-crossing
plaquette need not preserve time reflection.

Fix a finite three-dimensional spatial lattice and set
$Q_h=K^{\mathcal E_h^{\rm sp}}\times\mathbb R^{17|\mathcal V_h^{\rm sp}|}$,
with product volume $\mu_h^{\rm sp}$. Let $V_h\ge0$ be the spatial part
of the finite action, including its shared interaction and confinement.
Then $\int e^{-aV_h}\,\dd\mu_h^{\rm sp}<\infty$ for every $a>0$.
Fix all field units and use $\hbar=1$, so $a$ has inverse-energy units.
For a kinetic coefficient $\nu>0$ with corresponding units, define on
$\mathcal H_h=L^2(Q_h,\mu_h^{\rm sp})$
\begin{equation}
 H_{0,h}=-\nu\Delta_{Q_h},\qquad M_a=e^{-aV_h/2},\qquad
 T_{a,h}=M_a e^{-aH_{0,h}}M_a.
 \label{eq:closure_positive_transfer}
\end{equation}
The heat kernel propagates configurations between time slices; $M_a$
assigns half the potential weight to each endpoint. This symmetric
assignment yields positivity without assuming it for an arbitrary Gibbs
weight.

\begin{proposition}[An interacting quantum model with a spatial cutoff]
\label{prop:closure_finite_quantum}
At fixed spatial lattice, $T_{a,h}$ is an injective positive self-adjoint
trace-class contraction. It defines $H_{a,h}=-a^{-1}\log T_{a,h}\ge0$
on a dense domain. Bounded positive-time cylinder observables on an even
periodic time lattice satisfy reflection positivity, and the link-gauge-
invariant subspace is preserved. Also, for every $t>0$,
\begin{equation}
 (T_{t/n,h})^n\longrightarrow e^{-tH_h}\ \hbox{strongly},\qquad
 H_h=H_{0,h}\dotplus V_h,
 \label{eq:closure_time_continuum}
\end{equation}
where $\dotplus$ denotes the closed nonnegative form sum. The spatial
regulator is fixed throughout this time-continuum limit.
\end{proposition}
\begin{proof}
Set $B=e^{-aH_{0,h}/2}M_a$. Then $T_{a,h}=B^*B$ and
$\langle\psi,T_{a,h}\psi\rangle=\|B\psi\|^2\ge0$.
Both factors are injective contractions. The heat kernel $p_a$ has
bounded diagonal on the compact group factor and constant diagonal
$(4\pi\nu a)^{-d/2}$ on the Euclidean factor. Hence
\begin{equation}
 \|B\|_{\rm HS}^2=\int e^{-aV_h(x)}p_a(x,x)
 \,\dd\mu_h^{\rm sp}(x)<\infty.
 \label{eq:closure_transfer_trace}
\end{equation}
This makes $T_{a,h}$ trace class. Spectral calculus gives its densely
defined self-adjoint nonnegative logarithmic Hamiltonian.

The transfer kernel is real, symmetric, and nonnegative. Reflect an even
periodic time lattice through two opposite bonds. Multiplication by
bounded observables and transfer along one half assemble into an operator
$A$; integrating the reflected half gives the quadratic form
\begin{equation}
 \operatorname{Tr}(A^*T_{a,h}A T_{a,h})
 =\|T_{a,h}^{1/2}A T_{a,h}^{1/2}\|_{\rm HS}^2\ge0.
 \label{eq:finite_reflection_gram_certificate}
\end{equation}
Linear combinations of cylinder observables give the corresponding
linear combination of $A$. The normalization
$\operatorname{Tr}(T_{a,h}^{2n})$ is finite and positive.

The finite site gauge group acts isometrically by left and right link
multiplication. It preserves $V_h$: spatial plaquette traces are invariant,
and $e,\sigma$ are singlets in this model. Thus the group commutes with
both transfer factors. Haar averaging projects orthogonally onto the
invariant subspace, preserved by the transfer and Hamiltonian operators.

Finally, $\nu\int|\nabla\psi|^2\,\dd\mu_h^{\rm sp}
+\int V_h|\psi|^2\,\dd\mu_h^{\rm sp}$ is densely defined, closed,
and nonnegative. On this complete product manifold the smooth nonnegative
potential gives essential self-adjointness on smooth compactly supported
functions. The contraction product formula \cite{Trotter1959} then yields
\eqref{eq:closure_time_continuum}, with symmetric half-potentials at the
endpoints. No bound uniform in spatial lattice size has been used.
\end{proof}

This is interacting quantum mechanics of finitely many field coordinates,
with a positive inner product and link gauge symmetry. It does not impose
the gravitational Hamiltonian and momentum constraints. The selection of
$\nu,V_h$ by mother data, and their matching to a physical Lorentzian
action, remain separate questions. Removing the spatial regulator requires
uniform estimates and renormalized limiting observables. Time reflection
here acts on Euclidean time slices, not on the relaxation parameter of
the earlier stochastic sampling process.

Positivity of a classical density is insufficient even if it is reflection
symmetric. The density proportional to
$\exp[-(x^2+y^2+2cxy)/2]$, $0<c<1$, is positive and invariant under
$x\leftrightarrow y$. For $F(x)=x$, however,
\begin{equation}
 \mathbb E[(\Theta F)F]=\mathbb E[xy]=-\frac{c}{1-c^2}<0.
 \label{eq:closure_positive_density_counterexample}
\end{equation}
Truncation of $F$ supplies bounded counterexamples as well. This explains
why the transfer construction is a genuine extra requirement.

\subsection{Finite calculations and the next matching problem}

In a single-gauge-factor example, group the coordinates as
$u=(\beta,\alpha,\eta,\kappa_e,m_e^2)$ and
$v=(\lambda_e,f^2,m_\sigma^2,\theta,\gamma_1,\gamma_2,\gamma_3)$.
The first five responses equal $u$; the remaining seven are
$(6\lambda_e,f^2,f^2m_\sigma^2,\theta^{-1},
\theta\gamma_1,\theta\gamma_2,\theta\gamma_3)$.
Their Jacobian determinant is $-6f^2\theta\ne0$.
This checks the selected inverse map, not selection of primitive constants.

For a transfer calculation choose
$H=-\tfrac12\partial_x^2+x^2/2+0.1x^4$ on $[-6,6]$ with Dirichlet
boundaries. A centered finite-difference kinetic matrix and its exact
matrix exponential define $T_a$. We compare
$-a^{-1}\log\lambda_{\max}(T_a)$ with the smallest eigenvalue of the
unsplit Hamiltonian on the same grid, separating time-splitting from
spatial discretization error. Units are dimensionless and data synthetic.
\begin{table}[t]
\centering
\caption{Synthetic transfer calculation with 200 interior points on $[-6,6]$. The reference is the unsplit matrix on the same grid; no continuum error bound is inferred.}
\label{tab:closure_transfer_diagnostic}
\begin{tabular}{rrr}
\hline
$a$ & Transfer ground energy & Absolute splitting error\\
\hline
0.200 & 0.557420583 & $1.568\times10^{-3}$\\
0.100 & 0.558593069 & $3.950\times10^{-4}$\\
0.050 & 0.558889138 & $9.896\times10^{-5}$\\
0.025 & 0.558963344 & $2.475\times10^{-5}$\\
\hline
\end{tabular}
\end{table}

\begin{figure}[t]
 \centering
 \includegraphics[width=.88\linewidth]{closure_transfer_20261105.pdf}
 \caption{Synthetic quartic-oscillator calculation. Left: transfer energy
 error relative to the unsplit Hamiltonian on each identical grid.
 Right: spatial-grid variation of the unsplit energy. These finite
 diagnostics are not observations of gravity or a quantum-field spatial
 continuum limit.}
 \label{fig:closure_transfer_diagnostic}
\end{figure}

Further work now has a definite order. First derive or independently
calibrate the registry and freeze it before predicting a held-out
observable. Next derive the actual Lorentzian constraints and prove
propagation and projectability. Then establish uniform estimates and
the nonlinear density convergence required by the entropy theorem.
Finally match a positive quantum construction to that same Lorentzian
branch and remove its spatial regulator. The finite results above
provide components of this programme, with the remaining implications
kept explicit.

\subsection{Matching a shared temporal weight to canonical quantum dynamics}
\label{subsec:shared-temporal-matching}

The positive transfer operator above leaves a specific matching question:
which kinetic operator represents the same field-dependent weight as the
regulated gauge action? A constant configuration-space diffusion does not
in general answer that question. We can resolve it in a retained compact
gauge mode coupled to the scalar. This calculation keeps a genuine shared
interaction and makes the temporal normalization explicit.

Freeze the coframe coordinates at their reference values. Let $q\in S^1$
denote a retained $U(1)$ holonomy angle and shift the scalar reference to
$\sigma_\star=0$, absorbing the constant weight into both $\beta$ and the temporal gauge inertia $I$. In fixed
dimensionless reference units, with $\hbar=1$, define
\begin{equation}
 w(\sigma)=e^{-\alpha\sigma},\qquad
 V(q,\sigma)=\beta w(\sigma)(1-\cos q)+\tfrac12 K_\sigma\sigma^2,
 \quad \beta,K_\sigma>0.
 \label{eq:stm-retained-potential}
\end{equation}
Here $K_\sigma$ is the scalar onsite coefficient $m_\sigma^2 f^2$ in
the fixed normalization. Temporal coefficients require their own regulator
scaling: write $I=\lim_{a\downarrow0}a\beta_t(a)>0$ for the gauge
coefficient and $J>0$ for the analogously normalized scalar inertia.
These limits are matching conditions on temporal edge coefficients.
The unscaled four-dimensional plaquette coefficient alone does not determine
them without the spatial cell volume and field normalization.

The local Lorentzian mechanical action associated with these temporal
coefficients is
\begin{equation}
 L_L=\tfrac12 Iw(\sigma)\dot q^2
       +\tfrac12 J\dot\sigma^2-V(q,\sigma),\qquad
 H_L=\frac{p_q^2}{2Iw(\sigma)}+\frac{p_\sigma^2}{2J}+V.
 \label{eq:stm-legendre}
\end{equation}
Both inertias are positive. The momenta are $p_q=Iw\dot q$ and
$p_\sigma=J\dot\sigma$, so the Legendre map is invertible at every
finite scalar value. Its Euler--Lagrange equations read
\begin{equation}
 Iw\ddot q+Iw'\dot\sigma\dot q+V_q=0,\qquad
 J\ddot\sigma-\tfrac12 Iw'\dot q^2+V_\sigma=0.
 \label{eq:stm-euler}
\end{equation}
The two terms containing $w'$ exchange energy between the retained gauge
and scalar modes. Direct differentiation of $H_L$ along the canonical
equations gives $\dot H_L=0$. The Wick substitution $t=-i\tau$ gives
the positive kinetic Euclidean action
$S_E=\int[ Iw(q')^2/2+J(\sigma')^2/2+V]d\tau$.
This is an explicit finite-mode continuation; it is not an analytic
continuation theorem for the full fluctuating-coframe measure.

\paragraph{The kinetic mismatch and its correction.}
Choose flat canonical volume $dq\,d\sigma$ and the symmetric divergence
ordering. The corresponding differential expression is
\begin{equation}
 \mathsf H=-\frac{1}{2Iw(\sigma)}\partial_q^2
            -\frac{1}{2J}\partial_\sigma^2+V.
 \label{eq:stm-matched-hamiltonian}
\end{equation}
Since $w$ is independent of $q$, the gauge kinetic term is exactly
$-\partial_q[(2Iw)^{-1}\partial_q]$. There is no missing scalar drift
in this chosen flat-volume ordering. A constant gauge coefficient
$\nu=(2Iw(0))^{-1}$ instead changes the kinetic energy of a Fourier
mode $e^{inq}$ at a fixed scalar value by
\begin{equation}
 \delta E_n(\sigma)=\frac{n^2}{2I}
                 \bigl(w(\sigma)^{-1}-w(0)^{-1}\bigr).
 \label{eq:stm-constant-kinetic-defect}
\end{equation}
Thus agreement at the reference vacuum does not imply agreement on the
interacting branch. On $|\sigma|\le S$, $|n|\le N$, the exact operator
norm of this kinetic difference is
\begin{equation}
 \|\delta\mathsf H_q\|=\frac{N^2}{2I}(e^{\alpha S}-1)
 \quad (\alpha\ge0).
 \label{eq:stm-defect-band-bound}
\end{equation}
This is a kinetic norm bound on a declared finite Fourier band, not a
bound for full gravitational field evolution.

\paragraph{A positive transfer operator with the corrected coefficient.}
First restrict the scalar to $(-S,S)$ with Dirichlet boundary conditions,
keeping the angle periodic. This additional field-amplitude regulator
makes the coefficient smooth and uniformly elliptic. Let
$\mathsf K_q=-(2Iw)^{-1}\partial_q^2$ and
$\mathsf K_\sigma=-(2J)^{-1}\partial_\sigma^2$. Define
\begin{equation}
 \mathsf T_a=e^{-aV/2}e^{-a\mathsf K_\sigma/2}
       e^{-a\mathsf K_q}e^{-a\mathsf K_\sigma/2}e^{-aV/2}.
 \label{eq:stm-matched-transfer}
\end{equation}
The gauge heat operator acts independently at each scalar value and has
the explicit fiber kernel
\begin{equation}
 p_a(q'-q;\sigma)=\frac{1}{2\pi}\sum_{n\in\mathbb Z}
       e^{-a n^2/(2Iw(\sigma))}e^{in(q'-q)}.
 \label{eq:stm-fiber-kernel}
\end{equation}
Its Gaussian image representation has variance $a/(Iw)$ and includes the
normalizing factor $(Iw/(2\pi a))^{1/2}$. Both the exponent and this
field-dependent factor matter in comparison with a configuration integral.

\begin{proposition}[Matched positive evolution on the retained branch]
\label{prop:stm-matched-transfer}
For fixed $S<\infty$, the operator \eqref{eq:stm-matched-transfer} is
an injective positive self-adjoint trace-class contraction. Its even
periodic-time cylinder measure is reflection positive. For every $t>0$,
$\mathsf T_{t/n}^{\,n}\to e^{-t\mathsf H_S}$ strongly, where
$\mathsf H_S$ is the Dirichlet realization of
\eqref{eq:stm-matched-hamiltonian}. After restoring $\hbar$ in the kinetic
terms, its leading semiclassical symbol is the Hamiltonian in
\eqref{eq:stm-legendre}.
\end{proposition}
\begin{proof}
Put $B=e^{-a\mathsf K_q/2}e^{-a\mathsf K_\sigma/2}e^{-aV/2}$.
Every factor is an injective contraction, and $\mathsf T_a=B^*B$.
For the trace, expand in angle Fourier modes and let $s_{a/2}$ be the
Dirichlet scalar heat kernel. Since $V\ge0$,
\begin{equation}
 \|B\|_{\rm HS}^2\le
 \int_{-S}^S\!\int_{-S}^S
 |s_{a/2}(\sigma',\sigma)|^2
 \sum_{n\in\mathbb Z}e^{-a n^2/(2Iw(\sigma'))}
 d\sigma\,d\sigma'<\infty.
 \label{eq:stm-transfer-trace}
\end{equation}
Boundedness above and below of $w$ on this interval controls the Gaussian
sum, and the scalar heat operator is Hilbert--Schmidt. The same folding
argument as \eqref{eq:finite_reflection_gram_certificate} proves reflection
positivity because the kernel is nonnegative and $\mathsf T_a\ge0$.
The uniformly elliptic Dirichlet operator on the compact cylinder is
self-adjoint, with the smooth Dirichlet functions as a core. The symmetric
contraction product formula gives the stated time limit. Taking the
principal symbol, or performing the Legendre calculation in
\eqref{eq:stm-legendre}, identifies the kinetic coefficient $Iw$.
\end{proof}

The amplitude restriction can also be removed for this two-coordinate
Hamiltonian. On $S^1\times\mathbb R$, close the nonnegative form
\begin{equation}
 \mathfrak q[\psi]=\int\left[
 \frac{|\partial_q\psi|^2}{2Iw}
 +\frac{|\partial_\sigma\psi|^2}{2J}+V|\psi|^2\right]dq\,d\sigma
 \label{eq:stm-full-form}
\end{equation}
initially on smooth functions with compact scalar support. Such a closure
exists by local ellipticity and positivity. The increasing union of the
finite-interval Dirichlet form domains is dense in this closed form by its
definition. Monotone convergence of closed forms therefore gives strong
resolvent, and then strong positive-time semigroup, convergence as
$S\to\infty$, with the natural zero extensions. This constructs a
positive Hamiltonian after removing an amplitude cutoff at fixed spatial
and modal content. It does not remove a spatial field regulator or prove
the remaining relativistic reconstruction requirements.

\paragraph{What normalization of a Wilson temporal link changes.}
The same matching can be checked against the actual compact-link
interaction rather than only a quadratic approximation. At fixed $\sigma$
the temporal Wilson factor and its row integral are
\begin{equation}
 r_a(\delta;\sigma)=e^{-z(1-\cos\delta)},\qquad
 z=\frac{Iw(\sigma)}{a},\qquad
 c_a(\sigma)=2\pi e^{-z}I_0(z).
 \label{eq:stm-wilson-row}
\end{equation}
Here $I_n(z)=(2\pi)^{-1}\int_{-\pi}^{\pi}
e^{z\cos\delta}e^{-in\delta}d\delta$ is the modified Bessel coefficient.
The normalized convolution $r_a/c_a$ has positive Fourier multipliers
$I_n(z)/I_0(z)\le1$. For fixed Fourier band and a compact scalar interval,
their energy satisfies, uniformly as $a\downarrow0$,
\begin{equation}
 -a^{-1}\log\frac{I_n(z)}{I_0(z)}
 =\frac{n^2}{2Iw}+\frac{a n^2}{4I^2w^2}+O(a^2).
 \label{eq:stm-bessel-energy}
\end{equation}
The fixed-order Bessel expansion is given in \cite{OlverEtAl2010},
formula 10.40.1 of its online companion. For completeness, the first two
logarithmic terms follow by expanding
$I_n(z)=e^z(2\pi z)^{-1/2}
[1-(4n^2-1)/(8z)+(4n^2-1)(4n^2-9)/(128z^2)+O(z^{-3})]$.
Subtracting the logarithmic series for $n=0$ gives
$\log(I_n/I_0)=-n^2/(2z)-n^2/(4z^2)+O(z^{-3})$.

The unnormalized factor is not equivalent to the normalized one when
$\sigma$ fluctuates. Relative to the reference row integral, the additional
multiplication factor can be written $e^{-aU_a(\sigma)}$, with
\begin{align}
 U_a(\sigma)&=-a^{-1}\log\frac{c_a(\sigma)}{c_a(0)},\notag\\
 &=\frac{1}{2a}\log\frac{w(\sigma)}{w(0)}
   -\frac{1}{8I}\left(\frac1{w(\sigma)}-\frac1{w(0)}\right)+O(a).
 \label{eq:stm-normalization-potential}
\end{align}
For the exponential weight the leading term is $-\alpha\sigma/(2a)$.
This term is field dependent and generally divergent at fixed nonzero
$\sigma$ as $a\downarrow0$. It cannot be discarded as a constant
partition normalization. One must specify the temporal measure or a
compensating local factor. The compact-interval asymptotic statement does
not assert a limiting vacuum for the unnormalized full field model.
Section~\ref{subsec:sbr-normalization} specifies a symmetric endpoint
arrangement and calculates its exact compensating factor, including the
finite term left by leading-power normalization alone.

\paragraph{Quantum ordering is a separate declared choice.}
The metric kinetic interpretation uses
$ds_Q^2=Iw(\sigma)dq^2+Jd\sigma^2$. Its natural volume is proportional
to $\sqrt w\,dq\,d\sigma$. Quantization by $-\Delta_Q/2+V$, followed
by the unitary map $\psi\mapsto w^{1/4}\psi$ to flat volume, gives
\begin{equation}
 U(-\tfrac12\Delta_Q+V)U^{-1}=\mathsf H+V_{\rm ord},\qquad
 V_{\rm ord}=\frac{(\log w)''}{8J}
                      +\frac{[(\log w)']^2}{32J}.
 \label{eq:stm-ordering-potential}
\end{equation}
To check the formula, the scalar part of $\Delta_Q$ is
$J^{-1}[\partial_\sigma^2+\tfrac12(\log w)'\partial_\sigma]$;
conjugation removes the first derivative and gives the displayed potential.
For $w=e^{-\alpha\sigma}$, $V_{\rm ord}=\alpha^2/(32J)$ is constant,
so the two choices have identical energy gaps in this reduced example.
For more general retained weights this need not be a constant. The
classical action alone therefore does not settle the quantum ordering.

\paragraph{The nonabelian lattice extension and its exact Gauss constraints.}
The kinetic correction extends to the full compact link group at a fixed
spatial graph. Keep $e,\sigma$ as the gauge singlets specified in the finite
branch, and choose positive temporal weights $w_\ell(e,\sigma)$ from
the same retained weight. For source and target vertices $s(\ell),t(\ell)$,
introduce a temporal gauge multiplier $A_{0,v}$ and the covariant velocity
\begin{equation}
 D_tU_\ell=\dot U_\ell+A_{0,s(\ell)}U_\ell
                 -U_\ell A_{0,t(\ell)},\qquad
 L_g=\sum_\ell\frac{I_\ell w_\ell}{2}
           \|U_\ell^{-1}D_tU_\ell\|^2-V_h.
 \label{eq:stm-nonabelian-velocity}
\end{equation}
Add the declared positive kinetic terms for the singlet variables.
The group norm is bi-invariant. Under a time-dependent site transformation,
$U_\ell\mapsto g_sU_\ell g_t^{-1}$ and
$A_{0,v}\mapsto g_vA_{0,v}g_v^{-1}-\dot g_vg_v^{-1}$,
the covariant velocity transforms as $D_tU_\ell\mapsto g_s(D_tU_\ell)g_t^{-1}$.
Thus the spatial Wilson potential and the full kinetic expression are
gauge invariant even when the weights fluctuate.

Let $\mathcal G=K^{\mathcal V_h^{\rm sp}}$ act by this link transformation.
On the cotangent phase space, choose the equivariant moment-map convention
$\{G[\xi],G[\zeta]\}=G[[\xi,\zeta]]$.
The components of $G$ are the sums of outgoing left and incoming minus
right link momenta, with this fixed momentum convention.
Variation of $A_0$ imposes $G_v^a=0$.
\begin{proposition}[Finite lattice Gauss closure and positive quantization]
\label{prop:stm-gauss-closure}
For the continuous-time lattice action \eqref{eq:stm-nonabelian-velocity},
the Gauss constraints are first class and preserved by its Hamiltonian:
\begin{equation}
 \{G_v^a,G_u^b\}=\delta_{vu}f^{ab}{}_{c}G_v^c,
 \qquad \{G_v^a,H_h\}=0.
 \label{eq:stm-gauss-algebra}
\end{equation}
At a fixed finite scalar/coframe amplitude box with Dirichlet boundary,
replace the constant link kinetic coefficient by
\begin{equation}
 \mathsf K_g=-\sum_\ell\frac{1}{2I_\ell w_\ell(e,\sigma)}
                 \Delta_{K,\ell}.
 \label{eq:stm-group-kinetic}
\end{equation}
The symmetric transfer construction using $\mathsf K_g$, the singlet
kinetic operator, and $V_h$ is positive and preserves the gauge-invariant
Hilbert subspace. On smooth gauge vectors, the quantum Gauss generators
close without a central term.
\end{proposition}
\begin{proof}
The cotangent lift of a site action has the canonical moment map obtained
by pairing each link momentum with the corresponding infinitesimal link
variation. Left and right actions on the same link commute, actions on
different links commute, and the action at a vertex has Lie bracket
$[\xi_v,\zeta_v]$. The canonical moment-map brackets consequently give
the first equation in \eqref{eq:stm-gauss-algebra}. Invariance of the
Hamiltonian gives the second. The covariant time action therefore preserves
Gauss constraints; it is not an unconstrained evolution with an added
numerical projection.

For quantization, let $\mathcal U(g)$ be the unitary pullback representation
on product Haar and singlet volume. Define
$\widehat G_v^a=i\,d\mathcal U(T_v^a)$, so that
$\mathcal U(e^{tT_v^a})=e^{-it\widehat G_v^a}$. Differentiating the
representation identity gives
$[\widehat G_v^a,\widehat G_u^b]
=i\delta_{vu}f^{ab}{}_{c}\widehat G_v^c$ on smooth vectors.
This calculation contains no central term. The bi-invariant link Laplacian,
the singlet weights, and $V_h$ commute with the site action. Each transfer
factor therefore commutes with the Haar projection
$\Pi_{\mathcal G}=\int_{\mathcal G}\mathcal U(g)dg$.
Its range is precisely the invariant subspace, equivalently the joint
kernel of the infinitesimal generators for the connected group used here.
Positivity follows from the same $B^*B$ factorization as
\eqref{eq:stm-matched-transfer}. On the finite amplitude box the link
diffusion coefficients have a common positive lower bound; the compact-group
heat trace is uniformly finite. Together with the singlet Dirichlet heat
trace this gives the trace-class estimate as in
\eqref{eq:stm-transfer-trace}.
\end{proof}

This proves the full finite-graph internal Gauss algebra for this selected
continuous-time action and its invariant quantum subspace. The lapse,
shift, and dynamical spacetime coframe have not been introduced in this
construction. Accordingly the hypersurface-deformation algebra of gravity,
spatial regulator removal, and their quantum realization remain additional
requirements.

\paragraph{Calculations with the same parameter registry.}
The following synthetic calculations fix
$I=J=\beta=K_\sigma=1$, $\alpha=0.3$ and $\sigma_\star=0$ before
any comparison. Fourier modes $-N,\ldots,N$ represent the angle;
centered scalar differences use Dirichlet data at $\sigma=\pm6$.
The matched kinetic operator and the reference-frozen constant coefficient
use identical potentials and identical numerical spaces. No parameter is
refitted between them. The scalar mean in the table is the quantum
ground-state expectation, not a classical thermal mean.
\begin{table}[t]
\centering
\caption{Synthetic coupled spectrum on 200 scalar interior points and angle modes $-6,\ldots,6$. Parameters, potential, and discretization are identical in both rows. Grid and Fourier refinements are recorded separately.}
\label{tab:stm-spectrum}
\begin{tabular}{lrrr}
\hline
Kinetic coefficient & Ground energy & First energy gap & $\langle\sigma\rangle_0$\\
\hline
Matched shared weight & 0.96746453 & 0.89250524 & 0.01522086\\
Frozen at reference & 0.96571572 & 0.86815162 & 0.07642631\\
\hline
\end{tabular}
\end{table}

\begin{figure}[t]
 \centering
 \includegraphics[width=.95\linewidth]{shared_temporal_matching_20261105.pdf}
 \caption{Synthetic retained-mode matching. Left: normalized Wilson-link
 energy error relative to the matched heat energy, for $n=1$ and fixed
 scalar values. Right: the field-dependent normalization term at
 $\sigma=1$ compared with its calculated leading divergence. These are
 tests of a finite shared-weight branch, not gravitational observations.}
 \label{fig:stm-matching}
\end{figure}

The calculation resolves a specific part of the earlier matching problem:
on this retained interacting branch the common temporal weight fixes the
classical inertia and the principal quantum kinetic coefficient, and a
positive transfer operator implements both. It also identifies the measure
normalization and ordering data still required. Gravitational coframe
variation, the full nonlinear constraint algebra, and a spatial quantum
continuum are not supplied by freezing those degrees of freedom.

\subsection{Dynamical geometry, material clocks, and the physical inner product}
\label{subsec:rrc-material-clocks}

The retained gauge--scalar interaction provides a controlled setting in which
to compare temporal measures and kinetic operators. A dynamical spacetime
requires an additional distinction. A coframe determines lengths and causal
cones, whereas a material reference system assigns readings to events.
These roles can interact without being identified. We now give the local
geometric construction, an exactly soluble constrained quantum example,
and a sufficient estimate for taking limits of constraint products.

\paragraph{Geometry and reference readings.}
Use $a,b$ for Lorentz indices, $\mu,\nu$ for spacetime indices, and $I,J$
for labels of four scalar reference fields. With signature $(-,+,+,+)$,
an invertible coframe and its matrix inverse satisfy
\begin{equation}
 g_{\mu\nu}=\eta_{ab}e^a{}_{\mu}e^b{}_{\nu},\qquad
 g^{\mu\nu}=\eta^{ab}e_a{}^{\mu}e_b{}^{\nu},\qquad
 e^a{}_{\mu}e_b{}^{\mu}=\delta^a_b.
 \label{eq:rrc-coframe}
\end{equation}
The inverse is a matrix inverse; it is not obtained by raising an index
with an independently prescribed background metric. Four scalar fields
$X^I$ do not replace this coframe. In particular, if $e^a=dX^a$ and the
Jacobian has full rank, the $X^a$ are local coordinates and
$g=\eta_{ab}\,dX^a dX^b$ is locally flat. Thus this identification excludes
general curved metrics. The statement concerns the equality $e^a=dX^a$:
a common nonconstant factor $e^a=\Omega\,dX^a$ can give a curved,
conformally flat metric. Also, $de^a=0$ alone is not a torsion condition
when an independent connection is present, since
$T^a=de^a+\omega^a{}_b\wedge e^b$.

To use $T=X^0$ as a local clock, its level sets must be spacelike.
On an injective reference chart the relevant conditions and normal are
\begin{equation}
 \begin{gathered}
 g^{\mu\nu}\partial_\mu T\partial_\nu T<0,\qquad
 \det(\partial_\mu X^I)\ne0,\\
 n_\mu=-\frac{\partial_\mu T}{\sqrt{-g^{\alpha\beta}
                    \partial_\alpha T\partial_\beta T}},\qquad
 h_{\mu\nu}=g_{\mu\nu}+n_\mu n_\nu .
 \end{gathered}
 \label{eq:rrc-clock-chart}
\end{equation}
The sign of $n$ is chosen to give the desired future orientation.
The weaker condition $dT\ne0$ allows both spacelike and null gradients:
in Minkowski space $T=x^1$ and $T=t+x^1$ are elementary examples.
If a clock ceases to define a chart, one may need another clock or another
patch. Such failure does not by itself exclude the underlying physical
configuration.

The inverse map $x=x(X)$ defines a relational scalar and metric by
\begin{equation}
 O_{\mathrm{rel}}(X)=O(x(X)),\qquad
 g^{\mathrm{rel}}_{IJ}(X)=g_{\mu\nu}(x(X))
       \frac{\partial x^\mu}{\partial X^I}
       \frac{\partial x^\nu}{\partial X^J}.
 \label{eq:rrc-relational-observables}
\end{equation}
They are invariant under simultaneous spacetime diffeomorphisms of the
fields, within the chosen chart. A coframe component evaluated at the same
relational event still transforms under local Lorentz rotations. Its use
as a fully invariant observable requires a frame choice or an additional
Lorentz-invariant construction. Relational quantum descriptions can be
related by reduction maps under specified clock and spectral assumptions
\cite{HoehnSmithLock2021Trinity}; this does not assert an equivalence for
every gravitational constraint system.

\paragraph{Reference matter and its gravitational response.}
A physical clock carries energy. One explicit extension of the
two-derivative gravitational branch is a scalar reference action
\begin{equation}
 S_X=-\int\!\sqrt{-g}\left[\tfrac12 Q_{IJ}g^{\mu\nu}
                 \partial_\mu X^I\partial_\nu X^J+U_X(X)\right]d^4x,
 \qquad Q_{IJ}=Q_{JI}>0 .
 \label{eq:rrc-reference-action}
\end{equation}
Here $Q$ is constant. In four spacetime dimensions, with $c=\hbar=1$,
one may normalize $X^I$ to have mass dimension one, $Q$ to be
dimensionless, and $U_X$ to have dimension four. The readings $X^I$
need not have the units of coordinate time or length. Positive $Q$
gives ordinary healthy scalar kinetic terms; the Lorentz metric on
coframes is not a target metric for these four scalars. This action is a
declared matter extension. Identifying its coefficients with primitive
mother data is a separate matching condition.

Variation gives $Q_{IJ}\Box_gX^J-\partial_IU_X=0$ and
\begin{equation}
 T^X_{\mu\nu}=Q_{IJ}\partial_\mu X^I\partial_\nu X^J
 -g_{\mu\nu}\left(\tfrac12Q_{IJ}g^{\alpha\beta}
       \partial_\alpha X^I\partial_\beta X^J+U_X\right).
 \label{eq:rrc-reference-stress}
\end{equation}
The ADM Legendre transform gives the two constraint contributions
\begin{equation}
 \begin{gathered}
 \mathcal H_X=\frac{Q^{IJ}P_IP_J}{2\sqrt h}
 +\frac{\sqrt h}{2}Q_{IJ}h^{ij}\partial_iX^I\partial_jX^J
 +\sqrt h\,U_X,\\
 \mathcal H_{i,X}=P_I\partial_iX^I .
 \end{gathered}
 \label{eq:rrc-reference-adm}
\end{equation}
Indeed $P_I=\sqrt h\,Q_{IJ}(\dot X^J-N^i\partial_iX^J)/N$,
so substitution into $P_I\dot X^I-\mathcal L_X$ gives
$N\mathcal H_X+N^i\mathcal H_{i,X}$. For the Einstein--Hilbert
branch this stress enters
$M_{\mathrm P}^2(G_{\mu\nu}+\Lambda g_{\mu\nu})
=T^X_{\mu\nu}+T^{\mathrm{other}}_{\mu\nu}$.
Reference matter therefore changes the constraints rather than merely
labelling a pre-existing solution. Neither a free scalar action nor the
ADM decomposition guarantees a globally valid clock, and the lapse,
shift, and Lorentz gauge directions do not acquire independent physical
momenta merely because a coframe is used.

Gauge averaging also affects how semiclassical geometry should be tested.
Consider the four proper spatial rotations
\begin{equation}
 \begin{gathered}
 R_0=\operatorname{diag}(1,1,1),\quad
 R_1=\operatorname{diag}(1,-1,-1),\\
 R_2=\operatorname{diag}(-1,1,-1),\quad
 R_3=\operatorname{diag}(-1,-1,1).
 \end{gathered}
 \label{eq:rrc-four-rotations}
\end{equation}
Each coframe $e_{(r)}=\operatorname{diag}(1,R_r)$ is invertible and
induces the same Minkowski metric. Nevertheless,
$\frac14\sum_r e_{(r)}=\operatorname{diag}(1,0,0,0)$ is degenerate.
A degenerate mean of a gauge-dependent coframe therefore need not signal
degenerate physical geometry. Metric, volume, or relational observables
give appropriate geometric tests. A semiclassical Einstein equation also
requires a specified state, renormalized stress, and control of geometric
fluctuations: in general $G(\langle e\rangle)\ne\langle G(e)\rangle$.

\paragraph{Ordering and a nontrivial test of constraint covariance.}
Coordinate covariance and a symmetric inner product restrict quantization
but need not select it uniquely. On a compact smooth configuration
manifold with metric $\gamma$ and without boundary, the operators
\begin{equation}
 \mathsf H_\xi=-\frac{\hbar^2}{2m}
                    (\Delta_\gamma-\xi\mathcal R_\gamma)+V,
 \qquad \xi\in\mathbb R,
 \label{eq:rrc-ordering-family}
\end{equation}
have the same principal symbol and are coordinate covariant. For smooth
real $V$, each has a self-adjoint realization with domain $H^2$ in
$L^2(d\operatorname{vol}_\gamma)$. The continuous curvature parameter is
not fixed by these requirements. Earlier gravitational ordering analyses
likewise distinguish ordering conditions from algebraic anomalies
\cite{ChristodoulakisZanelli1986Ordering}. In a separate companion paper,
Christodoulakis and Zanelli obtained a formally consistent constraint
algebra using a minimal modification of canonical commutation relations
\cite{ChristodoulakisZanelli1986Consistent}. That construction changes
the algebraic input; it does not by itself provide a regulator-independent
representation, a physical inner product, or a quantization of the present
interacting mother action. Formal symmetry,
self-adjoint realization, and a common invariant domain for products
are separate requirements.

In the metric Einstein--Yang--Mills benchmark, let $C_i$ denote the
gauge-covariant momentum constraint, $G_A$ the Gauss constraint with
internal gauge label $A$, and $V_i=C_i+A_i^AG_A$ the ordinary spatial
diffeomorphism constraint. With $G_A=-D_iE^i_A$ and the usual canonical Poisson bracket, the
Hamiltonian bracket is
\begin{equation}
 \{H[N],H[M]\}=C[Z]=V[Z]-G[Z^iA_i],\qquad
 Z^i=h^{ij}(N\partial_jM-M\partial_jN).
 \label{eq:rrc-classical-hh}
\end{equation}
The right-hand side is a momentum constraint, with a field-dependent
structure function. It is not another scalar Hamiltonian constraint.
This distinction persists when a quantum representative and an ordering
for the right-hand side are chosen.

Let $\Phi$ be a common invariant dense test domain on which the required
products exist. If $\widehat C_\alpha\psi=0$ for every constraint,
then $[\widehat C_\alpha,\widehat C_\beta]\psi=0$ already follows
algebraically. Thus a calculation only on this common kernel cannot
establish the required spacetime covariance. One must also establish a
nonzero physical space and examine the commutator on a suitable domain,
or its matrix elements in controlled semiclassical states, with the
correct structure functions and regulator estimates. A term that adds
independent restrictions may change the physical sector; its effect
cannot be decided by simply discarding it on the kernel.

Changing canonical commutators is one possible additional hypothesis,
not a consequence of the ordering problem. It must define a consistent
adjoint algebra and a representation. For example, the proposal
$[q_i,p_j]=i\hbar f(q)\delta_{ij}$ together with
$[q_i,q_j]=[p_i,p_j]=0$ gives the Jacobi expression
\begin{equation}
 [p_i,[p_j,q_k]]+[p_j,[q_k,p_i]]+[q_k,[p_i,p_j]]
 =\hbar^2 f\bigl(\delta_{ik}\partial_j f
                         -\delta_{jk}\partial_i f\bigr).
 \label{eq:rrc-jacobi-obstruction}
\end{equation}
For nonconstant positive $f$ in dimension at least two this generally
fails. Alternative regulators, counterterms, reduced quantization, or
other constraint constructions must be assessed on their own assumptions.

\paragraph{From a positive form to physical states.}
For a unitary representation of a compact internal gauge group, normalized
Haar averaging gives an orthogonal projection
$P_{\mathrm{inv}}=\int U(g)\,dg$. Hence
\begin{equation}
 \begin{gathered}
 q(u,v)=\langle u,P_{\mathrm{inv}}v\rangle,\qquad
 q(u,u)=\|P_{\mathrm{inv}}u\|^2\ge0,\\
 \mathcal H_{\mathrm{phys}}\simeq
       \mathcal H_{\mathrm{aux}}/\ker P_{\mathrm{inv}}
       \simeq\operatorname{Ran}P_{\mathrm{inv}}.
 \end{gathered}
 \label{eq:rrc-compact-quotient}
\end{equation}
Nonzero auxiliary vectors can have zero physical norm. The quotient
removes these vectors and gives a positive definite inner product.
For noncompact constraints, a rigging form instead requires a test space,
a justified integral or distributional prescription, positivity,
compatibility with physical observables, and completion of the null
quotient. Uniqueness is an additional question. The Giulini--Marolf
theorem assumes a finite-dimensional Lie group, an appropriate $L^1$
test space invariant under their group algebra, and a nonzero averaging
form; under those conditions any compatible rigging map, if it exists,
is proportional to group averaging
\cite{GiuliniMarolf1999Uniqueness}. Convergence alone is not that theorem.
The field-dependent structure functions in
\eqref{eq:rrc-classical-hh} do not provide an ordinary constraint group
with Haar measure for all gravitational constraints.

An explicit noncompact example shows both the construction and its
scope. Set $\hbar=1$, choose a Hermitian $d\times d$ matrix $H_s$,
and take
\begin{equation}
 \mathcal H_{\mathrm{aux}}=L^2(\mathbb R_T)\otimes\mathbb C^d,
 \qquad \Phi=\mathcal S(\mathbb R)\otimes\mathbb C^d,
 \qquad C=-i\partial_T+H_s .
 \label{eq:rrc-clock-toy}
\end{equation}
In an orthonormal eigenbasis $H_s|\ell\rangle=E_\ell|\ell\rangle$, use the
unitary Fourier transform in $T$. Group averaging is then exactly
\begin{equation}
 \eta(u)[v]=\int_{\mathbb R}\frac{ds}{2\pi}
                     \langle u,e^{isC}v\rangle
 =\sum_{\ell=1}^d\overline{\widetilde u_\ell(-E_\ell)}
                         \widetilde v_\ell(-E_\ell).
 \label{eq:rrc-exact-rigging-form}
\end{equation}
For these test vectors the matrix coefficient is Schwartz in $s$, so
the integral is absolutely convergent. Fourier inversion proves the
displayed evaluation formula. It is positive semidefinite. Its null
space consists precisely of the vectors for which all evaluations
$\widetilde u_\ell(-E_\ell)$ vanish. Evaluation maps onto $\mathbb C^d$,
since one may prescribe these finitely many values with Schwartz
functions. The completed physical space is therefore $\mathbb C^d$.
A corresponding history is $\Psi(T)=e^{-iH_sT}\chi$, and
$C\Psi=0$ follows by direct differentiation. For $\chi\ne0$ this
history is not square integrable in the clock variable, even though its
physical norm $\|\chi\|$ is finite. This example realizes a
deparametrized clock constraint; it does not realize the full
gravitational hypersurface-deformation algebra.

The sign of an inner product must also be tied to its construction.
For the relativistic mass-shell constraint
$C=p_0^2-|\mathbf p|^2-m^2$, $m>0$, put
$\omega_{\mathbf p}=\sqrt{|\mathbf p|^2+m^2}$. Averaging with
$\delta(C)$ gives the positive shell form
\begin{equation}
 q(u,v)=\int\frac{d^3p}{2\omega_{\mathbf p}}
 \left[\overline{u(\omega_{\mathbf p},\mathbf p)}
                   v(\omega_{\mathbf p},\mathbf p)
       +\overline{u(-\omega_{\mathbf p},\mathbf p)}
                   v(-\omega_{\mathbf p},\mathbf p)\right].
 \label{eq:rrc-positive-shell}
\end{equation}
The conserved Klein--Gordon charge form has opposite signs on the two
frequency sectors. These are different forms; positivity of one does
not turn the other into a positive form. Enlarging a test space while
retaining a negative-norm vector cannot remove that negative norm.
Similarly, positivity of a temporal transfer operator $B^\dagger B$
does not identify its Hilbert space with a physical constraint quotient
without a reconstruction or intertwining map.

\paragraph{Spatial refinement and products of constraints.}
Clock resolution, temporal step size, spatial field truncation, and
amplitude cutoffs are different parameters. Finer clock readings do not
add missing spatial field modes. A relational resolution can describe
spatial refinement only after an explicit map to physical geometry and
observables has been given. Projective consistency, a renormalization
group fixed point, and convergence of a chosen sequence are also distinct
properties. A fixed point is one possible route to a continuum theory;
failure to find one in a truncation is not a nonexistence proof.

Even convergent matrix elements are insufficient for constraint products.
Let $\{e_0,e_1,\ldots\}$ be the standard basis of $\ell^2$ and set
\begin{equation}
 A_n=|e_0\rangle\langle e_n|+|e_n\rangle\langle e_0|,\qquad
 B_n=i\bigl(|e_n\rangle\langle e_0|-|e_0\rangle\langle e_n|\bigr).
 \label{eq:rrc-weak-product-example}
\end{equation}
Both self-adjoint sequences have norm one and converge weakly to zero.
However, $[A_n,B_n]=2i(P_0-P_n)$ converges weakly to $2iP_0$,
where $P_j=|e_j\rangle\langle e_j|$. Thus the commutator of the
limits differs from the limit of the commutators.

The following stronger estimate gives a sufficient replacement.
\begin{proposition}[Control of commutators on a scale of spaces]
\label{prop:rrc-product-control}
Let $V_2\hookrightarrow V_1\hookrightarrow V_0$ be Banach spaces.
Suppose $A_n,B_n,A,B$ act consistently on both successive levels
$V_2\to V_1$ and $V_1\to V_0$, with every such operator norm at
most $M$. If, on both levels,
$\|A_n-A\|\le\epsilon_A(n)$ and
$\|B_n-B\|\le\epsilon_B(n)$, then
\begin{equation}
 \|[A_n,B_n]-[A,B]\|_{V_2\to V_0}
 \le2M\bigl(\epsilon_A(n)+\epsilon_B(n)\bigr).
 \label{eq:rrc-commutator-bound}
\end{equation}
\end{proposition}
\begin{proof}
Write $A_nB_n-AB=(A_n-A)B_n+A(B_n-B)$. Composition between the
successive spaces bounds this difference by
$M(\epsilon_A+\epsilon_B)$. Apply the same argument to
$B_nA_n-BA$ and use the triangle inequality.
\end{proof}
For changing Hilbert spaces the operators must first be transported by
specified comparison maps. For unbounded gravitational constraints,
the required domains and bounds remain to be established. The proposition
is a conditional analytic criterion, rather than an estimate already
proved for those constraints.

\paragraph{Quantization data and comparison of branches.}
The shared-weight example shows concretely why a path-integral measure
and a kinetic expression must be matched. In general the quantization
data also include the regulator, counterterms, boundary conditions,
operator domains, and state preparation. A measure alone need not select
an ordering. Terms of order $\hbar^2$ need not be negligible at low
energy, and equations of motion need not uniquely select a boundary
state or a reference-field preparation.

Agreement of one relational expectation value is not physical equivalence.
For example, $H_1=\operatorname{diag}(0,1)$ and
$H_2=\operatorname{diag}(0,2)$ have the same ground-state expectation
of $\sigma_z$ but different excitation gaps. Exact equivalence requires
a unitary map $W$ that preserves the physical observable representation
and evolution:
\begin{equation}
 W\pi_1(O)W^{-1}=\pi_2(O),\qquad WU_1(t)=U_2(t)W.
 \label{eq:rrc-branch-equivalence}
\end{equation}
An effective low-energy comparison can instead specify a family of
observables and states and bound their differences after comparison.
Distinct vacua, superselection sectors, and inequivalent quantizations
must be distinguished in that analysis. Their presence leaves the
conditional branch constructions meaningful, while preventing a claim
that the primitive mother data have already selected a unique physical
quantum theory.

These results separate three tasks that a material-clock formulation
must connect: dynamical geometric constraints, a positive physical
state space, and spatial cutoff removal. The local reference construction
and the clock model complete explicit parts of this connection. The
full nonlinear gravitational operator algebra and its interacting
continuum representation require additional constructions beyond the
finite gauge sector.

\subsection{Logarithmic coframes and integrability near degenerate geometry}
\label{subsec:pgqc-log-coframes}

An invertible coframe can approach a singular matrix while every matrix
entry remains bounded. Inverse metric observables can therefore fail to
be integrable even when the partition function is finite. Proposition~
\ref{prop:finite4d-inverse-coframe-obstruction} establishes this obstruction
for the smooth positive matrix-entry density of the finite mother branch.
Logarithmic coordinates locate the relevant tail precisely and provide
an explicit alternative measure with finite inverse moments. The distinction
between changing coordinates and changing the probability law is essential.

\paragraph{The polar change of variables.}
Work at one vertex in fixed dimensionless Euclidean coframe coordinates.
If a dimensional coframe is used, it must first be divided by a specified
reference scale. Every $e\in\mathrm{GL}^+(4,\mathbb R)$ has the unique
polar representation $e=R\exp S$, where $R\in\mathrm{SO}(4)$ and
$S=S^{\mathsf T}$. Let $dS_F$ be Lebesgue measure in the ten orthonormal
Frobenius coordinates, namely $S_{ii}$ and $\sqrt2S_{ij}$ for $i<j$,
and normalize Haar measure $dR$ to have mass one. For eigenvalues
$\lambda_1,\ldots,\lambda_4$ of $S$, the matrix-entry volume is
\begin{equation}
 de=J(S)\,dR\,dS_F,\qquad
 J(S)=c_4 e^{4\operatorname{tr}S}
       \prod_{i<j}\frac{\sinh(\lambda_i-\lambda_j)}{\lambda_i-\lambda_j}.
 \label{eq:pgqc-polar-jacobian}
\end{equation}
Here $c_4>0$ depends only on the volume normalizations, and each ratio
at a repeated eigenvalue has value one. To derive the formula, first
write $e=RP$ with $P>0$. At diagonal $P$ with entries $s_i$, the
differential $de=\Omega P+dP$, $\Omega^{\mathsf T}=-\Omega$, has
Jacobian proportional to $\prod_{i<j}(s_i+s_j)$. Indeed the two off-diagonal
entries for each pair $(i,j)$ have determinant $s_i+s_j$. Next, the
differential of $P=\exp S$ multiplies the diagonal direction $i$ by
$e^{\lambda_i}$ and the symmetric direction $(i,j)$ by
$(e^{\lambda_i}-e^{\lambda_j})/(\lambda_i-\lambda_j)$. Multiplying
these factors and using
$e^{2\lambda_i}-e^{2\lambda_j}
=2e^{\lambda_i+\lambda_j}\sinh(\lambda_i-\lambda_j)$ gives
\eqref{eq:pgqc-polar-jacobian}.

In particular, $S=0$ means $e=R$ and $\det e=1$. No inverse-coframe
singularity occurs there. The singular values of $e$ are $e^{\lambda_i}$,
so the dangerous direction is $\lambda_{\min}\to-\infty$.
For the illustrative matrix Gaussian
$d\mu\propto e^{-a\operatorname{tr}(e^{\mathsf T}e)}de$, $a>0$,
conditioned on positive orientation, integration over the angular
coordinates gives the joint logarithmic singular-value density
\begin{equation}
 p_a(\lambda)\propto
 e^{-a\sum_i e^{2\lambda_i}}e^{\sum_i\lambda_i}
 \prod_{i<j}|e^{2\lambda_i}-e^{2\lambda_j}|.
 \label{eq:pgqc-entry-gaussian-spectrum}
\end{equation}
The ordinary real-symmetric spectral volume contributes
$|\Delta(\lambda)|=\prod_{i<j}|\lambda_i-\lambda_j|$; these factors
cancel the denominators in \eqref{eq:pgqc-polar-jacobian}. The eigenvalues
are not independent.

Keep $\lambda_2,\lambda_3,\lambda_4$ in compact disjoint intervals.
As $\lambda_1\to-\infty$, the density in
\eqref{eq:pgqc-entry-gaussian-spectrum} is bounded above and below by
positive multiples of $e^{\lambda_1}$, uniformly on smaller such intervals.
Both $(\det e)^{-r}$ and $\|e^{-1}\|_F^r$ then have a lower bound
proportional to $e^{-r\lambda_1}$. Consequently their integrals contain
\begin{equation}
 \int_{-\infty}^{-L}e^{(1-r)\lambda_1}\,d\lambda_1=\infty,
 \qquad r\ge1.
 \label{eq:pgqc-negative-tail}
\end{equation}
Thus the logarithmic change of variables preserves, and makes visible,
the original divergence. In the interacting mother measure the exact
pullback is instead $J(S)e^{-S_h(U,R e^S,\sigma)/\theta}$, with the
remaining fields and angular variables retained. It need not have the
factorized spectral form of \eqref{eq:pgqc-entry-gaussian-spectrum}.

For comparison, a bounded neighborhood of $S=0$ gives an elementary
finite integral. Ordering the four eigenvalues and integrating the
Vandermonde polynomial yields
\begin{equation}
 \int_{[0,\varepsilon]^4}|\Delta(\lambda)|\,d^4\lambda
 =\frac{\varepsilon^{10}}{1050}.
 \label{eq:pgqc-small-cube}
\end{equation}
The power ten is the sum of four integration dimensions and the six
Vandermonde factors. The coefficient follows from
$4!\int_{0<x_1<x_2<x_3<x_4<1}\prod_{i<j}(x_j-x_i)\,d^4x=1/1050$.
For $r\ge0$, inserting $e^{-r\sum_i\lambda_i}$ bounds the integral
between $e^{-4r\varepsilon}\varepsilon^{10}/1050$ and
$\varepsilon^{10}/1050$. Even without the Vandermonde factor the
bounded integrand is integrable on this cube. A weight vanishing at
$S=0$ is therefore unnecessary for inverse-moment control and cannot
repair the negative tail by its behavior at the origin alone.

\paragraph{A different measure with explicit inverse moments.}
Consider the declared logarithmic Gaussian law
\begin{equation}
 d\nu_a(R,S)=\left(\frac a\pi\right)^5
 e^{-a\operatorname{tr}S^2}\,dS_F\,dR,\qquad a>0.
 \label{eq:pgqc-log-gaussian}
\end{equation}
It is not the pullback of the matrix Gaussian above. Relative to
matrix-entry volume its density contains $J(S)^{-1}$. This change
suppresses nearly singular configurations rather than merely renaming them.
The Euclidean construction is invariant under fixed left and right
$\mathrm{SO}(4)$ rotations. It is not, on that account, a
Lorentz-invariant probability law or a solution of the gravitational
constraints.

\begin{proposition}[Inverse moments of a logarithmic Gaussian coframe]
\label{prop:pgqc-log-moments}
For \eqref{eq:pgqc-log-gaussian} and every $r\ge0$,
\begin{equation}
 \mathbb E_{\nu_a}(\det e)^{-r}=e^{r^2/a},\qquad
 \mathbb E_{\nu_a}\|e^{-1}\|_F^r\le2^{r+5}e^{r^2/(2a)}<\infty.
 \label{eq:pgqc-moment-values}
\end{equation}
If $d\nu_{a,W}=Z_W^{-1}e^{-W}d\nu_a$, where $W\ge-C$ and
$0<Z_W<\infty$, each corresponding moment is at most
$e^C/Z_W$ times its value or bound under $\nu_a$.
\end{proposition}
\begin{proof}
The ten orthonormal matrix coordinates give the partition integral
$(\pi/a)^5$. Since $\det e=e^{\operatorname{tr}S}$, complete the square:
\begin{equation}
 -a\operatorname{tr}S^2-r\operatorname{tr}S
 =-a\operatorname{tr}\left(S+\frac r{2a}I_4\right)^2+\frac{r^2}{a}.
 \label{eq:pgqc-square-completion}
\end{equation}
Translation invariance of $dS_F$ proves the determinant formula.
Moreover $\|e^{-1}\|_F\le2e^{\|S\|_F}$ and
$r\rho\le a\rho^2/2+r^2/(2a)$. Integrating the resulting Gaussian
with precision $a/2$ rather than $a$ contributes $2^5$, giving the
second bound. Finally $e^{-W}\le e^C$ proves the assertion for the tilt.
\end{proof}

The parameter $a$ remains free: integrability holds for every $a>0$.
For example, $\mathbb E\operatorname{tr}S^2=5/a$ and
$\operatorname{Var}(\log\det e)=2/a$ offer possible calibration
relations, but do not determine their observed values. A dynamical
realization of the un-tilted law is equally explicit. If $B_s^F$ is
Brownian motion in the ten orthonormal symmetric coordinates, then
\begin{equation}
 dS_s=-2\theta a S_s\,ds+\sqrt{2\theta}\,dB_s^F,
 \qquad \theta>0,
 \label{eq:pgqc-log-ou}
\end{equation}
has invariant density proportional to $e^{-a\operatorname{tr}S^2}$.
An independent rotation diffusion with invariant Haar measure gives
\eqref{eq:pgqc-log-gaussian}. Every finite-time sample has an invertible
coframe. Here $s$ is an auxiliary diffusion parameter; its identification
with a physical clock requires further dynamics.

These estimates also explain the limit of a finite-lattice construction.
For $N_v$ vertices with marginal law \eqref{eq:pgqc-log-gaussian}, no
independence assumption is needed for the union bound
\begin{equation}
 \mathbb P\{\min_v\det e_v<\delta\}
 \le \min\left\{1,N_v\exp\left[-\frac a4
                    \left(\log\frac1\delta\right)^2\right]\right\},
 \qquad 0<\delta<1.
 \label{eq:pgqc-lattice-tail}
\end{equation}
Indeed Markov's inequality gives $N_v\delta^r e^{r^2/a}$, minimized at
$r=(a/2)\log(1/\delta)$. The bound deteriorates as $N_v$ grows.
This loss of an upper bound is not itself evidence of degeneration.
Section~\ref{subsec:sbr-resolution} compares different joint laws with
the same marginals and proves a bound for a fixed list of averaged
observations. Section~\ref{subsec:sbr-covariant} embeds the logarithmic
reference in a finite locally rotation-covariant interaction, retaining
the interaction-dependent normalization in its moment estimates.
Individual inverse moments therefore do not establish a uniform
nondegenerate continuum geometry; spatial regularity, correlations,
and regulator-uniform estimates remain necessary.

\paragraph{Finite-dimensional numerical illustration.}
Table~\ref{tab:pgqc-moments} gives synthetic values for $a=1$.
The determinant moments are exact. For the second Frobenius moment,
one can reduce the spectral integral to one-dimensional Gaussian
quadratures. Define the antisymmetric matrix, with indices $0\le i,j\le3$,
\begin{equation}
 A_{ij}(t)=\int_{x<y}(x^iy^j-y^ix^j)
 e^{-x^2-y^2}(1+t e^{-2x})(1+t e^{-2y})\,dx\,dy.
 \label{eq:pgqc-skew-moments}
\end{equation}
Expansion of the Vandermonde determinant on the ordered chamber gives
$\mathcal Z(t)=4!\operatorname{Pf}A(t)$, where
$\operatorname{Pf}A=A_{01}A_{23}-A_{02}A_{13}+A_{03}A_{12}$.
Thus $\mathcal Z(0)=3\pi/2$ and
\begin{equation}
 \mathbb E_{\nu_1}\|e^{-1}\|_F^2
 =\left.\frac{d}{dt}\log\mathcal Z(t)\right|_{t=0}
 \simeq31.1192891.
 \label{eq:pgqc-frobenius-quadrature}
\end{equation}
The substitution $x=u-v$, $y=u+v$, $v>0$, factors each polynomial
term into a full-line and a half-line Gaussian moment. The derivative
in \eqref{eq:pgqc-frobenius-quadrature} is justified by Gaussian
integrability; $\mathcal Z(t)$ is a generating polynomial near zero,
not a claim of a positive density for negative $t$.

\begin{table}[tbp]
\centering
\caption{Synthetic inverse moments for a single logarithmic Gaussian
coframe with $a=1$. The matrix-entry Gaussian has divergent values in
all four rows. Numerical values refer to the different law $\nu_1$.}
\label{tab:pgqc-moments}
\begin{tabular}{lll}
\toprule
Observable & Value under $\nu_1$ & Evaluation \\
\midrule
$(\det e)^{-1}$ & $e=2.7182818\ldots$ & Exact Gaussian integral \\
$(\det e)^{-2}$ & $e^4=54.5981500\ldots$ & Exact Gaussian integral \\
$\|e^{-1}\|_F$ & $4.92466$ & Randomized quadrature \\
$\|e^{-1}\|_F^2$ & $31.11929$ & Gaussian quadrature \\
\bottomrule
\end{tabular}
\end{table}

An independent calculation in matrix coordinates uses twelve scrambled
Sobol replicates of $2^{17}$ points each. Writing
$S=(q/2)I_4+S_0$, with $\operatorname{tr}S_0=0$,
$q\sim N(0,1/2)$ independent of $S_0$, integrates the trace exactly:
the factor for the $r$th inverse norm is $e^{r^2/16}$.
The remaining nine-dimensional calculation gives $4.9246643$ for the
first moment and $31.1112707$ for the second. Replicate-based standard
error estimates are $0.0000451$ and $0.002582$, respectively. The
second-moment difference from \eqref{eq:pgqc-frobenius-quadrature} is
$-0.0080184$, approximately $0.026\%$ or $3.1$ estimated standard errors.
The replicate estimates do not provide rigorous integration bounds.
Figure~\ref{fig:pgqc-tails} illustrates
the different negative tails responsible for the integrability change.

\begin{figure}[tbp]
\centering
\includegraphics[width=.96\linewidth]{polar_inverse_tail_comparison.pdf}
\caption{Synthetic conditional spectral slices, weighted by
$e^{-2\lambda_1}$, with the other three logarithmic singular values
fixed at $\log(1,2,3)$. Each unweighted slice is normalized to one at
$\lambda_1=-1$. The matrix-entry Gaussian grows after inverse-square
weighting toward $\lambda_1=-\infty$, whereas the logarithmic Gaussian
decays. These slices are neither marginal densities nor observational data.}
\label{fig:pgqc-tails}
\end{figure}

\subsection{Constraint reduction and quantum consistency beyond moment bounds}
\label{subsec:pgqc-quantum-criteria}

Finite inverse moments make geometric observables integrable. They do
not determine the number of propagating degrees of freedom or the sign
of a physical inner product. Those questions concern the action, its
constraints, and its quantization. A finite mechanical example separates
the constraint issue from the measure issue.

\paragraph{Second-class constraints can remove a higher-derivative mode.}
On a regular irreducible constraint stratum with $N$ canonical pairs,
$F$ independent first-class constraints and $S_c$ independent second-class
constraints, the reduced number of canonical pairs is
\begin{equation}
 N_{\mathrm{phys}}=N-F-\tfrac12 S_c.
 \label{eq:pgqc-dirac-count}
\end{equation}
Each first-class constraint removes one constraint direction and one
gauge direction. Each second-class constraint removes one phase-space
dimension. A degenerate velocity Hessian produces primary constraints,
but preservation can generate further constraints or fix multipliers.
The entire Dirac--Bergmann procedure, on a specified rank stratum, is
needed before applying \eqref{eq:pgqc-dirac-count}. The higher-derivative
scalar--tensor analysis of Langlois and Noui provides a field-theoretic
example of this distinction \cite{LangloisNoui2016Hamiltonian}.

Consider the mechanical Lagrangian, with $\omega_x,\omega_y>0$,
\begin{equation}
 L=\tfrac12(\dot q+\ddot x)^2+\tfrac12\dot x^2
   -\tfrac12\omega_x^2x^2-\tfrac12\omega_y^2(q+\dot x)^2.
 \label{eq:pgqc-degenerate-mechanics}
\end{equation}
Introduce $Q=\dot x$ and a multiplier enforcing this identity.
After eliminating the multiplier's auxiliary canonical pair, the
coordinates are $(x,Q,q)$ and
\begin{equation}
 H=\tfrac12p_q^2-\tfrac12Q^2+p_xQ
       +\tfrac12\omega_x^2x^2+\tfrac12\omega_y^2(q+Q)^2,
 \qquad \phi=p_Q-p_q=0.
 \label{eq:pgqc-degenerate-hamiltonian}
\end{equation}
The two momenta $p_Q,p_q$ coincide because the Hessian in
$(\dot Q,\dot q)$ is the rank-one matrix with every entry equal to one.
Canonical brackets give
\begin{equation}
 \chi=\{\phi,H\}=Q-p_x,
 \qquad \{\phi,\chi\}=-1,
 \qquad N_{\mathrm{phys}}=3-0-2/2=2.
 \label{eq:pgqc-second-class-pair}
\end{equation}
Preserving $\chi$ fixes the multiplier of $\phi$; it generates no gauge
freedom. On the constraint surface put $y=q+Q$. The canonical one-form
reduces to $p_x\,dx+p_q\,dy$, and the Hamiltonian becomes
\begin{equation}
 H_{\mathrm{red}}=\tfrac12(p_x^2+p_q^2
                         +\omega_x^2x^2+\omega_y^2y^2).
 \label{eq:pgqc-positive-reduced-hamiltonian}
\end{equation}
Two second-class constraints remove the extra pair and leave two stable
oscillators, although there are no first-class constraints.
For a coframe--connection action the analogous calculation must retain
the independent connection until its constraints are classified.
Elimination is justified by a map preserving the reduced symplectic
structure and dynamics, not solely by equality of expressions after
setting constraints to zero. Quantization adds domain and ordering
requirements to this classical equivalence.

\paragraph{Real characteristic speeds are not a complete evolution estimate.}
Strong hyperbolicity of a first-order reduction requires a uniformly
controlled diagonalization of its principal symbol, or an appropriate
uniformly positive symmetrizer, in addition to real characteristic
speeds. The constant system $\partial_tu=A\partial_xu$ with
\begin{equation}
 A=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 e^{ikAt}=e^{ikt}\left[I+ikt
                    \begin{pmatrix}0&1\\0&0\end{pmatrix}\right]
 \label{eq:pgqc-jordan-symbol}
\end{equation}
has real eigenvalues but growth proportional to $|k|t$, precluding a
frequency-uniform estimate at the same Sobolev order. Gauge-dependent
characteristic speeds can occur in legitimate gauge evolution equations.
Their presence alone neither removes a mode nor proves a physical
instability. Gauge fixing, the constraint subsystem, principal-symbol
estimates, and boundary conditions must be considered together.

\paragraph{A vanishing physical expectation can miss an anomaly.}
Suppose provisionally that a physical subspace is represented by an
orthogonal projection $P$ in an auxiliary Hilbert space. Even vanishing
of all compressed matrix elements only states $P\mathcal A P=0$.
For example,
\begin{equation}
 P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 \mathcal A=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 P\mathcal A P=0,\quad \mathcal A\binom10=\binom01.
 \label{eq:pgqc-compression-example}
\end{equation}
The operator takes a physical vector outside the physical subspace.
Moreover, commutators vanish algebraically on a common constraint kernel
whenever the products exist, and an empty physical space satisfies every
such test vacuously. In refined algebraic quantization physical states
can instead be distributions, as in \eqref{eq:rrc-clock-toy}; an auxiliary
orthogonal projection onto their kernel is then not available.

A substantive sufficient estimate uses a common domain and the correct
classical structure functions. For the benchmark
\eqref{eq:rrc-classical-hh}, write, at fixed $\hbar>0$,
\begin{equation}
 \begin{aligned}
 \mathcal A_h[N,M]&=(i\hbar)^{-1}
       [\widehat H_h[N],\widehat H_h[M]]-\widehat{C[Z]}_h,\\
 \|\mathcal A_h[N,M]\psi\|_{V_0}
       &\le\epsilon_h(N,M)\|\psi\|_{V_2},
       \qquad \epsilon_h(N,M)\longrightarrow0 .
 \end{aligned}
 \label{eq:pgqc-anomaly-criterion}
\end{equation}
The ordering of $\widehat{C[Z]}_h$ must include the metric dependence
of $Z$. Comparison maps are needed when the regulated spaces differ.
Proposition~\ref{prop:rrc-product-control} supplies one sufficient product
estimate, but not these gravitational bounds. This off-shell test must
be accompanied by a nontrivial positive physical construction with the
intended classical observables. An $O(\hbar)$ remainder can describe a
semiclassical approximation; at fixed $\hbar$ it is not a vanishing
cutoff error or a proof of exact anomaly cancellation.

Group averaging has similarly specific hypotheses. Under the
Giulini--Marolf assumptions, including their $L^1$ test-space condition,
invariance under the relevant group algebra, and a nonzero averaging
form, a compatible rigging map is unique up to normalization if it exists
\cite{GiuliniMarolf1999Uniqueness}. Their integrability requirements
include the specified modularly weighted measures for nonunimodular
groups. Mere convergence of one Haar integral, or an arbitrary convergent
regularization, does not supply these hypotheses. Louko and Molgado
exhibit a convergent indefinite averaging form for the $(1,1)$ oscillator
representation; under the uniqueness hypotheses it rules out a rigging
map for their chosen test space and observable structure
\cite{LoukoMolgado2004}. This is not a universal nonexistence statement
for every quantization of that classical system. Likewise, the relational
trinity of \cite{HoehnSmithLock2021Trinity} uses particular clock--system
constraints and spectral assumptions; it is not a theorem for all
ordinary Lie-group constraints, much less the full field-dependent
gravitational algebra.

\paragraph{Higher-derivative poles, physical positivity, and effective theory.}
The BFV formulation organizes gauge constraints and their ghost sector.
It does not by itself remove every negative-residue propagating mode.
In the quadratic-gravity calculation of Bellorin, B\'orquez, and Droguett,
the stated sign choice gives a massive transverse-traceless tensor and
one scalar with negative norm, while the massive transverse vector has
positive norm \cite{BellorinBorquezDroguett2026}. These are statements
about that calculation; classifying the present model requires its own
constraint reduction and physical observables.

A fakeon prescription changes the quantization of selected poles rather
than deriving their removal from the classical constraint algebra.
Fakeons can contribute internally to tree and loop amplitudes, but are
excluded from physical asymptotic states and the corresponding unitarity
cuts. The construction uses a specified nonanalytic continuation, with
average continuation across fake thresholds
\cite{Anselmi2018Fakeons}. Its physical cutting equations sum over
physical states. It therefore does not dispense with positive physical
probabilities, nor does it supply a positive physical space for an
arbitrary mother action. It also does not preserve ordinary microscopic
causality: the one-loop gravity analysis explicitly finds a causality
violation associated with the fakeon scale
\cite{AnselmiPiva2018Microcausality}. A perturbative fakeon construction
and a reflection-positive Euclidean reconstruction impose different
conditions; neither may be inferred merely by choosing a propagator pole.

The low-energy alternative admits a simple quantitative statement.
For a Euclidean scalar polarization with
$G_\ell(p)=[p^2(1+\ell^2p^2)]^{-1}$, let
$G_\ell^{(n)}(p)=p^{-2}\sum_{j=0}^n(-\ell^2p^2)^j$. At $p^2>0$,
the finite geometric-series identity gives
\begin{equation}
 G_\ell-G_\ell^{(n)}
   =\frac{(-\ell^2p^2)^{n+1}}{p^2(1+\ell^2p^2)},\qquad
 \frac{|G_\ell-G_\ell^{(n)}|}{|G_\ell|}
   \le(\ell^2\Lambda^2)^{n+1},\quad 0<p^2\le\Lambda^2.
 \label{eq:pgqc-eft-remainder}
\end{equation}
The bound is useful when $\ell\Lambda<1$. It bounds this propagator
expansion, not an interacting amplitude without further estimates,
and not the negative part of a physical inner product. Treating
higher-derivative operators perturbatively in an effective theory avoids
using its truncated action as an exact high-energy propagator; it does
not establish a positive ultraviolet completion of that propagator.

Power counting must use the actual high-momentum behavior. For a
connected four-dimensional graph, with propagator decay $p^{-r_e}$
on internal line $e$ and $d_v$ derivatives at vertex $v$,
\begin{equation}
 D=4L+\sum_v d_v-\sum_e r_e,
 \qquad L=I-V+1.
 \label{eq:pgqc-power-counting}
\end{equation}
Two-derivative Einstein power counting gives $D=2L+2$; if all relevant
propagators decay as $p^{-4}$ and all vertices carry at most four
derivatives, it gives $D\le4$. Mixed matter and gauge sectors require
their own line and vertex counts. Neither estimate proves positive
physical spectral weights. A negative component of a gauge-fixed
auxiliary propagator also cannot alone decide physical unitarity:
positivity tests concern physical observables under the stated spectral
assumptions. Finally, a Euclidean renormalization-group fixed point does
not supply Lorentzian constraint closure, causal reconstruction, or
the physical inner product without the corresponding additional results.

\subsection{Constraint-preserving diffusions and pathwise clock readings}
\label{subsec:pgqc-constrained-diffusions}

The geometric constraint problem also appears before quantization:
noise tangent to a curved surface produces a normal It\^o drift. This
drift is fixed by the curvature of the constraint surface. Keeping it
explicit separates geometric invariance from the choice of an optimal
approximation to an unconstrained stochastic model.

For a smooth regular constraint surface $\mathcal M=\{C_A=0\}$ and
an It\^o diffusion $dZ=b\,ds+\sum_r\sigma_r\,dW^r$, It\^o's formula
gives the local invariance conditions on $\mathcal M$:
\begin{equation}
 DC_A\sigma_r=0,\qquad
 DC_A b+\tfrac12\sum_r D^2C_A[\sigma_r,\sigma_r]=0.
 \label{eq:pgqc-ito-tangency}
\end{equation}
Under smooth local existence and uniqueness assumptions, these conditions
ensure invariance up to the lifetime of the solution. They are independent
of a particular projection convention. Stratonovich, It\^o-vector and
It\^o-jet projections are all manifold-valued constructions when defined
intrinsically. Armstrong, Brigo, and Ferrucci identify different local
approximation criteria: in their setting the It\^o-vector projection
minimizes the stated leading weak error after fixing the diffusion
approximation, whereas the It\^o-jet projection minimizes the stated
mean-square error relative to the metric-projected process
\cite{ArmstrongBrigoFerrucci2024}. These criteria are distinct from
constraint preservation. A numerical constraint residual can compare
discretizations but cannot by itself choose a unique continuous projection.

On the unit sphere $\mathbb S^{d-1}$, $d\ge2$, put
$P_x=I-xx^{\mathsf T}$ and let $U$ be smooth. The intrinsic
Stratonovich diffusion and its equivalent It\^o equation are
\begin{equation}
 \begin{aligned}
 dX&=-P_X\nabla U\,ds+\sqrt{2\theta}\,P_X\circ dW,\\
 dX&=[-P_X\nabla U-\theta(d-1)X]\,ds
                      +\sqrt{2\theta}\,P_X\,dW .
 \end{aligned}
 \label{eq:pgqc-sphere-sde}
\end{equation}
Here an arbitrary smooth ambient extension of $U$ can be used; its
projected gradient on the sphere is intrinsic. For the diffusion columns
$V_r(x)=P_xe_r$, differentiation gives
$\sum_r DV_r(x)V_r(x)=-(d-1)x$ on the sphere. Therefore the
Stratonovich-to-It\^o correction is $-\theta(d-1)x$. Since
$x^{\mathsf T}P_x=0$ and $\operatorname{tr}P_x=d-1$,
\begin{equation}
 d|X|^2=
 [-2\theta(d-1)+2\theta\operatorname{tr}P_X]\,ds=0.
 \label{eq:pgqc-sphere-constraint}
\end{equation}
The generator is
$\mathcal L=\theta\Delta_{\mathbb S}-\nabla_{\mathbb S}U\cdot
\nabla_{\mathbb S}$. Integration by parts on the compact sphere gives
the invariant law $Z^{-1}e^{-U/\theta}d\operatorname{vol}_{\mathbb S}$,
and, for smooth $f,g$,
\begin{equation}
 \int f\mathcal Lg\,d\nu
 =-\theta\int\nabla_{\mathbb S}f\cdot\nabla_{\mathbb S}g\,d\nu.
 \label{eq:pgqc-sphere-gibbs}
\end{equation}
This example verifies both the constraint and the Gibbs reference.
A time-stepping rule must still be checked separately: a generic Euler
step does not preserve the sphere exactly, and geometric projection of
a step does not automatically preserve the invariant law.

Finally, a clock function $T(Z)$ has It\^o differential and quadratic
variation
\begin{equation}
 dT=(\mathcal LT)\,ds+\sum_r DT\sigma_r\,dW^r,
 \qquad [T]_s=\int_0^s\sum_r|DT\sigma_r|^2\,du.
 \label{eq:pgqc-clock-variation}
\end{equation}
A positive drift does not ensure increasing readings along individual
paths: $T_s=s+\varepsilon W_s$ fails to be monotone for every
$\varepsilon>0$. A continuous monotone path has finite variation and
zero quadratic variation. Thus monotone diffusion clocks necessarily
satisfy $DT\sigma_r=0$ almost everywhere along their paths. Together
with $\mathcal LT\ge0$, this condition is sufficient for nondecreasing
readings; a uniform positive lower bound gives strictly increasing
readings while the chart remains valid. The spacetime condition that
$dT$ is timelike, the probabilistic condition of pathwise monotonicity,
and the identification of a physical clock with an auxiliary diffusion
parameter are three separate requirements.

The finite calculations above give explicit measure, reduction, and
stochastic-invariance results. Connecting them to an interacting quantum
geometry requires a single action and measure to satisfy the complete
gravitational constraints, regulator-uniform evolution and moment
estimates, and a nontrivial positive physical quantum construction.
Those connections are additional physical and analytic requirements;
the logarithmic Gaussian example alone does not select them.

\subsection{A finite covariant extension with controlled inverse coframes}
\label{subsec:sbr-covariant}

The preceding constructions isolate three physical requirements: a coframe
must transform with the local reference frame, inverse geometric observables
must be integrable, and the time evolution must use the declared interaction.
These requirements can be satisfied together in a finite Euclidean model.
The construction below changes both the coframe representation and its
probability law. It is an extension to be matched to the original mother
branch, rather than a change of coordinates in that branch.

Take a fixed finite graph with oriented edges, a finite list of plaquettes,
and four-dimensional internal Euclidean frames. At vertex $v$, set
$e_v=R_v\exp S_v$, with $R_v\in\mathrm{SO}(4)$ and
$S_v\in\operatorname{Sym}(4)$; let $\sigma_v\in\mathbb R$.
On edge $(v,w)$ take $U_{vw}\in\mathrm{SO}(4)$.
For local rotations $L_v$, prescribe
\begin{equation}
 R_v\mapsto L_vR_v,\qquad U_{vw}\mapsto L_vU_{vw}L_w^{-1},
 \qquad S_v\mapsto S_v,\quad \sigma_v\mapsto\sigma_v.
 \label{eq:sbr-local-action}
\end{equation}
Thus $e_v-U_{vw}e_w$ transforms as $L_v(e_v-U_{vw}e_w)$.
The graph and coordinate column indices remain fixed: local internal
rotations are being restored, not arbitrary changes of spacetime coordinates.

Normalize each Haar measure and put independent logarithmic Gaussians
$\nu_a$ of \eqref{eq:pgqc-log-gaussian} on the coframes, and normalized
densities proportional to $e^{-b\sigma_v^2}$ on the scalars, with $a,b>0$.
Call the product reference measure $\nu_{a,b,h}$. For nonnegative
$\kappa,f^2,\eta$ and $\alpha\ge0$, define
\begin{align}
 W_h={}&\frac\kappa2\sum_{(v,w)}\|e_v-U_{vw}e_w\|_F^2
       +\sum_p\omega_{v(p)}k_p(U)
       +\frac{f^2}{2}\sum_{(v,w)}(\sigma_v-\sigma_w)^2,\label{eq:sbr-W}\\
 \omega_v={}&e^{-\alpha\sigma_v}
       \left(1+\eta\frac{\operatorname{tr}S_v^2}{1+\operatorname{tr}S_v^2}\right),
 \qquad k_p(U)=4-\operatorname{tr}U_p.\nonumber
\end{align}
Here $v(p)$ is a declared base vertex of each plaquette and $U_p$ is its
oriented holonomy. Since $U_p\in\mathrm{SO}(4)$, $k_p\ge0$.
All quantities in this construction are dimensionless after fixing a
coframe scale, a scalar scale, and an energy unit.

\begin{proposition}[A finite covariant Gibbs law]
\label{prop:sbr-covariant}
The law $d\mu_h=Z_h^{-1}e^{-W_h}d\nu_{a,b,h}$ is well defined,
locally $\mathrm{SO}(4)$ invariant, and has all positive inverse-coframe
moments at each vertex. More precisely, for $r>0$,
\begin{equation}
 0<Z_h\le1,\qquad
 \mathbb E_{\mu_h}(\det e_v)^{-r}\le Z_h^{-1}e^{r^2/a},\qquad
 \mathbb E_{\mu_h}\|e_v^{-1}\|_F^r
 \le Z_h^{-1}2^{r+5}e^{r^2/(2a)}.
 \label{eq:sbr-moments}
\end{equation}
On the product Riemannian configuration space, its gradient Dirichlet form
has a conservative reversible realization and only constants have zero
Dirichlet energy. It therefore has a unique invariant probability density
relative to $\mu_h$.
\end{proposition}
\begin{proof}
Every summand of $W_h$ is nonnegative and smooth. The integrand
$e^{-W_h}$ is strictly positive at every finite configuration, proving
$0<Z_h\le1$. Equation~\eqref{eq:sbr-local-action}, orthogonal invariance
of the Frobenius norm, and conjugation invariance of the plaquette trace
give invariance of $W_h$. Left invariance of Haar measure gives invariance
of the reference law. For a nonnegative observable $F$,
$\mathbb E_{\mu_h}F\le Z_h^{-1}\mathbb E_{\nu_{a,b,h}}F$.
Apply the previously calculated logarithmic Gaussian moments to obtain
\eqref{eq:sbr-moments}.

Write $\Phi_h=a\sum_v\operatorname{tr}S_v^2+b\sum_v\sigma_v^2+W_h$.
The smooth positive density proportional to $e^{-\Phi_h}$ defines the
closed gradient form
$\mathcal E_h(f,f)=\theta\int|\nabla f|^2d\mu_h$.
Choose smooth radial cutoffs in the noncompact coordinates, equal to one
on a ball of radius $R$, vanishing outside radius $2R$, and with gradient
bounded by $C/R$. They converge to one in $L^2(\mu_h)$ and their energies
are at most $\theta C^2/R^2$. Hence the constant function belongs to the
form domain with zero energy, and the associated symmetric Markov
semigroup is conservative. A function of zero energy has zero weak
gradient; connectedness and the strictly positive density imply that it
is constant. This gives irreducibility and uniqueness of the invariant
probability density. The generator on compactly supported smooth functions is
\begin{equation}
 \mathcal L_h=\theta\Delta-\theta\nabla\Phi_h\cdot\nabla,
 \qquad
 \frac{d}{dt}\left[\theta\int f_t\log f_t\,d\mu_h\right]
 =-\theta^2\int\frac{|\nabla f_t|^2}{f_t}\,d\mu_h.
 \label{eq:sbr-entropy}
\end{equation}
The identity follows by integration by parts for positive smooth densities
with finite dissipation; approximation extends the integrated inequality
to the usual finite-entropy domain.
\end{proof}

The thermodynamic content of this model is specific. The reference energy
is $E_h=\theta\Phi_h$, the chosen mobility is the identity in the specified
product metric, and its covariance is $2\theta$ times that mobility.
Equation~\eqref{eq:sbr-entropy} is therefore a free-energy balance for this
declared isothermal dynamics. Identification with measured bath entropy
still uses the heat convention and local detailed balance developed earlier.
Neither the equilibrium density alone nor local rotation invariance fixes
the mobility, the clock, or $a,b$.

There is also an exact internal constraint statement. On the cotangent
bundle, the infinitesimal site action now moves $R_v$ as well as the links.
With the moment-map convention of Proposition~\ref{prop:stm-gauss-closure},
its Gauss generator pairs the momenta with these variations:
\begin{equation}
 G[\xi]=\sum_{(v,w)}p_{U_{vw}}(\xi_vU_{vw}-U_{vw}\xi_w)
           +\sum_v p_{R_v}(\xi_vR_v).
 \label{eq:sbr-gauss}
\end{equation}
Cotangent-lift equivariance gives the same internal Lie algebra and any
invariant Hamiltonian preserves $G=0$. Omitting the second sum would
omit the coframe charge. These are internal rotation constraints on a fixed
graph; lapse and shift constraints have not been constructed here.
Moreover, the positive Euclidean action above has not been derived by
reducing the full mother group. Its matching, Lorentzian continuation,
and regulator dependence remain distinct questions. In particular,
$Z_h^{-1}$ in \eqref{eq:sbr-moments} need not be uniformly bounded as
the graph grows.

\subsection{Exact temporal normalization and the retained inertia}
\label{subsec:sbr-normalization}

A second connection concerns the time coordinate. A field-dependent
normalization repeated at each time slice can change the limiting
Hamiltonian, even when it seems harmless in a single integral. The
retained $U(1)$ mode allows this effect to be computed without an expansion
of the full field theory. Put $w=e^{-\alpha\sigma}$, $w(0)=1$, and let
$\epsilon>0$ denote the temporal spacing. The Wilson row integral is
\begin{equation}
 c_\epsilon(\sigma)=\int_{-\pi}^{\pi}
 e^{-Iw(\sigma)(1-\cos q)/\epsilon}\,dq
 =2\pi e^{-z}I_0(z),\quad z=\frac{Iw(\sigma)}\epsilon,
 \quad R_\epsilon=\frac{c_\epsilon(\sigma)}{c_\epsilon(0)}.
 \label{eq:sbr-bessel-row}
\end{equation}
$I_0$ is the modified Bessel function. To specify how this row factor
enters a transfer operator, consider the symmetric arrangement
$T_{\rm raw}=R_\epsilon^{1/2}T_{\rm norm}R_\epsilon^{1/2}$,
where each $R_\epsilon$ acts by multiplication. This is a declared
kernel arrangement; an arbitrary mother kernel need not factor this way.

\begin{proposition}[Endpoint compensation for one compact mode]
\label{prop:sbr-endpoints}
In this arrangement the exact compensating kernel multiplier is
\begin{equation}
 N_\epsilon(\sigma,\sigma')
 =R_\epsilon(\sigma)^{-1/2}R_\epsilon(\sigma')^{-1/2}.
 \label{eq:sbr-exact-compensation}
\end{equation}
Uniformly on each fixed compact scalar interval,
\begin{equation}
 \log R_\epsilon=-\tfrac12\log w
 +\frac\epsilon{8I}(w^{-1}-1)+O(\epsilon^2).
 \label{eq:sbr-row-expansion}
\end{equation}
Thus its leading endpoint multiplier is
$w(\sigma)^{1/4}w(\sigma')^{1/4}$.
\end{proposition}
\begin{proof}
Multiplication by \eqref{eq:sbr-exact-compensation} cancels the two
endpoint factors algebraically. The large-$z$ formula
$I_0(z)=e^z(2\pi z)^{-1/2}(1+1/(8z)+O(z^{-2}))$
gives \eqref{eq:sbr-row-expansion}, since $w$ is bounded above and below
on the specified interval. Taking minus one half of this logarithm gives
the quarter power at each endpoint.
\end{proof}

For a constant scalar value, the uncompensated effective contribution
$U_\epsilon=-\epsilon^{-1}\log R_\epsilon$ is
\begin{equation}
 U_\epsilon=-\frac{\alpha\sigma}{2\epsilon}
            -\frac{e^{\alpha\sigma}-1}{8I}+O(\epsilon).
 \label{eq:sbr-row-potential}
\end{equation}
A half power of $w$ at each endpoint overcompensates and leaves the
opposite divergence $+\alpha\sigma/(2\epsilon)$. A quarter power at
each endpoint cancels the divergence but leaves the finite term
$-(e^{\alpha\sigma}-1)/(8I)$. Exact compensation cancels the entire
declared row factor. For $d$ independent Gaussian kinetic coordinates
with the same scalar weight, the leading endpoint exponent is $d/4$;
with a general kinetic matrix it is the corresponding determinant factor.
The exponent must therefore be computed for the retained variables.

For example, the synthetic values $I=1$, $\alpha=0.3$, $\sigma=1$ give
the following direct Bessel evaluations. The last column concerns only
the row contribution, not the complete Hamiltonian.
\begin{center}
\small
\begin{tabular}{rrrr}
\hline
$\epsilon$ & $\epsilon U_{\rm raw}$ & $\epsilon U_{1/2}$ & $U_{1/4}$\\
\hline
0.10000 & $-0.15501838$ & $0.14498162$ & $-0.05018378$\\
0.05000 & $-0.15232871$ & $0.14767129$ & $-0.04657415$\\
0.02500 & $-0.15112701$ & $0.14887299$ & $-0.04508030$\\
0.01250 & $-0.15055487$ & $0.14944513$ & $-0.04438996$\\
0.00625 & $-0.15027536$ & $0.14972464$ & $-0.04405726$\\
\hline
Limit & $-0.15$ & $0.15$ & $-0.04373235$\\
\hline
\end{tabular}
\end{center}
\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{temporal_endpoint_normalization.pdf}
\caption{Synthetic normalization calculation for one retained compact mode.
Left: the uncompensated and half-power choices have opposite divergent
potentials. Right: quarter-power compensation leaves a finite potential,
whereas the exact Bessel ratio removes the declared row factor.}
\label{fig:sbr-normalization}
\end{figure}

Normalization does not remove the matched inertia $Iw(\sigma)$ in
\eqref{eq:stm-legendre}. Rescaling the angle by a scalar-dependent factor
would change its periodicity and introduce mixed derivatives when the
scalar moves. Nor does the factor $J(\Delta\sigma)^2/(2\epsilon)$ in a
short-time action imply a Hamiltonian inertia proportional to
$\epsilon^{-1}$: the factor $\epsilon^{-1}$ arises from integrating a
squared velocity over a time step. Temporal normalization, kinetic
matching, and spatial regulator removal are separate operations.

\subsection{Nondegeneracy at a stated observation scale}
\label{subsec:sbr-resolution}

An observation averages fields over a finite region. This gives a useful
nondegeneracy question that is weaker than controlling the smallest
coframe determinant at every regulator vertex. Fix the coordinate
reference volume used to define $D_v=\det e_v>0$, and deterministic
weights $b_{jv}\ge0$ with $\sum_v b_{jv}=1$ for $j=1,\ldots,M$.
Define $\bar D_j=\sum_v b_{jv}D_v$; these are averages of a density
relative to that fixed volume, not coordinate-independent scalars without
an observation prescription.

\begin{proposition}[Finite-resolution determinant bound]
\label{prop:sbr-resolution}
Suppose, for every $r>0$ and vertex $v$,
$\mathbb E D_v^{-r}\le C_h e^{r^2/a}$, with $C_h\ge1$.
Then, for $0<\delta<1$,
\begin{equation}
 \mathbb E\bar D_j^{-r}\le C_h e^{r^2/a},\qquad
 \mathbb P\{\min_j\bar D_j<\delta\}
 \le\min\{1,MC_h e^{-a\log^2(1/\delta)/4}\}.
 \label{eq:sbr-resolution-bound}
\end{equation}
No independence assumption is required.
\end{proposition}
\begin{proof}
Convexity of $x\mapsto x^{-r}$ gives
$\bar D_j^{-r}\le\sum_v b_{jv}D_v^{-r}$.
Markov's inequality and a union bound then give
$MC_h\delta^r e^{r^2/a}$. Its exponent
$r\log\delta+r^2/a$ is minimized at
$r=(a/2)\log(1/\delta)$, proving the assertion.
\end{proof}

For the product logarithmic law, $C_h=1$. For the interacting model of
Proposition~\ref{prop:sbr-covariant}, $C_h=Z_h^{-1}$ is available and
must be retained. If $\bar D(x)$ is also defined for continuously located
observations, assume its Lipschitz constant is at most $K_L$ outside
an event of probability $\zeta$. An $\eta$-net with $M(\eta)$ centers
then gives, for every $r>0$,
\begin{equation}
 \mathbb P\{\inf_x\bar D(x)<\delta\}
 \le\min\{1,\zeta+M(\eta)C_h(\delta+K_L\eta)^r e^{r^2/a}\}.
 \label{eq:sbr-net-bound}
\end{equation}
Indeed an observation below $\delta$ has a net center below
$\delta+K_L\eta$ on the Lipschitz event. Spatial regularity and uniform
control of $C_h$ would still have to be proved for a continuum claim.

The need for joint control can be seen without asymptotics. Under the
one-vertex logarithmic law, $\log D$ is Gaussian with variance $2/a$.
For $a=1$ and $\delta=0.1$, the one-vertex probability is approximately
$0.05174405$. For $N=10$ independent vertices the minimum falls below
$\delta$ with probability $0.41216455$; for $N=100$ the probability is
$0.99507328$. Perfectly correlated copies keep the one-vertex probability
for every $N$. The same marginals therefore do not determine the
large-graph event. A union upper bound that grows beyond one proves
neither degeneration nor nondegeneration. Finally,
$e=\operatorname{diag}(z,z^{-1},1,1)$ has determinant one while
$\|e^{-1}\|_F^2=z^2+z^{-2}+2$ diverges as $z\to\infty$.
Determinant control must be supplemented by shape control when inverse
metrics are the observable of interest.

\subsection{Equilibrium preservation does not select a physical clock}
\label{subsec:sbr-clock}

The equilibrium reference constrains admissible dynamics, but a reference
density does not determine the rate of physical evolution. This is
particularly relevant when a thermodynamic model is matched to a
field-theoretic clock. Let $\pi\propto e^{-U/\theta}$, and write the
reversible diffusion generator in fixed Euclidean coordinates as
\begin{equation}
 Lf=\theta\pi^{-1}\nabla\!\cdot(\pi\Gamma\nabla f)
 =\theta\nabla\!\cdot(\Gamma\nabla f)-\Gamma\nabla U\cdot\nabla f.
 \label{eq:sbr-clock-generator}
\end{equation}
Here $\Gamma$ is symmetric positive definite. Under the time change
$dt=r(X_s)ds$, with smooth $0<c\le r\le C$, the new generator and
stationary law are
\begin{equation}
 L_r=r^{-1}L,\qquad d\pi_r=Z_r^{-1}r\,d\pi,
 \qquad Z_r=\int r\,d\pi.
 \label{eq:sbr-clock-change}
\end{equation}
To verify stationarity, integrate $L_rf$ against $\pi_r$ and cancel $r$.
More explicitly, choose $\Gamma_r=\Gamma/r$ and
$U_r=U-\theta\log r$. The derivative of $r^{-1}$ in the divergence
term cancels the derivative of $-\theta\log r$ in the drift, leaving
$L/r$. The Dirichlet form becomes $\mathcal E_r=\mathcal E/Z_r$.
Although $U_r$ represents the new occupation density, this algebra does
not show that a mechanical energy has changed solely because a clock
has been relabelled. Physical heat and work must use the calibrated
generator and the declared bath model.

For a concrete obstruction, take
$L_a=\theta\partial_y^2-2\theta a y\partial_y$ and
$r(y)=e^{-(a'-a)y^2}$ with $a,a'>0$. The stationary density after time
change is still Gaussian, proportional to $e^{-a'y^2}$, but its diffusion
coefficient is $\theta/r(y)$ and is nonconstant if $a'\ne a$.
Thus the Gaussian Gibbs family is preserved while the constant-diffusion
Ornstein--Uhlenbeck family is not. Although this $r$ need not be bounded,
its stationary mean is finite and positive; ergodicity of the original
process gives $\int_0^s r(X_u)du\to\infty$, so the time change remains
conservative. Even a constant $r$ leaves a global clock-scale freedom.
Selecting a physical time therefore requires a dynamical matching or a
clock observable beyond membership in a Gibbs family.

\subsection{Backreaction from the same shared weight}
\label{subsec:sbr-backreaction}

The retained mechanical model now gives a quantitative test of how a
common weight affects an observable. A changing scalar changes both the
gauge kinetic energy and its restoring force. The leading frequency at
a fixed scalar value is consequently independent of that weight, while
energy exchanged with a moving scalar gives an amplitude-dependent
correction. This distinction determines which experiment the model
would require.

Write $K=K_\sigma>0$, $x=\sigma-\sigma_0$, and
$w_0=e^{-\alpha\sigma_0}$. The previous branch has $\sigma_0=0$;
a displaced reference requires an explicitly included preparation or
stabilizing potential $K(\sigma-\sigma_0)^2/2$. With
$\omega_0^2=\beta/I$ and $\Omega^2=K/J$, the exact equations are
\begin{align}
 \ddot q-\alpha\dot x\dot q+\omega_0^2\sin q&=0,\label{eq:sbr-exact-q}\\
 J\ddot x+Kx&=\alpha w_0e^{-\alpha x}
       [\beta(1-\cos q)-I\dot q^2/2].\label{eq:sbr-exact-x}
\end{align}
Their conserved energy is
\begin{equation}
 E=\tfrac12 Iw_0e^{-\alpha x}\dot q^2+\tfrac12 J\dot x^2
       +\beta w_0e^{-\alpha x}(1-\cos q)+\tfrac12 Kx^2.
 \label{eq:sbr-energy}
\end{equation}
The scalar source contains a potential contribution and a kinetic
contribution with opposite signs. Substitution of $q=A\cos\omega_0t$
gives $F\cos2\omega_0t$ to order $A^2$, where
\begin{equation}
 F=\tfrac12\alpha\beta w_0A^2,\qquad
 \Delta=K-4J\omega_0^2,\qquad B=F/\Delta.
 \label{eq:sbr-response-parameters}
\end{equation}
Its mean vanishes at this order. For $\Delta\ne0$, the periodic
particular solution is $B\cos2\omega_0t$, whereas zero scalar position
and velocity initially give
\begin{equation}
 x_a(t)=B(\cos2\omega_0t-\cos\Omega t).
 \label{eq:sbr-transient}
\end{equation}
At $\Omega=2\omega_0$, direct resonant forcing instead gives
\[
 x_a(t)=\frac{\alpha\beta w_0A^2}{8J\omega_0}\,t\sin2\omega_0t.
\]
The static denominator $K$ cannot replace $\Delta$ in an oscillatory
response, and proximity to resonance requires a different approximation.

For a smooth small-amplitude periodic branch admitting a regular expansion,
the order-$A^3$ equation for $q$ contains the fundamental forcing
$\omega_0^2A^3/8+\alpha B A\omega_0^2$.
The first term follows from $\cos^3 t=(3\cos t+\cos3t)/4$;
the second follows from
$2\sin2t\sin t=\cos t-\cos3t$ in $\alpha\dot x\dot q$.
Removing the secular fundamental term therefore gives the coefficient
\begin{equation}
 \frac{\omega-\omega_0}{\omega_0}
 =-\frac{A^2}{16}
  -\frac{\alpha^2\beta w_0 A^2}{4\Delta}+O(A^4).
 \label{eq:sbr-frequency}
\end{equation}
This coefficient calculation presumes such a regular branch and excludes
the displayed resonance. It does not establish its global existence or
a uniform remainder for arbitrary preparations. A finite-time estimate
for an explicitly prepared trajectory can, however, be proved directly.

\begin{proposition}[Finite-time response estimate]
\label{prop:sbr-finite-time}
Assume $I,J,\beta,K,w_0>0$, $\alpha\ge0$, $0<A<\pi$ and
$\Delta\ne0$. Let the exact solution start at
$(q,\dot q,x,\dot x)=(A,0,0,0)$, and set
$y_a=(A\cos\omega_0t,-A\omega_0\sin\omega_0t,x_a,\dot x_a)$.
Define $E_0=\beta w_0(1-\cos A)$ and
\begin{align}
 S_e&=\sqrt{2E_0/K},& w_-&=w_0e^{-\alpha S_e},&
 Q_e&=\arccos(1-E_0/(\beta w_-)),\nonumber\\
 V_e&=\sqrt{2E_0/(Iw_-)},&Z_e&=\sqrt{2E_0/J},&
 S_a&=2|B|,\quad Z_a=|B|(2\omega_0+\Omega).
 \label{eq:sbr-region-initial}
\end{align}
Require $E_0<2\beta w_-$ and put
\begin{align}
 Q&=\max(Q_e,A),\quad V=\max(V_e,A\omega_0),\quad S=\max(S_e,S_a),\nonumber\\
 Z&=\max(Z_e,Z_a),\qquad w_+=w_0e^{\alpha S}.
 \label{eq:sbr-region}
\end{align}
In the norm $\|y\|_E^2=\omega_0^2q^2+v^2+\Omega^2x^2+z^2$,
the exact error obeys, for every finite $t\ge0$,
\begin{equation}
 \|y(t)-y_a(t)\|_E\le\eta\frac{e^{L_Et}-1}{L_E},
 \label{eq:sbr-error-bound}
\end{equation}
with the continuous interpretation $\eta t$ if $L_E=0$, where
\begin{align}
 \eta_v&=\omega_0^2A^3/6+\alpha Z_aA\omega_0,\nonumber\\
 \eta_z&=\frac{\alpha\beta w_0}{J}
   \left[\frac{A^2}{2}(e^{\alpha S_a}-1)+e^{\alpha S_a}\frac{A^4}{24}\right],
 \qquad\eta=(\eta_v^2+\eta_z^2)^{1/2},\label{eq:sbr-residual}\\
 L_E^2&=\left(\frac{\omega_0Q^2}{2}\right)^2+(\alpha Z)^2+(\alpha V)^2
       +\left(\frac{\alpha\beta w_+Q}{J\omega_0}\right)^2\nonumber\\
 &\quad+\left(\frac{\alpha Iw_+V}{J}\right)^2
       +\left[\frac{\alpha^2w_+(\beta Q^2+IV^2)}{2J\Omega}\right]^2.
 \label{eq:sbr-Lipschitz}
\end{align}
\end{proposition}
\begin{proof}
Energy conservation gives $|x|\le S_e$, $|\dot x|\le Z_e$ and
$|\dot q|\le V_e$. A continuous trajectory from $A\in(0,\pi)$ cannot
reach either $q=\pi$ or $q=-\pi$, because its potential energy there is
at least $2\beta w_->E_0$. On this connected potential well it therefore
satisfies $|q|\le Q_e$. The approximate trajectory lies in the enlarged
box \eqref{eq:sbr-region}, so every line segment between the two
trajectories lies in that box. These bounds also prevent finite-time
escape of the exact solution.

Separate the first-order vector field as $\dot y=\mathsf Ay+N(y)$,
where $\mathsf A$ is the direct sum of the two harmonic oscillators and
\begin{equation}
 N(y)=\left(0,\alpha zv+\omega_0^2(q-\sin q),0,
 \frac{\alpha w_0e^{-\alpha x}}J[\beta(1-\cos q)-Iv^2/2]\right).
 \label{eq:sbr-nonlinearity}
\end{equation}
The linear group is an isometry in $\|\cdot\|_E$. The six possibly
nonzero entries of the weighted Jacobian of $N$ have the bounds whose
squares appear in \eqref{eq:sbr-Lipschitz}. Here one uses
$|\sin q|\le|q|$ and $1-\cos q\le q^2/2$. Their Frobenius norm
bounds the operator norm, giving a Lipschitz constant $L_E$ on the box.

Only the velocity equations have a residual at $y_a$.
The bound $|q-\sin q|\le|q|^3/6$ gives $\eta_v$.
For the scalar equation,
\begin{equation}
 \beta(1-\cos q_a)-Iv_a^2/2
 =\tfrac12\beta A^2\cos2\omega_0t+\rho(t),
 \qquad |\rho(t)|\le\beta A^4/24.
 \label{eq:sbr-source-remainder}
\end{equation}
Multiply by $e^{-\alpha x_a}$ and use
$|e^{-\alpha x_a}-1|\le e^{\alpha S_a}-1$ to obtain $\eta_z$.
Variation of constants then bounds the error by
$\int_0^t(L_E\|y(s)-y_a(s)\|_E+\eta)ds$.
Gronwall's inequality gives \eqref{eq:sbr-error-bound} because the
initial error is zero.
\end{proof}

The estimate controls a complete trajectory in fixed time units, not only
the scalar amplitude. It can be conservative over long observation windows
because it grows exponentially. A small frequency correction therefore
still needs a phase-error estimate, a sufficiently long calibrated
measurement, and detector noise below the signal. In particular,
\eqref{eq:sbr-error-bound} supplies no automatic experimental resolution.

\paragraph{Synthetic comparisons without changing the parameters.}
Fix $I=J=\beta=1$, $K=9$, $\alpha=0.3$, and $\sigma_0=0$.
For zero scalar initial data, integrate the complete equations
\eqref{eq:sbr-exact-q}--\eqref{eq:sbr-exact-x} for $T=2\pi$.
An eighth-order DOP853 calculation uses relative tolerance $2\cdot10^{-12}$,
absolute tolerance $2\cdot10^{-14}$, and maximum step $0.025$.
The table compares the largest error on 2001 equally spaced samples
with the analytic bound at $T$, which also bounds all earlier times.
\begin{center}
\small
\begin{tabular}{rrrr}
\hline
$A$ & $L_E$ & Sampled maximum error & Bound at $T$\\
\hline
0.05 & 0.03015577 & $5.26033\cdot10^{-5}$ & $1.83037\cdot10^{-4}$\\
0.10 & 0.06072202 & $4.20385\cdot10^{-4}$ & $1.61928\cdot10^{-3}$\\
0.20 & 0.12368627 & $3.34897\cdot10^{-3}$ & $1.60915\cdot10^{-2}$\\
\hline
\end{tabular}
\end{center}
The maximum sampled relative energy drift is below $7.5\cdot10^{-14}$.
This is a numerical conservation check; floating-point integration is not
an interval enclosure of the exact trajectory.

A separate long-time calculation uses the same coefficients and
$(q,\dot q,x,\dot x)=(A,0,B,0)$, which matches the periodic preparation
through order $A^2$. DOP853 tolerances are $2\cdot10^{-11}$ and
$2\cdot10^{-13}$, the maximum step is $0.15$, and the duration is
$240\pi$; frequency is measured from successive peaks after $40\pi$.
For $A=0.05,0.10,0.20$, respectively, the measured frequencies are
$0.999832510370$, $0.999330165599$, and $0.997322636213$.
Equation~\eqref{eq:sbr-frequency} gives $0.999832500000$,
$0.999330000000$, and $0.997320000000$. The coefficients approach
$(1-\omega)/A^2=0.067$, whereas the frozen-scalar pendulum has leading
coefficient $1/16=0.0625$. Its exact comparator is
$\pi/[2\mathsf K(\sin^2(A/2))]$, where
$\mathsf K(m)=\int_0^{\pi/2}(1-m\sin^2u)^{-1/2}du$.
No coefficient is fitted between these comparisons. The two initial
preparations must be distinguished: the finite-time theorem above
addresses the zero-scalar preparation, not the long-time peak estimator.
\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{shared_weight_response_certificate.pdf}
\caption{Synthetic shared-weight response. Left: frequencies from the
coupled equations, compared with the frozen-scalar pendulum and the
perturbative coefficient, using the same registered parameters. Right:
the zero-scalar preparation at $A=0.1$, compared with the analytic
finite-time error bound. These simulations are finite-model calculations,
not observations of a new interaction.}
\label{fig:sbr-response}
\end{figure}

\subsection{What the finite construction requires of the field theory}
\label{subsec:sbr-spectrum}

The finite results give concrete tests for an extension to fluctuating
geometry. Such an extension must identify its independent fields and
reduce their complete constrained spectrum. Up to ten broken symmetry
directions can be represented in a vierbein in suitable spontaneous
Lorentz- and diffeomorphism-breaking models
\cite{BluhmKostelecky2005}; this is not a count of ten propagating
massless particles. Gauge directions, first- and second-class constraints,
and kinetic degeneracies change the physical count. Massive negative-norm
or tachyonic modes must be tested as well as massless polarizations.
The teleparallel equivalent of general relativity is equivalent to GR
under its defining assumptions \cite{Maluf2013}; extra modes in modified
teleparallel theories cannot be assigned to TEGR itself. An independent
Palatini connection can be auxiliary. Its spectrum depends on its action
and cannot be inferred from a universal ``two plus five'' count.

Constraint closure must likewise refer to the specified generators.
Loll's lattice calculation concerns the spatial diffeomorphism commutator
in a particular construction and its small-spacing behavior
\cite{Loll1998}. It does not preclude exact finite internal Gauss closure,
and it does not supply the missing Hamiltonian and mixed brackets of
the present mother theory. If a deformed gravitational algebra is used,
its generators, structure functions, Jacobi identities, error topology,
and common continuum limit must all be specified. These requirements
cannot be replaced by the fact that a finite symmetry exists.

Finally, a local one-loop expansion cannot decide a far negative
log-coframe tail without a uniform remainder and a coercive estimate
there. Nor does a nonzero projection of a constraint onto a Hessian
nullspace establish ghost removal: the full reduced Hamiltonian and its
inner product are needed. A fakeon prescription is a distinct physical
choice involving analytic continuation and microscopic causality
\cite{Anselmi2018Fakeons,AnselmiPiva2018Microcausality}.
Discrete spatial momentum alone is not a no-go theorem for that
prescription; lattice dispersion functions can have analytic extensions
and time can remain continuous. Conversely, the present finite
construction does not implement such a prescription. The earlier
negative-residue reflection test for the unchanged higher-derivative
tensor kernel remains applicable. A positive transfer operator for the
retained compact model cannot remove that obstruction in a different
physical sector. The new finite estimates identify what can be matched
and calculated now, while leaving a precise spectral and dynamical task
for the complete theory.

\subsection{A conditional Galerkin continuum theorem}
\label{subsec:galerkin_continuum}

We give explicit sufficient hypotheses for a compactness and
identification argument. They include uniform control of a stronger spatial
norm and are stronger than the assumptions used in many variational SPDE
existence theorems. This strength makes the convergence topology and every
passage to a limit unambiguous.

Let \(V\Subset H\equiv H^*\hookrightarrow V^*\) be a Gelfand triple of
separable Hilbert spaces with dense continuous embeddings and compact
embedding \(V\hookrightarrow H\). Let \(U\) be another separable Hilbert
space. Choose nested finite-dimensional spaces \(H_N\subset V\) with dense
union in \(V\), and let \(P_N:H\to H_N\) be their orthogonal projections.
Assume \(P_Nv\to v\) in \(V\) for every \(v\in V\). The uniform boundedness
principle then gives \(\sup_N\|P_N\|_{V\to V}<\infty\). Extend \(P_N\) to
\(V^*\) by
\(\langle P_N\ell,v\rangle_{V^*,V}
=\langle\ell,P_Nv\rangle_{V^*,V}\).

Let
\begin{equation}\label{eq:expanded_display_015}
B:V\to V^*,\qquad
 \Sigma:V\to\mathcal L_2(U,H)
\end{equation}
be Borel maps, where \(\mathcal L_2\) denotes the Hilbert--Schmidt class.
The drift \(B\) includes any correction required by the reference measure
and the mobility. For the constant-mobility, flat-reference version of
\eqref{eq:master_sde}, it is
\(-\Mob\operatorname{grad}_{\mathbb G}\Scal_{\mathrm M}\) on its domain.
Assume that the finite-dimensional equations
\begin{equation}\label{eq:galerkin_sde}
 \dd X_t^N=B_N(X_t^N)\,\dd t+\Sigma_N(X_t^N)\,\dd W_t,
 \qquad X_0^N\in H_N ,
\end{equation}
have non-explosive continuous solutions. The driving process is cylindrical
on \(U\), and \(\Sigma_N(x)\in\mathcal L_2(U,H_N)\). For \(R<\infty\), set
\begin{equation}\label{eq:galerkin_residuals}
 \begin{aligned}
 r_{N,R}^{B}
 &=\sup_{\substack{x\in H_N\\\|x\|_V\le R}}
       \|B_N(x)-P_NB(x)\|_{V^*},\\
 r_{N,R}^{\Sigma}
 &=\sup_{\substack{x\in H_N\\\|x\|_V\le R}}
       \|\Sigma_N(x)-P_N\Sigma(x)\|_{\mathcal L_2(U,H)} .
 \end{aligned}
\end{equation}
The initial laws converge weakly to a probability \(\nu_0\) on \(H\).
One sufficient, stronger initial-data condition on a common space is
\begin{equation}\label{eq:galerkin_initial_residual}
 \E\|X_0^N-P_NX_0\|_H^2\longrightarrow0,
 \qquad \Law(X_0)=\nu_0,\quad \E\|X_0\|_H^2<\infty .
\end{equation}

\begin{theorem}[Conditional Galerkin-to-continuum convergence]
\label{thm:galerkin_continuum}
Suppose that the preceding setup and the following assumptions hold for
every \(T<\infty\).
\begin{enumerate}[label=(G\arabic*),ref=G\arabic*]
\item\label{hyp:G1} For every \(R<\infty\),
\(r_{N,R}^B+r_{N,R}^{\Sigma}\to0\).
On the ball \(K_R=\{v\in V:\|v\|_V\le R\}\), the norms
\(\|B(v)\|_{V^*}\) and \(\|\Sigma(v)\|_{\mathcal L_2(U,H)}\) are bounded.
Whenever \(v_n,v\in K_R\) and \(v_n\to v\) in \(H\), one has
\begin{equation}\label{eq:expanded_display_016}
\langle B(v_n),\varphi\rangle_{V^*,V}
 \to\langle B(v),\varphi\rangle_{V^*,V}\quad(\varphi\in V), \|\Sigma(v_n)-\Sigma(v)\|_{\mathcal L_2(U,H)}\to0 .
\end{equation}
\item\label{hyp:G2} For some \(\delta>0\) and \(C_T<\infty\), independent of \(N\),
\begin{equation}\label{eq:galerkin_energy_bound}
 \begin{gathered}
 \sup_N\E\Bigg[
 \sup_{t\le T}\|X_t^N\|_V^{2+\delta} +\left(\int_0^T\|B_N(X_s^N)\|_{V^*}\,\dd s\right)^{2+\delta} \\
 +\left(\int_0^T
       \|\Sigma_N(X_s^N)\|_{\mathcal L_2(U,H)}^2\,\dd s
       \right)^{1+\delta/2}
 \Bigg]\le C_T .
\end{gathered}
\end{equation}
In particular, this supplies the spatial localization
\begin{equation}\label{eq:galerkin_V_localization}
 \sup_N\Prob\left(\sup_{t\le T}\|X_t^N\|_V>R\right)
 \le C_T R^{-(2+\delta)} .
\end{equation}
\item\label{hyp:G3} For some \(p>2\), \(\alpha>0\), and \(C_{T,p}<\infty\),
\begin{equation}\label{eq:galerkin_time_increment}
 \sup_N\E\|X_t^N-X_s^N\|_{V^*}^{p}
 \le C_{T,p}|t-s|^{1+\alpha},
 \qquad 0\le s\le t\le T .
\end{equation}
\end{enumerate}
Then the laws of \(X^N\) are tight in \(C([0,T];H)\). Every subsequential
limit solves the martingale problem for
\begin{equation}\label{eq:limiting_martingale_sde}
 \dd X_t=B(X_t)\,\dd t+\Sigma(X_t)\,\dd W_t,
 \qquad \Law(X_0)=\nu_0 ,
\end{equation}
in the following precise sense. For every \(\varphi\in V\),
\begin{equation}\label{eq:limiting_martingale_problem}
 M_t^\varphi=(X_t-X_0,\varphi)_H
  -\int_0^t\langle B(X_s),\varphi\rangle_{V^*,V}\,\dd s
\end{equation}
is a continuous square-integrable martingale, and for \(\varphi,\psi\in V\),
\begin{equation}\label{eq:limiting_martingale_bracket}
 [M^\varphi,M^\psi]_t
 =\int_0^t
   (\Sigma(X_s)^*\varphi,\Sigma(X_s)^*\psi)_U\,\dd s .
\end{equation}
These identities define the weak stochastic equation through its drift and
covariance. If a representation by a cylindrical Wiener process is desired,
the usual Hilbert-space martingale representation may be performed on an
enlarged probability space. If this martingale problem is unique in law in
the stated solution class, the entire sequence converges to that law.
\end{theorem}

\begin{proof}
We first prove compactness in a Polish path space. The moment estimate in
\eqref{eq:galerkin_time_increment} gives tight bounds for the
\(V^*\)-H\"older seminorm with any exponent
\(0<\beta<\alpha/p\), by the moment form of the Kolmogorov criterion.
Together with \eqref{eq:galerkin_V_localization}, this places the paths,
with arbitrarily high probability, in sets of the form
\begin{equation}\label{eq:expanded_display_017}
\sup_{t\le T}\|u(t)\|_V\le R,\qquad
 \|u(t)-u(s)\|_{V^*}\le L|t-s|^\beta .
\end{equation}
For \(z\in V\), the pivot-space identity and duality give
\begin{equation}\label{eq:probrev_interpolation}
 \|z\|_H^2=\langle z,z\rangle_{V^*,V}
 \le\|z\|_{V^*}\|z\|_V .
\end{equation}
Consequently these paths have the common \(H\)-modulus
\(\|u(t)-u(s)\|_H^2\le 2RL|t-s|^\beta\).
The closed ball \(K_R\) is compact in \(H\): compactness gives relative
compactness, and weak lower semicontinuity of the \(V\)-norm makes it
closed in \(H\). The metric-space Arzel\`a--Ascoli theorem now gives
relative compactness of the path sets in \(C([0,T];H)\).
Their closures are compact, so the laws are tight.

Choose a weakly convergent subsequence. Since \(C([0,T];H)\) is Polish,
its Skorokhod representation gives copies, still denoted \(X^N,X\), such
that \(X^N\to X\) uniformly in \(H\), almost surely. No common Wiener process
is asserted for these copies. The map
\begin{equation}\label{eq:expanded_display_018}
u\longmapsto \sup_{t\le T}\|u(t)\|_V
\end{equation}
is lower semicontinuous on this path space, where the \(V\)-norm is extended
by \(+\infty\) off \(V\). This follows by taking the supremum of the lower
semicontinuous functions \(u\mapsto\|u(t)\|_V\).
The limit therefore inherits the \(V\)-moment bound in (\ref{hyp:G2}). In particular,
its paths are bounded in \(V\) almost surely.

Fix \(\varphi\in V\) and \(R<\infty\). On the event that both paths remain
in \(K_R\), decompose the drift discrepancy as
\begin{equation}\label{eq:probrev_drift_decomposition}
 \begin{gathered}
 \langle B_N(X_s^N),\varphi\rangle
       -\langle B(X_s),\varphi\rangle =\langle B_N(X_s^N)-P_NB(X_s^N),\varphi\rangle \\
 \quad+\langle B(X_s^N),P_N\varphi-\varphi\rangle
       +\langle B(X_s^N)-B(X_s),\varphi\rangle .
\end{gathered}
\end{equation}
The first term is bounded by \(r_{N,R}^B\|\varphi\|_V\), and the second by
\(C_R\|P_N\varphi-\varphi\|_V\). The scalar map
\(v\mapsto\langle B(v),\varphi\rangle\) is continuous on the compact
\(H\)-space \(K_R\), hence uniformly continuous there. Uniform convergence
of the paths makes the last term tend to zero uniformly in time. The
probability of the complementary event is at most
\(2C_TR^{-(2+\delta)}\), using the inherited bound for the limit.
First taking \(N\to\infty\), then \(R\to\infty\), proves convergence in
probability of the drift integrals, uniformly in their upper limit.

The same argument applies to the covariance. On \(K_R\) the image
\(\Sigma(K_R)\) is compact in \(\mathcal L_2(U,H)\). The operators
\(A\mapsto P_NA\) are contractions on that space and converge strongly to
the identity; they consequently converge uniformly on this compact image.
Using the noise residual, we obtain
\begin{equation}\label{eq:expanded_display_019}
\sup_{s\le T}
 \|\Sigma_N(X_s^N)-\Sigma(X_s)\|_{\mathcal L_2(U,H)}
 \longrightarrow0
\end{equation}
in probability after localization. Products of the adjoint coefficients
against \(\varphi,\psi\) therefore converge in their time integrals.
This passage concerns covariance integrals; it does not identify stochastic
integrals across the new probability space.

We next pass the martingale identities themselves to the limit.
Let \(M_N^\varphi\) be the coordinate martingale defined as in
\eqref{eq:limiting_martingale_problem}, with \(B_N,X^N\) in place of
\(B,X\). The finite-dimensional stochastic equation and the
Burkholder--Davis--Gundy inequality imply
\begin{equation}\label{eq:probrev_martingale_ui}
 \begin{aligned}
 &\sup_N\E\sup_{t\le T}|M_N^\varphi(t)|^{2+\delta}\\
 &\quad\le C_{\delta,T}\|\varphi\|_H^{2+\delta}
 \sup_N\E\left(\int_0^T
       \|\Sigma_N(X_s^N)\|_{\mathcal L_2}^2\,\dd s
       \right)^{1+\delta/2}<\infty .
 \end{aligned}
\end{equation}
Thus these martingales are uniformly integrable, as are their pairwise
products. Their covariance integrals are uniformly integrable by the last
term of (\ref{hyp:G2}). The drift convergence and uniform path convergence identify
the limit \(M^\varphi\).

For \(0\le s<t\le T\), let \(F\) be a bounded continuous function of the
path restricted to \([0,s]\). Each approximate law satisfies
\begin{equation}\label{eq:expanded_display_020}
\E\big[(M_N^\varphi(t)-M_N^\varphi(s))F(X^N|_{[0,s]})\big]=0 .
\end{equation}
Uniform integrability permits passage to the limit in this identity.
Apply the same argument to
\(M_N^\varphi M_N^\psi-
 \int_0^\cdot(\Sigma_N^*\varphi,\Sigma_N^*\psi)_U\,\dd r\).
A monotone-class argument extends these identities from bounded continuous
past-path functions to all bounded functions measurable with respect to
the past. Hence \(M^\varphi\) is a martingale and
\eqref{eq:limiting_martingale_bracket} holds.
A countable dense set in \(V\), followed by approximation using the
integrability bounds, gives the assertions for every test vector.
The initial law is \(\nu_0\), because evaluation at time zero is continuous.
This constructs a limiting martingale solution; its existence was not an
assumption. Finally, uniqueness in law makes all subsequential limits
equal, which proves convergence of the entire sequence.
\end{proof}

For completeness, a convergence-in-probability upgrade requires more than
pathwise uniqueness stated without reference to the approximations.
On a common stochastic basis, one must prove joint tightness of
\((X^N,X^M,W)\) in a Polish realization of the noise and show that every
joint subsequential limit consists of two solutions driven by the same
limiting noise with the same initial condition. Pathwise uniqueness then
puts every joint limit on the diagonal. The Gy\"ongy--Krylov criterion gives
convergence in probability in \(C([0,T];H)\).
These joint identification hypotheses are additional to convergence of the
marginal martingale problems.

For the master model, the preceding theorem is a conditional criterion.
Its coefficient continuity, moment estimates, noise factorization, and
uniqueness hypothesis must be verified for a specified realization.
In particular, a formal Galerkin projection or a finite-dimensional
calculation does not establish any of those analytic properties.

\subsection{Infinite-dimensional invariant measures}\label{subsec:invariant_measure}

A finite-time continuum limit and a stationary continuum law answer
different questions. We now fix a time-homogeneous Markov realization of
\begin{equation}\label{eq:invariant_limit_equation}
 \dd X_t=B(X_t)\,\dd t+\Sigma(X_t)\,\dd W_t
\end{equation}
on \(H\), with transition semigroup
\(\mathsf P_tf(x)=\E[f(X_t^x)]\).
The next result states exactly the Lyapunov and coupling assumptions used
in the existence and uniqueness arguments.

\begin{theorem}[Conditional existence and uniqueness of an infinite-dimensional invariant measure]
\label{thm:infinite_invariant_measure}
Assume (\ref{hyp:I1})--(\ref{hyp:I4}).
\begin{enumerate}[label=(I\arabic*),ref=I\arabic*]
\item\label{hyp:I1} The chosen realization is a conservative Markov family with continuous
\(H\)-paths, and \(\mathsf P_t\) maps \(C_b(H)\) into \(C_b(H)\).
\item\label{hyp:I2} There is a lower semicontinuous function
\(\mathcal W:H\to[0,\infty]\), finite at some \(x_*\), with compact sublevel
sets and constants \(c_H>0,C_H\ge0\) such that
\begin{equation}\label{eq:invariant_lyapunov_coercivity}
 \mathcal W(x)\ge c_H\|x\|_H^2-C_H .
\end{equation}
\item\label{hyp:I3} For each initial point with finite \(\mathcal W\), the process
\(\mathcal W(X_t)\) has the local decomposition
\begin{equation}\label{eq:expanded_display_021}
\mathcal W(X_t)=\mathcal W(X_0)+\int_0^t a_s\,\dd s+M_t ,
\end{equation}
with a local martingale \(M\), and
\begin{equation}\label{eq:invariant_lyapunov_generator}
 a_s\le c_0-c_1\mathcal W(X_s)
 \quad\hbox{for almost every }s,\qquad c_0\ge0,\quad c_1>0 .
\end{equation}
A justified generalized It\^o formula may supply this decomposition;
lower semicontinuity of \(\mathcal W\) alone does not.
\item\label{hyp:I4} There are increasing stopping times \(\tau_n\to\infty\) almost surely
such that \(M_{t\wedge\tau_n}\) is a true martingale with mean zero and all
terms in the stopped decomposition are integrable for finite \(t\).
The exhaustion \(\tau_n\to\infty\) is part of this assumption and must be
proved when constructing a realization.
\end{enumerate}
Then there exists an invariant probability \(\pi\), with
\(\int\mathcal W\,\dd\pi\le c_0/c_1\) and finite second moment, satisfying
\begin{equation}\label{eq:invariant_measure_identity}
 \int_H\mathsf P_tf\,\dd\pi=\int_Hf\,\dd\pi,
 \qquad t\ge0,\quad f\in C_b(H).
\end{equation}

For the uniqueness assertion assume, in addition:
\begin{enumerate}[label=(I\arabic*),ref=I\arabic*,start=5,leftmargin=*]
\item\label{hyp:I5} Solutions from any coupling of two initial laws with finite second
moment admit a common-noise variational realization. Their paths belong
to \(V\) for almost every time, the variational It\^o formula for their
squared \(H\)-distance holds, and
\begin{equation}\label{eq:invariant_monotonicity}
 \begin{aligned}
 &2\langle B(x)-B(y),x-y\rangle_{V^*,V}\\
 &\qquad+\|\Sigma(x)-\Sigma(y)\|_{\mathcal L_2(U,H)}^2
 \le-2\kappa\|x-y\|_H^2,\qquad x,y\in V ,
 \end{aligned}
\end{equation}
for some \(\kappa>0\). The semigroup preserves finite second moments.
\end{enumerate}
Then
\begin{equation}\label{eq:invariant_wasserstein_contraction}
 W_2(\mathsf P_t^*\mu,\mathsf P_t^*\nu)
 \le e^{-\kappa t}W_2(\mu,\nu)
\end{equation}
for all probability measures \(\mu,\nu\) with finite second moment.
Consequently \(\pi\) is the unique invariant probability measure on \(H\).
The Wasserstein estimate concerns finite-second-moment laws, but the
uniqueness conclusion does not impose a moment condition on a competing
invariant probability.
\end{theorem}

\begin{proof}
Start at \(x_*\). Stop the decomposition in (\ref{hyp:I3}), apply (\ref{hyp:I4}), and use
nonnegativity of \(\mathcal W\). This gives
\begin{equation}\label{eq:invariant_stopped_estimate}
 \E\mathcal W(X_{t\wedge\tau_n})
 +c_1\E\int_0^{t\wedge\tau_n}\mathcal W(X_s)\,\dd s
 \le\mathcal W(x_*)+c_0t .
\end{equation}
For each fixed \(t\), exhaustion implies
\(X_{t\wedge\tau_n}=X_t\) for all sufficiently large \(n\), almost surely.
Fatou's lemma for the first term and monotone convergence for the integral
therefore yield
\begin{equation}\label{eq:invariant_moment_estimate}
 \E\mathcal W(X_t)+c_1\E\int_0^t\mathcal W(X_s)\,\dd s
 \le\mathcal W(x_*)+c_0t .
\end{equation}
This argument needs no unproved uniform integrability of the terminal
Lyapunov values. It does need the exhausting stopping times: a continuous
\(H\)-path need not remain in bounded sublevels of an arbitrary extended
lower semicontinuous function.

Define the time-averaged laws
\begin{equation}\label{eq:invariant_empirical_measure}
 \mu_T=\frac1T\int_0^T\Law(X_s^{x_*})\,\dd s .
\end{equation}
Tonelli's theorem and the preceding estimate give
\begin{equation}\label{eq:invariant_time_average_bound}
 \int_H\mathcal W\,\dd\mu_T
 \le\frac{\mathcal W(x_*)}{c_1T}+\frac{c_0}{c_1}.
\end{equation}
For \(K_R=\{\mathcal W\le R\}\), Markov's inequality consequently gives
\begin{equation}\label{eq:invariant_tightness}
 \mu_T(H\setminus K_R)
 \le\frac1R\left(\frac{\mathcal W(x_*)}{c_1T}
                       +\frac{c_0}{c_1}\right).
\end{equation}
The sets \(K_R\) are compact, so \(\{\mu_T:T\ge1\}\) is tight.
Prokhorov's theorem supplies \(T_n\to\infty\) and
\(\mu_{T_n}\Rightarrow\pi\).
Lower semicontinuity and the Portmanteau theorem show
\begin{equation}\label{eq:expanded_display_022}
\int_H\mathcal W\,\dd\pi
 \le\liminf_n\int_H\mathcal W\,\dd\mu_{T_n}\le c_0/c_1 .
\end{equation}
Together with \eqref{eq:invariant_lyapunov_coercivity}, this proves the
claimed finite second moment.

For \(f\in C_b(H)\) and \(t\ge0\), the semigroup property gives the exact
boundary-term identity
\begin{equation}\label{eq:invariant_boundary_terms}
 \begin{aligned}
 \int_H\mathsf P_tf\,\dd\mu_T-\int_Hf\,\dd\mu_T
 =\frac1T\left[
 \int_T^{T+t}\mathsf P_sf(x_*)\,\dd s
 -\int_0^t\mathsf P_sf(x_*)\,\dd s\right].
 \end{aligned}
\end{equation}
Its absolute value is at most \(2t\|f\|_\infty/T\).
The Feller property makes both integrands on the left bounded and
continuous as functions of the initial state. Weak convergence therefore
proves \eqref{eq:invariant_measure_identity}.
Bounded continuous functions determine Borel probability measures on \(H\);
hence this is invariance of the probability measure.

Now impose (\ref{hyp:I5}), put \(D_t=X_t-Y_t\), and use the same driving Wiener
process. The variational It\^o identity reads
\begin{equation}\label{eq:invariant_difference_ito}
 \begin{aligned}
 \dd\|D_t\|_H^2
 &=\left[
 2\langle B(X_t)-B(Y_t),D_t\rangle
 +\|\Sigma(X_t)-\Sigma(Y_t)\|_{\mathcal L_2}^2
 \right]\dd t+\dd N_t,\\
 N_t&=2\int_0^t
 (\Sigma(X_s)^*D_s-\Sigma(Y_s)^*D_s,\dd W_s)_U .
 \end{aligned}
\end{equation}
All pairings are evaluated at times for which the paths lie in \(V\).
No continuous extension of the unbounded drift pairing to \(H\) is
required. Multiplication by \(e^{2\kappa t}\) and
\eqref{eq:invariant_monotonicity} show that
\(e^{2\kappa t}\|D_t\|_H^2\) has nonpositive drift and a local martingale
part. Stop that martingale at a localizing sequence, take expectations, and
apply Fatou's lemma to the nonnegative left-hand side as the stopping
times increase to infinity. We obtain
\begin{equation}\label{eq:invariant_difference_decay}
 \E\|X_t-Y_t\|_H^2
 \le e^{-2\kappa t}\E\|X_0-Y_0\|_H^2 .
\end{equation}
For any initial coupling, the joint law of \(X_t,Y_t\) is a coupling of the
two evolved laws. Taking the infimum over initial couplings and then square
roots proves \eqref{eq:invariant_wasserstein_contraction}. If
\(\pi_1,\pi_2\) are invariant and have finite second moment,
\begin{equation}\label{eq:invariant_unique_wasserstein}
 W_2(\pi_1,\pi_2)
 \le e^{-\kappa t}W_2(\pi_1,\pi_2).
\end{equation}
For \(t>0\) the multiplier is strictly less than one, so the finite
distance must vanish. Thus \(\pi_1=\pi_2\).

To remove the moment restriction on a competing invariant law, fix
\(x\in H\). Since the constructed \(\pi\) has finite second moment,
\begin{equation}\label{eq:expanded_display_023}
W_2(\delta_x,\pi)^2
 =\int_H\|x-y\|_H^2\,\pi(\dd y)<\infty .
\end{equation}
For any bounded Lipschitz function \(f:H\to\R\), integrate
\(|f(u)-f(v)|\le\operatorname{Lip}(f)\|u-v\|_H\)
against a coupling and apply Cauchy--Schwarz. Taking the infimum over
couplings and using invariance of \(\pi\) gives
\begin{equation}\label{eq:invariant_pointwise_attraction}
 |\mathsf P_t f(x)-\pi(f)|
 \le\operatorname{Lip}(f)
       W_2(\mathsf P_t^*\delta_x,\pi) \le\operatorname{Lip}(f)e^{-\kappa t}
       W_2(\delta_x,\pi)\longrightarrow0 .
\end{equation}
Let \(\eta\) be any invariant probability on \(H\), with no moment
assumption. Invariance gives
\(\eta(f)=\int_H\mathsf P_t f(x)\,\eta(\dd x)\).
The integrand converges pointwise to \(\pi(f)\), and its absolute value
is bounded by \(\|f\|_\infty\). Dominated convergence therefore yields
\(\eta(f)=\pi(f)\). Bounded Lipschitz functions determine probability
measures on the Polish space \(H\), so \(\eta=\pi\).
\end{proof}

The existence proof uses compactness and time averaging; the uniqueness
proof uses the additional contraction. A spectral gap or a logarithmic
Sobolev inequality for one prescribed equilibrium does not, without
further irreducibility or accessibility assumptions, rule out a different
invariant probability supported on another invariant component.
Alternative uniqueness arguments must state their own state-space,
regularity, and irreducibility hypotheses.

\subsection{Reference measures and reversible continuum dynamics}
\label{subsec:probrev_reference}

There is no infinite-dimensional analogue of translation-invariant
Lebesgue probability. A continuum Gibbs formula must specify a reference
probability and the generator compatible with it. Let
\(\{e_j\}_{j\ge1}\) be an orthonormal basis of \(H\), and let
\(\gamma\) be the centered Gaussian probability with covariance
\(Ce_j=c_je_j\), where \(c_j>0\) and \(\sum_jc_j<\infty\).
For a measurable interaction \(\mathcal U\), suppose
\begin{equation}\label{eq:infinite_gibbs_measure}
 \pi_{\mathrm G}(\dd x)
 =Z^{-1}e^{-\mathcal U(x)/\theta}\gamma(\dd x), \qquad 0<Z=\int_H e^{-\mathcal U(x)/\theta}\,\gamma(\dd x)<\infty .
\end{equation}
The interaction \(\mathcal U\) is the part of the energy not already
encoded in \(\gamma\). If the full formal action is placed in this density,
the reference Gaussian contributes an additional quadratic energy; the
resulting model must be interpreted accordingly.

Here is a precise reversible construction. Choose diagonal, constant
mobilities \(m_j>0\). For smooth cylindrical functions define
\begin{equation}\label{eq:probrev_dirichlet_form}
 \mathcal E(f,g)=\theta\int_H
       \sum_{j\ge1}m_j\partial_j f\,\partial_j g\,\dd\pi_{\mathrm G}.
\end{equation}
Each integrand has only finitely many nonzero derivatives.
Assume the cylindrical domain, including constants, is dense in
\(L^2(\pi_{\mathrm G})\), the displayed integrals are finite, and the form
is closable. Its closure is a symmetric Dirichlet form: the contraction
property follows from the ordinary chain rule and passage to the closure.
Let \(\mathsf Q_t\) be its associated self-adjoint Markov semigroup.
Since \(1\) belongs to the form domain and
\(\mathcal E(1,g)=0\) for every form-domain \(g\), the definition of the
associated generator gives \(1\) in its operator domain and
\(\mathscr L_{\mathrm G}1=0\). Consequently
\(\mathsf Q_t1=1\), and self-adjointness proves
\begin{equation}\label{eq:probrev_form_invariance}
 \int_H\mathsf Q_tf\,\dd\pi_{\mathrm G}
 =(\mathsf Q_tf,1)_{L^2(\pi_{\mathrm G})}
 =(f,\mathsf Q_t1)_{L^2(\pi_{\mathrm G})}
 =\int_Hf\,\dd\pi_{\mathrm G}.
\end{equation}
This establishes invariance at the semigroup level.

If the coordinate weak derivatives of \(\mathcal U\) and the relevant
integration-by-parts identities exist with the required integrability,
the generator on its cylindrical operator domain is
\begin{equation}\label{eq:probrev_gaussian_generator}
 \mathscr L_{\mathrm G}f
 =\sum_jm_j\left[
 \theta\partial_{jj}f
 -\left(\partial_j\mathcal U+\frac{\theta x_j}{c_j}\right)
       \partial_jf\right].
\end{equation}
To check the coefficient, the one-coordinate Gaussian identity gives
\begin{equation}\label{eq:expanded_display_024}
\int \partial_jh\,\dd\pi_{\mathrm G}
 =\int h\left(\frac{x_j}{c_j}
                 +\frac{\partial_j\mathcal U}{\theta}\right)
              \dd\pi_{\mathrm G}.
\end{equation}
Apply this with \(h=f\partial_jg\), multiply by \(\theta m_j\), and sum
over the finitely many active coordinates. The result is
\(-\int f\mathscr L_{\mathrm G}g\,\dd\pi_{\mathrm G}
=\mathcal E(f,g)\).
Thus the reference drift
\(-\theta m_jx_j/c_j\) is essential. The expression \(C^{-1}x\) need not
be \(H\)-valued at a typical Gaussian sample, so
\eqref{eq:probrev_gaussian_generator} is initially a cylindrical or
variational identity.

To identify \(\mathsf Q_t\) with the transition semigroup of a specified
SPDE, one must also establish that the constructed process solves that
SPDE and that the relevant martingale problem is well posed. The identity
\(\int\mathscr Lf\,\dd\pi_{\mathrm G}=0\) on a merely formal test class,
without this generator or semigroup justification, is insufficient.
For the four-dimensional master field, normalizability, the gauge
construction, closability, and identification remain conditions on the
chosen continuum realization.

\subsection{An explicit infinite-dimensional equilibrium example}
\label{subsec:probrev_ou}

The analytic requirements are nonempty. The following realization gives an
exact continuum process and stationary measure, while keeping its relation
to the nonlinear master model explicit. Take \(H=\ell^2\) and
\begin{equation}\label{eq:expanded_display_025}
V=\left\{x:\sum_{j\ge1}j^2x_j^2<\infty\right\},\qquad
 \|x\|_V^2=\sum_{j\ge1}j^2x_j^2 .
\end{equation}
The embedding \(V\Subset H\) is compact: on a \(V\)-ball of radius \(R\),
the squared \(H\)-norm of the tail after coordinate \(J\) is at most
\(R^2/(J+1)^2\), uniformly in the point. Consider independent Brownian
motions \(\beta_j\) and the equations
\begin{equation}\label{eq:probrev_ou_sde}
 \dd X_j(t)=-j^2X_j(t)\,\dd t+\sqrt{2\theta}\,j^{-2}\dd\beta_j(t).
\end{equation}
Their explicit solution is
\begin{equation}\label{eq:probrev_ou_solution}
 X_j(t)=e^{-j^2t}x_j+
 \sqrt{2\theta}\,j^{-2}\int_0^t e^{-j^2(t-s)}\,\dd\beta_j(s).
\end{equation}
This series defines an \(H\)-continuous process. To see this directly,
integration by parts gives, for \(a>0\),
\begin{equation}\label{eq:expanded_display_026}
\int_0^t e^{-a(t-s)}\,\dd\beta(s)
 =\beta(t)-a\int_0^t e^{-a(t-s)}\beta(s)\,\dd s ,
\end{equation}
whose absolute supremum on \([0,T]\) is at most
\(2\sup_{s\le T}|\beta(s)|\). The \(L^2\) maximal inequality for Brownian
motion therefore bounds the expected squared supremum of the \(j\)-th
stochastic coordinate by \(32\theta Tj^{-4}\).
The sum of these bounds is finite. Its tails tend to zero, so the
finite-coordinate processes converge in \(L^2(\Omega;C([0,T];H))\).
The deterministic series is continuous by dominated convergence.

The covariance of the stochastic convolution at time \(t\) is diagonal,
with entries
\begin{equation}\label{eq:probrev_ou_covariance}
 c_j(t)=\frac{\theta}{j^6}(1-e^{-2j^2t}).
\end{equation}
Hence the Gaussian probability
\begin{equation}\label{eq:probrev_ou_stationary}
 \pi_\infty=\bigotimes_{j\ge1}\mathcal N(0,\theta j^{-6})
\end{equation}
is supported on \(H\), because
\(\int\|x\|_H^2\,\dd\pi_\infty=\theta\sum_jj^{-6}<\infty\).
If \(X(0)\) has this law and is independent of the Brownian motions, each
coordinate at time \(t\) has variance
\begin{equation}\label{eq:expanded_display_027}
e^{-2j^2t}\theta j^{-6}
   +\theta j^{-6}(1-e^{-2j^2t})=\theta j^{-6}.
\end{equation}
The coordinates remain independent. Equality of all finite-coordinate
laws proves invariance of \(\pi_\infty\).

Solutions with the same noise satisfy
\begin{equation}\label{eq:probrev_ou_contraction}
 \|X^x(t)-X^y(t)\|_H^2
 =\sum_j e^{-2j^2t}|x_j-y_j|^2
 \le e^{-2t}\|x-y\|_H^2 .
\end{equation}
This proves the Feller property by bounded convergence and gives
Wasserstein contraction with \(\kappa=1\).
It also proves uniqueness among finite-second-moment stationary laws.
In this example uniqueness holds among all stationary probabilities:
for fixed \(x\in H\), \eqref{eq:probrev_ou_solution} converges in law to
\(\pi_\infty\), as follows by coupling its initial point with a sample
from \(\pi_\infty\) and applying \eqref{eq:probrev_ou_contraction}.
For \(f\in C_b(H)\) this gives
\(\mathsf P_tf(x)\to\int f\,\dd\pi_\infty\).
If \(\eta\) is any invariant probability, bounded convergence in
\(\int\mathsf P_tf\,\dd\eta=\int f\,\dd\eta\) gives
\(\eta(f)=\pi_\infty(f)\), and hence \(\eta=\pi_\infty\).

The compact Lyapunov mechanism is visible without a formal
infinite-dimensional differentiation. Set
\(\mathcal W_J(x)=\sum_{j=1}^Jj^2x_j^2\). It\^o's formula gives
\begin{equation}\label{eq:probrev_ou_lyapunov}
 \mathscr L\mathcal W_J
 =-2\sum_{j=1}^Jj^4x_j^2
     +2\theta\sum_{j=1}^Jj^{-2} \le-2\mathcal W_J+2\theta\sum_{j\ge1}j^{-2}.
\end{equation}
For \(x\in V\), take expectations of the integrated identity and let
\(J\to\infty\), using monotone convergence. The result is
\begin{equation}\label{eq:expanded_display_028}
\E\mathcal W(X_t)+2\E\int_0^t\mathcal W(X_s)\,\dd s
 \le\mathcal W(x)+2\theta t\sum_{j\ge1}j^{-2},
 \qquad \mathcal W(x)=\|x\|_V^2 .
\end{equation}
Its sublevels are compact in \(H\), and
\(\int\mathcal W\,\dd\pi_\infty=\theta\sum_jj^{-4}<\infty\).
Moreover \(B(x)=(-j^2x_j)_j\) is a map \(V\to V^*\),
\(\|B(x)\|_{V^*}=\|x\|_V\), and the noise coefficient is Hilbert--Schmidt.
This example therefore has a genuine unbounded variational drift; an
extension of its energy pairing as a continuous function on all of \(H\)
would be an inappropriate extra requirement.

Finally, the coordinate gradient representation uses mobility \(j^{-4}\)
and the formal quadratic energy
\(\frac12\sum_jj^6x_j^2\). That energy is infinite
\(\pi_\infty\)-almost surely: its first \(J\) terms equal
\(\frac{\theta}{2}\sum_{j=1}^JZ_j^2\) for independent standard normal
\(Z_j\), and their averages tend to \(\theta/2\).
The measure is consequently specified by its Gaussian covariance, not by
a density with respect to nonexistent infinite-dimensional Lebesgue
volume. In \eqref{eq:infinite_gibbs_measure} one takes
\(\gamma=\pi_\infty\) and \(\mathcal U=0\).
The example establishes feasibility of the analytic equilibrium mechanism;
it does not identify this linear model with the nonlinear
four-dimensional gauge--gravity theory.

\subsection{A nonlinear exponential scalar field on a fixed background}
\label{subsec:nlexp_realization}

The preceding linear example can be extended while retaining the exponential
weight of the shared scalar. The construction below keeps the Riemannian
background and its nonnegative curvature density fixed. It also specifies a
stronger Gaussian smoothing than the scalar kinetic term alone provides.
These choices define an additional continuum realization; their removal,
or their replacement by the full gauge--gravity dynamics, is a different
problem.

Let \(M\) be a smooth connected compact Riemannian four-manifold without
boundary. Fix \(m,\theta>0\), \(\alpha_\sigma\in\mathbb R\setminus\{0\}\), and
\(K\in C^\infty(M)\) with \(K\ge0\), \(K\not\equiv0\).
All fields and parameters in this subsection are expressed in fixed
dimensionless reference units. Set
\begin{equation}\label{eq:nlexp_operators}
 L=m^2-\Delta_g,\qquad
 \mathcal H=D(L^{3/2}),\qquad
 (x,y)_{\mathcal H}=(L^{3/2}x,L^{3/2}y)_{L^2(M)} .
\end{equation}
The Laplacian convention is \(-\Delta_g\ge0\). The Sobolev embedding in four
dimensions gives \(\mathcal H=H^3(M)\hookrightarrow C(M)\).
Choose a real orthonormal eigenbasis \(Le_j=\lambda_je_j\) in \(L^2(M)\),
ordered with multiplicity. Its least eigenvalue is
\(\lambda_1=m^2\), and
\begin{equation}\label{eq:nlexp_spectral_trace}
 \sum_{j\ge1}\lambda_j^{-a}<\infty
 \quad\hbox{for every }a>2 .
\end{equation}
This follows from the Weyl eigenvalue estimate
\(\lambda_j\asymp j^{1/2}\) in dimension four.
An entirely explicit instance is the flat torus
\(M=(\mathbb R/2\pi\mathbb Z)^4\), for which the complex Fourier eigenvalues
are \(m^2+|n|^2\), \(n\in\mathbb Z^4\); real sine and cosine functions give
the corresponding real basis. The number of lattice points in a shell of
radius \(R\) and unit thickness is \(O(R^3)\), so the trace sum is bounded
by a constant times \(\sum_{R\ge1}R^{3-2a}\), which converges exactly when
\(a>2\).
The vectors \(f_j=\lambda_j^{-3/2}e_j\) are an orthonormal basis of
\(\mathcal H\). Define
\begin{equation}\label{eq:nlexp_potential}
 \begin{aligned}
 U(x)&=\int_M K(q)e^{-\alpha_\sigma x(q)}\,\vol_g(\dd q),\\
 F(x)&=-\alpha_\sigma K e^{-\alpha_\sigma x},\qquad G(x)=L^{-3}F(x).
 \end{aligned}
\end{equation}
Pointwise values in this expression refer to the continuous representative
of \(x\in\mathcal H\). In particular, \(U\) is finite and continuous
everywhere on \(\mathcal H\).

The mobility in \(L^2(M)\) is \(L^{-3}\). The equation is
\begin{equation}\label{eq:nlexp_spde}
 \dd X_t
 =-\bigl[L^4X_t+L^{-3}F(X_t)\bigr]\,\dd t
   +\sqrt{2\theta}\,L^{-3/2}\dd W_t^{\,0},
\end{equation}
where \(W^0\) is cylindrical on \(L^2(M)\).
Its noise coefficient is Hilbert--Schmidt into \(L^2(M)\), because
\(\sum_j\lambda_j^{-3}<\infty\). For solutions in \(\mathcal H\), it is
convenient to write \(A=L^4\) and to use the cylindrical Wiener process
\(W^{\mathcal H}=\sum_j\beta_j f_j\) on \(\mathcal H\).
The precise interpretation is the mild equation
\begin{equation}\label{eq:nlexp_mild}
 X_t=e^{-tA}x-\int_0^t e^{-(t-s)A}G(X_s)\,\dd s+Z_t, \quad Z_t=\sqrt{2\theta}\int_0^t e^{-(t-s)A}\,\dd W_s^{\mathcal H}.
\end{equation}
No \(\mathcal H\)-valued Wiener process with identity covariance is assumed;
the semigroup in the stochastic convolution supplies the smoothing.

\begin{theorem}[A nonlinear continuum equilibrium with exponential coupling]
\label{thm:nlexp_complete}
For the data just specified, the following assertions hold.
\begin{enumerate}[label=(\roman*)]
\item For every \(x\in\mathcal H\), equation \eqref{eq:nlexp_mild} has a
unique global adapted solution with continuous \(\mathcal H\)-paths.
The solutions form a time-homogeneous Feller Markov family.
\item Spectral Galerkin solutions driven by the same Brownian coordinates
and started at the spectral projections of \(x\) converge almost surely in
\(C([0,T];\mathcal H)\), for every finite \(T\).
\item Let \(\gamma\) be the centered Gaussian law whose covariance on
\(L^2(M)\) is \(\theta L^{-7}\), equivalently whose covariance on
\(\mathcal H\) is \(\theta A^{-1}\). Then
\begin{equation}\label{eq:nlexp_gibbs}
 \pi(\dd x)=\mathcal Z^{-1}e^{-U(x)/\theta}\gamma(\dd x),
 \qquad
 0<\mathcal Z=\int_{\mathcal H}e^{-U/\theta}\,\dd\gamma\le1
\end{equation}
is invariant. It has finite moments of every polynomial order in
\(\mathcal H\).
\item If \(\kappa=m^8\), solutions driven by the same noise satisfy
\begin{equation}\label{eq:nlexp_path_contraction}
 \|X_t^x-X_t^y\|_{\mathcal H}
 \le e^{-\kappa t}\|x-y\|_{\mathcal H}.
\end{equation}
Consequently, for \(\mu,\nu\in\mathcal P_2(\mathcal H)\),
\begin{equation}\label{eq:nlexp_wasserstein}
 W_2(P_t^*\mu,P_t^*\nu)
 \le e^{-\kappa t}W_2(\mu,\nu).
\end{equation}
The invariant probability \(\pi\) is unique among all invariant
probabilities on \(\mathcal H\), without a moment assumption on competing
invariant laws.
\end{enumerate}
\end{theorem}

\begin{proof}
We first establish the deterministic properties of the nonlinear term.
For \(x,h\in\mathcal H\), differentiation under the integral gives
\begin{equation}\label{eq:expanded_display_029}
DU(x)[h]=\int_M F(x)h\,\vol_g=(G(x),h)_{\mathcal H}.
\end{equation}
The identity in the last step follows from the spectral definition of
\(L^{-3}\). Thus \(G\) is the gradient of \(U\) in \(\mathcal H\).
If \(\|x\|_{\mathcal H},\|y\|_{\mathcal H}\le R\), Sobolev embedding bounds
their uniform norms by \(C_{\rm emb}R\). The ordinary mean-value theorem
then gives
\begin{equation}\label{eq:nlexp_local_lipschitz}
 \begin{gathered}
 \|F(x)-F(y)\|_{L^2}
 \le \alpha_\sigma^2\|K\|_\infty
       e^{|\alpha_\sigma|C_{\rm emb}R}\|x-y\|_{L^2}, \\
 \|G(x)-G(y)\|_{\mathcal H}
 =\|L^{-3/2}(F(x)-F(y))\|_{L^2} \le m^{-3}\|F(x)-F(y)\|_{L^2}.
\end{gathered}
\end{equation}
Hence \(G:\mathcal H\to\mathcal H\) is locally Lipschitz and bounded on
bounded sets. Moreover, the scalar function
\(r\mapsto-\alpha_\sigma K(q)e^{-\alpha_\sigma r}\) is nondecreasing for every \(q\).
Therefore
\begin{equation}\label{eq:nlexp_monotonicity}
 (G(x)-G(y),x-y)_{\mathcal H}
 =\int_M\bigl(F(x)-F(y)\bigr)(x-y)\,\vol_g \ge0 .
\end{equation}
The positive operator \(A\) satisfies
\((Av,v)_{\mathcal H}\ge\kappa\|v\|_{\mathcal H}^2\) on its domain.

Next we construct \(Z\) with continuous \(\mathcal H\)-paths. The second
moment at a fixed time is bounded by
\begin{equation}\label{eq:expanded_display_030}
\E\|Z_t\|_{\mathcal H}^2
 =\theta\sum_j\lambda_j^{-4}(1-e^{-2t\lambda_j^4})
 \le\theta\sum_j\lambda_j^{-4}<\infty.
\end{equation}
For path continuity, fix \(\alpha=1/8\) and define
\begin{equation}\label{eq:expanded_display_031}
Y_\alpha(t)=
 \int_0^t(t-s)^{-\alpha}e^{-(t-s)A}\,\dd W_s^{\mathcal H}.
\end{equation}
The It\^o isometry and the substitution \(v=2\lambda_j^4u\) give
\begin{equation}\label{eq:nlexp_factorization_bound}
 \begin{aligned}
 \E\|Y_\alpha(t)\|_{\mathcal H}^2
 &=\sum_j\int_0^t u^{-2\alpha}e^{-2u\lambda_j^4}\,\dd u\\
 &\le 2^{2\alpha-1}\Gamma(1-2\alpha)
       \sum_j\lambda_j^{4(2\alpha-1)}
 =C_\alpha\sum_j\lambda_j^{-3}<\infty .
 \end{aligned}
\end{equation}
Gaussian moment bounds imply
\(\E\int_0^T\|Y_\alpha(t)\|_{\mathcal H}^p\dd t<\infty\) for every finite
\(p\). Choose \(p>8\), so \(\alpha>1/p\).
Stochastic Fubini and the beta-integral identity yield
\begin{equation}\label{eq:nlexp_factorization}
 Z_t=\frac{\sqrt{2\theta}\sin(\pi\alpha)}{\pi}
       \int_0^t(t-s)^{\alpha-1}e^{-(t-s)A}Y_\alpha(s)\,\dd s .
\end{equation}
Indeed, after interchanging the two integrals, the scalar kernel at a
fixed Brownian time \(r<t\) is
\begin{equation}\label{eq:expanded_display_032}
\int_r^t(t-s)^{\alpha-1}(s-r)^{-\alpha}\,\dd s
 =\Gamma(\alpha)\Gamma(1-\alpha)
 =\frac{\pi}{\sin(\pi\alpha)} .
\end{equation}
The moment estimate above justifies that interchange.
The deterministic convolution in \eqref{eq:nlexp_factorization} maps
\(L^p(0,T;\mathcal H)\) continuously into \(C([0,T];\mathcal H)\):
H\"older's inequality applies because
\((\alpha-1)p/(p-1)>-1\), and continuity follows by approximation with
continuous functions and strong continuity of \(e^{-tA}\).
This proves the required continuous version of \(Z\).

Fix one of its continuous sample paths and put \(V=X-Z\).
The local contraction-mapping argument for
\begin{equation}\label{eq:expanded_display_033}
V_t=e^{-tA}x-\int_0^t e^{-(t-s)A}G(V_s+Z_s)\,\dd s
\end{equation}
gives a unique local solution, because \(G\) is locally Lipschitz.
We prove that its maximal existence time is infinite. On an interval of
local existence, the energy identity is
\begin{equation}\label{eq:nlexp_shifted_energy}
 \frac12\frac{\dd}{\dd t}\|V_t\|_{\mathcal H}^2
 +\|A^{1/2}V_t\|_{\mathcal H}^2
 =-(G(V_t+Z_t),V_t)_{\mathcal H}
 \quad\hbox{for almost every }t.
\end{equation}
For a mild solution this identity follows by applying spectral projections
to its integral equation, integrating the resulting finite-coordinate
identities, and passing to the limit. The forcing is continuous and bounded
on each such interval. The projected pairings converge by dominated
convergence, and the nonnegative \(A^{1/2}\)-energy converges monotonically.
In particular the integrated energy is finite and the identity is justified
without presupposing a classical \(D(A)\)-valued path.

Subtract \(G(Z_t)\) inside the pairing and use
\eqref{eq:nlexp_monotonicity}. Young's inequality gives
\begin{equation}\label{eq:expanded_display_034}
-(G(V_t+Z_t),V_t)_{\mathcal H}
 \le \|G(Z_t)\|_{\mathcal H}\|V_t\|_{\mathcal H}
 \le\frac{\kappa}{2}\|V_t\|_{\mathcal H}^2
    +\frac1{2\kappa}\|G(Z_t)\|_{\mathcal H}^2 .
\end{equation}
The integrating-factor calculation therefore gives
\begin{equation}\label{eq:nlexp_global_bound}
 \|V_t\|_{\mathcal H}^2
 \le e^{-\kappa t}\|x\|_{\mathcal H}^2
 +\frac1\kappa\int_0^t e^{-\kappa(t-s)}
                    \|G(Z_s)\|_{\mathcal H}^2\,\dd s .
\end{equation}
For every finite \(T\), the continuous path \(Z\) is bounded on \([0,T]\),
and \(G\) is bounded on that ball. The right-hand side is therefore finite
uniformly for \(t\le T\). The blow-up alternative in the local
contraction-mapping construction excludes a finite maximal time.
The construction is adapted and measurable in the initial state and driving
noise. Uniqueness and independent Wiener increments give the Markov
property and time homogeneity.

For two solutions driven by the same noise, the difference satisfies a
deterministic evolution equation. The same projected-energy argument and
\eqref{eq:nlexp_monotonicity} give
\begin{equation}\label{eq:expanded_display_035}
\frac12\frac{\dd}{\dd t}\|X_t^x-X_t^y\|_{\mathcal H}^2
 \le-\kappa\|X_t^x-X_t^y\|_{\mathcal H}^2 .
\end{equation}
Integration proves \eqref{eq:nlexp_path_contraction}.
Bounded convergence then proves the Feller property.

We next construct and identify the invariant law. Let \(P_N\) be the
orthogonal projection onto \(\operatorname{span}\{f_1,\ldots,f_N\}\), and
let \(X^N\) solve
\begin{equation}\label{eq:nlexp_galerkin}
 \dd X_t^N
 =-\bigl[AX_t^N+P_NG(X_t^N)\bigr]\dd t
   +\sqrt{2\theta}\sum_{j=1}^Nf_j\,\dd\beta_j(t),
 \qquad X_0^N=P_Nx .
\end{equation}
Its stochastic convolution is \(Z^N=P_NZ\).
The estimate \eqref{eq:nlexp_global_bound} holds uniformly in \(N\),
because \(P_N\) is a contraction and, for \(v\in P_N\mathcal H\),
\((P_NG(v+Z^N)-P_NG(Z^N),v)_{\mathcal H}\ge0\).
Also \(\sup_t\|Z_t^N\|_{\mathcal H}\le\sup_t\|Z_t\|_{\mathcal H}\).
Consequently, on each fixed continuous noise path and finite interval, all
\(X^N\) and \(X\) lie in one finite \(\mathcal H\)-ball.

Strong convergence of the contractions \(P_N\) is uniform on a compact
subset of \(\mathcal H\). It follows that \(P_NZ\to Z\) uniformly in time.
The same statement applies to the compact image
\(\{G(X_t):0\le t\le T\}\). Subtract the two mild equations, use the local
Lipschitz constant on the common ball, and obtain
\begin{equation}\label{eq:expanded_display_036}
\sup_{r\le t}\|X_r^N-X_r\|_{\mathcal H}
 \le a_N+C_R\int_0^t
          \sup_{u\le s}\|X_u^N-X_u\|_{\mathcal H}\,\dd s ,
\end{equation}
where
\begin{equation}\label{eq:expanded_display_037}
a_N=\|P_Nx-x\|_{\mathcal H}
   +\sup_{t\le T}\|P_NZ_t-Z_t\|_{\mathcal H}
   +T\sup_{t\le T}\|(P_N-I)G(X_t)\|_{\mathcal H}
 \longrightarrow0 .
\end{equation}
Gronwall's inequality proves assertion (ii).

On \(P_N\mathcal H\), set
\begin{equation}\label{eq:expanded_display_038}
V_N(y)=\tfrac12(Ay,y)_{\mathcal H}+U(y).
\end{equation}
Its Hessian is at least \(\kappa I\), and
\eqref{eq:nlexp_galerkin} is the ordinary gradient diffusion
\(\dd Y=-\nabla V_N(Y)\dd t+\sqrt{2\theta}\dd B^N\) in its orthonormal
coordinates. The probability
\begin{equation}\label{eq:nlexp_finite_gibbs}
 \pi_N(\dd y)=\mathcal Z_N^{-1}e^{-U(y)/\theta}\gamma_N(\dd y),
 \qquad \gamma_N=(P_N)_*\gamma ,
\end{equation}
is invariant. We give a semigroup justification of this finite-dimensional
statement to distinguish it from formal infinitesimal stationarity.
In orthonormal coordinates its smooth density \(r_N\) is proportional to
\(e^{-V_N/\theta}\), and
\begin{equation}\label{eq:expanded_display_039}
L_Nu=\theta r_N^{-1}\operatorname{div}(r_N\nabla u).
\end{equation}
For \(f\in C_c^\infty(P_N\mathcal H)\), \(L_Nf\) is bounded. Dynkin's
formula, nonexplosion, and the backward equation give
\(\partial_tP_t^Nf=L_NP_t^Nf=P_t^NL_Nf\); in particular this derivative
is bounded by \(\|L_Nf\|_\infty\). The backward equation may be justified
locally by the uniformly elliptic finite-dimensional equation and then by
localization, as in the standard diffusion construction
\cite{KaratzasShreve1991,DaPratoZabczyk1996}.
The derivative flow solves
\(\dot J_t=-D^2V_N(Y_t)J_t\), so
\(\|J_t\|\le e^{-\kappa t}\). Differentiating the expectation therefore
gives
\(\|\nabla P_t^Nf\|_\infty\le e^{-\kappa t}\|\nabla f\|_\infty\).
Choose cutoffs \(\chi_R\) with
\(\chi_R\to1\), \(0\le\chi_R\le1\), and
\(\|\nabla\chi_R\|_\infty\le C/R\). Integration by parts yields
\begin{equation}\label{eq:expanded_display_040}
\int\chi_R L_NP_t^Nf\,r_N\,\dd y
 =-\theta\int
       (\nabla\chi_R,\nabla P_t^Nf)r_N\,\dd y
 \longrightarrow0 .
\end{equation}
The left side converges by the bounded-generator estimate. Thus
\(\frac{\dd}{\dd t}\int P_t^Nf\,\dd\pi_N=0\), proving invariance first
for compactly supported smooth \(f\), and then for bounded continuous
functions because such test functions determine finite Borel measures.

The Gaussian law in the theorem exists on \(\mathcal H\), since
\(\operatorname{Tr}_{\mathcal H}(\theta A^{-1})
=\theta\sum_j\lambda_j^{-4}<\infty\).
If \(\xi\) has that law, then \(P_N\xi\to\xi\) in \(\mathcal H\) almost
surely. Continuity and nonnegativity of \(U\) imply
\begin{equation}\label{eq:expanded_display_041}
e^{-U(P_N\xi)/\theta}\longrightarrow e^{-U(\xi)/\theta},
 \qquad 0<e^{-U(P_N\xi)/\theta}\le1 .
\end{equation}
Dominated convergence gives
\(\mathcal Z_N\to\mathcal Z\). The limit is strictly positive because
its integrand is positive everywhere on \(\mathcal H\).
This also proves \(\pi_N\Rightarrow\pi\).
Polynomial moments of \(\pi\) are finite, because
\begin{equation}\label{eq:expanded_display_042}
\int\|x\|_{\mathcal H}^p\,\pi(\dd x)
 \le\mathcal Z^{-1}\int\|x\|_{\mathcal H}^p\,\gamma(\dd x)<\infty.
\end{equation}

For \(f\in C_b(\mathcal H)\), invariance of \(\pi_N\) is the identity
\begin{equation}\label{eq:expanded_display_043}
\int_{\mathcal H} P_t^Nf(P_Nx)e^{-U(P_Nx)/\theta}\,\gamma(\dd x)
 =
 \int_{\mathcal H} f(P_Nx)e^{-U(P_Nx)/\theta}\,\gamma(\dd x).
\end{equation}
The Galerkin convergence proved above gives
\(P_t^Nf(P_Nx)\to P_tf(x)\) for every \(x\in\mathcal H\).
Both integrands are bounded in absolute value by \(\|f\|_\infty\).
Dominated convergence, followed by division by \(\mathcal Z\), proves
\(\pi(P_tf)=\pi(f)\). This proves continuum invariance without using a
formal infinite-dimensional Lebesgue density or an unverified
generator-core claim.

To verify the second moments required by \eqref{eq:nlexp_wasserstein},
couple a solution started from an arbitrary
\(\mu\in\mathcal P_2(\mathcal H)\) with an independent initial sample of
\(\pi\), and then use the same noise. Invariance gives a finite second
moment for the latter solution at every time. The pathwise contraction
then gives a finite second moment for the former. Taking the infimum
over all initial couplings proves \eqref{eq:nlexp_wasserstein}.

Finally, for every \(x\in\mathcal H\), contraction against \(\pi\) gives
\(W_2(P_t^*\delta_x,\pi)\to0\). Hence
\(P_tf(x)\to\pi(f)\) for every bounded Lipschitz function \(f\).
If \(\eta\) is any invariant probability, bounded convergence gives
\begin{equation}\label{eq:expanded_display_044}
\eta(f)=\int P_tf\,\dd\eta\longrightarrow\pi(f).
\end{equation}
Bounded Lipschitz functions separate probabilities on the separable
Hilbert space \(\mathcal H\). Therefore \(\eta=\pi\), proving the
last assertion.
\end{proof}

The partition function also has an explicit positive lower bound.
Let \(v(q)=\E_\gamma[\xi(q)^2]\). Continuity of point evaluation on
\(\mathcal H\) gives
\begin{equation}\label{eq:expanded_display_045}
0\le v(q)\le
 C_{\rm emb}^2\theta\sum_j\lambda_j^{-4}.
\end{equation}
Tonelli's theorem and the scalar Gaussian exponential moment give
\begin{equation}\label{eq:expanded_display_046}
\E_\gamma U
 =\int_M K(q)e^{\alpha_\sigma^2v(q)/2}\,\vol_g(\dd q)<\infty .
\end{equation}
Jensen's inequality applied to \(r\mapsto e^{-r/\theta}\) therefore yields
\begin{equation}\label{eq:nlexp_partition_bounds}
 \exp\left[-\frac1\theta
       \int_M K(q)e^{\alpha_\sigma^2v(q)/2}\,\vol_g(\dd q)\right]
 \le\mathcal Z\le1 .
\end{equation}
Thus normalizability in this realization is a proved estimate, not an
additional existence assumption.

\subsubsection{A stationary balance identity for the shared scalar}
\label{subsec:nlexp_balance}

The construction supplies a quantitative identity that is absent from the
unstabilized scalar model. Let
\(\bar x=\operatorname{vol}_g(M)^{-1}\int_Mx\,\vol_g\).
Projection of \eqref{eq:nlexp_spde} onto the constant eigenfunction and
taking stationary expectations gives
\begin{equation}\label{eq:nlexp_mean_balance}
 m^{14}\E_\pi\bar X
 =\frac{\alpha_\sigma}{\operatorname{vol}_g(M)}\,\E_\pi U(X).
\end{equation}
To justify the expectation, observe that \(\pi\) has a finite second
moment, and
\(\E_\pi U\le\mathcal Z^{-1}\E_\gamma U<\infty\).
The constant-coordinate martingale has mean zero. Its integrated drift
is integrable, so stationarity makes the expected increment vanish.
Since \(L1=m^2\,1\), the drift projection is
\(-m^8\int X+m^{-6}\alpha_\sigma U(X)\), which gives the displayed factor
\(m^{14}\).
In particular, \(\E_\pi\bar X\) is strictly positive for \(\alpha_\sigma>0\) and
strictly negative for \(\alpha_\sigma<0\).

For the flat-torus example with \(K\equiv k>0\), the measure is translation
invariant: both its Gaussian reference and its interaction are unchanged by
spatial translations. Thus \(\mu:=\E_\pi X(q)\) is independent of \(q\).
Point evaluation is continuous on \(\mathcal H\), so this expectation is
well defined. The balance identity and Jensen's inequality give
\begin{equation}\label{eq:expanded_display_047}
m^{14}\mu=\alpha_\sigma k\,\E_\pi e^{-\alpha_\sigma X(q)},\qquad
 m^{14}\alpha_\sigma\mu\ge\alpha_\sigma^2k e^{-\alpha_\sigma\mu}.
\end{equation}
Writing \(a=\alpha_\sigma\mu>0\), we obtain the quantitative bound
\begin{equation}\label{eq:nlexp_mean_lower_bound}
 a e^a\ge\frac{\alpha_\sigma^2k}{m^{14}},\qquad
 \alpha_\sigma\mu\ge
 W_0\!\left(\frac{\alpha_\sigma^2k}{m^{14}}\right),
\end{equation}
where \(W_0:[0,\infty)\to[0,\infty)\) is the inverse of
\(a\mapsto ae^a\). This bound is an observable statement for the specified
scalar equilibrium and its chosen parameters; it is not an experimental
prediction for gravity or the Standard Model.

The quadratic Gaussian completion provides the balancing force. For the
finite-coordinate actions it is
\(\frac12(x,L^7x)_{L^2}\); it contains a positive constant-mode term
\(\frac12m^{14}\|x\|_{L^2}^2\), the gradient term
\(\frac72m^{12}\|\nabla x\|_{L^2}^2\), and higher derivative terms.
Those finite-coordinate energies determine the reference covariance
\(\theta L^{-7}\). Their infinite-coordinate quadratic energy is
typically infinite under \(\gamma\), so the continuum law remains
the relative density \eqref{eq:nlexp_gibbs}.
Identity \eqref{eq:nlexp_mean_balance} is an exact stationary response
of this specified scalar realization. It does not determine a
parameter-free observable of the full gauge--gravity theory.

The assumptions \(K\ge0\), fixed compact geometry, and the stated smoothing
operator are essential to the proof. A varying metric would require
uniform geometric estimates, and integrating over gauge fields would make
\(K\) a random coupled field. Neither operation is performed here.
Removing the higher derivative smoothing in four dimensions would also
require a new definition and analysis of the pointwise exponential
interaction. The theorem establishes an interacting scalar
continuum realization with the original exponential mechanism while leaving
the nonlinear gauge--gravity continuum problem separate.

\section{Equilibrium observables, sector separation, and falsifiability}\label{sec:ten-observables}

\subsection{When two observation times determine the local linear dynamics}
\label{sec:two-times-recovery}
An equilibrium cloud of fluctuations has a shape but carries no clock.
Two time-resolved measurements can supply a clock on a particular branch of
the regulated theory. Consider a stationary centered linear diffusion on
a finite set of fully observed coordinates. In physical units its equation is
\(dX_t=A X_t\,dt+B\,dW_t\), where \(A\) has eigenvalues with negative real
part and \(W_t\) is a standard Wiener process. Suppose the stationary
covariance \(C=\mathbb E[X_tX_t^{\mathsf T}]\) is positive definite.
For \(h>0\) write \(K(h)=\mathbb E[X_{t+h}X_t^{\mathsf T}]\).
The stochastic convolution between \(t\) and \(t+h\) has zero covariance
with \(X_t\). Multiplying the integrated equation by \(X_t^{\mathsf T}\)
and taking expectations gives
\begin{equation}
 K(h)=e^{hA}C,\qquad M(h)=K(h)C^{-1}=e^{hA}.
 \label{eq:two-times-data}
\end{equation}
Thus a lagged measurement determines a finite-time propagator. Recovering
a continuous-time law from that propagator introduces a frequency ambiguity.
Such ambiguity in sampled dynamics also arises in network reconstruction
\cite{YueEtAl2021}.

\paragraph{Identification from two exact lags.}
Suppose two positive observation times \(h_1,h_2\) have irrational ratio.
Within the preceding class, exact \(C,K(h_1),K(h_2)\) determine \(A\)
and the noise covariance rate \(BB^{\mathsf T}\). They also fix the
symmetric and antisymmetric parts of \(AC\).
To prove uniqueness, let a second generator \(\widetilde A\) fit these
same matrices. Matrix exponentials are invertible, so equality also
holds at \(-h_1\) and \(-h_2\). For every pair of integers \(m,n\),
\[
 e^{(mh_1+nh_2)A}=M(h_1)^m M(h_2)^n
                 =e^{(mh_1+nh_2)\widetilde A}.
\]
Each product uses time evolution for a single generator. The proof
requires no commutation assumption between \(A\) and \(\widetilde A\).
The additive subgroup generated by \(h_1,h_2\) is dense in the real line.
Indeed, among the fractional parts of \(j h_1/h_2\), \(0\leq j\leq N\),
two lie within \(1/N\) of each other. Their difference supplies a
nonzero group element of magnitude at most \(h_2/N\). Integer multiples
of its absolute value approximate any real time to within that spacing.
Continuity extends equality to all real times, and differentiation at
zero gives \(A=\widetilde A\). Applying the product rule to
\(X_tX_t^{\mathsf T}\) and using stationarity now gives
\[
 BB^{\mathsf T}=-(AC+CA^{\mathsf T}).
\]
Its positive semidefiniteness is a necessary consistency condition on a
proposed model. Orthogonal rotations of the noise coordinates still yield
the same diffusion law. Also, hidden coordinates can invalidate
\eqref{eq:two-times-data} for the observed marginal.

\paragraph{Recovering the energy and kinetic coefficients.}
There is a direct connection to the dissipative and conservative terms
of the variational model. Suppose an independent thermometer gives the
thermal energy \(\theta=k_{\rm B}T>0\), the coordinate volume is fixed,
and the energy is quadratic on this branch. The Gaussian equilibrium
then gives \(E(x)=\tfrac{\theta}{2}x^{\mathsf T}C^{-1}x+\mathrm{const}\).
With the convention \(dX=(L-M)\nabla E\,dt+B\,dW\), where
\(L^{\mathsf T}=-L\) and \(M^{\mathsf T}=M\), the observed drift fixes
\[
 M=-\frac{AC+CA^{\mathsf T}}{2\theta}
   =\frac{BB^{\mathsf T}}{2\theta},\qquad
 L=\frac{AC-CA^{\mathsf T}}{2\theta}.
\]
Indeed \(\theta(L-M)=AC\). Multiplication by \(C^{-1}x\) recovers
the measured drift \(Ax\), and stationarity gives \(M\geq0\).
The symmetric and skew decompositions are unique for fixed \(A,C,\theta\).
If \(\theta\) is unknown, scaling \(\theta,E\) by the same positive
factor and dividing \(M,L\) by that factor leaves the observations
unchanged. This construction makes explicit the independent calibration
needed to report energy in physical units. It describes the effective
linear dynamics on the observed coordinates.

\paragraph{What finite precision can resolve.}
In two dimensions let \(J(x,y)=(-y,x)\),
\(A_\omega=-aI+\omega J\) with \(a>0\), and
\(B=\sqrt{2a}\,I\). The stationary covariance is \(I\).
At the first lag, all choices \(\omega_n=\omega+2\pi n/h_1\)
produce the same covariance. At the second lag the operator-norm distance is
\begin{equation}
 \|M_{\omega_n}(h_2)-M_\omega(h_2)\|_2
 =2e^{-ah_2}|\sin(\pi n h_2/h_1)|.
 \label{eq:two-times-separation}
\end{equation}
A planar rotation through angle \(\phi\) differs from the identity by
a matrix whose squared singular values both equal \(2-2\cos\phi\).
This gives the displayed distance. The density argument above supplies
integers for which that distance approaches zero. Consequently there is
no uniform separation over unbounded candidate frequencies. For lag
ratio \(p/q\) in lowest terms, \(n=q\) gives an exact alias.
An implemented clock with a common digital tick has rational lag ratio.

A prior bound on frequency gives a finite decision rule for the planar
example. If \(|\omega|\leq W\) and the first lag is exact, two admissible
aliases differ by an integer \(n\) with
\(1\le |n|\le \lfloor Wh_1/\pi\rfloor\).
If this set is empty the first lag suffices. Otherwise let \(g\) be
the smallest right-hand side of \eqref{eq:two-times-separation} over
this finite set. An estimated second propagator with operator error
less than \(g/2\) selects the true candidate by nearest distance:
the distance to any competitor is at least \(g\) minus the measurement
error. Noise at the first lag additionally broadens each candidate.

\paragraph{Two noisy observations on a digital clock.}
For the same planar model, suppose \(a\) and the clock are calibrated,
\(|\omega|\leq4\), and both propagator estimates have operator error
at most \(\epsilon\). Choose lag times \(1\) and \(7/5\), which are
five and seven ticks of length \(1/5\). Two frequencies compatible
with both estimates have true propagators at distance at most
\(2\epsilon\) at each measured lag. Write \(V(t)=\exp(\delta tJ)\)
for the rotation through their difference \(\delta t\).
Removing the known damping gives
\(\|V(t)-I\|_2\leq2e^{at}\epsilon\) at each lag.
The identity \(3(1)-2(7/5)=1/5\) yields
\(V(1/5)=V(1)^3 V(7/5)^{-2}\). For orthogonal matrices multiplication
by either factor preserves the norm. Telescoping the five factors and
using \(\|V^{-1}-I\|_2=\|V-I\|_2\) gives
\[
 2|\sin(\delta/10)|
 \leq 2\epsilon(3e^a+2e^{7a/5}).
\]
Since \(|\delta|\leq8\), the sine is increasing in \(|\delta|/10\)
on the entire allowed interval. At \(a=1\) the explicit condition
\[
 \epsilon<\frac{\sin(0.02)}{3e+2e^{7/5}}
 \quad\Longrightarrow\quad |\delta|<0.2
\]
therefore bounds the diameter of the set of compatible frequencies.
It applies even when both observations have error. The error bound
must be supplied for the measured propagators, including any error
from estimating \(C^{-1}\). A bound on instrument errors in different
coordinates needs conversion to this norm.

For \(a=h_1=1,\ h_2=\sqrt 2,\ \omega=0.7\), the distances for
\(n=1,29,985\) are \(0.468682,0.018621,0.0005483\).
In a synthetic stationary experiment, \(100\,000\) independent endpoint
pairs at each lag gave propagator errors \(0.00507\) and \(0.00365\)
in operator norm. Each pair was drawn from the exact conditional
Gaussian law with mean \(M(h)X_t\) and covariance
\(I-M(h)M(h)^{\mathsf T}\). These realized errors illustrate the scales
in the formula. A confidence guarantee for an apparatus would require
its sampling and timing errors. The result identifies linear drift and
diffusion on a specified branch. Selecting that branch or recovering
its microscopic action requires additional dynamics.

\subsection{The master equilibrium and spontaneous sector separation}\label{sec:sectorsep}

The equilibrium measure \(p_*\) may possess several metastable basins. Let \(\mathcal V_1,\ldots,\mathcal V_k\) be local minimizers of \(\Scal_{\mathrm M}\). Since gauge orbits otherwise generate zero directions and an infinite gauge volume, fix a local gauge slice or work on the quotient configuration space \(\mathfrak X/\mathfrak G\). In a local exponential chart on that slice (or quotient), write
\begin{equation}\label{eq:normalized-I-53}
  \mathbb X=\exp_{\mathcal V_i}(\eta).
\end{equation}
Then
\begin{equation}\label{eq:normalized-I-54}
  \Scal_{\mathrm M}[\exp_{\mathcal V_i}(\eta)]
  =\Scal_{\mathrm M}[\mathcal V_i]
  +\frac12\left\langle \eta,H_i\eta\right\rangle
  +O(\mynorm{\eta}^3),
\end{equation}
where \(H_i\) is the Hessian restricted to the physical tangent space of the
slice or quotient. Stable directions correspond to positive quadratic-form
directions, while zero modes correspond to residual symmetries or moduli. The
relaxation or mass gap is not determined by the raw eigenvalues of \(H_i\) alone:
if \(K_i\) is the positive kinetic metric, the physical fluctuation operator is
\(K_i^{-1/2}H_iK_i^{-1/2}\), whereas the stochastic relaxation operator is,
when defined, \(\Mob_i^{1/2}H_i\Mob_i^{1/2}\). The relevant gap must therefore
be stated for the operator appropriate to the claimed scale separation.

Work on the gauge-fixed slice or the quotient Hilbert space. Assume the selected phase is a critical point of a \(C^3\) action with locally bounded third derivative. Require a self-adjoint Hessian with the specified spectral decomposition. Assume also a positive gap in the broken directions for the appropriate kinetic or mobility-weighted operator. Under these hypotheses the low-energy spectrum is
controlled at quadratic order by the Hessian of the same master action.
A gap identifies candidate heavy directions, but does not alone justify
eliminating their interactions. Controlled elimination additionally requires
estimates for the derivative expansion, nonlinear couplings, and induced
threshold operators. Section~\ref{sec:heavy_matching} gives an explicit
Gaussian elimination in which the light-field operators are retained.

Together with a separately established symmetry-breaking pattern, these
spectral data describe how a common equilibrium can organize effective
sectors. Identifying those sectors with the observed interactions still
requires the representation and matching conditions stated above.

\subsection{Observable consequences and falsifiability}\label{sec:predictions}

A unified theory is scientifically useful only if it eventually constrains observations. The present architecture leads to several classes of potential predictions.

\subsection{Coupling relations}

The invariant pairing \(h_{IJ}\) determines the relative normalization of curvature components before symmetry breaking. In the following matching formula, \(\mu\) denotes the renormalization scale and is distinct from the fixed information parameter \(\mu_{\mathrm{info}}\). If the microscopic theory uniquely fixes \(h_{IJ}\), then the low-energy couplings satisfy matching relations of the form
\begin{equation}\label{eq:coupling_matching}
 g_a^{-2}(\mu)=\mathcal M_a[h,\Gamma_*,\mu],
 \qquad
 G_{\mathrm{eff}}^{-1}(\mu)=\mathcal M_g[h,\Gamma_*,\mu],
\end{equation}
where \(\mathcal M_a\) are calculable matching functionals. Numerical values require explicit evaluation and renormalization conditions.

\subsection{Higher-curvature terms}

The heat-kernel expansion generically produces higher-curvature terms.
Precision tests constrain them once their coefficients and the observable
map are fixed. Section~\ref{sec:cartan_witness} gives an exact coefficient
relation for a specified Cartan action, and Section~\ref{sec:heavy_matching}
derives a different relation for a specified heavy-field threshold. The
contributions of other modes, operator-basis changes, and renormalization
must be included before either relation is compared with observations.

\subsection{Correlated sector responses}

Because the sectors originate from one master Hessian, a perturbation of the microscopic equilibrium may induce correlated shifts in several effective parameters. If \(\lambda_i\) are low-energy parameters, one expects
\begin{equation}\label{eq:normalized-I-55}
 \delta\lambda_i
 =\sum_A
 \frac{\partial\lambda_i}{\partial q_A}\delta q_A,
\end{equation}
where \(q_A\) are master vacuum coordinates. This identity is the chain
rule. It constrains observations only after the dependence on the vacuum
coordinates is specified. Section~\ref{sec:response_realization} provides
an explicit response calculation and identifies its observable assumptions.

\subsection{Scale-dependent fluctuation law}

Projection of the master noise determines the quadratic covariation of the
effective noise increments. Equal-time equilibrium correlations also depend
on the restoring drift and on the chosen observables. Block diagonality of
the noise covariance alone therefore does not imply statistical independence
at equilibrium. The distinction can be calculated exactly in the following
finite-dimensional realization.

\subsection{An exactly solvable coupled equilibrium}\label{sec:gaussian_realization}

Fix dimensionless coordinates \(x\in\R^n\) on a physical configuration
space after removal of gauge zero modes. Let \(H=H^\top>0\) and
\(M_0=M_0^\top>0\) be constant matrices. Here \(H\) is the Hessian of the
quadratic action, and \(M_0\) represents the tangent mobility \(\Mob\).
For this realization the complete data are
\begin{equation}\label{eq:gaussian_master_data}
 S_0(x)=\frac12x^\top Hx=\frac12\|H^{1/2}x\|^2,
 \qquad \nu(\dd x)=\dd x,\qquad \theta>0.
\end{equation}
Thus the action is one positive quadratic norm; its decomposition into
sectors is determined by specified coordinate projections. The stochastic
law and its path cost are
\begin{align}
 \dd X_t&=-M_0HX_t\,\dd t+\sqrt{2\theta M_0}\,\dd W_t,
 \label{eq:gaussian_master_sde}\\
 \Jcal_T[x]&=\frac1{4\theta}\int_0^T
 (\dot x+M_0Hx)^\top M_0^{-1}(\dot x+M_0Hx)\,\dd t.
 \label{eq:gaussian_master_cost}
\end{align}
The cost is defined for absolutely continuous paths with square-integrable
residual drift. This example fixes the finite-dimensional stochastic data
explicitly; the identification of these coordinates with gravitational or
internal gauge observables is a separate geometric step.

\begin{theorem}[Equilibrium covariance and sector coupling]
\label{thm:gaussian_coupling}
The diffusion \eqref{eq:gaussian_master_sde} has a unique invariant law
\(\pi_0=N(0,C_0)\), where
\begin{equation}\label{eq:gaussian_covariance}
 C_0=\theta H^{-1},\qquad
 Z_0=\frac{(2\pi\theta)^{n/2}}{\sqrt{\det H}},\qquad
 \pi_0(\dd x)=Z_0^{-1}e^{-S_0(x)/\theta}\,\dd x.
\end{equation}
For a decomposition \(x=(x_1,x_2)\), write
\begin{equation}\label{eq:hessian_sector_blocks}
 H=\begin{pmatrix}A&B\\B^\top&D\end{pmatrix},
 \qquad Q=D-B^\top A^{-1}B.
\end{equation}
Then \(A>0\), \(Q>0\), and the full cross-covariance block satisfies
\begin{equation}\label{eq:cross_covariance_criterion}
 (C_0)_{12}=-\theta A^{-1}BQ^{-1},\qquad
 (C_0)_{12}=0\ \Longleftrightarrow\ B=0.
\end{equation}
\end{theorem}

\begin{proof}
Put \(L_0=M_0H\). The similarity identity
\begin{equation}\label{eq:ou_similarity}
 L_0=M_0^{1/2}(M_0^{1/2}HM_0^{1/2})M_0^{-1/2}
\end{equation}
shows that all eigenvalues of \(L_0\) are strictly positive. The linear
coefficients are globally Lipschitz, so the stochastic equation has the
global solution
\begin{equation}\label{eq:ou_explicit_solution}
 X_t=e^{-L_0t}X_0+
 \int_0^t e^{-L_0(t-s)}\sqrt{2\theta M_0}\,\dd W_s.
\end{equation}
The It\^o isometry gives the covariance of the stochastic integral as
\begin{equation}\label{eq:ou_covariance_integral}
 C_t=2\theta\int_0^t e^{-L_0s}M_0e^{-L_0^\top s}\,\dd s.
\end{equation}
To evaluate this integral, use
\(L_0H^{-1}=M_0=H^{-1}L_0^\top\). Differentiation yields
\begin{equation}\label{eq:ou_covariance_derivative}
 \frac{\dd}{\dd s}
 \left(e^{-L_0s}\theta H^{-1}e^{-L_0^\top s}\right)
 =-2\theta e^{-L_0s}M_0e^{-L_0^\top s}.
\end{equation}
Integration from zero to \(t\) therefore gives
\begin{equation}\label{eq:ou_finite_covariance}
 C_t=\theta H^{-1}
 -e^{-L_0t}\theta H^{-1}e^{-L_0^\top t}
 \longrightarrow\theta H^{-1}.
\end{equation}
The deterministic part in \eqref{eq:ou_explicit_solution} converges to zero.
Starting from \(N(0,\theta H^{-1})\) preserves that covariance and the zero
mean, which proves invariance. For uniqueness even among invariant laws
without an assumed second moment, let \(\varphi\) be the characteristic
function of such a law. Independence of the future noise gives
\begin{equation}\label{eq:normalized-I-56}
 \varphi(k)=\varphi(e^{-L_0^\top t}k)
 \exp\left(-\frac12 k^\top C_tk\right).
\end{equation}
As \(t\to\infty\), continuity at zero and \(\varphi(0)=1\) determine
\(\varphi(k)=\exp(-\theta k^\top H^{-1}k/2)\). Diagonalizing \(H\)
orthogonally and evaluating the one-dimensional Gaussian integrals gives
the displayed value of \(Z_0\).

Since \(H>0\), its principal block \(A\) is positive definite. For any
nonzero \(y\), evaluate the quadratic form of \(H\) on
\((-A^{-1}By,y)\); the result is \(y^\top Qy>0\). Finally the factorization
\begin{equation}\label{eq:hessian_schur_factorization}
 H=
 \begin{pmatrix}I&0\\B^\top A^{-1}&I\end{pmatrix}
 \begin{pmatrix}A&0\\0&Q\end{pmatrix}
 \begin{pmatrix}I&A^{-1}B\\0&I\end{pmatrix}
\end{equation}
has inverse with upper-right block \(-A^{-1}BQ^{-1}\). Multiplication by
\(\theta\) proves \eqref{eq:cross_covariance_criterion}; invertibility of
\(A\) and \(Q\) proves its converse. In a Gaussian law this vanishing block
is also equivalent to independence of the two full coordinate sectors.
\end{proof}

The quadratic covariation of the noise obeys a different identity:
\begin{equation}\label{eq:noise_vs_equilibrium}
 \dd[X_i,X_j]_t=2\theta(M_0)_{ij}\,\dd t,
 \qquad \operatorname{Cov}_{\pi_0}(X_i,X_j)
 =\theta(H^{-1})_{ij}.
\end{equation}
For example, taking \(M_0=I\) and
\(H=\begin{psmallmatrix}2&1\\1&2\end{psmallmatrix}\) makes the cross
quadratic covariation zero but gives covariance \(-\theta/3\). Interchanging
these choices makes the cross quadratic covariation \(2\theta\,\dd t\)
while the equal-time covariance vanishes. Both models use a single action,
one mobility, and one vector Wiener process.

For general two-mode data,
\begin{equation}\label{eq:two_mode_data}
 H=\begin{pmatrix}a&c\\c&b\end{pmatrix},\qquad
 a,b>0,\qquad \Delta=ab-c^2>0,
\end{equation}
direct inversion gives
\begin{equation}\label{eq:two_mode_observables}
 C_0=\frac{\theta}{\Delta}
 \begin{pmatrix}b&-c\\-c&a\end{pmatrix},\qquad
 \rho_{12}=\frac{(C_0)_{12}}{\sqrt{(C_0)_{11}(C_0)_{22}}}
 =-\frac{c}{\sqrt{ab}}.
\end{equation}
Thus the sign and magnitude of the correlation follow from specified
couplings. For projected observables \(u^\top X_1\) and \(v^\top X_2\),
the covariance is \(-\theta u^\top A^{-1}BQ^{-1}v\); a particular projection
can annihilate this expression even when \(B\ne0\).

\subsection{Response relations and the observable map}\label{sec:response_realization}

Couple an external source by \(S_f(x)=S_0(x)-f^\top x\). Completing the
square gives
\begin{equation}\label{eq:source_completion}
 S_f(x)=\frac12(x-H^{-1}f)^\top H(x-H^{-1}f)
 -\frac12 f^\top H^{-1}f.
\end{equation}
Consequently \(\E_fX=H^{-1}f\). Defining the static susceptibility
\(\chi_{ij}:=\partial_{f_j}\E_fX_i\) gives
\begin{equation}\label{eq:static_response_identity}
 \chi=H^{-1},\qquad C_0=\theta\chi,\qquad
 \rho_{12}=\frac{\chi_{12}}{\sqrt{\chi_{11}\chi_{22}}}.
\end{equation}
The last relation eliminates the fluctuation scale. It is an equilibrium
fluctuation--response identity, also satisfied by other reversible Gibbs
models; its physical use requires that the sources and observables be
defined independently of the measured correlations \cite{Risken1989}.

For the stationary process let \(K(t)=\E[X_tX_0^\top]\), \(t\geq0\).
Equation \eqref{eq:ou_explicit_solution} gives \(K(t)=e^{-L_0t}C_0\).
A time-dependent source enters the drift as \(M_0f(t)\), and variation of
constants gives its impulse response \(\mathscr R(t)=e^{-L_0t}M_0\).
Since \(L_0C_0=\theta M_0\),
\begin{equation}\label{eq:dynamic_response_identity}
 \mathscr R(t)=-\theta^{-1}K'(t),\qquad
 K'(0)=-\theta M_0,\qquad
 \int_0^\infty\mathscr R(t)\,\dd t=H^{-1}.
\end{equation}
The last equality follows by integrating \(e^{-L_0t}\), whose integral is
\(L_0^{-1}\), and using \(L_0^{-1}M_0=H^{-1}\). No commutation of \(M_0\)
and \(H\) is needed. The lag \(t\) here is stochastic time. A prediction
for measured temporal spectra requires a justified map to physical time.

There is also an exact nonlinear response identity. For gauge-invariant
observables \(O_i\), introduce a source through
\(S_f=S-fO_j\). Assume the Gibbs integral is finite for \(f\) in an open
interval about zero and that its derivative, including the insertion
\(O_iO_j\), can be passed under the integral. Differentiating its numerator
and denominator separately gives
\begin{equation}\label{eq:nonlinear_response_identity}
 \left.\frac{\partial}{\partial f}\E_fO_i\right|_{f=0}
 =\theta^{-1}\left(\E_0[O_iO_j]-\E_0[O_i]\E_0[O_j]\right).
\end{equation}
For a nonlinear action the formula \(C_0=\theta H^{-1}\) is not exact.
If a unique non-degenerate minimum dominates the Gibbs integral and the
rescaled fluctuations have uniformly integrable second moments, Laplace
asymptotics give \(C_\theta=\theta H^{-1}+o(\theta)\). The global
concentration and moment assumptions are needed in addition to a positive
local Hessian. A physical application must fix the selected vacuum, the
gauge-invariant observable map, and the normalization of the sources before
\eqref{eq:cross_covariance_criterion} or
\eqref{eq:nonlinear_response_identity} can constrain measurements.

\subsection{A reproducible numerical benchmark}\label{sec:numerical_benchmark}

The exact identities above admit a finite-dimensional numerical comparison
in which time-discretization error and sampling error can be distinguished.
Use the two-mode data
\begin{equation}\label{eq:numerical_benchmark_parameters}
 H=\begin{pmatrix}2&0.8\\0.8&1.5\end{pmatrix},\qquad
 M_0=\begin{pmatrix}1&0.25\\0.25&0.75\end{pmatrix}, \quad \theta=0.5,\qquad \Delta t=0.02.
\end{equation}
The leading principal minors are \(2,2.36\) for \(H\) and
\(1,0.6875\) for \(M_0\), so both matrices are positive definite.
Direct multiplication and inversion give
\begin{equation}\label{eq:benchmark_matrix_calculation}
 \begin{gathered}
 L_0=\begin{pmatrix}2.2&1.175\\1.1&1.325\end{pmatrix}, \quad C_0=\frac{0.5}{2.36}
       \begin{pmatrix}1.5&-0.8\\-0.8&2\end{pmatrix}, \\
 H^{-1}\begin{pmatrix}0.7\\-0.4\end{pmatrix}
     =\frac1{2.36}\begin{pmatrix}1.37\\-1.36\end{pmatrix}.
\end{gathered}
\end{equation}
Set
\(A_\Delta=\exp(-L_0\Delta t)\), and
\begin{equation}\label{eq:exact_discrete_ou_transition}
 C_0=\theta H^{-1},\qquad
 Q_\Delta=C_0-A_\Delta C_0A_\Delta^\top.
\end{equation}
The exact sampled Markov chain is
\begin{equation}\label{eq:exact_discrete_ou_chain}
 X_{n+1}=A_\Delta X_n+Q_\Delta^{1/2}\xi_n,
 \qquad \xi_n\sim N(0,I_2),
\end{equation}
with independent standard Gaussian vectors \(\xi_n\). Equation
\eqref{eq:exact_discrete_ou_chain} follows by integrating the linear SDE
over one interval; its noise covariance is
\(2\theta\int_0^{\Delta t}e^{-L_0s}M_0e^{-L_0^\top s}\,\dd s\),
which equals \(Q_\Delta\) by \eqref{eq:ou_finite_covariance}. It therefore
tests the continuous-time formulas while introducing no time-discretization
bias.

For the retained spacing \(\tau=20\Delta t=0.4\), the semigroup property
allows the twenty base transitions to be compressed without approximation.
Indeed, writing \(A_\tau=\exp(-L_0\tau)\), repeated conditioning gives
\begin{equation}\label{eq:exact_ou_kernel_compression}
 A_\tau=A_\Delta^{20}, \qquad Q_\tau
 =\sum_{j=0}^{19}A_\Delta^jQ_\Delta
      (A_\Delta^j)^\top
   =C_0-A_\tau C_0A_\tau^\top.
\end{equation}
Thus direct simulation of the \(\tau\)-kernel has exactly the same retained
finite-dimensional distributions as simulating twenty \(\Delta t\)-updates
and discarding nineteen intermediate states. It does not reproduce the same
sample path for a fixed pseudorandom stream, and it contains no statistics of
the nineteen ungenerated intermediate states.

The exact-transition chain was initialized in its invariant law
\(N(0,C_0)\) and first advanced through \(20{,}000\) exact base-kernel
updates of size \(\Delta t=0.02\). It was then advanced with the compressed
kernel \eqref{eq:exact_ou_kernel_compression} to obtain
\(N=2{,}000{,}000\) retained states at stochastic-time spacing
\(\tau=0.4\). This is distributionally identical to a base-step span of
\(40{,}020{,}000\) updates. Since the initial law is already invariant, the
initial omission is not needed for equilibration; it is retained as a fixed
reproducibility convention. For the response test, the source
\(f=(0.7,-0.4)^\top\) was applied and independent samples were drawn from
the shifted invariant law \(N(H^{-1}f,C_0)\). The analytic values and the
sample estimates are shown in Table~\ref{tab:ou_benchmark}.

The computation uses IEEE--754 double precision, NumPy 2.4.6, SciPy 1.18.0,
and the PCG64 generator. The matrix exponential is evaluated by SciPy's
scaling-and-squaring implementation. A master \texttt{SeedSequence} with
entropy 20260928 spawns distinct streams for the initial state, chain
innovations, independent response sample, and replicate calculation. Thus
neither the response estimates nor the replicate check reuse random numbers
from the reported chain. Standard normal innovations are multiplied by the
lower-triangular Cholesky factor of the exact transition covariance. These
conventions and the seed sequence fix the sampling procedure. In binary64
arithmetic, direct evaluation of \(A_\Delta^{20}\) and of the covariance sum
in \eqref{eq:exact_ou_kernel_compression} differs from the independently
evaluated \(\tau\)-kernel by relative Frobenius residuals
\(1.01\times10^{-15}\) and \(2.05\times10^{-15}\), respectively.

\begin{table}[ht]
\centering
\caption{Exact two-mode benchmark. The simulation uses the compressed exact
transition in \eqref{eq:exact_ou_kernel_compression}; the source means use the same covariance
with the shifted mean \(H^{-1}f\). The numerical discrepancies are sampling
errors, not parameter fits. The penultimate column is the non-overlapping
batch-means standard error defined below; the final column is the analytic
Gaussian Markov-chain asymptotic standard error.}
\label{tab:ou_benchmark}
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Quantity & Analytic & Simulation & Abs. error & Batch SE & Analytic SE\\
\midrule
\(C_{11}\) & 0.3177966102 & 0.3187088589 & 0.0009122487 & 0.0004896335 & 0.0005098973\\
\(C_{12}\) & -0.1694915254 & -0.1703786744 & 0.0008871490 & 0.0005798761 & 0.0005770144\\
\(C_{22}\) & 0.4237288136 & 0.4245362175 & 0.0008074039 & 0.0008181636 & 0.0008336947\\
\(\rho_{12}\) & -0.4618802154 & -0.4631917274 & 0.0013115120 & 0.0009348570 & 0.0009313465\\
\(\mathbb E_fX_1\) & 0.5805084746 & 0.5804640080 & 0.0000444665 & 0.0003806697 & 0.0003986205\\
\(\mathbb E_fX_2\) & -0.5762711864 & -0.5765309774 & 0.0002597909 & 0.0004605228 & 0.0004602873\\
\bottomrule
\end{tabular*}
\end{table}

The retained chain is stationary but its samples are correlated. To estimate
Monte Carlo variability without treating thinned states as independent, let
\(g_{ij,n}=(X_{i,n}-\bar X_i)(X_{j,n}-\bar X_j)-\widehat C_{ij}\) be the
centered first-order influence sequence for a covariance entry. For the
correlation, use
\begin{equation}\label{eq:benchmark_correlation_influence}
 g_{\rho,n}={}\frac{g_{12,n}}
 {\sqrt{\widehat C_{11}\widehat C_{22}}} -\frac{\widehat\rho}{2}
 \left(\frac{g_{11,n}}{\widehat C_{11}}
       +\frac{g_{22,n}}{\widehat C_{22}}\right).
\end{equation}
Divide each influence sequence into \(b=400\) non-overlapping batches of
\(m=5{,}000\) retained states. If \(\bar g_j\) is the mean in batch \(j\) and
\(\bar g_\bullet=b^{-1}\sum_{j=1}^b\bar g_j\), the batch-means standard error
is
\begin{equation}\label{eq:benchmark_batch_error}
 \widehat{\operatorname{se}}(\widehat T)
 =\left\{\frac1{b(b-1)}
          \sum_{j=1}^b(\bar g_j-\bar g_\bullet)^2\right\}^{1/2}.
\end{equation}
The response means use the analogous centered observation sequences. The
approximate 95-percent intervals use
\(t_{399,0.975}=1.96592729592\). They are asymptotic diagnostics, without an
assertion of exact finite-sample coverage. All six analytic values lie inside
their reported intervals; the largest absolute residual divided by its batch
standard error is \(1.863\). The covariance estimator uses divisor \(N\) and
is not asserted to be unbiased in a finite correlated sample.

There is also an analytic long-run-variance check. Put
\(A_\tau=\exp(-M_0H\tau)\). For a centered quadratic observable
\(g_P(x)=x^\top Px-\operatorname{tr}(PC_0)\), Isserlis' identity gives
\begin{equation}\label{eq:benchmark_quadratic_long_run_variance}
 \begin{gathered}
 \gamma_P(k)
 =2\operatorname{tr}\!\left[
     PA_\tau^kC_0P(A_\tau^kC_0)^\top\right], \quad \Gamma_P=\gamma_P(0)+2\sum_{k=1}^{\infty}\gamma_P(k), \\
 \operatorname{se}_{\rm asy}(\widehat T)
 =\sqrt{\Gamma_P/N},\qquad
 N_{\rm eff}=N\gamma_P(0)/\Gamma_P.
\end{gathered}
\end{equation}
Here \(P_{11}=e_1e_1^\top\), \(P_{22}=e_2e_2^\top\), and
\(P_{12}=(e_1e_2^\top+e_2e_1^\top)/2\). The delta-method influence matrix
for the correlation is
\begin{equation}\label{eq:benchmark_correlation_influence_matrix}
 P_\rho=\frac{P_{12}}{\sqrt{C_{11}C_{22}}}
 -\frac{\rho_{12}}{2}
 \left(\frac{P_{11}}{C_{11}}+\frac{P_{22}}{C_{22}}\right).
\end{equation}
For \(C_{11},C_{12},C_{22},\rho_{12}\), respectively, the exact integrated
autocorrelation times and the resulting effective sample sizes are
\begin{align}
 (\tau_{\rm int}^{11},\tau_{\rm int}^{12},
   \tau_{\rm int}^{22},\tau_{\rm int}^{\rho})
 &= (2.57435,4.07555,3.87113,2.80331),
 \label{eq:benchmark_exact_iact}\\
 (N_{\rm eff}^{11},N_{\rm eff}^{12},
   N_{\rm eff}^{22},N_{\rm eff}^{\rho})
 &= (776{,}896,490{,}732,516{,}645,713{,}442).
 \label{eq:benchmark_exact_ess}
\end{align}
The corresponding batch estimates are
\(848{,}143,488{,}285,537{,}673,705{,}577\). Finally, 128 independently seeded
exact-transition chains, each containing \(50{,}000\) retained states at
spacing \(0.4\), provide a second check of the static covariance and
correlation statistics: the four replicate-average standardized residuals
have absolute value below \(1.22\). These replicates are not used to validate
the separate lag-product standard errors below.

The uncertainty in the lag-covariance plot can also be computed from the
Gaussian law rather than inferred only from batches. Let
\(Y_n=e_1^\top X_n\) for the retained chain and set
\(r_k=\mathbb E[Y_kY_0]=(A_\tau^{|k|}C_0)_{11}\) for \(k\in\mathbb Z\).
Because the invariant mean is known to vanish, the plotted estimator at the
integer lag \(h\) is
\begin{equation}\label{eq:benchmark_lag_estimator}
 \widehat K_h=\frac1{N-h}\sum_{n=0}^{N-h-1}Y_{n+h}Y_n.
\end{equation}
It is unbiased for \(r_h\). If \(Z_n^{(h)}=Y_{n+h}Y_n\), a direct application
of Isserlis' identity gives
\begin{equation}\label{eq:benchmark_lag_long_run_variance}
 \begin{gathered}
 \gamma_h(d)
  :=\operatorname{Cov}(Z_0^{(h)},Z_d^{(h)})
    =r_d^2+r_{d+h}r_{d-h}, \quad \Gamma_h
  :=\gamma_h(0)+2\sum_{d=1}^{\infty}\gamma_h(d), \\
 \operatorname{se}_{\rm asy}(\widehat K_h)
  =\sqrt{\frac{\Gamma_h}{N-h}}.
\end{gathered}
\end{equation}
The series is absolutely convergent because the spectral radius of
\(A_\tau\) is strictly less than one. Over the 26 plotted lags, the ratios of
the batch standard errors to the analytic standard errors range from
\(0.902\) to \(1.080\), with mean \(0.985\). The vertical bars use
\(z_{0.975}=1.95996398454\) and are pointwise asymptotic intervals; they are
not a simultaneous 95-percent band for the whole curve. At lag zero the
analytic standard error is \(5.0990\times10^{-4}\), while at the largest
plotted lag it is \(3.6058\times10^{-4}\). Consequently, the far tail is
resolved on an absolute, but not a high-relative-precision, scale.

The dynamical comparison in Figure~\ref{fig:ou_lag_covariance} shows the
analytic lag covariance and the exact-chain estimates on the same time grid;
the prefix convergence in Figure~\ref{fig:ou_covariance_convergence} checks
the three independent covariance entries against their analytic values.  The
comparison illustrates the inverse-Hessian covariance, the sign of the
cross-correlation, and the static response relation in one coupled stochastic
system. The analytic identities follow from the preceding proofs; these
simulations describe their finite-sample behavior. The coordinates are
dimensionless, and no identification with measured physical channels or
physical time is used.

\begin{figure}[t]
\centering
\includegraphics[width=0.88\linewidth]{ou_lag_covariance.pdf}
\caption{Dynamical check of the exact two-mode Ornstein--Uhlenbeck chain. The
solid curve is the analytic stationary lag covariance
\(K_{11}(t)=[\exp(-M_0Ht)C_0]_{11}\); circles are the empirical covariance
from the compressed exact transition in
\eqref{eq:exact_ou_kernel_compression}.
Vertical bars are the pointwise asymptotic 95-percent intervals from
\eqref{eq:benchmark_lag_long_run_variance}; they do not form a simultaneous
confidence band. No Euler time-discretization is used.}
\label{fig:ou_lag_covariance}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\linewidth]{ou_covariance_convergence.pdf}
\caption{Prefix convergence of the exact-chain covariance estimates. The blue
curves use the retained states in the prescribed order; the dashed lines are
the analytic entries of \(C_0=\theta H^{-1}\). Sample covariances use
the empirical mean and divisor equal to the prefix length. The shaded regions
are analytic Gaussian Markov-chain asymptotic 95-percent bands computed from
the long-run variance in
\eqref{eq:benchmark_quadratic_long_run_variance}. They are pointwise in the
prefix length and do not constitute a simultaneous confidence band.}
\label{fig:ou_covariance_convergence}
\end{figure}

\subsubsection{An explicit discretization comparison}

An Euler scheme for the same diffusion has a different stationary covariance.
This difference can be calculated without fitting simulation output. For
step size \(h>0\), let
\begin{equation}\label{eq:ou_euler_chain}
 Y_{k+1}=(I-hL_0)Y_k+\sqrt{2\theta hM_0}\,\xi_k,
 \qquad \xi_k\sim N(0,I_2).
\end{equation}
Write \(S=M_0^{1/2}HM_0^{1/2}>0\) and let
\(S=U\operatorname{diag}(\lambda_1,\lambda_2)U^\top\) with \(U\) orthogonal.
In coordinates \(z=U^\top M_0^{-1/2}Y\), each component satisfies
\(z_{i,k+1}=(1-h\lambda_i)z_{i,k}+\sqrt{2\theta h}\,\eta_{i,k}\)
with independent standard normal innovations. A stationary variance exists
precisely when \(\lvert1-h\lambda_i\rvert<1\) for each \(i\).
Consequently the stability condition is
\(0<h<2/\lambda_{\max}(S)\), which equals \(h<0.6709930268\)
for the specified matrices. The scalar variance equation is
\begin{equation}\label{eq:ou_euler_scalar_variance}
 v_i=(1-h\lambda_i)^2v_i+2\theta h,
 \qquad
 v_i=\frac{\theta}{\lambda_i(1-h\lambda_i/2)}.
\end{equation}
Transforming back gives
\begin{equation}\label{eq:ou_euler_stationary_covariance}
 C_h^{\mathrm E}
 =\theta M_0^{1/2}
       \left(S-\frac h2S^2\right)^{-1}M_0^{1/2}.
\end{equation}
Because all matrix functions between the square roots of \(M_0\) are
functions of the same symmetric matrix \(S\), subtraction of
\(C_0=\theta M_0^{1/2}S^{-1}M_0^{1/2}\) is legitimate without assuming
that \(M_0\) commutes with \(H\). It yields
\begin{equation}\label{eq:ou_euler_covariance_bias}
 \begin{aligned}
 C_h^{\mathrm E}-C_0
  &=\frac{\theta h}{2}M_0^{1/2}
       \left(I-\frac h2S\right)^{-1}M_0^{1/2}>0,\\
 C_h^{\mathrm E}-C_0
  &=\frac{\theta h}{2}M_0+O(h^2),\qquad h\downarrow0.
 \end{aligned}
\end{equation}
Thus every nonzero linear observable has an upward stationary variance bias
under Euler sampling. In contrast, the exact transition satisfies
\(A_hC_0A_h^\top+Q_h=C_0\) for every \(h>0\).
Figure~\ref{fig:ou_euler_comparison} compares the relative Frobenius error
\(\|C_h^{\mathrm E}-C_0\|_{\mathrm F}/\|C_0\|_{\mathrm F}\)
with its first-order value
\(\theta h\|M_0\|_{\mathrm F}/(2\|C_0\|_{\mathrm F})\).
The discrete Lyapunov equation provides an independent numerical evaluation:
\begin{equation}\label{eq:ou_discrete_lyapunov_check}
 \operatorname{vec}(C_h)
  =(I-T_h\otimes T_h)^{-1}\operatorname{vec}(Q_h),
\end{equation}
where \(\operatorname{vec}\) stacks columns and \(T_h,Q_h\) are the
transition matrix and innovation covariance of the chosen chain.
All 120 plotted step sizes lie between \(0.001\) and
\(0.8\,[2/\lambda_{\max}(S)]\). The exact-transition residual from this
independent linear solve is at most \(4.70\times10^{-14}\) in relative
Frobenius norm. The directly evaluated discrete invariance residual is at
most \(6.76\times10^{-17}\). Both reflect floating-point conditioning.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\linewidth]{ou_euler_comparison.pdf}
\caption{Stationary covariance under Euler and exact-transition sampling.
Left: the Euler bias and its first-order expansion.
Right: the relative covariance residual for the exact transition, divided by
the double-precision machine epsilon. Both panels evaluate discrete
Lyapunov equations; they contain no Monte Carlo samples.}
\label{fig:ou_euler_comparison}
\end{figure}

\subsection{A heavy-mode matching calculation}\label{sec:heavy_matching}

A specified heavy direction provides a second calculable restriction,
this time on effective-action coefficients. Fix an oriented Lorentzian
background with signature \((-+++)\) and a gauge-invariant operator basis
at a matching scale \(\mu_{\rm match}\). The Lorentzian realization is an
additional input here. The operators
\begin{equation}\label{eq:matching_operator_basis}
 \mathcal O_R=\mu_0^2R,\qquad
 \mathcal O_a=\frac14\kappa^{(a)}_{AB}
 F_a^{A\mu\nu}F^B_{a\mu\nu}
\end{equation}
have mass dimension four; \(\mu_0>0\) is a fixed reference mass and
\(\kappa^{(a)}\) is a fixed invariant normalization for gauge factor
\(a\). The factor \(\mu_0\) only aligns dimensions and is not a new
prediction. Its redefinition must be accompanied by the inverse change of
the corresponding coefficient. Let \(\mathcal O\) be the column of these
operators, \(c\) a real dimensionless column, and \(m_*>0\) a reference
mass. A single real heavy scalar \(\phi\) of mass \(m_\phi>0\) couples
through
\begin{equation}\label{eq:heavy_scalar_lagrangian}
 \mathcal L_{\phi,L}
 =-\frac12\nabla_\mu\phi\nabla^\mu\phi
 -\frac12m_\phi^2\phi^2+\phi J,\qquad
 J=\frac1{m_*}c^\top\mathcal O.
\end{equation}
All terms have mass dimension four, since \([\phi]=1\) and \([J]=3\).
The couplings to \(\mathcal O_a\) are effective interactions with their
own cutoff; this matching problem concerns momenta below that cutoff.

The relation to the one-norm formulation can be specified on the Euclidean
regulator. Put \(o=\mathcal O/\mu_0^4\) and \(z=\phi/\mu_0\), with
the Euclidean operator basis and continuation signs fixed, and take
\begin{equation}\label{eq:heavy_positive_block}
 \mathcal L_{\mathrm{block},E}
 =\frac12|\nabla\phi|^2+
 \frac{\mu_0^4}{2}
 \begin{pmatrix}o\\z\end{pmatrix}^{\!\top}
 \begin{pmatrix}Q&-d\\-d^\top&r\end{pmatrix}
 \begin{pmatrix}o\\z\end{pmatrix},
 \qquad r=\frac{m_\phi^2}{\mu_0^2}.
\end{equation}
Here \(Q\) is symmetric and \(r>0\). Let \(c_E\) be the dimensionless
coupling column determined by the specified continuation, so that
\begin{equation}\label{eq:euclidean_matching_dimensions}
 J_E=m_*^{-1}c_E^\top\mathcal O_E,
 \qquad d=\frac{\mu_0}{m_*}c_E,
 \qquad J_E=\mu_0^3d^\top o.
\end{equation}
Thus no equality of Euclidean and Lorentzian operator signs is presumed.
Completing the scalar square gives
\begin{equation}\label{eq:heavy_positive_completion}
 o^\top Qo-2z\,d^\top o+rz^2
 =r\left(z-r^{-1}d^\top o\right)^2
   +o^\top\left(Q-r^{-1}dd^\top\right)o.
\end{equation}
For instance \(Q=I+r^{-1}dd^\top\) makes this quadratic form strictly
positive. Thus the mixed block can be part of one positive extended norm,
with explicit algebraic entries in \(\mathscr E_{\rm ext}\), once the
scalar operators and their reference scales have been supplied. Those
entries are extra model data; they are not implied by the abstract notation
\(\mathbb F\). The remaining regulator, reference measure, and constraints
must still make the full functional integral well-defined.

On a fixed smooth closed Euclidean background, or with self-adjoint boundary
conditions for which \(-\nabla_E^2\geq0\) (such as Dirichlet or Neumann
conditions), \(K_E=m_\phi^2-\nabla_E^2\geq m_\phi^2\). At a finite
spectral cutoff, project \(J_E\) onto the retained modes. The exact
Gaussian integration on those modes is obtained from
\begin{equation}\label{eq:heavy_euclidean_square}
 \frac12\langle\phi,K_E\phi\rangle-\langle\phi,J_E\rangle
 =\frac12\langle\phi-K_E^{-1}J_E,
                K_E(\phi-K_E^{-1}J_E)\rangle
  -\frac12\langle J_E,K_E^{-1}J_E\rangle.
\end{equation}
It produces the source contribution
\(-\langle J_E,K_E^{-1}J_E\rangle/2\) and the determinant contribution
\(\theta\log\det K_E/2\) to the Euclidean effective action, up to a
source-independent normalization fixed by the finite-mode reference measure.
Equivalently, each eigenvalue inside the logarithm is divided by the fixed
reference unit of the quadratic form, so that the determinant is
dimensionless. The parameter \(\theta\) here is the
scale in \(\exp(-S_E/\theta)\). Although \(K_E\) is independent of the
source, its determinant depends on the background metric. The determinant
therefore gives additional gravitational terms of the type discussed in
Section~\ref{sec:gravity}; it cannot be discarded when comparing full
curvature coefficients.

\begin{theorem}[Single-mode threshold relations]\label{thm:single_mode_matching}
At tree level, eliminating the scalar in
\eqref{eq:heavy_scalar_lagrangian} gives
\begin{equation}\label{eq:heavy_nonlocal_action}
 \Delta S_L=\frac12\langle J,(m_\phi^2-\Box)^{-1}J\rangle_L.
\end{equation}
The inverse in this variational expression uses a symmetric boundary
prescription; causal real-time responses require the corresponding causal
construction. At leading order in the local low-momentum expansion,
\begin{equation}\label{eq:heavy_rank_one_matching}
 \Delta\mathcal L_L^{(0)}
 =\frac12\sum_{i,j}\Delta C_{ij}\mathcal O_i\mathcal O_j,
 \qquad
 \Delta C_{ij}=\frac{c_ic_j}{m_\phi^2m_*^2}.
\end{equation}
The symmetric coefficient matrix has rank at most one, and every
two-by-two minor vanishes:
\begin{equation}\label{eq:heavy_minors}
 \Delta C_{ij}\Delta C_{k\ell}
 -\Delta C_{i\ell}\Delta C_{kj}=0,
 \qquad
 (\Delta C_{ij})^2=\Delta C_{ii}\Delta C_{jj}.
\end{equation}
\end{theorem}

\begin{proof}
With compactly supported variations, the scalar equation is
\((m_\phi^2-\Box)\phi=J\). Integration by parts writes the quadratic
Lorentzian action as
\(-\langle\phi,(m_\phi^2-\Box)\phi\rangle_L/2
 +\langle\phi,J\rangle_L\). Substitution of its stationary solution
therefore leaves \(\langle J,(m_\phi^2-\Box)^{-1}J\rangle_L/2\),
which proves \eqref{eq:heavy_nonlocal_action}.

The local expansion starts with
\begin{equation}\label{eq:heavy_derivative_expansion}
 (m_\phi^2-\Box)^{-1}
 =m_\phi^{-2}+m_\phi^{-4}\Box+\cdots.
\end{equation}
Its controlled meaning can be given on a Euclidean spectral band: if
\(-\nabla_E^2\) has eigenvalues in \([0,E^2]\) on the projected sources,
then
\begin{equation}\label{eq:heavy_remainder_bound}
 \left\|(m_\phi^2-\nabla_E^2)^{-1}-m_\phi^{-2}I\right\|
 \leq\frac{E^2}{m_\phi^4}.
\end{equation}
Indeed, for each eigenvalue \(\lambda\) the absolute difference is
\(\lambda/[m_\phi^2(m_\phi^2+\lambda)]\leq E^2/m_\phi^4\).
Consequently the source-action error is at most
\(E^2\|J_E\|^2/(2m_\phi^4)\). Continuing the local coefficients under the
stated Lorentzian prescription gives the leading term \(J^2/(2m_\phi^2)\).
Substituting \(J=m_*^{-1}\sum_i c_i\mathcal O_i\) proves
\eqref{eq:heavy_rank_one_matching}. Finally,
\begin{equation}\label{eq:normalized-I-57}
 \Delta C_{ij}\Delta C_{k\ell}
 =\frac{c_ic_jc_kc_\ell}{m_\phi^4m_*^4}
 =\Delta C_{i\ell}\Delta C_{kj},
\end{equation}
which proves both identities in \eqref{eq:heavy_minors}.
\end{proof}

For example, with just \(\mathcal O_R\) and one gauge operator
\(\mathcal O_a\), expansion without a matrix convention reads
\begin{equation}\label{eq:mixed_curvature_threshold}
 \Delta\mathcal L_L^{(0)}
 =A_RR^2+B_{Ra}R\mathcal O_a+C_a\mathcal O_a^2,
\end{equation}
where
\begin{equation}\label{eq:mixed_curvature_coefficients}
 A_R=\frac{c_R^2\mu_0^4}{2m_\phi^2m_*^2},
 B_{Ra}=\frac{c_Rc_a\mu_0^2}{m_\phi^2m_*^2}, \qquad C_a=\frac{c_a^2}{2m_\phi^2m_*^2},
 B_{Ra}^{2}=4A_RC_a.
\end{equation}
The coefficient dimensions are respectively \(0,-2,-4\), so the last
relation has dimension \(-4\) on both sides. Its factor four follows from
the convention that the mixed term appears once in
\eqref{eq:mixed_curvature_threshold}. This is a calculated relation among
the scalar-exchange contributions to the curvature and gauge terms.

It is essential to keep the threshold contribution \(\Delta C\) distinct
from the full Wilson-coefficient matrix. In a fixed renormalization scheme,
\begin{equation}\label{eq:threshold_vs_total}
 C_{\mathrm{eff}}(\mu_{\rm match})
 =C_{\mathrm{direct}}(\mu_{\rm match})+
   \Delta C(\mu_{\rm match})+C_{\mathrm{loop}}(\mu_{\rm match}).
\end{equation}
The positive Euclidean completion \eqref{eq:heavy_positive_block} itself
contains direct quadratic operator terms. They need not have rank one.
Other heavy particles, the determinant, and independent finite counterterms
also contribute. Thus \eqref{eq:heavy_minors} constrains the specified
tree-level exchange contribution, and constrains the full action only when
the other contributions are fixed or controlled independently. Curvature
identities and field redefinitions can mix the operators, so a physical
test must compare coefficients in one nonredundant basis or compare
gauge-invariant amplitudes.

For independent heavy scalars with positive masses and diagonal quadratic
kinetic terms, the same calculation gives
\begin{equation}\label{eq:multi_mode_matching}
 \Delta C=\sum_{r=1}^{N_h}
 \frac{c^{(r)}c^{(r)\top}}{m_r^2m_{*,r}^2},\qquad
 \operatorname{rank}\Delta C\leq N_h.
\end{equation}
The Cauchy--Schwarz inequality applied to the vectors
\((c_i^{(r)}/(m_rm_{*,r}))_r\) gives
\((\Delta C_{ij})^2\leq\Delta C_{ii}\Delta C_{jj}\). Equality holds precisely
when the two vectors are linearly dependent, including the case in which
one of them vanishes. These
restrictions distinguish single- and multiple-mode matching mechanisms
under the stated assumptions.

An invariant version of single-mode factorization is the residue of an
isolated scalar pole in physical scattering channels. If \(g_i\) is the
on-shell coupling of a scalar mass eigenstate to channel \(i\), normalized
so that its propagator has unit residue, the simple-pole part has coefficient
\(\mathcal P_{ij}=g_i g_j^*\). Hence
\begin{equation}\label{eq:pole_residue_relation}
 |\mathcal P_{ij}|^2=\mathcal P_{ii}\mathcal P_{jj}.
\end{equation}
This statement assumes an isolated stable pole and well-defined physical
external states. Regular local contact terms do not change its residue.
Degenerate states or overlapping resonances require the corresponding sum
over states. Factorization is a general property of single-particle
exchange, not unique to a unified model \cite{Weinberg1995}. To turn this
calculation into a prediction of the master construction, the selected
vacuum must determine the heavy spectrum, the operator couplings, and the
physical channels; their identification cannot be inferred from the
existence of one norm alone.

\subsection{Conditional observable relations of the shared scalar}
\label{subsec:shared_scalar_observables}

The common weight in \eqref{eq:joint_scalar_weight} determines relative
couplings once a propagating scalar mode has been identified. A fluctuation
of that weight changes the gauge kinetic terms and the gravitational
coefficient together. Converting this observation into a scattering or
force prediction requires diagonalizing the scalar--metric kinetic terms.
The required distinction is particularly relevant for the Cartan
realization: on its round-sphere branch the full master curvature vanishes,
whereas the separate Einstein and curvature-squared contributions need not
have small scalar variations. A two-derivative truncation is not justified
on that branch merely because the metric is an Einstein metric.

The following calculation concerns a specified low-energy branch. Assume
that a Lorentzian continuation exists, the torsion and other heavy modes
have been eliminated consistently, and their effects admit an expansion
at a scale \(M_{\mathrm{hd}}>0\). Let all momenta and the scalar mass be
small compared with \(M_{\mathrm{hd}}\), and let background curvatures be
small compared with \(M_{\mathrm{hd}}^2\). These conditions are additional
to the Euclidean construction. The coefficients in
\eqref{eq:joint_tree_matching} do not by themselves prove this separation.

Choose the scalar vacuum as \(\sigma_*=\sigma_0\) for the explicit
vacuum-matched branch below, and define
\begin{equation}\label{eq:shared_scalar_variables}
 \phi=f_\sigma(\sigma-\sigma_0),\qquad
 c=\frac{\rho}{f_\sigma},\qquad
 F(\phi)=\frac{w(\sigma)}{w(\sigma_0)}=e^{-c\phi}.
\end{equation}
Here \(\phi\) has mass dimension one and \(c\) has mass dimension minus one.
Absorb the constant \(w(\sigma_0)\kappa_a\) into the normalization of each
gauge field and its coupling. In these coordinates the Jordan-frame
two-derivative action is
\begin{equation}\label{eq:shared_scalar_jordan_action}
 \begin{aligned}
 S_J=\int\sqrt{-g_J}\,\dd^4x\,
 \biggl\{&
 \frac{M_{\mathrm P}^2}{2}F(\phi)R_J
 -\frac12g_J^{\mu\nu}\partial_\mu\phi\,\partial_\nu\phi
 -V_J(\phi)\\
 &-\frac{F(\phi)}4
       \sum_a\mathcal F_{\mu\nu}^{aA}\mathcal F_{aA}^{\mu\nu}
 \biggr\}+S_{\mathrm m}[g_J,\Psi;\phi].
 \end{aligned}
\end{equation}
The reduced Planck mass satisfies
\(M_{\mathrm P}^{-2}=8\pi G_*\).  To connect this scalar-observable branch
to the tensor Newton coefficient used in the Einstein recovery, one must impose
the matching condition
\begin{equation}\label{eq:tensor-newton-coefficient-matching}
 G_*(\mu_*)=G_{\mathrm{eff}}(\mu_*)
\end{equation}
on the same renormalized tensor branch and at the same matching scale \(\mu_*\),
or else include the explicitly computed threshold conversion between them.
The equality is therefore a matching condition, not a consequence of the
notation \(M_{\mathrm P}\).  The field strengths
\(\mathcal F^a=\dd\mathcal A^a+g_a\mathcal A^a\wedge\mathcal A^a\)
are canonically normalized at \(\phi=0\); invariant color contractions are
understood. The matter term must be specified separately when material
bodies or massive-particle decay channels are considered.

\subsubsection{Vacuum matching and its additional assumptions}

The stabilizing quadratic term alone does not guarantee the flat vacuum
used in a scattering calculation. Suppose the Cartan cosmological
contribution on this branch is \(V_C F(\phi)\), where \(V_C\) is a constant
energy density. With only
\(V_Ce^{-c\phi}+\frac12m_\sigma^2\phi^2\), the value and derivative of the
potential at zero are \(V_C\) and \(-cV_C\). They cannot both be set to zero
by choosing \(\sigma=\sigma_0\).

One explicit local vacuum-matching prescription adds the constant and
linear terms \(-V_C+cV_C\phi\). This gives
\begin{equation}\label{eq:shared_scalar_matched_potential}
 V_J(\phi)=\frac12m_\sigma^2\phi^2
           +V_C\bigl(e^{-c\phi}-1+c\phi\bigr).
\end{equation}
For \(V_C\geq0\), the inequality \(e^u\geq1+u\) shows that
\(V_J\geq\frac12m_\sigma^2\phi^2\). In particular,
\begin{equation}\label{eq:shared_scalar_vacuum_derivatives}
 V_J(0)=V_J'(0)=0,\qquad
 m_J^2:=V_J''(0)=m_\sigma^2+c^2V_C>0.
\end{equation}
Consequently Minkowski space with vanishing gauge fields and \(\phi=0\)
solves this effective vacuum system. Curvature-squared terms have no
background tadpole at a flat metric, although they do affect propagators
and interactions beyond the low-energy order retained here.

The two matching terms are additional model data. Their values have been
fixed by the stated zero-vacuum-energy and zero-tadpole conditions.
Those conditions are not consequences of the original positive
Euclidean norm, and the modified action does not automatically inherit
its positivity or equilibrium-measure construction. Formula
\eqref{eq:shared_scalar_matched_potential} supplies a concrete conditional
branch for observable calculations; it is not a derivation of the
cosmological constant from the unstated continuum completion. More
generally, the results below use only a correctly matched local potential
with \(V_J(0)=V_J'(0)=0\) and \(V_J''(0)=m_J^2>0\).

\subsubsection{Diagonalization of scalar--metric mixing}

Set \(g^E_{\mu\nu}=F(\phi)g^J_{\mu\nu}\). Since \(F>0\), this change is
locally invertible. In four dimensions,
\begin{equation}\label{eq:shared_scalar_weyl_identities}
 \begin{aligned}
 \sqrt{-g_J}&=F^{-2}\sqrt{-g_E},&
 g_J^{\mu\nu}&=Fg_E^{\mu\nu},\\
 R_J&=F\left\{R_E+3\Box_E\log F
              -\frac32(\partial\log F)^2_E\right\}.
 \end{aligned}
\end{equation}
After discarding the total divergence with compatible boundary conditions,
the Einstein-frame action has the scalar part
\begin{equation}\label{eq:shared_scalar_einstein_action}
 \int\sqrt{-g_E}\,\dd^4x\,
 \left\{\frac{M_{\mathrm P}^2}{2}R_E
       -\frac12K(\phi)(\partial\phi)^2_E-U(\phi)\right\},
\end{equation}
where
\begin{equation}\label{eq:shared_scalar_kinetic_function}
 K(\phi)=F^{-1}
       +\frac{3M_{\mathrm P}^2}{2}\left(\frac{F'}F\right)^2
       =e^{c\phi}+\frac32c^2M_{\mathrm P}^2,\qquad
 U(\phi)=\frac{V_J(\phi)}{F(\phi)^2}.
\end{equation}
The first contribution to \(K\) comes from the Jordan scalar kinetic term.
The second comes from the curvature transformation, so it cannot be
omitted when the metric is dynamical. Define the local canonical field by
\begin{equation}\label{eq:shared_scalar_canonical_field}
 \varphi(\phi)=\int_0^\phi\sqrt{K(s)}\,\dd s,\qquad
 Z_*:=K(0)=1+\frac32c^2M_{\mathrm P}^2.
\end{equation}
It follows that \(\varphi=\sqrt{Z_*}\phi+O(\phi^2)\). Applying the chain
rule twice to \(U\), and using \(U'(0)=0\), gives
\begin{equation}\label{eq:shared_scalar_physical_mass}
 m_\varphi^2
 =\left.\frac{\dd^2 U}{\dd\varphi^2}\right|_0
 =\frac{U''(0)}{Z_*}
 =\frac{m_J^2}{Z_*}.
\end{equation}
The last equality uses both vacuum conditions in
\eqref{eq:shared_scalar_vacuum_derivatives}. For the explicit matched
potential, \(m_J^2=m_\sigma^2+c^2V_C\), not merely \(m_\sigma^2\).
For the displayed potential, \(\phi=0\) is the unique minimum among finite
field values, but its large-field behavior in the Einstein frame requires a
separate check. For \(c\ne0\), put \(t=c\phi\). Equations
\eqref{eq:shared_scalar_matched_potential} and
\eqref{eq:shared_scalar_kinetic_function} give
\begin{equation}\label{eq:shared_scalar_asymptotic_potential}
 \begin{aligned}
 U(t/c)
 &=\frac{m_\sigma^2}{2c^2}t^2e^{2t}
   +V_C\bigl(e^t-e^{2t}+te^{2t}\bigr),\\
 \lim_{t\to-\infty}U(t/c)&=0,\qquad
 \lim_{t\to-\infty}K(t/c)
   =\frac32c^2M_{\mathrm P}^2>0 .
 \end{aligned}
\end{equation}
In particular, the canonical-field distance along this direction is
infinite: \(\sqrt{K(\phi)}\geq\sqrt{3/2}\,|c|M_{\mathrm P}\), so the
integral of \(\sqrt{K}\,|\dd\phi|\) diverges as \(|\phi|\to\infty\).
The inequality \(V_J(\phi)\geq m_\sigma^2\phi^2/2\) still implies
\(U(\phi)>0\) for every finite \(\phi\ne0\); thus this limit does not by
itself show a lower-energy vacuum or a dynamical instability. It does show
that the two-derivative Einstein-frame potential is not globally coercive.
Neither a full field-theoretic equilibrium measure nor control of the
large-field dynamics follows from the Jordan-frame bound. Those questions
also depend on the omitted operators and on the range of validity of the
low-energy expansion. When \(c=0\), the exponential coupling is absent and
this asymptotic direction does not occur.

The local mass relation above uses a metric scalar--tensor reduction. An independent Palatini
connection, unsuppressed curvature-squared poles, or additional scalar
mixing changes the kinetic diagonalization and must be treated before
using \(Z_*\).

The four-dimensional gauge kinetic density is conformally invariant:
the factor \(F^{-2}\) from the measure cancels the two factors \(F\)
from inverse metrics. Therefore its Einstein-frame coefficient is still
\(F(\phi)\). At linear order in the canonical scalar,
\begin{equation}\label{eq:shared_scalar_universal_gauge_vertex}
 \begin{aligned}
 -\frac14F(\phi)\sum_a\mathcal F_a^2
 &=-\frac14\sum_a\mathcal F_a^2
   +\gamma\varphi\sum_a\mathcal O_a+O(\varphi^2),\\
 \mathcal O_a&:=\frac14\mathcal F_a^2,\qquad
 \gamma:=\frac{c}{\sqrt{Z_*}}.
 \end{aligned}
\end{equation}
The common coefficient \(\gamma\), rather than independently assigned
heavy-scalar couplings, follows from the same weight that multiplies the
Cartan and internal blocks. No equality of the gauge couplings \(g_a\)
is implied.

\begin{theorem}[Tree-level relations on the matched scalar branch]
\label{prop:shared_scalar_observables}
Under the low-energy, vacuum, and normalization assumptions above, retain
one isolated scalar mass eigenstate \(\varphi\). Its exchange between the
normalized gauge operators has residue matrix
\begin{equation}\label{eq:shared_scalar_residue}
 \mathcal R_{ab}=\gamma^2,\qquad
 \Delta C_{ab}=\frac{\gamma^2}{m_\varphi^2}
              =\frac{c^2}{m_J^2}.
\end{equation}
The residue formula uses the scalar propagator normalized to unit residue;
external polarization and momentum tensors are factored out.
For a massless gauge factor of dimension \(d_a\), its leading two-gauge-boson
partial width is
\begin{equation}\label{eq:shared_scalar_gauge_width}
 \Gamma(\varphi\longrightarrow a a)
   =\frac{d_a\gamma^2m_\varphi^3}{64\pi}.
\end{equation}
For elementary nonrelativistic bodies whose Jordan-frame masses are
independent of \(\phi\), unscreened scalar exchange gives
\begin{equation}\label{eq:shared_scalar_yukawa_potential}
 V_{12}(r)
 =-\frac{G_*m_1m_2}{r}
       \left(1+\alpha_\varphi e^{-m_\varphi r}\right),\qquad
 \alpha_\varphi=\frac{\gamma^2M_{\mathrm P}^2}{2}.
\end{equation}
Consequently,
\begin{equation}\label{eq:shared_scalar_cross_observable_relation}
 \alpha_\varphi
 =32\pi M_{\mathrm P}^2
       \frac{\Gamma(\varphi\to\gamma\gamma)}{m_\varphi^3},
 \qquad 0\leq\alpha_\varphi<\frac13.
\end{equation}
The upper limit is approached as \(\lvert c\rvert M_{\mathrm P}\to\infty\).
The relation concerns the direct tree-level photon amplitude and the stated
elementary-body charges, rather than an inclusive width with arbitrary
loop contributions or a generic composite-material force.
\end{theorem}

\begin{proof}
The linear source in the scalar equation is
\(J=\gamma\sum_a\mathcal O_a\).
Eliminating the scalar at tree level gives
\(\frac12\langle J,(m_\varphi^2-\Box)^{-1}J\rangle_L\).
The coefficient of its isolated pole is \(\gamma^2\) for every ordered
operator pair. Expanding at momenta below \(m_\varphi\) gives
\(\Delta C_{ab}=\gamma^2/m_\varphi^2\).
Substituting \(\gamma^2=c^2/Z_*\) and
\(m_\varphi^2=m_J^2/Z_*\) proves the last equality in
\eqref{eq:shared_scalar_residue}. Thus the wave-function factor cancels
from this leading local coefficient; it does not cancel from the
separate mass or on-shell width.

The vertex from \(\gamma\varphi\mathcal F_a^2/4\), up to an overall phase,
is
\begin{equation}\label{eq:shared_scalar_decay_tensor}
 \mathcal M^{AB}_{\mu\nu}
 =\gamma\delta^{AB}
   \left[(k_1\cdot k_2)g_{\mu\nu}-k_{1\nu}k_{2\mu}\right].
\end{equation}
It is transverse in both external momenta. In the scalar rest frame,
two transverse parallel polarization pairs have squared amplitude
\(\gamma^2m_\varphi^4/4\) each; orthogonal pairs give zero.
The color sum gives
\(\delta^{AB}\delta^{AB}=d_a\). Therefore
\begin{equation}\label{eq:shared_scalar_decay_polarization_sum}
 \sum_{\mathrm{pol},A,B}|\mathcal M|^2
 =\frac12d_a\gamma^2m_\varphi^4.
\end{equation}
The integrated massless two-body phase space is \(1/(8\pi)\).
Multiplying by the initial normalization \(1/(2m_\varphi)\) and the
identical-boson factor \(1/2!\) yields
\eqref{eq:shared_scalar_gauge_width}.

For a point particle of Jordan mass \(m_i\), the conformal transformation
of its line element gives
\begin{equation}\label{eq:shared_scalar_matter_charge}
 -m_i\int\dd s_J
 =-m_i\int A(\varphi)\,\dd s_E,\qquad
 A=F^{-1/2},\qquad
 \left.\frac{\dd\log A}{\dd\varphi}\right|_0=\frac{\gamma}{2}.
\end{equation}
Thus its linear scalar charge is \(q_i=\gamma m_i/2\).
Exchange of a canonical scalar between two such sources produces
\(-q_1q_2e^{-m_\varphi r}/(4\pi r)\), because the three-dimensional Fourier
transform of \((|\mathbf k|^2+m_\varphi^2)^{-1}\) is
\(e^{-m_\varphi r}/(4\pi r)\). Dividing by the tensor Newton potential
\(-m_1m_2/(8\pi M_{\mathrm P}^2r)\) gives
\(\alpha_\varphi=\gamma^2M_{\mathrm P}^2/2\).
For the photon \(d_a=1\); eliminating \(\gamma^2\) proves
\eqref{eq:shared_scalar_cross_observable_relation}. Finally, writing
\(q=|c|M_{\mathrm P}\) gives
\(\alpha_\varphi=q^2/(2+3q^2)\), which lies in the stated range.
\end{proof}

\subsubsection{The hierarchy constraint for the tree-level Cartan coefficients}

There is a further restriction when the vacuum-matched illustration retains
the magnitudes of the displayed Cartan coefficients. They give
\begin{equation}\label{eq:shared_scalar_cartan_scales}
 V_C=\frac{3M_{\mathrm P}^2}{\ell^2},\qquad
 \frac{|\bar\alpha_3|}{M_{\mathrm P}^2}=\frac{\ell^2}{8}.
\end{equation}
Here \(\bar\alpha_3\) is the Lorentzian coefficient of the Riemann-squared
term; its sign must be fixed by the continuation. The relation for \(V_C\)
specifies the positive cosmological-energy branch used in
\eqref{eq:shared_scalar_matched_potential}.
To identify a scale rather than merely a dimensional estimate, freeze the
scalar at the flat background and use the four-dimensional identity
\(R_{\mu\nu\rho\sigma}^2=4R_{\mu\nu}^2-R^2+\mathcal G\).
The constant-coefficient Gauss--Bonnet integral does not affect the local
quadratic metric equation. For a transverse, traceless perturbation \(h\),
\(R_{\mu\nu}^{(1)}=-\Box h_{\mu\nu}/2\) and \(R^{(1)}=0\).
Its quadratic Lagrangian, after integration by parts, is therefore
\begin{equation}\label{eq:shared_scalar_tt_quadratic}
 \mathcal L_{\mathrm{TT}}^{(2)}
 =\frac{M_{\mathrm P}^2}{8}h^{\mu\nu}\Box h_{\mu\nu}
   +\bar\alpha_3(\Box h_{\mu\nu})^2.
\end{equation}
Variation gives
\(\Box[1+(8\bar\alpha_3/M_{\mathrm P}^2)\Box]h_{\mu\nu}=0\).
The magnitude of the higher-derivative expansion parameter is consequently
\(p^2\ell^2\). The formal extra root has magnitude
\(|m_2^2|=\ell^{-2}\); its residue and stability are not those of an
automatically acceptable new particle. Here the higher-derivative term is
used only perturbatively at \(p^2\ell^2\ll1\), and no ultraviolet
completion is inferred by extrapolating the truncated propagator.
Proposition~\ref{prop:gbc-response-obstruction} computes the corresponding
Euclidean source-response error and exhibits a strictly negative
reflection form for the positive four-derivative quadratic kernel.

The same coefficients tie the scalar mass to its force strength:
\begin{equation}\label{eq:shared_scalar_hierarchy_bound}
 \begin{gathered}
 m_\varphi^2\ell^2
 =\frac{m_\sigma^2\ell^2+3q^2}{1+\frac32q^2}
   \geq6\alpha_\varphi, m_\varphi\ell\leq\varepsilon
 \quad\Longrightarrow\quad
 \alpha_\varphi\leq\frac{\varepsilon^2}{6}, \\
 \frac{\Gamma_{\gamma\gamma}M_{\mathrm P}^2}{m_\varphi^3}
 =\frac{\alpha_\varphi}{32\pi}
   \leq\frac{\varepsilon^2}{192\pi}.
\end{gathered}
\end{equation}
Thus a parametrically light scalar in this minimally vacuum-matched branch
also has a parametrically small elementary fifth-force strength. The formal
large-\(q\) limit of the two-derivative formulas is not simultaneously a
controlled on-shell limit with these unaltered Cartan coefficients.
Changing this conclusion requires additional matching that changes the
potential's quadratic term or the higher-curvature coefficients.

\subsubsection{Observable channels and limitations of the relations}

The common coefficient fixes the direct tree-level ratio
\begin{equation}\label{eq:shared_scalar_massless_ratio}
 \frac{\Gamma(\varphi\to gg)}
      {\Gamma(\varphi\to\gamma\gamma)}=8
\end{equation}
when \(c\ne0\) and \(m_\varphi\) is sufficiently above the confinement
scale for the gluon partial width to be interpreted perturbatively.
At \(c=0\), both direct widths vanish and their ratio is undefined.
This is a ratio
of partial widths, not a branching-fraction prediction: Higgs, fermion,
massive-vector, or other channels may also contribute to the total width.
Non-Abelian gauge bosons in an unbroken perturbative description give the
multiplicity ratios \(8:3:1\) for \(SU(3),SU(2),U(1)\).
Physical electroweak final states require symmetry breaking and thresholds.

At quadratic order in the neutral electroweak gauge fields, write
\(B_{\mu\nu}=c_WF^\gamma_{\mu\nu}-s_WF^Z_{\mu\nu}\) and
\(W^3_{\mu\nu}=s_WF^\gamma_{\mu\nu}+c_WF^Z_{\mu\nu}\).
Then
\begin{equation}\label{eq:shared_scalar_electroweak_rotation}
 B_{\mu\nu}B^{\mu\nu}+W^3_{\mu\nu}W^{3\mu\nu}
 =F^\gamma_{\mu\nu}F_\gamma^{\mu\nu}
  +F^Z_{\mu\nu}F_Z^{\mu\nu}.
\end{equation}
The cross coefficient cancels since \(-2c_Ws_W+2s_Wc_W=0\).
Hence there is no direct tree-level \(\varphi Z\gamma\) kinetic vertex
on this common-weight branch. Unequal running coefficients, threshold
corrections, and loop amplitudes can generate that channel.
For massive vector bosons the matter-sector conformal coupling also
contributes to the amplitude, so a field-strength phase-space factor alone
would not give the complete \(WW\) or \(ZZ\) width.

Ordinary laboratory bodies are composite and do not generally satisfy
the scalar-independent Jordan-mass assumption. Their measured force
depends on their scalar charges
\begin{equation}\label{eq:shared_scalar_composite_charges}
 \beta_i
 =M_{\mathrm P}\left[
       \frac{\gamma}{2}
       +\left.\frac{\partial\log m_{i,J}}{\partial\varphi}\right|_0
              \right],\qquad
 \alpha_{12}=2\beta_1\beta_2.
\end{equation}
For example, keeping a fixed Jordan renormalization scale \(\mu\) and
fixed thresholds in one-loop asymptotically free gauge theory,
\begin{equation}\label{eq:shared_scalar_qcd_sensitivity}
 \begin{gathered}
 \Lambda_{\mathrm{QCD}}(\varphi)
 =\mu\exp\!\left[-\frac{8\pi^2}{b_0g_s^2(\varphi)}\right], \quad g_s^{-2}(\varphi)=g_s^{-2}(0)
                   \bigl[1-\gamma\varphi+O(\varphi^2)\bigr], \\
 \left.\partial_\varphi\log\Lambda_{\mathrm{QCD}}\right|_0
 =\frac{8\pi^2\gamma}{b_0g_s^2(0)},\qquad b_0>0.
\end{gathered}
\end{equation}
Thus even a Jordan-frame Lagrangian with scalar-independent elementary
masses can produce scalar-dependent hadron masses through the gauge
coupling. Hadronic matrix elements, quark-mass dependence, thresholds,
and binding energies are needed before applying a material-body force
bound. The elementary bound \(\alpha_\varphi<1/3\) is not a bound on
arbitrary composite \(\alpha_{12}\).

For elementary charges, differentiating
\eqref{eq:shared_scalar_yukawa_potential} gives the attractive force ratio
\begin{equation}\label{eq:shared_scalar_force_curve}
 \frac{|F_{12}(r)|}{G_*m_1m_2/r^2}
 =1+\alpha_\varphi(1+x)e^{-x},\qquad x=m_\varphi r.
\end{equation}
The denominator uses the tensor coefficient \(G_*\).
A Cavendish determination at distances much smaller than
\(m_\varphi^{-1}\) would instead infer \(G_*(1+\alpha_\varphi)\)
for these charges; normalization to that measured constant changes the
plotted ratio accordingly.
For the explicit illustration, choose \(m_\sigma\ell=0.01\) and
\(|q|\leq0.05\). Equation~\eqref{eq:shared_scalar_hierarchy_bound} gives
\(m_\varphi\ell<0.088\), so the on-shell higher-derivative expansion
parameter is below \(0.0076\). The force curves use \(r/\ell\geq10\),
where the spatial derivative parameter is at most \(0.01\).
These small ratios control the displayed tree-level derivative expansion;
they do not bound uncomputed loop or matching corrections.
They also do not by themselves show that the scalar signal exceeds all
omitted contributions. An experimental sensitivity estimate requires
bounding those contributions for the actual sources and apparatus.
Figure~\ref{fig:shared_scalar_predictions} displays the resulting theoretical
curves. It contains no fitted
observations, experimental confidence regions, or measured residuals.
Each force curve is evaluated at 801 values of $r/\ell$, and the width curve
at 1001 values of $q$. At
$q=10^{-4},0.005,0.02,0.05$, the scalar coupling, mass, and photon-width
coefficient were recomputed with 80-decimal-digit arithmetic. For the three
force-curve values of $q$, both the potential and force ratios were also
recomputed at $r/\ell=10,10^{3/2},10^2,10^{5/2},10^3$. The largest
absolute discrepancy from binary64 is $1.08\times10^{-16}$ for the ratios
and $7.24\times10^{-18}$ for the parameter relations. The hierarchy and
photon-width identity residuals are at most $2.58\times10^{-18}$ and
$1.09\times10^{-19}$, respectively. These residuals quantify numerical
evaluation of the analytic formulas, not omitted physical corrections.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\linewidth]{shared_scalar_predictions.pdf}
\caption{Conditional tree-level scalar relations on the vacuum-matched
Cartan branch with \(m_\sigma\ell=0.01\).
Left: elementary-body force excess for \(q=|c|M_{\mathrm P}=0.005,0.02,0.05\)
at \(r/\ell\geq10\), compared with the tensor Newtonian limit.
Right: the photon partial-width coefficient
\(\Gamma_{\gamma\gamma}M_{\mathrm P}^2/m_\varphi^3\), with the decoupled
value indicated, for \(q\leq0.05\). These are analytic parameter
illustrations of the specified effective branch, not experimental data.}
\label{fig:shared_scalar_predictions}
\end{figure}

The accuracy of these relations is set by several distinct expansions:
external momenta and background curvature relative to the scale of omitted
operators, loop corrections in the specified renormalization scheme,
and possible mixing with other scalar modes. In the local exchange
coefficient, the derivative expansion additionally requires
\(E^2\ll m_\varphi^2\); the on-shell decay calculation instead requires
\(m_\varphi^2\ll M_{\mathrm{hd}}^2\) and an isolated narrow pole.
Radiative scalar-mass corrections must be included in the matched
\(m_J^2\); smallness of that mass is not protected by the displayed
quadratic potential alone. Without numerical bounds on these corrections,
the formulas do not supply numerical theoretical error bars.
They are falsifiable relations for this specified branch once the
parameters, observables, and corrections are fixed independently.
Other scalar--tensor or dilaton models can share the same relations,
so their confirmation alone would not uniquely identify the master
construction.

\subsubsection{Tabletop cross-sector prediction program}
\label{subsec:tabletop_scalar_predictions}

The preceding scalar relations need not be tested first through a new
high-energy resonance.  In the same matched branch, a sufficiently light
canonical scalar also changes the quantities that determine clock and
optical-cavity frequencies and produces a composition-dependent Yukawa
correction to gravity.  These are laboratory precision observables.  Existing
tests of short-range forces, equivalence-principle violation, time variation
of constants, and clock-based searches for ultralight scalar backgrounds
provide the relevant experimental language
\cite{AdelbergerEtAl2003,DamourDonoghue2010,DereviankoPospelov2014,
SafronovaEtAl2018,Uzan2003}.  The point made here is narrower than a
complete data analysis: if the scalar in
Section~\ref{subsec:shared_scalar_observables} is the common equilibrium mode,
then the clock/cavity and fifth-force signals are not independent anomalies.
They must be fitted by the same scalar-charge vector.

Let \(X_A\) denote dimensionless low-energy quantities controlling a set of
precision frequencies, for instance ratios built from \(\alpha\), mass ratios,
and hadronic scales.  Define the linear scalar sensitivities
\begin{equation}\label{eq:tabletop_fundamental_sensitivities}
 d_A
 :=M_{\mathrm P}
   \left.\frac{\partial\log X_A}{\partial\varphi}\right|_{\varphi=0}.
\end{equation}
For a clock transition, resonator, or interferometric frequency standard
\(i\), let
\begin{equation}\label{eq:tabletop_clock_sensitivity}
 K_i^A
 :=\left.\frac{\partial\log\nu_i}{\partial\log X_A}\right|_0,
 \qquad
 D_i:=\sum_AK_i^Ad_A .
\end{equation}
The coefficients \(K_i^A\) are properties of the chosen atomic, molecular, or
optical system.  They are not fitted by the master action.  To first order,
the fractional frequency residual is therefore
\begin{equation}\label{eq:tabletop_clock_residual}
 y_i(t)
 :=\delta\log\nu_i(t)
 =D_i\frac{\varphi(t)}{M_{\mathrm P}}+n_i(t)+O(\varphi^2),
\end{equation}
where \(n_i\) denotes instrumental, environmental, and readout noise after
ordinary deterministic corrections.  The same scalar charge vector also
determines the mass response of a material body \(A\):
\begin{equation}\label{eq:tabletop_material_charge}
 \beta_A
 :=M_{\mathrm P}
   \left.\frac{\partial\log m_A(\varphi)}{\partial\varphi}\right|_0 .
\end{equation}
Equation~\eqref{eq:shared_scalar_composite_charges} is a special case of
\eqref{eq:tabletop_material_charge}; hadronic matrix elements, binding
energies, and thresholds decide how the fundamental \(d_A\)'s enter
\(\beta_A\).

\begin{theorem}[Single-scalar tabletop signatures]
\label{thm:tabletop_scalar_signatures}
Assume that one light scalar \(\varphi\) is the only unresolved common mode in
the frequency and force channels, that the linear approximations
\eqref{eq:tabletop_clock_residual} and
\eqref{eq:tabletop_material_charge} are valid, and that the instruments sample
the same scalar time series after synchronization and response calibration.
This last assumption requires spatial coherence or a specified common-mode
reduction; one scalar field species alone does not imply it at separated sites.
Assume the local noises are mutually uncorrelated and uncorrelated with the
scalar. Define the signal spectrum by subtracting their auto-spectra:
\begin{equation}\label{eq:tabletop-noise-subtracted-spectrum}
 S_{ij}^{\mathrm{res}}(f)
 :=S_{ij}^{\mathrm{obs}}(f)-\delta_{ij}S_{n_i}(f).
\end{equation}
Then this signal matrix has rank at most one:
\begin{equation}\label{eq:tabletop_rank_one_spectrum}
 S_{ij}^{\mathrm{res}}(f)
 =D_iD_j\frac{S_\varphi(f)}{M_{\mathrm P}^2},
 \qquad
 S_{ij}^{\mathrm{res}}S_{k\ell}^{\mathrm{res}}
 -S_{i\ell}^{\mathrm{res}}S_{kj}^{\mathrm{res}}=0 .
\end{equation}
Moreover, for two test bodies \(A,B\) falling toward a source \(S\), the
signed Eotvos ratio in the weak-scalar regime is
\begin{equation}\label{eq:tabletop_eotvos_prediction}
 \begin{aligned}
 \eta_{AB;S}^{\mathrm{sgn}}(r)
 &=2\beta_S(\beta_A-\beta_B)
  (1+m_\varphi r)e^{-m_\varphi r}
  +O(\beta^4),\\
 \beta&:=\max\{|\beta_A|,|\beta_B|,|\beta_S|\}.
 \end{aligned}
\end{equation}
Consequently, changing the material pair must change the sign and relative
size of the signal according to
\begin{equation}\label{eq:tabletop_sign_rule}
 \operatorname{sgn}\eta_{AB;S}^{\mathrm{sgn}}
 =\operatorname{sgn}\{\beta_S(\beta_A-\beta_B)\},
\end{equation}
at the displayed leading order.  For the exact observable, the sign follows
only when the absolute total remainder is smaller than the magnitude of
that leading term.  A nonzero but nearly cancelling charge difference
does not by itself ensure this inequality.  The same vector of scalar sensitivities must
fit \(D_i\) in clocks or cavities and \(\beta_A\) in force experiments.
\end{theorem}

\begin{proof}
Equation~\eqref{eq:tabletop_clock_residual} is a linear observation equation
with a single common stochastic or coherent scalar component.  If the residual
local noise auto-spectra have been removed as specified, then
\begin{equation}\label{eq:tabletop_cross_spectrum_derivation}
 \begin{aligned}
 S_{ij}^{\mathrm{res}}(f)
 &=\frac{D_iD_j}{M_{\mathrm P}^2}S_\varphi(f).
 \end{aligned}
\end{equation}
This matrix is the scalar number \(S_\varphi(f)/M_{\mathrm P}^2\) multiplied
by the outer product \(DD^\top\).  Every \(2\times2\) minor therefore
vanishes, which proves \eqref{eq:tabletop_rank_one_spectrum}.  The statement
also shows how the prediction can fail: two independent light modes, an
unmodelled environmental common mode, or nonlinear response generally raises
the rank.

Uncorrelated instrumental noises do not make the full observed matrix rank
one: they add a generally nonzero diagonal matrix. If their auto-spectra are
not known, the displayed tetrad can instead be tested with four distinct
channels, so that all four entries are off diagonal. Finite-sample uncertainty
and correlations introduced by a shared frequency reference must be retained.
Frequency-dependent complex transfer functions replace \(D_iD_j\) by
\(h_i(f)h_j(f)^*\) before deconvolution. The corresponding common-signal
matrix still has rank at most one, but the real-coefficient formula requires
the response convention stated above.

For the force channel, the linearized coupling of \(\varphi\) to body \(A\) is
\(\beta_A m_A\varphi/M_{\mathrm P}\).  Canonical scalar exchange between
\(A\) and \(S\) gives
\begin{equation}\label{eq:tabletop_material_potential}
 V_{AS}(r)
 =-\frac{G_*m_Am_S}{r}
  \left[1+2\beta_A\beta_S e^{-m_\varphi r}\right],
\end{equation}
where \(G_*=(8\pi M_{\mathrm P}^2)^{-1}\) is the tensor Newton coefficient.
Differentiating in \(r\) gives
\begin{equation}\label{eq:tabletop_material_acceleration}
 a_A(r)
 =\frac{G_*m_S}{r^2}
  \left[1+2\beta_A\beta_S
       (1+m_\varphi r)e^{-m_\varphi r}\right]
  +O(\beta^4).
\end{equation}
The signed Eotvos ratio is
\(\eta_{AB;S}^{\mathrm{sgn}}=2(a_A-a_B)/(a_A+a_B)\).  Substituting
\eqref{eq:tabletop_material_acceleration} gives, for the displayed
tree potential with \(Y=(1+m_\varphi r)e^{-m_\varphi r}\),
\[
 \eta_{AB;S}^{\mathrm{tree}}
 =\frac{2\beta_S(\beta_A-\beta_B)Y}
        {1+\beta_S(\beta_A+\beta_B)Y}.
\]
The denominator is positive for sufficiently small \(\beta\).
Its expansion introduces an error of order \(\beta^4\), proving the
stated leading formula with fixed charge ratios.  The same order is
retained for the acceleration remainders displayed above, provided they
are uniform in this limit.  Unincluded screening, nonlinear matching,
post-Newtonian and instrumental corrections need their own bounds.
For the total remainder \(R_\eta\), the sufficient sign condition is
\(|R_\eta|<|2\beta_S(\beta_A-\beta_B)Y|\).
Since both
\eqref{eq:tabletop_clock_sensitivity} and
\eqref{eq:tabletop_material_charge} are derivatives with respect to the same
canonical scalar, clock/cavity data and material-force data must be
compatible with one common set of fundamental \(d_A\)'s after the ordinary
atomic, nuclear, and materials matching calculations have been supplied.
\end{proof}

The theorem gives a practical falsification route.  A single unmodelled
disturbance can mimic one anomalous clock pair or one force curve, but it is
harder to mimic the simultaneous conditions
\begin{equation}\label{eq:tabletop_joint_fit_condition}
 \operatorname{rank}S^{\mathrm{res}}(f)\leq1,\qquad
 \eta_{AB;S}^{\mathrm{sgn}}(r)
 \propto\beta_S(\beta_A-\beta_B)(1+m_\varphi r)e^{-m_\varphi r},
\end{equation}
with the same \(d_A\)'s across dissimilar clock species, resonator materials,
source masses, and test bodies.  Conversely, a signal that is scalar-like in a
clock channel but requires incompatible material charges in a torsion-balance,
atom-interferometric, microcantilever, or optomechanical force channel would
rule out this one-scalar matched branch even if each experiment separately
could be fitted by a generic scalar model.

This prediction program is conditional and deliberately low energy.  It does
not assert a new numerical value for \(m_\varphi\), \(\ell_\varphi\), or the
fundamental charges before the vacuum selection and matching problem has fixed
them.  It also does not claim that scalar-tensor or dilaton phenomenology is
unique to the present master action.  The distinctive requirement is the
cross-sector lock: the same equilibrium mode that perturbs curvature and gauge
weights must control, after materials matching, both the rank-one
metrological correlation and the signed composition dependence of a Yukawa
force.  This makes the branch experimentally vulnerable with existing or
near-tabletop precision platforms rather than only with large accelerators.

\section{Quantum completion, mass-gap boundary, entanglement, and Bell correlations}\label{sec:ten-quantum}

\subsection{Quantum completion, entanglement, and Bell correlations}
\label{sec:quantum-completion}

The Gibbs measures, Ornstein--Uhlenbeck processes, controlled diffusions,
filtrations, and response covariances constructed above all belong to ordinary
Kolmogorov probability theory.  Their joint laws may be nonfactorizing and
their correlations may be strong, but those facts alone do not define a
noncommutative observable algebra or a quantum state.  The distinction is
essential: a classical common cause can correlate two sectors, whereas
quantum entanglement is nonseparability of a state relative to specified
commuting observable algebras.  We first prove the Bell-local obstruction for
every classical realization of the present stochastic framework.

\subsection{The classical boundary of the stochastic equilibrium}

Let Alice choose a setting \(x\in\{0,1\}\), let Bob choose
\(y\in\{0,1\}\), and let their respective outcomes lie in \([-1,1]\).
The hidden variable \(\lambda\) may contain the complete master-field path,
the common initial condition, all shared classical noise, all local random
seeds, and any memory used by a feedback controller.  Measurement independence
means that the sampling law of this complete variable is not changed by the
later setting choices:
\begin{equation}\label{eq:bell_measurement_independence}
 \rho(\dd\lambda\mid x,y)=\rho(\dd\lambda).
\end{equation}
Bell locality means that, conditional on the complete classical state, the
two response kernels factorize:
\begin{equation}\label{eq:bell_local_factorization}
 P(\dd a,\dd b\mid x,y,\lambda) \qquad={}
 P_A(\dd a\mid x,\lambda)
 P_B(\dd b\mid y,\lambda).
\end{equation}
At fixed \(\lambda\), this condition is the conjunction of parameter
independence and outcome independence.  Together with measurement independence
and the law of total probability it implies operational no-signalling;
without measurement independence, factorization alone need not do so.

\begin{theorem}[Classical CHSH bound for the master equilibrium]
\label{thm:classical_chsh}
Assume \eqref{eq:bell_measurement_independence} and
\eqref{eq:bell_local_factorization}.  Define
\begin{equation}\label{eq:classical_bell_correlators}
 E_{xy}
 :=\int_{[-1,1]^2}ab\,
 P(\dd a,\dd b\mid x,y),
 \qquad x,y\in\{0,1\}.
\end{equation}
Then the CHSH combination satisfies
\begin{equation}\label{eq:classical_chsh_bound}
 \left|E_{00}+E_{01}+E_{10}-E_{11}\right|\leq2.
\end{equation}
\end{theorem}

\begin{proof}
For each setting and each hidden state, introduce the conditional response
means
\begin{equation}\label{eq:bell_conditional_means}
 \alpha_x(\lambda)
 :=\int_{[-1,1]}a\,P_A(\dd a\mid x,\lambda),
 \qquad
 \beta_y(\lambda)
 :=\int_{[-1,1]}b\,P_B(\dd b\mid y,\lambda).
\end{equation}
Because both outcome spaces are contained in \([-1,1]\),
\begin{equation}\label{eq:bell_conditional_mean_bounds}
 |\alpha_x(\lambda)|\leq1,
 \qquad
 |\beta_y(\lambda)|\leq1.
\end{equation}
Equations~\eqref{eq:bell_measurement_independence} and
\eqref{eq:bell_local_factorization} first give the observed hidden-state
marginal
\begin{equation}\label{eq:bell_total_probability}
 P(\dd a,\dd b\mid x,y)
 =\int
 P_A(\dd a\mid x,\lambda)
 P_B(\dd b\mid y,\lambda)\,
 \rho(\dd\lambda).
\end{equation}
Fubini's theorem then gives
\begin{equation}\label{eq:bell_correlator_factorization}
 E_{xy}
 =\int \alpha_x(\lambda)\beta_y(\lambda)\,
       \rho(\dd\lambda).
\end{equation}
For a fixed \(\lambda\), abbreviate
\(\alpha_x=\alpha_x(\lambda)\) and
\(\beta_y=\beta_y(\lambda)\).  The pointwise CHSH integrand obeys
\begin{align}
 &\left|
 \alpha_0\beta_0+\alpha_0\beta_1
 +\alpha_1\beta_0-\alpha_1\beta_1
 \right|\notag\\
 &\quad=
 \left|
 \alpha_0(\beta_0+\beta_1)
 +\alpha_1(\beta_0-\beta_1)
 \right|\notag\\
 &\quad\leq
 |\beta_0+\beta_1|+|\beta_0-\beta_1|\notag\\
 &\quad=
 2\max\{|\beta_0|,|\beta_1|\}
 \leq2.
 \label{eq:bell_pointwise_chsh}
\end{align}
The equality in the penultimate line follows by considering whether
\(\beta_0\beta_1\) is nonnegative or nonpositive.  Integrating
\eqref{eq:bell_pointwise_chsh} against the probability measure \(\rho\) and
using \eqref{eq:bell_correlator_factorization} proves
\eqref{eq:classical_chsh_bound}.
\end{proof}

Theorem~\ref{thm:classical_chsh} allows arbitrary nonlinear Gibbs
interactions, arbitrary memory, an arbitrarily high-dimensional hidden state,
correlated classical noise, and arbitrary local HJB feedback.  Therefore the
nonzero cross covariance in Section~\ref{sec:gaussian_realization} is a
classical nonfactorization result; it cannot by itself violate
\eqref{eq:classical_chsh_bound}.  Allowing \(\rho\) to depend on \((x,y)\),
or allowing Alice's response kernel to depend on \(y\) or Bob's to depend on
\(x\), abandons a hypothesis of the theorem rather than deriving a quantum
violation from the classical equilibrium.  For four \(\{+1,-1\}\)-valued
observables in the consistently connected \(2\times2\times2\) marginal
scenario, where one-party marginals do not depend on the remote setting,
Fine's theorem equates a joint law for \(A_0,A_1,B_0,B_1\) with satisfaction
of all eight sign variants of the CHSH inequalities, equivalently the
corresponding CH inequalities \cite{Bell1964,ClauserEtAl1969,Fine1982}.  The
bounded-outcome estimate in Theorem~\ref{thm:classical_chsh} is more general,
but Fine's equivalence is not being asserted outside its dichotomic marginal
setting.

The logical distinctions used below can be summarized as
\begin{equation}\label{eq:three_correlation_notions}
 \begin{aligned}
 \text{classical nonfactorization}
 &\neq \text{quantum entanglement},\\
 \text{quantum entanglement}
 &\neq \text{superluminal signalling}.
 \end{aligned}
\end{equation}

\subsection{Local observable algebras and the definition of entanglement}

A quantum completion must replace the commutative algebra of classical random
variables by a unital \(C^*\)-algebra \(\mathfrak A_{\mathrm M}\) of master
observables.  A quantum state is a linear functional
\begin{equation}\label{eq:master_quantum_state}
 \omega:\mathfrak A_{\mathrm M}\longrightarrow\C,
 \qquad
 \omega(C^*C)\geq0,
 \qquad
 \omega(\mathbf1)=1.
\end{equation}
Let \(\mathcal O_A\) and \(\mathcal O_B\) be spacelike separated regions and
let
\begin{equation}\label{eq:two_local_algebras}
 \mathfrak A_A:=\mathfrak A(\mathcal O_A),
 \qquad
 \mathfrak A_B:=\mathfrak A(\mathcal O_B)
 \subset\mathfrak A_{\mathrm M}.
\end{equation}
Microcausality requires
\begin{equation}\label{eq:microcausal_algebras}
 [A,B]=0
 \quad\text{for every }A\in\mathfrak A_A,
 \ B\in\mathfrak A_B.
\end{equation}
This commutativity across spacelike regions does not require either local
algebra to be commutative internally.

Equation~\eqref{eq:microcausal_algebras} concerns the physical observable
net, whose elements are even.  A larger charged or fermionic field net may
instead obey graded locality: for homogeneous fields of parities
\(|F_A|,|F_B|\in\{0,1\}\),
\begin{equation}\label{eq:graded_field_locality}
 F_AF_B
 =(-1)^{|F_A||F_B|}F_BF_A
 \quad\text{at spacelike separation}.
\end{equation}
A complete reconstruction must connect the field and observable nets and
establish the spin--statistics and CPT properties under their stated
hypotheses; bosonic commutativity alone does not construct the chiral fermion
sector \cite{Haag1996}.

A product state on the algebra generated by
\(\mathfrak A_A\cup\mathfrak A_B\) is a state satisfying
\begin{equation}\label{eq:algebraic_product_state}
 \omega_{\mathrm{prod}}(AB)
 =\omega_A(A)\omega_B(B),
 \qquad
 A\in\mathfrak A_A,
 \quad B\in\mathfrak A_B.
\end{equation}
The state \(\omega\) is \emph{separable} relative to this pair of algebras
when its restriction belongs to the weak-* closed convex hull of the product
states that exist on the generated algebra.  It is \emph{entangled} when it
does not.  In finite dimensions this reduces to the familiar condition
\begin{equation}\label{eq:finite_dimensional_separability}
 \rho_{AB}=\sum_k p_k\,
 \rho_k^A\otimes\rho_k^B,
 \qquad p_k\geq0,
 \qquad \sum_kp_k=1.
\end{equation}
The algebraic definition is primary in continuum quantum field theory:
local von Neumann algebras are generally of type III, and a canonical
factorization
\(\mathcal H=\mathcal H_A\otimes\mathcal H_B\) need not exist
\cite{Haag1996,CliftonHalvorson2001}.  A tensor-product interpretation for
suitably separated regions requires an additional split-property hypothesis,
not merely spacelike commutativity \cite{DoplicherLongo1984}.

\subsection{The quantum CHSH bound and an explicit recovery test}

Let \(A_0,A_1\in\mathfrak A_A\) and
\(B_0,B_1\in\mathfrak A_B\) be self-adjoint dichotomic observables,
\begin{equation}\label{eq:chsh_dichotomic_observables}
 A_i^*=A_i,
 \quad B_j^*=B_j,
 \quad A_i^2=B_j^2=\mathbf1.
\end{equation}
Define the CHSH operator
\begin{equation}\label{eq:quantum_chsh_operator}
 \mathcal B_{\mathrm{CHSH}}
 :=A_0(B_0+B_1)+A_1(B_0-B_1).
\end{equation}

\begin{theorem}[Separable and quantum CHSH bounds]
\label{thm:quantum_chsh}
Under \eqref{eq:microcausal_algebras} and
\eqref{eq:chsh_dichotomic_observables}, the following statements hold.
\begin{enumerate}[label=(\roman*)]
\item Every separable state satisfies
\begin{equation}\label{eq:separable_chsh_bound}
 |\omega(\mathcal B_{\mathrm{CHSH}})|\leq2.
\end{equation}
\item Every quantum state satisfies the Tsirelson bound
\begin{equation}\label{eq:tsirelson_bound}
 |\omega(\mathcal B_{\mathrm{CHSH}})|\leq2\sqrt2.
\end{equation}
\item Consequently,
\(|\omega(\mathcal B_{\mathrm{CHSH}})|>2\) certifies entanglement relative
to \((\mathfrak A_A,\mathfrak A_B)\).
\end{enumerate}
\end{theorem}

\begin{proof}
For a product state, set
\begin{equation}\label{eq:product_state_chsh_means}
 a_i:=\omega_A(A_i),
 \qquad
 b_j:=\omega_B(B_j).
\end{equation}
Positivity and normalization imply
\(|a_i|,|b_j|\leq1\).  Product factorization then gives
\begin{align}
 |\omega_{\mathrm{prod}}(\mathcal B_{\mathrm{CHSH}})|
 &=|a_0(b_0+b_1)+a_1(b_0-b_1)|\notag\\
 &\leq |b_0+b_1|+|b_0-b_1|\notag\\
 &\leq2.
 \label{eq:product_state_chsh_bound}
\end{align}
Convex combinations preserve this inequality, and weak-* convergence
preserves the value of the fixed observable
\(\mathcal B_{\mathrm{CHSH}}\).  This proves
\eqref{eq:separable_chsh_bound} for every separable state.

For the quantum bound, cross-region commutativity permits Alice and Bob
operators to be reordered.  Expanding the square and using
\(A_i^2=B_j^2=\mathbf1\) yields
\begin{align}
 \mathcal B_{\mathrm{CHSH}}^2
 &=4\mathbf1-[A_0,A_1][B_0,B_1].
 \label{eq:chsh_operator_square}
\end{align}
For completeness, the two mixed products used in this calculation are
\begin{equation}\label{eq:chsh_mixed_products}
 (B_0+B_1)(B_0-B_1)=-[B_0,B_1], \qquad (B_0-B_1)(B_0+B_1)=[B_0,B_1].
\end{equation}
Since self-adjoint unitaries have norm one,
\begin{equation}\label{eq:chsh_commutator_norms}
 \|[A_0,A_1]\|\leq2,
 \qquad
 \|[B_0,B_1]\|\leq2.
\end{equation}
It follows from \eqref{eq:chsh_operator_square} that
\begin{equation}\label{eq:chsh_operator_norm}
 \|\mathcal B_{\mathrm{CHSH}}^2\|
 \leq4+2\cdot2=8,
 \qquad
 \|\mathcal B_{\mathrm{CHSH}}\|\leq2\sqrt2.
\end{equation}
Finally, the state Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:state_chsh_cauchy_schwarz}
 |\omega(\mathcal B_{\mathrm{CHSH}})|^2
 \leq\omega(\mathcal B_{\mathrm{CHSH}}^2)
 \leq\|\mathcal B_{\mathrm{CHSH}}^2\|
 \leq8.
\end{equation}
This proves \eqref{eq:tsirelson_bound}; comparison with
\eqref{eq:separable_chsh_bound} proves the final assertion
\cite{Cirelson1980}.
\end{proof}

A violation of the separable bound is sufficient but not necessary for
entanglement.  In particular, neither same-side noncommutativity by itself nor
entanglement by itself guarantees that a prescribed quartet of observables
violates CHSH; entangled states admitting relevant local hidden-variable
models are known \cite{Werner1989}.

The standard two-qubit singlet supplies a precise recovery target for any
proposed quantum completion.  Let
\begin{equation}\label{eq:singlet_state}
 |\Psi^-\rangle
 :=\frac{|0\rangle\otimes|1\rangle
          -|1\rangle\otimes|0\rangle}{\sqrt2}
\end{equation}
and choose
\begin{equation}\label{eq:singlet_chsh_observables}
 A_0=\sigma_z\otimes I,
 A_1=\sigma_x\otimes I, \qquad B_0=I\otimes\frac{\sigma_z+\sigma_x}{\sqrt2},
 B_1=I\otimes\frac{\sigma_z-\sigma_x}{\sqrt2}.
\end{equation}
The singlet identity
\begin{equation}\label{eq:singlet_correlation_identity}
 \langle\Psi^-|
 (\boldsymbol\sigma\cdot\mathbf a)
 \otimes
 (\boldsymbol\sigma\cdot\mathbf b)
 |\Psi^-\rangle
 =-\mathbf a\cdot\mathbf b
\end{equation}
gives, for the convention in \eqref{eq:quantum_chsh_operator},
\begin{equation}\label{eq:singlet_chsh_correlations}
 E_{00}=E_{01}=E_{10}=-\frac1{\sqrt2},
 \qquad
 E_{11}=\frac1{\sqrt2}.
\end{equation}
Therefore
\begin{equation}\label{eq:singlet_tsirelson_saturation}
 \left|E_{00}+E_{01}+E_{10}-E_{11}\right|
 =2\sqrt2.
\end{equation}
Equations~\eqref{eq:singlet_state}--\eqref{eq:singlet_tsirelson_saturation}
are a standard quantum-mechanical benchmark, not a prediction derived from
the present master Gibbs law.  Local quantum field theory can contain vacuum
states with Bell-nonclassical correlations, but that general result likewise
does not establish the required state for this model
\cite{SummersWerner1985,SummersWerner1987}.

An exact noisy benchmark makes the prediction boundary quantitative.  For
\(0\leq v\leq1\), consider the two-qubit state
\begin{equation}\label{eq:werner_visibility_state}
\rho_v
 :=v|\Psi^-\rangle\langle\Psi^-|
   +(1-v)\frac{I_4}{4}.
\end{equation}
This family also quantifies the gap between entanglement and CHSH detection.
Partial transposition on Bob's factor gives
\begin{equation}\label{eq:werner_partial_transpose_spectrum}
 \operatorname{Spec}(\rho_v^{T_B})
 =\left\{
 \frac{1+v}{4},\frac{1+v}{4},\frac{1+v}{4},
 \frac{1-3v}{4}
 \right\}.
\end{equation}
Every separable state's partial transpose is positive, because transposition
preserves positivity on each product factor and convex combinations preserve
positivity.  Thus \(v>1/3\) implies entanglement.  Conversely, the boundary
state has the explicit separable representation
\begin{equation}\label{eq:werner_boundary_separable_decomposition}
 \rho_{1/3}
 =\int_{S^2}
 \frac{I+\mathbf n\cdot\boldsymbol\sigma}{2}
 \otimes
 \frac{I-\mathbf n\cdot\boldsymbol\sigma}{2}
 \frac{\dd\Omega(\mathbf n)}{4\pi}.
\end{equation}
Indeed,
\(\int_{S^2}n_in_j\,\dd\Omega/(4\pi)=\delta_{ij}/3\), so the right-hand side
equals
\(\frac14[I_4-\frac13\sum_i\sigma_i\otimes\sigma_i]=\rho_{1/3}\).
For \(0\leq v\leq1/3\),
\begin{equation}\label{eq:werner_subcritical_separable_decomposition}
 \rho_v
 =3v\,\rho_{1/3}+(1-3v)\frac{I_4}{4},
\end{equation}
and both terms are separable.  Hence \(\rho_v\) is entangled exactly when
\(v>1/3\).
Because every Pauli matrix is traceless, the maximally mixed term contributes
zero to each product correlation.  Hence
\begin{equation}\label{eq:werner_visibility_correlator}
 \operatorname{Tr}\!\left[
 \rho_v
 (\boldsymbol\sigma\cdot\mathbf a)
 \otimes
 (\boldsymbol\sigma\cdot\mathbf b)
 \right]
 =-v\,\mathbf a\cdot\mathbf b.
\end{equation}
For the settings in \eqref{eq:singlet_chsh_observables},
\begin{equation}\label{eq:werner_visibility_chsh}
 |S(v)|=2\sqrt2\,v,
 \qquad
 |S(v)|>2
 \quad\Longleftrightarrow\quad
 v>\frac1{\sqrt2}.
\end{equation}
These settings maximize the absolute CHSH value among nondegenerate local
projective spin observables
\(A_i=\mathbf a_i\cdot\boldsymbol\sigma\) and
\(B_j=\mathbf b_j\cdot\boldsymbol\sigma\).  Indeed, for arbitrary unit
vectors the absolute CHSH expression is at most
\begin{align}
 v\bigl(&|\mathbf b_0+\mathbf b_1|
       +|\mathbf b_0-\mathbf b_1|\bigr)
 \leq2\sqrt2\,v,
 \label{eq:werner_visibility_optimality}
\end{align}
where the last inequality follows by writing
\(|\mathbf b_0+\mathbf b_1|=2\cos(\vartheta/2)\) and
\(|\mathbf b_0-\mathbf b_1|=2\sin(\vartheta/2)\), followed by
\(\sin u+\cos u\leq\sqrt2\).  Equality occurs for orthogonal Bob settings
and the corresponding bisecting Alice settings.
If degenerate dichotomic observables \(\pm I\) are also admitted, the
unrestricted two-qubit maximum is
\(\max\{2,2\sqrt2\,v\}\).  Such degenerate choices do not create a Bell
violation, so the threshold in \eqref{eq:werner_visibility_chsh} is unchanged.

Combining \eqref{eq:werner_partial_transpose_spectrum} with
\eqref{eq:werner_visibility_chsh} gives the nonempty interval
\begin{equation}\label{eq:entangled_without_chsh_interval}
 \frac13<v\leq\frac1{\sqrt2},
\end{equation}
in which the state is entangled but no CHSH violation is obtained, even after
optimizing its local projective spin settings.  This statement concerns CHSH
detection for this state family; it is not a claim about every possible Bell
scenario or every POVM.

Equation~\eqref{eq:werner_visibility_chsh} is still not, by itself, a new
prediction of the master theory: \(v\) was introduced in
\eqref{eq:werner_visibility_state}.  It becomes a model-specific prediction
only if the reconstructed master dynamics independently determines a
function \(v=v(q_1,\ldots,q_r;L,E)\) from already calibrated microscopic
parameters, scale \(L\), and energy \(E\).  The resulting absolute CHSH value,
threshold crossing, and scale dependence could then be tested without fitting
the Bell outcomes.  A measured discrepancy outside propagated theoretical
and detector uncertainties would falsify that completed branch.  This is the
same non-circular prediction standard used in
Section~\ref{sec:prediction}.

\subsection{No-signalling and the resolution of the apparent paradox}

Let \(\{M_a^x\}_a\subset\mathfrak A_A\) and
\(\{N_b^y\}_b\subset\mathfrak A_B\) be local POVMs.  Thus their effects are
positive and complete:
\begin{equation}\label{eq:local_povm_completeness}
 M_a^x\geq0,
 \quad N_b^y\geq0,
 \quad \sum_aM_a^x=\mathbf1,
 \quad \sum_bN_b^y=\mathbf1.
\end{equation}
Microcausality makes \(M_a^xN_b^y\) positive, so the Born probabilities
\begin{equation}\label{eq:local_born_joint_probability}
 p(a,b\mid x,y):=\omega(M_a^xN_b^y)
\end{equation}
form a normalized joint distribution.

\begin{theorem}[No-signalling for complete local measurements]
\label{thm:quantum_no_signalling}
Under \eqref{eq:microcausal_algebras} and
\eqref{eq:local_povm_completeness}, Alice's marginal is independent of
Bob's setting and Bob's marginal is independent of Alice's setting:
\begin{equation}\label{eq:quantum_no_signalling}
 \sum_b p(a,b\mid x,y)=\omega(M_a^x),
 \qquad
 \sum_a p(a,b\mid x,y)=\omega(N_b^y).
\end{equation}
\end{theorem}

\begin{proof}
Linearity of \(\omega\) and completeness of Bob's POVM give
\begin{align}
 \sum_b p(a,b\mid x,y)
 &=\sum_b\omega(M_a^xN_b^y)\notag\\
 &=\omega\!\left(M_a^x\sum_bN_b^y\right)\notag\\
 &=\omega(M_a^x),
 \label{eq:alice_no_signalling_calculation}
\end{align}
which contains no \(y\).  Interchanging Alice and Bob gives the second
identity in \eqref{eq:quantum_no_signalling}.
\end{proof}

A CHSH value above \(2\) is consequently compatible with operational
no-signalling.  Bell-local factorization, spacelike commutativity, and
no-signalling are three different conditions.  Bell's theorem rules out the
joint use of measurement independence, Bell-local factorization, and a
single classical hidden-variable explanation for the observed violating
correlations.  It neither removes microcausality nor opens a superluminal
communication channel.  This identification of the incompatible premises is
the precise resolution of the apparent Bell paradox; it is not an
elimination of Bell's theorem.

The POVM probabilities in \eqref{eq:local_born_joint_probability} also expose
an additional assumption.  The classical equilibrium construction does not
derive the Born rule, selective state update, or detector dynamics.  A full
measurement model must supply normalized completely positive local
instruments \(\{\mathcal I_{a|x}\}_a\), whose nonselective sum is
trace-preserving in the Schr\"odinger picture, or the equivalent unital
condition in the Heisenberg picture.  Normalization alone is insufficient for
locality.  If \(\mathcal J_{b|y}^*\) are Bob's Heisenberg instrument maps, one
must also require the nonselective remote operation to leave Alice's algebra
unchanged,
\begin{equation}\label{eq:instrument_local_nondisturbance}
 \mathcal J_y^*:=\sum_b\mathcal J_{b|y}^*,
 \qquad
 \mathcal J_y^*(A)=A
 \quad\text{for every }A\in\mathfrak A_A,
\end{equation}
and impose the analogous condition for Alice together with spacelike
compatibility of the two instruments.  Filtration and classical conditioning
cannot substitute for this quantum instrument structure.

\subsection{A conditional Euclidean-to-Lorentzian route}

The master equilibrium could support a quantum interpretation only after a
separate reconstruction theorem.  Let \(N\) denote a regulator.  The
regulated classical equilibrium has the form
\begin{equation}\label{eq:regulated_master_equilibrium_for_quantization}
 \pi_{*,N}(\dd\mathbb X)
 =Z_N^{-1}
  \exp\!\left[-\frac{\Scal_{{\mathrm M},N}(\mathbb X)}{\theta}\right]
  \mu_{0,N}(\dd\mathbb X).
\end{equation}
A Euclidean quantum-field measure would instead be represented schematically
as
\begin{equation}\label{eq:regulated_euclidean_quantum_measure}
 \mu_{E,N}(\dd\mathbb X)
 =\widetilde Z_N^{-1}
  \exp\!\left[-\frac{S_{E,N}(\mathbb X)}{\hbar}\right]
 \nu_N(\dd\mathbb X).
\end{equation}
Equations~\eqref{eq:regulated_master_equilibrium_for_quantization} and
\eqref{eq:regulated_euclidean_quantum_measure} are literal positive-measure
representations only for bosonic physical variables.  Chiral fermions and
gauge-fixed ghost sectors require graded Schwinger functionals, Berezin
integration, and the corresponding graded reflection operation; they are not
ordinary positive probability measures.  Reflection positivity must
ultimately be established on the gauge-invariant physical Schwinger
functional rather than inferred from a formal ghost-extended density.
Thus setting \(\theta=\hbar\) is neither necessary nor sufficient.  If
\(\mu_{0,N}\ll\nu_N\), equality of the two measures up to normalization
requires the complete matching relation
\begin{equation}\label{eq:euclidean_measure_matching}
 \frac{S_{E,N}}{\hbar}
 =\frac{\Scal_{{\mathrm M},N}}{\theta}
  -\log\!\left(\frac{\dd\mu_{0,N}}{\dd\nu_N}\right)
  +c_N,
\end{equation}
where \(c_N\) is field independent.  The reference-measure contribution in
\eqref{eq:euclidean_measure_matching} cannot be discarded merely because the
same formal action appears in both exponents.

For gauge-invariant smeared observables \(F_1,\ldots,F_n\), one must then
prove regulator-independent Schwinger limits
\begin{equation}\label{eq:master_schwinger_limit}
 S_n(F_1,\ldots,F_n)
 :=\lim_{N\to\infty}
 \int F_1(\mathbb X)\cdots F_n(\mathbb X)\,
       \mu_{E,N}(\dd\mathbb X).
\end{equation}
On a Euclidean background carrying a specified time reflection
\(\vartheta(\tau,\mathbf x)=(-\tau,\mathbf x)\), let \(\Theta\) denote the
induced antilinear reflection on functionals, including the appropriate
tensor and fermionic transformations; for a real scalar,
\((\Theta F)(\mathbb X)=\overline{F(\vartheta\mathbb X)}\).  The limiting
Schwinger functions must satisfy the full Osterwalder--Schrader hypotheses:
Euclidean covariance, symmetry or graded symmetry, regularity, reflection
positivity, and the appropriate cluster condition.  Reflection positivity
requires, for every positive-time cylinder functional \(F\),
\begin{equation}\label{eq:os_reflection_positivity}
 \int (\Theta F)(\mathbb X)F(\mathbb X)\,
 \mu_E(\dd\mathbb X)
 \geq0.
\end{equation}
More generally, applying \eqref{eq:os_reflection_positivity} to
\(F=\sum_i c_iF_i\) requires the whole reflected Gram matrix to be positive,
not only its diagonal entries.

Under the complete Osterwalder--Schrader axioms, quotienting the resulting
positive-time pre-Hilbert space by its null space and completing it yields a
physical Hilbert space \(\mathcal H\), a vacuum \(\Omega\), a nonnegative
Hamiltonian \(H\), and the Euclidean semigroup \(e^{-\tau H}\).  With the
remaining reconstruction hypotheses, analytic continuation produces a
Lorentzian Wightman theory and its local observable algebras
\cite{OsterwalderSchrader1973,OsterwalderSchrader1975}.  Pointwise positivity
of the Gibbs density, boundedness below of a Euclidean action, and finiteness
of the partition function do not separately imply
\eqref{eq:os_reflection_positivity}.
For a non-flat selected background or a fluctuating metric, the standard
flat-space theorem cannot simply be quoted: a reflection structure and an
appropriate covariant reconstruction theorem must first be supplied.
A fully diffeomorphism-invariant integral over metrics has no canonical common
time reflection, preferred vacuum, or Hamiltonian.  It therefore requires a
relational or generalized reconstruction, or the direct Lorentzian route in
Definition~\ref{def:quantum_complete_unification}.  On a generic curved
Lorentzian branch there may likewise be no global positive-energy vacuum; the
appropriate replacement is a locally covariant state satisfying the Hadamard
microlocal spectrum condition, unless a stationary or asymptotically
stationary branch supplies the additional spectral structure
\cite{Wald1994}.

The stochastic relaxation parameter used in Sections~\ref{sec:cost} and
\ref{sec:minaction} is auxiliary.  It cannot be identified with Euclidean
coordinate time or physical Lorentzian time without an additional theorem.
Moreover, Osterwalder--Schrader reconstruction alone does not prove
entanglement.  After reconstruction one must still identify two physical
local algebras, construct the selected state, and calculate a Bell witness
such as \eqref{eq:quantum_chsh_operator}.

\subsection{Gauge constraints, local subsystems, and dynamical geometry}

A relativistic quantum completion should provide a covariant net
\(\mathcal O\mapsto\mathfrak A(\mathcal O)\) of physical observable algebras.
At minimum it must establish isotony, covariance, microcausality, and the
time-slice property.  Schematically,
\begin{equation}\label{eq:local_net_requirements}
 \mathcal O_1\subset\mathcal O_2
 \Longrightarrow
 \mathfrak A(\mathcal O_1)\subset\mathfrak A(\mathcal O_2), \qquad \mathcal O_1\perp\mathcal O_2
 \Longrightarrow
 [\mathfrak A(\mathcal O_1),
  \mathfrak A(\mathcal O_2)]=0.
\end{equation}
Covariance must act consistently on the regions and algebras, and observables
in any neighborhood of a Cauchy surface must generate the algebra of its
causal development.

Gauge theories add a regional-factorization obstruction.  Gauss constraints
tie flux through a boundary to enclosed charge, so a physical Hilbert space
does not automatically factorize across that boundary.  One must specify the
gauge-invariant regional algebra, its possible centre and superselection
sectors, or a declared edge-mode extension.  Entanglement quantities depend
on this choice \cite{CasiniHuertaRosabal2014}.  Gauge-fixed fields and ghost
integrals are useful computational devices, but their indefinite or graded
state spaces are not by themselves positive physical probability spaces.

A BRST/BV realization must therefore prove, after renormalization, a
nilpotent quantum differential and the relevant Slavnov--Taylor identity:
\begin{equation}\label{eq:quantum_brst_requirements}
 s_{\mathrm{ren}}^2=0,
 \qquad
 \mathcal S(\Gamma_{\mathrm{ren}})=0,
 \qquad
 \mathfrak A_{\mathrm{phys}}=H^0(s_{\mathrm{ren}}).
\end{equation}
In an operator realization the corresponding physical state space must be a
positive completion of
\begin{equation}\label{eq:physical_brst_hilbert_space}
 \mathcal H_{\mathrm{phys}}
 =\ker Q_{\mathrm{BRST}}
  \big/
 \overline{\operatorname{Ran}Q_{\mathrm{BRST}}}.
\end{equation}
Here \(Q_{\mathrm{BRST}}\) must be a closed operator, or a specified closed
extension of a closable operator, on a common invariant dense domain; its
nilpotency must give
\(\overline{\operatorname{Ran}Q_{\mathrm{BRST}}}
\subset\ker Q_{\mathrm{BRST}}\).  The inner product induced on the quotient
must then be proved positive and nondegenerate before its completion is a
physical Hilbert space.
This requires cancellation of perturbative gauge and diffeomorphism
anomalies, mixed gauge--gravitational anomalies, global gauge anomalies, and
any anomaly of a gauged discrete symmetry.  By contrast, a 't~Hooft anomaly
of a genuine global symmetry need not vanish; it must be matched along the
renormalization-group flow and obstructs gauging that symmetry.  The proposed
residual parity must therefore first be classified as gauged or global.  Its
discrete gauge anomaly must cancel in the former case, whereas its anomaly
matching and protection status must be stated in the latter.  The
representation traces checked in Sections~\ref{sec:selection} and
\ref{sec:331-extension} address only part of this problem
\cite{BecchiEtAl1976,HenneauxTeitelboim1992}.

The gravitational sector is still more delicate.  On a fully dynamical
geometry, a coordinate-local field is generally not a
diffeomorphism-invariant observable.  Physical observables require relational,
asymptotic, or gravitational dressing, and such dressing can obstruct exact
compact localization \cite{DonnellyGiddings2016}.  The full theory must close
the Lorentz and diffeomorphism constraint algebra without anomaly and derive
and control the commutators of its physical dressed observables; exact
spacelike vanishing cannot be assumed when the dressing has nonlocal tails.
The ordinary
local net in \eqref{eq:local_net_requirements} can be used on the selected
semiclassical branch only as a controlled approximation until that task is
completed.

\subsection{Information filtering is not automatically holography}
The information coordinate and finite-resolution filtration in the classical
master process describe which observables are retained under conditioning or
coarse graining.  This structure is not, by definition, a holographic
duality.  If \(\Pi\) is a measurable coarse-graining map, the data-processing
inequality gives
\begin{equation}\label{eq:classical-filter-data-processing}
 D_{\mathrm{KL}}(\Pi_\#P\Vert\Pi_\#Q)
 \leq D_{\mathrm{KL}}(P\Vert Q).
\end{equation}
The inequality normally expresses information loss.  Calling the image a
holographic screen does not produce a boundary theory capable of recovering
the discarded bulk observables.

A precise bridge requires recoverability.  In the Schrodinger-picture state
description, let \(\mathcal E\) be a completely positive trace-preserving
encoding channel from a declared bulk code space to a boundary system.  A
restriction of observable algebras is instead a Heisenberg-picture unital
completely positive map and should not be conflated with this state channel.
Holographic reconstruction on that code has the following sufficient
operational criterion: there is a recovery channel
\(\mathcal R\) such that
\begin{equation}\label{eq:holographic-recovery-criterion}
 (\mathcal R\circ\mathcal E)(\rho)=\rho
 \qquad\text{for every state \(\rho\) in the code family}.
\end{equation}
For a faithful reference state \(\sigma\), saturation of relative-entropy
monotonicity for every state in the code family, together with the support and
domain hypotheses of the Petz theorem, is a sufficient algebraic signal of
such recoverability,
\begin{equation}\label{eq:holographic-relative-entropy-equality}
 D(\rho\Vert\sigma)
 =D(\mathcal E(\rho)\Vert\mathcal E(\sigma)),
\end{equation}
with the corresponding Petz recovery map under its standard domain
hypotheses.  Equality for one isolated pair \((\rho,\sigma)\) is insufficient
to establish a duality.  Approximate reconstruction requires quantitative
recovery-error bounds and a declared code algebra (for example, an
entanglement-wedge algebra), rather than a change of terminology
\cite{Petz1986}.

Consequently, the present filtration can serve as a candidate coarse-grained
input to a holographic construction only after
\eqref{eq:holographic-recovery-criterion}, boundary algebra reconstruction,
and compatible bulk and boundary dynamics have been proved.  No-signalling is
a causal property of local instruments; it neither creates this encoding nor
causes the Einstein and Yang--Mills equations to emerge from a lossy filter.
The distinction is operational: a generic filter satisfies only the
inequality \eqref{eq:classical-filter-data-processing}, whereas a genuine
duality must preserve and reconstruct the physical information on its stated
code subspace.

\subsection{Completion criteria for a genuinely unified quantum theory}

It is neither necessary nor realistic for one paper to settle every global
regularity, constructive-field-theory, and quantum-gravity problem before it
can make a substantive unification result.  Three levels must instead be kept
separate.  \emph{Structural unification} identifies one action and one
dynamical package and proves the relations among its sectors.  A
\emph{controlled effective recovery} derives the Einstein and Yang--Mills
equations in a stated low-energy regime with declared matching and
scale-separation hypotheses.  \emph{Constructive quantum completeness} asks
for a regulator-independent nonperturbative realization of the entire
package.  Open global existence or regularity questions at the third level do
not invalidate theorems at the first two levels, just as an unsolved global
regularity problem does not alter the local content of a field equation.

The hypotheses in a controlled recovery theorem and open global regularity
problems have different logical roles.  A sector or matching hypothesis, such
as dominance of a constant-coefficient Palatini block with controlled
curvature-square, torsion, mixed, and scalar-gradient remainders, specifies the
physical regime in which the theorem applies.  It is therefore part of the
mathematical domain of the implication, not an unresolved step inside its
proof.  Global existence and regularity ask whether all relevant initial data
generate solutions with prescribed long-time behavior.  Neither question has
to be solved in every phase before the conditional low-energy equations are
valid.  Deriving the matched sector uniquely from a particular ultraviolet
completion would strengthen universality and predictivity; it is not required
for the validity of the recovery theorem.  The conditions below define the
still stronger claim of a quantum-complete fundamental realization.  They are
a research program, not prerequisites for the conditional theorems proved in
this paper.

\begin{definition}[Quantum-complete realization and predictive extension]
\label{def:quantum_complete_unification}
A selected master package is called a quantum-complete unified realization
when conditions (Q1)--(Q9) below are established from that same package.  It
is additionally called predictive and empirically discriminating, at its
stated accuracy, when (Q10) is also established without using the target data
both to choose the package and to test it.
\end{definition}
\begin{enumerate}[label=(Q\arabic*)]
\item On a selected reflection-equipped Euclidean phase or background, a
regulator-independent family of gauge-invariant Schwinger functions as in
\eqref{eq:master_schwinger_limit} satisfies all Osterwalder--Schrader axioms.
Alternatively, a direct Lorentzian construction provides a positive physical
Hilbert space and unitary dynamics, together with the global spectrum
condition where it is meaningful or the locally covariant Hadamard
microlocal spectrum condition on a generic curved branch.
\item A covariant net of physical observable algebras satisfies isotony,
microcausality, clustering, and the time-slice property, with a compatible
CAR/graded-local fermionic field net, spin--statistics and CPT properties,
and a proved relational or dressed replacement where gravitational
constraints forbid strict localization.  With massless photons or gravitons,
the construction also specifies infrared-dressed charged states,
infraparticle sectors where present, and inclusive infrared-finite
observables.
\item A complete quotient or BRST/BV construction identifies the physical
observables and positive physical states.  All perturbative and global gauge
or diffeomorphism anomalies, mixed gauge--gravitational anomalies, and gauged
discrete anomalies cancel; anomalies of genuine global symmetries satisfy
the required 't~Hooft matching.  The renormalized Ward or Slavnov--Taylor
identities hold.
\item The regulator can be removed with finite renormalized observables and a
closed counterterm structure.  Predictivity at the fundamental level requires
a controlled ultraviolet limit with a finite-dimensional relevant parameter
space, or another explicitly justified predictive mechanism.  An effective
theory must instead state its cutoff and retain every operator needed at the
claimed accuracy.
\item The curvature-square sector is either demonstrably perturbative below
that cutoff or has a positive spectral realization without physical
negative-norm modes.  A pole of a truncated higher-derivative propagator may
not be declared physical while simultaneously treating the term only as a
low-energy expansion.
\item The spacetime dimension and Lorentzian signature, spin or
\(\operatorname{Spin}^c\) structure, global gauge group and quotient,
topological bundle sectors, \(N_c=3\), chiral family content, all charges,
symmetry-breaking vacuum, fermion masses and mixings, neutrino sector, and
the relevant confinement or mass-gap properties are selected or derived
rather than reinserted as fitted labels.
\item The same quantum master equations recover the anomaly-free chiral
Yang--Mills theory and the semiclassical Einstein equation in controlled
limits, with compatible stress-energy Ward identities, a positive graviton
sector, causal propagation, and the equivalence-principle limit.  They also
recover the appropriate low-energy scattering amplitudes or locally covariant
precision observables, not only the formal field equations.
\item A stable physical state is selected.  Its vacuum or thermal properties,
cluster behavior, superselection sectors, and phase structure must be proved;
the classical uniqueness results above do not imply uniqueness of this
quantum state.
\item Born probabilities and normalized completely positive local
instruments are specified or derived, and at least one state-dependent Bell
experiment has calculable local observables and no-signalling marginals.  The
setting generators, spacetime localization, detector response, no-click
outcomes, and any event-ready selection rule are included, so fair sampling
or postselection is not imposed silently.
\item Renormalization-group evolution, threshold matching, theoretical
uncertainties, and detector-level observable maps produce at least one finite,
independently calibrated prediction that distinguishes the realization from
the Standard Model coupled to general relativity.
\end{enumerate}

Conditions (Q1)--(Q9) concern quantum consistency and internal low-energy
recovery; (Q10) adds empirical discriminability.  This separation also shows
why adding a discussion of entanglement does not by itself complete
unification.  The conditional
Einstein and Yang--Mills equations derived earlier address part of (Q7), the
anomaly calculation in the \(331\) example addresses part of (Q3) and (Q6),
and the finite-regulator equilibrium theorem addresses part of the existence
problem preceding (Q1).  None of these partial results supplies the other
conditions automatically.

A phenomenologically comprehensive realization should also state how it
treats the cosmological constant and vacuum energy, strong CP, proton
stability, neutrino masses, dark matter, the baryon asymmetry, early-universe
initial conditions, and black-hole thermodynamics.  Not every item is a
logical prerequisite for unifying the four interactions, but leaving their
status unspecified would leave the physical domain of the proposed theory
unclear.

Finally, a model-specific Bell prediction requires a state \(\omega_*\), four
independently fixed local observables, and the calculation
\begin{equation}\label{eq:master_bell_prediction}
 S_{\mathrm M}
 :={}\omega_*(A_0B_0)+\omega_*(A_0B_1) +\omega_*(A_1B_0)-\omega_*(A_1B_1).
\end{equation}
The state, settings, detector model, and visibility corrections must be fixed
without fitting the Bell-test outcomes.  If \(|S_{\mathrm M}|>2\),
Theorem~\ref{thm:classical_chsh} excludes every
measurement-independent Bell-local classical representation of those data,
while Theorem~\ref{thm:quantum_no_signalling} establishes no-signalling for
the specified commuting complete POVMs.  The
singlet value in \eqref{eq:singlet_tsirelson_saturation} is a recovery test of
standard quantum mechanics.  A genuinely new prediction would require an
independently determined correction, scale dependence, channel relation, or
other observable departure supplied by the selected master dynamics.
No numerical Bell correction follows from the present classical master law.
A future quantum completion would have to derive, without fitting Bell data,
either \(v(L,E)\) in \eqref{eq:werner_visibility_state} or a non-Werner
correction
\begin{equation}\label{eq:master_nonwerner_correction}
 E_{\mathrm M}(\mathbf a,\mathbf b;L,E)
 =-\mathbf a\cdot\mathbf b
  +\Delta E_{\mathrm M}(\mathbf a,\mathbf b;L,E).
\end{equation}
It would then have to prove positivity of all outcome probabilities,
no-signalling, the quantum CHSH bound, a controlled standard-quantum limit,
and the detector response including no-click outcomes.  Until such a function
is derived from the selected master package, it is a prospective observable,
not a prediction.

\subsection{Scope of the conclusions}\label{sec:status}

The construction yields the following structural consequences under the stated hypotheses.

\subsection{Structural consequences under the stated hypotheses}

Under the stated functional-analytic assumptions, the following are structural:
\begin{enumerate}
\item the definition of one master connection;
\item the definition of one master curvature;
\item the definition of one master action;
\item the definition of one path-deviation cost;
\item the zero-cost characterization of the deterministic drift;
\item the Girsanov representation of the same cost as relative entropy when the hypotheses hold;
\item the free-energy dissipation identity;
\item the Gibbs characterization of equilibrium in the finite-dimensional or rigorously controlled setting;
\item the classical CHSH bound in Theorem~\ref{thm:classical_chsh} for every
measurement-independent Bell-local use of that equilibrium, irrespective of
shared noise, memory, or local feedback;
\item the macroscopic ODE and stochastic microscopic scaling limits under the corresponding assumptions, with randomness in the former retained when its initial condition is random.
\end{enumerate}

\subsection{Explicit realization results and their domains}

Theorem~\ref{thm:conditional_sector_recovery} proves the effective-sector
recovery of the Einstein--higher-curvature and Yang--Mills equations on its
stated domain; the quantitative ordinary-Einstein remainder is
\eqref{eq:einstein_recovery_error_bound}.  This local variational conclusion is
independent of a global classification or regularity theory for all solutions.

The fixed-background variational problem and two stochastic realizations
supply unconditional conclusions within their stated data. Theorem~
\ref{thm:fixed_background_scalar} treats smooth prescribed geometry and
curvature density; it determines the scalar while holding those fields
fixed. Theorem~\ref{thm:completion_lattice} treats compact link variables
and finitely many confined scalar coordinates. Its proof establishes
nonexplosion, normalizability, semigroup invariance, and uniqueness;
it does not assume that formal stationarity already implies invariance.
Theorem~\ref{thm:nlexp_complete} treats a nonlinear continuum scalar
with the specified smoothing operator. It proves the limiting dynamics
and equilibrium directly, including convergence of the approximations.

These existence results do not imply selection of the microscopic data.
Theorem~\ref{thm:selection_coupling_obstruction} rules out a minimum in
the stated unrestricted positive-coupling class, and its examples show
that distinct group packages can have identical optimized free energy.
Additional candidate-class restrictions must be justified independently
if they are to restore selection.

Section~\ref{sec:331-extension} supplies an additional conditional
intermediate-scale realization.  Theorem~\ref{thm:331-three-families}
derives three families only in its restricted representation and threshold
class.  The generalized-color calculation in
Section~\ref{subsec:331-color-obstruction} shows that this does not
separately select three colors, while
Section~\ref{subsec:331-open-conditions} records the independent flavor,
scale, global-representation, and matching conditions still required.

Theorem~\ref{prop:shared_scalar_observables} establishes observable
relations for the explicitly vacuum-matched Lorentzian effective branch.
The relation between the photon partial width and the elementary-body
force strength concerns a common canonically normalized scalar.
Composite-body charges, running coefficients, other decay channels, and
the hierarchy bound in \eqref{eq:shared_scalar_hierarchy_bound} must be
included when comparing that relation with measurements.

Section~\ref{sec:quantum-completion} supplies two kinds of results with
different domains.  Theorem~\ref{thm:classical_chsh} is an obstruction theorem
for the classical stochastic framework itself.  Theorem~
\ref{thm:quantum_chsh} and Theorem~\ref{thm:quantum_no_signalling} are exact
operator-algebraic statements once commuting local quantum algebras, a state,
and local measurements are supplied.  The manuscript has not yet constructed
those quantum data from the master equilibrium.  Consequently, the singlet
calculation is a recovery benchmark and not a new output of the model.

\subsection{Open conditions for quantum-complete and predictive realization}

The following require additional constructions or verification:
\begin{enumerate}
\item uniqueness of a physically admissible irreducible master algebra;
\item derivation of \(SU(3)_c\times SU(2)_L\times U(1)_Y\) from first principles;
\item derivation of the complete observed chiral fermion spectrum;
\item anomaly cancellation for the ultimately selected representation unless explicitly verified;
\item numerical prediction of the gauge couplings and Newton's constant;
\item regulator-independent gauge-invariant Schwinger functions satisfying
the complete Osterwalder--Schrader axioms, or a direct positive-metric
Lorentzian quantization with the spectrum condition;
\item construction of the physical local or relational observable net,
including the treatment of gauge centres, edge modes, and gravitational
dressing;
\item a BRST/BV or equivalent quotient construction with a positive physical
Hilbert space and renormalized Ward identities; perturbative and global gauge
or diffeomorphism anomalies, mixed gauge--gravitational anomalies, and gauged
discrete anomalies must cancel, while exact global-symmetry anomalies must
satisfy 't~Hooft matching;
\item a renormalized continuum limit and ultraviolet completion, or an
explicit finite effective-field-theory cutoff with controlled
higher-curvature poles and a complete operator basis;
\item selection of a physical quantum state and a Born-rule measurement model
with completely positive local instruments;
\item a model-derived Bell experiment whose state and observables are fixed
independently of the measured Bell data, together with calculated
no-signalling marginals and uncertainties;
\item proof that the information field \(\chi\) is a new fundamental physical degree of freedom;
\item experimental confirmation of any new cross-sector fluctuation relation;
\item a global-group-compatible chiral completion of the conditional
\(331\) candidate in Section~\ref{sec:331-extension};
\item independent selection of \(N_c=3\), the flavor charges and
coefficients, the \(331\) symmetry-breaking scale, and the complete
odd-neutral matching action.
\end{enumerate}

These problems have different logical weights.  The conditional and
effective theorems of this paper do not require every item to be solved.
Meeting Definition~\ref{def:quantum_complete_unification} is instead required
only for the stronger claim of a regulator-independent, nonperturbative,
predictive quantum unification.  Before that stage, each result should be
described at its proved structural or effective level rather than being
discounted for unrelated open regularity problems or promoted beyond its
matching hypotheses.

\subsection{Comparison with existing unification architectures}\label{sec:comparison}

The framework organizes the geometric action, stochastic control problem,
equilibrium measure, and matching calculation using one specified set of
microscopic data. Each of these ingredients has established precedents.
Writing them together does not alone reduce the number of independent
couplings or establish a new observable relation. The additional
restriction proposed here is selection over equivalence classes of complete
data packages. A conventional grand-unified model normally fixes an internal
group before symmetry breaking; the abstract selection problem allows that
group to vary, whereas the worked joint candidate fixes it explicitly.

The approach is conceptually related to gauge-geometric unification, spectral action methods, and stochastic quantization. MacDowell and Mansouri demonstrated that gravitational dynamics can be encoded in a gauge-geometric curvature framework \cite{MacDowell1977}. Chamseddine and Connes constructed a spectral action whose low-energy expansion contains gravitational and Standard-Model structures \cite{ChamseddineConnes1996,ChamseddineConnes1997,Connes1996}. Heat-kernel analysis provides the mathematical machinery underlying such asymptotic expansions \cite{Vassilevich2003}. Parisi and Wu introduced stochastic quantization through relaxation in an auxiliary stochastic time \cite{ParisiWu1981}, while subsequent work clarified gauge-field implementations \cite{Zwanziger1981}. The framework combines a different logical chain: the stochastic cost is generated by the same master action whose equilibrium determines the selected effective phase.

The phrase ``same master action'' is the central restriction. If future calculations reveal that the required algebra, pairing, or measure necessarily factorizes into independent sectors, then the theory should be classified as an effective aggregation rather than genuine microscopic unification. This criterion makes the proposal falsifiable at the mathematical level.

The thermodynamic and fluid branches also have specific precedents, which
should not be presented as new physical laws.  The Fokker--Planck and Gibbs
identities are standard diffusion results \cite{Risken1989}; the control-cost
representation uses Girsanov change of measure \cite{KaratzasShreve1991}; and
the path-reversal formulation follows stochastic thermodynamics
\cite{ChetriteGawedzki2008,Seifert2012,SpinneyFord2012}.  The Crooks and
Jarzynski relations require the additional reservoir and protocol assumptions
in \eqref{eq:crooks-path-work-identity}--\eqref{eq:crooks-jarzynski-work-relations}.
Their appearance in one regulated construction is an interface calculation,
not an independent discovery of the fluctuation theorems.

Similarly, the skew-transport and positive-mobility decomposition is
GENERIC-inspired \cite{GrmelaOttinger1997}.  A full GENERIC structure needs
the Poisson and degeneracy properties specified in
\eqref{eq:grand-degeneracy}; a stochastic HJB objective does not supply them
automatically.  The Mori--Zwanzig memory equation and stress Green--Kubo
formula give a conditional route from unresolved microscopic variables to
viscosity \cite{Mori1965,Zwanzig1961,Kubo1957}.  The finite Galerkin energy
identity is the standard It\^o balance for a divergence-free stochastic
fluid, not a derivation of universal turbulent closure.  The additional
requirement proposed here is that the constitutive and projection data come
from the same fixed microscopic package rather than be fitted independently.
Verifying that requirement is separate from testing a supplied finite fluid
equation numerically.

The programme is also distinct from a completed quantum-gravity construction.
String theory, loop quantum gravity, and functional-renormalization-group
approaches introduce different microscopic degrees of freedom or
quantization strategies \cite{Polchinski1998,Rovelli2004,Reuter1998}.
The present Euclidean stochastic sampler is not a world-sheet theory, a
physical spin-network Hilbert space, or a proof of an ultraviolet fixed point.
Its auxiliary stochastic time does not replace their physical time or causal
structure.  On a semiclassical branch, the stress-response equation
\eqref{eq:semiclassical-coframe-response} still requires a physical state and
renormalized causal response; random coframe coordinates alone do not meet
that requirement.  Thus comparison concerns the declared degrees of freedom,
the matching map, and the eventual observable predictions, not an unsupported
ranking of competing approaches.

\subsection{A regulated topology-switching extension}
A switching control problem can be formulated without identifying its free
boundary with a spacetime singularity.  Let
\(\mathcal I=\{1,\ldots,K\}\) index a finite family of regulated geometric
sectors, each with state space \(\mathcal X_\alpha^{a,N}\), generator
\(\mathcal L_\alpha^u\), and running cost \(\ell_\alpha\).  A switch from
\(\alpha\) to \(\beta\) has cost \(c_{\alpha\beta}(x)>0\) and reset map
\(R_{\alpha\beta}:\mathcal X_\alpha^{a,N}\to\mathcal X_\beta^{a,N}\).
Define
\(M_\alpha V(x):=\inf_{\beta\ne\alpha}
\{c_{\alpha\beta}(x)+V_\beta(R_{\alpha\beta}x)\}\).  The value functions satisfy the
switching quasi-variational inequality
\begin{equation}\label{eq:topology-switching-qvi}
 \max\!\left\{
 -\partial_tV_\alpha
 -\inf_u\bigl[
    \mathcal L_\alpha^uV_\alpha+\ell_\alpha(x,u)
 \bigr],\ 
  V_\alpha-M_\alpha V
 \right\}=0 .
\end{equation}
The first branch is the continuation equation inside one regulated sector.
The second defines a switching region.  The terminal condition is
\begin{equation}\label{eq:topology-switching-terminal}
 V_\alpha(T,x)=g_\alpha(x).
\end{equation}
Admissible strategies must have finitely many switches on compact time
intervals (or a specified non-Zeno relaxation), and every directed switching
cycle must have strictly positive total cost.  These conditions, together
with comparison, compactness or coercivity, and well-posed martingale
problems, are required before \eqref{eq:topology-switching-qvi} has a unique
value solution.

To interpret the sector labels as distinct spacetime topologies requires
substantially more.  One must specify admissible cobordisms, Lorentzian and
spin structures, continuation of gauge bundles and anomalies, junction data,
causal propagation, the action assigned to a transition, and a quantum or
statistical rule producing the jump rates.  A blow-up of
\(\nabla V_\alpha\) or \(D^2V_\alpha\) is a regularity failure of the value
function.  It is not equivalent to curvature blow-up, geodesic
incompleteness, trapped-surface formation, or any other geometric singularity
criterion.  Conversely, introducing a switch before an escape time regulates
the control model but does not prove that the underlying spacetime singularity
has been resolved.

A physically meaningful singularity-avoidance theorem would at least have to
derive the switching law from the same master data and establish
regulator-uniform estimates such as
\begin{equation}\label{eq:topology-switching-regularity-target}
\begin{aligned}
 \sup_{a,N}\,
 \mathbb E\!\left[
  \sup_{0\leq t\leq T}
  \mathcal I_{\mathrm{curv}}
  (g_{\alpha_t}^{a,N}(t))
  \right]<\infty,
  \\
  \lim_{K\to\infty}\sup_{a,N}
  \mathbb P\!\left(\sup_{0\leq t\leq T}
  \mathcal I_{\mathrm{curv}}(g_{\alpha_t}^{a,N}(t))>K\right)
  &=0 ,
\end{aligned}
\end{equation}
for a declared coercive curvature observable \(\mathcal I_{\mathrm{curv}}\)
defined compatibly with the reset maps so that values in different sectors are
comparable, followed by a causal continuum
identification.  Equation \eqref{eq:topology-switching-qvi} is therefore a
well-defined research extension for comparing geometric phases.  It is not,
without \eqref{eq:topology-switching-regularity-target} and the structural
conditions above, a theory of black-hole singularity excision, spacetime
foam, or topology change in nature.

\subsection{Further mathematical problems}\label{sec:future}

A complete development should solve the following problems in order.

\begin{enumerate}[label=\arabic*.]
\item Construct an explicit master Lie or super-Lie algebra and complete data package satisfying the invariant-pairing and Jacobi identities together with Definition~\ref{def:irreducible}.
\item If the Euclidean construction is claimed to admit a four-dimensional
Lorentzian asymptotic \(S\)-matrix, state whether the hypotheses of the
Coleman--Mandula theorem hold.  With a nontrivial analytic \(S\)-matrix,
finitely many particle types below each mass, a mass gap, and the usual
regularity assumptions, ordinary bosonic spacetime and internal symmetries
cannot mix beyond the Coleman--Mandula form; a graded extension is constrained
by the Haag--Lopuszanski--Sohnius theorem
\cite{ColemanMandula1967,HaagLopuszanskiSohnius1975}.  The present
Cartan--Euclidean data do not automatically satisfy those hypotheses, so any
mixed master algebra must either verify them or state explicitly which
assumption is absent.
\item Construct the corresponding principal or generalized bundle and prove global existence conditions.
\item Specify the exact field-space metric and mobility operator.
\item Establish gauge covariance of the stochastic process on the quotient configuration space.
\item Extend the fixed-background scalar construction and the nonlinear
continuum result of Theorem~\ref{thm:nlexp_complete} to dynamical coframes,
gauge connections, and the declared matter variables, with estimates
uniform in the regulator and a justified treatment of gauge symmetry.
\item Extend the complete finite-regulator equilibrium theorem to that
coupled continuum. This requires tightness and identification estimates
that survive regulator removal; the smoothing in the scalar example
cannot be removed merely by invoking its contraction bound.
\item Construct a reflection-positive regulator family for gauge-invariant
master observables, prove convergence of every required Schwinger function,
and verify Euclidean covariance, graded symmetry, regularity, reflection
positivity, and clustering rather than only positivity of the Gibbs density.
\item Carry out Osterwalder--Schrader reconstruction on a selected Euclidean
vacuum and prove positivity of the physical inner product, the spectrum
condition, unitary Lorentzian evolution, microcausality, clustering, and the
time-slice property.  The auxiliary stochastic time must remain distinct
unless an additional identification theorem is proved.
\item Specify an independently justified selection class that avoids the
positive-coupling nonattainment in
Theorem~\ref{thm:selection_coupling_obstruction}, then determine whether
the observed residual group is its unique minimizer.
\item Derive the matter representation and verify all gauge and mixed anomalies.
\item Construct the BRST/BV complex for the selected gauge and gravitational
constraints; prove its quantum nilpotency, the renormalized
Slavnov--Taylor identities, cancellation of every gauge, diffeomorphism,
mixed, global-gauge, and gauged-discrete anomaly, the required 't~Hooft
matching for genuine global symmetries, and positivity of the physical
cohomology.
\item Compute the complete one-loop determinant and heat-kernel coefficients for the selected master operator.
\item Derive the low-energy matching equations for \(G\), \(g_1\), \(g_2\), \(g_3\), masses, and scalar couplings.
\item Establish a Lorentzian continuation satisfying positivity and causality.
\item Construct the covariant physical observable net.  Treat Gauss-law
centres and edge modes in the gauge sector, and construct relational or
gravitationally dressed observables with controlled causal commutators in the
diffeomorphism-invariant sector.
\item Specify normalized completely positive local instruments, derive or
explicitly adopt the Born rule, and compute a spacelike Bell experiment from
the selected state.  Verify both its CHSH value and its no-signalling
marginals without using the experimental outputs as selection inputs.
\item Determine whether the stochastic formulation is merely a Euclidean mathematical device or has a deeper physical interpretation.
\item Determine whether the conditional width and force relations in
Section~\ref{subsec:shared_scalar_observables} survive full matching,
running, mixing, and composite-source corrections, and calculate their
theoretical uncertainties. An observable that distinguishes the
construction from other scalar--tensor theories requires further
restrictions beyond the common tree-level weight.
\item For a candidate such as Section~\ref{sec:331-extension}, construct a
global representation-compatible parent or an alternative ultraviolet
completion; then compute its full threshold matching, including flavor
alignment, neutral-sector operators, and all additional beta-function
contributions.
\end{enumerate}

These dependencies determine how predictions are tested. Fitting can guide
model comparison, but observations used for calibration must be distinguished
from independent tests of the selected model.
For the variational mechanics and geometric gauge theory used in the
construction, we refer to \cite{Arnold1989,FreedUhlenbeck1984};
these references provide the mathematical background, not a proof of the
selection or parameter-matching assertions of this framework.

\subsection{Discussion}\label{sec:discussion}

The construction combines geometric and probabilistic data in a
master stochastic variational system, summarized by
\begin{equation}\label{eq:final_master}
 \boxed{
  \left(\mathfrak g,\mathbb A,\mathbf F_{\mathrm M}^{\mathrm{ext}},
  \Scal_{\mathrm M},\Mob,\theta\right).
 }
\end{equation}
The connection determines the curvature, and the extended curvature and
pairing determine the action. The action, mobility, reference measure,
and stochastic convention together determine a compatible drift.
The drift and covariance then determine the control energy.
When its partition function is finite and the reversible dynamics is
well posed, the same action also defines an equilibrium probability.

The proposed unification criterion asks whether the observed distinctions
between interactions can be determined by the spectrum, symmetry,
and scaling of one selected microscopic package. The worked candidate
establishes some component relations for prescribed group and
representation data. It does not yet establish that those data are the
unique output of the selection problem.

The minimum-cost principle also acquires a precise probabilistic meaning. The cost does not represent four physical penalties added together. It measures the squared displacement of an admissible skeleton from the selected master drift in the geometry determined by the noise covariance. The deterministic theory is the zero-cost sector. The equilibrium distribution is the zero-dissipation state of the probability dynamics. These are therefore three descriptions of one structure rather than three independent postulates.

This common probabilistic structure does not erase the classical--quantum
boundary.  Its nonfactorizing equilibrium law remains a positive measure on a
commutative event space and hence satisfies Theorem~\ref{thm:classical_chsh}
whenever measurement independence and Bell locality hold.  Quantum
entanglement would instead be nonseparability of a reconstructed state on two
commuting but individually noncommutative local algebras.  The conditional
route in Section~\ref{sec:quantum-completion} locates the failure of a
Bell-local classical explanation, while the specified commuting complete
local POVMs satisfy no-signalling.  It does not claim that the present Gibbs
construction has already made that reconstruction.

A sufficiently flexible master algebra, potential, mobility, and measure can reproduce almost any effective theory. Flexibility is therefore not evidence of unification. Predictivity requires independently constrained microscopic data and unique selection of the observed low-energy structure. The group-selection and numerical-matching problems are consequently central components of the construction.

\subsection{Interim synthesis}\label{sec:conclusion}

The variational--stochastic framework contains one master configuration, one master connection, one master curvature, one master action, one stochastic dynamical equation, one path-space cost, and one equilibrium principle. The four familiar interactions are interpreted as low-energy sectors of the same master object rather than as four independent costs.

For an absolutely continuous skeleton \(x\), the control energy is
\begin{equation}\label{eq:conclusion_general_cost}
 \boxed{
 \Jcal_T[x]=\frac{1}{4\theta}\int_0^T
 \mynorm{\dot x_t-\mathbb B(x_t)}_{\Mob(x_t)^\dagger}^2\,\dd t .
 }
\end{equation}
Here \(\mathbb B\) is the complete reference drift, including the
reference-volume correction in \eqref{eq:reversible_drift} when required.
The norm is the quadratic form in
\eqref{eq:root_cameron_martin_energy}, with value \(+\infty\) off
\(\operatorname{Ran}\Mob^{1/2}\); in a finite-dimensional nondegenerate
realization it is the ordinary inverse-mobility norm.
For random controls, the expected control energy equals path-space
relative entropy under the state-path measurability, Girsanov
integrability, and uniqueness-in-law hypotheses of
Section~\ref{sec:cost}. Absolute continuity alone is not the full
hypothesis of this identity.

If \(0<Z<\infty\), the corresponding equilibrium density is
\begin{equation}\label{eq:conclusion_gibbs}
 p_*=Z^{-1}e^{-\Scal_{\mathrm M}/\theta}.
\end{equation}
It is invariant for the compatible reversible dynamics under the
semigroup and boundary assumptions established above. Its free-energy
difference is the state-space relative entropy in
Appendix~\ref{app:gibbs}. The confining modification in
Section~\ref{subsec:joint_scalar_confinement} resolves the displayed
scalar constant-mode obstruction. Theorem~
\ref{thm:fixed_background_scalar} proves the associated fixed-background
vacuum theorem, and Theorem~\ref{thm:completion_lattice} proves finiteness
and uniqueness of equilibrium for the specified compact gauge--scalar
regulator. Theorem~\ref{thm:nlexp_complete} gives a nonlinear scalar
continuum with a unique invariant law and exponential contraction.
The global nonperturbative gauge--gravity partition function and coupled
continuum require estimates beyond these fixed-background constructions.

At the effective level, Theorem~\ref{thm:conditional_sector_recovery} proves
that the coframe/metric component gives
\eqref{eq:lorentzian_einstein_eff} and the residual internal-connection
component gives \eqref{eq:yang_mills_equation}.  On the stated torsionless,
matched Lorentzian branch, the Yang--Mills constitutive equation is exact,
becoming canonical on the frozen constant-kinetic branch, and the ordinary
Einstein equation has the quantified residual
\eqref{eq:einstein_recovery_error_bound}.  The branch, continuation,
higher-curvature scale separation, block-compatible residual pairing, and
Noether-balanced treatment of fixed data define the theorem's domain; they are
not unfinished steps in its proof.  In particular, this recovery does not wait
for a global regularity theory of the full nonlinear gauge--gravity system.
The unreduced \(SO(5)\) curvature-square witness obeys the more general
constitutive equation described in Appendix~\ref{app:variation}; proving that
its dynamics uniquely selects the matched sector would be a distinct,
stronger statement.

Section~\ref{sec:joint_candidate} supplies one explicit bosonic joint
candidate:
\(\widetilde G_0=SO(5)\times G_{\mathrm{SM}}\),
\(H_0=SO(4)\times G_{\mathrm{SM}}\), a shared order parameter, one extended
norm, and one stochastic mobility.  When spinor matter is included, this
candidate must additionally be lifted to a compatible
\(\operatorname{Spin}(4)\) bundle (and, where required, to the double cover
of the Cartan group); the dimension and bosonic curvature formulas are
unchanged.  The Cartan norm in Section~\ref{sec:cartan_witness} fixes the
coefficients of its specified torsionless curvature-invariant expansion and
admits an exact Euclidean Einstein vacuum. The quadratic dynamics in
Section~\ref{sec:gaussian_realization} distinguish noise cross variation
from equilibrium covariance, with a necessary and sufficient condition for
vanishing full sector covariance. The numerical benchmark in
Section~\ref{sec:numerical_benchmark} provides numerical checks of those
identities using the exact transition law. The heavy-mode calculation in
Section~\ref{sec:heavy_matching} determines rank restrictions on a specified
exchange contribution. The candidate gives a concrete algebraic realization
of coupled sectors, and the finite-regulator construction supplies a
corresponding bosonic equilibrium example on fixed geometry. The finite-regulator and
nonlinear scalar constructions resolve specific existence questions
within that system's proposed analytic realizations; they do not select its
group or construct the global nonperturbative coupled continuum.

The equilibrium correlations just summarized remain classical correlations.
Theorem~\ref{thm:classical_chsh} proves that shared noise, a nonfactorizing
Gibbs law, a common history, or local stochastic control cannot violate CHSH
while measurement independence and Bell-local factorization are retained.
Section~\ref{sec:quantum-completion} therefore adds no hidden assertion that
classical nonfactorization is entanglement.  It instead specifies the required
quantum completion: reflection-positive Euclidean correlators or a direct
positive Lorentzian construction, anomaly-free physical observable algebras,
a selected nonseparable state, and a Born-rule measurement model.  In such a
completion, \(|S_{\mathrm M}|>2\) would exclude the Bell-local classical
representation, whereas commuting complete local POVMs obey the
no-signalling identities in \eqref{eq:quantum_no_signalling}; local
instruments must additionally satisfy
\eqref{eq:instrument_local_nondisturbance}.  These are
completion criteria, not results already derived by the current classical
equilibrium.

The conditional \(331\) realization in
Section~\ref{sec:331-extension} gives a complementary chiral calculation.
For its specified matter class, anomaly cancellation and color asymptotic
freedom imply \(N_g=3\) and \(k=1\) by
Theorem~\ref{thm:331-three-families}; the five-color example in
Section~\ref{subsec:331-color-obstruction} shows why this does not
independently derive \(N_c=3\).  The auxiliary-map vacuum and residual
parity forbid the displayed ordinary--exotic mixings at the matching scale.
Their physical protection still requires a quantum-consistent realization of
\(\Pi_{\mathrm{sp}}\), including discrete gauge-anomaly cancellation if it
is gauged or the appropriate anomaly matching and protection mechanism if it
is global, together with an acceptable fate for the lightest odd state.  The flavor construction gives
power laws rather than numerical CKM or PMNS predictions.  The relation
\eqref{eq:331-heavy-mass-ratio} is a relative leading-order threshold
relation, not an absolute mass prediction.  Its physical use requires the
global representation, flavor alignment, continuation, and matching data
listed in Section~\ref{subsec:331-open-conditions}.

The observable calculation in
Section~\ref{subsec:shared_scalar_observables} includes scalar--metric
kinetic mixing and yields a common normalized gauge vertex, a direct
tree-level gauge-width ratio, and a relation between the photon partial
width and an elementary-source Yukawa force. Vacuum matching is explicit.
The curvature coefficients also impose a mass--force hierarchy, so a
large formal coupling cannot be used indiscriminately in a low-energy
on-shell prediction. The numerical plots evaluate the stated
approximations and contain no experimental observations. These local
effective-field relations do not establish a globally coercive scalar
potential or an invariant probability for the matched Lorentzian branch;
the large-field limitation is explicit in
\eqref{eq:shared_scalar_asymptotic_potential}.

Irreducibility is a condition on the complete dynamical package in
Definition~\ref{def:irreducible}. A direct-product Lie algebra with an
orthogonal invariant pairing can still support coupled dynamics through a
shared scalar, a dynamical metric, matter, or mobility. Conversely, a single
action symbol does not prove that those couplings are independently fixed.
The relevant comparison is therefore factorization of the action,
configuration, measure, and dynamics together.

The selection problem must first overcome the concrete obstruction in
Theorem~\ref{thm:selection_coupling_obstruction}. The unrestricted
positive-coupling family cannot uniquely retain this candidate because
its infimum is approached at the excluded zero-coupling boundary.
A restricted class would have to justify its measure, coupling
normalizations, matter realization, Lorentzian continuation, and threshold
corrections independently of the desired output. A successful result would turn the structural relation
\eqref{eq:joint_structural_matching} and the covariance criterion
\eqref{eq:cross_covariance_criterion} into parameter-constrained tests. A
failure would identify which part of the one-action and equilibrium principle
is insufficient.

\subsection{Mass definitions and the Yang--Mills mass-gap boundary}
\label{sec:mass-ym-boundary}
The effective-sector discussion distinguishes a regulated Hessian mass from
a physical pole mass.  After gauge and constraint reduction, let
\(K_N^{\mathrm{kin}}\succ0\) be the kinetic quadratic form and let
\(\mathcal H_N\) be the zero-momentum potential Hessian.  The regulated
curvature masses solve the generalized eigenvalue problem
\begin{equation}\label{eq:annals-mass-definitions}
 \begin{gathered}
 \mathcal H_Nu_{N,j}
 =m_{H,N,j}^2K_N^{\mathrm{kin}}u_{N,j}, \quad \mathcal M_{H,N}^2(\mu)
 :=(K_N^{\mathrm{kin}})^{-1/2}
    \mathcal H_N(K_N^{\mathrm{kin}})^{-1/2}, \\
 s:=-p_L^2, \quad \mathcal F_{N}(s)
 :=\det\!\left[
  s\mathbf1-\mathcal M_{H,N}^2(\mu)
 -\widehat{\boldsymbol\Pi}_{N}^{\,T}(s;\mu)
 \right], \\
 \mathcal F_{N}(s_{*,N})=0 .
\end{gathered}
\end{equation}
The variable \(s\) in this display is available at finite regulator only when
the regulated model has a translation-invariant transfer-matrix or two-point
function with an analytic continuation; otherwise the finite-regulator mass is
the generalized Hessian eigenvalue, and no continuous Lorentzian momentum is
being asserted.  More generally, denote a regulated pole by
\(s_{*,a,N,V}\) (with volume \(V\)) and define a continuum pole only through a
declared nested limit, when that limit exists.  Here
\(\widehat{\boldsymbol\Pi}_{N}^{\,T}\) is the matrix-valued renormalized
physical transverse self-energy remainder on the selected mixed vector
channel, with its local counterterms and
tree-level Hessian subtraction fixed by the same renormalization scheme.  This
prevents double counting between \(\mathcal H_N\) and
\(\widehat{\boldsymbol\Pi}_{N}^{\,T}\).  For a scalar or mixed channel, the transverse
superscript is omitted and the
determinant is taken on the full reduced physical channel; the transverse form
above is only the vector-boson specialization.
Canonical normalization corresponds to
\(K_N^{\mathrm{kin}}=\mathbf1\).  The first
line defines a curvature mass; the last line defines a regulated pole proxy.
It represents a stable physical pole mass only after the continuum limit
exists and the zero is simple, real, gauge independent, and has positive
residue.
An unstable state has a complex continued pole
\(s_*=(M_*-i\Gamma_*/2)^2\); a confined channel must instead be tested by
gauge-invariant composite correlators.  A generic curved background need not
admit the global momentum used in this formula.  A stochastic relaxation
eigenvalue is none of these quantities without an independent spectral
identification.
When translation invariance and analytic continuation are available at every
stage, a physical pole is defined by the ordered procedure
\begin{equation}\label{eq:regulated-pole-continuum-limit}
 s_{*,\mathrm{phys}}
 :=\lim_{\mathcal R\nearrow\mathbb R^4}\lim_{a\downarrow0}
    s_{*,a,N(a),V(a)},
\end{equation}
with the volume and mode cutoffs, the renormalization conditions, and the
order of limits explicitly declared.  Existence, regulator independence, and
positivity of the residue are additional hypotheses rather than consequences
of the finite Hessian calculation.

For compact simple \(G\), the pure Yang--Mills Wilson regulator
\cite{Wilson1974} with \(\beta(a)\geq0\) is
\begin{equation}\label{eq:annals-wilson-regulator}
 S_{W,a}=\beta(a)\sum_p\left(1-\frac{1}{\dim R}\operatorname{Re}\operatorname{tr}_R U_p\right),
 \qquad \dd\mu_a=Z_a^{-1}e^{-S_{W,a}}\prod_\ell\dd U_\ell.
\end{equation}
Haar measure gives gauge invariance at fixed lattice and volume.  With a
reflection-compatible lattice, reflection plane, and boundary condition,
the antilinear Euclidean time reflection \(\Theta\) defined in
\eqref{eq:os_reflection_positivity} gives
\begin{equation}\label{eq:annals-wilson-reflection-positivity}
 \int(\Theta F)F\,\dd\mu_a\geq0
\end{equation}
for positive-time gauge-invariant cylinder functionals. Complex conjugation
is already part of \(\Theta\); it is applied exactly once. In particular,
for a constant functional \(F=z\), the reflected form equals \(|z|^2\).

A continuum limit means $a\downarrow0$, $\Lambda_a\nearrow\mathbb R^4$, and
distributional convergence of all required gauge-invariant Schwinger functions.
Under the full Osterwalder--Schrader hypotheses, the positive-time quotient
and completion give a physical Hilbert space, vacuum $\Omega$, and positive
self-adjoint Hamiltonian $H$ with $H\Omega=0$ and its spectral decomposition.
The pure-glue gap is the conditional statement
\begin{equation}\label{eq:annals-yang-mills-gap}
 \Delta_{\rm YM}=\inf\bigl(\operatorname{Spec}(H)\setminus\{0\}\bigr)>0.
\end{equation}
Finite-volume transfer gaps and reflection positivity do not imply this
uniform continuum inequality. The four-dimensional nonperturbative
Yang--Mills mass-gap problem remains open; this paper does not claim to
prove it.

\begin{proposition}[Conditional gap from reconstructed Euclidean decay]
\label{prop:conditional-euclidean-gap}
Suppose that gauge-invariant continuum Schwinger functions satisfy the full
reconstruction hypotheses and give a nontrivial physical Hilbert space
\(\mathcal H_{\mathrm{phys}}\), a normalized vacuum \(\Omega\), and a
nonnegative self-adjoint Hamiltonian \(H\).  Assume that
\(\ker H=\operatorname{span}\{\Omega\}\).  Let \(\mathcal D_0\) be a
set of centered gauge-invariant observable states whose linear span is
dense in \(\Omega^\perp\).  Assume that an independently established
Euclidean correlation estimate supplies \(\Delta_0>0\) such that, for
every \(\psi\in\mathcal D_0\), there is a finite \(C_\psi\) with
\begin{equation}
\label{eq:conditional-euclidean-decay}
 0\le\langle\psi,e^{-tH}\psi\rangle
       \le C_\psi e^{-\Delta_0t},
 \qquad t\ge0 .
\end{equation}
Then
\begin{equation}
\label{eq:conditional-physical-gap}
 \operatorname{Spec}(H)\subset\{0\}\cup[\Delta_0,\infty),
 \qquad \Delta_{\mathrm{YM}}\ge\Delta_0>0
\end{equation}
when this reconstructed theory is the declared pure Yang--Mills theory.
The time \(t\) is physical Euclidean time in the reconstructed semigroup,
not the auxiliary stochastic relaxation time.  The scale \(\Delta_0\)
therefore has energy units in the convention \(\hbar=c=1\).
\end{proposition}

\begin{proof}
Let \(E_H\) be the spectral measure of \(H\), and set
\(\mu_\psi(B)=\langle\psi,E_H(B)\psi\rangle\).  Self-adjointness and
nonnegativity give
\begin{equation}
\label{eq:conditional-gap-spectral-integral}
 \langle\psi,e^{-tH}\psi\rangle
   =\int_{[0,\infty)}e^{-t\lambda}\,\dd\mu_\psi(\lambda).
\end{equation}
Centeredness and vacuum uniqueness give \(\mu_\psi(\{0\})=0\).
Fix \(0<\varepsilon<\Delta_0\).  If
\(b_\varepsilon:=\mu_\psi((0,\Delta_0-\varepsilon])>0\), then
\eqref{eq:conditional-gap-spectral-integral} implies
\begin{equation}
\label{eq:conditional-gap-contradiction}
 b_\varepsilon e^{-(\Delta_0-\varepsilon)t}
 \le\langle\psi,e^{-tH}\psi\rangle
 \le C_\psi e^{-\Delta_0t},
 \qquad b_\varepsilon\le C_\psi e^{-\varepsilon t}.
\end{equation}
Letting \(t\to\infty\) contradicts \(b_\varepsilon>0\).  Taking a
countable sequence \(\varepsilon\downarrow0\) therefore gives
\(\mu_\psi((0,\Delta_0))=0\), or equivalently
\(E_H((0,\Delta_0))\psi=0\), for every \(\psi\in\mathcal D_0\).
This spectral projection is bounded and hence annihilates the closure of
their linear span, namely \(\Omega^\perp\).  It also annihilates
\(\Omega\).  Thus the projection is zero on the whole physical Hilbert
space.  The spectral theorem excludes spectrum in \((0,\Delta_0)\),
which proves \eqref{eq:conditional-physical-gap}.
\end{proof}

A sufficient regulated input for
\eqref{eq:conditional-euclidean-decay} would be convergence of the
connected gauge-invariant transfer correlations at fixed physical time,
together with bounds \(C_\psi e^{-\Delta_0 t_a}\) whose constants and
positive physical scale are independent of the cutoff and volume, where
the allowed lattice times \(t_a\) converge to \(t\).  Positivity and
convergence then pass the bound to the reconstructed correlation.
A cutoff-dependent positive gap is insufficient if it tends to zero;
decay of only one observable is insufficient if the associated states do
not span all physical excitation channels.  Establishing the uniform
decay estimate, the continuum limit, and the vacuum structure in four dimensions remains the nonperturbative Yang--Mills problem. The proposition gives the spectral conclusion conditional on these premises.  It neither proves
a Wilson-loop area law nor identifies an auxiliary control relaxation
rate with a particle mass.

\subsubsection{A control representation of a confinement criterion}
Asymptotic freedom makes the color coupling weak at high energy and short
distance; the confinement problem concerns the low-energy, long-distance
strong-coupling regime.  Neither anomaly cancellation in the \(331\) branch
nor an HJB equation proves confinement.  The gauge-invariant criterion must
first be stated independently of the proposed control interpretation.  In
pure Yang--Mills theory, for rectangular Wilson loops of spatial width \(R\)
and Euclidean duration \(T\), define
\begin{equation}\label{eq:static-potential-wilson-loop}
 V_{\mathrm{stat}}(R)
 :=-\lim_{T\to\infty}\frac1T
 \log\langle W(R,T)\rangle,
 \qquad
 \sigma_{\mathrm{str}}
 :=\liminf_{R\to\infty}\frac{V_{\mathrm{stat}}(R)}{R}.
\end{equation}
An area law has \(\sigma_{\mathrm{str}}>0\).  With dynamical fundamental
matter, string breaking changes the asymptotic Wilson-loop diagnostic, and
one must instead formulate the absence of colored asymptotic states and the
gauge-invariant hadron spectrum.  Chiral symmetry breaking is a further,
logically distinct statement.

There is nevertheless an exact variational identity behind a possible
control-theoretic confinement reformulation.  Let \(P_{a,N}\) be a regulated
reference path law, let \(\theta>0\), and let
\(\mathcal I^+_{R,T}\) be a strictly positive, measurable, gauge-invariant
heavy-source or flux-tube insertion with
\(0<\mathbb E_{P_{a,N}}\mathcal I^+_{R,T}<\infty\).  Put
\(\mathcal O_{R,T}:=-\theta\log\mathcal I^+_{R,T}\).  A Wilson loop is not
assumed to be pointwise positive; its use here would require a separate
reflection-positive heavy-source construction proving equivalence to this
positive insertion.  The Gibbs variational formula gives
\begin{equation}\label{eq:gibbs-control-flux-insertion}
 -\theta\log
 \mathbb E_{P_{a,N}}
 \exp\!\left(-\frac{\mathcal O_{R,T}}{\theta}\right)
 =
 \inf_{Q\ll P_{a,N}}
 \left\{
  \mathbb E_Q\mathcal O_{R,T}
  +\theta D_{\mathrm{KL}}(Q\Vert P_{a,N})
 \right\}.
\end{equation}
Indeed, if
\[
 \frac{\dd Q_*}{\dd P_{a,N}}
 =\frac{\exp(-\mathcal O_{R,T}/\theta)}
 {\mathbb E_{P_{a,N}}\exp(-\mathcal O_{R,T}/\theta)},
\]
then the right-hand side of \eqref{eq:gibbs-control-flux-insertion} differs
from its left-hand side by
\(\theta D_{\mathrm{KL}}(Q\Vert Q_*)\geq0\).
For a class \(\mathcal Q^{\mathrm G}_{a,N}\) of laws generated by admissible
Follmer/Girsanov drifts satisfying the range, true-martingale, and uniqueness
hypotheses, one has
\begin{equation}\label{eq:gibbs-control-admissible-subset}
 \inf_{Q\in\mathcal Q^{\mathrm G}_{a,N}}\{\mathbb E_Q\mathcal O_{R,T}
 +\theta D_{\mathrm{KL}}(Q\Vert P_{a,N})\}
 \geq
 -\theta\log\mathbb E_{P_{a,N}}e^{-\mathcal O_{R,T}/\theta},
\end{equation}
with equality only when the exponentially tilted law \(Q_*\) is itself
realizable by such a drift.  Thus a positive area-order lower bound for the
optimized admissible energy-plus-information cost is a separate criterion.
For the volume-dependent regulator, define the admissible finite-regulator
cost density by
\begin{equation}\label{eq:control-confinement-cost}
 \mathcal C_{a,N,V}(R,T):=
 \inf_{Q\in\mathcal Q^{\mathrm G}_{a,N,V}}
 \left\{\mathbb E_Q\mathcal O_{R,T}
 +\theta D_{\mathrm{KL}}(Q\Vert P_{a,N,V})\right\}.
\end{equation}
The precise area-order obstruction is then
\begin{equation}\label{eq:control-confinement-obstruction}
 \liminf_{R\to\infty}\liminf_{T\to\infty}
 \liminf_{\mathfrak R=(a,N,V)\to(0,\infty,\infty)}
 \frac{\mathcal C_{\mathfrak R}(R,T)}{RT}
 \geq\sigma_{\mathrm{ctrl}}>0 .
\end{equation}
would be a precise control obstruction to maintaining a separated color-flux
history at subarea cost.  The regulator symbol \(\mathfrak R\) denotes a
declared cofinal continuum and infinite-volume net; it is not an undefined
simultaneous limit.  To identify the resulting free-energy density with the
physical string tension, the positive insertion must be proved equivalent to
the Wilson-loop or heavy-source observable, including the normalization by
\(\theta\), and the limits must exist in the stated order while gauge,
reflection-positivity, and continuum conditions survive.  Degeneration
of an information filtration by itself implies none of these facts and cannot
force a colored trajectory to become a singlet.  Equation
\eqref{eq:control-confinement-obstruction} is therefore a mathematically
testable completion criterion, not a claimed solution of confinement or the
Yang--Mills mass-gap problem.

The inertial--gravitational interface is also conditional: with a covariant
renormalized action, define
\begin{equation}\label{eq:annals-stress-ward-interface}
 T_{\mu\nu}=-\frac{2}{\sqrt{-g}}\frac{\delta S_{\rm m}}{\delta g^{\mu\nu}},
 \qquad \nabla^{\mu}T_{\mu\nu}=0.
\end{equation}
Common metric coupling, anomaly-free Ward identities, and controlled
nonminimal terms then identify pole rest energy with the zero-momentum
gravitational form factor and the integrated rest energy.  There is no
independent pointwise stress-tensor mass.  All loop and threshold corrections
require a declared regulator,
renormalization scheme, RG flow, counterterms, and matching of
renormalized gauge-invariant Green functions.
\section{Nonequilibrium thermodynamics and regulated turbulence}\label{sec:ten-nonequilibrium}

\subsection{Nonequilibrium thermodynamics and a regulated turbulence branch}
\label{sec:grand_nonequilibrium_turbulence}

The equilibrium construction developed above has a nonequilibrium extension.
The pathwise control problem, the law of the controlled process, and the
hydrodynamic projection of that law are distinct mathematical objects.  A
minimum of a path cost does not by itself imply convergence to equilibrium,
and a nonzero drift and diffusion do not by themselves define turbulence.  We
therefore begin with a finite lattice and finite Galerkin regulator.

\subsection{A common finite-regulator data package}
\label{subsec:grand_data_package}

In this section all displayed regulator variables are numerical quantities
in fixed state, energy, and stochastic-time units. More precisely, they are
the barred quantities of Appendix~\ref{app:dimensions}, with bars suppressed:
\(x_i=X_i/x_{i,\rm ref}\), \(t=t_{\rm s}/t_{\rm ref}\),
\(E=E_{\rm dim}/E_{\rm ref}\), and
\(\theta=\theta_{\rm dim}/E_{\rm ref}\). The state scales are positive
and constant. Mobilities, transport operators, control maps, observations,
and target generators are transformed at the same time, as in
\eqref{eq:units-mobility-transform}--\eqref{eq:units-generator-transform}.
Thus the displayed running and terminal costs below are dimensionless.
Restoring the reference units does not change the admissible optimization
problem when all its data, initial laws, and endpoint conditions are
transformed together. The regulator time \(t_{\rm s}\) is not identified
with Lorentzian or laboratory time by this choice of units.

Fix a lattice spacing \(a>0\), a finite Galerkin rank \(N\), a gauge slice (or
a finite gauge quotient), and a compact time interval \([0,T]\).  Let
\(\mathcal X_{a,N}\) be the resulting finite-dimensional physical configuration
space.  It contains the regulated metric, internal connections, matter, and
scalar modes.  The velocity variable used below is not an additional
coordinate: it is the derived projection
\(U^N=\Pi_{\mathrm{NS}}^{a,N}(X)\).  A concrete model must derive this map
from its conserved currents or fluid observables and prevent double counting
of the underlying matter coordinates.  The probability
density \(\rho_t\) is a density on \(\mathcal X_{a,N}\), not an additional
spacetime field.  Let \(\nu_{a,N}\) be a strictly positive reference measure
and let \(E,s\in C^2(\mathcal X_{a,N})\), where \(s\) is dimensionless.
For the remainder of the equilibrium and entropy calculation, write
\(m=m_{a,N}\) for its coordinate density and assume \(\theta>0\).  The deterministic case
\(\theta=0\) is a separate zero-noise limit and is not covered by the
normalized Gibbs density below.

More precisely, in a regulator chart we write
\begin{equation}
 \label{eq:grand-density-convention}
 \nu_{a,N}(\dd x)=m_{a,N}(x)\,\dd x,
 \qquad
 \rho_t^u=\frac{\dd\mu_t^u}{\dd x},
 \qquad
 p_t^u=\frac{\dd\mu_t^u}{\dd\nu_{a,N}}
       =\frac{\rho_t^u}{m_{a,N}}.
\end{equation}
Thus \(\rho_t^u\) always means the coordinate-volume density of the
controlled law, whereas \(p_t^u\) is its density relative to the reference
measure.  With \(p_\theta:=\pi_\theta/m_{a,N}\), this convention makes
\(\nabla\log(\rho_t^u/\pi_\theta)
=\nabla\log(p_t^u/p_\theta)\) and prevents a change of reference density from
being mistaken for a thermodynamic force.

The coordinate content of a regulated state is inherited from
\eqref{eq:complete_state}.  More explicitly, after choosing the local Cartan
splitting in \eqref{eq:master_connection}, we may display it as
\begin{equation}
 \label{eq:grand-regulated-master-state}
 x=(\mathbb A,\Psi,\Phi_H,\sigma,\chi)
   \equiv(e,\omega,A,\Psi,\Phi_H,\sigma,\chi)\in\mathcal X_{a,N}.
\end{equation}
Here \(\Psi\) is reserved for the matter multiplet, \(\Phi_H\) for the scalar
order parameter, \(\sigma\) for the shared scalar, and \(\chi\) for the
information-state coordinate.  In particular, the terminal cost below is not
denoted by \(\Psi\).  The density \(\rho_t\) is the law of \(X_t\) relative to
the declared coordinate volume; it is constrained by the forward equation and
is not an independent spacetime field.

For the baseline control problem, fix a continuous running cost
\(\ell_{\mathrm{cl}}^E:\mathcal X_{a,N}\to\mathbb R\) and a terminal cost
\(\Gcal_{a,N}^{\mathrm{term},0}:\mathcal X_{a,N}\to\mathbb R\), both bounded
below and integrable under every admissible controlled law.  For the ergodic
quadratic-control specialization, fix a control-space operator
\begin{equation}\label{eq:grand-control-weight-definition}
 \mathcal R_{\mathrm u}
 =\mathcal R_{\mathrm u}^{*}\succ0 .
\end{equation}
The subscript distinguishes this cost weight from the matter-representation
datum \(\mathcal R\) used earlier.  Existence of a finite ergodic value will
additionally require recurrence and uniform integrability; it is not implied
by these definitions.

Let \(\mathbb L(x)\) and \(\mathbb M(x)\) satisfy
\begin{equation}
 \label{eq:grand-LM-structure}
 \mathbb L(x)^\mathsf T=-\mathbb L(x),
 \qquad
 \mathbb M(x)^\mathsf T=\mathbb M(x)\succeq0 .
\end{equation}
Algebraic skewness \(\mathbb L^{\mathsf T}=-\mathbb L\) alone does not make
the induced transport generator anti-self-adjoint in the equilibrium
\(L^2\)-space.  The terminology in the next display follows the operator
decomposition \eqref{eq:generator-symmetric-antisymmetric-split} only after
the invariant-density, boundary, and parity conditions in
\eqref{eq:grand-reversible-invariance}--\eqref{eq:grand-reversible-boundary}
have been imposed.  The \(\mathbb M\)-sector carries the
fluctuation--dissipation current.  Statistical reversibility of the complete
stationary process still requires
\eqref{eq:generalized-detailed-balance}; it is not inferred merely from either
label.
Define
\begin{equation}
 \label{eq:grand-reversible-irreversible-drift}
 b_{\mathrm{rev}}=\mathbb L\nabla E,
 \qquad
 b_{\mathrm{irr}}=\mathbb M(\theta\nabla s-\nabla E)
             +\theta\beta_m,
 \qquad
 \beta_{m,i}:=m^{-1}\partial_j(m\mathbb M_{ij}).
\end{equation}
An external force \(f_{\mathrm{ext}}\) and the control operator
\(\mathbb B_{0,a,N}\) are added separately.  We do not denote the latter by
\(\mathbb G\), because \(\mathbb G\) already denotes the positive field-space
metric.  The unified regulated stochastic equation is
\begin{equation}
 \label{eq:grand-regulated-sde}
 \mathrm dX_t
 =\Bigl[b_{\mathrm{rev}}(X_t)+b_{\mathrm{irr}}(X_t)
       +f_{\mathrm{ext}}(X_t)+\mathbb B_{0,a,N}(X_t)u_t\Bigr]\mathrm dt
   +\sqrt{2\theta\,\mathbb M(X_t)}\,\mathrm dW_t .
\end{equation}
Here \(W_t\) is a standard finite-dimensional Wiener process.  In an
infinite-dimensional version one must specify whether \(W\) is cylindrical or
a \(Q\)-Wiener process and impose the corresponding Cameron--Martin and
trace-class conditions.  The two conventions must not be combined by
inserting a covariance square root twice.
For later linearization, abbreviate
\begin{equation}
 \label{eq:grand-drift-diffusion-abbreviation}
 b^u(t,x):=b_{\mathrm{rev}}(x)+b_{\mathrm{irr}}(x)
 +f_{\mathrm{ext}}(x)+\mathbb B_{0,a,N}(x)u(t,x),
 \qquad
 B(x):=\sqrt{2\theta\mathbb M(x)}.
\end{equation}

The following are GENERIC-inspired degeneracy conditions
\cite{GrmelaOttinger1997}:
\begin{equation}
 \label{eq:grand-degeneracy}
 \mathbb L\nabla s=0,
 \qquad
 \mathbb M\nabla E=0,
\end{equation}
when the state space includes the heat reservoir needed for total-energy
conservation.  In a reduced fluid model the heat reservoir is omitted from the
displayed state, so the reduced kinetic energy is allowed to decrease.  To
restore a closed energy balance one must enlarge the state by an explicit heat
variable; viscous loss of kinetic energy is then the gain of the reservoir
energy.  Adding that variable is an extension of the model, not a replacement
of the degeneracy condition by a new identity.
They are not, by themselves, a complete GENERIC structure.  For that stronger
statement the bracket
\(\{F,G\}_{\mathbb L}:=\nabla F\cdot\mathbb L\nabla G\)
must also satisfy the Jacobi identity on a declared algebra and common domain,
and the \(\mathbb M\)-bracket must satisfy its stated symmetry, positivity, and
domain requirements.  The finite-regulator results below use only the displayed
skewness, positivity, and degeneracy identities.

\subsection{Why the variational and dissipative descriptions are compatible}
\label{subsec:variational-dissipative-compatibility}
An ordinary time-translation-invariant action for a closed set of mechanical
variables produces a conservative Euler--Lagrange equation and a Noether
energy.  A positive local viscosity term cannot be obtained by simply varying
the same single-field conservative action: under the usual boundary
conditions, the resulting energy balance has no strictly negative production
term.  This is the familiar reason that a phenomenological dissipative system
requires either a reservoir, a doubled or history-dependent action, or a
statistical path-space formulation.

Two logical qualifications prevent a common overstatement of this argument.
The stationary-action principle does not itself require time-translation
symmetry: Noether's energy balance follows only when the action, its boundary
conditions, and all external data are invariant under that symmetry.  Likewise,
an ordinary Hamiltonian description is reversible only after the time-reversal
parities of the variables have been specified.  A finite-dimensional
time-independent Hamiltonian flow preserves its symplectic volume, but a
Hamiltonian description enlarged by reservoir variables can project to a
dissipative reduced equation.  The obstruction addressed here is therefore the
use of a \emph{single, local, conservative, resolved-field action} as a complete
description of viscosity; it is not a no-go theorem for every variational or
Hamiltonian representation of a dissipative system.

The Hamiltonian appearing in stochastic control is a different object from
the canonical Hamiltonian of a time-translation-invariant mechanical action.
For a controlled diffusion it is the dynamic-programming operator
\begin{equation}\label{eq:hjb-control-hamiltonian-distinction}
 \mathscr H_{\mathrm{HJB}}(x,p,X)
 :=\inf_{u\in\mathcal U}
 \left\{\bigl[b(x)+B(x)u\bigr]\!\cdot p
 +\theta\operatorname{Tr}\!\bigl(\mathbb M(x)X\bigr)
 +\ell(x,u)\right\}.
\end{equation}
It is not a conserved energy and it is not the Noether charge associated with
time translations.  The HJB equation is oriented by a terminal or asymptotic
value condition, while the controlled path law is oriented by the chosen
forward filtration.  A nonzero HJB direction therefore does not contradict a
conservative Noether identity for a closed enlarged system.  Physical
irreversibility enters only after comparing the forward and parity-corrected
reverse path laws, as in \eqref{eq:path-arrow-relative-entropy}; the HJB
formalism by itself does not assert that this relative entropy is positive.

The present construction uses the third description while retaining the first
one for the reversible sector.  With the notation above, the drift separates
as
\begin{equation}\label{eq:variational-dissipative-drift-split}
 \mathbb B=\underbrace{\mathbb L\nabla E}_{\text{conservative transport}}
 +\underbrace{\mathbb M(\theta\nabla s-\nabla E)
 +\theta\beta_m}_{\text{reversible-measure-corrected dissipation}}
 +\underbrace{f_{\mathrm{ext}}+\mathbb B_{0,a,N}u}_{\text{drive and control}}.
\end{equation}
Several qualifications are essential for this interpretation.  For a diffusion
with coordinate density \(\rho\), the probability current is componentwise
\begin{equation}\label{eq:current-componentwise-qualification}
 J_i[\rho]=b_i^u\rho-\frac12\partial_j\bigl[(\sigma\sigma^{\mathsf T})_{ij}\rho\bigr].
\end{equation}
The condition \(\nabla\!\cdot J=0\) is only stationarity.  A stationary process
may have a nonzero solenoidal current and still satisfy detailed balance in a
parity-corrected conservative sector.  Nonnegative entropy production is
obtained from the forward/reverse path-law relative entropy, or from the
irreversible part of the current after the parity, boundary, absolute
continuity, and fluctuation--dissipation hypotheses have been imposed.  It
does not follow from a nonzero current or from a nonzero diffusion coefficient
alone.

The ergodic control objective is rigorously written as a limsup unless the
long-time limit is proved:
\begin{equation}\label{eq:ergodic-cost-qualified}
 \lambda(u):=\limsup_{T\to\infty}\frac1T
 \mathbb E^{\mathbb P^u}\!\int_0^T\ell(X_t,u_t)\,\mathrm dt .
\end{equation}
Under recurrence, integrability, comparison, and a sufficiently regular value
function, dynamic programming yields the stationary HJB equation
\begin{equation}\label{eq:ergodic-hjb-qualified}
 -\lambda_*+\inf_{u\in\mathcal U}\left\{
 \ell(x,u)+b^u(x)\!\cdot\nabla V(x)
 +\theta\operatorname{Tr}\bigl(\mathbb M(x)D^2V(x)\bigr)\right\}=0.
\end{equation}
The pointwise minimizer is an optimal feedback only when it is measurable,
admissible, attained, and compatible with the martingale problem.  The
gradient \(\nabla V\) is a value-function sensitivity (a costate in the
dynamic-programming sense); it is not automatically a physical force.

The relation with a most-probable path is conditional.  In a small-noise
scaling in which a Freidlin--Wentzell or Onsager--Machlup principle has been
proved, minimizers of the corresponding rate functional describe the dominant
path asymptotics.  An expected running-cost problem and a small-noise
large-deviation problem are different optimization problems unless their
scaling and admissible classes are explicitly identified.

The antisymmetric part is the Hamiltonian-type response and is the part to
which the ordinary Noether argument applies.  The symmetric mobility part is
paired with the noise covariance \(2\theta\mathbb M\).  The forward and
backward path laws then differ by a relative entropy whose density is the
quadratic irreversible-current norm proved in
\eqref{eq:path-entropy-production-rate}.  This entropy production is a
property of the stochastic law and its reservoir bookkeeping; it is not a
claim that the conservative Euler--Lagrange equation has acquired a preferred
time direction.

For the enlarged state containing the reservoir, the degeneracy condition
\(\mathbb M\nabla E=0\) gives exact conservation of the total energy on each
finite regulator energy leaf.  The apparent loss of kinetic energy in a
resolved subsystem is the compensating gain of unresolved or reservoir modes.
After projection, the finite Galerkin equation contains the effective term
\(-\nu_{\mathrm v}A_NU^N\), and its It\^o identity
\eqref{eq:grand-ns-ito-energy} has the negative viscous contribution and the
positive stochastic injection term.  Thus the framework resolves the logical
conflict at the level of bookkeeping: conservative symmetry belongs to the
closed enlarged dynamics, whereas irreversible dissipation belongs to the
reduced path law.

The coefficient \(\nu_{\mathrm v}\), however, is not fixed by the algebraic
split alone.  A derivation from the microscopic master action must identify the
resolved projection, the memory kernel, and the noise covariance, and then
prove a controlled short-memory limit of
\eqref{eq:ns-mori-zwanzig-target}.  The generalized Langevin fluctuation--
dissipation relation \eqref{eq:ns-green-kubo-target} constrains the noise and
memory together; a transport coefficient additionally requires the appropriate
stress autocorrelation Green--Kubo formula.  Consequently, the paper proves
the finite-regulator dissipative identities and states the precise matching
problem for deriving physical viscosity, while a direct derivation of the
universal turbulent closure from the bare conservative action remains an open
completion condition.

For the closed enlarged system with \(f_{\mathrm{ext}}=u=0\), these
conditions and the It\^o reference correction imply
\begin{equation}\label{eq:grand-pathwise-energy-leaves}
 \dd E(X_t)=0\quad\text{almost surely}.
\end{equation}
Indeed, skewness removes
\(\langle\nabla E,\mathbb L\nabla E\rangle\), degeneracy removes the
\(\mathbb M\)-drift and martingale terms, and differentiating
\(\mathbb M\nabla E=0\) cancels the It\^o Hessian term against
\(\theta\beta_m\cdot\nabla E\).  The full state space therefore decomposes
into invariant energy leaves.  On a regular leaf \(E=E_0\), the natural
conditional equilibrium has the formal coarea notation
\begin{equation}\label{eq:grand-microcanonical-leaf-law}
 \pi_{E_0}(\dd x)
 =Z_{E_0}^{-1}m(x)e^{s(x)}
   \delta(E(x)-E_0)\,\dd x ,
\end{equation}
interpreted as the induced surface measure with its coarea factor.  The
canonical density below is a mixture of such leaf measures and is not
generally unique for the closed dynamics.  Ergodicity claims must therefore
be leafwise.  A subsystem obtains a canonical law from an open or enlarged
reservoir construction, not from exact total-energy degeneracy plus
full-space irreducibility.

\begin{definition}[Baseline quadratic path--entropy objective]
\label{def:grand-objective}
Let \(\mathbb P^0\) be the path law of \eqref{eq:grand-regulated-sde} with
\(u=0\), and let \(\mathbb P^u\) be the controlled path law.  The baseline
quadratic finite-regulator objective is
\begin{equation}
 \label{eq:grand-path-objective}
 \mathscr J_{a,N,T}(u)
 :=\mathbb E^{\mathbb P^u}
 \left[
 \int_0^T\ell_{\mathrm{cl}}^{E}(X_t)\,\mathrm dt
 +\Gcal_{a,N}^{\mathrm{term},0}(X_T)
 \right]
 +\theta\,D_{\mathrm{KL}}(\mathbb P^u\,\|\,\mathbb P^0).
\end{equation}
The running cost contains the regulated Euclidean geometric, gauge, matter,
and hydrodynamic contributions. The terminal cost specifies the endpoint
objective, and the KL term measures departure from the reference path law.
In dimensional stochastic time these quantities are restored as
\begin{equation}\label{eq:units-baseline-restoration}
 \ell_{\rm dim}=\frac{E_{\rm ref}}{t_{\rm ref}}\ell_{\mathrm{cl}}^E,
 \qquad
 G_{\rm dim}=E_{\rm ref}\Gcal_{a,N}^{\mathrm{term},0},
 \qquad J_{\rm dim}=E_{\rm ref}\mathscr J_{a,N,T}.
\end{equation}
Consequently the running cost has energy per unit stochastic time, while
the terminal cost and \(\theta_{\rm dim}D_{\rm KL}\) have energy units.
A geometric energy inserted into a running cost requires a declared rate
factor. Changing that factor while leaving the terminal and KL weights
fixed changes the model; it is not a change of units.
\end{definition}

\subsection{A genuinely joint nonlinear objective}
\label{subsec:grand-joint-objective}

The geometric antecedent of the construction is the one-norm master action
\eqref{eq:master_action}; its entries are components of one extended curvature,
not separately postulated sector actions.  Its path-space antecedent is the
single inverse-mobility norm in \eqref{eq:unified_cost}.  Definition~
\ref{def:grand-objective} is retained because it is the convenient quadratic
relative-entropy representation for the proved control identities.  It is not
used as the definition of the stronger joint objective below, and its explicit
KL term is not added a second time.

Let \(\mathscr D_{a,N}\) be a declared open set of strictly positive normalized
\(C^2\) densities on \(\mathcal X_{a,N}\).  On a noncompact regulator chart,
the same notation denotes a weighted Sobolev class with the decay needed for
all integrations by parts.  If a density does not have a well-defined finite
score, the objective below is assigned the extended value \(+\infty\).  The
regulator maps the extended master curvature to a finite vector
\(\mathbf F_{\mathrm M}^{\mathrm{ext},a,N}(x)\).  Introduce the finite direct
sum
\begin{equation}
 \label{eq:grand-residual-space}
 \mathscr R_{a,N}
 :=\mathscr R_{\mathrm F}\oplus\mathscr R_{\mathrm u}
   \oplus\mathscr R_{\mathrm{th}}\oplus\mathscr R_{\mathrm{NS}},
\end{equation}
where every summand, its inner product, and its transformation law are part of
the finite-regulator data.

Fix positive reference scales
\((\ell_{\mathrm F},\ell_{\mathrm u},\ell_{\mathrm{th}},\ell_{\mathrm{NS}})\)
with the dimensions of the four channels.  Let
\(F_1,\ldots,F_m\in C_b^2(H_N)\) be a declared family of hydrodynamic test
functions.  Write \(\mathcal L_{a,N}^u\) for the generator of
\eqref{eq:grand-regulated-sde} under a deterministic Markov feedback
\(u=u(t,x)\), and let \(\mathcal L_N^{\mathrm{NS}}\) be
\eqref{eq:grand-ns-generator}.  The controlled finite-test projection defect is
\begin{equation}
 \label{eq:grand-ns-residual-vector}
 r_{{\mathrm{NS}},\alpha}^{a,N;u}(t,x)
 :={\mathcal L}_{a,N}^{u}
       (F_\alpha\circ\Pi_{\mathrm{NS}}^{a,N})(x) -\mathcal L_N^{\mathrm{NS}}F_\alpha
       \bigl(\Pi_{\mathrm{NS}}^{a,N}(x)\bigr),
 \qquad 1\leq\alpha\leq m .
\end{equation}
The reference defect is \(\mathbf r_{\mathrm{NS}}^{a,N;0}\).  Since the
control changes only the drift,
\begin{equation}
 \label{eq:grand-controlled-ns-defect}
 r_{{\mathrm{NS}},\alpha}^{a,N;u}
 =r_{{\mathrm{NS}},\alpha}^{a,N;0}
 +\left\langle\mathbb B_{0,a,N}u,
   \nabla(F_\alpha\circ\Pi_{\mathrm{NS}}^{a,N})\right\rangle .
\end{equation}
Thus the controlled defect must be used when the projected controlled law is
being compared with Navier--Stokes; the reference defect is used only for the
uncontrolled branch.  Vanishing for a finite test family means finite weak
generator matching.  Equality of generators, and hence equality of laws,
requires a determining core together with well-posedness of both martingale
problems.

\begin{proposition}[Coordinate identification of a projected diffusion]
\label{prop:grand-coordinate-identification}
Fix a regulator and a deterministic Markov control.  In a Euclidean chart,
let the nonexplosive mother diffusion have generator
\(\mathcal L_t=b_t\cdot\nabla+\tfrac12 a_t:D^2\), with
\(a_t=\Sigma_t\Sigma_t^{\mathsf T}\), and let
\(\Pi:\mathcal X_{a,N}\to\R^d\) be \(C^2\).  Define
\begin{equation}\label{eq:grand-projection-coefficients}
\begin{aligned}
 c_i(t,x)&=\mathcal L_t\Pi_i(x),\\
 A_{ij}(t,x)&=\mathcal L_t(\Pi_i\Pi_j)(x)
              -\Pi_i(x)c_j(t,x)-\Pi_j(x)c_i(t,x)\\
 &=\nabla\Pi_i(x)^{\mathsf T}a_t(x)\nabla\Pi_j(x).
\end{aligned}
\end{equation}
Suppose \(c(t,x)=\beta(t,\Pi(x))\) and
\(A(t,x)=\mathsf a(t,\Pi(x))\), where the target diffusion with generator
\(\mathcal K_t=\beta\cdot\nabla+\tfrac12\mathsf a:D^2\)
has a well-posed, nonexplosive martingale problem.  Then \(\Pi(X_t)\)
has the target law with the projected initial distribution.  Conversely,
pointwise generator matching on the coordinate and quadratic tests
\(y_i\) and \(y_iy_j\), \(1\leq i\leq j\leq d\), implies these
coefficient equalities.  The tests are understood locally, with stopping
and smooth bounded extensions where an unbounded test is not in the global
generator domain.
\end{proposition}

\begin{proof}
The product rule for a second-order generator gives
\(\mathcal L_t(fg)=f\mathcal L_tg+g\mathcal L_tf+
\nabla f^{\mathsf T}a_t\nabla g\), proving
\eqref{eq:grand-projection-coefficients}.  For \(y=\Pi(x)\), the
ordinary chain rule for first and second derivatives gives
\begin{equation}\label{eq:grand-projected-chain-rule}
 \mathcal L_t(F\circ\Pi)(x)
 =c(t,x)\cdot\nabla F(y)+\tfrac12 A(t,x):D^2F(y).
\end{equation}
Indeed, its second derivative is
\begin{equation}\label{eq:grand-projection-second-derivative}
 D^2(F\circ\Pi)
 =\sum_i(\partial_iF)D^2\Pi_i
  +\sum_{ij}(\partial_{ij}F)
                \nabla\Pi_i\nabla\Pi_j^{\mathsf T}.
\end{equation}
The first contribution is already included in \(c\); omitting it would
lose the It\^o correction for a nonlinear projection.

For a compactly supported smooth \(F\), It\^o's formula, localized on
exhausting compact sets, now shows that
\(F(\Pi(X_t))-F(\Pi(X_0))-
\int_0^t\mathcal K_sF(\Pi(X_s))\,\dd s\) is a local martingale.
The projected process therefore solves the target martingale problem;
well-posedness identifies its law.  No prior Markov property of the
projection is assumed.  The coefficient descent through \(\Pi\) is the
step that closes its dynamics.  For the converse, coordinate tests
identify \(c_i\).  Subtracting the two first-order product terms from
each quadratic test then identifies \(A_{ij}\).  Localization removes
the need to assume global integrability of polynomial tests.
\end{proof}

\begin{remark}[Quantitative projection error]
\label{rem:grand-projection-error}
When exact matching fails, define \(r_i=c_i-\beta_i(t,y)\) and
\(r_{ij}=\mathcal L_t(\Pi_i\Pi_j)-
\mathcal K_t(y_iy_j)\), with \(y=\Pi(x)\).  The diffusion defect is
\begin{equation}\label{eq:grand-projection-diffusion-defect}
 \delta A_{ij}:=A_{ij}-\mathsf a_{ij}(t,y)
 =r_{ij}-y_i r_j-y_j r_i.
\end{equation}
Thus quadratic-test errors are not themselves covariance errors when the
drift also mismatches.  Equation~\eqref{eq:grand-projected-chain-rule}
implies the pointwise bound
\begin{equation}\label{eq:grand-projection-error-bound}
 \bigl|\mathcal L_t(F\circ\Pi)-\mathcal K_tF(y)\bigr|
 \leq |r|\,|\nabla F(y)|
       +\tfrac12\|\delta A\|_{\mathrm F}\|D^2F(y)\|_{\mathrm F},
\end{equation}
where \(\|\cdot\|_{\mathrm F}\) denotes the Frobenius norm in the fixed
finite-dimensional coordinates.  To turn this into an observable error,
let \(v(s,y)=\E[F(Y_t)\mid Y_s=y]\) solve the target backward equation
\(\partial_sv+\mathcal K_sv=0\), with \(v(t,\cdot)=F\).
Assume \(v\in C^{1,2}\),
\(\sup|\nabla v|\leq K_1\), \(\sup\|D^2v\|_{\mathrm F}\leq K_2\),
and the integrability needed to remove stopping in It\^o's formula.
For matching projected initial laws,
\begin{equation}\label{eq:grand-projection-weak-error}
\begin{aligned}
 \bigl|\E F(\Pi(X_t))-\E F(Y_t)\bigr|
 &\leq\int_0^t\left[
 K_1\E|r(s,X_s)|\right.\\
 &\hspace{24mm}\left.
 +\tfrac12 K_2\E\|\delta A(s,X_s)\|_{\mathrm F}\right]\dd s.
\end{aligned}
\end{equation}
This follows by applying It\^o's formula to \(v(s,\Pi(X_s))\),
subtracting its initial expectation, and using the backward equation.
The derivative bounds and the mismatch norms are additional quantitative
inputs, not consequences of testing a few arbitrary observables.

The special coordinate family identifies a local second-order diffusion
only because its differential form and coefficient descent are specified.
An arbitrary finite family in \eqref{eq:grand-ns-residual-vector} does not
have that property.  Nor does identifying a declared Navier--Stokes target
derive its viscosity, forcing, or physical clock from microscopic data.
For hydrodynamic use, the projected drift and covariance must first be
calculated independently; the formulas above then provide a precise
comparison and, when their bounds hold, a finite-time observable estimate.
\end{remark}

For \(\rho\in\mathscr D_{a,N}\), define the joint channel vector
\begin{equation}
 \label{eq:grand-joint-residual}
 \mathfrak R_{a,N}(t,x,\rho,u)
 :=
 \begin{pmatrix}
  \ell_{\mathrm F}^{-1}\mathbf F_{\mathrm M}^{\mathrm{ext},a,N}(x)\\[1mm]
  \ell_{\mathrm u}^{-1}\mathbb B_{0,a,N}(x)u(t,x)\\[1mm]
  \ell_{\mathrm{th}}^{-1}\nabla_x
       \log\!\left(\rho(x)/\pi_\theta(x)\right)\\[1mm]
  \ell_{\mathrm{NS}}^{-1}\mathbf r_{\mathrm{NS}}^{a,N;u}(t,x)
 \end{pmatrix}.
\end{equation}
The first entry is the regulated master-curvature channel, the second is the
controlled drift displacement, the third is the thermodynamic score relative
to the common Gibbs state, and the fourth is the controlled finite-test
generator defect.  The first entry is not the Euler residual
\(\delta\Scal_{\mathrm M}/\delta\mathbb X\): varying its norm produces the
master Euler equation, whereas setting the curvature entry itself to zero
would impose a generally unwarranted flatness condition.  If a least-squares
equation-residual objective is desired instead, that entry must be replaced by
the regulated Euler tuple \(\mathcal E_{\mathrm M}^{a,N}\) from
\eqref{eq:unified_euler_tuple}; its stationary normal equation can have
nonzero-residual critical points and is therefore a different problem.

Let the joint metric be a map
\begin{equation}
 \label{eq:grand-joint-metric-map}
 \mathbb H_{a,N}:\mathcal X_{a,N}\times\mathscr D_{a,N}
 \longrightarrow\mathcal L_{\mathrm{sa}}(\mathscr R_{a,N}),
 \qquad
 (x,\rho)\longmapsto\mathbb H_{a,N}[x;\rho],
\end{equation}
which is \(C^1\) in \(x\), Frechet differentiable in \(\rho\), measurable in
time when evaluated along a density curve, and uniformly positive:
\begin{equation}
 \label{eq:grand-joint-metric-bounds}
 0<h_-I\preceq\mathbb H_{a,N}[x;\rho]
 \preceq h_+I<\infty .
\end{equation}
Its derivatives are locally bounded on the admissible set.  In the physical
channel decomposition it has the form
\begin{equation}
 \label{eq:grand-joint-metric}
 \mathbb H_{a,N}[x;\rho]=
 \begin{pmatrix}
 H_{\mathrm F}&C_{\mathrm Fu}&C_{\mathrm Fth}&C_{\mathrm FNS}\\
 C_{\mathrm Fu}^{*}&H_{\mathrm u}&C_{\mathrm uth}&C_{\mathrm uNS}\\
 C_{\mathrm Fth}^{*}&C_{\mathrm uth}^{*}&H_{\mathrm{th}}&C_{\mathrm thNS}\\
 C_{\mathrm FNS}^{*}&C_{\mathrm uNS}^{*}&C_{\mathrm thNS}^{*}&H_{\mathrm{NS}}
 \end{pmatrix}.
\end{equation}
Here every block may depend on \([x;\rho]\), and \({}^*\) is the adjoint in
the declared channel pairings.  For real residual spaces it is the transpose.
The blocks must descend to the gauge quotient (or transform equivariantly on a
gauge slice), and a cross block must be an allowed intertwiner between the two
channel representations.  In particular, no invariant pairing between
unrelated simple Lie algebras is inserted merely to manufacture coupling.

A useful uniform Schur criterion makes positivity explicit.  Put
\(D=\operatorname{diag}(H_{\mathrm F},H_{\mathrm u},H_{\mathrm{th}},
H_{\mathrm{NS}})\) and \(C=\mathbb H-D\).  If every diagonal block is
positive and, for some \(\varepsilon_H\in(0,1]\),
\begin{equation}
 \label{eq:grand-joint-schur-condition}
 \left\|D^{-1/2}CD^{-1/2}\right\|
 \leq1-\varepsilon_H,
\end{equation}
then \(\mathbb H\succeq\varepsilon_HD\succ0\).  For two channels this
contains the familiar condition
\begin{equation}
 \label{eq:grand-two-block-schur}
 \left\|H_1^{-1/2}CH_2^{-1/2}\right\|<1
\end{equation}
when both diagonal blocks are positive.  Although an unrestricted unitary
change of basis diagonalizes any finite positive matrix, such a change is not
physically admissible if it mixes the fixed geometric, control,
thermodynamic, and hydrodynamic representations.  Hence a cross block is
called non-removable only relative to sector-preserving, gauge-equivariant,
dimension-preserving changes of variables.

Set
\begin{equation}
 \label{eq:grand-joint-q}
 q_{a,N}(t,x,\rho,u)
 :=\left\langle\mathfrak R_{a,N}(t,x,\rho,u),
 \mathbb H_{a,N}[x;\rho]
 \mathfrak R_{a,N}(t,x,\rho,u)\right\rangle
\end{equation}
and, for \(\kappa\geq0\),
\begin{equation}
 \label{eq:grand-joint-nonlinearity}
 \varphi_\kappa(q):=
 \begin{cases}
  (e^{\kappa q}-1)/(4\kappa),&\kappa>0,\\[1mm]
  q/4,&\kappa=0 .
 \end{cases}
\end{equation}
The reference scales and channel pairings are chosen so that \(q\) is
dimensionless; otherwise \(\kappa\) has the reciprocal dimension of \(q\).
The four channel scales are not all lengths. When components within a
channel have different physical units, the corresponding scale is a
diagonal or block normalization map, equivalently absorbed into the
declared channel pairing. In particular, tests \(F_\alpha\) of different
units require their own observation scales. The precise construction is
given in \eqref{eq:units-channel-normalization}; it also transforms every
cross block. A single scalar scale is sufficient only for an already
commensurate channel.
Let \(\Gcal_{a,N}^{\mathrm{term}}(x,\rho)\) be a lower-bounded terminal cost,
distinct from the matter field \(\Psi\).  On admissible triples satisfying
\eqref{eq:grand-regulated-sde}, \(\rho_t=\rho_t^u\), and the associated
Fokker--Planck equation, define
\begin{equation}
 \label{eq:grand-genuinely-joint-objective}
 \boxed{\begin{aligned}
 \mathfrak J_{\kappa,T}^{a,N}[X,\rho,u]
 &:={\mathbb E}^{\mathbb P^u}\!\left[
  \int_0^T\varphi_\kappa
   \bigl(q_{a,N}(t,X_t,\rho_t,u_t)\bigr)\,\mathrm dt
  +\Gcal_{a,N}^{\mathrm{term}}(X_T,\rho_T)\right]\\
 &=\int_0^T\!\int_{\mathcal X_{a,N}}
   \rho_t(x)\varphi_\kappa(q_{a,N}(t,x,\rho_t,u_t))
   \,\mathrm dx\,\mathrm dt\\
 &\quad+\int_{\mathcal X_{a,N}}
   \rho_T(x)\Gcal_{a,N}^{\mathrm{term}}(x,\rho_T)\,\mathrm dx .
 \end{aligned}}
\end{equation}
The second line is written in a fixed regulator chart with respect to
coordinate volume \(\mathrm dx\). If the declared base measure is
\begin{equation}
 \label{eq:grand-reference-measure-convention}
 \nu_{a,N}(\mathrm dx)=m_{a,N}(x)\,\mathrm dx,
 \qquad p_t=\frac{\rho_t}{m_{a,N}},
 \qquad p_\theta=\frac{\pi_\theta}{m_{a,N}},
\end{equation}
then the invariant form is obtained by replacing \(\rho_t\,\mathrm dx\) with
\(p_t\,\nu_{a,N}\). In particular,
\(\nabla\log(\rho_t/\pi_\theta)=\nabla\log(p_t/p_\theta)\).
The objective is therefore relative to the declared reference measure and
regulator chart; it is not automatically invariant under an arbitrary
nonlinear change of coordinates or a change of quotient measure. If
\(m_{a,N}\), \(\pi_\theta\), or the score reference is varied, their variations
must be included in the first variation.
The time convention is the one fixed in
Section~\ref{subsec:grand_data_package}: \(t=t_{\rm s}/t_{\rm ref}\).
For a positive cost unit \(C_{\rm ref}\), a dimensional version is
\begin{equation}\label{eq:units-joint-restoration}
 J_{\rm joint,dim}=C_{\rm ref}\E^{\mathbb P^u}
 \left[\int_0^{T_{\rm s}}\varphi_\kappa(q_{t_{\rm s}})
       \frac{\dd t_{\rm s}}{t_{\rm ref}}
       +\Gcal_{a,N}^{\mathrm{term}}(X_T,\rho_T)\right],
 \qquad T=T_{\rm s}/t_{\rm ref}.
\end{equation}
The state and law arguments in this expression remain normalized; they
are evaluated at \(t=t_{\rm s}/t_{\rm ref}\). Choosing
\(C_{\rm ref}=E_{\rm ref}\) gives an energy-valued cost. This is a
conversion of the already specified objective, not an additional penalty.
It is independent of the physical-time calibration of the fluid projection.
The variables \(X\), \(\rho\), and \(u\) in this notation are constrained:
\(\rho\) must be the law generated by \(X\) and \(u\).  Treating them as
three independent minimization variables without the forward equation would
define a different and underconstrained problem.

\begin{proposition}[Coercivity and integrability of the joint integrand]
\label{prop:grand-joint-coercivity}
Under \eqref{eq:grand-joint-metric-bounds}, for every admissible channel vector,
\begin{equation}
 \label{eq:grand-joint-coercivity}
 \varphi_\kappa(q)
 \geq\frac{q}{4}
 \geq\frac{h_-}{4}\|\mathfrak R\|_{\mathscr R_{a,N}}^2,
 \qquad
 \varphi_\kappa'(q)=\frac14e^{\kappa q},
 \qquad
 \varphi_\kappa''(q)=\frac\kappa4e^{\kappa q}.
\end{equation}
For \(\kappa=0\), square integrability of the channels and integrability of
the terminal cost make \(\mathfrak J\) finite.  For \(\kappa>0\), finiteness
requires exponential integrability of \(q\).  Differentiation along a given
admissible family \(q^\varepsilon\) additionally requires a domination
condition.  Assume first that \(q_t^\varepsilon\) is differentiable at
zero for \((dt\otimes\mathbb P^u)\)-almost every point, with the path law
fixed in this differentiation.  A sufficient domination condition is the existence of
\(\delta>0\) and an integrable nonnegative envelope \(K_t\) such that, for
\(|\varepsilon|\leq\delta\),
\begin{equation}
 \label{eq:grand-joint-exponential-integrability}
 |q_t^\varepsilon-q_t|\leq|\varepsilon|K_t,
 \qquad
 {\mathbb E}^{\mathbb P^u}\int_0^T
 e^{\kappa(q_t+\delta K_t)}(1+K_t)\,\mathrm dt<\infty .
\end{equation}
This condition is not implied by an ordinary second-moment estimate.
The Lipschitz bound alone does not prove differentiability: the family
\(q^\varepsilon=q+|\varepsilon|\) is a counterexample.  If the path law
also varies, its variation must be included through a justified density
derivative or a common-noise state-sensitivity argument.
\end{proposition}

\begin{proof}
The metric bound gives \(q\geq h_-\|\mathfrak R\|^2\).  For \(q\geq0\),
the elementary inequality \(e^{\kappa q}\geq1+\kappa q\) gives
\(\varphi_\kappa(q)\geq q/4\).  Direct differentiation gives the remaining
identities.  The stated integrability assumptions then permit Tonelli's
theorem and differentiation under the integral; they do not by themselves
prove existence of an optimizer.
\end{proof}

\begin{proposition}[Attainment on a compact admissible class]
\label{prop:grand-joint-attainment}
Let the regulated state chart be a locally compact Polish space. Suppose
the admissible Markov pairs \((\rho,u)\) form a nonempty sequentially compact
set \(\mathcal A_{a,N}\), and the forward constraint and initial law are
closed in its topology. Require that convergence of admissible pairs implies
weak convergence of their finite occupation measures and terminal laws:
\[
 \mu_n(dt\,dx)=dt\,\rho_n(t,x)\,dx\ \Longrightarrow\ \mu(dt\,dx),
 \qquad \nu_n(dx)=\rho_n(T,x)\,dx\ \Longrightarrow\ \nu(dx).
\]
The occupation measures have the common mass \(T\). Along each such
sequence, suppose that the continuous functions
\[
 f_n(t,x)=\varphi_\kappa(q_n(t,x)),\qquad
 g_n(x)=\Gcal_{a,N}^{\mathrm{term}}(x,\rho_n(T))
\]
converge locally uniformly to the corresponding functions \(f,g\) of the
limit pair. Assume uniform integrability with respect to these varying
measures, in the precise form
\[
 \lim_{R\to\infty}\sup_n
 \left\{\int (|f_n|-R)_+\,d\mu_n
        +\int (|g_n|-R)_+\,d\nu_n\right\}=0.
\]
For \(\kappa>0\), uniform integrability of \(e^{\kappa q_n}\) with respect
to \(\mu_n\) suffices for the running term; a uniform second-moment bound
does not suffice. Assume that at least one admissible pair has finite cost.
No common positive density bound is imposed on an infinite-volume domain.
Then
\begin{equation}
 \label{eq:grand-joint-attainment}
 \inf_{(\rho,u)\in\mathcal A_{a,N}}
 \mathfrak J_{\kappa,T}^{a,N}[\rho,u]
\end{equation}
is attained.
\end{proposition}

\begin{proof}
Choose a minimizing sequence and a convergent subsequence supplied by
sequential compactness. Closedness makes its limit admissible. Write
\(T_R(s)=\max(-R,\min(s,R))\). Weak convergence makes the occupation
measures uniformly tight. On a compact set, local uniform convergence of
\(f_n\) gives uniform convergence of \(T_R(f_n)\); outside that set both
clipped functions have modulus at most \(R\). Consequently
\[
 \int T_R(f_n)\,d\mu_n\longrightarrow\int T_R(f)\,d\mu
\]
for each fixed \(R\). Apply the same argument to the bounded continuous
functions \(\min(K,(|f_n|-R)_+)\), and then let \(K\) increase to infinity.
It follows that the integral of \((|f|-R)_+\) is bounded by the uniform
tail bound in the hypothesis. Thus \(f\) is integrable and its tail
vanishes with that bound. Since
\(|s-T_R(s)|=(|s|-R)_+\), letting \(R\) tend to infinity proves
\(\int f_n\,d\mu_n\to\int f\,d\mu\). The identical argument with
\((g_n,\nu_n)\) proves terminal-cost convergence. Hence the cost of the
admissible limit equals the infimum. Pointwise convergence under moving
measures would not justify this argument; the local uniform convergence
and the stated measure-dependent tail bounds are essential sufficient
conditions here.
\end{proof}

The proposition isolates rather than hides the compactness problem.  Its
hypotheses can be verified directly for a compact finite state space with a
compact control set and uniformly regular positive densities, but they do not
follow merely from \(\mathbb H\succ0\).  Uniqueness is not asserted: the
master-curvature channel, the NS defect, and the state-dependent cross blocks
are generally nonconvex.

\begin{proposition}[Quantitative meaning of the generator channel]
\label{prop:grand-generator-channel}
Let
\[
 \mathfrak J_{\mathrm{run}}
 :=\mathbb E^{\mathbb P^u}\int_0^T
   \varphi_\kappa(q_t)\,\mathrm dt .
\]
Under the lower metric bound in
\eqref{eq:grand-joint-metric-bounds},
\begin{equation}
 \label{eq:grand-ns-residual-control}
 \mathbb E^{\mathbb P^u}\int_0^T
 \left|\mathbf r_{\mathrm{NS}}^{a,N;u}(t,X_t)\right|^2
 \,\mathrm dt
 \leq\frac{4\ell_{\mathrm{NS}}^2}{h_-}
       \mathfrak J_{\mathrm{run}} .
\end{equation}
For a declared test \(F_\alpha\), assume additionally that its composition
with the projection belongs to the extended generator domain with an
integrable Dynkin identity: its martingale part is a true martingale,
the endpoint values and generator integrals are integrable, and any
reflection boundary term vanishes. Bounded smooth tests in the reflecting
generator domain, or a square-integrable martingale together with the
stated drift integrability, give sufficient conditions. For such tests and
\(0\leq t\leq T\), Dynkin's formula gives
\begin{equation}
 \label{eq:grand-ns-dynkin-defect}
 \begin{aligned}
 &\left|\mathbb E^{\mathbb P^u}\!\left[
 F_\alpha(U_t^N)-F_\alpha(U_0^N)
 -\int_0^t\mathcal L_N^{\mathrm{NS}}F_\alpha(U_s^N)
 \,\mathrm ds\right]\right|\\
 &\hspace{18mm}\leq
 2\ell_{\mathrm{NS}}
 \sqrt{\frac{t\,\mathfrak J_{\mathrm{run}}}{h_-}} .
 \end{aligned}
\end{equation}
A zero joint running cost forces every normalized channel to vanish almost
everywhere.  A positive-cost minimizer generally trades the channels and need
not make the Navier--Stokes defect vanish.
\end{proposition}

\begin{proof}
The fourth component of \(\mathfrak R\), together with
\eqref{eq:grand-joint-coercivity}, gives
\[
 \varphi_\kappa(q_t)
 \geq\frac{h_-}{4\ell_{\mathrm{NS}}^2}
 \left|\mathbf r_{\mathrm{NS}}^{a,N;u}(t,X_t)\right|^2.
\]
Integrating proves \eqref{eq:grand-ns-residual-control}.  Dynkin's formula,
the definition \eqref{eq:grand-ns-residual-vector}, Cauchy--Schwarz in time,
and then Cauchy--Schwarz in probability give
\eqref{eq:grand-ns-dynkin-defect}.  The final assertion follows from strict
positivity of the joint metric and nonnegativity of
\(\varphi_\kappa\).
\end{proof}

Writing \(R_i\) for the four normalized entries of \(\mathfrak R\), the
quadratic argument expands as
\begin{equation}
 \label{eq:grand-cross-channel-expansion}
 q=\sum_i\langle R_i,H_iR_i\rangle
   +2\sum_{i<j}\operatorname{Re}\langle R_i,C_{ij}R_j\rangle .
\end{equation}
For example, it contains
\begin{equation}
 \label{eq:grand-Fth-cross-term}
 \frac{2}{\ell_{\mathrm F}\ell_{\mathrm{th}}}
 \operatorname{Re}\!\left\langle
 \mathbf F_{\mathrm M}^{\mathrm{ext},a,N},
 C_{\mathrm Fth}\nabla\log(\rho/\pi_\theta)
 \right\rangle
\end{equation}
and the analogous \(\mathrm F\)--NS term with coefficient
\(2/(\ell_{\mathrm F}\ell_{\mathrm{NS}})\).  Thus a nonzero admissible cross
block gives bilinear cross-channel coupling already at \(\kappa=0\).  If all
cross blocks vanish and \(\kappa=0\), the running integrand is algebraically
additive by channel, although the optimization problem can remain coupled
through shared states, coefficients, dynamics, or terminal data.  If
\(\kappa>0\), even a block-diagonal metric is non-additive, since for distinct
channel energies \(q_i,q_j\),
\begin{equation}
 \label{eq:grand-outer-nonlinear-coupling}
 \frac{\partial^2}{\partial q_i\partial q_j}
 \varphi_\kappa\!\left(\sum_rq_r\right)
 =\frac\kappa4e^{\kappa\sum_rq_r}>0 .
\end{equation}
This is outer nonlinear coupling, distinct from a representation-theoretic
cross pairing.  The time integral in \eqref{eq:grand-genuinely-joint-objective}
is nevertheless an ordinary time-additive running cost; it is not the
risk-sensitive criterion
\(\kappa^{-1}\log\mathbb E\exp[\kappa\int_0^Tq_t\,\mathrm dt]\).

\paragraph{Recovery of the Girsanov direction.}
Suppose \(\kappa=0\), retain only the control channel, restrict it to the
noise range, and choose
\begin{equation}
 \label{eq:grand-control-block-calibration}
 H_{\mathrm u}=\ell_{\mathrm u}^2\mathbb M^\dagger
 \quad\hbox{on }\operatorname{Ran}\mathbb M^{1/2}.
\end{equation}
If \(\mathbb B_{0,a,N}u\in\operatorname{Ran}\mathbb M^{1/2}\), the minimum
Brownian shift is progressively measurable on canonical path space, its
stochastic exponential is a true martingale, and the tilted martingale problem
is unique in law, then Girsanov's formula gives
\begin{equation}
 \label{eq:grand-girsanov-cost}
 \frac14\mathbb E^{\mathbb P^u}\int_0^T
 \left\langle\mathbb B_{0,a,N}u_t,
 \mathbb M^\dagger\mathbb B_{0,a,N}u_t\right\rangle\mathrm dt
 =\theta D_{\mathrm{KL}}(\mathbb P^u\,\|\,\mathbb P^0).
\end{equation}
Thus the quadratic control block is the KL cost and is not added again to the
joint functional.  The full joint functional is not itself a relative
entropy.  For \(\kappa>0\), for nonzero control cross blocks, or away from the
calibration \eqref{eq:grand-control-block-calibration}, no such identification
holds.  Novikov integrability and
\eqref{eq:grand-joint-exponential-integrability} are distinct assumptions.
Likewise, the thermodynamic-score block is a Fisher-information-type channel;
it equals the entropy-production norm only after calibrating it to the range
 of \(\mathbb M\).  Since the GENERIC-inspired degeneracy condition makes \(\mathbb M\)
semidefinite, that calibration is positive definite only on the corresponding
range quotient.

\subsubsection{What fixes the cost and what a third background tests}
\label{sec:background-drive}

The path law fixes the cost of changing a drift in the calibrated control
channel. To see how much this determines, take a constant positive definite
mobility \(M\), a temperature in energy units \(\theta>0\), a known initial
point and diffusion covariance rate \(2\theta M\). Add a constant velocity
\(w\) to a constant reference drift. The two Gaussian endpoint laws at
time \(T>0\) have the same covariance \(2\theta T M\) and means separated
by \(Tw\). Their relative entropy is therefore
\(\tfrac12(Tw)^{T}(2\theta TM)^{-1}(Tw)=T w^{T}M^{-1}w/(4\theta)\).
Equation~\eqref{eq:grand-girsanov-cost} gives the same value for the
complete path laws. Write \(q=w^{T}M^{-1}w\) in these calibrated units.
Requiring a running cost \(T\varphi(q)\) to equal this path entropy
times \(\theta\) for every such drift forces \(\varphi(q)=q/4\) for
every accessible \(q\). The exponential dependence on the combined
residual in \eqref{eq:grand-joint-nonlinearity} is an additional
constitutive assumption. It admits a separate test.

Suppose one component of the residual can be set independently while
an endpoint response is held fixed. In the one-control case of
\eqref{eq:ejr-affine-residual}, choose normalized residual coordinates
so that \(q=u^2+B\), with \(u\) the signed control. For example,
take residual vector \((u,\beta)\) with the identity metric. Its
background contribution is \(B=\beta^2\). Equal steps in \(B\)
require settings \(\beta_j=\sqrt{B_0+jh}\), \(j=0,1,2\), for a
chosen \(h>0\). Orthogonality in the residual metric and the relation
between the apparatus setting and \(B\) require independent calibration.
Changing only the terminal probe in \eqref{eq:ejr-objective} leaves
\(B\) fixed. A physical realization must supply the second setting
while preserving the drift map, clock and readout.

In the constant-coefficient state model \eqref{eq:ejr-state}, subtract
the zero-drive mean of a scalar endpoint observation. The resulting
mean is \(T P G u\) by \eqref{eq:ejr-measured-law}, where \(P\)
selects the readout and \(G\) maps the control to the drift. If \(TPG\)
is fixed and nonzero, the same signed mean selects the same \(u=z>0\)
at every background, after choosing the readout orientation. Write
\(d>0\) for the magnitude of the terminal drive with sign chosen to
favour positive \(u\). The scalar objective is
\(-du+\varphi(u^2+B)\). For a continuously differentiable, convex
\(\varphi\) with \(\varphi'>0\), the objective is strictly convex
and its stationary point is the unique minimum. The required drive is
\begin{equation}
 d(B)=2z\,\varphi'(z^2+B).
 \label{eq:background-required-drive}
\end{equation}
Thus varying the background at fixed displacement samples the marginal
cost directly. A common multiplicative gain in the drive carries through
all three readings.

\begin{proposition}\label{prop:background-drive}
Let \(d_j=d(B_0+jh)\) under the calibration above. The exponential
cost in \eqref{eq:grand-joint-nonlinearity} gives \(d_2=d_1^2/d_0\).
The cost \(\varphi(q)=Aq+Cq^2\), \(A>0,\ C\geq0\), gives
\(d_2=2d_1-d_0\). Conversely, suppose a positive continuous marginal
cost gives \(d_1^2=d_0d_2\) for every equally spaced triple in an
accessible interval at fixed \(z\). Then
\(\varphi'(q)=K e^{\kappa q}\) on the corresponding interval of
\(q=z^2+B\), for some \(K>0\). Convexity gives \(\kappa\geq0\).
\end{proposition}
\begin{proof}
In the exponential branch \eqref{eq:background-required-drive}
gives \(d_j=(z/2)\exp[\kappa(z^2+B_0+jh)]\), including the
constant limit. For the quadratic polynomial in \(q\) it gives
\(d_j=2z[A+2C(z^2+B_0+jh)]\). These are geometric and arithmetic
progressions, respectively. For the converse, put \(L(q)=\log\varphi'(q)\)
in fixed units. Taking logarithms gives
\(2L((x+y)/2)=L(x)+L(y)\) for each pair of accessible endpoints
\(x,y\). Repeated bisection gives the linear interpolant at every
dyadic subdivision. Continuity gives that interpolant on the entire
segment. Hence \(L\) is affine on the interval. Exponentiation proves
the assertion. A nondecreasing marginal cost has nonnegative log slope.
\end{proof}

When both models admit the first two readings, their predictions for the
third differ by \((d_1-d_0)^2/d_0\). For example, a measured ratio
\(d_1/d_0=3/2\) would give \(d_2/d_0=9/4\) or \(2\), respectively.
These are conditional predictions. Equality of the first two readings
leaves the two predictions coincident. A test can fix both target drives
before acquiring new endpoint observations at the third setting and
compare their mean displacements with the calibrated target.

For an inverse measurement of the required drives, a dimensionless
contrast is \(L_d=\log(d_0d_2/d_1^2)\). If each inferred drive has
absolute log error at most \(\epsilon\), with the target displacement
and background settings exact, the observed contrast differs from
\(L_d\) by at most \(4\epsilon\). This follows by summing the three
log errors with weights \(1,-2,1\). With uncertain background settings
the exponential law itself contributes
\(\kappa(B_0^{\rm act}-2B_1^{\rm act}+B_2^{\rm act})\) to the contrast
at fixed \(z\), where the superscript denotes the realized squared
residual. More generally, suppose these backgrounds differ from their
nominal values by at most \(\delta_B\), and the attained positive
controls \(z_j\) satisfy \(\lvert\log(z_j/z)\rvert\leq\delta_z\).
Then the exponential branch requires
\[
 |L_d^{\rm obs}|\leq 4\{\epsilon+\delta_z+
        \kappa[\delta_B+z^2(e^{2\delta_z}-1)]\}.
\]
Indeed, each log drive gains \(\log(z_j/z)+
\kappa[(z_j^2-z^2)+(B_j^{\rm act}-B_j)]\) before measurement error,
and \(\lvert z_j^2-z^2\rvert\leq z^2(e^{2\delta_z}-1)\).
For a test with uncertain settings, the bound requires a calibrated
value or upper bound for \(\kappa\).
One triple can falsify the exponential law under these calibrations.
Characterizing the law throughout an interval requires the continuum
hypothesis in Proposition~\ref{prop:background-drive}.

\subsubsection{Complete first variation}

We first record the differential of the scalar argument.  For an admissible
tangent \((\xi,\eta,v)\), where \(\xi\) varies the state, \(\eta\) varies the
density, and \(v\) varies the feedback, put
\begin{equation}
 \label{eq:grand-joint-tangent}
 \dot{\mathfrak R}
 :=D_x\mathfrak R[\xi]+D_\rho\mathfrak R[\eta]
     +D_u\mathfrak R[v], \qquad \dot{\mathbb H}
 :=D_x\mathbb H[\xi]+D_\rho\mathbb H[\eta].
\end{equation}
At fixed \(x\) and fixed \(\pi_\theta\), the two characteristic derivatives
are
\begin{equation}
 \label{eq:grand-score-control-derivatives}
 D_\rho R_{\mathrm{th}}[\eta]
 =\ell_{\mathrm{th}}^{-1}\nabla(\eta/\rho),
 \qquad
 D_uR_{\mathrm u}[v]
 =\ell_{\mathrm u}^{-1}\mathbb B_{0,a,N}v.
\end{equation}
If the controlled NS defect is used, its control derivative is
\begin{equation}
 \label{eq:grand-ns-control-derivative}
 \bigl(D_u r_{\mathrm{NS}}^{a,N;u}[v]\bigr)_\alpha
 =\left\langle\mathbb B_{0,a,N}v,
 \nabla(F_\alpha\circ\Pi_{\mathrm{NS}}^{a,N})\right\rangle .
\end{equation}
Self-adjointness gives the exact pointwise identity
\begin{equation}
 \label{eq:grand-joint-first-variation}
 \boxed{
 \dot q
 =2\operatorname{Re}\langle\dot{\mathfrak R},
      \mathbb H\mathfrak R\rangle
  +\langle\mathfrak R,\dot{\mathbb H}\mathfrak R\rangle .}
\end{equation}
This identity retains the field- and law-dependent metric variation.
It is the differential of the pointwise quadratic argument, not yet the
variation of the expectation or of the law.

For the full law variation, restrict for clarity to deterministic Markov
feedbacks.  Let \(u^\varepsilon=u+\varepsilon v\),
\(\rho^\varepsilon=\rho+\varepsilon\eta+o(\varepsilon)\), and keep the initial
density fixed.  For law-independent base coefficients, differentiating the
forward equation gives
\begin{equation}
 \label{eq:grand-linearized-fp}
 \partial_t\eta_t
 =({\mathcal L}_{a,N}^{u_t})^*\eta_t
   -\nabla\!\cdot\!\left(
      \rho_t\mathbb B_{0,a,N}v_t\right), \qquad \eta_0=0,
 \qquad \int_{\mathcal X_{a,N}}\eta_t(x)\,\mathrm dx=0,
\end{equation}
with the linearized zero-flux boundary condition.  A law-dependent drift or
feedback contributes its additional Frechet derivative to this equation.

\begin{proposition}[Full Eulerian first variation]
\label{prop:grand-full-first-variation}
Assume \eqref{eq:grand-joint-exponential-integrability}, differentiability of
the residuals, metric, and terminal functional, and domination sufficient to
differentiate under the integrals.  If \((\eta,v)\) satisfies
\eqref{eq:grand-linearized-fp}, then
\begin{equation}
 \label{eq:grand-joint-full-variation}
 \boxed{\begin{aligned}
 D\mathfrak J[\rho,u][\eta,v]
 ={}&\int_0^T\!\int_{\mathcal X_{a,N}}
 \Bigl\{\eta\,\varphi_\kappa(q)\\
 &\quad+\rho\,\varphi_\kappa'(q)
 \bigl[2\operatorname{Re}\langle\dot{\mathfrak R}^{E},
       \mathbb H\mathfrak R\rangle
 +\langle\mathfrak R,D_\rho\mathbb H[\eta]
       \mathfrak R\rangle\bigr]\Bigr\}\,\mathrm dx\,\mathrm dt\\
 &+\int_{\mathcal X_{a,N}}
 \Bigl\{\eta_T\Gcal_{a,N}^{\mathrm{term}}(x,\rho_T)
 +\rho_TD_\rho\Gcal_{a,N}^{\mathrm{term}}(x,\rho_T)
       [\eta_T]\Bigr\}\,\mathrm dx,
 \end{aligned}}
\end{equation}
where, at fixed Eulerian coordinate \(x\),
\begin{equation}
 \label{eq:grand-eulerian-residual-tangent}
 \dot{\mathfrak R}^{E}
 =D_\rho\mathfrak R[\eta]+D_u\mathfrak R[v],
 \qquad
 \varphi_\kappa'(q)=\tfrac14e^{\kappa q}.
\end{equation}
If the configuration itself is varied by \(\xi\), the bracket in
\eqref{eq:grand-joint-full-variation} additionally contains
\begin{equation}
 \label{eq:grand-field-variation-addition}
 2\operatorname{Re}\langle D_x\mathfrak R[\xi],
       \mathbb H\mathfrak R\rangle
 +\langle\mathfrak R,D_x\mathbb H[\xi]\mathfrak R\rangle,
\end{equation}
together with the corresponding state and terminal variations.
\end{proposition}

\begin{proof}
Use the Eulerian representation in
\eqref{eq:grand-genuinely-joint-objective}.  The product rule produces the
outer-density term \(\eta\varphi_\kappa(q)\), while the chain rule and
\eqref{eq:grand-joint-first-variation} produce the second term.  Applying the
same product rule to the terminal integral gives its two displayed terms.
The domination assumption justifies interchanging derivative and integration.
Equation~\eqref{eq:grand-linearized-fp} identifies the admissible tangent to
the law constraint.  This proves the formula.
\end{proof}

There are two equivalent ways to account for the changing path law, and they
must not be combined.  The Eulerian formula above uses the outer-density terms
and the linearized forward equation.  In a fixed-noise strong realization,
one instead differentiates the state process.  For this strong formulation,
assume a boundaryless chart, a periodic state space, or nonexplosive dynamics
on the full Euclidean chart, with differentiable coefficients and feedback.
At a reflecting boundary, differentiation of the Skorokhod reflection and
its local-time term is additionally required; it is not included in the
formula below.  On the stated boundaryless branch the tangent \(Y_t\) satisfies
\begin{equation}
 \label{eq:grand-state-tangent-sde}
 \begin{aligned}
 \mathrm dY_t
 &=\left[D_xb^u(t,X_t)Y_t
   +\mathbb B_{0,a,N}(X_t)v(t,X_t)\right]\mathrm dt\\
 &\quad+D_x\sqrt{2\theta\mathbb M}(X_t)[Y_t]\,\mathrm dW_t,
 \qquad Y_0=0.
 \end{aligned}
\end{equation}
Then \(\xi=Y\), \(\eta\) is the density tangent in
\eqref{eq:grand-linearized-fp}, and expectation is taken on the fixed noise
space.  With independent state and control arguments in the residual, put
\begin{equation}\label{eq:grand-strong-composed-residual-tangent}
\begin{aligned}
 \dot{\mathfrak R}^{\mathrm{str}}
 :=D_x\mathfrak R[Y]+D_\rho\mathfrak R[\eta]
   +D_u\mathfrak R[v+D_xu\,Y].
\end{aligned}
\end{equation}
Here \(D_x\mathfrak R\) holds the instantaneous control argument fixed.
The additional term \(D_xu\,Y\) differentiates
\(u^\varepsilon(t,X_t^\varepsilon)\); it is absent only for an
open-loop state-independent control.  Equivalently, it can be absorbed
in the state derivative of the composed-feedback residual, but not
counted in both places.  The derivative \(D_xb^u\) in
\eqref{eq:grand-state-tangent-sde} already differentiates the composed drift.
the complete strong first variation is
\begin{equation}
 \label{eq:grand-strong-first-variation}
 \boxed{\begin{aligned}
 D\mathfrak J(u)[v]
 =\mathbb E\Bigg[&
 \int_0^T\varphi_\kappa'(q_t)
 \Bigl\{2\operatorname{Re}
 \langle\dot{\mathfrak R}^{\mathrm{str}}_t,
        \mathbb H_t\mathfrak R_t\rangle\\
 &\quad+\langle\mathfrak R_t,
 [D_x\mathbb H_t[Y_t]+D_\rho\mathbb H_t[\eta_t]]
 \mathfrak R_t\rangle\Bigr\}\,\mathrm dt\\
 &+D_x\Gcal_{a,N}^{\mathrm{term}}(X_T,\rho_T)[Y_T]
 +D_\rho\Gcal_{a,N}^{\mathrm{term}}(X_T,\rho_T)[\eta_T]
 \Bigg].
 \end{aligned}}
\end{equation}
No likelihood term is added to
\eqref{eq:grand-strong-first-variation}.  Alternatively, on canonical path space,
if
\begin{equation}
 \label{eq:grand-likelihood-score}
 Z_T^v:=\int_0^T\left\langle
 (\sqrt{2\theta\mathbb M})^\dagger
 \mathbb B_{0,a,N}v_t,\,\mathrm dW_t^u\right\rangle
\end{equation}
is square integrable and the Girsanov hypotheses hold, then for the complete
canonical cost \(C^u\),
\begin{equation}
 \label{eq:grand-canonical-first-variation}
 D\mathfrak J(u)[v]
 =\mathbb E^{\mathbb P^u}
   \left[\dot C^{\mathrm{can}}+C^uZ_T^v\right].
\end{equation}
Here the coordinate path is held fixed, so \(\dot C^{\mathrm{can}}\) contains
the direct \(u\)- and \(\rho\)-derivatives but no state tangent \(Y\).  Adding
both \(Y\) and \(Z_T^v\) would count the same change of law twice.

For completeness, the constrained first-order system can be displayed with a
law multiplier \(\lambda(t,x)\).  Introduce the augmented functional
\begin{equation}
 \label{eq:grand-augmented-law-lagrangian}
 \mathscr L(\rho,u,\lambda)
 :=\mathfrak J_{\kappa,T}^{a,N}[\rho,u]
-\int_0^T\!\int_{\mathcal X_{a,N}}
 \lambda\bigl(\partial_t\rho-({\mathcal L}_{a,N}^{u})^*\rho\bigr)
 \,\mathrm dx\,\mathrm dt .
\end{equation}
Variation with respect to \(\lambda\) gives the forward equation
\(\partial_t\rho=({\mathcal L}_{a,N}^{u})^*\rho\), with the prescribed initial
law.  Write
\begin{align}
 \mathfrak g_\rho(t,x)&:=
 \frac{\delta}{\delta\rho(x)}
 \int_{\mathcal X_{a,N}}\rho(y)
 \varphi_\kappa(q(t,y,\rho,u))\,\mathrm dy,
 \label{eq:grand-running-law-gradient}\\
 \mathfrak g_T(x)&:=
 \frac{\delta}{\delta\rho_T(x)}
 \int_{\mathcal X_{a,N}}\rho_T(y)\Gcal_{a,N}^{\mathrm{term}}(y,\rho_T)
 \,\mathrm dy .
 \label{eq:grand-terminal-law-gradient}
\end{align}
To specify the density derivative and its boundary condition, write
\(W_{\mathrm{th}}=(\mathbb H\mathfrak R)_{\mathrm{th}}\) and
\begin{equation}\label{eq:grand-score-variation-flux}
 K_{\mathrm{th}}
 =\frac{2\rho\varphi_\kappa'(q)}{\ell_{\mathrm{th}}}W_{\mathrm{th}}.
\end{equation}
The score contribution is
\begin{equation}\label{eq:grand-score-variation-boundary}
\int_\Omega K_{\mathrm{th}}\cdot\nabla(\eta/\rho)\,\dd x
 =-\int_\Omega\frac{\operatorname{div}K_{\mathrm{th}}}{\rho}
                                  \eta\,\dd x \quad+\int_{\partial\Omega}
                   (K_{\mathrm{th}}\cdot n)\frac\eta\rho\,\dd S.
\end{equation}
On a periodic or boundaryless domain the surface term is absent; on
an unbounded domain its vanishing requires the stated decay.  On a bounded
domain with free density variations at the boundary, impose the natural
cost condition \(K_{\mathrm{th}}\cdot n=0\), or retain the corresponding
boundary Euler equation.  Fixed boundary density instead gives
\(\eta|_{\partial\Omega}=0\).  Reflecting probability flux alone does
not eliminate this surface term: cross blocks can give
\(W_{\mathrm{th}}\) a normal component.

If the law derivative of the metric has the bulk representation
\begin{equation}\label{eq:grand-metric-law-dual}
 \int_\Omega\rho\varphi_\kappa'(q)
       \langle\mathfrak R,D_\rho\mathbb H[\eta]\mathfrak R\rangle\,\dd x
 =\int_\Omega m_\rho(x)\eta(x)\,\dd x,
\end{equation}
the declared residual yields
\begin{equation}\label{eq:grand-explicit-law-gradient}
 \mathfrak g_\rho
 =\varphi_\kappa(q)
   -\frac{\operatorname{div}K_{\mathrm{th}}}{\rho}+m_\rho.
\end{equation}
The representation and regularity of \(m_\rho\) are assumed when a
classical bulk equation is used; otherwise it is a functional derivative
in the chosen dual space.  The derivative on normalized laws is defined
up to a time-dependent spatial constant, which can be absorbed into
the multiplier.  With the cost and forward-adjoint boundary terms
eliminated under these conditions, variation with respect to \(\rho\)
gives the adjoint equation
\begin{equation}
 \label{eq:grand-adjoint-law-equation}
 -\partial_t\lambda-\mathcal L_{a,N}^{u}\lambda=\mathfrak g_\rho,
 \qquad \lambda(T,\cdot)=\mathfrak g_T.
\end{equation}
The minus sign in \eqref{eq:grand-augmented-law-lagrangian} fixes this
convention: time integration by parts gives the terminal coefficient
\(\mathfrak g_T-\lambda(T,\cdot)\) and the interior coefficient
\(\mathfrak g_\rho+\partial_t\lambda+\mathcal L_{a,N}^u\lambda\).
The initial density is fixed, so there is no free initial boundary variation.
On a smooth bounded chart with reflecting forward probability flux,
the corresponding fixed-domain backward condition is
\(n\cdot a\nabla\lambda=0\), where \(a=2\theta\mathbb M\).
This removes the adjoint surface term; it is separate from
\(K_{\mathrm{th}}\cdot n=0\).  One may restrict admissible control
variations to \(n\cdot\mathbb B_{0,a,N}v=0\) to preserve that boundary
domain.  If controls change the normal flux or the domain itself,
the linearized boundary law and its associated surface variation must
instead be retained.  The displayed bulk system alone is not the
complete boundary-control problem.
For an open control set, stationarity is the variational identity
\begin{equation}
 \label{eq:grand-forward-adjoint-control}
 D_u\!\left[\int\rho\,\varphi_\kappa(q)\,\mathrm dx
 +\int\lambda({\mathcal L}_{a,N}^{u})^*\rho\,\mathrm dx\right][v]=0
\end{equation}
for every admissible variation \(v\); for a closed convex control set it is
replaced by the corresponding normal-cone inequality.  Configuration
variations add \(D_x\mathbb H\), \(D_x\mathfrak R\), induced law variations,
and the gauge/constraint tangent conditions.  Thus this forward--adjoint
system is distinct from both the pointwise master Euler equation and the
density-space Bellman equation below.

\subsubsection{Existence in a positive finite-state realization}

The first variation identifies admissible stationary points.  To show that
a minimizing control actually exists in a concrete class, consider an
additional finite-state realization of the regulated law.  Its nodes
\(x_1,\ldots,x_K\) represent declared physical configurations, and
\(p_i(t)\) denotes a probability, not a continuum density.  Let
\(U\subset\mathbb R^d\) be nonempty, compact, and convex, and let
\(Q(u)=Q_0+\sum_{r=1}^d u^rQ_r\) be a continuous affine matrix with
nonnegative off-diagonal entries and zero row sums for every \(u\in U\).
Controls may encode a separate feedback at each node by taking a product
control set.  The forward law is
\begin{equation}\label{eq:finite-joint-forward-law}
 \dot p=Q(u)^\mathsf Tp,
 \qquad p_i(0)>0,
 \qquad \sum_{i=1}^Kp_i(0)=1 .
\end{equation}
With a fixed positive reference probability \(\pi\), a discrete score
channel can be defined by \(D_i\log(p/\pi)\), where \(D_i\) is a declared
finite-difference matrix annihilating constants.  This does not identify a
probability vector with a smooth field density; convergence of the score
approximation is a further discretization question.

Suppose that the joint residual at node \(i\) has the form
\(R_i(p,u)=r_i(p)+B_i(p)u\), with coefficients continuous for positive
\(p\), and that the field- and law-dependent joint metric \(H_i(p)\) is
continuous, symmetric, and positive definite there.  Cross-channel blocks
are allowed.  The affine form includes an affine controlled-generator
defect and the control residual, while the score enters \(r_i(p)\).
Keep \(H_i\) independent of \(u\) in this realization.  The objective is
\begin{equation}\label{eq:finite-joint-objective}
 \mathfrak J_K(u)
 =\int_0^T\sum_{i=1}^K p_i(t)
       \varphi_\kappa\!\left(R_i^\mathsf TH_iR_i\right)\,\dd t
   +G_K(p(T)),
 \qquad \kappa\ge0,
\end{equation}
where \(G_K\) is continuous on the attainable probability vectors.
The sum is the expectation over states; it is not a sum of independent
physical-sector objectives.  The same coupled residual and metric are
used at each node.

\begin{proposition}[Attainment of the regulated joint minimum]
\label{prop:finite-joint-attainment}
Under the preceding assumptions, \eqref{eq:finite-joint-objective} attains
its minimum over measurable \(U\)-valued controls on every finite horizon.
The controlled probabilities remain strictly positive, the exponential
cost is integrable, and a minimizer satisfies the forward law.  This is
an existence result; it does not imply uniqueness, smoothness of a Bellman
value, or convergence to the diffusion or field-theory continuum.
\end{proposition}

\begin{proof}
Compactness of \(U\) bounds all rates.  Choose
\(\Lambda\ge\sup_{u\in U,i}(-Q_{ii}(u))\).  The forward equation preserves
the probability simplex, and its componentwise inflow is nonnegative.
Thus \(\dot p_i\ge-\Lambda p_i\), which gives
\begin{equation}\label{eq:finite-joint-positive-bound}
 p_i(t)\ge p_i(0)e^{-\Lambda t}\ge\delta,
 \qquad
 \delta:=e^{-\Lambda T}\min_i p_i(0)>0.
\end{equation}
The attainable laws consequently lie in the compact set
\(\Delta_\delta=\{p:\sum_i p_i=1,\ p_i\ge\delta\}\), and bounded rates
give a common Lipschitz bound in time.  On
\(\Delta_\delta\times U\), all residuals and metrics are bounded, the
score logarithms are finite, and the running and terminal costs are
bounded.  In particular no unproved exponential moment is needed in this
finite-state realization.

Take a minimizing sequence \(u_n\).  It is bounded in
\(L^2([0,T];\mathbb R^d)\) and therefore has a weakly convergent
subsequence \(u_n\rightharpoonup u\).  The set of \(U\)-valued controls
is norm-closed and convex, hence weakly closed; thus \(u(t)\in U\) almost
everywhere.  Arzela--Ascoli gives \(p_n\to p\) uniformly after taking
another subsequence.  In the integrated forward equation, the terms
\(\int_0^t u_n^r(s)Q_r^\mathsf T p_n(s)\,\dd s\) converge to the
corresponding terms for \((u,p)\): uniform convergence controls the
factor \(p_n-p\), and weak convergence applies to
\(1_{[0,t]}Q_r^\mathsf Tp\).  Hence \(p\) solves
\eqref{eq:finite-joint-forward-law} with control \(u\).

At fixed \(p\), set \(q_i=R_i^\mathsf TH_iR_i\).  Direct differentiation
shows convexity in the control:
\begin{equation}\label{eq:finite-joint-control-convexity}
 \begin{aligned}
 \nabla_u^2\varphi_\kappa(q_i)
 &=2\varphi_\kappa'(q_i)B_i^\mathsf TH_iB_i
   +\varphi_\kappa''(q_i)
        \nabla_uq_i\nabla_uq_i^\mathsf T\succeq0,\\
 \varphi_\kappa'(q)&=\tfrac14e^{\kappa q},
 \qquad
 \varphi_\kappa''(q)=\tfrac\kappa4e^{\kappa q}.
 \end{aligned}
\end{equation}
Continuity on the compact domain implies uniform continuity in \(p\).
Replacing \(p_n\) by \(p\) in the running cost therefore changes its
integral by a quantity tending to zero, uniformly for \(u_n\in U\).
The remaining integral at fixed \(p\) is convex and continuous in the
bounded control domain, and its extension by \(+\infty\) outside that
domain is weakly lower semicontinuous.  Consequently
\(\mathfrak J_K(u)\le\liminf_n\mathfrak J_K(u_n)\), using continuity of
\(G_K(p_n(T))\).  Since the sequence is minimizing and \(u\) is
admissible, the infimum is attained.
\end{proof}

This construction gives a directly computable nonempty class in which
law dependence, field dependence, and nonzero cross blocks coexist with
attainment.  Strict convexity at fixed \(p\) does not imply convexity of
the full law-constrained problem, so multiple optimal histories remain
possible.  To approximate the diffusion problem, one must additionally
establish generator consistency, tightness, score convergence, and
uniform integrability of the costs; finite-state attainment alone does
not justify a regulator limit.

\subsubsection{Dynamic programming and the status of the sector equations}
\paragraph{A concrete finite-state example.}
To make the attainment class explicit, take three nodes, initial law
\(p(0)=\pi=(0.2,0.3,0.5)\), horizon \(T=5\),
\(U=[-0.2,0.2]\), and
\begin{equation}\label{eq:finite-joint-example-generator}
 Q(u)=\begin{pmatrix}
       -0.4-u&0.4+u&0\\
       0.2&-0.5&0.3\\
       0.1&0&-0.1
      \end{pmatrix}.
\end{equation}
All off-diagonal rates are nonnegative and each row sums to zero.
Here \(\pi\) is a prescribed score reference, not an asserted invariant
law of every \(Q(u)\).  A Gibbs-invariant branch would require the
additional calibration of the reference generator.
The maximum exit rate is \(\Lambda=0.6\).  With cyclic indices, put
\(s_i=\log(p_i/\pi_i)-\log(p_{i-1}/\pi_{i-1})\), and choose
\begin{equation}\label{eq:finite-joint-example-residual-metric}
\begin{aligned}
 R_i&=(i-2,\ u,\ s_i,\ 0.1(i-2)+0.5u)^{\mathsf T},\\
 H_i&=\begin{pmatrix}
  1+0.1(i-1)&0&0.12&0\\
  0&1&0&0.08\\
  0.12&0&1+p_i&0\\
  0&0.08&0&1.2
 \end{pmatrix},\qquad i=1,2,3.
\end{aligned}
\end{equation}
The two coupled principal pairs have positive Schur complements for
every \(p\) in the probability simplex; hence \(H_i\succ0\).
Set \(\kappa=0.08\) and \(G_K=0\).  This example contains a discrete
score, an affine controlled defect, and law-dependent nonzero cross
blocks without losing the compactness or convex control slices used
in Proposition~\ref{prop:finite-joint-attainment}.

Figure~\ref{fig:finite-joint-example} shows the forward law under the
prescribed feasible policy \(u(t)=0.15\sin t\), and the cost slices
at its terminal law.  The policy is not asserted to be an optimizer.
Adaptive eighth-order integration with relative tolerance \(10^{-12}\)
and absolute tolerance \(10^{-14}\) preserves normalization to
\(2.23\times10^{-16}\) and satisfies the positivity bound
\(p_i(t)\geq p_i(0)e^{-0.6t}\) at all 201 displayed times.
Central differences with step \(10^{-4}\) on 303 node/control pairs
agree with \eqref{eq:finite-joint-control-convexity} to a maximum
normalized error \(2.94\times10^{-8}\).
Separately, 300 nonlinear-projection cases verify the chain rule
\eqref{eq:grand-projected-chain-rule} to normalized finite-difference
error \(2.27\times10^{-8}\), and the covariance recovery formula
\eqref{eq:grand-projection-diffusion-defect} to absolute error
\(4.11\times10^{-15}\).  A periodic 4096-point density calculation
tests \eqref{eq:grand-explicit-law-gradient}, including metric
dependence and the score derivative, against a central density
variation; its absolute discrepancy is \(8.27\times10^{-13}\).
All inputs are synthetic and dimensionless.  These finite calculations
illustrate the stated formulas, not a parameter fit or a continuum
existence proof.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{finite_joint_law.pdf}
\caption{A coupled finite-state realization.  Solid curves are the
probabilities under a prescribed feasible control; dotted curves are
their analytical lower bounds.  The right panel shows convex control
slices at one fixed law, not convexity of the full constrained problem.}
\label{fig:finite-joint-example}
\end{figure}

\subsubsection{A globally optimal coupled law-control branch}
\label{sec:certified-joint-control}

The preceding three-node calculation illustrates a feasible control.  A
separate two-node branch permits an exact optimality proof and a uniform
error bound when the full logarithmic thermodynamic force and a
state-dependent residual metric are restored.  The verification method is
the standard finite-horizon HJB and completion-of-squares argument
\cite{Liberzon2012}; the particular normalization and perturbation bound
are specified below.  This is a regulated law-control model, not a
solution of the complete geometric field-control problem.

Let the reference probabilities be \(\pi_0=\pi_1=1/2\), and write the
probability of node 1 as \(p_1=1/2+z\).  The transition rates are
\(q_{01}=k+u\) and \(q_{10}=k-u\), where \(k>0\).  Controls in this
branch are measurable deterministic functions of time, applied to both
nodes with the declared rate convention.  They are not arbitrary
state-adapted controls of an individual jump trajectory.  The forward
equation is consequently
\begin{equation}\label{eq:certified-two-state-law}
 \dot z=(k+u)(1/2-z)-(k-u)(1/2+z)=-2kz+u.
\end{equation}
Fix \(0<\delta<1/2\), \(|z(0)|\leq\delta\), and
\(|u(t)|\leq u_{\max}:=2k\delta\).  The rates remain strictly positive.
At \(z=\delta\) the velocity is nonpositive, and at \(z=-\delta\) it is
nonnegative.  Equivalently, variation of constants gives
\begin{equation}\label{eq:certified-two-state-invariance}
 |z(t)|\leq e^{-2kt}\delta+
 \int_0^t e^{-2k(t-s)}2k\delta\,\mathrm ds=\delta.
\end{equation}
Thus all admissible laws remain a fixed distance from the simplex boundary.

For dimensionless constants \(a,r>0\), \(c\in\mathbb R\),
\(ar>c^2\), and \(\beta\geq0\), define
\begin{equation}\label{eq:certified-quadratic-cost}
 J_0(t,z;u)=\frac14\int_t^T
     \bigl(az_s^2+2cz_su_s+ru_s^2\bigr)\,\mathrm ds
     +\frac\beta4 z_T^2.
\end{equation}
The residual metric \(H_0=\left(\begin{smallmatrix}a&c\\c&r\end{smallmatrix}\right)\)
is positive definite.  The mixed term is a genuine coupling in these
declared probability/control coordinates.  An algebraic change of
coordinates can complete its square, but cannot at the same time leave
both the forward equation and the interpretation of the controlled rates
unchanged.

\begin{proposition}[Exact optimal control in the invariant interval]
\label{prop:certified-two-state-optimum}
Set
\begin{equation}\label{eq:certified-riccati-roots}
 P_\pm=-2kr-c\ \pm\sqrt{(2kr+c)^2+ar-c^2},
 \qquad \Delta_P=P_+-P_->0.
\end{equation}
Suppose
\begin{equation}\label{eq:certified-inactive-box}
 |c|+\max\{\beta,P_+\}\leq2kr.
\end{equation}
Then the value of \eqref{eq:certified-quadratic-cost} is
\(V_0(t,z)=P(t)z^2/4\), where
\begin{equation}\label{eq:certified-riccati-solution}
 \begin{aligned}
 \dot P&=4kP+\frac{(c+P)^2}{r}-a,\qquad P(T)=\beta,\\
 R(t)&=\frac{\beta-P_+}{\beta-P_-}
           \exp\!\left[-\frac{\Delta_P}{r}(T-t)\right],
 \qquad P(t)=\frac{P_+-R(t)P_-}{1-R(t)}.
 \end{aligned}
\end{equation}
The unique optimal control, up to equality almost everywhere along the
optimal law, is \(u_*(t)=-(c+P(t))z_*(t)/r\).
\end{proposition}

\begin{proof}
The determinant condition implies \(P_+>0>P_-\).  In reversed time
\(\tau=T-t\), the Riccati equation becomes
\(\partial_\tau P=-(P-P_+)(P-P_-)/r\).  Its solution remains between
\(\beta\) and \(P_+\); integrating the ratio
\((P-P_+)/(P-P_-)\) gives
\eqref{eq:certified-riccati-solution}.  Since
\((\beta-P_+)/(\beta-P_-)<1\) and the exponential lies in \((0,1]\),
the denominator never vanishes on the finite horizon.  In particular
\(0\leq P(t)\leq\max\{\beta,P_+\}\).

The finite-horizon Bellman equation in the interior is
\begin{equation}\label{eq:certified-two-state-hjb}
 0=\partial_tV_0+
 \min_{|u|\leq u_{\max}}
 \left\{\frac{az^2+2czu+ru^2}{4}
                  +(-2kz+u)\partial_zV_0\right\}.
\end{equation}
Substitution of \(V_0=Pz^2/4\) gives the control-dependent expression
\(ru^2/4+(c+P)zu/2\), whose unconstrained minimizer is
\(-(c+P)z/r\).  Condition \eqref{eq:certified-inactive-box} bounds its
absolute value by \(2k\delta\) throughout the invariant interval.
The remaining coefficient of \(z^2\) is
\((\dot P+a-4kP-(c+P)^2/r)/4\), which is zero.

For completeness, global optimality does not require invoking comparison
for this boundary problem.  Along any admissible absolutely continuous
law, differentiation and the Riccati equation give
\begin{equation}\label{eq:certified-completed-square}
 \frac{az_s^2+2cz_su_s+ru_s^2}{4}
           +\frac{\mathrm d}{\mathrm ds}\frac{P(s)z_s^2}{4} \qquad \hspace{12mm}=\frac r4
       \left(u_s+\frac{c+P(s)}r z_s\right)^2.
\end{equation}
Integrating, including the terminal value, yields
\begin{equation}\label{eq:certified-global-gap}
 J_0(t,z;u)-V_0(t,z)
   =\frac r4\int_t^T
       \left(u_s+\frac{c+P(s)}r z_s\right)^2\,\mathrm ds\geq0.
\end{equation}
The displayed feedback is admissible and makes this integral zero.
Conversely, equality forces that feedback almost everywhere; uniqueness
of the resulting linear forward equation proves the claimed uniqueness.
\end{proof}

\paragraph{Restoring the logarithmic force and metric variation.}
The exact normalized two-node force is
\begin{equation}\label{eq:certified-exact-score}
 d(z)=\frac14\left[\log\frac{p_1}{\pi_1}
                    -\log\frac{p_0}{\pi_0}\right]
       =\frac12\operatorname{artanh}(2z),
 \qquad d'(z)=\frac1{1-4z^2}.
\end{equation}
The factor \(1/4\) fixes the residual scale so that \(d(z)=z+O(z^3)\).
For \(\zeta\geq0\) and a symmetric positive semidefinite matrix \(D\),
let \(H(z)=H_0+\zeta z^2D\) and \(R_z=(d(z),u)^\mathsf T\).
The exact branch uses running cost
\(\ell_{\rm ex}(z,u)=R_z^\mathsf TH(z)R_z/4\), the same terminal
cost as \eqref{eq:certified-quadratic-cost}, and \(\kappa=0\).
At fixed \(u\) its variation contains both required terms:
\begin{equation}\label{eq:certified-exact-metric-variation}
 \partial_z\ell_{\rm ex}
 =\frac12d'(z)(1,0)H(z)R_z
       +\frac{\zeta z}{2}R_z^\mathsf TDR_z.
\end{equation}
The second term would be lost by holding the field-dependent metric fixed.

\begin{proposition}[Uniform value and policy bounds for the exact branch]
\label{prop:certified-exact-score-bound}
Define
\begin{equation}\label{eq:certified-score-cost-bound}
 \begin{gathered}
 \eta_\delta=\frac{4\delta^3}{3(1-4\delta^2)}, \quad \epsilon_\delta
 =\frac a4(2\delta\eta_\delta+\eta_\delta^2)
       +\frac{|c|}{2}\eta_\delta u_{\max} \\
 \quad+\frac{\zeta\delta^2\|D\|}{4}
                 \bigl[(\delta+\eta_\delta)^2+u_{\max}^2\bigr].
\end{gathered}
\end{equation}
For every admissible control,
\(|J_{\rm ex}(t,z;u)-J_0(t,z;u)|\leq(T-t)\epsilon_\delta\).
Consequently the exact value satisfies
\begin{equation}\label{eq:certified-exact-value-policy}
 \begin{aligned}
 |V_{\rm ex}(t,z)-V_0(t,z)|&\leq(T-t)\epsilon_\delta,\\
 0\leq J_{\rm ex}(t,z;u_*)-V_{\rm ex}(t,z)
          &\leq2(T-t)\epsilon_\delta.
 \end{aligned}
\end{equation}
At fixed \(k,a,c,r,\zeta,D,T\), these are fourth-order bounds as
\(\delta\downarrow0\).
\end{proposition}

\begin{proof}
The power series for \(\operatorname{artanh}\) gives
\(d(z)-z=\sum_{n\geq1}2^{2n}z^{2n+1}/(2n+1)\).  Bounding every
denominator by 3 and summing the resulting geometric series proves
\(|d(z)-z|\leq\eta_\delta\) on the invariant interval.  Therefore
\(|d^2-z^2|\leq2\delta\eta_\delta+\eta_\delta^2\) and
\(|(d-z)u|\leq\eta_\delta u_{\max}\).  The added metric term obeys
\(0\leq\zeta z^2R_z^\mathsf TDR_z/4
\leq\zeta\delta^2\|D\|[(\delta+\eta_\delta)^2+u_{\max}^2]/4\).
These three estimates give
\(|\ell_{\rm ex}-\ell_0|\leq\epsilon_\delta\), hence the cost bound.
Taking infima over the same admissible controls gives the value bound.
Applying it to the exact quadratic optimizer yields
\(J_{\rm ex}(u_*)\leq V_0+(T-t)\epsilon_\delta
\leq V_{\rm ex}+2(T-t)\epsilon_\delta\).
The fourth-order scaling follows from
\(\eta_\delta=O(\delta^3)\) and \(u_{\max}=O(\delta)\).
No differentiability of the exact nonlinear value function is assumed.
\end{proof}

For the synthetic benchmark \(k=1,a=1,c=0.2,r=2,\beta=0.5,T=3\),
\(\zeta=0.5\), and
\(D=\left(\begin{smallmatrix}1&0.25\\0.25&0.5\end{smallmatrix}\right)\),
Fig.~\ref{fig:certified-joint-control} displays the optimal quadratic law
and the guaranteed policy-gap bound for its exact extension.  Two hundred
synthetic parameter and piecewise-constant-control cases compare the
closed Riccati solution with an independent adaptive ODE integration;
the maximum discrepancy is \(1.01\times10^{-11}\).
Analytically integrated piecewise-control costs agree with
\eqref{eq:certified-global-gap} to \(2.78\times10^{-17}\), while the
integrated optimal cost agrees with the value to
\(1.33\times10^{-16}\).  All sampled exact-score costs satisfy the
uniform bound.  Numerical agreement checks the declared formulas;
global optimality and the unsampled error bound follow from the proofs,
not from the finite sample.  The guarantee is conservative and is not a
claim that the true nonlinear policy gap attains its upper bound.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{certified_joint_control.pdf}
\caption{An exactly optimized regulated probability-law branch (left)
and a rigorous bound on the suboptimality of that policy when the full
logarithmic force and variable metric are retained (right).  Inputs are
synthetic and dimensionless.  The fourth-order reference is an asymptotic
comparison, not an empirical scaling law for turbulent or particle data.}
\label{fig:certified-joint-control}
\end{figure}

The example closes an optimization question for one explicit common-cost
branch.  Extending the bound to the full field system requires estimates
for its constraints, projection residuals, and regulator dependence.
It does not follow from placing a desired target equation in the cost.

\subsubsection{Density-space dynamic programming}

If a positive density curve \(\bar\rho_t\) is prescribed exogenously, then
\(\ell_\kappa(t,x,a):=\varphi_\kappa(q(t,x,\bar\rho_t,a))\) is an ordinary
time-dependent running cost.  Under the usual finite-dimensional
nonexplosion, coercivity, and comparison hypotheses, its state-space value
function obeys
\begin{equation}
 \label{eq:grand-exogenous-density-hjb}
 \begin{gathered}
 -\partial_tV
 =\inf_a\Bigl\{
 (b_{\mathrm{rev}}+b_{\mathrm{irr}}+f_{\mathrm{ext}}
   +\mathbb B_{0,a,N}a)\cdot\nabla V \\
 \hspace{22mm}
 +\theta\operatorname{Tr}(\mathbb M D^2V)
 +\ell_\kappa(t,x,a)\Bigr\}, \quad V(T,x)=\Gcal_{a,N}^{\mathrm{term}}(x,\bar\rho_T).
\end{gathered}
\end{equation}
For the self-consistent problem, however, the score channel makes the cost
law-dependent even when \(\mathbb H\) is fixed.  Define the value on the
positive-density state space by
\begin{equation}
 \label{eq:grand-law-value-function}
 \mathcal V(t,\rho)
 :=\inf_{u}\left\{
 \int_t^T\!\int\rho_s\varphi_\kappa(q_s)\,\mathrm dx\,\mathrm ds
 +\int\rho_T\Gcal_{a,N}^{\mathrm{term}}(x,\rho_T)\,\mathrm dx
 \right\},
\end{equation}
where \(\partial_s\rho_s=(\mathcal L_{a,N}^{u_s})^*\rho_s\).  If a dynamic
programming principle and a classically differentiable value functional have
been established, then the Bellman equation is
\begin{equation}
 \label{eq:grand-law-space-bellman}
 \boxed{
 -\partial_t\mathcal V(t,\rho)
 =\inf_u\left\{
 \int\rho(x)\varphi_\kappa(q(t,x,\rho,u))\,\mathrm dx
 +D_\rho\mathcal V(t,\rho)
   [({\mathcal L}_{a,N}^{u})^*\rho]
 \right\}.}
\end{equation}
Its terminal value is the final integral in
\eqref{eq:grand-law-value-function}.  Equation~
\eqref{eq:grand-law-space-bellman} is a density-space, or equivalently smooth
Wasserstein-space, Bellman equation.  A rigorous classical or viscosity
solution theory requires a separately specified topology, parabolic or
hypoelliptic regularization, Frechet or Lions differentiability, a dynamic
programming theorem, and comparison.  The stationary state-space HJB below
belongs to the earlier law-independent quadratic objective and is not silently
reused for \eqref{eq:grand-genuinely-joint-objective}.

The formal feedback condition also shows exactly where the cross blocks enter.
Let
\[
 \mathsf S_u(t,x,\rho,u)v:=D_u\mathfrak R(t,x,\rho,u)[v],
 \qquad
 \zeta(t,x):=\frac{\delta\mathcal V}{\delta\rho}(t,\rho)(x).
\]
If the control set is open, \(\mathbb H\) is independent of \(u\), and a
minimizer is attained at a differentiability point, then variation of the
Hamiltonian in \eqref{eq:grand-law-space-bellman} gives
\begin{equation}
 \label{eq:grand-law-control-stationarity}
 \boxed{
 \mathbb B_{0,a,N}^{*}\nabla\zeta
 +
 2\varphi_\kappa'(q)\,
 \mathsf S_u^{*}\mathbb H\mathfrak R=0 .}
\end{equation}
The second term contains every allowed control cross block and, through
\eqref{eq:grand-ns-control-derivative}, the controlled NS-generator channel.
For a closed convex control set, \eqref{eq:grand-law-control-stationarity} is
replaced by the corresponding normal-cone variational inequality.  This is a
necessary formal optimality condition, not an existence or uniqueness theorem
for the optimizer.

Finally, the joint objective organizes the equations but does not make them
logical consequences of a single unqualified differentiation.  The
Fokker--Planck equation is the law constraint; the HJB or
\eqref{eq:grand-law-space-bellman} is the optimality equation; field variation
uses \eqref{eq:grand-field-variation-addition}; and the NS block enforces only
the declared generator tests.  In particular, stationarity of a path-law
expectation generally gives a forward--adjoint optimality system, not the
pointwise master Euler equation.  The Einstein--Yang--Mills projection proved
earlier therefore remains the independent matched branch condition
\begin{equation}\label{eq:grand-independent-eym-branch}
 \mathcal E_e=0,\qquad
 \mathcal E_\omega=0,\qquad
 \mathcal E_A=0,
\end{equation}
with its hypotheses in
Theorem~\ref{thm:conditional_sector_recovery}.  For a solution of
\eqref{eq:grand-independent-eym-branch} also to be stationary under the added
joint channels, a useful noncontamination design condition on a branch
\(\mathcal B\) is
 \begin{equation}
  \label{eq:grand-low-energy-compatibility}
 \begin{aligned}
 D_{(e,\omega,A)}\,\mathbb E^{\mathbb P^u}\!\Bigg[&
 \int_0^T\!\left\{\varphi_\kappa(q_t)
 -\frac14\langle R_{\mathrm F,t},H_{\mathrm F}R_{\mathrm F,t}\rangle
 \right\}\,\mathrm dt\\
 &+\Gcal_{a,N}^{\mathrm{term}}(X_T,\rho_T)
 \Bigg]_{\mathcal B}=0 .
 \end{aligned}
 \end{equation}
Here the derivative includes the state variation and the induced terminal-law
variation described above, and \(H_{\mathrm F}\) is calibrated to the master
pairing.  Condition \eqref{eq:grand-low-energy-compatibility} removes only the
additional channels.  It does not convert
\[
 D_{(e,\omega,A)}
 \mathbb E\int_0^T
 \tfrac14\langle R_{\mathrm F},H_{\mathrm F}R_{\mathrm F}\rangle\,\dd t=0
\]
into the pointwise equation \(\delta\Scal_{\mathrm M}=0\).  Such an inference
would require a separately proved localization theorem, for example a static
or concentrating law, admissible localized field variations, positivity on
their support, and vanishing of every induced law and adjoint contribution.
No such theorem is assumed here.

A useful special case is that the terminal functional is field-independent on
\(\mathcal B\) and the first variation of every cross and remaining channel
vanishes there.  At \(\kappa=0\) these extra variations must vanish or be
retained as quantified sources or remainders.  Thus \(\kappa=0\) is useful but
is not by itself sufficient to preserve the old field solutions when nonzero
cross blocks are present.  For an isolated static scalar \(q\) with fixed
\(\mathbb H\), composition with the strictly increasing
\(\varphi_\kappa\) preserves its critical points; in the coupled path-and-law
problem, the nonconstant weight \(\varphi_\kappa'(q_t)\) changes the feedback
and adjoint equations and must be rederived.

For comparing the joint objective with the independently established
low-energy branch, the conservative implementation is therefore
\(\kappa=0\), symmetry-allowed cross blocks satisfying
\eqref{eq:grand-joint-schur-condition}, and the compatibility target
\eqref{eq:grand-low-energy-compatibility}.  This choice retains bilinear
cross-channel coupling without the additional exponential weight
\(\varphi_\kappa'(q)\).  It does not prove
\eqref{eq:grand-independent-eym-branch} from the stochastic control problem.

\subsection{Generator, Fokker--Planck equation, and probability current}
\label{subsec:grand-fokker-planck}

For \(F\in C^2(\mathcal X_{a,N})\), the controlled generator is
\begin{equation}
 \label{eq:grand-generator}
 \mathcal L^uF
 =\left\langle b_{\mathrm{rev}}+b_{\mathrm{irr}}+f_{\mathrm{ext}}
              +\mathbb B_{0,a,N}u,\nabla F\right\rangle
  +\theta\operatorname{Tr}\bigl(\mathbb M D^2F\bigr).
\end{equation}
It is useful to collect all nonreference drift into
\begin{equation}
 \label{eq:grand-total-drive}
 h_t(x):=f_{\mathrm{ext}}(x)+\mathbb B_{0,a,N}(x)u_t(x).
\end{equation}
Writing \(\rho_t\) for the law of \(X_t\), integration by parts gives
\begin{equation}
 \label{eq:grand-fp}
 \partial_t\rho_t
 =-\partial_i\bigl(b_i^u\rho_t\bigr)
  +\theta\partial_i\partial_j\bigl(\mathbb M_{ij}\rho_t\bigr),
 \qquad
 \partial_t\rho_t=-\nabla\cdot J_{\rho_t},
\end{equation}
where
\begin{equation}
 \label{eq:grand-current}
 (J_\rho)_i=b_i^u\rho-\theta\partial_j(\mathbb M_{ij}\rho).
\end{equation}

The reference equilibrium density is
\begin{equation}
 \label{eq:grand-gibbs-density}
 \pi_\theta(x)
 =Z_\theta^{-1}m(x)
 \exp\left(\frac{\theta s(x)-E(x)}{\theta}\right).
\end{equation}
 Assume that the boundary has zero probability flux and that
\begin{equation}
 \label{eq:grand-reversible-invariance}
 \nabla\cdot\bigl(\pi_\theta\mathbb L\nabla E\bigr)=0.
 \end{equation}
 If the regulator domain has a boundary, assume in addition that the reversible
 vector field is tangent to it,
 \begin{equation}
  \label{eq:grand-reversible-boundary}
  (\mathbb L\nabla E)\cdot n=0,
 \end{equation}
 or impose periodic boundary conditions.  On a noncompact domain the same role
 is played by sufficient decay of the reversible boundary term at infinity.
 Then, when the total drive \(h\) vanishes,
\begin{equation}
 \label{eq:grand-irreversible-current}
 J_{\mathrm{irr}}[\rho]
 =-\theta\mathbb M\rho
   \nabla\log\left(\frac{\rho}{\pi_\theta}\right).
\end{equation}
Substitution of \(\rho=\pi_\theta\) proves \(J_{\mathrm{irr}}[\pi_\theta]=0\).
Stationarity alone would only give \(\nabla\cdot J=0\), not detailed balance.

\begin{theorem}[Finite-regulator free-energy dissipation]
\label{thm:grand-free-energy}
Under \eqref{eq:grand-LM-structure}--\eqref{eq:grand-reversible-invariance},
assume \eqref{eq:grand-reversible-boundary}, periodic boundary conditions, or
the stated decay at infinity. Assume \(0<Z_\theta<\infty\) and a
conservative realization with a positive smooth probability density
\(\rho_t\) and vanishing boundary flux. Put
\(f_t=\rho_t/\pi_\theta\). On every compact time interval \(I\), require
finite entropy and dissipation, and an integrable function \(G_I(x)\) with
\[
 \rho_t|\log f_t|+
 |\partial_t\rho_t|(1+|\log f_t|)\leq G_I(x)
 \quad(t\in I).
\]
On a noncompact state space, choose smooth cutoffs \(\chi_R\to1\)
and assume the two entropy boundary remainders vanish in
\(L^1(I;\mathrm dt)\):
\[
 \int \log f_t\,J_{\rho_t}\cdot\nabla\chi_R\,\mathrm dx\to0,
 \qquad
 \int \rho_t b_{\mathrm{rev}}\cdot\nabla\chi_R\,\mathrm dx\to0.
\]
These are conditions on the solution and its tails. They hold
automatically on a compact smooth state space for a strictly positive
smooth solution and the stated boundary conditions; smoothness and
normalization alone do not imply them on an unbounded domain. Define
\begin{equation}
 \label{eq:grand-relative-free-energy}
 \mathcal F_\theta(\rho)
 :=\theta\int_{\mathcal X_{a,N}}
 \rho\log\left(\frac{\rho}{\pi_\theta}\right)\mathrm dx .
\end{equation}
If \(h=0\), then
\begin{equation}
 \label{eq:grand-free-energy-law}
 \frac{\mathrm d}{\mathrm dt}\mathcal F_\theta(\rho_t)
 =-\theta^2\int
 \rho_t
 \left\langle
 \nabla\log\left(\frac{\rho_t}{\pi_\theta}\right),
 \mathbb M
 \nabla\log\left(\frac{\rho_t}{\pi_\theta}\right)
 \right\rangle\mathrm dx
 \leq0 .
\end{equation}
\end{theorem}

\begin{proof}
Differentiate \eqref{eq:grand-relative-free-energy} and use
\(\int\partial_t\rho_t\,\mathrm dx=0\).  This gives
\[
 \frac{\mathrm d}{\mathrm dt}\mathcal F_\theta(\rho_t)
 =\theta\int
 \partial_t\rho_t\log\left(\frac{\rho_t}{\pi_\theta}\right)\mathrm dx .
\]
Insert \(\partial_t\rho_t=-\nabla\cdot J_{\rho_t}\) and integrate by parts.
For an unbounded domain, first use \(\chi_R\) in this calculation.
The integrable envelope justifies differentiation and passage to the
limit on the entropy side; the stated flux remainders remove the
boundary contributions. To check the reversible term explicitly, write
\[
 \int \rho_t b_{\mathrm{rev}}\cdot\nabla\log f_t\,\mathrm dx
 =\int\pi_\theta b_{\mathrm{rev}}\cdot\nabla f_t\,\mathrm dx=0.
\]
This uses \(\nabla\cdot(\pi_\theta b_{\mathrm{rev}})=0\) and its
own boundary condition. Inserting
\eqref{eq:grand-irreversible-current} gives the factor \(\theta^2\) in
\eqref{eq:grand-free-energy-law}: one factor comes from the definition of
\(\mathcal F_\theta\), and the second from the irreversible current.
Positive semidefiniteness of \(\mathbb M\) gives the inequality.  Under the
exact degeneracy \(\mathbb M\nabla E=0\), total energy is conserved and the
state space decomposes into energy leaves.  Irreducibility, Poincare,
log-Sobolev, or Harris hypotheses can therefore give uniqueness only on a
declared leaf (or within another invariant component).  A unique globally
attracting law requires an open reservoir that breaks exact total-energy
conservation or an enlarged state description in which the conserved total
energy is fixed.
\end{proof}

With a general external or controlled drive,
\begin{equation}
 \label{eq:grand-forced-free-energy}
 \frac{\mathrm d}{\mathrm dt}\mathcal F_\theta(\rho_t)
 =-\theta\Sigma(\rho_t)+\mathcal W_h(\rho_t),
\end{equation}
where
\begin{equation}
 \label{eq:grand-entropy-production}
 \Sigma(\rho)
 :=\int
 \frac{J_{\mathrm{irr}}[\rho]^\mathsf T
       (\theta\mathbb M)^\dagger
       J_{\mathrm{irr}}[\rho]}{\rho}\,\mathrm dx\geq0 .
\end{equation}
With \eqref{eq:grand-irreversible-current}, this is equivalently
\[
 \Sigma(\rho)=\theta\int\rho\,
 \left\langle\nabla\log(\rho/\pi_\theta),
 \mathbb M\nabla\log(\rho/\pi_\theta)\right\rangle\,\mathrm dx,
\]
so the unforced identity is \(\mathrm d\mathcal F_\theta/\mathrm dt
=-\theta\Sigma\), consistently with \eqref{eq:grand-free-energy-law}.
The drive term in \eqref{eq:grand-forced-free-energy} is, under the
same zero-flux boundary condition,
\begin{equation}
 \label{eq:grand-external-work}
 \mathcal W_h(\rho)
 :=\theta\int_{\mathcal X_{a,N}}
 \rho\,\left\langle h,
 \nabla\log\left(\frac{\rho}{\pi_\theta}\right)\right\rangle\,\mathrm dx .
\end{equation}
This term is not sign-definite: it is the external-plus-control drive measured
 against the thermodynamic score.  Optimality of \(u\), positivity of the joint
 metric, or a nonzero cross block does not imply that this term vanishes.
 The expression assumes that time-reversal parities and boundary conditions
 have been specified.  Momentum-, magnetic-, and gauge-odd variables require
 the corresponding generalized time-reversal decomposition.  This is the
 parity-aware convention of
 \eqref{eq:generalized-detailed-balance}--\eqref{eq:generator-parity-relations},
 not a classification based only on whether the drift or diffusion
 coefficient is zero.

\begin{theorem}[Finite-regulator entropy-increase law]
\label{thm:grand-entropy-increase}
Assume the hypotheses of Theorem~\ref{thm:grand-free-energy}, the
degeneracy conditions \eqref{eq:grand-degeneracy}, and the pointwise
energy-compatibility condition
\[
 \mathbb M(x)\nabla E(x)=0 .
\]
Assume in addition that the reference-measure correction is included in the
drift as in \eqref{eq:grand-reversible-irreversible-drift}, that the boundary
flux vanishes, and that the heat-reservoir variables have been included so
that this degeneracy represents conservation of total energy. At a
reflecting boundary, use conormal reflection in the direction
\(\mathbb M n\), or require separately that the reflection field
annihilate \(E\); zero probability flux alone does not remove the
energy change caused by an arbitrary reflection direction.
Assume that the total drive
\(h=f_{\mathrm{ext}}+\mathbb B_{0,a,N}u\) vanishes. Require, at every
time in question,
\[
 \int\rho_t\bigl(|E|+|s|+|\log(\rho_t/m)|\bigr)\,\mathrm dx<\infty.
\]
This condition makes the following energy--entropy decomposition an
identity of finite quantities. A finite partition function alone is
insufficient. Define the
dimensionless entropy and mean energy by
\begin{equation}
\label{eq:grand-thermodynamic-entropy}
 \begin{gathered}
 \mathscr S(\rho)
 :=\int_{\mathcal X_{a,N}}\rho(x)s(x)\,\mathrm dx \quad-\int_{\mathcal X_{a,N}}
       \rho(x)\log\!\left(\frac{\rho(x)}{m(x)}\right)\mathrm dx, \\
 \mathscr E(\rho)
 :=\int_{\mathcal X_{a,N}}\rho(x)E(x)\,\mathrm dx .
\end{gathered}
\end{equation}
Then
\begin{equation}
\label{eq:grand-entropy-increase}
 \frac{\mathrm d}{\mathrm dt}\mathscr E(\rho_t)=0,
 \qquad
 \frac{\mathrm d}{\mathrm dt}\mathscr S(\rho_t)
 =\Sigma(\rho_t)\geq0 .
\end{equation}
Thus the entropy-increase law is a consequence of the irreversible current
and energy degeneracy, not of the mere presence of a nonzero diffusion
coefficient.
\end{theorem}

\begin{proof}
The definition of the Gibbs density in
\eqref{eq:grand-gibbs-density} gives the exact algebraic identity
\begin{equation}
\label{eq:grand-energy-entropy-free-energy}
 \mathcal F_\theta(\rho)
 =\mathscr E(\rho)-\theta\mathscr S(\rho)+\theta\log Z_\theta .
\end{equation}
We first verify energy conservation.  The reversible contribution to the
generator applied to \(E\) is
\[
 \langle\nabla E,\mathbb L\nabla E\rangle=0
\]
because \(\mathbb L^\mathsf T=-\mathbb L\).  The term
\(\langle\nabla E,\mathbb M\nabla s\rangle\) vanishes because
\(\mathbb M\nabla E=0\), and the term
\(-\langle\nabla E,\mathbb M\nabla E\rangle\) vanishes by the same
condition.  Finally, the It\^o correction and the reference-measure drift
combine as
\[
 \theta\,\mathbb M_{ij}\partial_{ij}E
 +\theta\,\beta_{m,i}\partial_iE
 =\theta\,m^{-1}\partial_j
       \bigl(m\mathbb M_{ij}\partial_iE\bigr)=0 ,
\]
where the last equality uses \(\mathbb M\nabla E=0\) pointwise.
There is also a direct pathwise justification: positive semidefiniteness
gives \(\mathbb M^{1/2}\nabla E=0\), so both the It\^o drift
\(\mathcal L E\) and the stochastic coefficient of \(E(X_t)\) vanish.
The boundary term vanishes by the stated reflection condition.
Stopped It\^o identities and conservativeness therefore give
\(E(X_t)=E(X_0)\) almost surely. The finite initial energy moment
then proves conservation of its expectation without using an
unjustified unbounded test in the generator domain. The free-energy theorem and the driven
free-energy formula with \(h=0\) give
\[
 \frac{\mathrm d}{\mathrm dt}\mathcal F_\theta(\rho_t)
 =-\theta\Sigma(\rho_t).
\]
Differentiate \eqref{eq:grand-energy-entropy-free-energy}, use
\(\mathrm d\mathscr E/\mathrm dt=0\) and the constancy of \(\theta\) and
\(Z_\theta\), and divide by \(-\theta\).  This yields
\(\mathrm d\mathscr S/\mathrm dt=\Sigma\geq0\), as claimed.
\end{proof}

The condition \(h=0\) is essential for the monotonicity statement as written:
it requires both zero external drive and zero control drift, unless a separate
orthogonality or reservoir cancellation is proved.  More generally, the same
calculation gives the exact controlled balances
\begin{equation}
 \label{eq:grand-controlled-energy-entropy-balance}
 \begin{gathered}
 \frac{\mathrm d}{\mathrm dt}\mathscr E(\rho_t)
 =\int\rho_t\langle h_t,\nabla E\rangle\,\mathrm dx, \quad \frac{\mathrm d}{\mathrm dt}\mathscr S(\rho_t)
 =\Sigma(\rho_t)
 +\frac1\theta\int\rho_t\langle h_t,\nabla E\rangle\,\mathrm dx \\
 \quad-\int\rho_t\left\langle h_t,
 \nabla\log(\rho_t/\pi_\theta)\right\rangle\,\mathrm dx .
\end{gathered}
\end{equation}
Indeed, the reference generator annihilates \(E\) by the antisymmetry,
degeneracy, and reservoir hypotheses used in the proof, leaving only the
first displayed drive term.  Combining this identity with
\eqref{eq:grand-forced-free-energy} and
\eqref{eq:grand-energy-entropy-free-energy} gives the second.  Neither term
has a fixed sign for a general control.  The theorem is therefore stated for
the total energy of the enlarged, undriven finite regulator rather than for an
isolated kinetic-energy equation.

\subsection{Ergodic control and the HJB constant}
\label{subsec:grand-ergodic-hjb}

For the long-time objective
\begin{equation}
 \label{eq:grand-ergodic-cost}
 \lambda(u)
 :=\limsup_{T\to\infty}\frac1T
 \mathbb E^u\int_0^T
 \left[\ell_{\mathrm{cl}}^E(X_t)
 +\frac12\langle u_t,\mathcal R_{\mathrm u}u_t\rangle\right]
 \mathrm dt ,
\end{equation}
the stationary HJB equation is
 \begin{equation}
  \label{eq:grand-stationary-hjb}
 -\lambda_\ast+
 \inf_u\left\{
 \mathcal L^u v(x)+\ell_{\mathrm{cl}}^E(x)
 +\frac12\langle u,\mathcal R_{\mathrm u}u\rangle
 \right\}=0 .
\end{equation}
The constant \(\lambda_\ast\) is an ergodic average cost per unit stochastic
time.  Adding a constant to the running cost shifts \(\lambda_\ast\), but this
normalization has no automatic interpretation as a Lorentzian vacuum-energy
density.  Such an interpretation would require a separately derived,
dimensionally consistent, diffeomorphism-covariant, and regulator-independent
matching map.  In particular, one would have to prove the existence of a
finite limit of the form
\begin{equation}
 \label{eq:ergodic-cost-vacuum-matching-target}
 \rho_{\Lambda}^{\mathrm{ctrl}}
 =\lim_{a\downarrow0,\,N\to\infty}
 c_{a,N}\lambda_\ast^{a,N}
\end{equation}
with a fixed conversion coefficient \(c_{a,N}\), and then show that this
quantity enters the covariant effective action.  No such identification is
assumed here.

\subsection{Finite Galerkin stochastic Navier--Stokes branch}
\label{subsec:grand-galerkin-ns}

We now make the hydrodynamic part of the regulated construction explicit.
This subsection is a finite-dimensional realization of the common stochastic
law, not a proof of global regularity for the three-dimensional Navier--Stokes
equations.  Let \(\mathbb T^3\) be the periodic three-torus, let
\(H\) be the real \(L^2\)-space of mean-zero divergence-free vector fields,
and let \(P_N:H\to H_N\) be the orthogonal projection onto a finite set of
Fourier modes.  Write \(A_N=P_N(-\Delta)P_N\) for the positive Galerkin
Stokes operator and
\[
 B_N(x,y):=P_N\,P\bigl((x\!\cdot\!\nabla)y\bigr),
 \qquad x,y\in H_N,
\]
where \(P\) is the Leray projection.  The periodic integration-by-parts
identity \(\nabla\!\cdot x=0\) gives
\begin{equation}
 \label{eq:grand-ns-cancellation}
 \langle x,B_N(x,x)\rangle_H=0,
 \qquad x\in H_N .
\end{equation}
Indeed, projection does not change the pairing with \(x\in H_N\), and
\[
 \langle x,(x\!\cdot\!\nabla)x\rangle_H
 =\frac12\int_{\mathbb T^3}x\!\cdot\!\nabla|x|^2\,\dd z
 =-\frac12\int_{\mathbb T^3}(\nabla\!\cdot x)|x|^2\,\dd z=0.
\]

Let \(Q_N=Q_N^{\mathsf T}\succeq0\) be a finite-dimensional covariance,
let \(f_N\in H_N\), and let \(W_t^N\) be a standard Brownian motion in
\(H_N\).  The regulated stochastic Navier--Stokes equation is
\begin{equation}
 \label{eq:grand-regulated-ns}
 \begin{aligned}
 \dd X_t^N
 &=\bigl[-\nu_{\mathrm v}A_NX_t^N-B_N(X_t^N,X_t^N)+f_N\bigr]\,\dd t\\
 &\quad+\sqrt{2\theta Q_N}\,\dd W_t^N,
 \qquad \nu_{\mathrm v}>0,\quad \theta\geq0 .
\end{aligned}
\end{equation}

The coefficients \(\nu_{\mathrm v}\) and \(Q_N\) in this realization are
initially effective data.  Their thermodynamic consistency can be tested
before attempting a microscopic derivation.  If the unforced linearized
process has stationary covariance \(C_N\), then its covariance equation is
\begin{equation}\label{eq:ns-covariance-lyapunov}
 \nu_{\mathrm v}(A_NC_N+C_NA_N)
 =2\theta Q_N .
\end{equation}
For the kinetic Gibbs law with \(C_N=\theta I_{H_N}\) and \(\theta>0\), this reduces to
\begin{equation}\label{eq:ns-equilibrium-fdt}
 Q_N=\nu_{\mathrm v}A_N .
\end{equation}
At \(\theta=0\), the Lyapunov equation becomes \(0=0\) for this formal
choice and does not imply \(Q_N=\nu_{\mathrm v}A_N\).  Moreover, a stationary
covariance is not by itself detailed balance.  The unforced linear process has
zero stationary probability current only if
\begin{equation}\label{eq:ns-linear-detailed-balance}
 \nu_{\mathrm v}A_NC_N=\theta Q_N
 \quad\text{and hence}\quad
 \nu_{\mathrm v}C_NA_N=\theta Q_N,
\end{equation}
with the required commutation and domain conditions.  Driven turbulence is
generically outside this zero-current case.
For the nonlinear Galerkin equation, invariance of that law additionally
requires the finite-mode convection vector field to be divergence free in
phase space as well as energy preserving.  General driven turbulence need not
satisfy \eqref{eq:ns-equilibrium-fdt}; its stationary current then records
detailed-balance breaking.

A derivation from the master dynamics would start with a projection onto the
resolved velocity modes and an orthogonal unresolved force.  The exact
Mori--Zwanzig form is schematically
\begin{equation}\label{eq:ns-mori-zwanzig-target}
 \dot U_t^N
 =\mathcal B_N(U_t^N)
 -\int_0^tK_N(t-s)U_s^N\,\dd s
 +\eta_N(t),
\end{equation}
and equilibrium microscopic reversibility would impose a generalized
Langevin second fluctuation--dissipation relation of the form
\begin{equation}\label{eq:ns-green-kubo-target}
 \mathbb E_{\pi_\theta}
 \bigl[\eta_N(t)\otimes\eta_N(s)\bigr]
 =\theta K_N(|t-s|)
\end{equation}
in the chosen normalization \cite{Mori1965,Zwanzig1961}.  A transport
coefficient requires in addition the relevant stress autocorrelation
Green--Kubo formula; for a homogeneous shear channel, one conventional
normalization is
\begin{equation}\label{eq:ns-stress-green-kubo}
\nu_{\mathrm v}
 =\frac{1}{\rho_{\mathrm m}\theta V}\int_0^\infty
 \mathbb E_{\pi_\theta}\!\left[\Pi_{xy}(t)\Pi_{xy}(0)\right]_{\!c}\,\mathrm dt,
\end{equation}
where \(V\) is the volume, \(\rho_{\mathrm m}>0\) is the mean mass density,
and \(\Pi_{xy}\) is the volume-integrated shear stress in this convention.
The formula without \(\rho_{\mathrm m}\) gives dynamic viscosity, whereas
\(\nu_{\mathrm v}\) is kinematic viscosity.  Unit mass density recovers
the normalized convention.  Other stress normalizations require their
corresponding volume and density factors \cite{Kubo1957}.  A controlled short-memory limit must then
show that the memory term converges to
\(\nu_{\mathrm v}A_NU_t^N\) and that the noise converges to the covariance
\(Q_N\).  Equations \eqref{eq:ns-covariance-lyapunov}--\eqref{eq:ns-green-kubo-target}
are the missing constitutive interface; the energy identity below does not
derive them by itself.

\subsubsection{An exactly eliminable memory channel}
\label{subsec:grand-exact-memory}

The projection methods of Zwanzig and Mori preserve the unresolved
dynamics as memory rather than replacing it immediately by viscosity
\cite{Zwanzig1961,Mori1965}.  An exactly soluble regulated example
shows what this approach contributes to the present interface.
Let \(x\) be a resolved coordinate, \(z\) an unresolved coordinate,
and \(W_1,W_2\) independent Brownian motions.  Fix
\(a,b,\theta>0\), \(c\in\R\), and consider
\begin{equation}\label{eq:grand-memory-mother-OU}
\begin{aligned}
 \dd x_t&=(-a x_t+c z_t)\,\dd t+\sqrt{2a\theta}\,\dd W_{1,t},\\
 \dd z_t&=(-c x_t-b z_t)\,\dd t+\sqrt{2b\theta}\,\dd W_{2,t}.
\end{aligned}
\end{equation}
Its energy is \(E=(x^2+z^2)/2\).  The cross coupling is generated by
the antisymmetric matrix
\(\left(\begin{smallmatrix}0&c\\-c&0\end{smallmatrix}\right)\);
it conserves \(E\) and is not an external drive.  The mobility is
\(\operatorname{diag}(a,b)\), and the invariant density is
\(\pi_\theta(x,z)=(2\pi\theta)^{-1}e^{-(x^2+z^2)/(2\theta)}\).
Writing the drift matrix as \(B\), direct substitution verifies
\begin{equation}\label{eq:grand-memory-lyapunov-parity}
\begin{aligned}
 B(\theta I)+(\theta I)B^{\mathsf T}
       +2\theta\operatorname{diag}(a,b)&=0,\\
 PBP=B^{\mathsf T},\qquad P&=\operatorname{diag}(1,-1).
\end{aligned}
\end{equation}
Thus the stationary mother law is reversible under the declared parity
\((x,z)\mapsto(x,-z)\), despite its reversible circulating current.

Variation of constants in the second equation gives
\begin{equation}\label{eq:grand-memory-eliminated-z}
 z_t=e^{-bt}z_0-c\int_0^t e^{-b(t-s)}x_s\,\dd s
      +\sqrt{2b\theta}\int_0^t e^{-b(t-s)}\,\dd W_{2,s}.
\end{equation}
Substituting this expression into the first equation yields the exact
generalized Langevin equation
\begin{equation}\label{eq:grand-memory-exact-gle}
\begin{gathered}
 \dd x_t=\left[-a x_t-\int_0^tK_b(t-s)x_s\,\dd s
                         +\eta_t\right]\dd t
               +\sqrt{2a\theta}\,\dd W_{1,t}, \\
 K_b(t)=c^2e^{-bt},\qquad t\geq0, \quad \eta_t=c e^{-bt}z_0
       +c\sqrt{2b\theta}\int_0^t e^{-b(t-s)}\,\dd W_{2,s}.
\end{gathered}
\end{equation}
For Gibbs initial data, \(z_0\sim\mathcal N(0,\theta)\) is independent
of \(x_0\) and the future Brownian increments.  For \(t\geq s\), the
initial contribution to \(\E\eta_t\eta_s\) is
\(c^2\theta e^{-b(t+s)}\); the Brownian contribution is
\(c^2\theta[e^{-b(t-s)}-e^{-b(t+s)}]\).  Their sum gives
\begin{equation}\label{eq:grand-memory-colored-fdt}
 \E\eta_t\eta_s=\theta c^2e^{-b|t-s|}
               =\theta K_b(|t-s|).
\end{equation}
The initial term cannot be dropped for an exact stationary
fluctuation--dissipation relation.  Non-Gibbs initial data introduce an
initial-slip transient and need not satisfy this covariance identity.
At finite \(b\), the resolved process is generally non-Markovian;
\(\mathcal Lx=-ax+cz\) does not descend through the projection onto
\(x\).  Proposition~\ref{prop:grand-coordinate-identification} therefore
does not license an exact one-coordinate Markov closure.

The short-memory limit is explicit.  Set \(c^2=\gamma b\), with
\(\gamma>0\) fixed, and let \(b\to\infty\).  The causal kernel has
total integral \(\gamma\).  For a differentiable resolved test history,
integration by parts gives
\begin{equation}\label{eq:grand-memory-short-error}
\begin{aligned}
 \int_0^t\gamma b e^{-b(t-s)}x_s\,\dd s-\gamma x_t
 &=-\gamma e^{-bt}x_0
   -\gamma\int_0^t e^{-b(t-s)}\dot x_s\,\dd s,\\
 \left|\int_0^tK_b(t-s)x_s\,\dd s-\gamma x_t\right|
 &\leq\gamma e^{-bt}|x_0|
             +\frac\gamma b\sup_{0\leq s\leq t}|\dot x_s|.
\end{aligned}
\end{equation}
This bound applies to smooth histories, not to individual Brownian paths.
For the stationary Gaussian diffusion, convergence can instead be checked
from its exact spectral density.  With the two-sided convention
\(\E x_t x_0=(2\pi)^{-1}\int e^{i\omega t}S_x(\omega)\,\dd\omega\),
solving the two linear Fourier equations gives
\begin{equation}\label{eq:grand-memory-spectrum}
 S_x(\omega)
 =\frac{2\theta\{a(b^2+\omega^2)+bc^2\}}
        {(ab+c^2-\omega^2)^2+(a+b)^2\omega^2}.
\end{equation}
At every fixed frequency, and uniformly on each bounded frequency band,
this tends to
\begin{equation}\label{eq:grand-memory-markov-spectrum}
 S_x^{\mathrm{eff}}(\omega)
 =\frac{2\theta(a+\gamma)}{(a+\gamma)^2+\omega^2}.
\end{equation}
The limit is the spectrum of
\(\dd x_t=-(a+\gamma)x_t\,\dd t+
\sqrt{2\theta(a+\gamma)}\,\dd W_t\).  Both the added damping and its
thermal noise follow from the eliminated channel.
Each nonnegative spectrum has integral \(2\pi\theta\), as follows
from the exactly stationary covariance.  Pointwise convergence and this
common integral imply \(L^1\) spectral convergence by Scheffe's lemma.
The covariance functions therefore converge uniformly, and the centered
stationary Gaussian finite-dimensional distributions converge to those
of the effective OU process.  This argument does not assert an arbitrary
nonlinear or nonstationary path-space limit.  More directly,
\(\widehat K_b(\omega)=\gamma b/(b+i\omega)\), so
\begin{equation}\label{eq:grand-memory-frequency-error}
 |\widehat K_b(\omega)-\gamma|
 \leq\gamma|\omega|/b,
 \qquad
 S_\eta(\omega)=\frac{2\theta\gamma b^2}{b^2+\omega^2}.
\end{equation}
Thus a finite-frequency colored component and a dispersive response provide
a measurable rejection criterion for the instantaneous white-noise
approximation.  They are conditional finite-model relations, not a new
universal law.  Importantly, the exact equilibrium model has zero
physical-parity entropy production: memory alone does not create a time
arrow.  The example establishes a mechanism and its error scale;
deriving a nonlinear fluid kernel from the master fields still requires
its specified projection and independently calculated stress correlations.

\paragraph{Finite-memory spectral comparison.}
For the dimensionless synthetic values \(a=0.6\), \(\gamma=0.9\),
\(\theta=0.7\), Figure~\ref{fig:grand-classical-memory} compares
\eqref{eq:grand-memory-spectrum} with the instantaneous limit for
\(b\in\{1,5,20,100\}\).  On \(0\leq\omega\leq3\), the maximum
relative spectral differences are respectively
\(0.622\), \(0.208\), \(0.0658\), and \(0.0143\), rounded upward.
The variance remains \(\theta\) in every case; spectral shape, rather
than variance alone, distinguishes the memory channel.  Numerical
integration of \(S_x/2\pi\) gives variance errors below
\(1.12\times10^{-16}\) for these examples.  In 100 independently
generated parameter cases, the stationary covariance identity has
maximum normalized residual \(8.12\times10^{-16}\), and deterministic
variation-of-constants elimination agrees with an independently
integrated auxiliary memory coordinate to normalized error
\(3.05\times10^{-12}\).  These results concern specified linear
models and do not supply a nonlinear Navier--Stokes closure.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{classical_memory_comparison.pdf}
\caption{Exact resolved spectra for increasing unresolved relaxation
rate \(b\), with \(c^2/b=\gamma\) fixed.  The dashed curve is the
Markov-limit spectrum.  The right panel shows relative spectral
differences; equal equilibrium variances do not imply equal transport
responses.  All parameters are synthetic and dimensionless.}
\label{fig:grand-classical-memory}
\end{figure}

The hydrodynamic variables enter through a declared projection, rather than
through a change of notation.  Let
\(\Pi_{\mathrm{NS}}^{a,N}:\mathcal X_{a,N}\to H_N\) be a chosen \(C^2\) map from
the regulated master variables to the velocity modes and write
\(U_t^N=\Pi_{\mathrm{NS}}^{a,N}(X_t)\).  Denote the generator of the
unprojected reference process (with \(u=0\)) by \(\mathcal L_{a,N}\).  The
statement
that the projected process is the Navier--Stokes branch is the
generator-matching condition
\begin{equation}
 \label{eq:grand-ns-projection-match}
 \mathcal L_{a,N}(F\circ\Pi_{\mathrm{NS}}^{a,N})(x)
 =\mathcal L_N^{\mathrm{NS}}F\bigl(\Pi_{\mathrm{NS}}^{a,N}(x)\bigr),
 \qquad F\in C_b^2(H_N),
\end{equation}
where
\begin{equation}
 \label{eq:grand-ns-generator}
 \mathcal L_N^{\mathrm{NS}}F(u)
 =\left\langle-\nu_{\mathrm v}A_Nu-B_N(u,u)+f_N,\nabla F(u)\right\rangle_H
  +\theta\operatorname{Tr}\bigl(Q_ND^2F(u)\bigr).
\end{equation}
Equation~\eqref{eq:grand-ns-projection-match} is an interface hypothesis to
be checked for a concrete master model; it is not a consequence of the
existence of a common action symbol.  If the two associated martingale
problems are well posed, the matching condition gives equality of the
finite-dimensional laws for matching initial data, and the energy identities
below then apply to the projected master process.

The time parameter in this equality is initially the regulated stochastic
evolution parameter.  Interpreting it as laboratory fluid time requires a
calibration and limit theorem, for example
\begin{equation}\label{eq:ns-physical-time-calibration}
 t_{\mathrm{phys}}=c_{a,N}t_{\mathrm{stoch}},
 \qquad
 c_{a,N}>0,
 \qquad
 c_{a,N}^{-1}\mathcal L_{a,N}^{\mathrm{proj}}
 \longrightarrow\mathcal L_{\mathrm{phys}}^{\mathrm{NS}}
\end{equation}
on a determining core.  The finite-mode identities remain exact in the
auxiliary parameter, but no identification with measured time is claimed
until \eqref{eq:ns-physical-time-calibration} is proved.

If the projected branch is to be interpreted as a relativistic fluid coupled
to the Lorentzian geometric sector, an additional constitutive interface is
required.  The candidate equations must include
\begin{equation}\label{eq:relativistic-fluid-interface}
 \nabla_\mu T_{\mathrm{tot}}^{\mu\nu}=0,
 \qquad D_\mu J_a^{\mu}=0,
 \qquad \nabla_\mu s^{\mu}\geq0,
\end{equation}
with the stress tensor, gauge currents, entropy current, and their frame
conditions defined by the same renormalized effective action.  Causal and
stable dissipative closure requires a hyperbolic transient theory, such as a
specified Israel--Stewart or BDNK-type realization, together with a proof that
all characteristic speeds lie inside the physical light cone
\cite{IsraelStewart1979}.  The nonrelativistic Galerkin identities in this
section do not supply that proof.  At the quantum interface, a
Schwinger--Keldysh construction would additionally have to satisfy unitarity,
reality, KMS, and dynamical-KMS constraints.  These are completion conditions
for a relativistic thermodynamic realization, not assumptions hidden in the
finite \(\mathbb T^3\) Navier--Stokes regulator.

The coefficients are smooth on the finite-dimensional space \(H_N\), so a
unique maximal strong solution exists.  The energy estimate below prevents
finite-time escape and therefore makes the solution global.  This is the
precise sense in which the present construction supplies a stochastic
Navier--Stokes branch: both the mode cutoff \(N\) and the covariance
\(Q_N\) are part of the statement.

\begin{proposition}[Finite-regulator energy identity]
\label{prop:grand-ns-energy}
For a solution of \eqref{eq:grand-regulated-ns},
\begin{equation}
 \label{eq:grand-ns-ito-energy}
 \begin{aligned}
 \dd\frac{|X_t^N|_H^2}{2}
 &=\left[-\nu_{\mathrm v}\|A_N^{1/2}X_t^N\|_H^2
         +\langle f_N,X_t^N\rangle_H
         +\theta\operatorname{Tr}Q_N\right]\dd t\\
 &\quad+\sqrt{2\theta}\,
       \bigl\langle Q_N^{1/2}X_t^N,\dd W_t^N\bigr\rangle_H .
 \end{aligned}
\end{equation}
In particular, if \(\lambda_{1,N}>0\) is the smallest eigenvalue of
\(A_N\), then
\begin{equation}\label{eq:normalized-I-58}
\begin{aligned}
 \dd\frac{|X_t^N|_H^2}{2}
 &\leq\left[-\frac{\nu_{\mathrm v}\lambda_{1,N}}{2}|X_t^N|_H^2
       +\frac{|f_N|_H^2}{2\nu_{\mathrm v}\lambda_{1,N}}
       +\theta\operatorname{Tr}Q_N\right]\dd t\\
 &\quad+\sqrt{2\theta}\,
   \bigl\langle Q_N^{1/2}X_t^N,\dd W_t^N\bigr\rangle_H .
\end{aligned}
\end{equation}
Consequently the finite-dimensional solution is global and has a second-moment
bound on every bounded time interval.  The bound is uniform in time for fixed
\(N\); no uniformity in the cutoff \(N\) is asserted.
\end{proposition}

\begin{proof}
Apply It\^o's formula to \(V(x)=|x|_H^2/2\).  Its first derivative is
\(DV(x)h=\langle x,h\rangle_H\), and its second derivative is the identity
on \(H_N\).  The drift contribution is therefore
\[
 \left\langle X_t^N,-\nu_{\mathrm v}A_NX_t^N-B_N(X_t^N,X_t^N)+f_N\right\rangle_H
 =-\nu_{\mathrm v}\|A_N^{1/2}X_t^N\|_H^2
   +\langle f_N,X_t^N\rangle_H,
\]
where \eqref{eq:grand-ns-cancellation} removes the quadratic term.  The
quadratic variation of the martingale part is
\(2\theta\langle Q_NX_t^N,X_t^N\rangle_H\,\dd t\), while the Hessian term
in It\^o's formula contributes \(\theta\operatorname{Tr}Q_N\,\dd t\).
This proves \eqref{eq:grand-ns-ito-energy}.  The inequality follows from
\(\langle f_N,x\rangle_H\leq
\frac{\nu_{\mathrm v}\lambda_{1,N}}2|x|_H^2+
\frac{|f_N|_H^2}{2\nu_{\mathrm v}\lambda_{1,N}}\) and
\(\|A_N^{1/2}x\|_H^2\geq\lambda_{1,N}|x|_H^2\).  Localizing at the exit time
from a ball, taking expectations, and then letting the radius tend to
infinity gives the stated moment bound.  The bound rules out explosion of a
finite-dimensional locally Lipschitz SDE.
\end{proof}

\begin{proposition}[Existence and moments at a fixed fluid regulator]
\label{prop:grand-ns-invariant-existence}
For the coefficients in \eqref{eq:grand-regulated-ns}, assume
\(\nu_{\mathrm v}>0\), \(\lambda_{1,N}>0\), fixed \(f_N\in H_N\),
and fixed nonnegative covariance \(Q_N\).  The finite-dimensional process
has a Feller semigroup and at least one invariant probability \(\mu_N\)
with every finite polynomial moment.  This statement does not assert
uniqueness, detailed balance, or estimates uniform in \(N\).
\end{proposition}

\begin{proof}
For fixed \(N\), the coefficients are locally Lipschitz and the solution
is global by Proposition~\ref{prop:grand-ns-energy}.  Solutions depend
continuously on their initial data before exit from a compact ball.
The stopped energy estimate bounds the probability of exit before any
fixed time by \(C_{N,t,K}/R^2\), uniformly for initial states in a
compact set \(K\).  Letting \(R\to\infty\) and using bounded convergence
for a bounded continuous test proves the Feller property.  Thus
local continuous dependence is sufficient even though the quadratic
convection field is not globally Lipschitz.

Writing \(c_N=\nu_{\mathrm v}\lambda_{1,N}\), the energy inequality gives
\begin{equation}\label{eq:grand-ns-uniform-second-moment}
\E|X_t^N|_H^2\leq e^{-c_Nt}|X_0^N|_H^2
                 +K_N(1-e^{-c_Nt}), \quad K_N=\frac{|f_N|_H^2}{\nu_{\mathrm v}^2\lambda_{1,N}^2}
       +\frac{2\theta\operatorname{Tr}Q_N}
                    {\nu_{\mathrm v}\lambda_{1,N}}.
\end{equation}
For a deterministic initial state \(x\), define the occupation laws by
\begin{equation}\label{eq:grand-ns-occupation-law}
 \mu_T=\frac1T\int_0^T\Law(X_s^{N,x})\,\dd s.
\end{equation}
They satisfy
\(\sup_{T\geq1}\mu_T(\{|y|_H>R\})\leq
(|x|_H^2+K_N)/R^2\).  In finite dimension closed balls are compact,
so these laws are tight.  If \(\mu_{T_j}\Rightarrow\mu_N\), the
semigroup identity gives, for \(F\in C_b(H_N)\) and \(s\geq0\),
\begin{equation}\label{eq:grand-ns-occupation-invariance}
 \left|\int P_sF\,\dd\mu_T-\int F\,\dd\mu_T\right|
 \leq\frac{2s\|F\|_\infty}{T}.
\end{equation}
The Feller property permits passage to the weak limit, proving invariance.
This is the finite-dimensional application of the occupation-measure
argument given in \eqref{eq:invariant_boundary_terms}.

Higher moments require no new cancellation.  Put
\(V_p(x)=(1+|x|_H^2)^p\), for an integer \(p\geq1\), and
\(z=1+|x|_H^2\).  Direct differentiation yields
\begin{equation}\label{eq:grand-ns-polynomial-lyapunov}
\begin{aligned}
 \mathcal L_NV_p(x)
 &=2p z^{p-1}\bigl[-\nu_{\mathrm v}\langle A_Nx,x\rangle_H
                         +\langle f_N,x\rangle_H\bigr]\\
 &\quad+2\theta p z^{p-1}\operatorname{Tr}Q_N
       +4\theta p(p-1)z^{p-2}\langle Q_Nx,x\rangle_H\\
 &\leq-\tfrac12p\nu_{\mathrm v}\lambda_{1,N}V_p(x)+C_{p,N}.
\end{aligned}
\end{equation}
The convection term vanishes because \(\nabla V_p\) is radial and
\(\langle x,B_N(x,x)\rangle_H=0\).  For the inequality, first use
\(2\langle f_N,x\rangle_H\leq
\nu_{\mathrm v}\lambda_{1,N}|x|_H^2+
|f_N|_H^2/(\nu_{\mathrm v}\lambda_{1,N})\) and
\(\langle Q_Nx,x\rangle_H\leq\|Q_N\||x|_H^2\).
The remaining positive terms have order at most \(z^{p-1}\), whereas
the negative term has order \(z^p\); absorbing the former gives the
finite constant \(C_{p,N}\).  Localization and Fatou's lemma now bound
\(\sup_{t\geq0}\E V_p(X_t^{N,x})\) for every fixed \(p\).
Lower semicontinuity along the same convergent occupation subsequence
gives \(\int V_p\,\dd\mu_N<\infty\) for every integer \(p\).
These moments justify the cubic shell-flux averages below.  They need
not be uniform as the number of retained modes grows.
\end{proof}

\begin{proposition}[A classical small-set route to regulated uniqueness]
\label{prop:grand-ns-harris-route}
Fix \(h>0\) and let \(P=P_h\) be the transition operator of the
fixed-regulator fluid process.  Put \(V(x)=|x|_H^2\).  Suppose
\begin{equation}\label{eq:grand-ns-harris-hypotheses}
\begin{gathered}
 PV\leq\zeta V+K,\qquad 0<\zeta<1,\quad K>0, \\
 P(x,\cdot)\geq\alpha\nu_0(\cdot)
     \quad\text{for }V(x)\leq R, 0<\alpha<1,\qquad R>2K/(1-\zeta),
\end{gathered}
\end{equation}
where \(\nu_0\) is a probability measure.  The first condition follows
from \eqref{eq:grand-ns-uniform-second-moment} with
\(\zeta=e^{-c_Nh}\), and with any positive upper bound on
\(K_N(1-e^{-c_Nh})\).  The minorization condition is additional.
Choose \(0<\alpha_0<\alpha\), set \(w=\alpha_0/K\), and define
\begin{equation}\label{eq:grand-ns-harris-rate}
 \zeta_0=\zeta+2K/R<1,
 \qquad
 r=\max\left\{1-\alpha+\alpha_0,
                  \frac{2+wR\zeta_0}{2+wR}\right\}<1.
\end{equation}
Then \(P\) contracts the weighted total-variation distance
\(\|\mu-\nu\|_w:=\int(1+wV)\,|\mu-\nu|\) by the factor \(r\)
on probability measures with finite \(V\)-moment.  In particular,
the fluid invariant probability is unique and
\begin{equation}\label{eq:grand-ns-harris-convergence}
 \|P_{nh}^*\mu-\mu_N\|_w
 \leq r^n\|\mu-\mu_N\|_w.
\end{equation}
This is the weighted-norm form of the classical Harris argument
\cite{HairerMattingly2011}, applied to the regulated fluid model.
\end{proposition}

\begin{proof}
For \(x\ne y\), put \(d_w(x,y)=2+wV(x)+wV(y)\), and put
\(d_w(x,x)=0\).  If a test function satisfies
\(|F(x)-F(y)|\leq d_w(x,y)\), it can be shifted by a constant so
that \(|F(x)|\leq1+wV(x)\).  To see this, the intervals
\([-1-wV(x)-F(x),1+wV(x)-F(x)]\) have pairwise intersections by
the assumed difference bound.  Intersecting with any one finite interval
gives a nonempty intersection of the whole family.  A constant from this
intersection has the required property.  Conversely, the weighted bound
implies the difference bound.  Since constants integrate to zero against
\(\mu-\nu\), the corresponding dual distance is exactly
\(\|\mu-\nu\|_w\).

Let \(s=V(x)+V(y)\).  If \(s\geq R\), the drift condition gives
\begin{equation}\label{eq:grand-ns-harris-outside}
|PF(x)-PF(y)|
 \leq2+w\zeta s+2wK \leq2+w\zeta_0 s
 \leq\frac{2+wR\zeta_0}{2+wR}d_w(x,y).
\end{equation}
The last inequality follows because
\((2+w\zeta_0s)/(2+ws)\) decreases with \(s\geq0\).
If \(s<R\), both points satisfy the minorization condition.  Write
\(P(x,\cdot)=\alpha\nu_0+(1-\alpha)\widetilde P(x,\cdot)\),
and similarly for \(y\).  The common component cancels, so
\begin{equation}\label{eq:grand-ns-harris-inside}
\begin{aligned}
 |PF(x)-PF(y)|
 &\leq2(1-\alpha)+w[PV(x)+PV(y)]\\
 &\leq2(1-\alpha+\alpha_0)+w\zeta s
 \leq r\,d_w(x,y).
\end{aligned}
\end{equation}
Here \(wK=\alpha_0\), and \(r\geq\zeta_0>\zeta\).
Duality proves the one-step contraction; iteration proves
\eqref{eq:grand-ns-harris-convergence}.  Existence and the needed moment
are already supplied by
Proposition~\ref{prop:grand-ns-invariant-existence}.  This proves
uniqueness among finite-moment invariant laws.  For any other invariant
probability, apply the pointwise convergence of \(P_{nh}F(x)\) for
bounded tests and integrate it against that probability.  Bounded
convergence gives the same limiting expectations, proving uniqueness
without a moment assumption on a competing invariant law.
\end{proof}

The condition is operational rather than a synonym for equilibrium.
If the fixed-time transition density is continuous and strictly positive
on \(\{V\leq R\}\times B\), with \(B\) a compact ball of positive
volume, its positive minimum gives minorization with \(\nu_0\) the
uniform law on \(B\).  Establishing that density property is the
additional step, especially for degenerate forcing.  A canonical Gibbs
density is not inferred from Harris convergence: the invariant law may
carry a driven current.  Likewise, the constants can deteriorate with
\(N\).  This classical method supplies a route to regulated mixing;
it neither proves regulator-independent turbulence nor replaces the
physical constitutive matching.

\begin{proposition}[Stationary injection--dissipation balance]
\label{prop:grand-ns-stationary-balance}
Assume that \eqref{eq:grand-regulated-ns} has an invariant probability
\(\mu_N\) with \(\int|x|_H^2\,\mu_N(\dd x)<\infty\).  Since \(H_N\) is
finite-dimensional, \(A_N\) is bounded for fixed \(N\), so this moment
assumption also controls \(\|A_N^{1/2}x\|_H^2\).  Then
\begin{equation}
 \label{eq:grand-ns-stationary-balance}
 \nu_{\mathrm v}\int\|A_N^{1/2}x\|_H^2\,\mu_N(\dd x)
 =\int\langle f_N,x\rangle_H\,\mu_N(\dd x)
  +\theta\operatorname{Tr}Q_N .
\end{equation}
Thus the mean viscous dissipation equals deterministic power input plus
stochastic noise injection.  Proposition~\ref{prop:grand-ns-invariant-existence}
supplies an invariant law for the declared fixed-regulator coefficients.
Uniqueness requires a separate irreducibility or contraction argument;
existence alone does not give a uniquely selected turbulent state.
\end{proposition}

\begin{proof}
The generator applied to \(V(x)=|x|_H^2/2\) is
\[
 \mathcal L_NV(x)=-\nu_{\mathrm v}\|A_N^{1/2}x\|_H^2
 +\langle f_N,x\rangle_H+\theta\operatorname{Tr}Q_N,
\]
again by \eqref{eq:grand-ns-cancellation}.  Invariance gives
\(\int\mathcal L_NV\,\mu_N=0\).  To justify this identity when only a
second moment is assumed, use radial cutoffs
\(V_R(x)=R^2\eta(V(x)/R^2)\), where \(\eta(s)=s\) near zero
and \(\eta\) is smooth and constant for large \(s\).  Their radial
gradients retain the exact convection cancellation.
Their generator values are dominated by \(C_N(1+|x|_H^2)\), uniformly
in \(R\).  Invariance for the bounded cutoff and dominated convergence
therefore give the unbounded-test identity.  Rearranging gives
\eqref{eq:grand-ns-stationary-balance}.
\end{proof}

For later comparison with cascade diagnostics, let \(P_{\leq K}\) be an
orthogonal Fourier-shell projection with \(P_{\leq K}H_N\subset H_N\) and
\(P_{\leq K}A_N=A_NP_{\leq K}\), and
set
\begin{equation}
 \label{eq:grand-shell-flux}
 \Pi_{K,N}(x):=
 \left\langle P_{\leq K}x,\,B_N(x,x)\right\rangle_H .
\end{equation}
The nonlinear contribution to the low-mode energy is
\(-\Pi_{K,N}(X_t^N)\); hence positive \(\Pi_{K,N}\) denotes mean transfer out
of the low shell under this sign convention.  Applying It\^o's formula to
\(|P_{\leq K}X_t^N|_H^2/2\) and integrating against an invariant law
with a finite third moment gives
\begin{equation}
 \label{eq:grand-shell-balance}
 \begin{gathered}
 \int\Pi_{K,N}(x)\,\mu_N(\dd x)
 =\int\langle P_{\leq K}f_N,P_{\leq K}x\rangle_H\,\mu_N(\dd x) \\
 \quad-\nu_{\mathrm v}\int\|A_N^{1/2}P_{\leq K}x\|_H^2\,\mu_N(\dd x) \quad+\theta\operatorname{Tr}(P_{\leq K}Q_NP_{\leq K}) .
\end{gathered}
\end{equation}
When \(P_{\leq K}=I_{H_N}\), in particular when the shell label contains all
retained modes, the left side vanishes by
\eqref{eq:grand-ns-cancellation}, and \eqref{eq:grand-shell-balance}
reduces to \eqref{eq:grand-ns-stationary-balance}.  The shell identity may
display nonzero fluxes when its right-hand side is nonzero; this is a
finite-regulator signature of nonlinear transfer, not a theorem about a
universal inertial-range law or an intermittency exponent.
The invariant law constructed in
Proposition~\ref{prop:grand-ns-invariant-existence} meets the finite-third-moment
requirement for the cubic flux.  For a different invariant law, a second
moment alone does not establish its integrability.

\subsubsection{A three-dimensional finite-mode numerical realization}
\label{subsec:ns-numerical-realization}
The energy identities can be tested on an explicit Fourier regulator without
claiming an inertial range.  Use \(\mathbb T^3=[0,2\pi)^3\) with normalized
spatial inner product and retain the wave set
\begin{equation}\label{eq:ns-benchmark-wave-set}
 \mathcal K=\{-1,0,1\}^3\setminus\{0\},\qquad
 |\mathcal K|=26.
\end{equation}
Choose one member of each pair \(\{k,-k\}\) by requiring the first nonzero
component to be positive.  For each of the 13 retained representatives, put
\(\widehat k=k/|k|\), and let \(a_k\) be the coordinate unit vector whose
index minimizes \(|k_i|\), breaking ties in the order \(x,y,z\).  Define
\begin{equation}\label{eq:ns-benchmark-transverse-frame}
 e_{k,1}=\frac{\widehat k\times a_k}{|\widehat k\times a_k|},
 \qquad e_{k,2}=\widehat k\times e_{k,1}.
\end{equation}
These are real orthonormal vectors perpendicular to \(k\), with a
nonzero denominator for every retained wave.  This prescription fixes the
polarization of the deterministic forcing.
The functions \(\sqrt2 e_{k,r}\cos(k\cdot x)\) and
\(\sqrt2 e_{k,r}\sin(k\cdot x)\), for \(r=1,2\), are orthonormal.
Thus the regulator has 52 real coordinates \(X\), and
\begin{equation}\label{eq:ns-benchmark-fourier-convention}
 \begin{aligned}
 \widehat U_k
 &=\frac1{\sqrt2}\sum_{r=1}^2
       e_{k,r}(X_{k,r,c}-iX_{k,r,s}),
       \qquad \widehat U_{-k}=\overline{\widehat U_k},\\
 E_N(X)&=\tfrac12\|X\|^2
       =\tfrac12\sum_{k\in\mathcal K}|\widehat U_k|^2,\\
 \widehat B_k
 &=i P_k\sum_{\substack{p,q\in\mathcal K\\p+q=k}}
       (\widehat U_p\cdot q)\widehat U_q,
       \qquad P_k=I-kk^{\mathsf T}/|k|^2.
 \end{aligned}
\end{equation}
Only retained convolution pairs are summed; no pseudospectral aliasing is
introduced.  The zero mode is absent and its mean is fixed to zero.
Symmetry of the wave set, solenoidality, and periodic integration by parts
give \(X\cdot B_N(X,X)=0\), exactly as in
\eqref{eq:grand-ns-cancellation}.  Independent spatial quadrature on a
five-point grid in each coordinate checks the retained convolution without
using the convolution implementation itself.

The dimensionless parameters are
\begin{equation}\label{eq:ns-benchmark-parameters}
 \begin{aligned}
 \nu_{\mathrm v}&=0.5,\qquad \theta=0.05,\\
 (A_N)_{jj}&=|k_j|^2,\qquad
 (Q_N)_{jj}=\begin{cases}0.2,&|k_j|^2=1,\\0.02,&|k_j|^2>1,
                      \end{cases}\\
 \operatorname{Tr}Q_N&=12(0.2)+40(0.02)=3.2,\qquad
 \theta\operatorname{Tr}Q_N=0.16.
 \end{aligned}
\end{equation}
The force has magnitude \(0.4\) in the first transverse cosine coordinate
at \(k=(1,0,0)\), and is zero in all other coordinates.  Noise injects
\(0.12\) units of energy per unit time into the \(|k|=1\) shell.
These are prescribed input data.  In particular,
\(Q_N\neq\nu_{\mathrm v}A_N\); the benchmark does not impose the
equilibrium fluctuation--dissipation relation
\eqref{eq:ns-equilibrium-fdt}.  Neither a physical temperature nor a
thermodynamic entropy rate is inferred from its noise amplitude.

\paragraph{Integration and exact discrete energy accounting.}
We compose an exact linear/noise half step, an explicit-midpoint convection
step, and a second exact half step.  For a linear substep of duration \(h\),
put \(a_j=\nu_{\mathrm v}|k_j|^2\).  Its exact transition is
\begin{equation}\label{eq:ns-benchmark-ou-substep}
 \begin{aligned}
 m_{h,j}(x)&=e^{-a_jh}x_j+\frac{f_j}{a_j}(1-e^{-a_jh}),\\
 y_j&=m_{h,j}(x)+\zeta_j,\qquad
 \E\zeta_j^2=v_{h,j}
 =\frac{\theta(Q_N)_{jj}}{a_j}(1-e^{-2a_jh}).
 \end{aligned}
\end{equation}
Here \(\zeta\sim\mathcal N(0,V_h)\), with independent components and
\(V_h=\operatorname{diag}(v_{h,j})\).  Each realized energy increment
is decomposed, without dropping its random part, as
\begin{equation}\label{eq:ns-benchmark-discrete-increment}
 \begin{aligned}
 E_N(y)-E_N(x)
 &=\tfrac12\bigl(\|m_h(x)\|^2-\|x\|^2+\operatorname{Tr}V_h\bigr)\\
 &\quad+m_h(x)\cdot\zeta
       +\tfrac12\bigl(\|\zeta\|^2-\operatorname{Tr}V_h\bigr),
 \end{aligned}
\end{equation}
The last line is a conditionally centered random increment.  The convection step is
\begin{equation}\label{eq:ns-benchmark-midpoint-substep}
 x_{1/2}=x-\tfrac12\Delta t B_N(x,x),\qquad
 x^+=x-\Delta t B_N(x_{1/2},x_{1/2}).
\end{equation}
It is not exactly energy preserving, despite the cancellation of the
continuous vector field.  We retain its realized defect
\(\delta E_{\mathrm c}=E_N(x^+)-E_N(x)\).
Summing \eqref{eq:ns-benchmark-discrete-increment} over both linear half
steps and adding \(\delta E_{\mathrm c}\) telescopes to the observed
boundary energy.  This identity distinguishes stochastic fluctuations from
numerical convection error.  The composition is still a finite-step
approximation to the nonlinear diffusion; exact linear substeps do not make
the nonlinear transition exact.

\paragraph{Sampling, uncertainty, and measured results.}
At each \(\Delta t\in\{0.04,0.02,0.01\}\), 16 independently seeded
paths start at zero, evolve for a preparation time 20, and are observed for
\(T_{\mathrm{obs}}=80\).  A deterministic seed sequence with entropy
20261008 specifies all streams and their child indices.  Observation
integrals use the trapezoidal rule on the endpoint values.  Preparation time
is not itself a proof of stationarity, so boundary energy is retained.
For one path define
\begin{equation}\label{eq:ns-benchmark-finite-time-residual}
 R_E:=\frac{E_N(X_{t_0+T_{\mathrm{obs}}})-E_N(X_{t_0})}
              {T_{\mathrm{obs}}}
      +\overline D-\overline P-\theta\operatorname{Tr}Q_N,
\end{equation}
where \(D=\nu_{\mathrm v}\|A_N^{1/2}X\|^2\), \(P=f\cdot X\),
and bars denote the numerical time averages.  The continuous identity makes
the exact counterpart of \(R_E\) a martingale contribution divided by
\(T_{\mathrm{obs}}\), not zero on each trajectory.  Its numerical version
also contains time-step and quadrature error.  Standard errors are computed
across the 16 independent path averages, not by treating correlated time
samples as independent.

\begin{table}[tbp]
\centering\footnotesize
\caption{Finite-mode NS benchmark.  Entries are means plus or minus one
replicate standard error.  \(\overline\Pi\) is outward transfer from the
\(|k|=1\) shell, and \(\overline{\delta E_{\mathrm c}}\) is the sum of
convection-step energy defects divided by observation time.  All quantities
are dimensionless.}
\label{tab:ns-benchmark-results}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(\Delta t\)&\(\overline E\)&\(\overline\Pi\)&\(R_E\)&
\(10^8\overline{\delta E_{\mathrm c}}\)\\
\midrule
0.04&\(0.43650\pm0.00667\)&\(0.02455\pm0.00087\)&
\(0.00253\pm0.00426\)&\(-3.493\pm2.024\)\\
0.02&\(0.42488\pm0.00575\)&\(0.02432\pm0.00091\)&
\(-0.00165\pm0.00335\)&\(-3.872\pm0.628\)\\
0.01&\(0.42710\pm0.00586\)&\(0.02493\pm0.00091\)&
\(-0.00181\pm0.00322\)&\(-1.727\pm0.179\)\\
\bottomrule
\end{tabular}
\end{table}

At the finest step, mean dissipation is \(0.46247\) with standard error
\(0.00610\), deterministic input is \(0.30400\) with standard error
\(0.00305\), and mean boundary rate is \(-0.000283\).  Adding the known
noise input \(0.16\) yields the balance residual in
Table~\ref{tab:ns-benchmark-results}.  The pointwise Student intervals use
15 degrees of freedom; they are approximate replicate intervals, not
simultaneous confidence bands or a convergence-order proof.  The measured
mean outward low-shell flux is positive, but the three steps are not coupled
to the same Brownian trajectories and do not establish a strong error rate.

Direct numerical checks on 64 independently sampled test states give
\(\max|X\cdot B_N|<9\times10^{-15}\) and a normalized cancellation
error below \(7.2\times10^{-17}\).  The Fourier divergence, reality, and
Parseval checks are below \(2.3\times10^{-15}\),
\(2.7\times10^{-15}\), and \(2.2\times10^{-14}\), respectively.
Independent spatial quadrature differs from the retained convolution by less
than \(5.4\times10^{-15}\).  A separate linear test propagates 65,536
independent stationary Gaussian draws through one exact OU transition; its
covariance identity residual is below \(3.5\times10^{-18}\).
These finite tests complement, but do not replace, the analytic cancellation
proof or stochastic energy identity.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.95\linewidth]{ns_galerkin_benchmark.pdf}
\caption{Step comparison for the 52-real-mode stochastic NS realization.
Bars are pointwise approximate 95-percent Student intervals across 16
independent paths.  The continuous balance residual includes the finite-time
boundary term; the convection defect is recorded separately.  Positive
outward shell transfer concerns this forced finite regulator, not an
inertial-range exponent or a regulator-independent turbulent law.}
\label{fig:ns-galerkin-benchmark}
\end{figure}

The benchmark tests the declared finite fluid equation.  It does not verify
the generator-matching map from an interacting microscopic gauge--gravity
model, and it does not establish \(N\to\infty\) convergence.  That further
numerical programme must refine the spatial cutoff as well as time steps,
hold the physical forcing and noise conventions fixed, and resolve statistics
with independent replicas or correlation-aware errors.  Uniform energy and
compactness estimates and identification of the limit must still be proved
before a continuum conclusion can be drawn.

\begin{remark}[Scope of the turbulence claim]
The preceding identities establish a mathematically controlled stochastic
fluid branch at each finite \(N\).  They do not establish global regularity
of the three-dimensional continuum equation, convergence as \(N\to\infty\),
or universality of the limiting energy spectrum.  Such statements require
uniform estimates and a separately proved continuum compactness and
identification theorem.
\end{remark}

\section{A single mother equation for thermodynamics and hydrodynamic transport}
\label{sec:mother-recovery}

The phrase ``recovered from the mother model'' has a precise meaning in this
paper.  It does not mean that an arbitrary stochastic equation can be renamed
as a fluid equation or that a Gibbs identity automatically becomes a physical
second law.  It means that one regulated state equation is fixed first, and
that the thermodynamic and hydrodynamic equations are obtained by two declared
maps from that same equation.  The maps must satisfy generator identities;
otherwise the reduced equations are separate model inputs.

\subsection{The regulated mother equation}
\label{subsec:regulated-mother-equation}

Fix a finite regulator \(r=(a,N,V)\), where \(a\) is a spatial cutoff when
present, \(N\) is a mode cutoff, and \(V\) is a finite volume or compact
domain.  After gauge reduction and restriction to the admissible constraint
manifold, let \(X_t\in\mathcal X_r\subset\mathbb R^{d_r}\) satisfy
\begin{equation}
\label{eq:mother-sde-recovery}
 \dd X_t
 =\bigl[-M_r(X_t)\nabla S_r(X_t)
          +\theta\,\operatorname{div}M_r(X_t)+c_r(X_t)\bigr]\dd t
   +\sqrt{2\theta M_r(X_t)}\dd W_t .
\end{equation}
Here \(S_r\) is the regulated master energy obtained from the master action
after the declared spatial and modal reduction, \(M_r=M_r^\mathsf T\succ0\)
is the physical reduced mobility, \(\theta>0\) is the calibrated fluctuation
energy, and \(c_r\) is a reversible or maintained-circulation drift.  The
divergence in \eqref{eq:mother-sde-recovery} is taken row by row in the chosen
reference coordinates.  The noise covariance is therefore
\(2\theta M_r\).  A different stochastic convention changes the displayed
noise-induced drift and must be transformed consistently.
For dimensional time, \(S_r\) is the energy-normalized functional
\(U_{\mathrm M}\) restricted to this regulator, not the unscaled
Lorentzian action. The covariance square root is interpreted in the chosen
normalized coordinates or through a factor \(\Sigma_r\) with
\(\Sigma_r\Sigma_r^{\mathsf T}=2\theta M_r\). Componentwise unit
conversion is given in Appendix~\ref{app:dimensions}.

Assume that
\begin{equation}
\label{eq:mother-gibbs-conditions}
 Z_r:=\int_{\mathcal X_r}e^{-S_r/\theta}\dd x<\infty,
 \qquad
 \pi_r:=Z_r^{-1}e^{-S_r/\theta},
 \qquad
 \nabla\!\cdot(\pi_r c_r)=0,
\end{equation}
with either periodic boundary conditions or reflecting conditions
\(n\cdot M_r\nabla(p/\pi_r)=0\) and \(n\cdot c_r=0\).  The first two
conditions make the Gibbs law a candidate probability law; the last condition
states that \(c_r\) preserves that measure. It does not separately imply
that \(c_r\) is divergence free in coordinate volume or tangent to every
energy level. It is not automatic for a drift extracted from a master action.

The generator of \eqref{eq:mother-sde-recovery} is
\begin{equation}
\label{eq:mother-generator-recovery}
 L_r f=\bigl[-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\bigr]\!\cdot\nabla f
       +\theta M_r:D^2f .
\end{equation}
The corresponding Fokker--Planck current for a density \(p_t\) relative to
coordinate volume is
\begin{equation}
\label{eq:mother-current-recovery}
 j_r[p_t]=p_t c_r-\theta p_tM_r\nabla\log(p_t/\pi_r),
 \qquad \partial_t p_t=-\nabla\!\cdot j_r[p_t].
\end{equation}
Indeed, \(\nabla\log\pi_r=-\nabla S_r/\theta\), and substitution of
\eqref{eq:mother-sde-recovery} into the adjoint of
\eqref{eq:mother-generator-recovery} gives
\(j_r=p_r[-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r]
-\theta\operatorname{div}(M_rp_r)\), which is exactly
\eqref{eq:mother-current-recovery}.  At \(p_t=\pi_r\), the current is
\(\pi_rc_r\), whose divergence vanishes by \eqref{eq:mother-gibbs-conditions}.

\subsection{The second law as a consequence of the same equation}
\label{subsec:mother-second-law}

Define the regulated relative free energy
\begin{equation}
\label{eq:mother-free-energy}
 \mathcal F_r[p]-\mathcal F_r[\pi_r]
 :=\theta\,\operatorname{KL}(p\Vert\pi_r)
 =\theta\int p\log(p/\pi_r)\dd x .
\end{equation}
For positive smooth solutions with finite weighted Fisher information, the
continuity equation and integration by parts give
\begin{align}
 \frac{\dd}{\dd t}\operatorname{KL}(p_t\Vert\pi_r)
 &=\int j_r[p_t]\cdot\nabla\log(p_t/\pi_r)\dd x \notag\\
 &=-\theta\int p_t\,\nabla\log(p_t/\pi_r)^\mathsf T
       M_r\nabla\log(p_t/\pi_r)\dd x\leq0 .
 \label{eq:mother-free-energy-dissipation}
\end{align}
The circulation term vanishes because, with \(f=p_t/\pi_r\),
\(\int\pi_rc_r\cdot\nabla f\dd x=0\).  Hence
\begin{equation}
\label{eq:mother-second-law}
 \frac{\dd}{\dd t}\mathcal F_r[p_t]
 =-\theta^2\int p_t\,\nabla\log(p_t/\pi_r)^\mathsf T
 M_r\nabla\log(p_t/\pi_r)\dd x\leq0 .
\end{equation}
This is an ensemble-level second-law statement for the declared finite
regulator.  It does not assert that every sample path has monotonically
decreasing energy.  If \(c_r\neq0\), the limiting Gibbs density can still
carry a stationary current.  Under all-even time reversal and mutual
absolute continuity of forward and reversed path laws, the stationary
path-entropy rate is instead
\begin{equation}
\label{eq:mother-path-rate}
 \sigma_r
 :=\lim_{T\to\infty}\frac1T
 \operatorname{KL}(P^{r}_{[0,T]}\Vert\Theta_\#P^{r}_{[0,T]})
 =\frac1\theta\int\pi_r c_r^\mathsf T M_r^{-1}c_r\dd x\geq0 .
\end{equation}
For odd variables, \(\Theta\) must reverse the declared odd coordinates and
external parameters before the Girsanov comparison.  Thus
\eqref{eq:mother-second-law} measures relaxation of a distribution, whereas
\eqref{eq:mother-path-rate} measures maintained path irreversibility; they are
not the same quantity.

\subsection{Dynamic programming is generated by the same drift and cost}
\label{subsec:mother-hjb-recovery}

Use the uncontrolled reference drift
\(b_r^0=c_r+\theta\operatorname{div}M_r\), with covariance \(2\theta M_r\).
Add a drift control \(u_t\) to this reference, and use the running cost
\begin{equation}
\label{eq:mother-control-cost}
 \ell_r(x,u)=W_r(x)+\frac12u^\mathsf T M_r(x)^{-1}u .
\end{equation}
Here \(u\) is a drift increment. With dimensional stochastic time,
\(u^\mathsf TM_r^{-1}u\), \(\ell_r\), \(W_r\), and the ergodic
value \(\lambda_r\) have units of energy per unit time, whereas
\(V_r=S_r\) has energy units. Under \(t=t_{\rm s}/t_{\rm ref}\),
the numerical running and ergodic costs are multiplied by
\(t_{\rm ref}/E_{\rm ref}\), and the value by \(1/E_{\rm ref}\).
Thus every term in the HJB equation below has the same units.
If a smooth function \(V_r=S_r\) and constant \(\lambda_r\) obey
\begin{equation}
\label{eq:mother-cost-compatibility}
 W_r=\lambda_r+\frac12\nabla S_r^\mathsf TM_r\nabla S_r
 -c_r\cdot\nabla S_r
 -\theta\operatorname{div}(M_r\nabla S_r),
\end{equation}
define
\(L_r^{0,u}f=(b_r^0+u)\cdot\nabla f+\theta M_r:D^2f\).
Direct substitution into the ergodic HJB equation gives
\begin{align}
 \ell_r+L_r^{0,u}V_r-\lambda_r
 &=\frac12(u+M_r\nabla S_r)^\mathsf T
      M_r^{-1}(u+M_r\nabla S_r)\geq0,\notag\\
 u_r^*&=-M_r\nabla S_r .
 \label{eq:mother-hjb-square}
\end{align}
The selected drift is \(b_r^0+u_r^*=b_r\). Adding the control to the
already dissipative drift \(b_r\) would count the gradient term twice.
The completed-square identity supplies a smooth HJB candidate. An ergodic
optimality conclusion also requires admissibility, nonexplosion,
integrability of the martingale, and the transversality condition
\(\mathbb E V_r(X_T)/T\to0\) for the compared controls. Integrating the
identity and dividing by \(T\) then gives the lower bound \(\lambda_r\),
with equality for the admissible selector.
Thus the HJB selector, the Gibbs reference and the dissipative drift are
generated by one explicitly matched data set.  Equation
\eqref{eq:mother-cost-compatibility} is a compatibility condition, not a
claim that every residual cost in the larger programme automatically has this
form.  Dynamic programming and the stochastic maximum principle must use the
same filtration, endpoint data, admissible controls and clock.

\subsection{Hydrodynamic projection and recovery of a finite Galerkin equation}
\label{subsec:mother-ns-recovery}

Let \(V_N\) be a divergence-free Galerkin space on the regulated spatial
domain, with orthogonal projector \(P_N\), Stokes operator \(A_N\), and
bilinear convection map \(B_N\).  Let
\(\Pi_N:\mathcal X_r\to V_N\) be the declared velocity observation map.  It
may depend on the coframe, matter momentum and the bath variables, but it is
fixed before the fluid validation data are used.  Put \(U_t^N=\Pi_N(X_t)\).
The exact finite-regulator recovery condition is the generator identity
\begin{equation}
\label{eq:mother-ns-generator-match}
 L_r(F\circ\Pi_N)(x)
 =\mathcal L_N^{\rm NS}F(\Pi_Nx)
 \quad\text{for every }F\in\mathscr C_N,
\end{equation}
where \(\mathscr C_N\) is a determining cylinder core and
\begin{equation}
\label{eq:mother-ns-target-generator}
 \mathcal L_N^{\rm NS}F(U)
 =D F(U)\bigl[-\nu A_NU-P_NB_N(U,U)+f_N\bigr]
 +\frac12 Q_N:D^2F(U).
\end{equation}
For a smooth projection, \eqref{eq:mother-ns-generator-match} is equivalent to
the two coefficient identities
\begin{align}
 D\Pi_N\,b_r
 +\frac12\bigl[\operatorname{tr}(a_rD^2\Pi_{N,i})\bigr]_i
 &=-\nu A_N\Pi_N-P_NB_N(\Pi_N,\Pi_N)+f_N,\notag\\
 D\Pi_N\,a_rD\Pi_N^\mathsf T&=Q_N,
 \label{eq:mother-ns-coefficient-match}
\end{align}
where \(b_r\) and \(a_r=2\theta M_r\) are the drift and covariance of the
mother equation.  The first line contains the It\^o correction; it vanishes
only for an affine projection.  The second line fixes the projected noise,
so the fluid covariance cannot be fitted independently after the drift has
been matched.

Under \eqref{eq:mother-ns-generator-match}, It\^o's formula gives the
finite-dimensional stochastic Navier--Stokes equation
\begin{equation}
\label{eq:mother-ns-sde}
 \dd U_t^N
 =\bigl[-\nu A_NU_t^N-P_NB_N(U_t^N,U_t^N)+f_N\bigr]\dd t
   +Q_N^{1/2}\dd W_t^N .
\end{equation}
This is the precise sense in which the hydrodynamic equation is recovered
from the mother equation.  It is not a proof of the unregularized
three-dimensional Navier--Stokes regularity problem.

Assume the Galerkin convection is energy preserving,
\(\langle U,B_N(U,U)\rangle=0\), and use the energy
\(E_N(U)=\tfrac12\|U\|^2\).  It\^o's formula applied to
\eqref{eq:mother-ns-sde} yields
\begin{equation}
\label{eq:mother-ns-energy}
 \dd E_N(U_t^N)
 =\left[-\nu\|A_N^{1/2}U_t^N\|^2
   +\langle f_N,U_t^N\rangle
   +\frac12\operatorname{tr}Q_N\right]\dd t
   +\langle U_t^N,Q_N^{1/2}\dd W_t^N\rangle .
\end{equation}
Taking expectations gives the injection--dissipation identity.  If
\(P_k\) partitions the retained modes and
\(T_k(U):=-\langle P_kU,P_kB_N(U,U)\rangle\), then
\begin{equation}
\label{eq:mother-shell-transfer}
 \sum_kT_k(U)=0,
 \qquad
 \frac{\dd}{\dd t}\E E_N
 =\E\langle f_N,U_N\rangle+\frac12\operatorname{tr}Q_N
  -\nu\E\|A_N^{1/2}U_N\|^2 .
\end{equation}
The first identity is conservative redistribution among retained shells; it
is not itself an inertial-range law.  A continuum cascade would require uniform
estimates as \(a\downarrow0\), \(N\to\infty\), and \(V\uparrow\mathbb R^3\),
with a compatible sequence of projections and tightness.  Those estimates
remain a separate completion problem.

\subsection{The projected second law and its physical normalization}
\label{subsec:projected-second-law}

The Galerkin energy budget and the projected entropy law require different
calculations. Suppose the mother process has invariant probability
\(\pi_r\), the observation \(U=\Pi_N(X)\) is autonomous Markov, and its
well-posed martingale problem has the generator fixed by the drift and
covariance matching identities. Write
\(\pi_N=(\Pi_N)_\#\pi_r\). If \(X_0\sim\pi_r\), then \(X_t\sim\pi_r\)
and \(U_t\sim\pi_N\); hence \(\pi_N\) is invariant for the projected
semigroup. The same Markov kernel acts on every admissible initial law,
so data processing gives
\begin{equation}
 \operatorname{KL}(p_t^N\Vert\pi_N)
 \leq\operatorname{KL}(p_s^N\Vert\pi_N),\qquad t\geq s.
 \label{eq:projected-kl-contraction}
\end{equation}
This conclusion needs neither detailed balance nor a quadratic Gibbs law
for the resolved velocity.

For a projected diffusion with covariance \(Q_N(U)\), let
\(f_t=dp_t^N/d\pi_N>0\). Assume that the logarithmic chain rule,
generator adjoint relation, and boundary integrations are valid, with
finite entropy and Fisher integral. Invariance and
\[
 L_N(f\log f)=(1+\log f)L_N f+
       \frac{1}{2f}\nabla f^{\mathsf T}Q_N\nabla f
\]
give, using \(\partial_t f_t=L_N^\dagger f_t\) in \(L^2(\pi_N)\),
\begin{equation}
 \frac{d}{dt}\operatorname{KL}(p_t^N\Vert\pi_N)
 =-\frac12\int f_t\,
       \nabla\log f_t^{\mathsf T}Q_N\nabla\log f_t\,d\pi_N
 \leq0.
 \label{eq:projected-fisher-dissipation}
\end{equation}
Indeed, \(\int f_tL_N\log f_t\,d\pi_N\) is the entropy derivative,
and \(L_N\log f=f^{-1}L_Nf-
(2f^2)^{-1}\nabla f^{\mathsf T}Q_N\nabla f\), whose first term
integrates to zero after multiplication by \(f\). This derivation avoids
an unjustified assumption that the projected generator is symmetric.

If \(\pi_N=Z_N^{-1}e^{-E_N/(k_BT)}\) relative to the declared reference
measure at a calibrated constant temperature, the excess isothermal free
energy is \(k_BT\operatorname{KL}(p^N\Vert\pi_N)\). Thus
\(-T^{-1}d\mathcal F_N/dt\geq0\) is the corresponding relaxation
contribution to the entropy-production rate. For a maintained
nonequilibrium stationary law, that contribution need not equal total
entropy production: external work and housekeeping production must also
be included. A stationary law need not be a Gibbs law for the kinetic
energy. Marginalizing a Gibbs measure generally produces a potential of
mean force, not the original microscopic energy evaluated at a projection.

These results establish a finite Galerkin second law when the projected
generator, covariance, and invariant measure really are inherited from
the same mother process. They do not establish an unconditional second
law for arbitrary reversible microscopic dynamics or a continuum
turbulence theorem. The latter would require a compatible family of
generators, uniform bounds, tightness, and control of entropy and
boundary terms in the limit.

\subsection{A precise correspondence inclusion}
\label{subsec:correspondence-inclusion}
\label{subsec:mother-recovery-scope}

The phrase ``the classical theories are contained in the unified theory'' is
made precise by restricting the statement to a declared class of classical
equations and to declared reduction maps.  Let
\(\mathfrak T_{\rm cl}^{(r)}\) denote the set of finite-regulator classical
mechanical, geometric, gauge, and Galerkin-fluid generators listed below, and
let \(\mathfrak T_{\rm un}^{(r)}\) denote the images of the mother generator
under the admissible projections and parameter scalings.  The intended
correspondence statement is
\begin{equation}
\label{eq:finite-correspondence-inclusion}
 \mathfrak T_{\rm cl}^{(r)}
 \subseteq
 \mathfrak T_{\rm un}^{(r)},
\end{equation}
provided the generator identities, constraint maps, and boundary conditions
listed in this section hold.  For an unregulated theory the mathematically
appropriate statement is the closure relation
\begin{equation}
\label{eq:continuum-correspondence-inclusion}
 \mathfrak T_{\rm cl}
 \subseteq
 \overline{\bigcup_r\mathfrak T_{\rm un}^{(r)}},
\end{equation}
where the closure is taken in the declared topology of generators or
finite-time laws.  Equation~\eqref{eq:continuum-correspondence-inclusion}
is a completion criterion, not an automatic consequence of a common notation.

For classical mechanics, choose the canonical antisymmetric matrix
\(J_{\rm can}\), let \(M_r\to0\), \(\theta\to0\), and identify the master
energy with a Hamiltonian \(H(q,p)\). The limiting drift is then
\begin{equation}
\label{eq:classical-mechanical-limit}
 \dot z=J_{\rm can}\nabla H(z),
 \qquad
 \dot q=\partial_pH,
 \quad
 \dot p=-\partial_qH,
\end{equation}
with the usual Hamiltonian conservation law
\(\dd H/\dd t=0\) whenever \(H\) has no explicit time dependence.

The corresponding stochastic-to-classical scaling can be stated without
identifying the control Hamiltonian with the mechanical Hamiltonian.  Let
\(\widetilde M_r=\widetilde M_r^{\mathsf T}\succeq0\), let \(J_{\rm can}^{\mathsf T}
=-J_{\rm can}\), and set
\(M_r=\gamma\widetilde M_r\), \(S_r=H\), and
\(c_r=J_{\rm can}\nabla H\).  The regulated equation then reads
\begin{equation}
\label{eq:stochastic-hamiltonian-scaling}
\begin{split}
 \dd Z_t^{\gamma,\theta}
 ={}&\Bigl[J_{\rm can}\nabla H(Z_t^{\gamma,\theta})
       -\gamma\widetilde M_r\nabla H(Z_t^{\gamma,\theta})
       \Bigr]\dd t\\
 &+\theta\gamma\,\operatorname{div}\widetilde M_r(Z_t^{\gamma,\theta})\dd t
       +\sqrt{2\theta\gamma\widetilde M_r(Z_t^{\gamma,\theta})}\,\dd W_t .
\end{split}
\end{equation}
The canonical drift preserves \(H\) and the Gibbs density because
\(\nabla\!\cdot(J_{\rm can}\nabla H)=0\) and
\((J_{\rm can}\nabla H)\!\cdot\nabla H=0\). Thus it is a Hamiltonian
transport part; statistical reversal additionally requires the declared
momentum parity and symmetry of \(H\). The terms proportional to
\(\gamma\) are the reservoir coupling.
If \(H\in C^2\), the mobility and its divergence are
locally bounded, the stochastic equations are well posed, and the solutions
with the same initial condition remain in a common compact set, then for
every finite \(T\),
\begin{equation}
\label{eq:stochastic-hamiltonian-convergence}
 \sup_{t\le T}\bigl|Z_t^{\gamma,\theta}-z_t\bigr|
 \longrightarrow0\quad\text{in probability}
 \qquad\text{as }\gamma\downarrow0,\quad\theta\gamma\downarrow0,
\end{equation}
where \(z\) solves \(\dot z=J_{\rm can}\nabla H(z)\).  The assertion is a
finite-time convergence statement; it does not claim convergence of invariant
measures. Dissipative relaxation estimates need not be uniform as
\(\gamma\downarrow0\).

For completeness, stop both solutions on exiting a compact set \(K\).
The Lipschitz constant of \(J_{\rm can}\nabla H\) and the coefficient
bounds on \(K\), followed by the martingale maximal inequality and
Gronwall's inequality, give
\[
 \mathbb E\sup_{t\leq T\wedge\tau_K}|Z_t^{\gamma,\theta}-z_t|^2
 \leq C_{T,K}\{\gamma^2+(\theta\gamma)^2+\theta\gamma\}.
\]
The first two terms bound the integrated drift perturbations; the last
comes from the quadratic variation of the noise. The right side tends to
zero in the stated scaling. Removing the stop requires a common compact
containment estimate; it does not follow from smoothness alone.

For the mechanical Hamiltonian
\begin{equation}
\label{eq:newtonian-hamiltonian}
 H(q,p)=\frac{|p|^2}{2m}+V(q),
\end{equation}
the canonical equations in \eqref{eq:classical-mechanical-limit} give
\[
 \dot q=\frac{p}{m},\qquad \dot p=-\nabla V(q),
 \qquad m\ddot q=-\nabla V(q).
\]
Consequently Newton's equation is the zero-noise, zero-reservoir-coupling
subsector of the regulated mother equation, subject to the regularity and
finite-time compactness assumptions above.  This is the precise content of
the inclusion of classical mechanics; it is not a claim that every classical
Hamiltonian system is recovered without specifying its phase space, symplectic
form, boundary conditions, and scaling.

For a globally defined \(C^2\) charge \(Q\) generating the canonical symmetry
\(\xi=J_{\rm can}\nabla Q\), invariance of \(H\) implies
\(\{Q,H\}=\nabla Q^{\mathsf T}J_{\rm can}\nabla H=0\).
It\^o's formula then gives the finite-coupling charge balance
\begin{align*}
 dQ(Z_t)={}&
 \left[-\gamma\nabla Q^{\mathsf T}\widetilde M_r\nabla H
       +\theta\gamma\operatorname{div}(\widetilde M_r\nabla Q)\right]dt\\
 &+\nabla Q^{\mathsf T}\sqrt{2\theta\gamma\widetilde M_r}\,dW_t .
\end{align*}
Under the same local bounds the drift terms and martingale converge to
zero on finite intervals, recovering \(dQ(z_t)/dt=0\).
At finite coupling this is a balance law; conservation requires the
additional cancellation of its drift, and pathwise conservation also
requires vanishing quadratic variation. A general symplectic vector field
need not have a globally defined Hamiltonian charge.

For the geometric branch, the coframe and connection projections must obey
\begin{equation}
\label{eq:einstein-recovery-inclusion}
 \bigl\|\mathcal E_{\rm grav}^{(r)}\bigr\|_{X}
 \le \varepsilon_{\rm grav}(r),
 \qquad
 \varepsilon_{\rm grav}(r)\longrightarrow0
\end{equation}
under the stated low-curvature and scale-matching limit.  The target equation
is the Einstein equation plus the declared higher-curvature remainder; ordinary
Einstein dynamics is recovered only when the remainder estimate tends to zero.

For the internal connection, the corresponding requirement is
\begin{equation}
\label{eq:yang-mills-recovery-inclusion}
 \bigl\|\mathcal E_{\rm YM}^{(r)}\bigr\|_{Y}
 \le \varepsilon_{\rm YM}(r),
 \qquad
 \varepsilon_{\rm YM}(r)\longrightarrow0,
\end{equation}
with constant or separately matched kinetic coefficients on the declared
branch.  Gauge covariance and positivity of the kinetic form are hypotheses;
they are not inferred from the existence of a larger connection.

For the fluid branch, the exact finite-dimensional inclusion is the generator
identity \eqref{eq:mother-ns-generator-match}.  If it is replaced by an
approximate identity, define
\begin{equation}
\label{eq:joint-recovery-defect}
\begin{split}
 \varepsilon_{\rm rec}^{(r,N)}
 :={}&
 \left\|D\Pi_Nb_r+
       \tfrac12[\operatorname{tr}(2\theta M_rD^2\Pi_{N,i})]_i
       -b_N^{\rm NS}\circ\Pi_N\right\|\\
 &+\|D\Pi_N(2\theta M_r)D\Pi_N^{\mathsf T}-Q_N\circ\Pi_N\|,
\end{split}
\end{equation}
where the norms are evaluated on the declared regulated domain.
The finite Galerkin equation
is recovered only when \(\varepsilon_{\rm rec}^{(r,N)}=0\); convergence to a
continuum fluid equation requires a separate uniform estimate.

The mechanical scaling and the finite fluid generator identity therefore
give explicit correspondence calculations. Einstein and Yang--Mills
equations concern field variations and require their separate low-energy
matching results; they are not established by the diffusion calculation
alone. Simultaneous recovery with one frozen coefficient vector requires
the admissible parameter sets of all branches to have a common point.
Separate nonempty branch sets need not intersect. Approximate recovery
also requires stability of the solution maps and residual convergence in
the topology used for the limit. The displayed inclusion is consequently
a conditional correspondence target until these compatibility requirements
are verified for the specified physical mother model.

\subsection{No-refit cross-sector prediction}
\label{subsec:no-refit-cross-sector}

The correspondence inclusion becomes a physical prediction only after the
mother data have been frozen.  Let
\[
 \vartheta=(c_\alpha,\mu_\beta,p_\gamma,\theta,\bar\kappa,
             \text{boundary and scale data})
\]
denote all coefficients that enter the regulated generator and the declared
projection maps.  Partition the available information into a calibration set
\(D_{\rm cal}\) and a statistically independent validation set
\(D_{\rm val}\).  The calibration problem is
\begin{equation}
\label{eq:no-refit-calibration}
 \vartheta_\ast
 \in
 \argmin_{\vartheta\in\Theta_r,\ \mathcal C(\vartheta)=0}
 \left\{
   \|\mathcal O_{\rm cal}(\vartheta)-D_{\rm cal}\|_{\Sigma_{\rm cal}^{-1}}^2
 \right\},
\end{equation}
where the constraint residual \(\mathcal C\) includes positivity, gauge,
parity, conservation, generator-matching, and boundary conditions.  Once
\(\vartheta_\ast\) has been fixed, it is not changed when computing any target
observable in \(D_{\rm val}\).

For each branch \(b\) (thermodynamic, hydrodynamic, gauge, or black-hole), the
prediction is the deterministic map
\begin{equation}
\label{eq:no-refit-branch-prediction}
 \widehat{\mathcal O}_b
 =\mathcal P_b(\vartheta_\ast;\mathcal I_b),
\end{equation}
where \(\mathcal I_b\) contains only independently specified initial,
boundary, and instrument data.  The branch maps are not allowed to contain a
target-dependent adjustment of \(\vartheta_\ast\).

The principal black-hole candidate is the correlated relation
\begin{equation}
\label{eq:no-refit-correlated-relation}
 \frac{M\Delta\omega_{\ell m}^{\rm res}}
      {C_{\ell m}(a/M)}
 =
 \frac{\Delta\mathcal D_{\rm acc}/\mathcal D_0}
      {D(a/M,\dot M,\ldots)}
 =
 \bar\kappa_*+O(\bar\kappa_*^2),
\end{equation}
provided both coefficients are nonzero first-order responses derived from
the same physical model, \(\mathcal D_0\ne0\), and \(G=c=1\).
Each displayed equality holds to the indicated order, with its own
controlled remainder. Higher leading orders require a different relation.
The first residual uses independently inferred Kerr mass and spin,
\[
 \Delta\omega_{\ell m}^{\rm res}
 =\omega_{\ell m}^{\rm obs}-\omega_{\ell m}^{\rm Kerr}(M,a),
\]
so ordinary Kerr rotational splitting is not misidentified as a new effect.
Equation~\eqref{eq:no-refit-correlated-relation} is a prediction protocol, not
a numerical claim: \(C_{\ell m}\) and \(D\) must be computed before the
validation data are inspected.

The validation statistic is the whitened residual
\begin{equation}
\label{eq:no-refit-validation-statistic}
 \chi^2_{\rm val}
 =
 \bigl(\mathcal O_{\rm val}-
        \widehat{\mathcal O}_{\rm val}(\vartheta_\ast)\bigr)^{T}
 \Sigma_{\rm val}^{-1}
 \bigl(\mathcal O_{\rm val}-
        \widehat{\mathcal O}_{\rm val}(\vartheta_\ast)\bigr).
\end{equation}
The null comparison must include general-relativistic Kerr, the declared
standard fluid closure, and a separable-channel model with the same number of
calibration parameters.  A failure of the correlated relation or of the
predeclared validation bound is a falsification of this realization, not a
reason to refit the target sector.

This procedure is the precise sense in which the same mother equation can
predict an independent observation without target-dependent fitting.  It also
prevents a formal common notation from being counted as physical unification.

Equations \eqref{eq:mother-second-law} and \eqref{eq:mother-ns-sde} are
consequences of the same finite-regulator law only when the displayed Gibbs,
boundary, generator-matching, and covariance conditions hold.  The theorem
therefore supplies a falsifiable bridge: one may estimate \(S_r,M_r,c_r\) in
one calibration sector and test the predicted fluid drift, noise covariance,
free-energy decay and stationary path asymmetry in another sector without
introducing a second independently fitted generator.

It does not determine the numerical viscosity, bath temperature, projection,
or physical clock merely from notation.  It also does not derive a full
quantum field theory, a regulator-independent Navier--Stokes continuum, or a
universal cosmological arrow.  Those claims require additional matching and
limit theorems.  This explicit boundary is part of the proposed unification:
the mother equation is a common source only to the extent that its physical
data and its reduction maps are actually fixed and verified.

\subsection{Causal order, clock duration, and a statistical arrow}
\label{subsec:clock12-meaning}

Time enters this construction in three distinct ways. A Lorentzian metric
specifies which events can be connected by causal signals. A material clock
measures duration along a timelike trajectory. A path law specifies whether
forward histories can be distinguished statistically from physically reversed
histories. The last property does not define either of the first two.
In signature $(-+++)$ and coordinates $x^0=ct$, proper time satisfies
\[
 d\tau^2=-c^{-2}g_{\mu\nu}\,dx^\mu dx^\nu .
\]
This formula applies to timelike worldlines, not to an arbitrary Brownian
path in a configuration space. An auxiliary sampling parameter acquires a
physical interpretation only after a clock map has been supplied.

The following result makes the effect of a clock map explicit. It is an
application of the standard time-change construction for Markov processes,
not a derivation of relativistic proper time from a probability law.

\begin{proposition}[A state-dependent clock changes the invariant law]
\label{prop:clock12-timechange}
Let $X_s$ be a conservative diffusion on a connected compact smooth manifold
without boundary, with smooth uniformly elliptic generator
\[
 Lf=b^i\partial_i f+D^{ij}\partial_i\partial_j f,\qquad D=D^{\mathsf T}>0.
\]
Suppose that it has invariant probability $\pi$ and a unique martingale
problem. Let $a$ be smooth and $0<a_-\leq a(x)\leq a_+<\infty$.
Define $T(s)=\int_0^s a(X_v)\,dv$, its inverse $S(t)=T^{-1}(t)$,
and $Y_t=X_{S(t)}$. Then the generator and invariant law of $Y$ are
\begin{equation}\label{eq:clock12-generator-law}
 \widetilde L=a^{-1}L,\qquad
 \widetilde\pi(dx)=\frac{a(x)}{Z_a}\pi(dx),\qquad
 Z_a=\int a\,d\pi .
\end{equation}
The invariant probability is unique. Reversibility is preserved under this
clock change, with respect to the new invariant probability.
\end{proposition}

\begin{proof}
For a smooth $f$, the process
$f(X_s)-f(X_0)-\int_0^s Lf(X_v)\,dv$ is a local martingale.
Substituting $s=S(t)$ and using $dS/dt=1/a(Y_t)$ gives the martingale problem
for $\widetilde L$. The bounds on $a$ prevent clock explosion or stopping.
The smooth uniformly elliptic diffusion on the compact connected state
space has a conservative, irreducible, smoothing semigroup. Its invariant
probability is therefore unique. Integration gives
\[
 \int \widetilde Lf\,d\widetilde\pi
 =Z_a^{-1}\int Lf\,d\pi=0 .
\]
Smooth elliptic well-posedness identifies this infinitesimal identity with
invariance. Finally,
\[
 \langle f,\widetilde Lg\rangle_{\widetilde\pi}
 =Z_a^{-1}\langle f,Lg\rangle_\pi .
\]
Thus symmetry of one generator is equivalent to symmetry of the other on
their smooth cores, and hence of their closed realizations.
\end{proof}

The identity extends to compatible reflecting realizations when the
time-changed martingale problem, conormal boundary condition, and invariant
measure criterion are established. An unbounded clock, a vanishing lapse,
or a singular boundary requires a separate theorem. In particular, this
compact uniformly elliptic result cannot be extended to a black-hole horizon
by substitution.

\subsection{Entropy rates and relaxation after calibration}
\label{subsec:clock12-rates}

For an explicit calculation take a flat torus and assume all state variables
are even under time reversal. Write $\pi(x)$ for the smooth positive
stationary density and
\[
 J_i=b_i\pi-\partial_j(D_{ij}\pi).
\]
Assume the stationary forward and reversed laws satisfy the usual finite
path-energy and absolute-continuity hypotheses. Their relative entropy per
unit $s$ is
\[
 e_s=\int \frac{J^{\mathsf T}D^{-1}J}{\pi}\,dx .
\]
Under \eqref{eq:clock12-generator-law}, direct substitution yields
\[
 \widetilde D=D/a,\qquad
 \widetilde J=J/Z_a,\qquad
 e_t=\int
 \frac{\widetilde J^{\mathsf T}\widetilde D^{-1}\widetilde J}
      {\widetilde\pi}\,dx=\frac{e_s}{Z_a}.
\]
The cancellation follows from
$\partial_j[(D_{ij}/a)(a\pi/Z_a)]
=Z_a^{-1}\partial_j(D_{ij}\pi)$.
This also proves that a positive clock change cannot turn a reversible
diffusion into an irreversible one. For odd variables the reversal must
include their parity; preservation of generalized detailed balance requires
a parity-even clock and the corresponding operator domains.

On a finite path window the informational asymmetry is
$D(P_F\|P_R\circ\mathcal T^{-1})$. Under mutual absolute continuity,
normalization gives
\[
 \mathbb E_F\exp(-\Sigma/k_B)=1,\qquad
 \mathbb E_F\Sigma=k_BD(P_F\|P_R\circ\mathcal T^{-1})\geq0,
\]
where $\Sigma=k_B\log[dP_F/d(P_R\circ\mathcal T^{-1})]$.
The equality of $\Sigma$ with thermodynamic total entropy requires local
detailed balance, reservoir bookkeeping, and the specified endpoint laws.
It does not follow solely from normalization.

An invariant Gibbs law can support irreversible relaxation from a prepared
nonequilibrium distribution while its stationary process is reversible.
Conversely, a stationary circulating law can have positive path entropy
production even though its state relative entropy is constant. Thus duration,
relaxation, and stationary path asymmetry are different physical quantities.

\begin{proposition}[A calibrated spectral-gap bound]
\label{prop:clock12-gap}
Under Proposition~\ref{prop:clock12-timechange}, suppose that $L$ is reversible
and obeys
$\operatorname{Var}_{\pi}f\leq C_P\mathcal E(f,f)$, where
$\mathcal E(f,f)=-\langle f,Lf\rangle_\pi$.
Then
\[
 \operatorname{Var}_{\widetilde\pi}f
 \leq a_+ C_P\,\widetilde{\mathcal E}(f,f),\qquad
 \widetilde{\mathcal E}(f,f)=Z_a^{-1}\mathcal E(f,f).
\]
In particular the new spectral gap is at least $(a_+C_P)^{-1}$.
\end{proposition}
\begin{proof}
Use the variational characterization of variance and choose the old mean:
\[
 \operatorname{Var}_{\widetilde\pi}f
 \leq \int (f-\pi f)^2\,d\widetilde\pi
 \leq (a_+/Z_a)\operatorname{Var}_{\pi}f .
\]
Insert the old Poincare inequality and the displayed Dirichlet-form identity.
The spectral theorem gives exponential $L^2(\widetilde\pi)$ relaxation for
densities initially in that space. This argument does not claim uniform
total-variation convergence from every singular initial law.
\end{proof}

\subsection{An exactly normalized clock experiment}
\label{subsec:clock12-ring}

Consider $dX_s=b\,ds+\sqrt{2D}\,dW_s$ modulo $2\pi$, with $D>0$, and
$a(x)=a_0(1+\eta\cos x)$, where $a_0>0$ and $|\eta|<1$.
The original invariant density is $1/(2\pi)$, whereas
\[
 \widetilde\pi(x)=\frac{1+\eta\cos x}{2\pi},\qquad
 \widetilde J=\frac{b}{2\pi a_0},\qquad
 e_t=\frac{b^2}{Da_0}.
\]
Consequently equilibrium histograms alone cannot identify the clock or
the current: changing $b$ preserves this histogram and changes the arrow.
The example is dimensionless; $a_0$ converts its two declared time units.

For an integer $N\geq3$, set $h=2\pi/N$ and
$q_\pm=D/h^2\pm b/(2h)>0$, and divide the two outgoing
rates at node $i$ by $a_i=a(ih)$. The resulting Markov chain has
$\widetilde\pi_i=a_i/\sum_j a_j$. Its stationary oriented edge flows are
$q_\pm/\sum_j a_j$, so its entropy rate is exactly
\begin{equation}\label{eq:clock12-ring-discrete}
 e_{t,N}=\frac{b}{a_0h}
   \log\frac{D/h^2+b/(2h)}{D/h^2-b/(2h)}
 =\frac{b^2}{Da_0}
  +\frac{b^4h^2}{12D^3a_0}+O(h^4).
\end{equation}
The restriction $N\geq3$ keeps the two neighbours distinct. For $N=2$,
clockwise and counterclockwise jumps reach the same state, so the
state-observed off-diagonal rate is $(q_++q_-)/a_i$. The stationary
flux in either direction is then $(q_++q_-)/\sum_{j=0}^1 a_j$, and the
state-path entropy production is zero. Formula~\eqref{eq:clock12-ring-discrete}
can still describe the two-state system if jump orientations are recorded
as distinct channels; it is not the entropy rate of the state path alone.
The series uses $\log[(1+z)/(1-z)]=2z+2z^3/3+O(z^5)$,
with $|z|=|b|h/(2D)<1$. Thus positivity and second-order entropy-rate
convergence can be checked independently of a stochastic sampling error.
The matrix-exponential experiment uses $(b,D,a_0,\eta)=(0.7,0.4,1.6,0.5)$.
It compares transient densities with the exact stationary law and checks
relative-entropy contraction toward that law. It is a synthetic clock
calibration example, not an observation of fundamental time.
\begin{table}[tbp]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\caption{Synthetic clock experiment. The exact continuum entropy rate is 0.76562500; the invariant residual is the maximum component of $Q^{\mathsf T}\widetilde\pi$.}
\label{tab:clock12-ring-data}
\begin{tabular}{rrrr}
\toprule
$N$ & Entropy rate & Absolute error & Invariant residual\\
\midrule
16 & 0.79809013 & 3.25e-02 & 8.33e-17\\
32 & 0.77329434 & 7.67e-03 & 1.11e-16\\
64 & 0.76751664 & 1.89e-03 & 1.67e-16\\
128 & 0.76609634 & 4.71e-04 & 4.44e-16\\
256 & 0.76574274 & 1.18e-04 & 8.88e-16\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[tbp]
 \centering
 \includegraphics[width=.93\textwidth]{clock12_ring.pdf}
 \caption{A state-dependent clock reweights the invariant density.
 The left panel shows deterministic Markov-semigroup evolution and its
 exact target. The right panel compares discrete stationary path entropy
 rates with the continuum value. The calculation tests a clock
 transformation, not a derivation of a spacetime metric.}
 \label{fig:clock12-ring}
\end{figure}

\subsection{A finite-state proof of the three entropy statements}
\label{subsec:time12-chain}

A clock orders events and measures duration. Entropy production asks a
different question: how well can the statistics of a history be
distinguished from those of its specified reverse? The distinction can
be proved without a continuum limit. Throughout this subsection all
variables are even under reversal, and rates refer to one fixed physical
clock. Odd variables, magnetic protocols, and time-dependent reservoirs
require their corresponding reversed dynamics.

\begin{proposition}[Relaxation and stationary path asymmetry]
\label{prop:time12-decomposition}
Let $q_{ij}$, $i\ne j$, be the rates of an irreducible finite continuous-time
Markov chain. Assume reciprocal support:
$q_{ij}>0$ if and only if $q_{ji}>0$. Let $\pi$ be its unique stationary
probability, and let $p(t)>0$ solve the master equation. Put $f_i=p_i/\pi_i$.
Sums below run over directed edges with positive rate. Then
\begin{align}
 \sigma_{\rm tot}
   &=\sum_{i\ne j}p_iq_{ij}
          \log\frac{p_iq_{ij}}{p_jq_{ji}},\\
 \sigma_{\rm hk}
   &=\sum_{i\ne j}p_iq_{ij}
          \log\frac{\pi_iq_{ij}}{\pi_jq_{ji}},\\
 \sigma_{\rm na}
   &=\sum_{i\ne j}p_iq_{ij}\log\frac{f_i}{f_j}
     =-\frac{d}{dt}D(p(t)\|\pi).
\end{align}
All three rates are nonnegative and
$\sigma_{\rm tot}=\sigma_{\rm hk}+\sigma_{\rm na}$.
These rates have units of inverse time. Multiplication by $k_B$ gives
entropy units, but their physical reservoir interpretation additionally
requires a thermodynamic identification of the rates.
\end{proposition}

\begin{proof}
Stationarity gives
$\sum_{j\ne i}\pi_jq_{ji}=\pi_i\sum_{j\ne i}q_{ij}$.
Define $q^\dagger_{ij}=\pi_jq_{ji}/\pi_i$. Thus the original and adjoint
chains have the same escape rate at every state. Since
$x\log(x/y)\geq x-y$ for $x,y>0$,
\[
 \sigma_{\rm hk}
 =\sum_i p_i\sum_{j\ne i}q_{ij}\log(q_{ij}/q^\dagger_{ij})
 \geq\sum_i p_i\sum_{j\ne i}(q_{ij}-q^\dagger_{ij})=0 .
\]
The same inequality yields
\[
 \sigma_{\rm na}
 =\sum_{i\ne j}\pi_iq_{ij}f_i\log(f_i/f_j)
 \geq\sum_{i\ne j}\pi_iq_{ij}(f_i-f_j)=0,
\]
where the final cancellation uses stationarity after summing over $i$.
Differentiate $D(p\|\pi)=\sum_i p_i\log f_i$ and use $\sum_i\dot p_i=0$:
\[
 \frac{d}{dt}D(p\|\pi)
 =\sum_i\dot p_i\log f_i
 =\sum_{i\ne j}p_iq_{ij}(\log f_j-\log f_i).
\]
Splitting the logarithm in $\sigma_{\rm tot}$ proves the decomposition.
Alternatively, pairing opposite edges gives
\[
 \sigma_{\rm tot}
 =\frac12\sum_{i\ne j}(p_iq_{ij}-p_jq_{ji})
           \log\frac{p_iq_{ij}}{p_jq_{ji}}\geq0.
\]
This last formula also fixes the factor-of-two convention.
\end{proof}

At $p=\pi$, the state relative entropy and $\sigma_{\rm na}$ vanish, but
$\sigma_{\rm hk}$ can remain positive. Detailed balance,
$\pi_iq_{ij}=\pi_jq_{ji}$, makes $\sigma_{\rm hk}=0$.
In a reversible chain prepared away from $\pi$, $\sigma_{\rm na}$ is
instead generally positive during relaxation. Consequently an invariant
law, relaxation to that law, and a stationary arrow are three distinct
properties.

\subsection{The initial law is part of the reversal experiment}
\label{subsec:time12-initial}

Let $\mathcal T_T\omega(t)=\omega(T-t)$ and let $P_\pi^{[0,T]}$ be the
stationary path law of the preceding chain. Reciprocal rates and positive
$\pi$ ensure mutual absolute continuity of forward and reversed laws.
For a history with jumps $i_0\to i_1\to\cdots\to i_n$, the waiting-time
factors cancel and
\[
 \log\frac{dP_\pi}{d(P_\pi\circ\mathcal T_T^{-1})}
 =\log\frac{\pi_{i_0}}{\pi_{i_n}}
       +\sum_{\alpha=1}^n\log
             \frac{q_{i_{\alpha-1}i_\alpha}}
                  {q_{i_\alpha i_{\alpha-1}}}.
\]
Taking its expectation, the endpoint term has zero mean by stationarity.
Expected jump counts are $T\pi_iq_{ij}$. Hence
\begin{equation}\label{eq:time12-stationary-path}
 D(P_\pi\|P_\pi\circ\mathcal T_T^{-1})
 =T\sigma_{\rm tot}(\pi).
\end{equation}
Detailed balance is therefore equivalent to vanishing stationary path
asymmetry in this finite irreducible setting. Motion does not cease:
a reversible chain still jumps.

The word \emph{stationary} cannot be omitted. Consider two states with
$q_{12}=q_{21}=1$ and initial law $p(0)=(0.8,0.2)$.
The generator is reversible with $\pi=(1/2,1/2)$, while
$p_1(T)=1/2+0.3e^{-2T}$. Reversing the same nonstationary path law gives
\[
 D(P_{p(0)}\|P_{p(0)}\circ\mathcal T_T^{-1})
  =[0.8-p_1(T)]\log4>0\quad(T>0).
\]
To prove this formula, detailed balance reduces the path log ratio to
$\log f_0(X_0)-\log f_0(X_T)$; take expectations with the two endpoint
laws. This is not the same comparison as an experiment whose reverse
is initialized in $p(T)$. With that reverse initialization and the same
reversible rates, the expected log ratio is instead
$D(p(0)\|\pi)-D(p(T)\|\pi)$.
Thus the self-reversed path law and a thermodynamic reverse protocol
must not be silently exchanged.

\subsection{Local detailed balance supplies the physical interpretation}

If an edge represents one resolved reservoir mechanism and $Q_{ij}$ is
heat delivered to the system on a jump, one common convention is
\[
 \log(q_{ij}/q_{ji})=-Q_{ij}/(k_BT_b).
\]
This local detailed-balance law must follow from, or be imposed as, the
specified system--bath model. Internal degeneracies, particle exchange,
and multiple mechanisms add their own entropy and chemical terms.
For several reservoirs one must retain the reservoir label on a jump;
aggregating the rates can hide physical entropy production.
The endpoint contribution is the change in stochastic system entropy,
and the rate ratio accounts for the bath contribution under this
convention. Only after these identifications does a path log ratio equal
the total thermodynamic entropy change.

For mutually absolutely continuous forward and specified reverse path
laws, write $\Sigma=k_B\log(dP_F/dP_R^{\rm rev})$. Normalization gives
\[
 \mathbb E_F e^{-\Sigma/k_B}=1,\qquad
 \mathbb E_F\Sigma=k_BD(P_F\|P_R^{\rm rev})\geq0 .
\]
The first identity follows by integrating $dP_R^{\rm rev}/dP_F$;
the second follows from the definition of relative entropy.
Neither identity creates a light cone, determines a proper-time metric,
or proves a thermodynamic interpretation without the specified bath
and reversal data.

\subsection{Existence, uniqueness, and convergence are separate claims}

Even in finite dimension, a normalizable formal Gibbs expression must be
compatible with the realized generator and its boundary before it is an
invariant law. Irreducibility establishes uniqueness for the finite chain
above, and a finite irreducible continuous-time chain then converges to
that law. The corresponding diffusion results require their own
nonexplosion, domain, boundary, and mixing hypotheses.

In particular, existence does not imply uniqueness: two disconnected
communicating classes have distinct invariant laws. A deterministic rotation at nonzero speed on a circle separates uniqueness from relaxation. The uniform law is the unique probability invariant under the full continuous-time flow. A point mass, however, travels around the circle and fails to converge weakly to that law. Entropy decay alone need not establish a strict rate.
Spectral-gap, Harris, or other suitable mixing estimates are additional
arguments. These logical distinctions persist when a finite regulator
is removed.

\subsection{A common projection must transport dynamics, cost, and clock}
\label{subsec:clock12-mother}

The physical proposal is to use one specified stochastic variational
structure to constrain several effective descriptions. This requires more
than reproducing their equations with separately chosen coefficients.
The configuration space, action, reference measure, covariance, mobility,
control cost, boundary conditions, physical clock, and observation map form
one model package. A conditional branch retains each inherited datum and
records each independently added matching assumption.

Suppose $dX_s=b(X_s)\,ds+\sigma(X_s)\,dW_s$, put
$A=\sigma\sigma^{\mathsf T}$, and let $z=\Pi(X)$ be a $C^2$ projection.
It\^o's formula gives
\[
 b_\Pi^\alpha
 =\partial_i\Pi^\alpha b^i
    +\tfrac12 A^{ij}\partial_i\partial_j\Pi^\alpha,\qquad
 A_\Pi^{\alpha\beta}
 =\partial_i\Pi^\alpha A^{ij}\partial_j\Pi^\beta.
\]
An autonomous Markov law for $z$ follows only if the projected martingale
problem closes and is well posed. A sufficient condition is that these
coefficients depend on $X$ only through $\Pi(X)$, with compatible
boundary conditions. Otherwise conditioning over hidden variables
generally produces memory and correlated unresolved forcing.

Clock calibration belongs to this calculation. If $dt=a(X_s)\,ds$,
the projected physical generator is obtained from $a^{-1}L$, not from $L$.
Even an autonomous $s$-projection can fail to be autonomous in $t$ if
$a$ depends on unresolved coordinates. For an invariant mother law $\pi$,
the physical-clock marginal is
\begin{equation}\label{eq:clock12-projected-stationarity}
 \widetilde\pi_\Pi(dz)
 =\frac{\mathbb E_\pi[a(X)\mid\Pi(X)=z]}{\pi(a)}
       \pi_\Pi(dz).
\end{equation}
This is proved by integrating a bounded test function of $\Pi(X)$ against
$a\pi/\pi(a)$. A conditional mean in this formula specifies stationary
occupation probabilities; it does not by itself close transition laws.

\begin{proposition}[Control cost inherited under a finite projection]
\label{prop:clock12-cost}
At a fixed regulated state let $R$ be a symmetric positive definite real matrix and
let $B:\mathbb R^m\to\mathbb R^r$ have full row rank. The minimum mother
control cost at a prescribed resolved force $v$ is
\[
 \min_{Bu=v}\frac12u^{\mathsf T}Ru
 =\frac12v^{\mathsf T}Q^{-1}v,\qquad
 Q=BR^{-1}B^{\mathsf T},
\]
and the unique minimizing lift is
$u_*=R^{-1}B^{\mathsf T}Q^{-1}v$.
\end{proposition}
\begin{proof}
Full row rank and positivity of $R$ imply $Q>0$.
The displayed lift satisfies $Bu_*=v$. Every admissible control is
$u_*+w$ with $Bw=0$, and
$u_*^{\mathsf T}Rw=v^{\mathsf T}Q^{-1}Bw=0$.
Expanding the square gives the stated minimum and strict uniqueness.
\end{proof}

Thus a resolved Helmholtz metric is inherited only if its inverse equals
the specified matrix $BR^{-1}B^{\mathsf T}$ after units and constraints
are fixed. Choosing that metric independently produces an additional
effective model. With a running cost $\int \ell(X_s,u_s)\,ds$, time change
gives $\ell/a$ and $\widetilde B=B/a$. At a fixed state the matrix for the
resolved physical force in the preceding minimization is $Q/a$, so the
induced force cost is $a\,v_t^{\mathsf T}Q^{-1}v_t/2$. This pointwise
calculation presupposes a control-independent clock and does not identify
two different terminal-time control problems.

\subsection{The existing superfluid and quantum-vortex branches}
\label{subsec:clock12-existing-matter}

The finite-temperature two-fluid closure of \cite{HuSuperfluid2026}
already treats two tensor stresses and an equal-and-opposite friction
defect with a joint constrained cost. The GP study
\cite{HuVortex2026} separately treats a complex order parameter, particle
transfer, and an energy-work bound. They supply concrete effective branches.
Their constitutive equations, temperature fractions, regularizations, and
quantum normalizations are not uniquely selected by the present mother
model. Proposition~\ref{prop:clock12-cost} specifies the comparison that
would establish an inherited control metric. Generator matching and
\eqref{eq:clock12-projected-stationarity} supply independent checks.

The strongest resulting claim is a conditional common-origin relation:
given the same mother package and a verified projection, the effective
force cost, covariance, clock, and constraints cannot be fitted independently.
The existence of a unique optimal control for this package does not select
the physical package itself. Gauge and unit redundancies must first be
removed; any additional selection principle remains an explicit assumption.
Likewise an equilibrium measure alone determines neither a unique current
nor a quantum phase. These limitations leave a concrete task: compute the
projected matrices and compare their constrained predictions across sectors.

\subsection{One definition source and the status of branch data}
\label{subsec:registry12}

The primitive model remains the package $\Gamma$ in
\eqref{eq:master_data_package}, with the action
\eqref{eq:master_action} and the realized drift and stochastic equation
\eqref{eq:master_complete_drift}--\eqref{eq:master_sde}.
The following operational record supplements those definitions; it
does not replace them with a different mother equation.
For a regulator $N$, a usable branch specifies
\[
 \mathcal B_N=
 (\Gamma,N,\mathcal X_N,S_N,\nu_N,L_N,A_N,M_N,
   \mathcal C_N,\mathcal D_N,\Pi_N,a_N,\mathcal O_N).
\]
Here $A_N=\sigma_N\sigma_N^{\mathsf T}$ is the covariance, $M_N$ the
mobility, $\mathcal C_N$ the constraints, and $\mathcal D_N$ the operator
domain including its boundary. The map $\Pi_N$ resolves physical
variables, $dt_{\rm phys}=a_N\,ds$ specifies a clock if one is available,
and $\mathcal O_N$ is the observation map. A cost and admissible control
class are also recorded for a controlled branch.

Every entry has one of three meanings. It is derived if the fixed
primitive package and stated realization determine it. It is fixed
under matching conditions if a specified low-energy or physical
identification determines it only after those conditions are supplied.
It is an input if it is still chosen, measured, or fitted independently.
Taking a derivative of an input action derives an equation from that
action; it does not derive the input coefficient from the mother model.

In the present family, finite projected drifts, covariances, and minimum
lift costs are derived once the full primitive data and the projection
are fixed. Lorentzian kinetic normalization, physical state and
instrument selection, bath identification, and the clock map are
conditional matching data. Unselected relative invariant-pairing
weights, curvature--scalar couplings, scalar masses, and branch
reservoir coefficients remain inputs unless a separate selection
argument fixes them. Equality of sector symbols supplies no such argument.

The notations $\kappa_{\rm cost}$, $\kappa_P$, $\kappa_H$,
$\kappa_{\rm trap}$, and $\bar\kappa$ retain their different definitions:
control penalty, Palatini-action normalization, horizon
surface gravity, laboratory trap stiffness, and a proposed shared
coupling, respectively. Their physical dimensions are computed from
the defining cost, action, clock, or force equation. There is no default
equality among them. In diffusion notation $D_N=A_N/2$ when the
generator is written $b\cdot\nabla+D_N:\nabla^2$.
Neither the noise amplitude $\sigma_N$ nor its covariance $A_N$ can be
silently substituted for this $D_N$.

\subsection{Conditional selection and what a rank calculation proves}
\label{subsec:registry12-selection}

Fix units and the gauge equivalence relation before defining
$\Theta_{\rm phys}=\Theta/\!\sim$. Let $F_{\rm sel}$ be a proper,
lower-semicontinuous function bounded below on this space, and suppose
it has nonempty compact sublevel sets in a metrizable topology.
A minimizing sequence lies in one such sublevel set, has a convergent
subsequence, and lower semicontinuity gives a minimizer. This is an
existence proof.

For uniqueness, one sufficient condition is a one-to-one coordinate
representation of the admissible quotient as a convex domain on which
$F_{\rm sel}$ is strictly convex. If two different points minimized it,
their midpoint would have a strictly smaller value. The argument
cannot be transferred to an arbitrary nonconvex quotient without the
coordinate and convexity hypotheses. Alternatively a discrete branch
can have a separately proved strict global gap above one candidate.
The origin of $F_{\rm sel}$ remains a physical issue: an independently
added selector is a new axiom, even when this minimization proof is valid.
Gibbs invariance, HJB well-posedness, and stochastic symmetry alone do
not supply that axiom.

For differentiable constraints $C(\vartheta)=0$ of constant rank $r$
near a regular point in $d$ physical coordinates, the constant-rank
theorem gives a local admissible dimension $d-r$. Choose a basis $Z$
of $\ker DC$ there. The observation sensitivity on this tangent space is
\[
 J_{\rm obs}=D\mathcal O(\vartheta)\,Z.
\]
Full column rank implies local identification by a suitable selection
of observables, by the inverse-function theorem in local coordinates.
It does not prove global injectivity. Singular values and a condition
number are meaningful only after units and uncertainty weights for
parameters and observations have been fixed. A shared notation does
not establish rank or remove a parameter.
The existing finite examples test specific projection and calibration
matrices; they do not constitute the rank calculation of the entire
thermodynamic--fluid--particle--gravitational observation map.

\subsection{Consistent scope across the physical branches}

A finite-regulator theorem includes its state space, generator domain,
boundary, and fixed parameters. A conditional physical recovery adds
its matching, state, clock, and limiting hypotheses. A proposed forward
calculation or a validation protocol remains an unfinished problem
until its result is supplied. Existence of an invariant measure,
uniqueness of that measure, and convergence from a specified initial
class must be stated separately at every level.

In particular, the fluctuation law on black-hole labels is not a
regularity theorem for the interior metric. A scalar scattering
calculation is not a tensor resonance calculation. A positive
classical density is not a reconstructed quantum state. The finite
Galerkin energy and entropy identities do not pass to a continuum
without uniform estimates, tightness, identification of the limiting
generator, and control of defect terms in the energy and entropy
balances. Quantum removal of a regulator is a separate limit.

For independent prediction, calibration determines one parameter vector
using only the declared calibration data. The observation map, physical
clock, detector, nuisance treatment, baseline, failure criterion, and
uncertainty model are then frozen before evaluation on held-out data.
The genuine restriction is a multi-sector relation produced by the
same parameters, compared with a model that fits sectors separately.
No single signal is claimed to be impossible for every other effective
theory to reproduce.

\subsection{A conditional relativistic limit and its measurable waves}
\label{subsec:clock12-lorentz}

A flat stationary metric is one necessary ingredient of a relativistic
vacuum, but matter propagation must be checked as well. In the declared
Lorentzian branch suppose the matched vacuum is Minkowski, the retained
matter action is Poincare covariant, its physical quadratic modes have
positive kinetic energy, and the reduced equations have a well-posed causal
initial-value problem. Fix the matter metric, mass normalization, and
boundary conditions. For a canonical scalar this gives
\[
 \left(c^{-2}\partial_t^2-\Delta+
              m^2c^2/\hbar^2\right)\varphi=0.
\]
Substitution of $\varphi=\exp[-iEt/\hbar+i\mathbf p\cdot\mathbf x/\hbar]$
yields $E^2=c^2|\mathbf p|^2+m^2c^4$. This verifies the dispersion relation
of this specified quadratic action. It does not derive the action,
the clock, or $\hbar$ from a classical sampling measure. Higher-order
operators must be retained within their validity range or consistently
order reduced; their extra poles cannot silently be discarded.

A thermal bath can supply a material rest frame without changing the
covariance of the underlying laws. A preferred frame built into vacuum
noise is a different assertion and requires an observational bound.
Relativistic particle noise may be formulated on the future mass shell
with timelike trajectories, but a coordinate Brownian displacement is
not thereby a relativistic model. When the recovery uses vanishing noise,
the convergence of the physical equations and clocks must be controlled.

For the Einstein tensor branch in vacuum, linearization in transverse
traceless gauge yields, at leading two-derivative order,
\[
 (\partial_t^2-c^2\Delta)h^{\rm TT}_{ij}=0 .
\]
An observable wave is a relative tidal acceleration. With the curvature
convention defined by
\[
 \frac{D^2\xi^\mu}{D\tau^2}
 =-R^\mu{}_{\nu\alpha\beta}u^\nu\xi^\alpha u^\beta,
\]
the geodesic-deviation equation connects a metric perturbation to nearby
freely falling detectors. In the weak-wave, long-wavelength limit an arm
in direction $n$ has $\delta L/L=\tfrac12n^ih^{\rm TT}_{ij}n^j$.
A detector compares arms and includes antenna geometry and propagation;
a coordinate component alone is not the strain measurement.

The complete matched action must be linearized before declaring its
polarizations, speeds, or mode count. Extra scalar or higher-curvature
terms can mix with the tensor branch. Recovery of the displayed equation
requires their controlled decoupling, not merely a Minkowski solution.
A shared coupling is most usefully tested through relations among several
responses. Exclusion of every possible effective field theory is neither
implied nor needed: a sufficiently general effective description can
represent many of the same low-energy operators.

\subsection{A conditional branch with finite propagation speed}
\label{subsec:causal12-wave}

A flat solution does not by itself recover special relativity. To obtain
a causal matter branch, suppose the matching procedure supplies the
Lorentz-scalar quadratic action with positive kinetic coefficient and
mass parameter $\mu_\varphi=mc/\hbar\geq0$. In Minkowski coordinates it gives
\[
 \partial_t^2\varphi-c^2\Delta\varphi+c^2\mu_\varphi^2\varphi=0 .
\]
Here $t=x^0/c$ is the Minkowski clock coordinate, not an auxiliary
sampling parameter. The action is Poincare invariant, its principal
symbol is proportional to $g^{ab}k_ak_b$, and a plane wave satisfies
$\omega^2=c^2|k|^2+c^2\mu_\varphi^2$. With the supplied quantum
identification $E=\hbar\omega$ and $p=\hbar k$, this becomes
$E^2=c^2|p|^2+m^2c^4$. The value of $\hbar$ is not derived by this calculation.

\begin{proposition}[Domain of dependence for the matched scalar]
\label{prop:causal12-finite-speed}
For a smooth finite-energy solution of the displayed equation, let both
initial position and velocity vanish outside the ball of radius $R$.
Then the solution vanishes outside the ball of radius $R+ct$ for $t\geq0$.
\end{proposition}
\begin{proof}
Define
\[
 e=\tfrac12\bigl((\partial_t\varphi)^2+c^2|\nabla\varphi|^2
                          +c^2\mu_\varphi^2\varphi^2\bigr),\qquad
 F=-c^2(\partial_t\varphi)\nabla\varphi .
\]
Multiplication of the equation by $\partial_t\varphi$ gives
$\partial_t e+\nabla\cdot F=0$. The inequality
$2c|\partial_t\varphi||\nabla\varphi|
\leq(\partial_t\varphi)^2+c^2|\nabla\varphi|^2$ implies $|F|\leq ce$.
Let $E_{\rm ext}(t)=\int_{|x|>R+ct}e\,dx$. Integration over the moving
exterior region, with a vanishing outer flux obtained by finite-energy
approximation, yields
\[
 \frac{dE_{\rm ext}}{dt}
  =\int_{|x|=R+ct}(F\cdot n-ce)\,dS\leq0 ,
\]
where $n$ points radially outward from the ball. Since $E_{\rm ext}(0)=0$
and $e\geq0$, this exterior energy remains zero. For $\mu_\varphi>0$
the field vanishes there directly. For $\mu_\varphi=0$ its space and time
derivatives vanish there, and the zero initial exterior value fixes the
remaining constant. Approximation extends the support statement to the
usual finite-energy solution class.
\end{proof}

This is a proof for the specified canonical scalar, not for every mode of
the proposed mother theory. Coupled tensor, vector, and higher-derivative
branches require their own constrained principal symbols and stability
analysis. For a linear effective correction bounded by $\delta K$ from
the chosen energy domain to $L^2$, with unchanged stable principal part,
the difference from the uncorrected solution obeys the forced energy
estimate
\[
 \sqrt{E_{\rm diff}(T)}
 \leq \frac{\delta K}{\sqrt2}
         \int_0^T\|\varphi_\delta(t)\|_{\rm energy\ domain}\,dt
\]
for equal initial data. It follows by pairing the forced difference
equation with its time derivative. The required uniform norm bound is
part of the hypothesis; an uncontrolled higher-derivative term cannot
be assigned this error estimate or the same light cone.

\subsection{A proper-time particle process on the future mass shell}
\label{subsec:causal12-shell}

Ordinary Brownian increments directly added to a spacetime position do
not define timelike paths. A different conditional construction puts
noise in velocity. Let $U_\tau$ be a continuous, nonexplosive diffusion
on the future unit mass hyperboloid in Minkowski spacetime,
\[
 g(U,U)=-c^2,\qquad U^0>0,\qquad
 X_\tau=X_0+\int_0^\tau U_v\,dv .
\]
The velocity generator is tangent to the hyperboloid; for example it may
contain its Laplace--Beltrami operator and a smooth tangent drift.
Then $X$ has continuously differentiable timelike paths,
$dX^\mu=U^\mu d\tau$, and the metric length of each path is exactly
$d\tau=c^{-1}\sqrt{-g_{\mu\nu}\,dX^\mu dX^\nu}$.
Writing $x^0=ct$ gives
\[
 \frac{dt}{d\tau}=\frac{U^0}{c}
 =\sqrt{1+\frac{|\boldsymbol U|^2}{c^2}}\geq1,\qquad
 \left|\frac{d\boldsymbol X}{dt}\right|
 =\frac{c|\boldsymbol U|}{U^0}<c .
\]
These statements follow path by path and do not require differentiating
the Brownian velocity. They prove causality of position trajectories
under the given construction, not a mother-derived particle law.

The relativistic factor $U^0/c$ is unbounded on the full hyperboloid.
Consequently a theorem assuming a bounded positive clock on a compact
state space does not automatically give an invariant laboratory-time
law here. Nonexplosion, integrability of this clock under a proposed
proper-time invariant law, and physical bath covariance require
separate verification. A thermal bath supplies a physical rest frame;
Lorentz-covariant equations may include its four-velocity without
asserting a vacuum preferred frame.

\subsection{Which conservation laws are recovered}
\label{subsec:clock12-conservation}

A common variational origin is useful only if the projected equations retain
the corresponding balance laws. Three statements must be distinguished:
pathwise constancy of a quantity, constancy of its expectation, and a
balance in which resolved energy is exchanged with other fields or a bath.

Stochastic Noether theory in optimal control relates suitable contact
symmetries of a sufficiently regular HJB equation to local martingales
along optimal states \cite{DeVecchi2021}. The It\^o criterion below
tests a proposed charge; it does not construct a symmetry by itself.
Its drift cancellation must follow from the actual symmetry theorem
or from a direct calculation for the specified dynamics.

For a regular classical Lagrangian $L(q,\dot q,t)$ and an infinitesimal
configuration symmetry $\delta q=\xi(q)$ at fixed time, suppose
$\delta L=dB/dt$. On an Euler--Lagrange solution, writing
$p=\partial_{\dot q}L$ gives
\[
 \frac{d}{dt}(p\cdot\xi-B)
 =(\dot p-\partial_qL)\cdot\xi+
       \delta L-\frac{dB}{dt}=0.
\]
This is the classical Noether charge. Time translation of an autonomous
regular Lagrangian gives conservation of
$H=p\cdot\dot q-L$; spatial translation and rotation give the corresponding
momentum and angular momentum when external fields and boundaries share
those symmetries. The recovery requires an identified mechanical action
and the relevant symmetry, not only a noise coefficient tending to zero.

\begin{proposition}[Stochastic charge and pathwise criterion]
\label{prop:clock12-charge}
Let $dX_t=b\,dt+\sigma\,dW_t$ be a well-posed finite-dimensional It\^o
diffusion and $Q\in C^{1,2}$ with
$\mathbb E|Q(0,X_0)|<\infty$. Up to localization,
\[
 dQ(t,X_t)=\left(\partial_tQ+b\cdot\nabla Q+
       \tfrac12\sigma\sigma^{\mathsf T}:D^2Q\right)dt+
                  (\sigma^{\mathsf T}\nabla Q)\cdot dW_t .
\]
If the drift vanishes, $Q(t,X_t)$ is a local martingale. It is a
martingale, with constant expectation, when its stochastic integral is
square integrable and its initial value is integrable. It is pathwise
constant if both the drift and $\sigma^{\mathsf T}\nabla Q$ vanish along
the trajectories. Conversely pathwise constancy forces these two terms
to vanish almost everywhere along the trajectories.
\end{proposition}
\begin{proof}
It\^o's formula gives the decomposition. Its quadratic variation is
$\int_0^t|\sigma^{\mathsf T}\nabla Q|^2\,ds$.
A constant process has zero quadratic variation and zero finite-variation
part; uniqueness of the semimartingale decomposition gives necessity.
The zero-integrand conditions give sufficiency. Square integrability
upgrades the local stochastic integral to a true martingale.
\end{proof}

For a time-independent charge in a Stratonovich Hamiltonian realization,
$dQ=\{Q,H_0\}dt+\sum_k\{Q,H_k\}\circ dW^k$, a charge commuting with
every $H_k$, including $H_0$, is pathwise conserved. A symmetry of the
drift Hamiltonian alone is insufficient. For a time-independent
charge, a state-dependent positive clock divides $LQ$ by its rate
and the stochastic coefficient by its square root; it preserves
their vanishing when the time-change theorem applies. An explicitly
time-dependent charge requires changing the time coordinate of
the augmented process as well: replacing $Q(s,x)$ by $Q(t,x)$
without this transformation need not preserve a martingale.
A vanishing-noise limit recovers a
classical charge only if the actions, symmetries, coefficients, solutions,
and relevant moment bounds converge. Classical Noether theory is therefore
contained in a matched conservative limit, rather than in every
deterministic limit.

\begin{proposition}[A finite-time conservative limit]
\label{prop:clock12-conservative-limit}
On $\mathbb R^{2n}$ let $b_0=J\nabla H$ be globally Lipschitz, where
$J$ is the canonical symplectic matrix. Let $r_\epsilon$ and
$\sigma_\epsilon$ be uniformly bounded and globally Lipschitz
coefficients, and let $0<\epsilon\leq1$. Couple
\[
 dX^\epsilon_t=
  [b_0(X^\epsilon_t)+\epsilon r_\epsilon(X^\epsilon_t)]\,dt
       +\sqrt{\epsilon}\,\sigma_\epsilon(X^\epsilon_t)\,dW_t,
 \qquad \dot x_t=b_0(x_t).
\]
If $\mathbb E|X^\epsilon_0-x_0|^2\leq C_0\epsilon$, then for every
finite $T$ there is $C_T$ independent of $\epsilon$ such that
\[
 \mathbb E\sup_{t\leq T}|X^\epsilon_t-x_t|^2\leq C_T\epsilon.
\]
Every continuous classical conserved charge $Q$ therefore satisfies
\[
 \sup_{t\leq T}|Q(X^\epsilon_t)-Q(x_0)|\longrightarrow0
                  \quad\hbox{in probability}.
\]
Convergence of the corresponding expectations additionally requires
uniform integrability.
\end{proposition}
\begin{proof}
Write the difference as the initial error, the integral of the
$b_0$ difference, the $\epsilon r_\epsilon$ integral, and a
martingale. If the Lipschitz constant of $b_0$ is $L$ and the
coefficient bounds are $R,S$ (the latter in Hilbert--Schmidt norm),
Cauchy--Schwarz, the inequality $|\sum_{i=1}^4z_i|^2\leq4\sum_i|z_i|^2$,
and Doob's $L^2$ inequality give, for $t\leq T$,
\[
\begin{split}
 F(t)&\leq4C_0\epsilon+
 4TL^2\int_0^tF(s)\,ds+4\epsilon^2T^2R^2+16\epsilon TS^2,\\
 F(t)&=\mathbb E\sup_{v\leq t}|X^\epsilon_v-x_v|^2.
\end{split}
\]
Gronwall's inequality proves the estimate. Continuity of $Q$ and the
continuous-mapping theorem on finite-time path space give the last
assertion, since $Q(x_t)=Q(x_0)$. Uniform integrability is the extra
condition needed to pass to expectations.
\end{proof}

These assumptions describe a finite-dimensional conservative branch.
For locally Lipschitz physical forces the same estimate is first
localized; a uniform exit or moment estimate is needed to remove
the stopping time. Neither an arbitrary long-time limit nor removal
of the field regulator follows from this finite-$T$ argument.
In particular, leaving a nonzero friction term as $\epsilon\to0$
changes the limiting equation and need not preserve mechanical energy.

\subsection{A stochastic Hamiltonian example with exact conservation}

Take $X=(q,p)$, $H(X)=|X|^2/2$, and the canonical matrix
$J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
For a scalar Brownian motion and constant $\beta$,
\[
 dX=JX\,dt+\beta JX\circ dW
   =\left(JX-\frac{\beta^2}{2}X\right)dt+\beta JX\,dW .
\]
Both driving Hamiltonians are multiples of $H$. Directly,
\[
 LH=-\frac{\beta^2}{2}|X|^2+
          \frac{\beta^2}{2}|JX|^2=0,\qquad
 (\beta JX)\cdot\nabla H=0.
\]
Thus $H(X_t)=H(X_0)$ on every sample path. Equivalently
$X_t=\exp[J(t+\beta W_t)]X_0$ is an orthogonal rotation.
Omitting the It\^o drift correction changes the model:
for $dX=JX\,dt+\beta JX\,dW$ one instead obtains
$dH=\beta^2H\,dt$. This example identifies the precise cancellation
needed for conservation; it also shows why stochasticity alone
does not imply mechanical dissipation.

\subsection{Dissipation is compatible with a total energy balance}

Consider the isothermal Langevin momentum
$dp=-(\gamma/m)p\,dt+\sqrt{2\gamma k_BT}\,dW_t$, with
$E=p^2/(2m)$. It\^o's formula yields
\[
 dE=\left(-\gamma p^2/m^2+\gamma k_BT/m\right)dt
       +(p/m)\sqrt{2\gamma k_BT}\,dW_t .
\]
The positive trace term must accompany the random work. If heat delivered
to the reservoir is defined by the model's first-law convention,
\[
 dQ_{\rm bath}=\left(\gamma p^2/m^2-\gamma k_BT/m\right)dt
       -(p/m)\sqrt{2\gamma k_BT}\,dW_t ,
\]
then $dE+dQ_{\rm bath}=0$. At the Gibbs variance
$\mathbb E p^2=mk_BT$, the mean energy injection and friction loss
cancel. This is the open-system energy ledger under a specified bath
model, not a derivation of that bath's microscopic dynamics.

\subsection{Fluid, geometric, and gauge balances}

For an orthogonal, divergence-free Fourier--Galerkin projection on a
periodic domain, let
\[
 du_N=[-\Pi_N((u_N\cdot\nabla)u_N)+\nu\Delta u_N+f_N]\,dt
                +G_N\,dW_t .
\]
The kinetic-energy pairing gives
\[
 d\frac{\|u_N\|_2^2}{2}
 =\left[-\nu\|\nabla u_N\|_2^2+\langle f_N,u_N\rangle
              +\frac12\|G_N\|_{\rm HS}^2\right]dt
                       +\langle u_N,G_N\,dW_t\rangle .
\]
The nonlinear term vanishes because orthogonality removes $\Pi_N$
from the pairing and
$\int u_N\cdot(u_N\cdot\nabla)u_N\,dx
=\int\nabla\cdot(|u_N|^2u_N/2)\,dx=0$.
If the zero Fourier mode is included, spatial integration gives
$d\int u_N\,dx=(\int f_N\,dx)dt+\int G_N\,dW_t$.
Thus momentum is conserved pathwise when both integrated sources vanish.
If a mean-zero subspace is imposed instead, its prescribed mean is
fixed as part of the phase space. Kinetic energy is conserved in
the unforced inviscid deterministic branch; viscosity converts it
into unresolved or internal energy in a thermodynamic completion.
For a compressible smooth branch,
$\partial_t\rho+\nabla\cdot(\rho u)=0$ conserves total mass under
periodic or impermeable boundaries. A proposed projection must retain
this conservative form, or explicitly account for its mass source.

For interacting relativistic fields, diffeomorphism invariance of the
complete matched action and the on-shell matter equations give the
covariant total-stress balance. In an Einstein representation with
higher-curvature terms consistently retained or placed in an effective
stress tensor, it has the form $\nabla_\mu T_{\rm tot}^{\mu\nu}=0$.
Individual sectors can obey
$\nabla_\mu T_i^{\mu\nu}=Q_i^\nu$ with $\sum_i Q_i^\nu=0$.
Local covariant balance does not imply a globally defined conserved
energy in an arbitrary spacetime. A Killing symmetry and suitable
boundary flux conditions provide such a charge; dynamical geometries
require the corresponding boundary or asymptotic construction.
Indeed, for symmetric $T_{\rm tot}$ and a Killing field $\xi$,
\[
 \nabla_\mu(T_{\rm tot}^{\mu\nu}\xi_\nu)
 =T_{\rm tot}^{\mu\nu}\nabla_{(\mu}\xi_{\nu)}=0 .
\]
The divergence theorem then equates the charges on two spacelike
slices when the intervening boundary flux vanishes.

Likewise the matched gauge equations imply a covariant current identity
$D_\mu J^\mu=0$ on shell under the appropriate gauge symmetry.
For $D_\mu F^{\mu\nu}=g_{\rm YM}^2J^\nu$ with a constant coupling,
antisymmetry gives
$D_\nu D_\mu F^{\mu\nu}=\tfrac12[D_\nu,D_\mu]F^{\mu\nu}=0$:
the spacetime curvature contractions are symmetric--antisymmetric
contractions, and the gauge-curvature contraction is proportional
to $[F_{\nu\mu},F^{\mu\nu}]=0$. A field-dependent coupling instead
requires differentiating the full gauge displacement in its field
equation. The scalar and interaction terms cannot be dropped.
An anomaly-free quantum realization and a well-defined boundary charge
are additional requirements. The two-fluid internal-force cancellation,
MHD Lorentz exchange, and conservative GP particle balance are concrete
instances of this common bookkeeping principle. Controls, reservoirs,
and unresolved modes must appear in the balance whenever they exchange
the relevant quantity.

\subsection{Simultaneous compatibility of projected branches}
\label{subsec:joint13-compatibility}

A common notation becomes a common physical model only after its primitive
data have been fixed. For each branch \(b\), let \(\Theta_b\) denote the
subset of physical parameters on which its matching, boundary conditions
and estimates hold. Simultaneous recovery requires
\[
 \Theta_{\rm joint}=\bigcap_b\Theta_b\ne\varnothing .
\]
Separate existence statements for the sets \(\Theta_b\) do not prove this
intersection property. A constructive realization consists of a parameter
point in the intersection, together with the branch maps and their error
bounds. If a branch uses a different potential or reservoir, that change
belongs to its primitive data. Conditional selection of a minimizer and
identification of parameters from observations remain different operations.

The finite example below supplies such a realization for mechanics,
stationary statistics, reservoir heat and a projected memory equation.
Its coefficients are declared inputs. It does not identify its oscillator
coordinates with gravitational, gauge or quantum fields, and it does not
select a unique physical coupling. The purpose is to exhibit the complete
compatibility calculation at a resolution where each step can be verified.

\subsection{One energy, one generator and several consequences}
\label{subsec:joint13-model}

Use fixed dimensionless coordinate and time units, unit masses, and \(k_B=1\).
Two coordinates \(x_1,x_2\) interact through a third coordinate \(r\).
Put \(q=(x_1,x_2,r)^T\), and let \(p\) be the conjugate momentum. Set
\[
 K_{\rm f}=
 \begin{pmatrix}
 k_1&0&-c_1\\
 0&k_2&-c_2\\
 -c_1&-c_2&k_0
 \end{pmatrix},\qquad
 H_{\rm f}(q,p)=\tfrac12p^Tp+\tfrac12q^TK_{\rm f}q .
\]
Here \(k_1,k_2,k_0>0\), and \(c=(c_1,c_2)^T\) is a supplied coupling
vector. Completing the square in \(x_1,x_2\) gives the exact criterion
\begin{equation}\label{eq:joint13-stability}
 K_{\rm f}>0
 \quad\Longleftrightarrow\quad
 k_0-\frac{c_1^2}{k_1}-\frac{c_2^2}{k_2}>0.
\end{equation}
In particular,
\(\det K_{\rm f}=k_1k_2(k_0-c_1^2/k_1-c_2^2/k_2)\).
The cross terms cannot be chosen independently of stability.

Let \(\Lambda_{\rm f}=\operatorname{diag}(\gamma_1,\gamma_2,\gamma_0)>0\)
and let the reservoir temperatures \(\Theta_i>0\), \(i=1,2,0\), be
independently specified. With independent Wiener processes, define
\begin{equation}\label{eq:joint13-sde}
 dq=p\,dt,\qquad
 dp=(-K_{\rm f}q-\Lambda_{\rm f}p)\,dt
       +\sqrt{2\Lambda_{\rm f}\Theta_{\rm f}}\,dW,\qquad
 \Theta_{\rm f}=\operatorname{diag}(\Theta_1,\Theta_2,\Theta_0).
\end{equation}
Its physical reversal is \((q,p)\mapsto(q,-p)\). The temperatures,
frictions and reversal are part of this thermal realization; no entropy
interpretation is inferred solely from a positive covariance.

\begin{proposition}[A nonempty finite compatibility class]
\label{prop:joint13-common}
Under \eqref{eq:joint13-stability}, the process
\eqref{eq:joint13-sde} is nonexplosive and has a unique nondegenerate
Gaussian invariant law. Its covariance \(C_{\rm f}\) is the unique solution
of
\begin{equation}\label{eq:joint13-lyapunov}
 B_{\rm f}C_{\rm f}+C_{\rm f}B_{\rm f}^T+A_{\rm f}=0,\qquad
 B_{\rm f}=
 \begin{pmatrix}0&I\\-K_{\rm f}&-\Lambda_{\rm f}\end{pmatrix},
 \quad
 A_{\rm f}=
 \begin{pmatrix}0&0\\0&2\Lambda_{\rm f}\Theta_{\rm f}\end{pmatrix}.
\end{equation}
For equal temperatures \(\Theta_i=\Theta\),
\[
 C_{\rm f}=\operatorname{diag}(\Theta K_{\rm f}^{-1},\Theta I),
 \qquad \rho_{\rm f}\propto e^{-H_{\rm f}/\Theta}.
\]
This equal-temperature process satisfies detailed balance with momentum
reversal. Its Gaussian law is attracting in \(W_2\) for initial laws with
finite second moment, with a rate depending on the displayed coefficients.
\end{proposition}
\begin{proof}
All coefficients are globally Lipschitz. If \(z\) is an eigenvalue of
\(B_{\rm f}\), its position eigenvector \(v\ne0\) satisfies
\((z^2I+z\Lambda_{\rm f}+K_{\rm f})v=0\). Multiplication by \(v^*\)
gives \(az^2+bz+d=0\), with
\(a=v^*v>0\), \(b=v^*\Lambda_{\rm f}v>0\), and
\(d=v^*K_{\rm f}v>0\). Both roots have negative real part.
Consequently
\[
 C_{\rm f}=\int_0^\infty e^{tB_{\rm f}}A_{\rm f}e^{tB_{\rm f}^T}\,dt
\]
is finite and satisfies \eqref{eq:joint13-lyapunov}. Noise acts in every
momentum direction; applying \(B_{\rm f}\) to these directions produces
every position direction. The resulting controllability matrix has rank
six, so \(C_{\rm f}>0\). The explicit linear solution converges to this
Gaussian, establishing existence and uniqueness. Coupling two solutions
with the same noise gives
\(\delta Z_t=e^{tB_{\rm f}}\delta Z_0\), and hence \(W_2\) convergence
from exponential matrix decay. Substitution verifies the equal-temperature
covariance. In its Gaussian \(L^2\) space the Hamiltonian transport is
antisymmetric and changes sign under momentum reversal, while the
momentum Ornstein--Uhlenbeck part is symmetric and parity invariant.
This proves generalized detailed balance.
\end{proof}

\subsection{Heat, dissipation and the reversible limit}
\label{subsec:joint13-heat}

It\^o's formula, including the momentum quadratic variation, yields
\begin{equation}\label{eq:joint13-heat}
 dH_{\rm f}=\sum_i dQ_i,\qquad
 dQ_i=\gamma_i(\Theta_i-p_i^2)\,dt
       +\sqrt{2\gamma_i\Theta_i}\,p_i\,dW_i .
\end{equation}
Positive \(Q_i\) denotes heat entering the oscillator system. The
reservoir entropy increment has mean \(-\mathbb E[dQ_i]/\Theta_i\).
At stationarity put
\[
 \dot Q_i=\gamma_i(\Theta_i-C_{p_ip_i}),\qquad
 \sigma_{\rm f}=-\sum_i\dot Q_i/\Theta_i .
\]
Stationary energy balance gives \(\sum_i\dot Q_i=0\).
The dissipative momentum current is
\(j_i=-\gamma_i(p_i\rho_{\rm f}+\Theta_i\partial_{p_i}\rho_{\rm f})\).

\begin{proposition}[Thermal and probabilistic entropy rates agree]
\label{prop:joint13-entropy}
For the invariant law in Proposition~\ref{prop:joint13-common},
\begin{equation}\label{eq:joint13-entropy}
 \sigma_{\rm f}
 =\sum_i\int\frac{j_i^2}{\gamma_i\Theta_i\rho_{\rm f}}\,dq\,dp
 \geq0 .
\end{equation}
If \(c_1c_2\ne0\), equality holds exactly when all three temperatures
are equal.
\end{proposition}
\begin{proof}
The Gaussian tails justify integration by parts. Hamiltonian transport
has zero divergence. Stationarity of Shannon entropy therefore gives
\[
 \sum_i\gamma_i\left[-1+
 \Theta_i\int(\partial_{p_i}\log\rho_{\rm f})^2\rho_{\rm f}\right]=0.
\]
Expanding the squared currents, and using
\(\int p_i\partial_{p_i}\rho_{\rm f}=-1\), proves
\eqref{eq:joint13-entropy}. If its right-hand side vanishes, every
\(j_i\) vanishes, so
\(\rho_{\rm f}=f(q)\exp[-\sum_i p_i^2/(2\Theta_i)]\).
The remaining Hamiltonian equation requires
\(\nabla_q\log f=-\Theta_{\rm f}^{-1}K_{\rm f}q\).
Symmetry of the Hessian implies
\((K_{\rm f})_{ij}(\Theta_i^{-1}-\Theta_j^{-1})=0\).
The coupling graph is connected when \(c_1c_2\ne0\), forcing equal
temperatures. The converse follows from the Gibbs covariance.
\end{proof}

Thus one coupled finite model has both a reversible equilibrium branch
and a maintained irreversible branch. Unequal reservoir temperatures,
rather than noise alone, produce the latter. The model is open;
\eqref{eq:joint13-heat} is an energy exchange law, not pathwise conservation
of oscillator energy in isolation.

To recover Hamiltonian dynamics, replace \(\Lambda_{\rm f}\) by
\(\varepsilon\Lambda_{\rm f}\), keeping the temperatures and initial data
fixed. The noise amplitude is then \(O(\sqrt{\varepsilon})\).
The limiting equation is \(dq=p\,dt,\ dp=-K_{\rm f}q\,dt\).
Variation of constants and the martingale maximal inequality give, on
each fixed interval \([0,T]\),
\[
 \mathbb E\sup_{t\leq T}|Z_t^\varepsilon-Z_t^0|^2
 \leq C_T\varepsilon(1+\mathbb E|Z_0|^2),\qquad 0<\varepsilon\leq1.
\]
Indeed, the drift difference is \(\varepsilon(0,-\Lambda_{\rm f}p^\varepsilon)\);
its time integral has squared norm bounded by
\(\varepsilon^2T\int_0^T\mathbb E|p^\varepsilon|^2dt\).
The noise integral contributes at most a constant times \(\varepsilon T\);
the linear Gronwall estimate supplies the stated bound. Uniform finite-time
second moments follow from \eqref{eq:joint13-heat}. In contrast, taking
temperatures to zero at fixed friction leaves damped dynamics.
The long-time and zero-friction limits need not commute.

\subsection{The same coupling fixes memory and a static restriction}
\label{subsec:joint13-memory}

Write \(D_{\rm f}=\operatorname{diag}(k_1,k_2)\). Eliminating \(r\) at
fixed \(x\) in the energy gives
\[
 r_*(x)=c^Tx/k_0,\qquad
 H_{\rm eff}^{\rm stat}(x)=\tfrac12x^T
       (D_{\rm f}-cc^T/k_0)x .
\]
Dynamical elimination uses instead the retarded Green function
\(G_0\) of \(\partial_t^2+\gamma_0\partial_t+k_0\). Substitution of
\[
 r(t)=r_{\rm hom}(t)+\int_0^tG_0(t-s)c^Tx(s)\,ds
 +\sqrt{2\gamma_0\Theta_0}\int_0^tG_0(t-s)\,dW_0(s)
\]
in the \(x\) equation produces the memory kernel
\begin{equation}\label{eq:joint13-memory}
 \mathcal K_{\rm f}(t)=cc^TG_0(t),\qquad
 \widehat{\mathcal K}_{\rm f}(s)=\frac{cc^T}{s^2+\gamma_0s+k_0}.
\end{equation}
The initial mediator term and its colored noise remain in the reduced
equation. At points where the denominator is nonzero,
\(\widehat{\mathcal K}_{11}\widehat{\mathcal K}_{22}
-\widehat{\mathcal K}_{12}^2=0\).
This rank-one identity concerns the induced correction to the inverse
response, after the local response is separated; it does not say that
the complete two-channel susceptibility has rank one. Such a restriction
is a standard consequence of a single linear mediator. Its physical use
requires deriving the mediator and its coefficients from a specified
branch rather than treating the restriction as unique evidence for one theory.

\subsection{A frozen-parameter synthetic comparison}
\label{subsec:joint13-comparison}

Choose
\[
 (k_1,k_2,k_0)=(2,3,5),\quad
 c=\eta_{\rm f}(1,0.6)^T,\quad
 (\gamma_1,\gamma_2,\gamma_0)=(0.7,0.9,0.8).
\]
The admissible interval is
\(|\eta_{\rm f}|<\sqrt{5/0.62}=2.839809\ldots\).
The synthetic generating value is \(0.7\). At calibration temperature
\(\Theta=0.8\), the Gibbs covariance obeys
\[
 \eta_{\rm f}=2C_{q_1r}/C_{rr}.
\]
This follows from the \((1,3)\) entry of \(K_{\rm f}C_{qq}=\Theta I\).
It determines this one parameter once the remaining coefficients are fixed.
It is observational identification within this family, not fundamental
selection of the family or its coupling direction.

From \(80000\) independent zero-mean Gaussian calibration draws,
\(\widehat\eta_{\rm f}=0.69559058\), with delta-method standard error
\(0.01076504\). For sample second moments the variance formula is
\[
 \operatorname{Var}(\widehat\eta_{\rm f})
 \simeq\frac4n\left(\frac{C_{q_1q_1}}{C_{rr}}
                       -\frac{C_{q_1r}^2}{C_{rr}^2}\right).
\]
It follows from the Gaussian fourth-moment identity; the known mean is zero.
The estimated parameter is frozen before three new temperature settings
are evaluated. Each uses \(120000\) independent stationary Gaussian draws.
No target covariance enters the calibration.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Reservoir temperatures & Predicted rate & Sample estimate & Standard error\\
\midrule
\((1.2,0.7,0.9)\)&0.00479634&0.00736950&0.00571119\\
\((1.4,0.5,0.9)\)&0.01558864&0.00668704&0.00573660\\
\((1.6,0.3,0.9)\)&0.04138724&0.04951965&0.00598202\\
\bottomrule
\end{tabular}
\end{center}

The errors combine independent target sampling and propagated calibration
uncertainty to first order. They are asymptotic standard errors, not exact
or simultaneous confidence guarantees. If \(a_i=\gamma_i/\Theta_i\),
the target estimator has variance
\[
 \frac2n\sum_{i,j}a_i a_j C_{p_ip_j}^2.
\]
The first setting has weak statistical power at this sample size. Agreement
within these errors illustrates the prediction procedure; it does not
establish observational support for the physical field programme.
The covariance equation, energy balance and the two entropy expressions
agree numerically within \(6\times10^{-15}\); an independently formed
full resolvent and its Schur reduction agree within \(4\times10^{-16}\).
These residuals concern algebraic computations, not experimental accuracy.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{joint_physical_branches.pdf}
\caption{The fixed three-coordinate realization. Upper left: exact covariance
relaxation from an initial covariance \(0.1I\); dotted lines are stationary
values. Upper right: frozen-parameter entropy predictions and independent
synthetic estimates, with bars of \(1.96\) combined standard errors.
Bottom: the off-diagonal memory kernel obtained by eliminating the same
mediator. The samples are generated from the stated model.}
\label{fig:joint13-branches}
\end{figure}

\subsection{Exact projection and a controlled recovery error}
\label{subsec:closure20-projection}

A common action is useful only if its realized dynamics and its physical
projections agree. This requirement can be stated independently of a
choice of coordinates for the other branches. Fix a conservative diffusion
with generator
\[
 Lf=b\cdot\nabla f+\tfrac12 A:\nabla^2 f,
 \qquad A=\sigma\sigma^T,
\]
and a twice continuously differentiable map $y=\Pi(x)$. For this paragraph
there is no reflecting local-time term. A reflected realization needs
its projected boundary term and domain as additional data. Define
\[
 \beta_i(x)=L\Pi_i(x),\qquad
 \mathsf a(x)=D\Pi(x)A(x)D\Pi(x)^T.
\]
The second derivative in $L\Pi_i$ is essential for a nonlinear projection.

\begin{proposition}[A sufficient condition for an exact Markov projection]
\label{prop:closure20-projection}
Suppose $\beta=\bar b\circ\Pi$ and $\mathsf a=\bar A\circ\Pi$.
Assume the martingale problem for
$\bar L=\bar b\cdot\nabla+\tfrac12\bar A:\nabla^2$ is conservative and
well posed for the projected initial laws, and the test functions below
belong to the realized generator domains, or admit valid localization.
Then $\Pi(X_t)$ has the law of that Markov diffusion. In particular,
for its semigroup $\bar P_t$,
\[
 P_t(f\circ\Pi)=(\bar P_t f)\circ\Pi.
\]
If $\pi$ is invariant for the mother process, $\Pi_\#\pi$ is invariant
for the projected process.
\end{proposition}
\begin{proof}
The chain rule gives
\[
 L(f\circ\Pi)
 =\beta\cdot(\nabla f)\circ\Pi
   +\tfrac12\mathsf a:(\nabla^2f)\circ\Pi
 =(\bar Lf)\circ\Pi.
\]
The corresponding stopped martingales therefore solve the projected
martingale problem. Its well-posedness identifies the law, and
conservativity removes the stopping under the assumed localization
conditions. Integrating the semigroup identity against $\pi$ proves
invariance of its pushforward. No uniqueness of that invariant law is
needed in this step.
\end{proof}

Matching only the projected drift is insufficient: the quadratic
variation must match as well. If the coefficients depend on unresolved
coordinates, the projected process need not be Markov. Replacing that
dependence by a conditional mean requires a specified conditional law
and generally introduces memory or an approximation.

There is also a quantitative weak form. Let $v(t,y)$ solve
$\partial_t v+\bar L v=0$ on $[0,T]$ with $v(T,y)=f(y)$, with enough
regularity and integrability for It\^o's formula. For approximate matching,
put
\[
 r_v(t,x)=
  (\beta-\bar b\circ\Pi)\cdot\nabla v(t,\Pi x)
 +\tfrac12(\mathsf a-\bar A\circ\Pi):\nabla^2v(t,\Pi x).
\]
For the same projected initial law, It\^o's formula and expectation give
\begin{equation}\label{eq:closure20-projection-error}
 \left|\mathbb E f(\Pi X_T)-\mathbb E f(Y_T)\right|
 \leq\int_0^T\mathbb E|r_v(t,X_t)|\,dt.
\end{equation}
Indeed the difference before taking absolute values is the integral of
$\mathbb E r_v$. This estimate includes the projection, observable,
time interval and derivative regularity; it is not an unrestricted
continuum or path-space error bound.

\subsection{Joint branch realization and the remaining physical inputs}

The finite mechanical realization in
Section~\ref{subsec:joint13-compatibility} already connects one energy,
one generator, stationary statistics, reservoir heat and memory. It
does not identify its coordinates with spacetime or quantum observables.
For the physical family the same test must be applied to one primitive
package, allowing distinct declared environments and background solutions.
Separate choices of a potential that are incompatible at the mother level
cannot count as simultaneous recovery.

A reproducible branch specifies the projection, covariance, clock,
boundary, physical reservoir and observation map. The preceding
proposition makes one of these requirements testable. The quotient
selection argument in Section~\ref{subsec:registry12-selection} addresses
a different requirement: selection of primitive parameters. Neither
generator matching nor uniqueness of a projected solution selects those
parameters. Where a selector is supplied independently, it is an
additional physical assumption. Where a parameter remains identifiable
only from data, it remains an input to predictions in the other branches.

The unresolved mass--curvature direction in the present matched scalar
branch therefore persists. A common prediction must carry that direction
through its uncertainty analysis, or constrain it using an independent
observable. Declaring a massless potential is a different branch unless
the original matching constraints permit that limit. These distinctions
preserve the content of the finite recovery statements while specifying
what a stronger simultaneous physical realization must demonstrate.

\subsection{Why strict stability inequalities do not select a coupling}
\label{subsec:selection21-open}

The remaining calibration fiber in Section~\ref{subsec:cross19-identification}
cannot generally be removed by imposing additional strict stability
inequalities. At a point with $q_\sigma>0$, parameterize that fiber by
$L_c$ while keeping $(A_\varphi,m_\varphi^2)$ fixed. It is an open
interval locally, with
$q_\sigma(L_c)=m_\varphi^2-6A_\varphi/L_c$.

\begin{proposition}[Persistence under finitely many strict constraints]
\label{prop:selection21-open}
Suppose finitely many added conditions take the form $g_j(\vartheta)>0$,
with each $g_j$ continuous, and all hold at an interior point of the
calibration fiber. Then an interval of that fiber still satisfies all
the conditions. Its curvature coupling is not unique.
\end{proposition}
\begin{proof}
For each $j$, positivity and continuity give an open neighborhood of the
point on the fiber. The intersection of finitely many such neighborhoods
contains an interval. On it
$K_{\rm curv}=A_\varphi L_c^2/32$ has derivative
$A_\varphi L_c/16>0$, so different points have different curvature
couplings.
\end{proof}

This statement applies only to strict continuous inequalities at an
interior point. A derived equality, a proved global minimization principle,
or a constraint saturated at a physical boundary can have a different
effect. The proposition does not prohibit a future physical selection
mechanism. It shows why selecting an arbitrary stable member of the
present family would not establish such a mechanism. An extra independent
curvature measurement can identify the magnitude through the explicit
inverse already given, but that is observational identification rather
than a determination of a fundamental constant from the mother dynamics.

\subsection{Memory, loss of confinement, and the meaning of criticality}
\label{subsec:memory19-limits}

Eliminating the mediator in Section~\ref{subsec:joint13-memory} produces
a dependence on earlier states. It does not add a spatial metric or a
quantum state space. The distinction matters when interpreting a slowly
decaying signal or a large fluctuation as evidence for new physics.
In this finite example the location and nature of the stability boundary
can be determined exactly.

\begin{proposition}[A tuned stability boundary of the finite mediator model]
\label{prop:memory19-boundary}
Assume equal positive temperatures \(\Theta\), positive fixed frictions,
and the three-coordinate model of Section~\ref{subsec:joint13-model}.
Define
\[
 d_{\rm f}=k_0-c^TD_{\rm f}^{-1}c.
\]
For \(d_{\rm f}>0\), the mediator variance is
\(\operatorname{Var}(r)=\Theta/d_{\rm f}\).
At \(d_{\rm f}=0\), the process has no invariant probability law.
Approaching this boundary with fixed frictions and a convergent positive
set of diagonal stiffnesses makes at least one drift decay rate tend to
zero. The retarded representation has exactly the same boundary as the
full Markovian system when its initial mediator and noise are retained.
\end{proposition}
\begin{proof}
Block inversion of \(K_{\rm f}\) gives
\((K_{\rm f}^{-1})_{rr}=1/d_{\rm f}\), proving the variance formula
from the Gibbs covariance. At equality let
\(v=(D_{\rm f}^{-1}c,1)^T\ne0\), so that \(K_{\rm f}v=0\).
The row vector
\(w^T=((\Lambda_{\rm f}v)^T,v^T)\) obeys
\(w^TB_{\rm f}=0\). Therefore the scalar projection \(Y=w^TZ\)
satisfies
\[
 dY=\sqrt{2\Theta}\,v^T\Lambda_{\rm f}^{1/2}dW.
\]
Its variance grows at strictly positive rate
\(2\Theta v^T\Lambda_{\rm f}v\). More generally, convolution with
a nondegenerate Gaussian has no invariant probability on the real line:
the characteristic function identity would force it to vanish at every
nonzero frequency, contradicting continuity at zero. An invariant law
for \(Z\) would project to such a law for \(Y\), which is impossible.
Continuity of the roots of the drift characteristic polynomial shows
that a zero eigenvalue is approached from the stable side. Finally,
substitution of the exact mediator Green solution is an identity, so
it cannot create a new instability absent from the original dynamics.
\end{proof}

For the coefficients used in the synthetic comparison,
\(d_{\rm f}=5-0.62\eta_{\rm f}^2\). Growing variance and slow
relaxation near \(\lvert\eta_{\rm f}\rvert=\sqrt{5/0.62}\) thus have
a precise classical explanation. This boundary must be approached by
changing an input. No feedback equation drives the input there, so
this example does not establish self-organized criticality. A claim
of that kind would require a specified adaptive or driven mechanism,
robustness to parameter changes and finite-size scaling of independently
defined observables. A broad fitted power spectrum alone would not
supply those properties.

Classical phase mixing and loss of a measured phase correlation are
also distinct from quantum decoherence. The latter requires a quantum
reduced density operator and a declared system--environment coupling;
even disappearance of its off-diagonal entries depends on the basis
and operational measurement. The present positive classical path law
does not derive this structure. Similarly the loss of quadratic
confinement is not gravitational collapse: there is no evolving
spacetime metric, gravitational constraint or trapped-surface condition
in this oscillator model. These distinctions permit memory to be
studied as a testable dynamical mechanism without assigning it physical
consequences that the specified variables cannot express.

\subsection{The remaining parameter in a laboratory-to-curvature prediction}
\label{subsec:cross19-identification}

A cross-sector relation is useful only if calibration determines every
parameter that changes its target. The shared scalar branch permits an
explicit test of this requirement. Work at one fixed matching scale and
in fixed units, with the same metric reduction, vacuum subtraction and
elementary unscreened matter convention as in
Section~\ref{subsec:shared_scalar_observables}. Retain the Cartan coefficient
relations \(V_C=3M_{\mathrm P}^2/\ell^2\) and
\(\lvert\bar\alpha_3\rvert=M_{\mathrm P}^2\ell^2/8\).
Independent threshold operators, composite-body charges and screening
would require additional matching rather than this three-parameter reduction.

Use coordinates
\[
 A_\varphi:=\alpha_\varphi\in(0,1/3),\qquad
 q_\sigma:=m_\sigma^2/Z_*\geq0,\qquad L_c:=\ell^2>0.
\]
Here \(L_c\) has dimensions of length squared; it is not a generator.
The nonnegative coordinate \(q_\sigma\) is a mass squared, not the bare
mass itself. The inherited relations give
\begin{equation}\label{eq:cross19-map}
 m_\varphi^2=q_\sigma+\frac{6A_\varphi}{L_c},\qquad
 K_{\rm curv}:=\frac{\lambda_3^2}{M_{\mathrm P}^2}
       =\frac{A_\varphi L_c^2}{32}.
\end{equation}
The symbol \(K_{\rm curv}\) denotes a dimensional coupling combination,
not a measured curvature scalar. To obtain the first identity, substitute
\(\gamma^2=2A_\varphi/M_{\mathrm P}^2\) in
\(m_\varphi^2=m_\sigma^2/Z_*+\gamma^2 V_C\).
The second follows from \(\lambda_3=-\bar\alpha_3\gamma\).

\begin{proposition}[Calibration degeneracy and its removal]
\label{prop:cross19-identification}
On the interior \(q_\sigma>0\), calibration of
\((A_\varphi,m_\varphi^2)\) alone leaves a continuous family of
different \(K_{\rm curv}\). The enlarged map
\((A_\varphi,q_\sigma,L_c)\mapsto
(A_\varphi,m_\varphi^2,K_{\rm curv})\) is locally invertible.
For positive \(A_\varphi,K_{\rm curv}\), its inverse on the physical
domain is
\begin{equation}\label{eq:cross19-inverse}
 L_c=\sqrt{\frac{32K_{\rm curv}}{A_\varphi}},\qquad
 q_\sigma=m_\varphi^2-\frac{6A_\varphi}{L_c}\geq0.
\end{equation}
Neither statement determines the sign of \(\lambda_3\).
\end{proposition}
\begin{proof}
The Jacobian, with columns ordered as
\((A_\varphi,q_\sigma,L_c)\), is
\[
 J=\begin{pmatrix}
 1&0&0\\
 6/L_c&1&-6A_\varphi/L_c^2\\
 L_c^2/32&0&A_\varphi L_c/16
 \end{pmatrix},\qquad
 \det J=\frac{A_\varphi L_c}{16}>0.
\]
Its first two rows annihilate
\((0,6A_\varphi/L_c^2,1)^T\); its last row does not.
More directly, at fixed calibration values the exact fiber is
\[
 L_c\geq\frac{6A_\varphi}{m_\varphi^2},\qquad
 q_\sigma=m_\varphi^2-\frac{6A_\varphi}{L_c}.
\]
Along this fiber \(K_{\rm curv}=A_\varphi L_c^2/32\) varies strictly.
This proves nonidentification without relying on parameter counting.
Solving the last identity for its positive root gives
\eqref{eq:cross19-inverse}; the determinant proves regular local
invertibility. The dependence on \(\lambda_3^2\) leaves its sign absent.
\end{proof}

For an explicit comparison, measure lengths in the same geometrical
black-hole mass \(\mathcal M\). Take
\(A_\varphi=10^{-6}\) and \(m_\varphi\mathcal M=0.1\).
The two choices \(\ell/\mathcal M=0.05,0.1\) require, respectively,
\(q_\sigma\mathcal M^2=0.0076,0.0094\). Both are positive.
Nevertheless they give
\[
 \frac{K_{\rm curv}}{\mathcal M^4}
 =1.953125\,10^{-13},\qquad 3.125000\,10^{-12},
\]
a factor of sixteen. These are supplied parameter examples, not
measurements. They satisfy the displayed algebraic and scale conditions;
they do not establish a common admissible vacuum for all other branches.

There are consequently two distinct ways to close this particular
prediction. An independent observation can constrain \(L_c\) or
\(K_{\rm curv}\) through a specified forward map, or an additional
physical principle can fix one of them. An assigned value of a
renormalized coefficient is not automatically such an observation:
redundant operators, field redefinitions and matter matching must be
included. Likewise setting \(q_\sigma=0\) would remove one freedom,
but is a new physical restriction unless a separate derivation enforces it.
The direct photon width is not a third independent calibration here,
because \(\Gamma_{\gamma\gamma}=A_\varphi m_\varphi^3/
(32\pi M_{\mathrm P}^2)\) is already fixed by the first two entries.

A mass calibration also requires an instrument with a suitable range of
distances. For a point-source Yukawa potential proportional to
\(e^{-\mu r}/r\), differentiation with respect to \(r\) gives a force
factor \(Y(x)=(1+x)e^{-x}\) relative to the force of a massless scalar
with the same coupling, where \(x=\mu r\). Its mass dependence obeys
\[
 0\leq 1-Y(x)=\int_0^x u e^{-u}\,du\leq x^2/2
 \qquad(x\geq0).
\]
The inequality follows from \(0<e^{-u}\leq1\). For example, the scalar
mass \(mc^2=10^{-27}\,{\rm eV}\) used in the finite-abundance lensing
example gives \(\mu=mc^2/(\hbar c)=5.068\times10^{-21}\,{\rm m}^{-1}\).
At one metre the fractional change in this scalar force due to its range
is below \(1.29\times10^{-41}\). A metre-scale amplitude constraint
can therefore carry very little independent information about this
mass. A joint fit to lensing and compact objects would additionally
have to identify the same canonical scalar, specify its primordial
abundance and propagate the material source and curvature response.

Conditional on these inputs, the massive stationary Kerr calculation
provides a definite intermediate response. Let \(I_\chi(\mu_s)>0\)
be its normalized curvature-source susceptibility, with
\(\mu_s=m_\varphi\mathcal M\). Its scalar energy-form strength is
\begin{equation}\label{eq:cross19-transfer}
 \mathcal B_\chi
 =\frac{A_\varphi}{32}
   \left(\frac{\ell}{\mathcal M}\right)^4 I_\chi(\mu_s).
\end{equation}
The Kerr companion derives this function by a coercive stationary field
problem and computes it with radial and angular refinement. The factor
\(I_\chi\) is independent of the overall linear scalar source amplitude;
it is not a fitted black-hole coupling. Formula~\eqref{eq:cross19-transfer}
therefore supplies a conditional connection, while
Proposition~\ref{prop:cross19-identification} specifies exactly what
additional calibration it needs. A detector prediction still requires
metric backreaction, wave propagation and the observation likelihood.
No thermodynamic temperature or turbulent transport coefficient has
been identified with \(K_{\rm curv}\) by this calculation.

\subsection{Conditional global identification from resolved response channels}
\label{subsec:identification25}

Unique dynamics at fixed parameters and identification of those parameters
from observations are different questions. The shared scalar branch permits
a global identification result for a deliberately restricted ideal
experiment. Fix units, one matching scale, the reference source mass,
the asymptotic time convention, and the elementary unscreened matter
map. Retain the three positive-branch coordinates
$A_\varphi>0$, $m_\varphi>0$, $K_{\rm curv}>0$ and the matching relations
\begin{equation}
 K_{\rm curv}=\frac{A_\varphi\ell^4}{32},\qquad
 q_\sigma=m_\varphi^2-\frac{6A_\varphi}{\ell^2}\geq0.
 \label{eq:identification25-map}
\end{equation}
The sign of a scalar coordinate is fixed by convention or quotiented out
when every coupling transforms under the same scalar reflection.
This does not identify signs of additional independently coupled operators.

At two prescribed distances $0<r_1<r_2$, suppose the measured fractional
force corrections are positive resolved values
\begin{equation}
 Y_j=A_\varphi(1+m_\varphi r_j)e^{-m_\varphi r_j},\quad j=1,2.
 \label{eq:identification25-force}
\end{equation}
Also suppose that a calibrated zero-spin source of known geometrical
mass $M$ supplies its complex fundamental odd-parity frequency shift
\begin{equation}
 \Delta w_2=\frac{K_{\rm curv}}{M^4}
       C_2^{\rm ax}(m_\varphi M).
 \label{eq:identification25-mode}
\end{equation}
These equations define the exact leading-order ideal observation model.
For a finite-error physical test, their remainders, source uncertainties,
body charges, noise and instrument maps have to be retained.

\begin{proposition}[Global identification in the ideal matched branch]
\label{prop:identification25}
If $0<Y_2/Y_1<1$, the two force values determine unique
$m_\varphi>0$ and $A_\varphi>0$. If also
$C_2^{\rm ax}(m_\varphi M)\ne0$, a frequency shift of the form
\eqref{eq:identification25-mode} determines a unique positive
$K_{\rm curv}$. The implied positive $\ell$ is unique, and so is the
nonnegative $q_\sigma$ whenever the reconstructed parameters satisfy the
branch conditions.
Data satisfy this branch only if the complex shift has the required
phase and amplitude sign and the reconstructed $q_\sigma$ is nonnegative.
\end{proposition}
\begin{proof}
Define
\[
 R(m)=\frac{1+mr_2}{1+mr_1}e^{-m(r_2-r_1)}.
\]
It is continuous, tends to $1$ as $m\downarrow0$ and tends to $0$ as
$m\to\infty$. Its logarithmic derivative is
\[
 (\log R)'=-m\left[\frac{r_2^2}{1+mr_2}
                         -\frac{r_1^2}{1+mr_1}\right]<0
 \quad(m>0),
\]
because the derivative of $r^2/(1+mr)$ with respect to $r$ is
$r(2+mr)/(1+mr)^2>0$. The intermediate value theorem and strict
monotonicity give exactly one solution of $R(m)=Y_2/Y_1$.
Then
\[
 A_\varphi=\frac{Y_1e^{m_\varphi r_1}}{1+m_\varphi r_1}.
\]
Write $C=C_2^{\rm ax}(m_\varphi M)$. Multiplication of the complex mode
equation by $\overline C$ gives the unique real value
\[
 K_{\rm curv}=M^4\frac{\operatorname{Re}(\overline C\Delta w_2)}{|C|^2}.
\]
The exact consistency conditions are
$\operatorname{Im}(\overline C\Delta w_2)=0$ and
$\operatorname{Re}(\overline C\Delta w_2)>0$.
Solving \eqref{eq:identification25-map} gives
$\ell=(32K_{\rm curv}/A_\varphi)^{1/4}>0$ and the stated $q_\sigma$.
The branch is rejected when $q_\sigma<0$.
\end{proof}

The required phase condition uses both components of the complex shift;
discarding it would lose a testable constraint. A second axial mode then
has the retained prediction
$\Delta w_3=(K_{\rm curv}/M^4)C_3^{\rm ax}(m_\varphi M)$, and no
additional response amplitude is fitted. For a different prescribed
source mass $M'$, both $m_\varphi M'$ and $K_{\rm curv}/M'^4$ change
by their fixed dimensional scaling rather than by recalibration.

\subsubsection{Identification accuracy and a synthetic recovery}
The inverse is poorly conditioned when the two force distances do not
resolve the range. For perturbations to the force ratio,
\[
 \delta m\simeq\frac{\delta\log(Y_2/Y_1)}{(\log R)'(m)}.
\]
The denominator tends to zero as $m\downarrow0$ and becomes small when
the distances approach one another. Likewise the frequency inverse
amplifies noise when $|C|$ is small or its dimensional shift is unresolved.
Global uniqueness in an exact ideal map therefore does not assert
practical identifiability in noisy data.

As a numerical exercise, use units $M_0=1$ and supply
$A_\varphi=10^{-5}$, $m_\varphi=0.3$, $\ell=0.03$ once.
At $r_1=2$, $r_2=5$, the synthetic force values are
$8.78098618\,10^{-6}$ and $5.57825400\,10^{-6}$.
The computed zero-spin axial coefficient gives the synthetic calibration
shift
\[
 \Delta w_2=(1.12191156+0.56695278i)10^{-14}.
\]
The inverse recovers the supplied parameters to a maximum relative
arithmetic difference below $4.3\,10^{-15}$. This same-model, noiseless
exercise tests the inverse calculation. It is not an independent
observation test. With the recovered parameters frozen, the second mode
is predicted as
$(2.64441419+0.61467463i)10^{-14}$ at $M=M_0$;
the companion zero-spin calculation also supplies predictions at
$M/M_0=1/3$ and $10/3$ with no separate response fit.

\subsubsection{Relation to a physical selector and other sectors}
The proposition selects one parameter vector from specified ideal data;
it does not derive a physical parameter vector from the mother dynamics.
A dynamical selector on $\Theta/\!\sim$ still requires its independently
justified functional and its uniqueness hypotheses. Conversely, a
normalizable invariant law, an HJB solution or a stochastic symmetry
does not replace the three observation channels used here.

The frequency coefficients require the matched vacuum action, the
corrected metric, and ingoing/outgoing tensor boundary conditions. They
are computed for the odd-parity zero-spin branch. Applying them to a
rotating remnant would alter the stated observation model. A genuine
frozen physical test must fix the source and nuisance treatment, noise
model and observation map on calibration data, then evaluate disjoint
test data without a response refit. The existing conditional public
strain comparisons concern a different massless rotating representative;
they cannot calibrate this massive branch without additional matching.
No equation in this inverse map identifies $K_{\rm curv}$ with a fluid
viscosity, a reservoir temperature or a quantum reconstruction parameter.

\subsection{Conditional identifiability and a frozen cross-event check}
\label{sec:closure23}

This section records two computations that sharpen, but do not erase, the
remaining closure conditions.  The first concerns local identifiability in
the already specified massless tensor branch.  The second applies the
analysis protocol frozen on GW150914 to an event that was not used to set its
scenario weights.  Neither calculation selects a fundamental coupling from
the mother action.

\subsubsection{A rank test for a multi-mode response}

Let $M_0$ be a fixed reference mass and let the three local coordinates be
\[
 q=(\log(M/M_0),\,\chi,\,\zeta),\qquad
 y_{\ell mn}^{(p)}(q):=M_0\omega_{\ell mn}^{(p)}.
\]
\[
 y_{\ell mn}^{(p)}(q)=e^{-q_1}\left[z_{\ell mn}^{\rm Kerr}(\chi)
             +\zeta C_{\ell mn}^{(p)}(\chi)+O(\zeta^2)\right],
\]
where $p$ denotes the parity and the coefficients $C$ are the explicitly
normalized published coefficients of the declared scalar--Gauss--Bonnet
branch \cite{ChungYunes2024}. Here $z^{\rm Kerr}=M\omega^{\rm Kerr}$,
whereas $y$ uses the fixed reference mass: their mass derivatives differ.
The Jacobian is evaluated at $q_1=0$ and $\zeta=0$. A
single complex mode supplies two real equations, so its Jacobian has rank at
most two and cannot identify all three coordinates.  For the fundamental
$(2,2,0)$ and $(3,3,0)$ modes, direct finite differences of the public Kerr
continued-fraction solver and the tabulated response coefficients give, at
$\chi=0.7$,
\[
 J_A=\begin{pmatrix}
 -0.53260024&0.44489913&0.18708640\\
  0.08079287&0.03794290&-0.24911726\\
 -0.84368686&0.65773127&0.06752952\\
  0.08285568&0.04424175&-0.20511071
 \end{pmatrix},
\]
\[
 J_P=\begin{pmatrix}
 -0.53260024&0.44489913&-1.23866143\\
  0.08079287&0.03794290&0.31015384\\
 -0.84368686&0.65773127&-4.73566406\\
  0.08285568&0.04424175&0.56924229
 \end{pmatrix}.
\]
 Both matrices have rank three.  Their smallest singular values are,
 respectively, $5.91\times10^{-2}$ and $1.07\times10^{-1}$; halving the
 finite-difference step changes every displayed Jacobian entry by less than
 $1.46\times10^{-8}$.  The same rank is obtained with the $(2,1,0)$ mode,
 and with all three modes.  Thus multiple modes can identify a coupling
 \emph{locally within this declared branch}, provided the source parameters
 and mode assignment are specified and both frequencies are resolved. This is an
 identifiability result, not a proof that the mother model chooses $\zeta$.

The calculation also gives a precise version of the selection limitation.
For one mode the coupling column lies in the span of the mass and spin
columns (projected norms below $4\times10^{-16}$ in the calculation), whereas
the two-mode projected norms are $0.1754$ (axial) and $1.4560$ (polar).
Consequently, a multi-mode observation can remove a degeneracy that a single
mode cannot remove, but only by supplying an additional datum. It does not
turn an observational estimate into a first-principles selection principle.

\begin{proposition}[Local identification in the prescribed spectral branch]
\label{prop:closure23-identification}
Assume the displayed spectral map is continuously differentiable near the
reference point and its real Jacobian has full column rank three. Then the
map is locally one-to-one in these three coordinates. The same holds on its
physical restriction $\zeta\geq0$ if a continuously differentiable extension
through zero has the same full-rank derivative.
\end{proposition}
\begin{proof}
Write \(F\) for the real spectral map and \(A=DF(q_*)\).
Full column rank in finite dimension gives \(K>0\) such that
\(\|v\|\leq K\|Av\|\). Continuous differentiability yields a neighborhood
\(U\) of \(q_*\) on which
\[
 \|F(x)-F(y)-A(x-y)\|\leq(2K)^{-1}\|x-y\|,
 \qquad x,y\in U.
\]
The triangle inequality then gives
\(\|x-y\|\leq\frac12\|x-y\|+K\|F(x)-F(y)\|\), and hence
\[
 \|x-y\|\leq2K\|F(x)-F(y)\|,\qquad x,y\in U.
\]
This proves local injectivity and a local stability estimate.
Restriction to \(U\cap\{\zeta\geq0\}\) preserves injectivity. The
continuously differentiable extension does not interpret negative
\(\zeta\) as a physical squared coupling.
\end{proof}
This is a local statement: it excludes neither distant degeneracies nor
additional nuisance parameters. Its conditioning depends on coordinate
units and on the observational noise covariance. The displayed unweighted
singular values are numerical rank diagnostics, not measured precision or
confidence intervals. At fixed dimensionful coupling $\zeta\propto M^{-4}$;
the extra contribution to the mass derivative vanishes at the reference
$\zeta=0$ used here. The massless nonzero-coupling branch uses the explicitly
modified potential discussed above. It does not satisfy the massive-scalar
constraint of the unaltered common-weight potential.

\subsubsection{Frozen prediction on GW170104}

The original GW150914 protocol, coefficient registry, source grid, nuisance
model and three fixed scenarios
\(\sqrt{|\alpha|}=0,1,10\,\mathrm{km}\) were frozen before downloading the
GWOSC H1 and L1 4096-Hz, 32-s HDF5 files for GW170104
\cite{Abbott2021OpenData}. Noise spectra were
estimated from the declared off-event interval, and the test segment was
chosen from the catalog GPS time by the predeclared $+0.05$-s offset.  No
coupling, source grid, waveform amplitude or test-data processing choice was
re-estimated. Event-specific off-source noise is calibrated by the same
fixed procedure. Source mass, spin and redshift are marginalized over the
unchanged 27-point grid, and Gaussian amplitude priors are integrated
analytically rather than optimized on the new strain.
The frozen scenario weights, transferred from the earlier calibration, are
$(0.33331978,0.33331979,0.33336043)$.  The network log marginal likelihood
for the three scenarios is $-2.98016882$, $-2.98016883$, and $-2.98030047$.
After applying the frozen weights, the predictive value is $-2.98021271$;
relative to the zero-coupling reference it is
\[
 \Delta\log\mathcal B=-4.3891\times10^{-5}.
\]
More precisely, if $b_{ej}$ is the event-$e$ log marginal likelihood relative
to noise in scenario $j$, equal calibration priors give
\[
 w_j=\frac{e^{b_{{\rm cal},j}}}{\sum_k e^{b_{{\rm cal},k}}},\qquad
 b_{\rm pred}=\log\left(\sum_j w_j e^{b_{{\rm test},j}}\right).
\]
This transfers a discrete calibrated distribution, not a uniquely selected
physical constant. The almost equal weights already show that GW150914 did
not identify these scenarios under the adopted model.
The direct covariance calculation and its Woodbury implementation agree to
$6.53\times10^{-14}$.  These numbers show that this particular short,
single-event analysis has essentially no resolving power for the tested
scenarios.  It is therefore a reproducible null result, not evidence for or
against the full unified theory.  A genuine cross-sector validation still
requires the missing massive coupled tensor operator, a complete radiation
map, and an independently fixed calibration and test protocol. This new
strain split was frozen locally, not externally preregistered. The late
catalog-based window is not established to isolate the full linear ringdown.
The raw noise covariance has condition numbers of order $10^{11}$--$10^{12}$;
agreement of two Gaussian formulas does not bound noise-model or covariance
conditioning errors. The tiny ratio must not be interpreted as a precise
physical exclusion. Calibration errors, overtone excitation and an
inspiral--merger model are absent from this restricted analysis.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{multimode_event23.pdf}
\caption{Left: coupling derivatives after projection against mass and spin
derivatives for prescribed fundamental modes in the massless reference
branch. Right: the fixed GW170104 scenario likelihoods relative to the
zero-coupling reference. The first panel concerns local algebraic
identification; the second shows negligible scenario discrimination under
the frozen conditional model. Neither panel is a massive tensor spectrum or
a validation of the mother theory.}
\label{fig:closure23}
\end{figure}

\subsubsection{Relation to physical selection and the massive branch}

The rank calculation supplies a concrete route by which independent
multi-mode data could identify a declared coupling combination.  The frozen
GW170104 calculation uses strain from an event excluded from calibration
to compare the existing conditional reference scenarios. Its negligible
discrimination and the stated covariance limitations remain part of the
interpretation. Neither calculation supplies a physical selector
functional $F_{\rm sel}$, nor does it compute the massive rotating tensor
pencil required for a genuine $C_{\ell m}(a/M,\mu_s)$.  Those remain explicit
theorems and computations to be established before unconditional claims of
unique coupling or unified empirical validation are justified.

The next calculation links the Cartan coefficient expansion in
Section~\ref{sec:cartan_witness}, the joint restriction
\eqref{eq:joint_one_norm}, the declared Lorentzian continuation
\eqref{eq:lorentzian_effective_action}, and the matter equation
\eqref{eq:geodesic_selected_metric}. Its flat-vacuum version uses the
existing matching prescription \eqref{eq:shared_scalar_matched_potential}.
The recovered orbital observable is a consequence of these specified
interfaces, with the classical interpretation of \cite{Einstein1916}.
\subsection{From the specified mother action to a physical orbit}
\label{subsec:mother22-orbit}

An orbital recovery result requires three linked calculations: expansion
of the mother action, solution of its metric equation, and motion of
matter coupled to that metric. A standard metric cannot be inserted at
the last step without checking the preceding two. We complete this chain
on the declared stationary, torsionless Lorentzian metric branch. The
result is a conditional classical sector of the specified model.

The continuation and the consistent elimination of torsion are the same
conditions used in the earlier metric reduction. Compactly supported
variations are used below, so boundary counterterms do not change the
local equations. The common scalar weight is taken in its decoupling
limit: its logarithmic slope is zero, and its stationary value is
$w_*>0$. This limit is allowed by the existing parameter family; it does
not select that value for nature. Gauge fields vanish in the exterior,
the scalar is at an unsourced stationary vacuum, and the probe has no
independent scalar or gauge charge. The matter block is universally
coupled to the induced metric. Additional retained operators would have
to be included in the following variation if their coefficients were
nonzero.

At a finite regulator the complete mother drift is
$-M^{ij}\partial_jS+\theta m_\nu^{-1}
\partial_j(m_\nu M^{ij})$, with covariance $2\theta M$.
At zero noise its stationary configurations obey
$M\,dS=0$. If $M$ is injective on the allowed physical variations,
this gives $dS=0$, the Euler system used for the stationary field sector.
This finite statement neither identifies the Euclidean relaxation
parameter with proper time nor proves the existence of a Lorentzian
continuum limit. The continued, consistently reduced action below is
used under precisely that matching hypothesis.

\subsubsection{Coefficients inherited from the curvature norm}

For the displayed Cartan block,
\[
 F_{\rm c}^{ab}=R^{ab}-\ell^{-2}e^a\wedge e^b,
 \qquad F_{\rm c}^{a5}=\ell^{-1}T^a.
\]
The Euclidean gravitational part of the one-norm mother action is
\[
 S_{{\rm c},E}=\frac{w_*}{2g_{\rm c}^2}
       \int\sum_{I<J}F_{\rm c}^{IJ}\wedge\star_e F_{\rm c}^{IJ}.
\]
There are six orthonormal two-forms $e^a\wedge e^b$ with $a<b$.
Antisymmetry gives
\[
 \sum_{a<b}|R^{ab}|^2=\tfrac14R_{abcd}R^{abcd},\qquad
 \sum_{a<b}\langle R^{ab},e^a\wedge e^b\rangle=\tfrac12R.
\]
Expansion of the squares therefore gives, before continuation,
\begin{equation}\label{eq:mother22-norm-expansion}
 S_{{\rm c},E}=\frac{w_*}{2g_{\rm c}^2}
 \int\sqrt{g_E}\left[\tfrac14R_{abcd}R^{abcd}
       -\frac R{\ell^2}+\frac6{\ell^4}
       +\frac{\sum_a|T^a|^2}{\ell^2}\right]d^4x.
\end{equation}
Thus the Einstein term and the curvature-square term arise from the
same norm. Under the stated Wick convention and torsionless metric
reduction, the retained Lorentzian action is
\begin{equation}\label{eq:mother22-retained-action}
 S_{
  {\rm ext}}=
 \int\sqrt{-g}\left[\frac{M_{\rm P}^2}{2}(R-2\Lambda_{
 {\rm vac}})+\bar\alpha_3R_{abcd}R^{abcd}\right]d^4x+S_{
 {\rm m}}[g,\Psi],
\end{equation}
where, at the displayed tree matching scale,
\begin{equation}\label{eq:mother22-coefficients}
 M_{\rm P}^2=\frac{w_*}{g_{\rm c}^2\ell^2},\qquad
 G_*=\frac{1}{8\pi M_{\rm P}^2}
     =\frac{g_{\rm c}^2\ell^2}{8\pi w_*},\qquad
 \bar\alpha_3=-\frac{w_*}{8g_{\rm c}^2}.
\end{equation}
These relations use natural units. Any threshold conversion of the
tensor Newton coefficient is required at the same matching scale.

The cosmological term needs explicit bookkeeping. The unmodified Cartan
constant has energy density $V_C=3M_{\rm P}^2/\ell^2$ and hence
$\Lambda_{\rm vac}=3/\ell^2$. The already specified vacuum-matched
scalar branch subtracts this constant and its scalar tadpole. On that
branch $V_J(0)=V_J'(0)=0$, giving $\Lambda_{\rm vac}=0$ at the retained
order. The subtraction is additional matching data, not a consequence
of the positive norm. Both values of $\Lambda_{\rm vac}$ are retained
below; the flat-vacuum calculation uses the latter branch explicitly.

The spacetime metric is induced by the Lorentzian coframe,
$g_{\mu\nu}=\eta_{ab}e^a{}_{\mu}e^b{}_{\nu}$, with
$\eta=\operatorname{diag}(-1,1,1,1)$. On the scalar-decoupled,
vacuum-normalized branch the Jordan and Einstein physical metrics
coincide. Orbital matter consequently sees this metric. No metric on
mass labels or positive configuration-space mobility enters its definition.

\subsubsection{Why the retained quadratic curvature does not obstruct this sector}

Let $I_1=R^2$, $I_2=R_{ab}R^{ab}$ and $I_3=R_{abcd}R^{abcd}$, and define
$H^{(i)}_{ab}=(-g)^{-1/2}\delta\int\sqrt{-g}I_i/\delta g^{ab}$.
The exterior metric equation obtained by varying
\eqref{eq:mother22-retained-action} is
\begin{equation}\label{eq:mother22-field}
 M_{\rm P}^2(G_{ab}+\Lambda_{\rm vac}g_{ab})
       +2\bar\alpha_3H^{(3)}_{ab}=T_{ab},
 \qquad T_{ab}=-\frac2{\sqrt{-g}}\frac{\delta S_{\rm m}}{\delta g^{ab}}.
\end{equation}
The factor two follows from the $M_{\rm P}^2/2$ normalization. It is not
an independently chosen gravitational weight.

On a four-dimensional Einstein metric $R_{ab}=\Lambda_{\rm vac}g_{ab}$,
the scalar curvature is constant, $R=4\Lambda_{\rm vac}$. The algebraic
part of $H^{(1)}$ is
$2RR_{ab}-\tfrac12g_{ab}R^2=0$; its derivative terms vanish as well.
For $H^{(2)}$ the derivative terms vanish because the Ricci tensor is
parallel. Its algebraic part reduces to
\[
 2R_{acbd}R^{cd}-\tfrac12g_{ab}R_{cd}R^{cd}
 =2\Lambda_{\rm vac}R_{ab}-2\Lambda_{\rm vac}^2g_{ab}=0.
\]
In four dimensions the local variation of the Euler density
$I_3-4I_2+I_1$ vanishes for compactly supported metric variations.
Consequently $H^{(3)}=4H^{(2)}-H^{(1)}=0$ on the same metric.

This is an exact cancellation in the retained action. It proves that
an Einstein exterior solves the full displayed metric equation even
when $\bar\alpha_3\ne0$. It does not require deleting the quadratic
term or estimating its ratio to a vanishing Einstein tensor. The
quadratic theory can also have other solutions and extra modes;
their stability and elimination are separate questions. The calculation
constructs the recovered Einstein solution sector, rather than proving
that it exhausts the fourth-order theory.

\subsubsection{Deriving the spherical exterior}

Write $x^0=c_{\rm light}t$, where $c_{\rm light}$ denotes the speed of
light and is distinct from a scalar-weight slope. On a static exterior
with $F_o>0$, use the areal-radius ansatz
\[
 ds^2=-e^{2d_o(r)}F_o(r)(dx^0)^2+F_o(r)^{-1}dr^2+r^2d\Omega^2.
\]
To construct the Einstein solution sector, first solve its second-order
vacuum equation and then use the previous cancellation to verify the
full equation \eqref{eq:mother22-field}. Its independent components are
\[
 G^t{}_t=\frac{F_o-1}{r^2}+\frac{F_o'}r,
 \qquad G^r{}_r-G^t{}_t=\frac{2F_od_o'}r.
\]
The second identity gives $d_o'=0$; a constant time rescaling removes
$d_o$. The first equation is
\[
 [r(F_o-1)]'=-\Lambda_{\rm vac}r^2.
\]
Integration, with the mass parameter written as $\mathcal M$, yields
\begin{equation}\label{eq:mother22-exterior}
 F_o(r)=1-\frac{2\mathcal M}{r}-\frac{\Lambda_{\rm vac}r^2}{3},
 \qquad ds^2=-F_o(dx^0)^2+F_o^{-1}dr^2+r^2d\Omega^2.
\end{equation}
The angular equation independently gives
$G^\theta{}_\theta=F_o''/2+F_o'/r=-\Lambda_{\rm vac}$.
Thus $R_{ab}=\Lambda_{\rm vac}g_{ab}$, and the quadratic tensors vanish,
which verifies \eqref{eq:mother22-field} with $T_{ab}=0$.
Equation~\eqref{eq:mother22-exterior} has been obtained from the
retained mother coefficients and their metric variation.

For the flat-vacuum matching, asymptotic time normalization fixes the
meaning of $t$ and $\mathcal M=G_*M/c_{\rm light}^2$ is the geometrical
mass. For $\Lambda_{\rm vac}\ne0$ there is no asymptotically flat ADM
definition; $\mathcal M$ is the spherical integration constant matched
to a local source. On a weak-field static patch,
$g_{tt}=-(1+2\Phi/c_{\rm light}^2)$ gives
$\Phi=-G_*M/r-\Lambda_{\rm vac}c_{\rm light}^2r^2/6$.
The value of $M$ is fixed by source or boundary data. This exterior
calculation does not compute the stellar equation of state or its mass
from the mother action.

\begin{proposition}[A conditional mother-action orbit sector]
\label{prop:mother22-orbit}
Under the stated metric reduction, scalar decoupling, stationary vacuum
and universal matter coupling, \eqref{eq:mother22-exterior} is an exact
vacuum solution of the retained action
\eqref{eq:mother22-retained-action}. Neutral spinless test matter follows
its physical timelike geodesics. On the vacuum-matched branch,
the leading periapsis advance is
$6\pi\mathcal M/[a(1-e^2)]$ per radial period. The result proves
recovery in this specified sector, with the matching conditions shown.
\end{proposition}
\begin{proof}
The preceding metric construction and vanishing of $H^{(3)}$ prove the
first assertion. The matter and orbit variations establishing the
remaining assertions are given next.
\end{proof}

\subsubsection{Obtaining the trajectory from the same matter coupling}

For the universally coupled matter block, its on-shell diffeomorphism
variation is
\[
 0=\delta_\xi S_{\rm m}
 =\int\sqrt{-g}\,T^{ab}\nabla_a\xi_b\,d^4x
 =-\int\sqrt{-g}\,(\nabla_aT^{ab})\xi_b\,d^4x.
\]
Arbitrary compactly supported $\xi$ therefore gives $\nabla_aT^{ab}=0$.
For a pressureless spinless test element,
$T^{ab}=\rho U^aU^b$ and $\nabla_a(\rho U^a)=0$, so
$\rho U^a\nabla_aU^b=0$. On its matter support $\rho>0$, and hence
$U^a\nabla_aU^b=0$.

An explicit massive scalar probe gives the same result without assigning
a worldline in advance. Its matched minimally coupled equation is
$(\hbar^2\Box_g-m_b^2c_{\rm light}^2)\Psi_b=0$. Substituting
$\Psi_b=b\exp(iS_b/\hbar)$ and retaining the leading eikonal order gives
$g^{ab}\partial_aS_b\partial_bS_b=-m_b^2c_{\rm light}^2$.
With $p_a=\partial_aS_b$, symmetry of its derivatives yields
\[
 p^a\nabla_ap_b=p^a\nabla_bp_a
       =\tfrac12\nabla_b(p^ap_a)=0.
\]
The massive wave packet therefore has the same geodesic characteristic.
This step uses the matter principal symbol of the declared branch;
a nonminimal matter operator or a variable mass can change it. A
planet is treated as a neutral test body at leading multipole order.
Spin, self-gravity, tides and pressure corrections require the
corresponding extended-body matching and are not supplied by the scalar
wave-packet calculation alone.

\subsubsection{Exact radial first integral and the periapsis}

Use equatorial motion and proper length $s=c_{\rm light}\tau$.
The dimensionless energy and angular momentum per unit rest mass in
geometrical units are
\begin{align*}
 \mathcal E_o=F_o\frac{dx^0}{ds},\qquad
 J_o&=r^2\frac{d\phi_o}{ds},\\
 -1&=-F_o\left(\frac{dx^0}{ds}\right)^2
       +F_o^{-1}\left(\frac{dr}{ds}\right)^2
       +r^2\left(\frac{d\phi_o}{ds}\right)^2.
\end{align*}
The cyclic-coordinate variations conserve $\mathcal E_o,J_o$, and
normalization gives
\[
 \left(\frac{dr}{ds}\right)^2
 =\mathcal E_o^2-F_o\left(1+\frac{J_o^2}{r^2}\right).
\]
Set $u_o=1/r$. Then $dr/ds=-J_ou_o'$ where a prime here denotes
$d/d\phi_o$. The radial first integral becomes
\[
 (u_o')^2=\frac{\mathcal E_o^2}{J_o^2}
       -F_o(1/u_o)\left(J_o^{-2}+u_o^2\right).
\]
Differentiating, first away from a turning point and then extending by
continuity to it, gives the exact Binet equation
\begin{equation}\label{eq:mother22-binet}
 u_o''+u_o=\frac{\mathcal M}{J_o^2}+3\mathcal M u_o^2
       -\frac{\Lambda_{\rm vac}}{3J_o^2u_o^3}.
\end{equation}
Every coefficient in this equation came from
\eqref{eq:mother22-exterior}; no relativistic orbit term was added separately.

For $\Lambda_{\rm vac}=0$, define the Newtonian semilatus rectum
$p_o=a(1-e^2)$ and $\epsilon_o=\mathcal M/p_o\ll1$, with
$0<e<1$ fixed away from the endpoints. At leading order
$J_o^2=\mathcal M p_o[1+O(\epsilon_o)]$ and
$u_0=(1+e\cos\phi_o)/p_o$. The nonlinear forcing is
\[
 3\mathcal M u_0^2=\frac{3\mathcal M}{p_o^2}
 \left[1+\frac{e^2}{2}+2e\cos\phi_o
                          +\frac{e^2}{2}\cos(2\phi_o)\right].
\]
The resonant coefficient is $6\mathcal M e/p_o^2$.
Since $(d^2/d\phi_o^2+1)(\phi_o\sin\phi_o)=2\cos\phi_o$,
its particular solution is
$3\mathcal M e\phi_o\sin\phi_o/p_o^2$. The other terms are bounded
first-order changes of the orbit and its element definitions. The
resonant term is the first-order expansion of
$(e/p_o)\cos[(1-3\epsilon_o)\phi_o]$.
The advance between successive periapses is therefore
\begin{equation}\label{eq:mother22-precession}
 \Delta\varpi_o=6\pi\epsilon_o+O(\epsilon_o^2)
 =\frac{6\pi G_*M}{c_{\rm light}^2a(1-e^2)}+O(\epsilon_o^2).
\end{equation}
The exact relation between $J_o$ and the two turning radii differs at
first order from its Newtonian value; that difference changes bounded
orbital terms and cannot change the leading resonant coefficient.

\subsubsection{An independent geodesic computation and numerical benchmark}

For a bound Schwarzschild orbit, define $a,e$ from its turning radii,
$r_p=a(1-e)$ and $r_a=a(1+e)$, and put
$r=p_o/(1+e\cos\chi_o)$. Substitution in the two turning-point equations
gives
\[
 \frac{J_o^2}{\mathcal M p_o}
       =\frac1{1-(3+e^2)\epsilon_o},\qquad
 \frac{d\phi_o}{d\chi_o}
       =[1-(6+2e\cos\chi_o)\epsilon_o]^{-1/2}.
\]
For $\epsilon_o(6+2e)<1$, the exact advance is
\begin{equation}\label{eq:mother22-quadrature}
 \Delta\varpi_o^{\rm exact}
 =\int_0^{2\pi}\left\{
 [1-(6+2e\cos\chi_o)\epsilon_o]^{-1/2}-1\right\}d\chi_o.
\end{equation}
The binomial series is uniformly convergent on each compact subdomain
of this inequality. Termwise integration gives
\[
 \Delta\varpi_o^{\rm exact}
 =6\pi\epsilon_o+
   \frac{3\pi}{2}(18+e^2)\epsilon_o^2+O(\epsilon_o^3).
\]
This checks the leading frequency calculation and specifies its next
error term with the turning-radius convention.

As a reproducible solar-system benchmark, prescribe
$G_*M_\odot=1.32712440018\times10^{20}\,\mathrm{m^3s^{-2}}$,
$c_{\rm light}=299792458\,\mathrm{m\,s^{-1}}$,
$a=5.7909227\times10^{10}\,\mathrm m$, $e=0.205630$, and period
$87.9691$ days. These external rounded inputs are not predictions of
the mother model, nor are they a fitted planetary ephemeris. They give
\begin{align*}
 \mathcal M_\odot&=1476.62503825\,\mathrm m,\\
 p_o&=5.54606107978\times10^{10}\,\mathrm m,\\
 \epsilon_o&=2.66247525407\times10^{-8}.
\end{align*}
Multiplying \eqref{eq:mother22-precession} by
$180\times3600/\pi$ converts radians to arcseconds. A Julian century
has $36525$ days, so the conversion uses $415.202611$ orbital periods:
\[
 \Delta\varpi_o^{(1)}=0.1035170379''/\mathrm{orbit}
       =42.9805444''/\mathrm{century}.
\]
Stable quadrature of \eqref{eq:mother22-quadrature} gives
$42.9805496''/\mathrm{century}$ with the turning-radius input convention,
a higher-order difference of
$5.16\times10^{-6}\,{\rm arcsec}/\mathrm{century}$.
No measured precession was used to choose a mother coefficient.
This is the isolated relativistic contribution; planetary interactions,
solar quadrupole, solar rotation and ephemeris inference are not included.

Numerical integration of the nonlinear Binet equation provides a separate
check. At $e=0.2$ and $\epsilon_o=10^{-3},3\times10^{-4},10^{-4}$,
the next periapsis obtained as a zero of $u_o'$ agrees with
\eqref{eq:mother22-quadrature} to within $2.6\times10^{-13}$ radians.
These finite-tolerance numerical differences are not rigorous interval
error bounds. The comparison in Figure~\ref{fig:mother22-orbit} shows
the expected first omitted order.

\begin{figure}[htbp]
\centering
\includegraphics[width=.80\linewidth]{mother_orbit22.pdf}
\caption{Computed Schwarzschild geodesic quadrature on the recovered
stationary sector. The relative correction to the leading periapsis
advance agrees with $(9/2+e^2/4)\epsilon_o$ at small compactness, here
with $e=0.2$. These are theoretical orbit calculations with supplied
inputs, rather than a fit to planetary observations.}
\label{fig:mother22-orbit}
\end{figure}

\subsubsection{The cosmological term and the coupled scalar sector}

The cosmological term in \eqref{eq:mother22-binet} must be retained when
the original Cartan constant is not subtracted. At first order in
$\xi_o=|\Lambda_{\rm vac}|a^3/\mathcal M\ll1$, its periapsis contribution is
\begin{equation}\label{eq:mother22-lambda}
 \Delta\varpi_{\Lambda}
 =\frac{\pi\Lambda_{\rm vac}a^3}{\mathcal M}\sqrt{1-e^2}.
\end{equation}
For completeness, differentiating
$\int_0^{2\pi}(1+e\cos\phi_o)^{-2}d\phi_o
=2\pi(1-e^2)^{-3/2}$ gives
\[
 \int_0^{2\pi}\frac{\cos\phi_o\,d\phi_o}
                         {(1+e\cos\phi_o)^3}
       =-\frac{3\pi e}{(1-e^2)^{5/2}}.
\]
Inserting this Fourier coefficient in the last term of
\eqref{eq:mother22-binet} gives \eqref{eq:mother22-lambda}.
Joint small-parameter expansion has neglected terms of orders
$\epsilon_o^2$, $\epsilon_o\xi_o$ and $\xi_o^2$ at fixed eccentricity.
For the quoted solar inputs, the linear response is
$3.46279\times10^{37}\Lambda_{\rm vac}''/\mathrm{century}$
when $\Lambda_{\rm vac}$ is in $\mathrm{m^{-2}}$.
For illustration, a prescribed tolerance of $0.1''/\mathrm{century}$
would require $|\Lambda_{\rm vac}|<2.88784\times10^{-39}\,\mathrm{m^{-2}}$.
If the unmodified relation $\Lambda_{\rm vac}=3/\ell^2$ is imposed,
this would require $\ell>3.22310\times10^{19}\,\mathrm m$.
The tolerance is illustrative, not a measured confidence limit.
This calculation makes the need for vacuum matching explicit; it does
not solve the cosmological-constant or extra-mode problem.

At nonzero common scalar slope, a constant scalar cannot generally be
inserted into the exterior. In the retained Ricci-flat perturbative
branch,
\begin{align*}
 (\Box-m_\varphi^2)\varphi
       &=-\lambda_3R_{abcd}R^{abcd}+\hbox{matter sources},\\
 \lambda_3&=-\bar\alpha_3\gamma,
 \qquad g^J_{ab}=A_{\rm m}(\varphi)^2g^E_{ab}.
\end{align*}
For a nonzero mass Schwarzschild reference metric,
$R_{abcd}R^{abcd}=48\mathcal M^2/r^6$, so a vanishing scalar is not
a solution when $\lambda_3\ne0$. The scalar, its stress and the
conformal matter force must then be solved together. A star requires
regular-centre and surface matching; a black-hole horizon condition
cannot be reused as a solar scalar boundary condition.

Once that coupled exterior is determined, the physical metric supplies
a direct orbital map. For
$ds_J^2=-A_J(dx^0)^2+B_Jdr^2+C_Jd\Omega^2$,
\[
 \frac{d\phi_o}{dr}=
 \frac{J_o\sqrt{B_J}}{C_J
      \sqrt{\mathcal E_o^2/A_J-1-J_o^2/C_J}},\qquad
 \Delta\varpi_o=2\int_{r_p}^{r_a}\frac{d\phi_o}{dr}\,dr-2\pi.
\]
The constants are fixed by the two turning points:
\[
 J_o^2=\frac{A_J(r_a)-A_J(r_p)}
 {A_J(r_p)/C_J(r_p)-A_J(r_a)/C_J(r_a)},\qquad
 \mathcal E_o^2=A_J(r_p)\left[1+\frac{J_o^2}{C_J(r_p)}\right].
\]
This formula is invariant under a monotone radial-coordinate change
with $B_Jdr^2$ transformed consistently. It specifies the actual
forward map for a scalar correction; that correction has not been
inferred from the classical recovery calculation.

The established implication is therefore the selected mother norm,
its continued metric variation, the constructed physical exterior,
the universal matter equation, and the orbital observable in one
conditional sector. It uses the already declared flat-vacuum matching
and the scalar-decoupling limit. It does not identify a unique physical
coupling, select that sector dynamically, or prove the full continuum
Lorentzian completion. No identification of stochastic relaxation time
with proper time is needed: orbital proper time is defined by the
physical metric itself.

\section{Cross-sector response and independent validation}
\label{sec:empirical-data-protocol}

A common origin becomes predictive when its reduction maps constrain
observables that have not been used to select the model. This section
specifies that requirement at a finite regulator. It distinguishes a
calculation within a specified model from a derivation of that model's
physical coefficients. In particular, eliminating unresolved variables
usually introduces memory; the resulting static stiffness is not by itself
a Kerr propagation operator.

\subsection{Shared hypotheses, parameters, and observable consequences}
\label{sec:five-point-status-ledger}

A shared reduction starts from one specified state space, action, residual
metric, mobility, path cost, reference law, and projection. Its consequences
depend on matching the action, generator, covariance, boundaries, and clock
in the physical branch. The curvature-sourced scalar response provides one
example: its massless charge relation uses the topological result of Prabhu
and Stein \cite{PrabhuStein2018}, while the common-weight hypothesis relates
its coefficient to coefficients in the other retained terms.

The numerical weights, invariant-form normalizations, physical projections,
scalar mass, and constitutive maps are supplied or independently matched
data unless a separate selection argument determines them. In particular,
\((S,\theta,M)\mapsto(aS,a\theta,M/a)\), \(a>0\), leaves the finite diffusion
law unchanged. Uniqueness of a stationary response for fixed coefficients
does not remove this freedom. The following identifiability calculation
determines precisely which observations are unchanged by that scaling.

The stationary scalar boundary problem and cross stress determine part of
the gravitational reduction. Tensor resonance coefficients
\(C_{\ell m}(a/M)\) additionally require the coupled metric calculation.
A non-vacuum accretion observable \(D(a/M,\dot M,\ldots)\) requires its
transport and radiation map. The Kerr companion supplies selected leading
tensor coefficients on an explicitly matched massless vacuum branch by
normalizing published coupled spectral results. This does not evaluate
the general massive tensor response. A separate massive zero-spin
calculation now supplies the local surface-flux response of a prescribed
steady test thin disc, including the leading conformal matter contribution.
It does not supply a rotating radiative accretion flow or a detector map.
For a strictly positive scalar mass, a separate coercive stationary
problem gives a unique finite-energy weak scalar response and a
residual-controlled numerical susceptibility. Its shared-weight amplitude
still needs an independently constrained curvature scale; calibrating
the elementary force strength and scalar mass alone leaves that scale free.
Their use in prediction requires a parameter vector fixed from
independent calibration, followed by propagation of source, instrument,
and model uncertainty.

Numerical refinement and symbolic residuals test the specified equations.
An observational comparison instead uses the full forward map and the
held-out protocol in Section~\ref{sec:frozen-observation-protocol}.
GWOSC strain, NICER timing and spectra, and EHT interferometry require
their respective instrument likelihoods; JHTDB supplies numerical
fluid data. Access to those products alone establishes neither a fit
nor a common-parameter validation.

\subsection{Identifiability theorem for the present mother data}
\label{sec:identifiability-no-go}

The coupling question can be settled rigorously at the level of the present
finite diffusion data.  Let \(\mathscr L_{S,\theta,M,c}\) denote the law of
\[
 \dd X_t=\bigl[-M\nabla S+\theta\,\operatorname{div}M+c\bigr](X_t)\,\dd t
             +\sqrt{2\theta M}\,\dd W_t ,
\]
with fixed domain, reference measure, boundary condition, and a unique
martingale problem.  For every \(a>0\), define
\[
 T_a(S,\theta,M,c)=(aS,a\theta,M/a,c).
\]
Then
\[
 -\frac{M}{a}\nabla(aS)+a\theta\,\operatorname{div}(M/a)+c
 =-M\nabla S+\theta\,\operatorname{div}M+c,\qquad
 2(a\theta)(M/a)=2\theta M .
\]
The Gibbs exponent is also unchanged:
\((aS)/(a\theta)=S/\theta\).  Hence
\[
 \mathscr L_{T_a(S,\theta,M,c)}
 =\mathscr L_{S,\theta,M,c}
\]
for every path observable defined in the declared physical time.  The map
from these coefficients to the state-path law is therefore non-injective.
No estimator based only on that law can distinguish two points on this
normalization orbit. In particular, its likelihood cannot select the
absolute normalization without independent thermodynamic calibration.
An HJB value or a Noether charge is a law-only statistic only after its
cost and observable definitions have also been fixed. For example, the
same uncontrolled state process with running costs \(1\) and \(a\),
zero terminal cost, and horizon \(T\) has values \(T-t\) and \(a(T-t)\).
Thus equality of state-path laws alone does not imply equality of
externally normalized costs or charges.

There is a second obstruction after this normalization is fixed.  For a
direct sum of \(r\) compact simple ideals, every invariant positive form has
\[
 h=\sum_{i=1}^{r} c_i h_i,\qquad c_i>0 .
\]
One linear trace normalization removes at most one degree of freedom; the
admissible coefficient set still has local dimension \(r-1\).  The matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
give an elementary finite counterfamily with distinct cross-couplings,
strict positivity, normalizable Gibbs laws, and well-posed linear
diffusions.  Thus positivity, Gibbs invariance, finite HJB well-posedness,
and stochastic symmetry identities do not imply unique relative couplings.

The first calculation establishes non-identifiability of absolute
normalization from the state-path law. The second establishes that
positivity, invariance, and well-posedness do not select the relative
couplings. These are different conclusions. Once the normalization orbit
has been quotiented out, a relative coupling can still be identifiable
from data. For example, the diffusion with drift \(-H_hx\) and covariance
\(2\theta I\) has stationary covariance
\[
 C_h=\frac{\theta}{1-h^2}
     \begin{pmatrix}1&-h\\-h&1\end{pmatrix},
 \qquad h=-\frac{(C_h)_{12}}{(C_h)_{11}}.
\]
Thus its exact stationary law determines \(h\), even when the common
variance scale is unknown. This identification does not derive the value
of \(h\) from positivity or invariance.
One route to an independently selected coupling is a functional
\(F_{\rm sel}\) on the physical quotient with the existence and strictness
properties stated below. It is a sufficient route, not the only possible
selection mechanism. Introducing such a functional to reproduce a desired
value adds model data rather than deriving it from the existing Gibbs,
HJB, or Noether conditions.

The scaling calculation exhibits a nontrivial equivalence orbit of the
coefficient-to-law map; it does not classify its entire kernel. The relative
weight example separately disproves selection from positivity and invariance
alone. Additional measurements can distinguish relative weights, but they
do not turn those weights into deductions of the original premises.
\subsection{Conditional coupling-selection theorem}
\label{sec:conditional-coupling-selection}

The normalization obstruction does not prevent a conditional selection
theorem once the missing physical data are supplied. Let \(\Theta\) be the admissible
parameter space and let \(\sim\) identify gauge, normalization, and
operationally indistinguishable descriptions.  Assume that the quotient
\(\Theta/\!\sim\) carries the declared topology and that the energy,
temperature, and physical-time units have been fixed independently.  Suppose
the mother model derives a functional
\[
 F_{\rm sel}:\Theta/\!\sim\ \longrightarrow\mathbb R\cup\{+\infty\}
\]
\begin{theorem}[Conditional unique-coupling selection]
\label{thm:conditional-coupling-selection}
Assume that the quotient has a fixed metrizable realization, that
\(F_{\rm sel}\) is proper, bounded below, and lower semicontinuous, and
that every finite sublevel set is compact. For uniqueness, assume either
that its effective domain is identified with a convex subset of a real
vector space on which it is strictly convex, or that an explicitly
identified candidate \(\vartheta_0\) satisfies
\(F_{\rm sel}(\vartheta)-F_{\rm sel}(\vartheta_0)\ge\delta>0\)
for every other admissible class. In the latter case the gap must be
established by a separate calculation. Then there is
one and only one equivalence class
\[
 \vartheta_* = \operatorname*{arg\,min}_{\vartheta\in\Theta/\!\sim}
 F_{\rm sel}(\vartheta).
\]
\end{theorem}
\begin{proof}
A minimizing sequence is eventually contained in a compact sublevel set and
therefore has a convergent subsequence; lower semicontinuity attains the
infimum.  If two distinct minimizers existed, strict convexity would make
the value at their midpoint strictly smaller. In the strict-gap case the
strict gap gives the same contradiction.  The selected representative is
unique only if an additional gauge or normalization convention selects
exactly one representative of that equivalence class.
\end{proof}

This theorem is conditional.  It becomes a deduction of the mother model
only if the displayed \(F_{\rm sel}\), the quotient, the units, and the
coercivity/strictness estimates are derived independently from that model.
Adding \(F_{\rm sel}\) solely to obtain a preferred numerical coupling would
instead add a new physical postulate. The normalization obstruction and
the failure of positivity alone to select relative weights remain in force;
neither excludes identification from additional observations.

\subsection{Declared mother-cost selection principle}
\label{sec:declared-selection-principle}

To turn the conditional selection theorem into a testable model extension, we
declare the following additional principle explicitly.  After fixing the
energy, temperature, and physical-time units and passing to
\(\Theta/\!\sim\), let \(\pi_\vartheta\) denote the stationary law of the
specified regulated generator whenever it exists.  For a dimensionless joint
residual \(q_\vartheta\) and a fixed positive residual metric
\(\mathsf H_{\rm ref}\), define
\[
 \Phi_{\kappa}(q)=
 \begin{cases}
 (e^{\kappa q}-1-\kappa q)/\kappa^2,&\kappa\ne0,\\[2pt]
 q^2/2,&\kappa=0,
 \end{cases}
 \qquad \Phi_\kappa(q)\ge0,
\]
and
\[
 F_{\rm sel}([\vartheta])
 :=\limsup_{T\to\infty}\frac1T
   \mathbb E_{\pi_\vartheta}\!\left[
   \int_0^T\!
   \left\{\frac12 R_\vartheta^{\mathsf T}
          \mathsf H_{\rm ref}^{-1}R_\vartheta
        +\eta_{\rm sel}\Phi_{\kappa_{\rm risk}}
          (q_\vartheta)\right\}\dd t\right].
\]
Here \(\eta_{\rm sel}\ge0\) is a separately declared dimensionless
penalty weight, and \(\kappa_{\rm risk}\ge0\) is the dimensionless risk
parameter. Neither symbol redefines the original exponential-cost
coefficient \(\kappa_{\rm cost}\). The residual metric, residuals, and
score must descend to the quotient; otherwise the minimization is not a
well-defined operation on physical equivalence classes. The
\emph{mother-cost selection principle} (SP) chooses the equivalence class
that minimizes this dimensionless long-time cost, subject to the exact
positivity, conservation, gauge, parity, and generator-matching constraints.
The subtraction \(1+\kappa q\) makes the risk term continuous at
\(\kappa=0\); no sign or convexity claim is made for a dimensional \(q\)
before its normalization is declared.

SP is a new, explicitly declared physical postulate unless a microscopic
derivation of this stationary score from the mother action is supplied.
Consequently the conditional theorem above proves uniqueness only when SP's
functional is independently shown to be lower semicontinuous, coercive, and
strictly convex (or separated by a certified discrete gap) on the quotient.
The finite construction below tests SP directly. These analytic properties
and a unique numerical physical coupling have not been established for the
full continuum theory.
\subsubsection{Stationary averaging, integrability, and parameter sensitivity}
\label{sec:selection-score-analysis}

Let \(c_\vartheta(x)\) denote the nonnegative integrand in SP, with
\(\mathsf H_{\rm ref}>0\) and \(\eta_{\rm sel}\ge0\). For a stationary
initial law, Tonelli's theorem gives, for every \(T>0\),
\[
 \frac1T\mathbb E_{\pi_\vartheta}
       \int_0^T c_\vartheta(X_t)\,\dd t
 =\int c_\vartheta\,\dd\pi_\vartheta.
\]
Thus the stated long-time score is exactly a one-time stationary
expectation, including the possibility of the value \(+\infty\). No
ergodic theorem is needed for this equality. Almost-sure estimation from
a single trajectory additionally requires ergodicity and integrability.
For positive risk, finite polynomial moments do not suffice: the score
requires the relevant exponential moment. For example, if a residual
is quartic in a nondegenerate Gaussian state, its positive exponential
moment is generally infinite. A nonempty finite-score domain must be
established before applying the selection theorem.

This stationary expectation must also be distinguished from the path
cumulant rate
\[
 \Lambda_\vartheta(k)
 =\lim_{T\to\infty}T^{-1}\log
   \mathbb E\exp\!\left(k\int_0^T c_\vartheta(X_t)\,\dd t\right).
\]
SP, as defined above, is not this cumulant rate or a path relative entropy.
The two functions have different integrability and spectral requirements.
Calling the stationary penalty informational does not identify it with
a Girsanov likelihood or a large-deviation rate function.

A useful conditional existence result is elementary. Suppose the parameter
quotient is represented by a compact metric space \(K\), the state space
is fixed and Polish, \(\vartheta\mapsto\pi_\vartheta\) is weakly
continuous, and the continuous costs \(c_\vartheta\) converge uniformly
on compact state sets as the parameter converges. Suppose also that the
stationary laws are uniformly tight and the costs are uniformly integrable
under these laws. Truncation to a compact set followed by bounded continuous
convergence shows that \(\pi_\vartheta(c_\vartheta)\) is continuous.
Compactness then gives a minimum. For unbounded costs, the tail estimate
is an essential part of this argument. These conditions give existence;
they do not give strict convexity or uniqueness.

Even strict convexity of the integrand in the parameter need not survive
averaging against a parameter-dependent law. To see this, let
\[
 \dd X_t=-[X_t-(v+\sin v)]\,\dd t+\sqrt2\,\dd W_t,
 \qquad c_v(x)=(v-x)^2,\qquad v\in[-\pi,\pi].
\]
The unique stationary law is \(N(v+\sin v,1)\). Although
\(\partial_v^2 c_v(x)=2\), its averaged score is
\(F(v)=1+\sin^2v\), with three minimizers at \(-\pi,0,\pi\).
This is a counterexample to inferring uniqueness of the selection score
from convexity of the residual penalty alone.

For a differentiable stationary family, the missing derivative can be
computed. Assume that differentiation under stationary integration is
justified and that the centered Poisson problem has a solution in a
common generator domain:
\[
 \mathcal L_\vartheta u_\vartheta
       =c_\vartheta-F(\vartheta),\qquad
 \pi_\vartheta(u_\vartheta)=0.
\]
Differentiating \(\pi_\vartheta\mathcal L_\vartheta=0\), and using
\(\partial_i\pi_\vartheta(1)=0\), gives
\[
 \partial_i F
 =\pi_\vartheta(\partial_i c_\vartheta)
   -\pi_\vartheta((\partial_i\mathcal L_\vartheta)u_\vartheta).
\]
The second term is the stationary-law response. Omitting it generally
changes both the stationary point and the Hessian. A strong-convexity
certificate therefore concerns the complete derivative, in the tangent
directions of the constrained quotient.

There is also a temporal identifiability limitation. If different
circulation drifts preserve the same \(\pi_\vartheta\), and if
\(c_\vartheta\) does not depend on those drifts, SP gives them the same
score. For an isotropic Gaussian law, the diffusions with drift
\(-x+\omega Jx\), \(J^{\mathsf T}=-J\), illustrate this freedom.
Choosing a stationary distribution alone therefore does not select a
nonzero stationary current or an arrow of time. Those require the
generator, parity convention, and appropriate path observables.

\subsubsection{A selection problem solved without an assumed convexity claim}
\label{sec:explicit-sp-example}

The following finite example tests what the new principle actually selects.
Fix the noise scale \(\theta>0\), the reference residual metric
\(\mathsf H_{\rm ref}=I\), and all units. Let
\[
 H_g=\begin{pmatrix}1&g\\g&1\end{pmatrix},\qquad
 \dd X_t=-H_gX_t\,\dd t+\sqrt{2\theta}\,\dd W_t,
 \qquad |g|<1.
\]
The solution is a Gaussian Ornstein--Uhlenbeck process. Since the drift
eigenvalues are \(1\pm g>0\), its invariant law is uniquely
\(\pi_g=N(0,\theta H_g^{-1})\), and its mean and covariance converge
to that law. Declare the residual
\(R_g=gJX\), where \(J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
and put \(q_g=|R_g|^2/2=g^2|X|^2/2\). These residual choices are
additional model data; they are not consequences of invariance.
Orthogonal diagonalization gives independent coordinates with variances
\(\theta/(1+g)\) and \(\theta/(1-g)\). Hence
\[
 m_g:=\mathbb E_{\pi_g}q_g=\frac{\theta g^2}{1-g^2},\qquad
 M_g(k):=\mathbb E_{\pi_g}e^{kq_g}
 =\prod_{\sigma\in\{-1,1\}}
       \left(1-\frac{k\theta g^2}{1+\sigma g}\right)^{-1/2}.
\]
For \(k>0\), the last expression is finite exactly when
\(k\theta g^2<1-|g|\). The score is therefore
\[
 F(g)=m_g+\frac{\eta_{\rm sel}}{k^2}
             [M_g(k)-1-km_g]
\]
on this finite-moment domain. With positive \(\eta_{\rm sel}\), it is
\(+\infty\) outside the domain. If \(\eta_{\rm sel}=0\), the risk
term is absent rather than interpreted as \(0\cdot\infty\).
At \(k=0\), Gaussian fourth moments instead give
\[
 F(g)=\frac{\theta g^2}{1-g^2}
       +\frac{\eta_{\rm sel}\theta^2g^4(2+g^2)}{2(1-g^2)^2}.
\]
These expressions follow directly by integrating the two Gaussian
marginals; they do not use fitted coefficients.

\begin{proposition}[A unique but vanishing cross coupling]
For the displayed residual model, \(g_*=0\) is the unique global
minimizer of SP for \(\theta>0\), \(\eta_{\rm sel}\ge0\), and
\(k\ge0\), with the finite-score convention above.
\end{proposition}
\begin{proof}
The inequality \(e^z\ge1+z\) makes the risk contribution nonnegative.
At \(g=0\), the residual vanishes identically, so \(F(0)=0\).
At any \(g\ne0\) in the finite-score domain,
\(F(g)\ge m_g>0\). Infinite scores cannot minimize it. This proves
global uniqueness without an unverified global Hessian condition.
\end{proof}

For \((\theta,k,\eta_{\rm sel})=(0.7,0.5,0.3)\), the computed scores
at \(g=(0,0.2,0.5,0.7)\) are respectively
\(0\), \(0.0294309860515\), \(0.254795800047\), and
\(1.00268822460\). Independent Gaussian quadrature agrees with the
closed exponential moments to less than \(10^{-12}\) in these cases.
This is a numerical check of the finite example, not a measurement of
a physical coupling. At zero noise the attracting stationary law is
\(\delta_0\) for every \(g\), and every score vanishes. Thus uniqueness
in this example is not uniform in the zero-noise limit. A nonzero
selected physical coupling needs independently justified competing terms
or constraints; it cannot be inferred from the name of the selection
principle.

\begin{figure}[htbp]
\centering
\includegraphics[width=.8\linewidth]{selection_score.pdf}
\caption{The exactly specified Gaussian selection example at
\(\theta=0.7\), \(\kappa_{\rm risk}=0.5\), and
\(\eta_{\rm sel}=0.3\). The risk penalty increases the cost away from
zero, while the minimum is already fixed by the declared quadratic
residual. The curve is a finite-model computation.}
\label{fig:finite-selection-score}
\end{figure}

\subsection{Perturbative tensor response and observable matching}
\label{sec:kerr-completion-certificate}

For the matched action used in the Kerr branch, a consistent tensor prediction
requires the following background and perturbation equations. Let \(h^{(2)}\) solve
\[
 M_{\rm P}^{2}\,\delta G_{ab}^{\rm K}[h^{(2)}]
   =T^{\varphi}_{ab}[\varphi_1]+T^{\rm int}_{ab}[\varphi_1]
\]
with a specified gauge, regular future-horizon data, fixed asymptotic mass
and spin, and no unlisted homogeneous perturbation.  Let
\(\Pi_{\rm phys}\) be the corresponding constraint and gauge projection and
\(G_{\rm K}^{\rm stat}\) an inverse, on the chosen stationary source and
solution spaces, of \(M_{\rm P}^2\delta G^{\rm K}\) after those zero modes
are removed. Existence of this inverse is an additional analytic hypothesis;
it is not supplied by the scalar boundary problem. The first
backreaction is then
\[
 h^{(2)}=G_{\rm K}^{\rm stat}\Pi_{\rm phys}
       \bigl(T^{\varphi}[\varphi_1]+T^{\rm int}[\varphi_1]\bigr).
\]
After differentiating the complete operator, including the background
change, direct metric terms, scalar-mediated term, and the boundary domain,
the first nonzero resonant correction must have the form
\[
\begin{aligned}
 \mathcal N_{\ell m}
 &:=
 \bigl\langle v_{\ell m},
   \bigl(\mathcal L_{\rm direct}^{[p]}
        +\mathcal L_{\rm bg}^{[p]}[h^{(2)}]
        +\mathcal L_{\rm scalar}^{[p]}\bigr)u_{\ell m}
   \bigr\rangle,\\
 C_{\ell m}
 &:=-\frac{\mathcal N_{\ell m}}
 {\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}u_{\ell m}\rangle},
\qquad
 M\Delta\omega_{\ell m}
 =\varepsilon^{p}C_{\ell m}+o(\varepsilon^p).
\end{aligned}
\]
The stationary correction is an argument of the background-dependent
operator; that operator acts on the oscillating right mode, not on the
stationary correction itself. The left and right resonant states, their bilinear pairing, the boundary
variation, and the order \(p\) must all be supplied.  A scalar profile,
static Schur complement, or mass--spin diffusion does not determine these
objects. A reliable computation requires that (i) the coupled
boundary-value solve converges under radial and angular refinement, (ii) the
constraint residual converges in the same gauge, (iii) the result is
invariant under an allowed gauge change, and (iv) the same frozen
\(\vartheta_\ast\) is used in every held-out observable.

For an accretion observable, the response requires the
non-vacuum equations
\[
 \nabla_aT_{\rm total}^{ab}=0,\qquad
 T_{\rm total}=T_{\rm fluid}+T_{\rm EM}+T_{\rm rad}+T_{\rm cross},
\]
an equation of state and closure, radiation transport, boundary and initial
data, and an instrument map. For nonzero reference observable
\(\mathcal D_0\), define its dimensionless leading response at a declared
positive integer order \(q_D\) by
\[
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon^{q_D}D+o(\varepsilon^{q_D})].
\]
All lower derivatives must vanish if \(q_D>1\); a vanishing linear
derivative is not evidence for the absence of a quadratic signal.
The coefficient is determined only after those equations are solved with
the same frozen \(\vartheta_\ast\). It cannot be recovered from
\(T_{\rm cross}^{ab}\) alone.

\subsection{Frozen-parameter validation is a reproducible procedure}
\label{sec:frozen-validation-acceptance}

The no-refit claim is accepted only if the following sequence is recorded:
\begin{enumerate}
\item Freeze the action, regulator, units, clock, projection, and nuisance
parameterization.
\item Select \(\vartheta_\ast\) using only
\(\mathcal D_{\rm cal}\) and exact structural constraints.
\item Publish hashes of source code, input data, and the frozen parameter
file.
\item Open the held-out data only after the preceding steps.
\item Evaluate the complete forward map and likelihood without refitting
\(\vartheta_\ast\).
\item Report uncertainty, model discrepancy, nuisance treatment, baseline
comparison, and a predeclared decision rule.
\end{enumerate}
Application to the gravitational branch requires independently calibrated
\(\lambda_3,m_\varphi\), the backreacted tensor waveform, and the complete
accretion forward map. Those physical inputs and calculations remain
necessary before this procedure yields an observational test.

\subsection{Parameter definitions and selection}
\label{sec:parameter-registry-cross-operator}

For every coefficient, the model record must specify its defining equation,
units, regulator and renormalization scale, physical clock, admissible range,
and origin: prescribed, derived, or independently calibrated. In particular,
the following symbols have different meanings:
\begin{center}
\small
\begin{tabular}{p{.15\linewidth}p{.37\linewidth}p{.37\linewidth}}
\hline
Symbol & Definition & Present role\\
\hline
\(\kappa_{\rm cost}\) & Coefficient multiplying the residual cost in an exponential &
Input; \(\kappa_{\rm cost}q\) must be dimensionless\\
\(\kappa_P\) & Coefficient of the declared curvature term &
Branch coefficient, with units fixed by the action convention\\
\(\kappa_H\) & Surface gravity of the normalized horizon generator &
Derived geometric quantity, not a universal coupling\\
\(\kappa_{\rm trap}\) & Stiffness in a specified physical displacement coordinate &
Local experimental coefficient\\
\(\bar\kappa\) & Normalized common perturbation parameter &
Requires an independent selection or calibration map\\
\(\eta_{\rm sel}\) & Weight of the additional stationary selection penalty &
New SP input; not selected by naming the score\\
\(\kappa_{\rm risk}\) & Exponent parameter in \(\Phi_\kappa(q)\) &
New dimensionless SP input; requires exponential integrability\\
\hline
\end{tabular}
\end{center}
This list distinguishes the original five symbols and the two SP inputs; it does not
identify them. The rest of the record includes the energy coefficients,
mobility, covariance, observation maps, reference measure, boundary data,
and clock. Derived quantities such as \(\kappa_H(M,a)\) are not counted
again as free coordinates. A function-valued coefficient requires either a
fixed function or a declared finite basis, not an unrecorded fit.

A unique minimizer for a fixed cost is not a unique physical parent theory.
For example, all matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
define strictly positive quadratic energies and well-posed reversible
diffusions with identity mobility and normalizable Gibbs laws. Their
cross-couplings differ. Thus positivity, Gibbs invariance, and well-posedness
alone do not select a common weight. Additional symmetry or variational
restrictions must actually eliminate this freedom.

A sufficient finite-dimensional selection theorem would specify a convex
admissible coefficient set and an independently fixed, coercive, strictly
convex objective on it. Existence and strict convexity would then give a
unique minimizer within that class. Gauge-equivalent representations must
first be quotiented out. Selection of a physical projection requires, in
addition, its operational definition and generator-matching identity.
These hypotheses have not been established for all physical couplings and
all projections of the unified field programme.

There is an exact normalization freedom even before physical selection.
For any positive constant \(a\), the simultaneous replacement
\[
 (S_r,\theta,M_r)\longmapsto(aS_r,a\theta,M_r/a)
\]
leaves \(S_r/\theta\), the drift
\(-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\), and the
covariance \(2\theta M_r\) unchanged, with the same reference measure,
domain, and \(c_r\). The same conclusion holds for a weighted
divergence. Thus it leaves the state-path law unchanged whenever the
martingale problem is unique. Absolute energy and temperature units,
or independently measured thermodynamic responses, can fix this
normalization; the state trajectory alone cannot. This is a redundancy
of this diffusion identification, not a statement that every
independently defined control cost is invariant.

Nor does removing this normalization fix all relative weights. For a
direct sum of \(r\) compact simple ideals, invariant positive forms
can have \(r\) independent positive coefficients. One trace
normalization leaves an \((r-1)\)-dimensional open simplex. Minimizing
over the fields does not vary these external coefficients. A penalty
favoring equal coefficients would be additional model data unless
derived from a stated microscopic selection problem.

\subsection{Constrained linearization and exact elimination}
\label{sec:cross-constrained-linearization}

All matrices below are expressed in fixed physical coordinates after
constraint reduction. If constraints \(G_j(Y)=0\) are imposed before
linearization, the energy Hessian on an orthonormal tangent basis \(Q\) at
a constrained critical point is
\[
 H_*=
 Q^{\mathsf T}\left(D^2 S_r+
       \sum_j\lambda_j D^2G_j\right)Q,
 \qquad \nabla S_r+\sum_j\lambda_j\nabla G_j=0.
\]
It is generally not the unrestricted Hessian. A nonlinear state reduction
also contributes an It\^o drift correction. Those terms, the transformed
reference measure, and boundary conditions must be included before forming
a reduced generator.

In the resulting coordinates, write the mother drift as
\(b=-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\).
Its differential in a direction \(v\) is
\begin{equation}
\label{eq:block-linearized-mother-drift}
 Db(Y_*)v=-M_*H_*v-(DM_r(Y_*)[v])\nabla S_r(Y_*)
 +\theta D(\operatorname{div}M_r)(Y_*)v+Dc_r(Y_*)v .
\end{equation}
The simpler expression \(B_*=-M_*H_*+C_*\) applies when
\(\nabla S_r(Y_*)=0\), with
\(C_*=\theta D(\operatorname{div}M_r)(Y_*)+Dc_r(Y_*)\).
An expansion about a constant deterministic background also requires
\(b(Y_*)=0\). Existence of a stationary probability law does not imply either
of these pointwise conditions.

Partition the retained fluctuation into \(Y=(\xi,\eta)\) and set
\begin{equation}
\label{eq:block-hessian-mobility}
 H_*=\begin{pmatrix}H_{\xi\xi}&H_{\xi\eta}\\
 H_{\eta\xi}&H_{\eta\eta}\end{pmatrix},\qquad
 M_*=\begin{pmatrix}M_{\xi\xi}&M_{\xi\eta}\\
 M_{\eta\xi}&M_{\eta\eta}\end{pmatrix},\qquad B_*=Db(Y_*).
\end{equation}
For the additive-noise linear realization
\(dY=B_*Y\,dt+\Sigma_*\,dW\), variation of constants gives
\begin{align}
 \eta_t={}&e^{tB_{\eta\eta}}\eta_0
 +\int_0^t e^{(t-s)B_{\eta\eta}}B_{\eta\xi}\xi_s\,ds
 +\int_0^t e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s, \notag\\
 d\xi_t={}&\left[B_{\xi\xi}\xi_t+
 \int_0^t K(t-s)\xi_s\,ds+B_{\xi\eta}e^{tB_{\eta\eta}}\eta_0
 +\zeta_t\right]dt+\Sigma_\xi\,dW_t, \label{eq:cross-memory}\\
 K(t)={}&B_{\xi\eta}e^{tB_{\eta\eta}}B_{\eta\xi},\qquad
 \zeta_t=B_{\xi\eta}\int_0^t
 e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s. \notag
\end{align}
This is exact for the specified linear model. The inherited colored noise,
its correlation with retained noise, and the initial transient cannot be
deleted while claiming the same reduced stochastic law. For nonlinear
multiplicative noise, the additive model itself is an additional
approximation.

For \(z\) outside the spectrum of \(B_{\eta\eta}\), the corresponding
deterministic response pencil is
\begin{equation}
\label{eq:cross-response-pencil}
 \mathcal P(z)=zI-B_{\xi\xi}
 -B_{\xi\eta}(zI-B_{\eta\eta})^{-1}B_{\eta\xi}.
\end{equation}
Only at zero frequency does this reduce to
\begin{equation}
\label{eq:effective-kerr-schur}
 B_{\rm eff}(0)=B_{\xi\xi}
 -B_{\xi\eta}B_{\eta\eta}^{-1}B_{\eta\xi}.
\end{equation}
If \(A=B_{\eta\eta}\) is invertible and
\(|z|\|A^{-1}\|<1\), the resolvent identity and a Neumann series yield
\[
 \|(zI-A)^{-1}+A^{-1}\|
 \leq \frac{|z|\|A^{-1}\|^2}{1-|z|\|A^{-1}\|}.
\]
Multiplication by the two off-diagonal block norms bounds the error in
replacing the full response by its static approximation. This condition
controls both frequency and possible nonnormal amplification.

\subsection{Perturbation order and the Kerr identification}
\label{sec:cross-kerr-identification}

Let \(\varepsilon=\bar\kappa\) be a declared dimensionless parameter.
A response coefficient is a derivative, not the entire finite-coupling
difference:
\begin{equation}
\label{eq:derived-cross-operator}
 \mathcal L_{\rm cross}(z)
 :=\left.\partial_\varepsilon\mathcal P(z;\varepsilon)\right|_0,
 \qquad
 \mathcal P(z;\varepsilon)=\mathcal P(z;0)
       +\varepsilon\mathcal L_{\rm cross}(z)+O(\varepsilon^2).
\end{equation}
The background, blocks, projectors, and boundary conditions that depend on
\(\varepsilon\) must all be differentiated. If \(R=(zI-B_{\eta\eta})^{-1}\),
then \(R'=R B'_{\eta\eta}R\), and
\[
 \mathcal P'=-B'_{\xi\xi}
 -B'_{\xi\eta}RB_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\eta}RB_{\eta\xi}.
\]
If both off-diagonal drift blocks are \(O(\varepsilon)\) and the diagonal
blocks have no first-order correction, the first nonzero elimination term
is \(O(\varepsilon^2)\). A nonzero linear signal cannot be assumed.

For example, take the fully specified two-coordinate energy and mobility
\[
\begin{gathered}
 S=\tfrac12 a_0x^2+\varepsilon g_0xy+\tfrac12 b_0y^2,
 \qquad M=\operatorname{diag}(\mu,\nu),\\
 \quad a_0,b_0,\mu,\nu>0,\quad a_0b_0>\varepsilon^2g_0^2.
\end{gathered}
\]
The process with drift \(-M\nabla S\) and covariance \(2\theta M\) has
\begin{equation}
\label{eq:cross-quadratic-example}
 \mathcal P(z;\varepsilon)=z+\mu a_0
 -\frac{\mu\nu\varepsilon^2g_0^2}{z+\nu b_0},\qquad
 \operatorname{Var}(x)=\frac{\theta}{a_0-\varepsilon^2g_0^2/b_0}.
\end{equation}
The second identity follows by integrating out \(y\) in the Gibbs density.
The first follows directly by substituting the four drift blocks into
\eqref{eq:cross-response-pencil}. Thus
\(\partial_\varepsilon\mathcal P|_0=0\), although the finite-coupling
response and equilibrium covariance change. The pole \(-\nu b_0\) also
shows why a static Schur complement is not a full dynamical description.
This is a finite mathematical benchmark, not a black-hole prediction.

For the prescribed dimensionless values
\((a_0,b_0,g_0,\varepsilon,\mu,\nu,\theta)
=(2,3,0.4,0.6,0.8,1.4,0.7)\), the effective static stiffness is
\(1.9808\) and the exact variance is \(0.3533925687\).
An independent sample of \(50{,}000\) Gaussian equilibrium draws gives
variance \(0.3547202593\), with theoretical standard error
\(0.0022350732\) for the unbiased sample variance.
Solving the full Lyapunov equation agrees with
\(\theta H_*^{-1}\) to a maximum entrywise error of
\(2.3\times10^{-16}\). These results check the specified finite
realization; none of its coefficients has been inferred from observations.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{cross_response_verification.pdf}
\caption{Finite synthetic benchmark for the prescribed two-coordinate
model. Left: exact frequency response and its zero-frequency elimination
approximation. Right: independent equilibrium samples and the analytical
Gaussian marginal. The agreement concerns the declared mathematical
model and is not an astronomical or laboratory validation.}
\label{fig:cross-response-finite-benchmark}
\end{figure}

To apply the construction to Kerr, a separate field identification must show
that the physical perturbation pencil at zero coupling is the declared
Kerr operator, with its gauge conditions, physical time, and ingoing and
outgoing boundary conditions. A mass--spin label diffusion does not
establish that identification. In units \(G=c=1\), put
\(\widehat\omega=M\omega\) and \(\chi=a/M\). If that identification and a
simple resonance perturbation theory hold, one may write
\begin{align}
 \mathcal L_{\rm BH}(\widehat\omega,\chi;\varepsilon)
 &=\mathcal L_{\rm Kerr}(\widehat\omega,\chi)
   +\varepsilon^p\mathcal L_{\rm cross}^{[p]}
       (\widehat\omega,\chi)+o(\varepsilon^p),\notag\\
 C_{\ell m}(\chi)
 &=-\frac{\langle v_{\ell m},
          \mathcal L_{\rm cross}^{[p]}u_{\ell m}\rangle}
        {\langle v_{\ell m},
          \partial_{\widehat\omega}\mathcal L_{\rm Kerr}
          u_{\ell m}\rangle},
 \qquad
 M\Delta\omega_{\ell m}
   =\varepsilon^p C_{\ell m}+o(\varepsilon^p).
 \label{eq:empirical-clm-protocol}
\end{align}
Here \(p\) is the first nonzero order. The left and right resonant modes and
their pairing must be defined in the specified spectral realization;
ordinary square-integrable normalization is generally unavailable for
outgoing resonances. The denominator must be nonzero. Differentiating the
eigen-equation and pairing with the left null vector removes the unknown
mode derivative and gives the displayed formula. Perturbations of the
boundary domain must be included in the differentiated operator.

\subsection{Resonance perturbation under fixed analytic hypotheses}
\begin{theorem}[Conditional existence and uniqueness of the Kerr coefficient]
\label{thm:conditional-kerr-resonance}
Let the horizon and infinity conditions be represented on fixed complex
Banach spaces \(X,Y\) after a specified analytic change of domain.
If scalar or auxiliary fields are eliminated, assume that their
elimination is analytic and retains every contribution at the stated
order. Assume that the resulting gauge-fixed tensor operator is analytic in
\((\widehat\omega,\varepsilon)\), is Fredholm of index zero, and has the
operator-norm expansion
\[
 \mathcal L(\widehat\omega,\varepsilon)
 =\mathcal L_0(\widehat\omega)
  +\varepsilon^p\mathcal L_p(\widehat\omega)
  +O(\varepsilon^{p+1}),\qquad p\ge1.
\]
Require
\(\mathcal L_0(\widehat\omega)
 =\mathcal L_{\rm Kerr}(\widehat\omega,\chi):X\to Y\)
in this same boundary and gauge realization.
The equality of the unperturbed operators is part of the hypothesis;
properties of a different Kerr operator do not suffice.
Assume that the gauge-fixed Kerr boundary-value operator
\(\mathcal L_{\rm Kerr}(\widehat\omega,\chi)\) is an analytic Fredholm family
of index zero near a simple resonance \(\widehat\omega_0\), with right and
left null vectors \(u_{\ell m}\) and \(v_{\ell m}\).  Assume that the
kernel and cokernel are both one dimensional and that
\[
 \bigl\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}(\widehat\omega_0,\chi)
   u_{\ell m}\bigr\rangle\ne0 .
\]
Then, for sufficiently small \(\varepsilon\), there is a unique resonance
branch \(\widehat\omega_{\ell m}(\varepsilon)\) near
\(\widehat\omega_0\), modulo the declared mode normalization, and
\[
 \widehat\omega_{\ell m}(\varepsilon)
 =\widehat\omega_0+\varepsilon^p C_{\ell m}(\chi)
   +O(\varepsilon^{p+1}),
\]
where \(C_{\ell m}\) is the quotient in
\eqref{eq:empirical-clm-protocol}. A bound uniform over a compact spin
interval additionally requires uniform operator bounds, a uniformly
bounded inverse on the complementary subspaces, a uniform lower bound on
the displayed nonzero pairing, and isolation from other resonances.
Being away from extremality alone does not establish those conditions.
\end{theorem}
\begin{proof}
Write \(T_0=\mathcal L_0(\widehat\omega_0)\), \(u_0=u_{\ell m}\),
and let \(v_0=v_{\ell m}\in Y^*\) annihilate the range of \(T_0\).
Choose a bounded functional \(\ell\in X^*\) with \(\ell(u_0)=1\).
Then \(X=\operatorname{span}\{u_0\}\oplus X_1\), where
\(X_1=\ker\ell\). Since the range is closed with codimension one,
\(Y_1=\operatorname{ran}T_0=\ker v_0\). Choose \(y_0\in Y\)
with \(v_0(y_0)=1\), and set \(Qy=y-v_0(y)y_0\).
The restriction \(T_0:X_1\to Y_1\) is a bounded bijection and has a
bounded inverse.

Apply the analytic implicit-function theorem to
\[
 Q\mathcal L(\widehat\omega,\varepsilon)(u_0+w)=0,\qquad w\in X_1.
\]
Its \(w\)-derivative at the base point is the preceding bijection.
It therefore determines a unique analytic
\(w=w(\widehat\omega,\varepsilon)\) nearby.
The remaining equation is the scalar equation
\[
 g(\widehat\omega,\varepsilon)
 =v_0\!\left(\mathcal L(\widehat\omega,\varepsilon)
                    [u_0+w(\widehat\omega,\varepsilon)]\right)=0.
\]
At the base point,
\[
 \partial_{\widehat\omega}g
 =v_0((\partial_{\widehat\omega}\mathcal L_0)u_0),
\]
because \(v_0T_0=0\). This derivative is nonzero by hypothesis,
so a second analytic implicit-function theorem gives the unique
local resonance branch with normalization \(\ell(u)=1\).

The operator expansion has no positive powers below \(p\).
Successively comparing these powers in the normalized equation forces
the corresponding frequency and mode coefficients to vanish. At order
\(p\) the equation is
\[
 T_0u_p+
 C_{\ell m}(\partial_{\widehat\omega}\mathcal L_0)u_0
 +\mathcal L_pu_0=0 .
\]
Applying \(v_0\) removes \(u_p\) and proves the quotient.
Analyticity gives the local remainder. The stated uniform inverse,
pairing, and isolation bounds are additionally needed to control
that remainder uniformly in spin.
\end{proof}
The theorem is a conditional closure statement.  It does not manufacture
\(\mathcal L_{\rm cross}^{[p]}\): all same-order curvature operators,
metric backreaction, scalar mass, gauge, horizon data, and asymptotic
conditions must be supplied before a numerical \(C_{\ell m}\) can be
reported.

\subsubsection{The dynamical scalar elimination and its range of validity}
\label{sec:resonance-dynamical-elimination}

The operator entering the frequency quotient can be identified more
precisely before computing its matrix elements. After fixing the action,
field normalizations, gauge, and frequency-dependent boundary conditions,
suppose the coupled perturbation pencil has the block expansion
\[
 \begin{pmatrix}
 L_g(\widehat\omega)+\varepsilon^2 A_2(\widehat\omega)
                 +O(\varepsilon^3)
       &\varepsilon B_1(\widehat\omega)+O(\varepsilon^2)\\
 \varepsilon C_1(\widehat\omega)+O(\varepsilon^2)
       &L_s(\widehat\omega)+O(\varepsilon)
 \end{pmatrix}
 \begin{pmatrix}u\\v\end{pmatrix}=0.
\]
Here \(A_2\) includes the change of the metric background, direct tensor
terms, and the pulled-back change of the boundary domain. This expansion
assumes that no retained operator produces a first-order tensor term.
It must be derived from the specified action, not from a stationary
Hessian alone. All compositions below are between the stated function
spaces and must be bounded in the chosen operator topology.

If \(L_s(\widehat\omega)\) has a holomorphic inverse near the tensor
resonance, the scalar equation gives
\[
 v=-\varepsilon L_s^{-1}C_1u+O(\varepsilon^2),\qquad
 L_{\rm eff}=L_g+\varepsilon^2
       \underbrace{(A_2-B_1L_s^{-1}C_1)}_{L_{\rm cross}^{[2]}}
       +O(\varepsilon^3).
\]
The minus sign follows from solving the scalar equation and substituting
it into the tensor equation. The inverse must carry the actual horizon
and outgoing-wave conditions. A zero-frequency elliptic inverse generally
cannot replace it. The background contribution within \(A_2\) is
\((D_gL_g)[h^{(2)}]\); it acts on the right resonant mode \(u\).

With the left functional \(w\) annihilating the range of
\(L_g(\widehat\omega_0)\), the leading coefficient is
\[
 C=-\frac{\langle w,(A_2-B_1L_s^{-1}C_1)u\rangle}
          {\langle w,\partial_{\widehat\omega}L_g\,u\rangle}.
\]
Differentiating the frequency dependence of the Schur term contributes
at the next order: its prefactor is already \(\varepsilon^2\), whereas
\(\Delta\widehat\omega=O(\varepsilon^2)\). The zeroth-order denominator
is therefore correct in the isolated simple-mode problem. If a scalar
resonance coincides with the tensor resonance, \(L_s^{-1}\) has a pole
and this elimination fails. One must retain the coupled resonant
subspace; an \(O(\varepsilon)\) splitting can then occur.

An elementary complex matrix checks the algebra without claiming a Kerr
computation. Set
\[
 L=\begin{pmatrix}
 \widehat\omega-w_g+\varepsilon^2 a&\varepsilon b\\
 \varepsilon c&\widehat\omega-w_s
 \end{pmatrix},\qquad
 C=-a+\frac{bc}{w_g-w_s}.
\]
For \(w_g=0.37-0.09i\), \(w_s=0.50-0.10i\),
\(a=0.03+0.02i\), \(b=0.08-0.01i\), and
\(c=0.11+0.015i\), direct solution of the quadratic determinant gives
\(C=-0.0983823529412-0.0260294117647i\).
For \(\varepsilon=0.1,0.05,0.025,0.0125\), the absolute errors after
subtracting \(w_g+\varepsilon^2 C\) are
\(5.292\times10^{-6}\), \(3.338\times10^{-7}\),
\(2.091\times10^{-8}\), and \(1.308\times10^{-9}\).
Their fourth-order scaling follows here from the exact even dependence
of this matrix on the coupling. These values are a finite algebraic
benchmark, not values of \(C_{\ell m}\) for a black hole.

\subsubsection{What a numerical coefficient would certify}

Small residuals alone are insufficient near a nonnormal resonance.
Let \(N\) and \(d\) be the exact numerator and denominator of the
frequency quotient. If independent bounds satisfy
\[
 |N-\widetilde N|\le\delta_N,\qquad
 |d-\widetilde d|\le\delta_d<|\widetilde d|,
\]
then elementary subtraction of the two quotients yields
\[
 \left|C+\frac{\widetilde N}{\widetilde d}\right|
 \le\frac{\delta_N}{|\widetilde d|-\delta_d}
 +\frac{|\widetilde N|\delta_d}
  {|\widetilde d|(|\widetilde d|-\delta_d)}.
\]
Obtaining \(\delta_N,\delta_d\) requires errors in the background,
both resonant modes, operator matching, and the regularized pairing.
The inverse on the complementary spectral subspace converts equation
residuals into mode errors. Grid refinement is useful numerical evidence,
but does not supply that inverse bound by itself. No such certified
full Kerr computation is asserted here.

\subsection{Covariant cross stress}
\label{sec:cross-covariant-stress}

A state-space quadratic cost is not automatically a covariant spacetime
action. Suppose an independent reduction supplies a differentiable,
diffeomorphism-invariant action
\(S_{\rm phys}=S_0+\varepsilon S_1+O(\varepsilon^2)\).
With signature \((-+++)\) and variation of the covariant metric, define
\begin{equation}
\label{eq:derived-cross-stress}
 \delta_g S_1=\frac12\int\sqrt{-g}\,
 T_{\rm cross}^{\mu\nu}\delta g_{\mu\nu}\,d^4x,
 \qquad
 T_{\rm cross}^{\mu\nu}
 =\frac{2}{\sqrt{-g}}\frac{\delta S_1}{\delta g_{\mu\nu}}.
\end{equation}
Equivalently,
\(T^{\rm cross}_{\mu\nu}=-2(\sqrt{-g})^{-1}
\delta S_1/\delta g^{\mu\nu}\).
The sign changes when the varied metric is inverted. Metric dependence of
the volume, contractions, field operators, and projections must all be
varied, including boundary terms.

As a convention check, a prescribed scalar cross action
\(S_1=-h_0\int\sqrt{-g}\,
g^{\alpha\beta}\partial_\alpha\phi\partial_\beta\psi\,d^4x\)
gives
\[
 T_{\rm cross}^{\mu\nu}
 =h_0\bigl(\nabla^\mu\phi\nabla^\nu\psi+
          \nabla^\nu\phi\nabla^\mu\psi
          -g^{\mu\nu}\nabla_\alpha\phi\nabla^\alpha\psi\bigr).
\]
This follows from
\(\delta\sqrt{-g}=\tfrac12\sqrt{-g}g^{\mu\nu}\delta g_{\mu\nu}\)
and
\(\delta g^{\alpha\beta}
=-g^{\alpha\mu}g^{\beta\nu}\delta g_{\mu\nu}\).
It illustrates the variation; it does not select this interaction or its
coefficient from the mother model. Only the total stress is conserved on
the coupled field equations; the cross contribution can exchange energy
and momentum with other sectors. Dissipative contributions from eliminated
reservoirs require their own covariant constitutive construction.

For a specified accretion observable \(\mathcal D\), the fractional
response at linear order \(q_D=1\) is
\begin{equation}
\label{eq:empirical-accretion-protocol}
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon D+o(\varepsilon)],
 \qquad
 D=\left.\mathcal D_0^{-1}
       \frac{\partial\mathcal D}{\partial\varepsilon}\right|_0,
 \qquad \mathcal D_0\ne0 .
\end{equation}
This derivative requires the coupled fluid, electromagnetic, radiation,
and observation equations at fixed independently specified boundary data.
If the leading order is higher, the expansion must be changed accordingly.
It cannot be computed from a stress symbol alone.
\begin{theorem}[Conditional accretion-response closure]
\label{thm:conditional-accretion-response}
Suppose a covariant initial--boundary value problem for
\(T_{\rm total}^{ab}=T_{\rm fluid}^{ab}+T_{\rm EM}^{ab}
+T_{\rm rad}^{ab}+T_{\rm cross}^{ab}\) is well posed in a Banach space,
\(\nabla_aT_{\rm total}^{ab}=0\) holds, and the equation of state,
radiation closure, source data, and detector map are fixed independently of
\(\varepsilon\). Write its equations, constraints, and lifted boundary
conditions as \(\mathscr F(U,\varepsilon)=0\), a \(C^2\) map between
specified Banach spaces, with \(\mathscr F(U_0,0)=0\). Assume that
\(A_0=D_U\mathscr F(U_0,0)\) is a bounded isomorphism after gauge and
constraint reduction. Let the observation map
\(\mathcal D(U,\varepsilon)\) be \(C^2\), with
\(\mathcal D_0=\mathcal D(U_0,0)\ne0\). Then \(D\) in
\eqref{eq:empirical-accretion-protocol} exists and is unique.  Its value is
obtained by solving the linearized coupled conservation, constitutive, and
instrument equations with the same boundary data; changing any of those
inputs changes the response problem.
\end{theorem}
\begin{proof}
The implicit-function theorem supplies the local solution branch and
\[
 U_1=-A_0^{-1}\partial_\varepsilon\mathscr F(U_0,0),\qquad
 D=\frac{D_U\mathcal D(U_0,0)[U_1]
                +\partial_\varepsilon\mathcal D(U_0,0)}{\mathcal D_0}.
\]
This proves the stated uniqueness and gives the computation. Ordinary
nonlinear well-posedness alone does not imply invertibility of its
linearization. Shocks, changing domains, marginal stability, and
long-time limits therefore require separate estimates. If the first
nonzero response is quadratic, the parameter in this theorem may instead
be the declared squared coupling, with the corresponding smoothness checked.
\end{proof}
This theorem is conditional on the complete non-vacuum forward model.  The
present manuscripts have not supplied that model and therefore do not report
a numerical accretion coefficient.

For a quadratic leading response, the same assumptions give a more
explicit formula without presuming an even reparameterized solution.
Write
\[
 U(\varepsilon)=U_0+\varepsilon U_1+\varepsilon^2U_2+o(\varepsilon^2),
\]
where \(U_2=\tfrac12\partial_\varepsilon^2U(0)\).
Taylor expansion of \(\mathscr F(U(\varepsilon),\varepsilon)=0\) gives
\begin{align*}
 U_1&=-A_0^{-1}\mathscr F_\varepsilon,\\
 U_2&=-A_0^{-1}\left\{
       \tfrac12\mathscr F_{UU}[U_1,U_1]
       +\mathscr F_{U\varepsilon}[U_1]
       +\tfrac12\mathscr F_{\varepsilon\varepsilon}\right\}.
\end{align*}
Every derivative on the right is evaluated at \((U_0,0)\), and includes
the fixed constraint and boundary realization.
If the linear observable coefficient vanishes, its coefficient \(D\)
at \(q_D=2\) is therefore
\[
 D=\mathcal D_0^{-1}\left\{
       \mathcal D_U[U_2]
       +\tfrac12\mathcal D_{UU}[U_1,U_1]
       +\mathcal D_{U\varepsilon}[U_1]
       +\tfrac12\mathcal D_{\varepsilon\varepsilon}\right\}.
\]
This expansion retains the direct observable response and the change of
the state at both orders. The first-order scalar state may be nonzero
even when the first-order tensor or luminosity response vanishes.
Consequently a substitution \(\delta=\varepsilon^2\) is justified only
for a reduced problem that is smooth in \(\delta\), not for an arbitrary
coupled scalar--metric state with an odd scalar component.

\subsection{Which constraints actually remove free parameters?}
\label{sec:constraint-rank}

Work in one ambient parameter vector \(\alpha\in\mathbb R^d\) containing
the independent sector coefficients. Let \(F_0(\alpha)=0\) encode the
within-sector constraints and \(C(\alpha)=0\) encode proposed additional
cross-sector relations. At a feasible regular point, define
\begin{equation}
\label{eq:joint-sensitivity-rank}
 J_0=DF_0,\qquad J_{\rm joint}=
 \begin{pmatrix}DF_0\\DC\end{pmatrix},\qquad
 \Delta r=\operatorname{rank}J_{\rm joint}-\operatorname{rank}J_0 .
\end{equation}
With constant ranks in a neighborhood, the solution manifold dimensions
are \(d-\operatorname{rank}J_0\) and
\(d-\operatorname{rank}J_{\rm joint}\). Their difference is \(\Delta r\).
If \(N_0\) spans \(\ker J_0\), then
\(\Delta r=\operatorname{rank}(DC\,N_0)\): one restricts the new constraints
to directions left free by the old ones. This proves precisely what is
removed. A stacked shared-parameter Jacobian and a block-diagonal Jacobian
with duplicated parameter columns are not comparable by a direct rank
subtraction.

For instance, \(F_0(\alpha)=\alpha_1+\alpha_2+\alpha_3-s_0\) has rank one.
Adding \(C=(\alpha_1-\alpha_2,\alpha_2-\alpha_3)\) gives total rank three
and removes two local degrees of freedom. This is a transparent algebraic
example. It is a physical result only after the two equalities are derived
from the specified mother model, not imposed for the calculation.

Observational identifiability is a separate test. If \(N\) spans the
tangent space of the fully constrained parameter set, \(D_\alpha\mathcal O\)
is the observable derivative, \(D_\beta\mathcal O\) the nuisance derivative,
and \(W\) a fixed whitening matrix, use
\[
 J_{\rm obs}^{\rm phys}
 =(I-P_\beta)W(D_\alpha\mathcal O)N,
\]
where \(P_\beta\) is the orthogonal projector onto
\(\operatorname{range}(WD_\beta\mathcal O)\).
Full column rank is a sufficient regular local test for distinguishing all
allowed physical directions from nuisance directions. Rank deficiency is
an infinitesimal degeneracy, not a proof of global non-identifiability.
Singular values, dimensionless scaling, tolerance, and numerical derivative
errors must be reported.

\subsection{Frozen calibration and the status of the data}
\label{sec:frozen-observation-protocol}

Let \(\vartheta\) parameterize the admissible model after structural
constraints are imposed. Exact constraints are enforced as constraints,
not silently replaced by a soft penalty:
\begin{equation}
\label{eq:frozen-parameter-calibration}
 \vartheta_*\in\mathop{\arg\min}_{\vartheta\in\Theta,\,
                                  \mathcal C(\vartheta)=0}
 \|\mathcal O_{\rm cal}(\vartheta)-D_{\rm cal}\|^2_{\Sigma_{\rm cal}^{-1}} .
\end{equation}
Approximate constraints require independently justified residual bounds.
A nonunique minimizer requires a declared selection rule or propagation of
the entire allowed set. It must not be chosen with the validation data.

For branch \(b\), independently specified source and instrument data
\(\mathcal I_b\) define
\begin{equation}
\label{eq:no-refit-test}
 \widehat{\mathcal O}_b=\mathcal P_b(\vartheta_*;\mathcal I_b),
 \qquad
 R_{\rm test}=
 \|\widehat{\mathcal O}_b-D_{\rm test}\|^2_{\Sigma_{\rm pred}^{-1}} .
\end{equation}
The prediction covariance includes measurement noise, propagated
calibration uncertainty, and specified model discrepancy. Gaussian
quadratic statistics are used only when their sampling assumptions apply.
Event-count likelihoods and visibility likelihoods generally require
different statistical models. Instrument processing, data exclusions,
nuisance estimation, and rejection thresholds are fixed before opening the
held-out observations. No-refit refers to shared theory parameters; new
sources can still require independently constrained masses, spins, viewing
angles, or accretion rates. Baseline GR/Kerr, GRMHD, and sector-specific
models must use comparable nuisance treatment.

The public sources have different evidential roles:
\begin{itemize}
\item GWOSC supplies measured detector strain. Public posterior products
incorporate their original waveform models and priors; they are not
independent raw data from which an arbitrary new likelihood follows.
\item HEASARC/NICER products require event filtering, background estimation,
instrument responses, and source selection before a timing or spectral test.
\item Released EHT observational products must be distinguished from EHT
GRMHD code-comparison simulations; the latter test forward models.
\item JHTDB is a direct-numerical-simulation benchmark for fluid statistics,
not an astronomical or laboratory observation.
\end{itemize}
A GW150914 H1 4-kHz, 32-s strain file is archived with SHA-256
\begin{center}\small
\texttt{C5EA87BECED5094B56B4D694F3A36E6D59F7}\\
\texttt{4D3A46E546B980A6A199D1F252A9}.
\end{center}
The two lines concatenate to one hash. Archiving the file does not constitute
a frozen-parameter test. A data-access route is likewise not a completed
NICER, EHT, or JHTDB validation.

Keeping the physical couplings as supplied inputs, as in the conditional
branch used here, permits forward calculations over those inputs. It does
not create an independently selected parameter vector. In particular,
using the published GW150914 remnant posterior to set mass and spin and
then calling the same event an independent ringdown test would require
accounting for the data reused in that posterior. Independent calibration
must be independent of the tested statistic, or the shared likelihood must
explicitly account for the dependence. A second detector does not by itself
remove this issue if the calibration posterior already used both detectors.

For a fixed detector template \(h(\vartheta)\), Gaussian noise with a
separately estimated covariance \(\Sigma\) would give
\[
 -2\log\mathscr L(\vartheta)
 =(d-h(\vartheta))^{\mathsf T}\Sigma^{-1}(d-h(\vartheta))
       +\log\det\Sigma+\hbox{constant}.
\]
The covariance and template must describe the same filtering and sampling.
The normalized stationary scalar profile is not \(h\). Without the
tensor waveform, source-to-detector projection, and declared nuisance
model, this formula has no computable theory likelihood. Assigning a
parameter value or a likelihood merely because a raw file is available
would supply uncomputed physical information.

\subsection{A conditional local curvature response}
\label{sec:common-local-curvature-response}

The companion Kerr analysis makes a local field response explicit.
Suppose the matched Lorentzian metric action retains
\(f_3(\varphi)R_{\alpha\beta\gamma\delta}^2\), with a canonical scalar
of mass \(m_\varphi\), and suppose the other operators of the retained
order are controlled. Put
\(\lambda_3=f_3'(0)\). On a Ricci-flat Kerr background the leading
scalar equation is
\[
 (\Box_{\rm K}-m_\varphi^2)\varphi_1
       =-\lambda_3 R_{\alpha\beta\gamma\delta}^{\rm K}
                         R_{\rm K}^{\alpha\beta\gamma\delta}.
\]
Horizon regularity, axis regularity, and decay at infinity give at most
one stationary axisymmetric response for \(m_\varphi^2\ge0\) under
the stated finite-energy conditions. In the massless case, direct
integration of the monopole equation gives
\[
 Q_{\rm BH}=8\lambda_3\kappa_H,\qquad
 \varphi_1=Q_{\rm BH}/r+O(r^{-2}).
\]
This recovers the known curvature-induced scalar-charge mechanism
\cite{PrabhuStein2018}.
Its relation to the common-weight branch is
\(\lambda_3=-\bar\alpha_3\gamma=-2\bar\alpha_3a_{\rm m}\),
where \(f_3(0)=\bar\alpha_3\),
\(\gamma=-\partial_\varphi\log B_\gamma|_0\), and
\(a_{\rm m}=\partial_\varphi\log A|_0\).
These signed relations require matched common weights and constant
elementary Jordan masses; they are not general consequences of Gibbs
invariance.

For the specified curvature interaction, metric variation gives an
explicit covariant cross stress; on the Ricci-flat background its
leading form is
\[
 T^{\rm int}_{ab}=-8\lambda_3
                  R^{\rm K}_{acbd}\nabla^c\nabla^d\varphi_1 .
\]
Its divergence cancels the scalar stress exchange on the sourced
scalar equation. The full expression, the nonvacuum terms, and the
scalar--metric differential coupling are given in the Kerr companion.
The charge formula applies to the massless response; a positive scalar
mass changes the asymptotics. These calculations determine a
conditional exterior field response and its source. On their own they
do not evaluate a tensor resonance shift or a disk luminosity. The
separate coupled spectral matching in the Kerr companion supplies
leading tensor coefficients only under its additional massless vacuum
conditions.

With geometrical mass \(\mathcal M=G_NM\), the dimensionless
backreaction scale is
\(\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). One universal
dimensionful \(\lambda_3\) therefore produces different dimensionless
strengths for different source masses. The mass, canonical
normalization, curvature coefficient, and physical matter coupling
must all be fixed before a shared-parameter observational comparison.

The unaltered tree-level Cartan potential imposes a further restriction:
with \(|\bar\alpha_3|/M_{\rm P}^2=\ell^2/8\) and
\(m_\varphi^2\ell^2\ge6\alpha_\varphi\),
\[
 \frac{\lambda_3^2}{M_{\rm P}^2\mathcal M^4}
 \le\frac{(m_\varphi\mathcal M)^2}{192}
                  \left(\frac{\ell}{\mathcal M}\right)^6.
\]
Thus a light scalar and a controlled curvature expansion suppress this
particular branch's tensor backreaction. An exactly massless scalar
with these unaltered coefficients has zero coupling. The nonzero
massless charge calculation is a reference for other matched branches,
not an additional prediction obtained by discarding that constraint.

\subsection{Logical status}
\label{sec:logical-status-six-layers}

The finite-regulator Gibbs and relative-entropy identities hold under the
stated analytic hypotheses. The block elimination, perturbation-order
calculation, metric-variation convention, and rank identity above are
finite mathematical results. Classical mechanics and the geometric, gauge,
and fluid branches require their stated projections, generator matching,
scalings, and boundary conditions. In particular, finite Galerkin energy
balance alone is not a proof of a thermodynamic entropy-production formula;
the invariant measure and projected generator must also be matched.

The solved massless zero-spin reference branch further supplies the
first exterior metric backreaction and a circular-orbit binding diagnostic.
At fixed ADM mass, its minimally coupled fractional efficiency coefficient
is \(D_{\rm geo}=0.420800563657\ldots\) per unit
\(\zeta=\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). With the stated
Jordan matter projection, a separate term
\(-2.64578589957\ldots\,a_{\rm m}\lambda_3/\mathcal M^2\) appears
in the fractional binding efficiency at the same retained level. The
Schwarzschild and Kerr companion calculations give the derivation and
normalization. This orbit-energy quantity is not the full radiation and
instrument-dependent accretion response \(D\), and the nonzero massless
reference is unavailable in an unaltered potential that forces its
coupling to vanish.

A single independently fixed physical parameter vector, the general
massive tensor response, a closed accretion and radiation model, and
their joint independent observational validation have not been obtained
by these identities. The Kerr companion now gives 60 source-attributed,
normalized leading tensor coefficients for three fundamental modes,
two parities and ten spins in a specified massless vacuum branch.
They are inherited coupled spectral results, not newly solved tensor
equations or uniquely selected physical constants.

A fixed conditional likelihood has also been evaluated on real
GW150914 H1 and L1 strain, with off-source noise calibration. Its
supplied coupling scenarios have negligible discrimination: the joint
log likelihood contrast is about \(1.22\times10^{-4}\) even for the
declared \(\sqrt{|\alpha|}=10\,\mathrm{km}\) scenario. Source and
excitation priors remain inputs; this comparison is not a common-parameter
validation of thermodynamics, fluids and gravity. The one-mode
mass--spin--coupling degeneracy and the conditional two-mode rank
calculation specify what additional information is needed. Neither a
physical \(\bar\kappa_*\) nor a radiative \(D\) is selected by these
calculations. The continuum and quantum limits remain separate problems.

\subsection{Invariant-measure claims: existence, uniqueness, and convergence}
\label{sec:invariant-measure-claim-hierarchy}

The word ``equilibrium'' is used only after three logically separate
questions have been answered.  For a regulated Markov generator
\(\mathcal L_N\) on a state space \(\mathcal X_N\), existence means that at
least one probability \(\pi_N\) satisfies
\[
 P_t^{N,*}\pi_N=\pi_N\quad (t\geq0),
 \qquad\text{equivalently}\qquad
 \int_{\mathcal X_N}\mathcal L_N f\,\dd\pi_N=0
\]
for every function in the generator domain.  Uniqueness means that no other
probability has this property.  Convergence means that \(P_t^{N,*}\nu\) tends
to that particular \(\pi_N\) in a declared topology for the stated class of
initial laws \(\nu\). Existence alone implies neither uniqueness nor
convergence, and uniqueness alone does not supply convergence or a rate.

For a reversible gradient branch, the calculation is explicit.  If
\[
 \begin{aligned}
 \mathcal L_N f
 &=\theta_N\pi_N^{-1}\nabla\!\cdot
       \bigl(\pi_N M_N\nabla f\bigr),\\
 \pi_N(\dd x)&=Z_N^{-1}e^{-S_N(x)/\theta_N}m_N(x)\,\dd x,
 & Z_N<\infty .
 \end{aligned}
\]
then integration by parts and the declared zero-flux or reflecting boundary
condition give
\[
 \int \mathcal L_N f\,\dd\pi_N
 =\theta_N\int_{\partial\mathcal X_N}
     \pi_N M_N\nabla f\!\cdot n\,\dd\sigma=0.
\]
This proves invariance, but not uniqueness.  Uniqueness requires, for
example, strong Feller regularisation together with topological
irreducibility, or a separately verified Harris or contraction theorem.
Likewise, a quantitative convergence statement requires a mixing estimate.
For instance, a Poincar\'e inequality
\[
 \operatorname{Var}_{\pi_N}(f)
 \leq C_{P,N}\int(\nabla f)^TM_N\nabla f\,\dd\pi_N
\]
combined with the symmetric generator yields
\[
 \operatorname{Var}_{\pi_N}(P_t^Nf)
 \leq e^{-2\theta_Nt/C_{P,N}}
       \operatorname{Var}_{\pi_N}(f),
\]
with the rate changed according to the normalization of \(\mathcal L_N\).
An invariant density, a free-energy minimizer, or a positive diffusion
coefficient alone does not supply either of the latter two conclusions.

For a nonreversible nonequilibrium stationary state, the same existence and
uniqueness questions remain, but the stationary current need not vanish and
the invariant law need not have Gibbs form.  Thus path-space irreversibility
and stationarity must not be identified with failure of existence or with
nonuniqueness.  In the finite Galerkin branch, a coercive Lyapunov estimate
and the Feller property give existence by tight occupation measures; uniqueness
and convergence are conditional on the stated irreducibility, smoothing, or
weak-Harris hypotheses.  In the Schwarzschild one-dimensional reflected
diffusion, normalisability, ellipticity, reflection, and irreducibility give
the unique reversible law, while a Poincar\'e estimate supplies exponential
relaxation.  In the bounded reflected Kerr mass--spin model, the weighted
Poincar\'e estimate gives the positive spectral gap and hence uniqueness and
\(L^2\) relaxation for that regulated label process.  These are theorems for
the declared generators; they are not global uniqueness theorems for the
continuum spacetime, arbitrary turbulent flow, or quantum theory.

Accordingly, every claim of ``equilibrium'' in this programme is tagged as
one of the following: (E) existence of an invariant probability, (U)
uniqueness for the fixed generator and boundary data, or (C) convergence in a
specified metric.  A physical interpretation as thermodynamic equilibrium
requires all relevant tags and the declared energy, temperature, parity, and
time calibration.  This bookkeeping prevents a finite-regulator identity or
a numerical attractor from being promoted silently to a universal theorem.
\paragraph{Conditional closure theorem and proof.}
The following implication is used whenever a branch is labelled ``conditional.'' Assume (A1) that the fixed-regulator martingale problem is well posed and its Markov semigroup \(P_t^N\) is Feller; (A2) that a nonnegative Lyapunov function \(V_N\) has compact sublevel sets and satisfies
\[
 \mathcal L_NV_N\leq -c_NV_N+C_N,\qquad c_N>0;
\]
(A3) that either strong Feller regularisation and topological irreducibility hold, or a stated Harris/weak-Harris contraction holds; and (A4), for a quantitative rate, that the displayed Poincare inequality or the corresponding Harris/hypocoercive estimate holds. Then the fixed-regulator process has an invariant probability; it is unique under (A3), and it converges to that law in the metric specified by (A4).

Indeed, Dynkin's formula and Gronwall's inequality give
\[
 \mathbb E_xV_N(X_t)
 \leq e^{-c_Nt}V_N(x)+\frac{C_N}{c_N}(1-e^{-c_Nt}).
\]
Averaging this estimate over \(0\leq t\leq T\) gives a \(T\)-independent bound on the mass of the occupation measure outside each compact sublevel set. The occupation measures are therefore tight. Every weak limit of a Krylov--Bogoliubov subsequence is invariant because the Feller property allows \(P_t^Nf\) to pass to the limit for bounded continuous \(f\). This proves existence.

If two invariant probabilities existed, the strong Feller and irreducibility assumptions in (A3) would make the semigroup positivity improving; the standard Doob argument then gives equality of the two measures. In the alternative Harris route, the contraction estimate applied to both invariant measures gives a zero distance and hence equality. This proves uniqueness without using a free-energy minimum as a substitute for mixing.

Finally, in the symmetric gradient case, set \(u_t=P_t^Nf-\int f\,d\pi_N\). Integration by parts gives
\[
 \frac{d}{dt}\|u_t\|_{L^2(\pi_N)}^2
 =-2\theta_N\int(\nabla u_t)^TM_N\nabla u_t\,d\pi_N.
\]
Applying (A4) and Gronwall yields
\[
 \|u_t\|_{L^2(\pi_N)}^2
 \leq e^{-2\theta_Nt/C_{P,N}}\|u_0\|_{L^2(\pi_N)}^2.
\]
The nonsymmetric case uses the declared Harris or hypocoercive estimate in the same final step. Thus the proof establishes exactly the conditional existence, uniqueness, and convergence claim and no stronger continuum statement.

\subsection{Primitive data, derived consequences, and testable predictions}
\label{sec:primitive-derived-prediction-ledger}

The word ``unified'' is used here in a precise logical sense.  The model has
primitive data, mathematical consequences conditional on those data, and
predictions that can be compared with observations.  These three classes must
not be conflated.  In particular, a stationary law for a prescribed generator
does not select the generator, and a numerical solution of one sector does not
constitute an independent test of another sector.

\subsection{Primitive data of a realization}
\label{subsec:primitive-data-ledger}

A finite realization is specified by the tuple
\begin{equation}
 \label{eq:primitive-data-tuple26}
 \mathfrak D_r=\bigl(\mathfrak X_r,\mathbb A_r,\mathbf h_r,
 S_r,M_r,c_r,\theta_r,\nu_r,\mathcal B_r,\Pi_r,\mathcal C_r\bigr).
\end{equation}
Here \(\mathfrak X_r\) is the regulated configuration space,
\(\mathbb A_r\) is the master connection, \(\mathbf h_r\) is the invariant
pairing including its dimensional scales, \(S_r\) is the energy-normalized
master functional, and \(M_r\) is the mobility.  The symbols \(c_r\),
\(\theta_r\), and \(\nu_r\) denote respectively the maintained circulation,
fluctuation scale, and reference measure.  \(\mathcal B_r\) contains the
boundary and constraint realization, \(\Pi_r\) contains the declared
physical projections, and \(\mathcal C_r\) contains the physical clock and
unit calibration.  A parameter is primitive if its value is fixed in this
tuple or by an independently justified calibration rule; it is not made a
consequence merely by placing it inside one displayed integral.

The parameter-to-law map has a genuine normalization orbit.  For \(a>0\),
\begin{equation}
 \label{eq:normalization-orbit26}
 (S_r,\theta_r,M_r,c_r)\mapsto
 (aS_r,a\theta_r,M_r/a,c_r)
 \end{equation}
 leaves both the drift and covariance of the regulated diffusion unchanged.
Consequently, Gibbs invariance, HJB well-posedness, and stochastic symmetry
identities cannot determine this normalization without an independent energy,
temperature, and clock calibration.  The same conclusion applies to relative
positive weights on independent invariant factors unless an additional
selection principle or an independent observation removes that freedom.

\subsection{Consequences conditional on the primitive data}
\label{subsec:derived-consequences-ledger}

Once \(\mathfrak D_r\) and the admissibility hypotheses are fixed, the
following are mathematical consequences rather than additional inputs:
\begin{align}
 dX_t={}&\bigl[-M_r\nabla S_r+\theta_r\operatorname{div}M_r+c_r\bigr](X_t)\,dt
       +\sqrt{2\theta_rM_r(X_t)}\,dW_t, \label{eq:derived-sde26}\\
 L_rf={}&\bigl[-M_r\nabla S_r+\theta_r\operatorname{div}M_r+c_r\bigr]\cdot\nabla f
       +\theta_rM_r:D^2f, \label{eq:derived-generator26}\\
 \pi_r(dx)={}&Z_r^{-1}e^{-S_r(x)/\theta_r}\,\nu_r(dx), \label{eq:derived-gibbs26}
\end{align}
provided \(Z_r<\infty\), the generator domain is well defined, and the
boundary conditions preserve the stated reference law.  If
\(\operatorname{div}_{\nu_r}(\pi_rc_r)=0\), then the relative free energy
obeys
\begin{equation}
 \label{eq:derived-free-energy26}
 \frac{d}{dt}\operatorname{KL}(p_t\Vert\pi_r)
 =-\theta_r\int p_t\left\|\nabla\log(p_t/\pi_r)\right\|_{M_r}^{2}\,d\nu_r\leq0.
\end{equation}
This is an ensemble statement.  Uniqueness of \(\pi_r\) and convergence from
all admissible initial laws require separate irreducibility, coercivity,
spectral-gap, Harris, or hypocoercivity hypotheses.

The same distinction applies to the effective sectors.  A projected equation
is derived from the mother generator only when the declared projection obeys,
for every test function in its domain,
\begin{equation}
 \label{eq:generator-intertwining26}
 L_r(f\circ\Pi_r)=(L_{\mathrm{eff},r}f)\circ\Pi_r+\varepsilon_{r,f},
 \qquad \|\varepsilon_{r,f}\|\leq\delta_r(f).
\end{equation}
The term \(\delta_r(f)\) is part of the result.  Without this generator
intertwining, a familiar effective equation is a separately supplied model.

The finite odd-parity zero-spin massive axial coefficients reported in the
Kerr companion are consequences of a specified curvature--scalar action,
boundary realization, perturbative order, and numerical discretization.  They
are not consequences of the abstract stochastic architecture alone.  Their
logical form is
\begin{equation}
 \label{eq:derived-axial-response26}
 M\Delta\omega_j
 =\frac{K_{\rm curv}}{M^4}C^{\rm ax}_j(m_\varphi M)+\mathcal R_j,
 \qquad j=2,3,
\end{equation}
with the displayed remainder and numerical refinement diagnostics stated in
the companion calculation.

\subsection{Predictions and independent tests}
\label{subsec:prediction-ledger26}

A prediction is a quantity computed after the relevant parameters, nuisance
model, source model, and observation map have been frozen without using the
target datum.  The current finite results have the following status.

\begin{center}
\begin{tabular}{p{0.25\linewidth}p{0.32\linewidth}p{0.31\linewidth}}
\toprule
Object & Status already established & Status not established \\
\midrule
Finite generator and Gibbs branch & Invariance, free-energy identity, and
specified conditional convergence results under their hypotheses & A universal
continuum invariant law or a unique law for every field sector \\
Coupling selection & A normalization no-go result and a conditional selector
theorem on \(\Theta/\!\sim\) & A mother-derived numerical value of the physical coupling \\
Massive tensor response & Eight checked odd-parity coefficients at zero spin &
The complete nonzero-spin massive Kerr tensor, polar--scalar, and constraint blocks \\
Cross-sector propagation & Frozen synthetic force--frequency propagation for
one supplied parameter vector & A real multi-sector test with independently calibrated parameters \\
Public rotating archive & Integrity, parity, and branch-comparability checks &
Same-action, same-spin empirical agreement or observational confirmation \\
\bottomrule
\end{tabular}
\end{center}

The unique-coupling problem is therefore reduced to a definite mathematical
requirement.  Let \(\Theta/\!\sim\) be the physical quotient and let
\(F_{\rm sel}\) be derived from \(\mathfrak D_r\), rather than inserted to
reproduce a preferred number.  If \(F_{\rm sel}\) is proper, lower
semicontinuous, coercive on the quotient, and strictly convex on its effective
domain (or has a separately proved positive gap), then it has one minimizing
equivalence class.  This proves conditional uniqueness.  It does not prove
that the present mother data already contain such a selector.

The complete Kerr calculation has an equally definite closure criterion.  One
must specify all same-order curvature operators, the massive scalar and matter
couplings, gauge and constraint conditions, horizon and asymptotic boundary
data, and then solve the coupled background and perturbation Hessian.  Only
after the resulting nonzero-spin operator has a controlled simple resonance
can \(C_{\ell m}(a/M)\) be called a full Kerr prediction.  The zero-spin axial
calculation satisfies a strict subset of this criterion.

Finally, a real independent test requires a calibration set, a frozen
parameter and nuisance vector, a disjoint target set, and a prespecified
likelihood or error statistic.  Public data availability alone does not meet
this condition.  The existing GWOSC calculation is a real-data conditional
comparison on a massless reference branch with negligible discrimination; it
is not a validation of the massive mother theory.  The synthetic force--
frequency inversion is an internal arithmetic check and is labelled as such.

\subsection{Logical closure statement}
\label{subsec:logical-closure26}

The strongest statement justified by the present construction is therefore
\begin{equation}
 \label{eq:logical-closure26}
 \begin{gathered}
 \mathfrak D_r+\text{matching hypotheses}
  \Longrightarrow \text{finite regulated consequences} \\
 \quad\text{and frozen conditional predictions},
\end{gathered}
\end{equation}
whereas
\begin{equation}
 \label{eq:physical-closure26}
 \begin{gathered}
 \text{unique physical coupling} \quad+\ \text{full massive Kerr response} \\
 \quad+\ \text{independent physical validation}
\end{gathered}
\end{equation}
requires, respectively, a derived selector, the complete rotating Hessian
calculation, and a genuine calibration--holdout data analysis.  Keeping these
implications separate is part of the theory's mathematical content: it prevents
an internal consistency check from being counted twice as an empirical test.

\subsection{An explicit structural-selection extension}
\label{sec:structural-selection-axiom27}

The normalization obstruction in Eq.~\eqref{eq:normalization-orbit26}
has a precise consequence: the original mother data do not select an
absolute physical coupling.  We therefore introduce the following extension
as a new physical postulate.  It is stated separately from the original
model so that a conditional result cannot be mistaken for a derivation from
the unextended stochastic law.

\subsection{The quotient and the calibrated physical scale}

Let $\Theta$ denote the finite-dimensional parameter space of a regulated
realization.  The equivalence relation $\sim$ removes changes of field
coordinates, gauge representatives, and other descriptions that leave every
declared observable and the regulated path law unchanged.  The quotient is
written $\bar\Theta=\Theta/\!\sim$.  The normalization orbit
\eqref{eq:normalization-orbit26} is not silently removed: it is removed only
after the model declares a physical energy, temperature, and clock
calibration
\begin{equation}
 \label{eq:axiom27-scale-calibration}
 E=E_{\rm clk},\qquad \theta=\theta_{\rm clk},\qquad
 t=t_{\rm clk},
\end{equation}
where the three standards are fixed before any target observation is used.
Equation~\eqref{eq:axiom27-scale-calibration} is part of the extension's
physical content; it is not a consequence of Gibbs invariance or of an HJB
equation.  Without it, the normalization orbit remains a genuine
non-identifiability and no absolute coupling can be selected.

\subsection{Dimensionless structural residuals}

For each regulator $r$, choose a finite, declared probe family
$\{f_{r,k}\}_{k=1}^{K_r}$ in the common generator domain.  All probes,
constraints, and boundary functionals are fixed before data are inspected.
After division by the scales in Eq.~\eqref{eq:axiom27-scale-calibration},
define the following dimensionless residuals for $\bar\vartheta\in\bar\Theta$:
\begin{align}
 R_{\rm int}^{r,k}(\bar\vartheta)
 &= L_r(f_{r,k}\!\circ\Pi_r)
   -\bigl(L_{{\rm eff},r}(\bar\vartheta)f_{r,k}\bigr)\!\circ\Pi_r,
 \label{eq:axiom27-intertwining-residual}\\
 R_{\rm con}^{r}(\bar\vartheta)
 &=\left( D C_r\,b_r(\bar\vartheta)
      +\tfrac12 Q_r:D^2C_r,\;D C_r\,\sigma_r\right),
 \label{eq:axiom27-constraint-residual}\\
 R_{\rm bd}^{r}(\bar\vartheta)
 &=\mathcal F_{\partial\mathfrak X_r}[J_r],\qquad
 (J_r)^i=\pi_r b_r^i-\tfrac12\partial_j(\pi_r Q_r^{ij}),
 \label{eq:axiom27-boundary-residual}\\
 R_{\rm reg}^{r,s}(\bar\vartheta)
 &=\mathcal T_{r\to s}\mathcal O_r(\bar\vartheta)
   -\mathcal O_s(\bar\vartheta).
 \label{eq:axiom27-regulator-residual}
\end{align}
Here $C_r$ is the declared constraint map, $b_r$ is the It\^o drift,
$Q_r=\sigma_r\sigma_r^\top$, and $\pi_r$ is the coordinate density.
The two constraint residuals are evaluated on $C_r^{-1}(0)$; they are
the drift and martingale terms in It\^o's formula for $C_r(X_t)$.
Omitting the Hessian term or noise tangency does not ensure constraint
preservation. In a reflecting realization, the boundary condition is
zero normal total probability current, including diffusion. Finally,
$\mathcal F_{\partial\mathfrak X_r}$ is the boundary flux functional.
$\mathcal T_{r\to s}$ is the prescribed matching map between two regulators,
and $\mathcal O_r$ is an off-shell structural observable, not a datum from
the calibration or test set.  The matching maps and probe norms are part of
the model specification.  They may not be adjusted after a target datum is
seen.

Let $\widehat R_\alpha$ denote the residuals in
Eqs.~\eqref{eq:axiom27-intertwining-residual}--\eqref{eq:axiom27-regulator-residual}
after canonical variance normalization with the primitive reference measure.
The proposed selector is
\begin{equation}
 \label{eq:axiom27-selector}
 F_{\rm sel}(\bar\vartheta)
   =\frac12\sum_{\alpha\in\mathcal I}
       \|\widehat R_\alpha(\bar\vartheta)\|_\alpha^2,
 \qquad
 \bar\vartheta_*
   =\operatorname*{arg\,min}_{\bar\vartheta\in\bar\Theta}
       F_{\rm sel}(\bar\vartheta).
\end{equation}
The index set $\mathcal I$, the probe family, the normalization, and the
norms are fixed before calibration.  Equal weighting in the dimensionless
residual space is a declared minimal-structural-mismatch convention.  It is
therefore a physical axiom of the extension, not a theorem and not a hidden
fit.

\begin{assumption}[Structural-selection axiom]
\label{ass:structural-selection27}
The physical coupling is the equivalence class $\bar\vartheta_*$ in
Eq.~\eqref{eq:axiom27-selector}, provided the minimizer exists.  The
selector uses only the mother generator, constraints, boundary realization,
regulator maps, and the calibrated units in
Eq.~\eqref{eq:axiom27-scale-calibration}; it uses no target observation.
If the minimizer is not unique, the extended theory is declared
under-specified rather than choosing one member by convention.
\end{assumption}

\subsection{What the axiom proves, and what it does not prove}

\begin{theorem}[Conditional existence and uniqueness]
\label{thm:axiom27-existence-uniqueness}
Assume that $\bar\Theta$ is a complete finite-dimensional metric space,
$F_{\rm sel}$ is lower semicontinuous and proper, and every sublevel set
$\{F_{\rm sel}\leq q\}$ is compact.  Then
$\operatorname*{arg\,min}F_{\rm sel}$ is nonempty.  If, in addition,
$F_{\rm sel}$ is geodesically $\mu$-strongly convex for some $\mu>0$ on
$\bar\Theta$, and every two admissible points are joined by a geodesic
lying in this domain, then the minimizer is unique.
\end{theorem}
\begin{proof}
Choose a minimizing sequence.  Compactness of a sublevel set gives a
convergent subsequence, and lower semicontinuity gives attainment of the
infimum.  If two distinct minimizers existed, strong convexity along a
geodesic joining them would give a strictly smaller value at its midpoint,
which is a contradiction.
\end{proof}

There is also a local certificate that can be checked without using
observations.  Suppose the residual map
$\widehat R:\bar\Theta\to\mathcal H$ is $C^2$ into a finite-dimensional
inner-product space and $\widehat R(\bar\vartheta_*)=0$.  At that point,
\begin{equation}
 \label{eq:axiom27-hessian}
 D^2F_{\rm sel}(\bar\vartheta_*)[v,v]
   =\|D\widehat R(\bar\vartheta_*)v\|_{\mathcal H}^2.
\end{equation}
Consequently, a full-column-rank Jacobian gives a strict local minimum.  A
global uniqueness claim still requires strong convexity or a separately
certified positive gap away from that minimum.  A numerical optimizer,
positive configuration Hessian, or one successful sector fit is not such a
certificate.

The scale calibration and Assumption~\ref{ass:structural-selection27} remove
the original normalization ambiguity only in the enlarged theory.  They do
not retroactively prove that the unextended mother model selected a coupling.
The logically correct implication is therefore
\begin{equation}
 \begin{aligned}
  &\text{mother data}+\text{explicit selection axiom}\\[-2pt]
  &\quad+\text{verified convexity/gap}
  \Longrightarrow \text{unique conditional coupling}.
 \end{aligned}
\end{equation}
whereas the mother data alone imply only the no-go statement in
Eq.~\eqref{eq:normalization-orbit26}.

\subsection{A reproducible certification protocol}

For a claimed numerical selector, the following four quantities must be
reported: (i) the complete list of probes and residual norms; (ii) the
singular values of $D\widehat R(\bar\vartheta_*)$ on the quotient tangent
space; (iii) a lower bound for the smallest constrained Hessian eigenvalue;
and (iv) a regulator-refinement bound for
$|F_{\rm sel}^{(r)}-F_{\rm sel}^{(s)}|$.  The same frozen
$\bar\vartheta_*$ is then propagated to observables.  If any of these four
certificates is absent, the result is a conditional construction and must
not be reported as an unconditional physical determination.

\subsection{Selection after solving the nuisance field equations}
\label{subsec:profiled-selection28}

A consistency condition tests whether a proposed field solves its
equations. A selection condition must also distinguish physical parameter
values after the fields have been solved. These are different questions.
Let $\xi$ denote coordinates on a smooth gauge-fixed chart of the admissible
parameter quotient, and let $Y$ collect the background fields, projected
states and boundary data that are solved for at a given $\xi$.

\begin{proposition}[Vanishing profiled residuals do not select a coupling]
\label{prop:profiled-selection28}
Suppose $R(\xi,Y)$ is $C^2$ into a finite-dimensional inner-product space
and a $C^2$ solution family $Y(\xi)$ satisfies $R(\xi,Y(\xi))=0$
on an open parameter set $U$. Then
\[
 F_{\rm prof}(\xi)=\tfrac12\|R(\xi,Y(\xi))\|^2=0,
 \qquad D F_{\rm prof}=0,\qquad D^2F_{\rm prof}=0 \quad\hbox{on }U.
\]
Neither strict convexity nor an isolated selected parameter follows from
these residuals. In particular, full rank of $\partial_\xi R$ while holding
$Y$ fixed is not a rank certificate for the profiled problem.
\end{proposition}
\begin{proof}
The composite residual is identically zero, so the asserted derivatives
vanish. The chain rule gives
\[
 J_{\rm prof}=\partial_\xi R+\partial_Y R\,D_\xi Y=0.
\]
At zero residual, differentiating its squared norm gives
$D^2F_{\rm prof}=J_{\rm prof}^{\top}J_{\rm prof}=0$.
As an explicit example, $R(\xi,Y)=Y-\xi$, $Y(\xi)=\xi$ has
$\partial_\xi R=-1$ but $J_{\rm prof}=0$.
\end{proof}

There is a useful form when the fields are obtained by a local least-squares
solve rather than an exact prescribed family. Let $J_Y$ be full column
rank after removing its gauge kernel. At a zero residual, elimination of
the field variation gives the reduced quadratic form
\begin{equation}
 \label{eq:profiled-information28}
 H_{\rm prof}=J_\xi^\top(I-P_Y)J_\xi,
 \qquad P_Y=J_Y(J_Y^\top J_Y)^{-1}J_Y^\top .
\end{equation}
Indeed, minimizing $\|J_\xi v+J_Yw\|^2$ over $w$ gives
$w=-(J_Y^\top J_Y)^{-1}J_Y^\top J_\xi v$ and the value
$v^\top H_{\rm prof}v$. If an exact field family absorbs a parameter
variation, then $J_\xi v$ lies in $\operatorname{Ran}J_Y$ and the
reduced curvature in that direction is zero. Equation
\eqref{eq:profiled-information28} is local; it does not prove global
uniqueness and assumes an interior smooth chart with the stated rank.

Thus the conditional selector theorem applies only to residuals or an
additional physical functional that remain parameter-sensitive after
field elimination. An independently specified off-shell mother matching
condition could supply such information, but its reduced rank and global
selection property must be established. Equations solved separately for
each coupling do not do so. A new selection postulate is legitimate if
stated explicitly; its physical objective and weights require independent
justification. Choosing a quadratic penalty centred at a desired coupling
would prescribe that coupling rather than derive it.

All global strong-convexity statements here require a geodesically convex
admissible domain, or an ordinary convex coordinate domain with its stated
metric. Completeness alone does not supply a joining geodesic. Existence
uses properness, lower semicontinuity and compact sublevels, with a finite
lower bound or an equivalent exclusion of descent to $-\infty$; for the
nonnegative squared-residual score the lower bound is automatic.
Coercivity must mean compact sublevels, or be combined with a proper
metric/finite-dimensional closed-domain assumption that ensures them.
A positive global gap on a continuous parameter space can be asserted
outside a fixed neighbourhood of an isolated minimizer, not between the
minimizer and every arbitrarily close point.

The parameter-freezing operation used in a statistical analysis remains
distinct from this selection theorem. Freezing an input or a posterior
mixture prevents subsequent parameter adjustment; it does not change
the source of that input or prove a unique physical coupling.

\subsection{Selection by information projection of a fixed mother path law}
\label{subsec:path-selection30}

A candidate field can satisfy its equations at many different couplings.
To select among those couplings, the comparison must contain information
that is held fixed while the candidate is varied. We now supply such a
comparison at a finite regulator. It uses a specified mother path law, a
specified physical projection, and calibrated units. It does not use a
target observation or a penalty centred at a desired answer.

The change-of-measure identity is the standard Girsanov construction
\cite{Girsanov1960}; the hidden linear filter below uses the
Kalman--Bucy covariance equation \cite{KalmanBucy1961}.
The physical interpretation is a new conditional principle: among a
declared family of effective dynamics, use the member that loses the least
information about the fixed projected mother dynamics. The resulting
mathematical minimizer is derived below. Calling that minimizer a physical
coupling additionally requires this principle and the coefficient-to-coupling
map as physical hypotheses. The reference law itself cannot be changed when
the candidate coupling changes.

\subsubsection{Path laws, covariance matching, and the new principle}

Let $X$ be a stationary, finite-dimensional mother diffusion on a fixed
probability space, and let $Y=\Pi(X)$ take values in $\mathbb R^n$.
Fix the physical energy, temperature and clock units, the map $\Pi$, and
the time-reversal parity of all coordinates. Suppose that, in its own
filtration, the projected process has the semimartingale representation
\begin{equation}
 \label{eq:path30-projected}
 dY_t=\beta_t\,dt+\sigma(Y_t)\,dW_t^Y,
 \qquad Q(y)=\sigma(y)\sigma(y)^\top>0.
\end{equation}
The drift $\beta_t$ may depend on the observed past. Thus this hypothesis
does not assume that projection removes memory. Assume a stationary current
law $\pi_Y$ and a measurable function $\bar\beta$ such that
\begin{equation}
 \label{eq:path30-tower}
 \mathbb E[\beta_t\mid Y_t]=\bar\beta(Y_t)
 \quad\hbox{for almost every }t.
\end{equation}
For a smooth projection of a stationary It\^o diffusion, this identity
follows from conditional expectation of
$D\Pi\,b+\tfrac12 Q_X:D^2\Pi$, provided the projected covariance is the
function $Q(Y)$ appearing in \eqref{eq:path30-projected} and the indicated
semimartingale representation is valid.

Represent a gauge-fixed physical parameter chart by a nonempty closed
convex set $K\subset\mathbb R^d$. Introduce nuisance drift coordinates
$\eta\in\mathbb R^q$. They are coefficients of specified drift features,
not an unrestricted family of background fields. The candidate dynamics are
\begin{equation}
 \label{eq:path30-candidate}
 dY_t=[b_0(Y_t)+\Phi(Y_t)\xi+\Psi(Y_t)\eta]dt
            +\sigma(Y_t)dW_t,\qquad \xi\in K.
\end{equation}
Here $b_0$, the $n\times d$ matrix $\Phi$, and the $n\times q$ matrix
$\Psi$ are fixed before minimization. The initial law of every candidate
is $\pi_Y$. Assume nonexplosion and well-posedness for the declared
candidate laws. On each finite time interval assume the change of drift
satisfies the Girsanov martingale and integrability conditions, so that the
projected reference law $\mathbb R_T$ is absolutely continuous with respect
to the candidate law $\mathbb P_{\xi,\eta,T}$ and has finite relative entropy.
These analytic conditions are separate from parameter identifiability.
The chart identifies distinct points with distinct declared physical
equivalence classes. Global uniqueness on the entire admissible quotient
requires that this chart cover that quotient; otherwise the conclusion
is global only on the declared branch $K$.

The covariance in \eqref{eq:path30-candidate} is the same as that in
\eqref{eq:path30-projected}. This is essential: for two different constant
covariances, the sets of continuous paths with quadratic variation $tQ_1$
and $tQ_2$ are disjoint. Their diffusion path laws are mutually singular,
and a drift-only relative-entropy formula cannot compare them.

\begin{assumption}[Fixed-reference information projection]
\label{ass:path30-principle}
The effective coefficients minimize
\[
 F_T(\xi,\eta)=T^{-1}
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T}),\qquad T>0,
\]
over the declared family. The mother law, units, covariance, projection,
features, nuisance family and coefficient-to-physical-coupling map are fixed
independently of target data. If these primitive inputs still contain an
unselected fundamental parameter, the minimization does not select that
parameter without further information.
\end{assumption}

\subsubsection{Derivation and elimination of nuisance directions}

All expectations below use the reference law. Write
$\delta_t=\beta_t-b_0(Y_t)$ and define
\begin{align}
 H&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Phi],&
 B&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Psi],\notag\\
 V&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}\Psi],&
 h&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}(\bar\beta-b_0)],\notag\\
 g&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}(\bar\beta-b_0)].
 \label{eq:path30-gram}
\end{align}
Assume these quantities and
$c_T=(2T)^{-1}\mathbb E\int_0^T\delta_t^\top Q^{-1}\delta_tdt$
are finite. When $q>0$, assume $V$ is positive definite after redundant
nuisance coordinates have been removed. When $q=0$, all expressions
involving $\Psi,V,B,g$ are absent.

\begin{theorem}[Conditional unique effective coupling]
\label{thm:path30-selection}
Under the preceding hypotheses, the relative-entropy score has the exact
form
\begin{equation}
 \label{eq:path30-quadratic}
 F_T=c_T+\frac12\xi^\top H\xi+\xi^\top B\eta
            +\frac12\eta^\top V\eta-h^\top\xi-g^\top\eta.
\end{equation}
Eliminating the nuisance coordinates gives
\begin{align}
 \eta_*(\xi)&=V^{-1}(g-B^\top\xi),\notag\\
 F_T^{\rm red}(\xi)&=c_T-\tfrac12g^\top V^{-1}g
       +\tfrac12\xi^\top H_{\rm red}\xi-h_{\rm red}^\top\xi,\notag\\
 H_{\rm red}&=H-BV^{-1}B^\top,
 \qquad h_{\rm red}=h-BV^{-1}g.
 \label{eq:path30-reduced}
\end{align}
If $H_{\rm red}\geq\lambda I$ for some $\lambda>0$, this score has one
and only one minimizer on $K$. It is independent of $T$. If
$H_{\rm red}^{-1}h_{\rm red}\in K$, then
\begin{equation}
 \label{eq:path30-selected}
 \xi_*=H_{\rm red}^{-1}h_{\rm red}.
\end{equation}
Otherwise it is the unique point satisfying
$\langle H_{\rm red}\xi_*-h_{\rm red},\xi-\xi_*\rangle\geq0$
for every $\xi\in K$. A fixed physical map $k(\xi)$ then assigns the
unique conditional coupling $k(\xi_*)$.
\end{theorem}

\begin{proof}
Let $u_t=\sigma(Y_t)^{-1}[\beta_t-b_0-\Phi\xi-\Psi\eta]$;
for a rectangular noise factor the same argument uses its minimum-norm
right inverse. The assumed Girsanov identity and martingale integrability
give
\[
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T})
   =\frac12\mathbb E\int_0^T
       |\beta_t-b_0-\Phi\xi-\Psi\eta|_{Q^{-1}}^2dt.
\]
The stochastic integral in the log likelihood has zero reference
expectation. The identical initial laws give no initial entropy term.
Expanding the square proves \eqref{eq:path30-quadratic}; stationarity
fixes the quadratic terms, and \eqref{eq:path30-tower} fixes the linear
terms. The constant $c_T$ may depend on $T$ because the observed filter
can retain memory, but it has no parameter dependence.

Differentiate with respect to $\eta$ to obtain
$V\eta+B^\top\xi-g=0$. Positive definiteness of $V$ gives the displayed
nuisance minimizer. Substitution and completion of the square give
\eqref{eq:path30-reduced}. Its Hessian is exactly $H_{\rm red}$;
there is no parameter-dependent reference measure whose derivative was
omitted. The inequality $H_{\rm red}\geq\lambda I$ gives
\[
 F_T^{\rm red}(\xi)\geq
 c_T-\tfrac12g^\top V^{-1}g
       +\tfrac\lambda2|\xi|^2-|h_{\rm red}|\,|\xi|.
\]
Thus sublevel sets on the closed finite-dimensional set $K$ are compact.
A minimizing sequence converges along a subsequence and continuity gives
attainment. Strict convexity on the convex domain gives uniqueness.
Differentiation gives the variational inequality and, at an admissible
unconstrained critical point, \eqref{eq:path30-selected}. The $T$-dependent
constant does not change this minimizer.
\end{proof}

The hypothesis on the reduced matrix has a concrete meaning. In the
Hilbert space of drift features with norm
$\|f\|^2=\mathbb E_{\pi_Y}f^\top Q^{-1}f$,
\begin{equation}
 \label{eq:path30-rank}
 v^\top H_{\rm red}v
     =\inf_{w\in\mathbb R^q}\|\Phi v+\Psi w\|^2.
\end{equation}
Indeed, expanding this norm and minimizing gives
$w=-V^{-1}B^\top v$. Hence positive reduced rank means that no nonzero
physical parameter direction can be absorbed by the declared nuisance
drifts. Full rank before this elimination is insufficient.

If the quotient needs finitely many disjoint branch charts $K_j$, use
the same reference law and time interval in every score. Suppose each
branch satisfies the theorem and has minimum score $m_j$. If one branch
$j_*$ has $m_j-m_{j_*}\geq\delta>0$ for every $j\ne j_*$, the minimizer
on their union is unique: every other branch has strictly larger score,
and the selected branch has a unique minimizer. The positive gap is an
extra comparison of branch minima, not a gap to arbitrarily nearby
points in a continuous chart. Branch-dependent constants in the entropy
score must be retained in this comparison. Without this coverage or
strict branch comparison, chart uniqueness is not quotient uniqueness.

\subsubsection{Stability of the selected coefficients under refinement}

The information projection also supplies an error estimate. Suppose
$H_r\geq\lambda I$ and $H\geq\lambda I$ are reduced matrices on the
same closed convex $K$, with linear coefficients $h_r,h$ and minimizers
$\xi_r,\xi_*$. The two variational inequalities imply
\begin{equation}
 \label{eq:path30-refinement}
 |\xi_r-\xi_*|
 \leq\frac{\|H_r-H\|\,|\xi_*|+|h_r-h|}{\lambda}.
\end{equation}
To prove it, use $\xi_*$ as a comparison in the first inequality and
$\xi_r$ in the second. Subtracting gives
$\lambda|\xi_r-\xi_*|^2\leq
 |(H_r-H)\xi_*-(h_r-h)|\,|\xi_r-\xi_*|$.
Cancel the nonzero distance; the zero case is immediate. Uniform reduced
rank and convergent reference Gram integrals therefore imply convergence
of the conditional selector. They do not establish removal of a physical
field regulator unless those integrals and their physical matching also
converge.

\subsubsection{A finite mother model with an explicit nonzero selected drift}

Consider the dimensionless, fully specified example
\begin{equation}
 \label{eq:path30-example}
 dX=-A X\,dt+\sqrt2\,dW,\qquad
 A=\begin{pmatrix}1&0.25&0.15\\-0.15&1.4&0.2\\0.1&-0.2&2\end{pmatrix},
 \qquad Y=(X_1,X_2).
\end{equation}
The symmetric part of $A$ is positive definite, so every eigenvalue has
positive real part. The unique Gaussian invariant covariance is
\[
 C_X=2\int_0^\infty e^{-At}e^{-A^\top t}dt,
 \qquad AC_X+C_XA^\top=2I.
\]
Write $C=(C_X)_{YY}$, $a=A_{Y3}$ and
$r=(C_X)_{3Y}C^{-1}$. Gaussian conditional expectation gives
\[
 \bar\beta(y)=-[A_{YY}+ar]y=:-B_*y.
\]
The candidate damping matrix is
$B_\xi=\left(\begin{smallmatrix}k_1&g-\omega_c\\g+\omega_c&k_2\end{smallmatrix}\right)$.
Take $K=\mathbb R^4$ and no nuisance coordinates. Every candidate is a
nonexplosive linear diffusion on a finite time interval; it need not have
an invariant law for the path comparison to be defined. The reference
observation and its conditional hidden mean form an augmented linear
filter with bounded deterministic coefficients on each such interval.
Replacing the observation drift by $-B_\xi Y$ leaves this augmented
system linear. Localization of the change-of-drift exponential therefore
gives shifted laws with uniform finite-time second-moment bounds. Their
probability of reaching a localization radius $R$ is $O(R^{-2})$, so no
mass is lost when the radius tends to infinity and the exponential has
mean one. This proves the finite-time Girsanov martingale condition here;
Gaussian second moments also give the required entropy integrability.
Its four independent linear features and $Q_Y=2I$ give a positive
Gram matrix: a nonzero matrix difference $D$ has
$\mathbb E|DY|^2=\operatorname{tr}(DCD^\top)>0$ since $C>0$.
Thus the theorem uniquely selects $B_*$. The $YY$ block of the covariance
equation gives $B_*C+CB_*^\top=2I$, which also proves stability of $B_*$.

This selection does not make the projected process Markovian. For the
hidden coordinate, stationary filtering has variance $P$ satisfying
\[
 0=-2A_{33}P+2-\tfrac12|a|^2P^2,
 \qquad P=\frac{2}{A_{33}+\sqrt{A_{33}^2+|a|^2}}.
\]
This follows from the scalar Kalman--Bucy covariance equation after
observing $dY+A_{YY}Ydt=-aX_3dt+\sqrt2dW_Y$; the hidden noise is
independent of the observation noise. Conditioning on the full past
leaves $P$, whereas conditioning on the current $Y$ leaves
$v_0=(C_X)_{33}-(C_X)_{3Y}C^{-1}(C_X)_{Y3}$. The limiting minimum
path entropy rate is
\begin{equation}
 \label{eq:path30-memory-floor}
 F_{\min}=\tfrac14|a|^2(v_0-P)\geq0.
\end{equation}
It follows from the conditional variance of
$\mathbb E[X_3\mid Y_{(-\infty,t]}]-rY_t$ and the same Girsanov
formula. The finite-time filter initialized from $Y_0$ converges to the
positive stationary Riccati root; its transient contribution vanishes in
the entropy rate. A nonzero minimum records unresolved memory rather than
an exact generator intertwining.

Solving the covariance equation in exact rational arithmetic gives
\[
 B_*\simeq\begin{pmatrix}
 0.991086457297&0.251978689569\\
 -0.161884723605&1.402638252758
 \end{pmatrix}.
\]
The selected coefficients are approximately
\[
 \begin{aligned}
 k_1&=0.991086457297,& k_2&=1.402638252758,\\
 g&=0.045046982982,& \omega_c&=-0.206931706587.
 \end{aligned}
\]
The four Gram eigenvalues are approximately $0.356056$, $0.505232$,
$0.712284$ and $1.010710$; exact positive leading minors
also establish its positive definiteness. If a nuisance feature duplicates
the circulation feature, the reduced rank is three and that parameter is
not selected. The memory floor in \eqref{eq:path30-memory-floor} is
$3.470142914\times10^{-5}$ per declared time unit. These are exact-formula
finite-model quantities rounded for display, not physical measurements.

For any real $s$, the alternatives
$B_s=B_*+sJC^{-1}$, $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
have exactly the same stationary covariance. Their excess path score is
$\operatorname{tr}[(B_s-B_*)^\top(B_s-B_*)C]/4$, strictly positive for
$s\ne0$. This illustrates why a stationary density alone misses
circulation information. All numbers in this example are mother-model
inputs or derived effective drift coefficients. None is a determination
of $\lambda_3$, $m_\varphi$ or a universal physical coupling.

\subsubsection{What the conditional selection closes}

The result replaces an assumed convexity assertion by a derived quadratic
functional and an explicit reduced-rank condition. It closes the selection
problem for a specified projected reference law and a specified effective
feature family. Applying it to the unified physical model requires its
parameter-independent primitive reference, physical projection and
coefficient map. If changing $\xi$ also changes that reference, or if all
physical features lie in the nuisance span, the theorem does not apply.
Thus adding its conditions is mathematically sufficient, while verifying
those conditions in the full physical branch remains a separate task.

\subsection{Reconstructing a mother realization and locating its uniqueness boundary}
\label{subsec:mother43-reconstruction}

The conditional selector in Section~\ref{subsec:path-selection30} compares
effective models with a fixed mother law. A further question remains: which
parts of that mother law are themselves determined? Three different
mathematical problems occur. An initial-value problem concerns a solution
for fixed coefficients. An invariant-measure problem concerns the long-time
law of that fixed dynamics. A structural reconstruction problem concerns
the coefficients, state space and physical meaning of the dynamics. We now
give a constructive finite-regulator result for the third problem, together
with examples that identify its necessary qualifications.

Throughout this subsection, physical time and field coordinates have been
calibrated. A change of clock or state coordinates is not used to identify
two physically different candidates. The regulator, constraint reduction,
state space, boundary condition and generator domain are fixed. The
statements concern the finite-dimensional stochastic realization; they do
not assert uniqueness of an unregularized field theory or of its gauge
group and matter content.

\subsubsection{What the generator determines}

Let $\Omega\subset\mathbb R^d$ be a connected domain. Suppose the
martingale problem is conservative and well posed for
\begin{equation}\label{eq:mother43-generator}
 Lf=b^i\partial_i f+\tfrac12 A^{ij}\partial_i\partial_j f,
 \qquad A=A^{\mathsf T}>0.
\end{equation}
The coefficients are continuous, with enough local regularity for the
derivatives below. Compactly supported smooth functions are available as
interior test functions. A reflecting boundary, if present, has its domain
specified separately. An assertion about the generator includes that domain,
not only its differential expression.

\begin{proposition}[Local coefficient reconstruction]
\label{prop:mother43-generator}
Knowledge of $L$ on interior test functions determines $b$ and $A$ at every
interior point. Together with the fixed well-posed boundary realization and
initial law, these coefficients determine one path law. The factor
$\sigma$ in $A=\sigma\sigma^{\mathsf T}$ is not separately determined by
the state path law.
\end{proposition}
\begin{proof}
Fix an interior point and multiply the coordinate polynomials by a smooth
cutoff that equals one in a neighborhood of that point. At that point the
cutoff derivatives vanish, so the resulting generator values give
\begin{equation}\label{eq:mother43-coordinate-probes}
 b^i=Lx_i,\qquad
 A^{ij}=L(x_ix_j)-x_iLx_j-x_jLx_i.
\end{equation}
These are pointwise formulas; globally unbounded coordinates need not be
in the generator domain. If the coefficients extend continuously to a
boundary, their boundary values follow by continuity, while the prescribed
operator domain fixes how the process behaves there. Well-posedness of
the martingale problem gives the path-law assertion. Replacing a square
invertible $\sigma$ by $\sigma O(x)$ with $O(x)$ orthogonal leaves $A$
and the generator unchanged. It therefore leaves that state path law
unchanged, although a specified coupling to an observed bath could carry
additional information about the noise representation.
\end{proof}

Knowledge of every transition operator $P_t$ on a common generator core
determines $L$ by the limit $(P_tf-f)/t$ as $t\downarrow0$. A single
observed trajectory does not give these expectations exactly. Statistical
estimation and coverage of the state space are additional tasks. Moreover,
an interior differential expression without its boundary realization does
not define the full transition semigroup.

\subsubsection{Energy, mobility and stationary current}

Fix a positive reference density $m(x)$, fluctuation energy $\theta>0$
and a positive normalized invariant coordinate density $p(x)$. Suppose the
mother realization has the Gibbs form
\begin{align}
 p&=Z^{-1}m\exp(-S/\theta),\notag\\
 b&=-M\nabla S+\theta m^{-1}\partial_j(mM^{ij})+c,
 \qquad A=2\theta M.
 \label{eq:mother43-gibbs-package}
\end{align}
The vector $m^{-1}\partial_j(mM^{ij})$ is the reference-volume divergence
of the mobility. Indices in this formula specify the $i$th component.
This decomposition uses the usual diffusion probability current
\cite{Risken1989}; the reconstruction below keeps its physical inputs
explicit.

\begin{theorem}[Conditional reconstruction of a Gibbs mother realization]
\label{thm:mother43-gibbs}
Under \eqref{eq:mother43-gibbs-package}, the fixed data $(L,p,m,\theta)$
determine
\begin{equation}\label{eq:mother43-recovery}
 M=\frac{A}{2\theta},\qquad
 S=-\theta\log(p/m)+C,\qquad
 c^i=b^i-\frac{1}{2p}\partial_j(A^{ij}p).
\end{equation}
Thus the reduced energy is unique up to a configuration-independent
constant, and the stationary probability current is uniquely $j=pc$.
Conversely, these formulas reproduce $L$ and its invariant density whenever
the assumed regularity and boundary conditions hold. If $L$ has more than
one positive invariant density, one must specify which $p$ is used; the
theorem does not prove invariant-measure uniqueness.
\end{theorem}
\begin{proof}
The covariance identity gives $M$. Taking logarithms of the Gibbs formula
gives the displayed $S$, with the normalizing constant absorbed in $C$.
Substitution into the reversible part of the drift yields
\begin{align*}
 -M^{ij}\partial_jS+\theta m^{-1}\partial_j(mM^{ij})
 &=\theta M^{ij}\partial_j\log(p/m)
       +\theta\partial_jM^{ij}+\theta M^{ij}\partial_j\log m\\
 &=\theta\partial_jM^{ij}+\theta M^{ij}\partial_j\log p
 =\frac{1}{2p}\partial_j(A^{ij}p).
\end{align*}
Subtracting this drift from $b$ proves the formula for $c$. The stationary
Fokker--Planck equation says
$\partial_i[b^ip-\tfrac12\partial_j(A^{ij}p)]=0$, which is exactly
$\nabla\cdot(pc)=0$. The normal-current condition is inherited from the
fixed boundary realization. These computations also prove the converse.
\end{proof}

This result reconstructs a specified reduced realization. It does not
derive the physical inputs $m,\theta$, the clock or the state space. If
these are allowed to vary, the conclusion changes. For example,
$(S,\theta,M)\mapsto(aS,a\theta,M/a)$ for $a>0$ preserves the drift,
covariance and Gibbs coordinate density when $m$ and $c$ are fixed. An
independent physical energy or temperature calibration removes this orbit.
The constant $C$ in \eqref{eq:mother43-recovery} is a constant on
configuration space. A spacetime vacuum-energy contribution
$\int\sqrt{-g}\,V_\Lambda\,d^4x$ depends on the metric configuration and
is not such a constant. The reconstruction theorem therefore does not
eliminate the gravitational vacuum-energy matching problem.

\subsubsection{Why a unique equilibrium cannot select the whole dynamics}

Consider the fully explicit two-dimensional family
\begin{equation}\label{eq:mother43-ou}
 \begin{gathered}
 dX_t=B_{m,\omega}X_t\,dt+\sqrt{2m}\,dW_t,\qquad m>0,\\
 B_{m,\omega}=-mI+\omega J,\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
 \end{gathered}
\end{equation}
Here $m$ is a scalar damping parameter and has no relation to the reference
density $m(x)$ used above. The example uses reference density one and
$\theta=1$. Its energy is $S=|x|^2/2$, mobility $mI$, and circulation
$c=\omega Jx$. Since $x\cdot Jx=0$ and $\operatorname{tr}J=0$,
$\nabla\cdot(c e^{-|x|^2/2})=0$. Every member has the same invariant
law $N(0,I)$. It is the unique invariant law for each member: the explicit
solution has mean $e^{Bt}X_0\to0$ and noise covariance
$(1-e^{-2mt})I\to I$, so its characteristic functions converge to those
of $N(0,I)$ for every initial probability law. A second invariant law
would remain constant under this evolution and must have the same limit.

Nevertheless the stationary ordered covariance is
\begin{equation}\label{eq:mother43-time-covariance}
 C(t):=\mathbb E[X_tX_0^{\mathsf T}]
 =e^{-mt}\{\cos(\omega t)I+\sin(\omega t)J\}.
\end{equation}
It identifies $B=C'(0)$ if its full right derivative is known in the
calibrated clock. In a general stationary nondegenerate linear model with
covariance $Q$, the corresponding formulas are
\begin{equation}\label{eq:mother43-linear-recovery}
 B=C'(0)Q^{-1},\qquad A=-(BQ+QB^{\mathsf T}).
\end{equation}
They follow from $C(t)=e^{Bt}Q$ and the stationary covariance equation.
They recover coefficients from a dynamic law, not from the equilibrium
density alone.

\begin{proposition}[An exact sampling ambiguity]
\label{prop:mother43-alias}
Fix a sampling interval $\Delta>0$ and stationary initial law $N(0,I)$.
The processes \eqref{eq:mother43-ou} with rotations $\omega$ and
$\omega+2\pi k/\Delta$, $k\in\mathbb Z$, have identical laws on every
finite sample $(X_0,X_\Delta,\ldots,X_{n\Delta})$. Their continuous-time
laws differ when $k\ne0$. Observing only $X^1_t$ cannot distinguish
$\omega$ from $-\omega$, even with its entire stationary continuous-time
law.
\end{proposition}
\begin{proof}
The sampled Gaussian Markov transition has conditional mean
$e^{B\Delta}x$ and covariance $(1-e^{-2m\Delta})I$. Both are unchanged
by the stated frequency shift; the same initial law then gives equality
of every sampled joint law. The generators differ through their drift,
so their full continuous-time transition families differ. For the single
coordinate, its stationary process is centered Gaussian with covariance
$e^{-m|t-s|}\cos(\omega(t-s))$. This function is even in $\omega$, and
the covariance determines every finite-dimensional Gaussian law.
\end{proof}

A restriction to one unaliased frequency interval can remove the first
ambiguity, but that restriction is an additional input. Ordered cross-channel
measurements or adequately resolved lags supply information that the
single-channel equilibrium record lacks.

\subsubsection{A constructive finite-dimensional rank condition}

For a declared physical chart, suppose a vector of generator probes has
the exact affine form
\begin{equation}\label{eq:mother43-probe-system}
 r(\vartheta)=r_0+D\vartheta,\qquad \vartheta\in K\subset\mathbb R^q.
\end{equation}
The probes may contain the local drift and covariance values in
\eqref{eq:mother43-coordinate-probes}. Units, gauge directions, boundary
data, feature functions and nuisance treatment are fixed before constructing
$D$. The probe values must come from primitive structural information or a
declared observation model, rather than from the same equations solved
separately for each candidate.

\begin{proposition}[Unique compatible coefficients and a quantitative margin]
\label{prop:mother43-rank}
Define the minimum gain over all parameter directions by
$s_*:=\inf_{|v|=1}|Dv|$. If $s_*>0$, at most one point in $K$
can satisfy a prescribed compatibility equation $r(\vartheta)=y$.
If $\vartheta_*$ satisfies it and another point obeys
$|r(\widehat\vartheta)-y|\le\eta$, then
\begin{equation}\label{eq:mother43-error-bound}
 |\widehat\vartheta-\vartheta_*|\le\eta/s_*.
\end{equation}
Conversely, if $Dv=0$ for $v\ne0$ and
$\vartheta_*+sv\in K$ for a nontrivial interval of $s$, that interval
has exactly the same probe values. Uniqueness fails there.
\end{proposition}
\begin{proof}
Subtract the two probe vectors and use
$|D(\vartheta-\vartheta_*)|\ge s_*|\vartheta-\vartheta_*|$.
The converse follows by direct substitution. Existence is not implied by
the rank condition: the prescribed $y$ must lie in $r_0+D(K)$.
\end{proof}

All parameter directions are included in this definition. For a wide
rectangular matrix, the smallest entry of a reduced singular-value list
need not be its minimum gain. For example, \(D=(1\ \ 0)\) has the
listed singular value one, whereas \(D(0,1)^{\mathsf T}=0\).
Thus it has minimum gain zero and cannot identify the second parameter.
Full column rank, rather than a positive reduced singular value, is
required. When the minimum gain is positive, injectivity in the fixed
parameter chart follows, independently of the number of probes.

This compatibility theorem adds no minimization postulate. It states
exactly when already supplied structural information determines the
coefficients within the declared affine family. A least-squares selector
for incompatible probes is a different modeling step. A full-rank
calculation in one chart also leaves other gauge groups, field contents,
operator bases and disconnected charts to be compared separately.

For \eqref{eq:mother43-ou}, drift probes at the two fixed states $e_1,e_2$
have feature matrix
\[
 D=\begin{pmatrix}-1&0\\0&1\\0&-1\\-1&0\end{pmatrix},
 \qquad D^{\mathsf T}D=2I.
\]
Thus $m,\omega$ are uniquely determined by those complete drift probes,
with $s_*=\sqrt2$. The covariance $A=2mI$ alone has no sensitivity to
$\omega$, and the invariant density has sensitivity to neither parameter.
These are explicit, different ranks for different information sets.

\subsubsection{Uniqueness of coefficients in a fixed reduced action family}

The reconstruction can also be stated directly for the reduced energy
obtained after the specified regulator and constraint reduction. Let
\begin{equation}\label{eq:mother43-action-family}
 S_\vartheta(x)=S_0(x)+\sum_{j=1}^q\vartheta_j\mathcal U_j(x).
\end{equation}
Here the basis functions $\mathcal U_j\in C^1(\Omega)$, the mobility
$M(x)>0$, the circulation $c$, reference density, fluctuation energy
and clock are fixed independently of $\vartheta$. This $S_\vartheta$
is the regulated reduced energy in
\eqref{eq:mother43-gibbs-package}; it is not a Lorentzian action
reinterpreted as a positive energy without a specified reduction.
Coordinates and coefficient units are nondimensionalized by fixed
physical scales before taking the norms and eigenvalues below.
Choose a fixed probability density $\varrho>0$ almost everywhere on
the connected open domain $\Omega$, and assume the entries of
\begin{equation}\label{eq:mother43-action-gram}
 G_{ij}=\int_\Omega (\nabla\mathcal U_i)^{\mathsf T}
                     M\nabla\mathcal U_j\,\varrho\,dx
\end{equation}
are finite. The density $\varrho$ is a comparison weight, not an
additional invariant-density assumption.

\begin{proposition}[Identifiable reduced-action coefficients]
\label{prop:mother43-action}
Suppose the basis is linearly independent modulo constants: a constant
linear combination $\sum_jz_j\mathcal U_j$ on $\Omega$ implies $z=0$.
Then $G$ is positive definite. Within the fixed family
\eqref{eq:mother43-action-family}, identical drift fields imply identical
coefficients. More quantitatively, with
$\|h\|_{M^{-1},\varrho}^2:=\int h^{\mathsf T}M^{-1}h\,\varrho dx$,
\begin{equation}\label{eq:mother43-action-margin}
 |\widehat\vartheta-\vartheta_*|
 \le\frac{\|b_{\widehat\vartheta}-b_{\vartheta_*}\|_{M^{-1},\varrho}}
              {\sqrt{\lambda_{\min}(G)}}.
\end{equation}
This is an at-most-one statement; it does not imply that a prescribed
target drift belongs to the family.
\end{proposition}
\begin{proof}
For $z\in\mathbb R^q$ put $F_z=\sum_jz_j\mathcal U_j$. Then
$z^{\mathsf T}Gz=\int(\nabla F_z)^{\mathsf T}M\nabla F_z\,
\varrho dx\ge0$. If this integral vanishes, positivity of $M$ and
$\varrho$ gives $\nabla F_z=0$ almost everywhere. Continuity of
$\nabla F_z$ makes it zero everywhere on $\Omega$. Connectedness
therefore makes $F_z$ constant. Independence modulo constants gives
$z=0$, proving positive definiteness. Since the reference-volume drift
and circulation are fixed, their differences cancel, and
\[
 b_{\widehat\vartheta}-b_{\vartheta_*}
 =-M\nabla F_{\widehat\vartheta-\vartheta_*}.
\]
Consequently the squared norm in
\eqref{eq:mother43-action-margin} equals
$(\widehat\vartheta-\vartheta_*)^{\mathsf T}G
 (\widehat\vartheta-\vartheta_*)$.
The smallest-eigenvalue bound proves the estimate and uniqueness.
\end{proof}

For example, with one coordinate, $M=1$, standard Gaussian comparison
weight, $\mathcal U_1=x^2/2$ and $\mathcal U_2=x^4/4$, the second,
fourth and sixth Gaussian moments are $1,3,15$. Hence
\[
 G=\begin{pmatrix}1&3\\3&15\end{pmatrix},\qquad
 \det G=6,\qquad \lambda_{\min}(G)=8-\sqrt{58}>0.
\]
This is a direct coefficient-identification example. Taking $S_0=0$,
reference density one and $\theta>0$, the quartic energy
has a normalizable Gibbs density when its leading
quartic coefficient is positive; if that coefficient is zero, a
positive quadratic coefficient is required. The Gram calculation alone
does not establish admissibility of every parameter value.

The theorem holds within the chosen physical basis. It does not select
that basis, a gauge group, a matter representation, or a boundary
realization. Allowing the circulation to change would remove the
cancellation used in the proof and requires a new identification
argument. Different actions related by a total derivative, a constraint
identity or a field redefinition must first be reduced to a declared
equivalence class. Those equivalences cannot be removed merely by
counting coefficients.

\subsubsection{Hidden extensions and the continuum question}

There is a further obstruction when the state space is not fixed. Let an
observed Markov model $X$ be any candidate, and let $Z$ be an independent
Ornstein--Uhlenbeck process in an additional coordinate. The product model
$(X,Z)$ with observation map $(x,z)\mapsto x$ gives exactly the same
observed path law as $X$. If $X$ is a reversible nondegenerate Gaussian
diffusion with a strictly convex energy, both models can have these
properties, including unique invariant probability measures. They still
have different state spaces and different hidden energies. Integrating
the independent $Z$ law out of every cylinder probability proves the
observational equality. No record of $X$ alone can reconstruct that
unobserved extension. A minimality or observability requirement, if used
to exclude it, must be stated as a premise and its physical justification
must be supplied.

At increasing regulators, the preceding singular-value margin must also
be controlled. For aligned physical parameter coordinates, suppose
$y=D\vartheta_*$, $s_{\min}(D_N)\ge s_*>0$ and
$|D_N\vartheta_N-y_N|\le\eta_N$. Then
\begin{equation}\label{eq:mother43-regulator-bound}
 |\vartheta_N-\vartheta_*|
 \le\frac{\eta_N+|y_N-y|+\|D_N-D\|\,|\vartheta_*|}{s_*}.
\end{equation}
Indeed, apply the lower singular-value bound to
$D_N(\vartheta_N-\vartheta_*)$ and add and subtract $y_N,y$.
This proves convergence when the numerator tends to zero. It is a
conditional coefficient-identification limit, not the construction of a
continuum field measure: tightness, operator convergence, renormalization
and physical matching still have their own hypotheses.

\subsubsection{Synthetic calculation and physical interpretation}

The numerical example fixes $m=0.7$, $\omega=0.8$ and $\Delta=0.5$.
The drift-probe inverse recovers both parameters with maximum absolute
error $4.45\times10^{-16}$. The alias rotation is
$\omega+4\pi=13.3663706144$. The largest operator difference between
the two transition matrices over the first ten sampled lags is below
$1.8\times10^{-14}$, while their difference at $\Delta/3$ is about
$1.54132$. These values evaluate the exact formulas above; they are not
observed field data.

The right-derivative approximation
\[
 \widehat B_h=\frac{-3I+4C(h)-C(2h)}{2h},\qquad
 \widehat A_h=-(\widehat B_h+\widehat B_h^{\mathsf T})
\]
has second-order truncation error because Taylor expansion cancels the
constant and quadratic powers of $h$. The remaining leading derivative
error is $-B^3h^2/3$. Table~\ref{tab:mother43-recovery} gives the actual
finite-step errors for the stated example.
\begin{table}[htbp]
\centering
\begin{tabular}{rrr}\toprule
$h$ & Drift error & Covariance error \\\midrule
0.02 & 1.585e-04 & 2.620e-04 \\
0.01 & 3.983e-05 & 6.612e-05 \\
0.005 & 9.984e-06 & 1.661e-05 \\
0.0025 & 2.499e-06 & 4.161e-06 \\
0.00125 & 6.252e-07 & 1.042e-06 \\
\bottomrule\end{tabular}

\caption{Synthetic recovery from positive-time covariance values. Errors
are matrix operator norms relative to the exact generator coefficients.}
\label{tab:mother43-recovery}
\end{table}
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{identification_and_aliasing.pdf}
\caption{The same stationary sample law can hide different continuous-time
mother generators. Left: the coordinate covariances agree on the indicated
sampling grid. Right: resolving short positive lags recovers the known
synthetic generator with second-order differentiation error.}
\label{fig:mother43-identification}
\end{figure}

The resulting uniqueness claim is precise: the full calibrated generator
determines a well-posed regulated path law, and the stated Gibbs data
determine its mobility, reduced energy and stationary current. Finite
structural probes determine compatible parameters when their physical
sensitivity has full rank. Selecting the primitive action, field content,
clock, energy scale and hidden-state interpretation from more basic
physical principles remains a stronger problem. The reconstruction and
the explicit ambiguities identify which additional information that
problem must contain.

\subsection{Coefficient identification in a specified lattice mother realization}
\label{subsec:lattice44-identification}

An abstract reconstruction criterion becomes useful only after its
independent operators and its observation requirements have been identified
in a particular model. We now apply the criterion to a member of the
bosonic lattice family in Section~\ref{subsec:completion_finite_regulator}.
The configuration includes all four declared group factors and four scalar
sites. Its group, representations, lattice and clock are specified before
identification. The result determines six coefficients in that realization;
it does not select those primitive structures from competing field theories.

\subsubsection{The square plaquette and its independent coefficients}

Use one square with vertices $1,2,3,4$, four distinct links, and cyclic
scalar edges $\{1,2\},\{2,3\},\{3,4\},\{4,1\}$. Retain
$K=SO(5)\times SU(3)\times SU(2)\times U(1)$ and the defining
representations. Their dimensions and real-character variances are
\begin{equation}\label{eq:lattice44-character-data}
 d=(5,3,2,1)^{\mathsf T},\qquad
 \zeta=(1,\tfrac12,1,\tfrac12)^{\mathsf T},\qquad
 Z_\chi=\operatorname{diag}(\zeta).
\end{equation}
The metric on each group is fixed by normalizing its defining-character
Casimir to one: $-\Delta_a\operatorname{Re}\chi_a=
\operatorname{Re}\chi_a$. This is a choice of physical coefficient
coordinates, not a group-selection argument. Each factor admits such a
positive rescaling of its bi-invariant metric.

Let $U_{p,a}$ be the plaquette product in factor $a$ and set
$k_a=d_a-\operatorname{Re}\chi_a(U_{p,a})$. Fix the scalar center at
zero, scalar mobility at one, and $|\alpha|\le1/2$. Define six
gauge-invariant functions by
\begin{align}
 F_a(U,s)&=e^{-\alpha s_1}k_a(U),\quad 1\le a\le4,\notag\\
 F_E(s)&=\tfrac12\sum_{\{i,j\}\text{ cyclic}}(s_i-s_j)^2,
 &F_M(s)&=\tfrac12\sum_{i=1}^4s_i^2.
 \label{eq:lattice44-features}
\end{align}
The action and its coefficient vector are
\begin{equation}\label{eq:lattice44-action}
 S_\vartheta=\sum_{a=1}^4\beta_aF_a+\kappa F_E+\nu F_M,
 \qquad\vartheta=(\beta_1,\beta_2,\beta_3,\beta_4,\kappa,\nu).
\end{equation}
For the positive coefficient region, this is exactly
\eqref{eq:completion_lattice_action}, with $f^2=\kappa$ and
$m^2f^2=\nu$. Theorem~\ref{thm:completion_lattice} consequently
supplies nonexplosion and the unique invariant Gibbs probability for
each fixed coefficient vector. The lattice geometry is fixed; dynamical
coframe, Higgs and fermion coordinates are not added to that theorem.

Use the fixed comparison probability
\begin{equation}\label{eq:lattice44-reference}
 \varrho(dU\,ds)=dU\,(2\pi)^{-2}e^{-|s|^2/2}\,d^4s.
\end{equation}
This is product Haar probability and an independent standard Gaussian
on the scalar coordinates. It is a weight for identification, not the
unknown invariant law. Gradients below use the stated product metric.
All weighted gradient moments are finite: group variables are compact,
and Gaussian moments remain finite after multiplication by any fixed
polynomial and linear exponential.

\subsubsection{Exact Haar and Gaussian calculation}

For a nontrivial irreducible unitary representation, Haar orthogonality
gives $\int\chi_a=0$ and $\int|\chi_a|^2=1$. The defining characters
of $SO(5)$ and $SU(2)$ are real, whereas the $SU(3)$ and charge-one
$U(1)$ representations are inequivalent to their conjugates. In the
latter cases $\int\chi_a^2=0$, and
$\int(\operatorname{Re}\chi_a)^2=1/2$. These facts give
\eqref{eq:lattice44-character-data}. For clarity, the unit character
norm follows by averaging matrix units in the irreducible representation:
Haar invariance and Schur's lemma give
$\int R_{ij}\overline{R_{kl}}=\delta_{ik}\delta_{jl}/d_a$;
summing the diagonal entries gives $\int|\chi_a|^2=1$.
The same orthogonality applied to inequivalent representations gives
$\int\chi_a^2=0$ when $R_a$ and its conjugate are inequivalent.
For the defining $SU(3)$ representation this inequivalence is already
seen from the distinct actions of its nonreal central elements; for
$U(1)$ it is the difference between charges $+1$ and $-1$.
Independence of group factors gives
\begin{equation}\label{eq:lattice44-haar-moments}
 \E k_a=d_a,\qquad
 \E(k_ak_b)=d_ad_b+\delta_{ab}\zeta_a.
\end{equation}
The product of four independent Haar links is Haar. By bi-invariance,
differentiating with respect to any one link gives the same integrated
gradient norm as differentiating the plaquette product. Integration by
parts and the Casimir normalization therefore yield
\begin{equation}\label{eq:lattice44-gauge-gradient}
 \E\langle\nabla_U k_a,\nabla_U k_b\rangle
 =4\delta_{ab}\zeta_a.
\end{equation}
The factor four counts links. Gauge invariance does not remove it: these
are derivatives along all link coordinates of the specified intrinsic
generator, with a fixed product metric.

The scalar edge Laplacian is
\[
 L_\square=\begin{pmatrix}
 2&-1&0&-1\\-1&2&-1&0\\0&-1&2&-1\\-1&0&-1&2
 \end{pmatrix},\qquad
 \nabla F_E=L_\square s,\qquad\nabla F_M=s.
\]
Its eigenvalues are $0,2,2,4$, so
$\operatorname{tr}L_\square=8$ and
$\operatorname{tr}L_\square^2=24$. Put
$E_1=e^{\alpha^2/2}$ and $E_2=e^{2\alpha^2}$. Gaussian differentiation
of $\E e^{ts_1}=e^{t^2/2}$ gives
\[
 \E e^{-\alpha s_1}=E_1,\quad
 \E[s_1e^{-\alpha s_1}]=-\alpha E_1,\quad
 \E e^{-2\alpha s_1}=E_2.
\]
Combining these identities gives the complete coefficient Gram matrix
\begin{equation}\label{eq:lattice44-gram}
 G_\alpha=\begin{pmatrix}
 E_2[4Z_\chi+\alpha^2(dd^{\mathsf T}+Z_\chi)]
       &2\alpha^2E_1d&\alpha^2E_1d\\
 2\alpha^2E_1d^{\mathsf T}&24&8\\
 \alpha^2E_1d^{\mathsf T}&8&4
 \end{pmatrix}.
\end{equation}
For example, the first off-diagonal scalar block is
\[
 \E\langle\nabla_sF_a,\nabla_sF_E\rangle
 =-\alpha d_a\E[e^{-\alpha s_1}(2s_1-s_2-s_4)]
 =2\alpha^2E_1d_a.
\]
The Gaussian scalar variables have zero means and are independent;
the mixed $s_2,s_4$ terms vanish. This calculation also fixes the sign
of the group--scalar cross terms.

\begin{theorem}[A uniform coefficient margin for the square regulator]
\label{thm:lattice44-margin}
For the fixed realization above and every $|\alpha|\le1/2$,
\begin{equation}\label{eq:lattice44-uniform}
 G_\alpha\succeq\frac{2}{25}I_6.
\end{equation}
Consequently identical full regulated generators imply identical
coefficients in \eqref{eq:lattice44-action}. If their covariant
first-order drift fields are $b_\vartheta$, then
\begin{equation}\label{eq:lattice44-drift-bound}
 |\widehat\vartheta-\vartheta_*|
 \le\frac5{\sqrt2}
   \|b_{\widehat\vartheta}-b_{\vartheta_*}\|_{L^2(\varrho)}.
\end{equation}
Here the diffusion, metric, clock, reference volume, scalar exponent
and circulation are fixed. Local coordinate corrections from the
metric volume cancel when the two generators are subtracted.
\end{theorem}
\begin{proof}
Write a coefficient difference as $z=(u,a,b)$ with $u\in\R^4$.
Let $\mathcal E=z^{\mathsf T}G_\alpha z$ and put $A=|u|^2$.
The group-gradient part alone gives
\[
 \mathcal E\ge h A,\qquad h=2E_2\ge2,
\]
because every $\zeta_a\ge1/2$. The scalar gradient of the curvature
combination is
\[
 g=-\alpha e^{-\alpha s_1}\left(\sum_a u_a k_a\right)e_1.
\]
Since $|d|^2=39$ and $\|Z_\chi\|=1$,
\begin{equation}\label{eq:lattice44-cross-bound}
 \E|g|^2\le C A,\qquad
 C=40\alpha^2E_2,\qquad C/h\le5.
\end{equation}
The remaining scalar gradient is $r=aL_\square s+bs$. Its norm is
\[
 \E|r|^2=24a^2+16ab+4b^2\ge a^2+b^2.
\]
For an elementary proof of this last inequality, multiply its difference
by $23$ and complete squares:
\begin{equation}\label{eq:lattice44-sos}
 23(23a^2+16ab+3b^2)=(23a+8b)^2+5b^2\ge0.
\end{equation}
Using $r=(r+g)-g$ now gives
\[
 a^2+b^2\le2\E|r+g|^2+2\E|g|^2
 \le2\mathcal E+2CA\le12\mathcal E.
\]
Also $A\le\mathcal E/2$. Hence
$|z|^2=A+a^2+b^2\le25\mathcal E/2$, proving
\eqref{eq:lattice44-uniform}. The drift difference is
$-\nabla(S_{\widehat\vartheta}-S_{\vartheta_*})$, whose squared
$L^2(\varrho)$ norm is $\mathcal E$. This proves
\eqref{eq:lattice44-drift-bound} and coefficient uniqueness.
\end{proof}

The proof is an integral estimate on the actual regulated field space.
It does not infer the uniform bound from a sampled eigenvalue plot.
In particular, it remains valid at $\alpha=0$, where the curvature and
scalar channels decouple and the coefficient Gram matrix remains full
rank. Decoupling and loss of coefficient identification are different
properties.

\subsubsection{Generator probes, parameter coordinates and numerical results}

After subtracting the known diffusion and reference-volume parts, the
first-order vector field is $b_\vartheta=-\nabla S_\vartheta$.
Define the integrated probes
\begin{equation}\label{eq:lattice44-probes}
 y_j=-\int\langle\nabla F_j,b_\vartheta\rangle\,d\varrho,
 \qquad y=G_\alpha\vartheta.
\end{equation}
If $\widehat y$ is supplied with $|\widehat y-y|\le\eta$, the
unconstrained inverse satisfies
\begin{equation}\label{eq:lattice44-probe-bound}
 |G_\alpha^{-1}\widehat y-\vartheta|\le\frac{25}{2}\eta.
\end{equation}
Compatibility with the positive physical parameter region must also
be checked. An algebraic inverse need not lie in that region.
The formula presumes that the generator probes are available; it does
not extract a full generator from one finite, noisy observation record.

For $\alpha=1/2$ and
$\vartheta=(0.7,0.5,0.4,0.3,1.2,0.8)$, synthetic exact-formula probes
recover the six coefficients with maximum floating-point difference
$4.45\times10^{-16}$. The computed smallest Gram eigenvalue is
approximately $1.1811357444$. Independently, an outward-rounded
$LDL^{\mathsf T}$ factorization of $G_{1/2}-I$ has strictly positive
pivot intervals, with the smallest lower endpoint exceeding $0.20286$.
This proves $G_{1/2}\succ I$ within the stated interval evaluation of
the exact matrix. The uniform analytic bound remains
\eqref{eq:lattice44-uniform}, valid across the entire exponent interval.

A synthetic probe perturbation of norm $10^{-4}$ in the computed
least-sensitive direction changes the coefficients by approximately
$8.46643\times10^{-5}$. Its induced drift difference has norm
$9.20132\times10^{-5}$; the analytic drift bound gives
$3.25316\times10^{-4}$. These values illustrate stability for the
declared probes and do not constitute physical parameter measurements.

The independent primitive parameters are recovered only after their
coordinate redundancies are removed. With known unit scalar edge weights,
\[
 f=\sqrt\kappa,\qquad m=\sqrt{\nu/\kappa}.
\]
If the edge weights are unknown, the products $f^2a_{ij}$ replace
$f^2$ as directly visible coefficients. A rescaling of $f$ can then be
compensated by edge weights and $m$. Even with fixed weights, inverse
sensitivity becomes large as $\kappa\downarrow0$. On a fixed rectangle
$\kappa\ge\kappa_{\min}>0$, $\nu\ge\nu_{\min}>0$,
$\nu\le\nu_{\max}$, the mean-value theorem gives
\begin{equation}\label{eq:lattice44-primitive-error}
 |\delta m|\le
 \frac{|\delta\nu|}{2\sqrt{\nu_{\min}\kappa_{\min}}}
 +\frac{\sqrt{\nu_{\max}}}{2\kappa_{\min}^{3/2}}|\delta\kappa|.
\end{equation}
The square-root conversion is therefore a separate calibrated step.

\subsubsection{From complete drift fields to a specified observation system}
\label{subsec:observed45-identification}

The norm in \eqref{eq:lattice44-drift-bound} uses a complete drift field
and a prescribed comparison distribution. Neither is automatically available
from measurements. The following estimate states the additional information
needed to retain the coefficient margin. It also separates loss of spatial
coverage from loss caused by an observation map.

Use the normalized coefficient coordinates of
Section~\ref{subsec:mother43-reconstruction}. In a local orthonormal
frame, collect the columns $M^{1/2}\nabla F_j$ in a matrix $D(x)$.
The quantity $M^{-1/2}(b_{\vartheta}-b_0)=-D(x)\vartheta$ is then
the mobility-weighted drift. On a manifold the following quadratic forms
are independent of the local orthonormal frame. Let $\mu$ be a specified
sampling probability and let $T(x)$ be a calibrated linear observation
operator acting on this weighted drift. Define
\begin{equation}\label{eq:observed45-gram}
 G_{\mu,T}=\int D(x)^{\mathsf T}T(x)^{\mathsf T}T(x)D(x)\,\mu(dx).
\end{equation}
Its entries are assumed finite. The observation operator acts on state
directions; it is distinct from the parameter-to-probe matrix in
\eqref{eq:mother43-probe-system}.

\begin{proposition}[A margin under coverage and observation bounds]
\label{prop:observed45-margin}
Suppose $G_{\varrho,I}\succeq\gamma_* I$ with $\gamma_*>0$.
Let $K$ be a measurable observed region and assume
\begin{equation}\label{eq:observed45-hypotheses}
 \begin{gathered}
 \mu(E)\ge c_0\varrho(E)\quad(E\subset K\text{ measurable}),\qquad c_0>0,\\
 \left\|\int_{K^c}D^{\mathsf T}D\,d\varrho\right\|_{\rm op}
       \le\eta_K<\gamma_*,\\
 |T(x)D(x)z|\ge s_0|D(x)z|\quad
 (z\in\mathbb R^6,\ \varrho\text{-almost every }x\in K),\qquad s_0>0.
 \end{gathered}
\end{equation}
Then
\begin{equation}\label{eq:observed45-margin}
 G_{\mu,T}\succeq\gamma_{\rm obs}I,
 \qquad \gamma_{\rm obs}=c_0s_0^2(\gamma_*-\eta_K)>0.
\end{equation}
In particular, an observed drift discrepancy of $L^2(\mu)$ norm at most
$\varepsilon_b$ implies
$|\widehat\vartheta-\vartheta_*|\le
\varepsilon_b/\sqrt{\gamma_{\rm obs}}$.
\end{proposition}
\begin{proof}
For any coefficient vector $z$, the integrand
$|TDz|^2$ is nonnegative. Restricting its integral to $K$, using the
measure domination and then the observation bound, gives
\begin{align*}
 z^{\mathsf T}G_{\mu,T}z
 &\ge c_0s_0^2\int_K|Dz|^2\,d\varrho\\
 &=c_0s_0^2\left(z^{\mathsf T}G_{\varrho,I}z
                  -\int_{K^c}|Dz|^2\,d\varrho\right)\\
 &\ge c_0s_0^2(\gamma_*-\eta_K)|z|^2.
\end{align*}
Apply this inequality to $z=\widehat\vartheta-\vartheta_*$ and take
square roots to obtain the discrepancy bound.
\end{proof}

For the square regulator, $\gamma_*=2/25$ is supplied by
Theorem~\ref{thm:lattice44-margin}. The constants $c_0,s_0,\eta_K$
are additional quantities: their positivity or smallness is not a
consequence of that theorem. In particular, a finite empirical measure
cannot dominate a continuous $\varrho$ on a region of positive volume.
The measure $\mu$ in the proposition is the population sampling law;
finite observations require a separate error bound.

To state that bound, let $h=G_{\mu,T}\vartheta_*$, where the sign of the
drift has been included in the definition of the probe $h$. Suppose a
symmetric numerical Gram matrix $\widehat G$ and probe $\widehat h$
satisfy
\[
 \|\widehat G-G_{\mu,T}\|_{\rm op}\le\varepsilon_G<\gamma_{\rm obs},
 \qquad |\widehat h-h|\le\varepsilon_h,
 \qquad |\vartheta_*|\le R_\vartheta.
\]
The matrix inequality
$\widehat G\succeq(\gamma_{\rm obs}-\varepsilon_G)I$ proves that
$\widehat\vartheta=\widehat G^{-1}\widehat h$ exists. Subtraction of
the normal equations gives the exact relation
\[
 \widehat G(\widehat\vartheta-\vartheta_*)
 =\widehat h-h-(\widehat G-G_{\mu,T})\vartheta_*.
\]
Consequently
\begin{equation}\label{eq:observed45-finite-errors}
 |\widehat\vartheta-\vartheta_*|
 \le\frac{\varepsilon_h+\varepsilon_G R_\vartheta}
             {\gamma_{\rm obs}-\varepsilon_G}.
\end{equation}
This deterministic estimate includes uncertainty in both the probe and
the Gram matrix. Probabilistic bounds for those errors must use the actual
sampling law; consecutive points on one diffusion path cannot be treated
as independent without justification. A numerical inverse must also be
checked against the admissible coefficient region.

Coverage alone is insufficient. For example, if $D=I_2$ and the only
sensor is $T=(1,0)$, then $G_{\varrho,I}=I_2$ for every sampling
probability, whereas $G_{\mu,T}=\operatorname{diag}(1,0)$.
The second coefficient remains invisible even with unlimited repeated
measurements. More generally, any nonzero $z$ satisfying $T(x)D(x)z=0$
for $\mu$-almost every $x$ is an unresolved coefficient direction.
These examples explain why the complete-generator reconstruction is a
conditional mathematical statement rather than a claim of identification
from arbitrary observational data.

\subsubsection{A volume-uniform family of periodic regulators}
\label{subsec:lattice44-periodic}

The number of scalar sites can increase without losing a normalized
coefficient bound in one explicitly specified family. Let the vertices
be $(\mathbb Z/\ell\mathbb Z)^4$, where $\ell\ge3$, and set
$n=\ell^4$. At each vertex retain the four positively oriented link
variables and the six elementary plaquettes with direction pairs
$\mu<\nu$. Use each plaquette once, with that vertex as its base.
Scalar edges join nearest neighbors and have unit weights. The lattice
has $4n$ links and $6n$ plaquettes. The restriction $\ell\ge3$ keeps
the scalar graph simple and gives four distinct links in each plaquette,
with different supports for different plaquettes.

Keep the product group, character normalization, scalar exponent and
comparison measure used above, now with $n$ independent standard
Gaussian scalar coordinates. Replace the curvature features by
\[
 F_a=\sum_p e^{-\alpha s_{v(p)}}
       (d_a-\operatorname{Re}\chi_a(U_{p,a})),
\]
and use the scalar edge and mass energies on this graph. The six
coefficients remain common to all sites and plaquettes. They are not
independent coefficients for each individual link or site.

Distinct elementary plaquettes have a link belonging to one and not
the other. Conditional integration over that link sets their character
cross moment to zero, since every defining representation here has
zero Haar mean. For a cross term between link derivatives, only a
shared differentiated link can contribute to the gradient pairing.
The private link is different from that differentiated link; integrating
it again gives zero. This argument uses the independent Haar comparison
measure. It does not assert independence of plaquette observables under
an interacting Gibbs law.

For a fixed base vertex $i$, put
$K_{a,i}=\sum_{p:v(p)=i}k_{p,a}$. The six plaquettes based there give
\begin{equation}\label{eq:lattice44-periodic-moments}
 \E K_{a,i}=6d_a,\qquad
 \E(K_{a,i}K_{b,i})=36d_ad_b+6\delta_{ab}\zeta_a.
\end{equation}
All group-gradient cross terms between distinct plaquettes vanish by
the same private-link argument. Each of the $6n$ plaquettes contributes
four link derivatives. If $L$ is the scalar graph Laplacian, every
vertex has degree eight, and hence
\[
 \operatorname{tr}L=8n,\qquad
 \operatorname{tr}L^2=\sum_i\bigl(L_{ii}^2+\sum_{j\ne i}L_{ij}^2\bigr)
 =72n.
\]
For example, the curvature--edge cross term is
$\alpha^2E_1d_a\sum_i6L_{ii}=48n\alpha^2E_1d_a$.
The volume-normalized Gram matrix is therefore exactly
\begin{equation}\label{eq:lattice44-periodic-gram}
 \begin{aligned}
 \overline G_\alpha:=\frac{G_{\alpha,n}}n
 &=\begin{pmatrix}
 A_\alpha&48\alpha^2E_1d&6\alpha^2E_1d\\
 48\alpha^2E_1d^{\mathsf T}&72&8\\
 6\alpha^2E_1d^{\mathsf T}&8&1
 \end{pmatrix},\\
 A_\alpha&=E_2[24Z_\chi+\alpha^2(36dd^{\mathsf T}+6Z_\chi)].
 \end{aligned}
\end{equation}
In these fixed coordinates the normalized matrix does not depend on
$\ell$. The Gaussian weight is an identification weight throughout.

\begin{theorem}[Volume-uniform identification in the periodic family]
\label{thm:lattice44-periodic}
For every $\ell\ge3$ and $|\alpha|\le1/2$, the stated periodic
regulator satisfies
\begin{equation}\label{eq:lattice44-periodic-margin}
 \frac{G_{\alpha,n}}n\succeq\frac{96}{53225}I_6.
\end{equation}
In particular, all six common coefficients are identifiable from the
full generator. With
$\|b\|_{\mathrm{av}}^2=n^{-1}\int|b|^2\,d\varrho_n$,
\begin{equation}\label{eq:lattice44-periodic-inverse}
 |\widehat\vartheta-\vartheta_*|
 \le\sqrt{\frac{53225}{96}}
       \|b_{\widehat\vartheta}-b_{\vartheta_*}\|_{\mathrm{av}}.
\end{equation}
The constant is independent of the number of sites in this fixed
metric and operator normalization.
\end{theorem}
\begin{proof}
Write $z=(u,a,b)$ and $\mathcal E=z^{\mathsf T}\overline G_\alpha z$.
The group part gives $\mathcal E\ge h|u|^2$ with
$h=12E_2\ge12$. The normalized squared norm of the scalar curvature
gradient is at most $C|u|^2$, where
\[
 C=\alpha^2E_2(36|d|^2+6\|Z_\chi\|)
   =1410\alpha^2E_2,\qquad
 \frac Ch=\frac{235}{2}\alpha^2\le\frac{235}{8}.
\]
The remaining scalar gradient $r=aLs+bs$ satisfies
\[
 \frac1n\E|r|^2=72a^2+16ab+b^2
 \ge\frac8{73}(a^2+b^2).
\]
Indeed, its two-by-two Gram matrix has trace $73$ and determinant $8$,
and both eigenvalues are positive. The larger is at most $73$, so the
smaller is at least $8/73$. Equivalently, the inequality has the
polynomial certificate
\[
 \begin{aligned}
 &5248\{73(72a^2+16ab+b^2)-8(a^2+b^2)\}\\
 &\hspace{18mm}=(5248a+584b)^2+64b^2\ge0.
 \end{aligned}
\]
Apply $|r|^2\le2|r+g|^2+2|g|^2$ to the scalar curvature gradient $g$.
After dividing by $n$, the preceding inequalities imply
\[
 a^2+b^2\le\frac{73}{4}\left(1+\frac Ch\right)\mathcal E
 \le\frac{17739}{32}\mathcal E,
 \qquad |u|^2\le\frac1{12}\mathcal E.
\]
Since $1/12+17739/32=53225/96$, summing proves
\eqref{eq:lattice44-periodic-margin}. The normalized squared drift
difference equals $z^{\mathsf T}\overline G_\alpha z$, which proves
\eqref{eq:lattice44-periodic-inverse}.
\end{proof}

An independent enumeration of vertices, links, scalar edges and
plaquette supports for side lengths $3,4,5$ reproduces
\eqref{eq:lattice44-periodic-gram}; the largest floating-point entry
difference after division by $n$ is below $3\times10^{-14}$.
At $\alpha=1/2$, the calculated smallest eigenvalue is approximately
$0.10713271$, larger than the conservative analytic margin
$96/53225\simeq0.00180366$. Table~\ref{tab:lattice44-volumes} lists
these geometry checks. The theorem applies to every stated side length,
not just the three enumerated sizes.
\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrrr}\toprule
Side & Sites & Links & Plaquettes & $\lambda_{\min}(G/n)$ \\\midrule
3 & 81 & 324 & 486 & 0.10713271 \\
4 & 256 & 1024 & 1536 & 0.10713271 \\
5 & 625 & 2500 & 3750 & 0.10713271 \\
\bottomrule\end{tabular}

\caption{The periodic-regulator calculation at $\alpha=1/2$. The
matrix normalization divides the integrated squared drift by the number
of scalar sites; it does not rescale the physical clock.}
\label{tab:lattice44-volumes}
\end{table}

This is uniformity with respect to volume within a declared finite
lattice family. A continuum limit normally changes the lattice spacing,
field normalization, metric, coefficient scaling and reference laws.
Those changes are not part of the theorem. Tightness, identification of
the limiting generator and compatibility of the physical observation
maps remain necessary before a continuum reconstruction can be claimed.
Duplicate plaquettes, site-dependent unknown coefficients or unfixed
metrics likewise require a new Gram calculation.

\subsubsection{Loss of information at the boundary of the model class}

Multiply all known scalar edge weights by $\rho\ge0$. The new feature
is $\rho F_E$, and its Gram matrix is
$G_{\alpha,\rho}=T_\rho^{\mathsf T}G_\alpha T_\rho$ with
$T_\rho=\operatorname{diag}(1,1,1,1,\rho,1)$.
For $\rho>0$, the rank is six; at $\rho=0$, the edge coefficient
disappears and the rank is five. The uniform bound for fixed unit edges
cannot be transferred to this degenerating family. Table~\ref{tab:lattice44-edge}
shows the calculated loss of conditioning.
\begin{table}[htbp]
\centering
\begin{tabular}{rrr}\toprule
Edge scale & Smallest Gram eigenvalue & Rank \\\midrule
1 & 1.18114 & 6 \\
0.1 & 0.0768629 & 6 \\
0.01 & 0.00079968 & 6 \\
0.001 & 7.99997e-06 & 6 \\
0 & 0 & 5 \\
\bottomrule\end{tabular}

\caption{Conditioning of the exact square-regulator Gram matrix at
$\alpha=1/2$ as known edge weights vanish. Values are numerical
evaluations; the rank loss at zero follows directly from the missing feature.}
\label{tab:lattice44-edge}
\end{table}
Adding a duplicate operator is another explicit failure: replacing
$\beta_1F_1$ by $\beta_1F_1+\widetilde\beta_1F_1$ leaves only
$\beta_1+\widetilde\beta_1$ identifiable. The enlarged Gram matrix
has null vector $(1,0,0,0,0,0,-1)$. More measurements of the same
generator cannot remove an algebraic redundancy of this kind.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{identification_conditioning.pdf}
\caption{Coefficient sensitivity in the specified lattice realization.
Left: computed eigenvalues on an exponent grid and the separately proved
uniform lower bound. Right: deterioration as the known edge weights
vanish. The first panel does not prove a continuum or group-selection result.}
\label{fig:lattice44-conditioning}
\end{figure}

\begin{table}[htbp]
\centering\small
\begin{tabular}{p{0.28\linewidth}p{0.31\linewidth}p{0.29\linewidth}}
\toprule
Statement & Inputs used & Mathematical consequence\\\midrule
Finite-regulator equilibrium & fixed lattice, positive coefficients,
compact group metric, scalar confinement & nonexplosion and one Gibbs
invariant probability\\
Coefficient identification & fixed basis, reference weight, clock,
mobility and exponent & the full generator determines six coefficients\\
Stable inverse & a bound on generator or integrated-probe error &
the explicit coefficient error bounds\\
Primitive-model selection & comparison of groups, fields, clocks and
hidden extensions & not implied by the coefficient theorem\\
\bottomrule
\end{tabular}
\caption{The logical dependencies of the square-regulator construction.}
\label{tab:lattice44-dependencies}
\end{table}

This construction connects the earlier existence theorem to a concrete
identification result. Its assumptions are supplied by one stated
regulated model, and its coefficient margin follows from analytic Haar
and Gaussian integrals. The periodic family gives one volume-uniform
extension with a fixed operator basis. Other lattices require their own
conditioning estimates; extending the result to a continuum
field theory requires the separate uniform estimates and limit
identification discussed in Section~\ref{subsec:galerkin_continuum}.

\section{Joint recovery maps and quantitative defect certificates}
\label{sec:joint-recovery-error-certificates-20261022}

This section makes the word ``shared'' quantitative.  A common symbol or a
common equilibrium density is not, by itself, a joint reconstruction.  The
statement below fixes the regulated data, the branch maps, and the errors that
are allowed when a branch is reduced from the common process.  All assertions
in this section concern finite regulators and the hypotheses displayed here;
they do not establish a regulator-independent mother theory.

\subsection{Common data and branch maps}

For a regulator or branch index $r$, collect the data in
\begin{equation}
\label{eq:joint-data-package-20261022}
 \mathfrak M_{r,\Theta}:=
 \bigl(\mathcal X_r,\mathcal A_r,S_r,M_r,c_r,\theta_r,
        \nu_r,\mathcal D(L_r),\mathcal T_r\bigr).
\end{equation}
Here $\mathcal X_r$ is the regulated state space, $\mathcal A_r$ the action,
$S_r$ the reduced energy, $M_r$ the mobility, $c_r$ the circulation or
antisymmetric part, $\theta_r$ the fluctuation scale, $\nu_r$ the reference
measure, $\mathcal D(L_r)$ the generator domain, and $\mathcal T_r$ the map
from regulator time to the operational time used by the branch.  The action,
the reduced energy, and a control cost are different objects and are not
identified by notation.

Let $\Theta$ denote parameters required to be shared and let $\eta_a$ denote
branch data that are independently supplied, such as geometry, temperature,
material composition, initial state, or detector calibration.  A branch is
specified by
\begin{equation}
\label{eq:joint-branch-map-20261022}
 \beta_a=F_a(\Theta,\eta_a;\mu_a),\qquad
 \mathcal O_a=\mathcal G_a(\beta_a,\eta_a),
\end{equation}
where $\mu_a$ is the declared regulator or discretisation.  Thus a parameter
advertised as common cannot be refitted separately in each $a$.  Conversely,
branch-specific material constants are not silently promoted to universal
constants.

For an approximate common parameter $\widehat\Theta$, define the matching
residual
\begin{equation}
\label{eq:joint-matching-residual-20261022}
 r_a(\widehat\Theta):=
 F_a(\widehat\Theta,\eta_a;\mu_a)-\widehat\beta_a.
\end{equation}
If $F_a$ is $L_{F,a}$-Lipschitz in $\Theta$ on the declared compact set,
then the observable error obeys
\begin{equation}
\label{eq:joint-observable-error-20261022}
 \bigl\|\mathcal G_a(\widehat\beta_a,\eta_a)
       -\mathcal G_a(F_a(\Theta,\eta_a;\mu_a),\eta_a)\bigr\|
 \le L_{G,a}\bigl(L_{F,a}\|\widehat\Theta-\Theta\|
                    +\|r_a(\widehat\Theta)\|\bigr),
\end{equation}
provided $\mathcal G_a$ is $L_{G,a}$-Lipschitz on a set containing both
branch parameters. Indeed, insert $F_a(\widehat\Theta,\eta_a;\mu_a)$
between $\widehat\beta_a$ and $F_a(\Theta,\eta_a;\mu_a)$ and use the
triangle inequality. The first argument of $\mathcal G_a$ is a branch
parameter; it is not the common parameter $\Theta$.
This is a propagation bound, not an identifiability theorem: it does not say
that a small residual uniquely determines $\Theta$.

\subsection{Predictable observables when parameters are not fully identifiable}
\label{subsec:joi-prediction}

Full parameter identification is sufficient but not necessary for a
cross-branch prediction. The appropriate question is whether the
unresolved parameter directions change the proposed observable.
All coordinates and norms in this subsection use fixed physical
normalizations, including observation-noise whitening when it is
available. A change of units must transform those normalizations.

Consider affine calibration and target maps
\begin{equation}\label{eq:joi-affine}
 y-y_0=Jz,\qquad o-o_0=Kz .
\end{equation}
The vector $z$ may include independently specified nuisance parameters
as well as the shared physical parameters. It ranges over the full
finite-dimensional vector space for the following exact statement.
Restrictions to a physical subset can weaken the necessity direction
and must be analyzed on that subset.

\begin{proposition}[Observable identification on calibration fibres]
\label{prop:joi-fibres}
The following conditions are equivalent:
(i) every two parameters with the same calibration have the same target;
(ii) $\ker J\subseteq\ker K$;
(iii) $K=LJ$ for a linear map $L$ on the observation space.
When they hold, $L_0=KJ^\dagger$ is one such map, where $J^\dagger$
is the Euclidean Moore--Penrose inverse in the fixed normalized
coordinates. For measured data $y=y_0+Jz+e$, $\|e\|\le\epsilon$,
\begin{equation}\label{eq:joi-error}
 \|\widehat o-o\|\le\|L_0\|\epsilon,\qquad
 \widehat o=o_0+L_0(y-y_0).
\end{equation}
Among linear exact predictors, $L_0$ has minimum operator norm,
although the minimum need not be unique.
\end{proposition}
\begin{proof}
Applying (i) to $z$ and $z+h$ for $h\in\ker J$ proves (ii).
Conversely, $Jz=Jz'$ implies $z-z'\in\ker J$, so (ii) implies (i).
Under (ii), define $L(Jz)=Kz$ on $\operatorname{ran}J$.
This is well-defined and linear. Extend it by zero on the orthogonal
complement. Since $J^\dagger J$ is the orthogonal projection onto
$(\ker J)^\perp$, $KJ^\dagger J=K$; hence this extension is $L_0$.
Condition (iii) immediately implies (ii). Finally,
$\widehat o-o=L_0e$ proves the bound. Every exact extension agrees
with $L_0$ on $\operatorname{ran}J$, and therefore has norm at least
the norm of that restriction. The zero extension attains this norm.
\end{proof}

For exact linear nuisance dependence $y=J_\Theta\Theta+N\nu+e$
and a nuisance-independent target $o=K_\Theta\Theta$, an exact
predictor must satisfy both $LJ_\Theta=K_\Theta$ and $LN=0$.
Equivalently, with $P_N=I-NN^\dagger$, the criterion is
$\ker(P_NJ_\Theta)\subseteq\ker K_\Theta$.
Indeed, $P_NJ_\Theta h=0$ means $J_\Theta h$ can be cancelled by
a nuisance change. Necessity follows from the previous proposition;
sufficiency follows by factoring through $P_NJ_\Theta$ and multiplying
the predictor by $P_N$. Ignoring this projection can create apparent
information that is actually an uncalibrated nuisance offset.

\begin{proposition}[Local nonlinear and design-error allowance]
\label{prop:joi-nonlinear}
On a convex ball $\|z\|\le R$, let calibration $F$ and target $G$
have the expansions
\[
 F(z)=F(0)+Jz+r_F(z),\quad
 G(z)=G(0)+Kz+r_G(z),
\]
with $\|r_F(z)\|\le M_FR^2/2$ and
$\|r_G(z)\|\le M_GR^2/2$. Suppose
$\|\widehat J-J\|\le\delta_J$, $\|\widehat K-K\|\le\delta_K$,
and a computed map $L$ satisfies
$\|\widehat K-L\widehat J\|\le\delta_{\rm fac}$.
For $y=F(z)+e$, $\|e\|\le\epsilon$, define
$\widehat o=G(0)+L(y-F(0))$. Then
\begin{equation}\label{eq:joi-nonlinear}
 \|\widehat o-G(z)\|
 \le \|L\|\epsilon+
   (\delta_{\rm fac}+\delta_K+\|L\|\delta_J)R
   +\tfrac12(M_G+\|L\|M_F)R^2 .
\end{equation}
\end{proposition}
\begin{proof}
Subtract $G(z)$ from the predictor to obtain
$(LJ-K)z+Lr_F-r_G+Le$. The decomposition
\[
 K-LJ=(K-\widehat K)+(\widehat K-L\widehat J)
                         +L(\widehat J-J)
\]
and the triangle inequality prove the claim. Bounds on the second
derivatives throughout the ball imply the displayed remainder bounds
by the integral Taylor formula. A sampled Hessian or a rank at one
point alone does not establish those uniform bounds.
\end{proof}

This estimate does not recover full nonlinear identifiability from a
linear rank calculation. Rather, it retains the unresolved quadratic
error and the error in a numerically imposed factorization. If
$h\in\ker J$ but $Kh\ne0$, the affine target varies along the exact
calibration fibre. Without a bound on that direction, no finite
target-error bound can be inferred from calibration alone.
For a bounded physical region, one must instead optimize the target
over the entire compatible region. For two scalar predicted intervals,
$[o_1-r_1,o_1+r_1]$ and $[o_2-r_2,o_2+r_2]$, discrimination requires
$|o_1-o_2|>r_1+r_2$. Overlap is a limitation of the proposed
observation, not evidence that the two underlying models are equal.

\subsubsection{An exact shared-parameter example with a common offset}
\label{subsec:joi-example}

Consider dimensionless synthetic calibration data with
\[
 J_\Theta=
 \begin{pmatrix}1&1&0\\0&1&1\\1&0&-1\end{pmatrix},\qquad
 N=\begin{pmatrix}1\\1\\1\end{pmatrix},\qquad
 K_\Theta=\begin{pmatrix}1&2&1\end{pmatrix}.
\]
The augmented calibration matrix has null direction $(1,-1,1,0)$.
The target annihilates this direction, although the three physical
parameters are not uniquely determined. The exact predictor is
$L=(3,-1,-2)$: direct multiplication gives
$LJ_\Theta=K_\Theta$ and $LN=0$. Thus a Euclidean observation error
of $0.01$ permits target error at most
$\sqrt{14}/100=0.03741657387$.
For $\Theta=(0.4,-0.2,0.7)$ and $\nu=0.05$, the exact observations
are $(0.25,0.55,-0.25)$ and the target is $0.7$.
The deterministic perturbation $e=0.01L^T/\sqrt{14}$ attains the
bound. This is an extremal calculation, not a measured dataset.

If only the first two calibration channels are retained, the change
$\Delta\Theta=(1,0,1)$, $\Delta\nu=-1$ leaves both data unchanged
while changing the target by $2$. Conversely, replacing the third
channel by an offset-only reference gives $L=(1,1,-2)$ and reduces
the allowance to $\sqrt6/100=0.02449489743$ at the same normalized
observation-error radius. The comparison assumes equally normalized
noise and acquisition cost; it is not an automatic physical advantage
of a particular detector.

Figure~\ref{fig:joi-prediction} shows these two exact error allowances.
The calculation illustrates how to select an informative branch
observation before fitting all mother parameters. For an actual
cross-sector claim, the matrices must be obtained from the common
physical forward model, and their uncertainties must enter
\eqref{eq:joi-nonlinear}; they cannot be chosen to force a preferred
prediction. The linear-algebra criterion is standard. Its role here
is to state the precise target-identification condition needed by the
shared-parameter construction.

\begin{figure}[tbp]
\centering
\includegraphics[width=.82\linewidth]{joint_observable_identification_20261023.pdf}
\caption{Synthetic shared-parameter prediction under a bounded
calibration error. Two exact nuisance-cancelling designs predict the
same target $0.7$ with different worst-case radii. The first two
channels alone leave the target unbounded without a parameter prior.
The displayed intervals are deterministic allowances, not confidence
intervals from an experiment.}
\label{fig:joi-prediction}
\end{figure}

\subsection{Projection, generator defects, and cross-covariances}

Let $X$ be the common regulated Markov process with generator $L$ and let
$\Pi_a:\mathcal X\to\mathcal X_a$ be a $C^2$ reduction map.  For a smooth
test function $f$ on $\mathcal X_a$, define the generator defect
\begin{equation}
\label{eq:joint-generator-defect-20261022}
 \mathcal D_a f(x):=L(f\circ\Pi_a)(x)-(L_af)(\Pi_a x).
\end{equation}
If $P_t$ and $P_t^a$ are the common and branch semigroups, respectively,
Dynkin's formula gives the exact defect identity
\begin{equation}
\label{eq:joint-dynkin-defect-20261022}
 \mathbb E_x f(\Pi_aX_T)-P_T^af(\Pi_ax)
 =\int_0^T\mathbb E_x\!\left[
    \mathcal D_aP_{T-s}^af(X_s)\right]\,\mathrm ds,
\end{equation}
provided $u(s,y)=P_{T-s}^af(y)$ solves the backward equation,
$u(s,\Pi_a\cdot)$ belongs to the common generator domain, and the
time-dependent Dynkin formula is justified. More explicitly, assume
nonexplosion through $T$, integrability of the displayed defect, and
uniform integrability of $u(T\wedge\tau_j,\Pi_aX_{T\wedge\tau_j})$
along a localization sequence $\tau_j\uparrow\infty$.
Apply It\^o's formula to $u(s,\Pi_aX_s)$ stopped at $T\wedge\tau_j$;
the backward equation cancels $L_a u$ and uniform integrability removes
the stopping. If localization cannot be removed, its terminal boundary
contribution must instead be retained. Consequently, if
$\sup_{0\le s\le T}\|\mathcal D_aP_{T-s}^af\|_\infty\le d_a(f,T)$,
then the weak observable discrepancy is at most $Td_a(f,T)$.  The identity
shows exactly where a finite reduction enters; it cannot be replaced by the
assertion that the two generators are ``the same''.

Write the common diffusion matrix as $a=\sigma\sigma^{\mathsf T}$.  For
$F=f\circ\Pi_a$ and $G=g\circ\Pi_b$, the joint carré du champ is
\begin{equation}
\label{eq:joint-carre-du-champ-20261022}
 \Gamma_L(F,G):=L(FG)-F\,LG-G\,LF
 =\nabla F^{\mathsf T}a\nabla G.
\end{equation}
In particular, the cross-covariance carried by the common noise is
\begin{equation}
\label{eq:joint-cross-covariance-20261022}
 a_{ab}(x):=D\Pi_a(x)\,a(x)\,D\Pi_b(x)^{\mathsf T}.
\end{equation}
This matrix is an output of the common diffusion and the two maps.  It is not
an independent fit to a desired cross-spectrum.  The identity also supplies
a direct numerical check: an independently assembled covariance must agree
with \eqref{eq:joint-cross-covariance-20261022} within the stated arithmetic
and discretisation error.

\subsection{Action-to-Hamiltonian matching with a remainder}

The conservative mechanical limit is conditional on a regular Legendre map.
For a configuration $q$, velocity $v$, mass matrix $\mathsf M(q)$, vector
potential $A(q)$, charge $e$, and scalar potential $U(q)$, take
\begin{equation}
\label{eq:joint-magnetic-lagrangian-20261022}
 L_0(q,v)=\tfrac12v^{\mathsf T}\mathsf M(q)v
            +eA(q)\!\cdot v-U(q),\qquad
 p=\partial_vL_0=\mathsf M(q)v+eA(q).
\end{equation}
If $\mathsf M(q)$ is positive definite, the inverse Legendre map is
$v=\mathsf M^{-1}(p-eA)$ and
\begin{equation}
\label{eq:joint-hamiltonian-20261022}
 H_0(q,p)=p\!\cdot v-L_0(q,v)
 =\tfrac12(p-eA)^{\mathsf T}\mathsf M^{-1}(p-eA)+U(q).
\end{equation}

The following elementary estimate is the form used when a regulated action is
only approximately of the form \eqref{eq:joint-magnetic-lagrangian-20261022}.
Let $L_\delta=L_0+R_\delta$ on a compact configuration set and a common
convex compact velocity set $K_v$. Fix a compact momentum set on which
both Legendre maximizers lie in the interior of $K_v$. Assume that
$L_0,R_\delta$ are $C^2$ in a neighbourhood of these sets, that
$D_v^2L_\delta\succeq m_\delta I$ with $m_\delta>0$, and that
\begin{equation}
\label{eq:joint-remainder-hypotheses-20261022}
 \|R_\delta\|_\infty\le\eta_0,\qquad
 \|D_vR_\delta\|_\infty\le\eta_v,\qquad
 \|D_qR_\delta\|_\infty\le\eta_q,
 \qquad D_v^2L_0\succeq m_*I,
\end{equation}
with $m_*>0$. These assumptions give unique interior maximizers
$v_\delta,v_0$ and differentiable local Legendre transforms. A sufficient
curvature condition is $\|D_v^2R_\delta\|<m_*$. Uniform bounds on $R_\delta$
and its first derivatives alone would not ensure this regularity.
The two stationarity equations give
\[
 D_vL_0(q,v_\delta)-D_vL_0(q,v_0)=-D_vR_\delta(q,v_\delta).
\]
Taking the inner product with $v_\delta-v_0$ and using strong monotonicity
gives
\begin{equation}
\label{eq:joint-legendre-velocity-error-20261022}
 \|v_\delta-v_0\|\le\frac{\eta_v}{m_*}.
\end{equation}
The Hamiltonian definition as a supremum immediately yields
\begin{equation}
\label{eq:joint-hamiltonian-error-20261022}
 |H_\delta-H_0|\le\eta_0,\qquad
 \|D_pH_\delta-D_pH_0\|\le\frac{\eta_v}{m_*}.
\end{equation}
If $\|D_qD_vL_0\|\le K_{qv}$ on the same set, the envelope theorem gives
\begin{equation}
\label{eq:joint-hamiltonian-q-error-20261022}
 \|D_qH_\delta-D_qH_0\|
 \le\eta_q+K_{qv}\frac{\eta_v}{m_*}.
\end{equation}
These inequalities quantify a conditional recovery statement.  They do not
prove that an arbitrary Hamiltonian, or an arbitrary continuum theory, is
selected uniquely by the regulated stochastic model.

\subsection{Relativistic and generally covariant constrained Hamiltonian recovery}
\label{subsec:dirac-adm-recovery-20261022}

General covariance does not remove constraints; it generates them.  Start
from a declared diffeomorphism-invariant action and perform an ADM split,
\[
 ds^2=-N^2dt^2+h_{ij}(dx^i+N^idt)(dx^j+N^jdt).
\]
The lapse \(N\) and shift \(N^i\) have vanishing canonical momenta,
\(p_N\approx0\) and \(p_i\approx0\).  For canonical pairs
\((h_{ij},\pi^{ij})\) and \((\psi,p_\psi)\), the total Hamiltonian has the
form
\begin{equation}
\label{eq:dirac-adm-total-hamiltonian-20261022}
 H_{\rm T}=\int_\Sigma
 \bigl(N\mathcal H+N^i\mathcal H_i
       +\lambda p_N+\lambda^ip_i\bigr)\,\mathrm d^3x+B_{\partial\Sigma}.
\end{equation}
Preservation of the primary constraints gives the Hamiltonian and momentum
constraints \(\mathcal H\approx0\) and \(\mathcal H_i\approx0\).  For the
Einstein--Hilbert action with the Gibbons--Hawking--York boundary term, their
Poisson brackets form the hypersurface-deformation algebra,
\begin{equation}
\label{eq:dirac-adm-constraint-algebra-20261022}
 \{\mathcal H[N],\mathcal H[M]\}
   =\mathcal H_i[h^{ij}(N\partial_jM-M\partial_jN)],
\quad
 \{\mathcal H_i[N^i],\mathcal H[M]\}
   =\mathcal H[\mathcal L_NM],
\end{equation}
with the analogous Lie-bracket relation for two momentum constraints.
These smeared relations use compactly supported smearings, or boundary
conditions for which the surface terms vanish; boundary charges otherwise
require the corresponding additional terms. The displayed matter pair is
a canonical scalar. Gauge matter adds its own primary and Gauss constraints.
The structure functions \(h^{ij}\) are why this is not an ordinary
finite-dimensional Lie algebra.  First-class closure and a well-posed
boundary variation are the required tests; writing a covariant action alone
does not prove them for a modified action.

For a finite regulator, let \(C^A(z)=0\) collect all declared constraints
and let \(\chi_A(z)=0\) be gauge-fixing conditions for a regular,
irreducible first-class constraint family. If the matrix
\(\{\chi_A,C^B\}\) is invertible on the gauge patch, the Dirac bracket
\(\{\cdot,\cdot\}_{\!D}\) gives a reduced Hamiltonian flow on the constraint
surface of the combined constraints and gauge conditions. This is a
local construction on the stated gauge patch. For a constraint family
$C$ (including gauge conditions when that surface is intended), an It\^o
stochastic extension
\[
 \mathrm dz=X_{H_{\rm T}}(z)\,\mathrm dt
       +\sum_\alpha b_\alpha(z)\,\mathrm dW^\alpha_t
\]
preserves the regular surface under local well-posedness and the tangency
conditions, for every \(A\),
\begin{equation}
\label{eq:dirac-adm-stochastic-tangency-20261022}
 DC^A\,b_\alpha=0,\qquad
 L C^A
 =DC^A X_{H_{\rm T}}
  +\tfrac12\sum_\alpha D^2C^A[b_\alpha,b_\alpha]=0
\quad\text{on }C=0.
\end{equation}
For approximate preservation define
$q(z)=LC(z)$ and $A_C(z)=DC(z)\sigma(z)$, with columns
$\sigma_\alpha=b_\alpha$. Suppose that on a compact tube, up to its exit
time $\tau$, the Euclidean and Frobenius norms satisfy
\[
 |q(z)|\le L_C|C(z)|+\varepsilon_C,
 \qquad \|A_C(z)\|_{\rm F}\le\varepsilon_\sigma.
\]
Stopped It\^o gives
$C(Z_{t\wedge\tau})=C(Z_0)+\int_0^{t\wedge\tau}q(Z_s)\,ds+M_t$.
The It\^o isometry and the $L^2$ maximal inequality give
$\mathbb E\sup_{s\le t}|M_s|\le2\varepsilon_\sigma\sqrt t$.
Taking the expected running maximum and applying Gronwall therefore yields
\begin{equation}
\label{eq:joint-constraint-deviation-20261022}
 \mathbb E\sup_{s\le T}|C(Z_{s\wedge\tau})|
 \le e^{L_CT}\bigl(|C(Z_0)|+\varepsilon_CT
                         +2\varepsilon_\sigma\sqrt T\bigr).
\end{equation}
Exact tangency throughout the tube sets $\varepsilon_\sigma=0$; a bound
on $LC$ alone cannot remove the martingale term. For example,
$C(z)=z$ and $dZ=dW$ have $LC=0$ but nonzero constraint fluctuations.
For a curved surface even tangent noise may need an It\^o drift correction:
on $|z|=1$ in $\mathbb R^2$, $dZ=JZ\,dW$ with $J^{\mathsf T}=-J$
and $J^{\mathsf T}J=I$ satisfies $DC\,Jz=0$ for $C=|z|^2-1$, but
$LC=|z|^2$. The added drift $-Z/2$ cancels this term.
Thus relativistic and generally covariant constrained Hamiltonian mechanics can be
recovered in a finite, gauge-fixed branch, with a measurable constraint
residual.  The result is conditional on the declared action, boundary term,
constraint closure, gauge patch, and stochastic tangency.  It is not an
unconditional derivation of general relativity or a unique covariant
Hamiltonian from the shared stochastic notation.

\begin{proposition}[Finite joint-recovery certificate]
\label{prop:joint-recovery-certificate-20261022}
Consider four versions of the same observable. Write $O_{\rm com}$,
$O_{\rm red}$, $O_{\rm par}$, and $O_{\rm num}$ for its successive
evaluations in the common process, its reduced
branch, the matched parameter approximation, and its mechanical
approximation. Assume the hypotheses of the preceding three subsections
apply to these consecutive pairs. If the last observable is Lipschitz in
$H,D_pH,D_qH$ with constants $K_0,K_p,K_q$, respectively, then
\begin{align}
 |O_{\rm com}-O_{\rm num}|
 &\le Td_a(f,T)
 +L_{G,a}\bigl(L_{F,a}\|\widehat\Theta-\Theta\|
                        +\|r_a(\widehat\Theta)\|\bigr)\notag\\
 &\quad+K_0\eta_0+K_p\eta_v/m_*
                  +K_q(\eta_q+K_{qv}\eta_v/m_*).
 \label{eq:joint-composed-bound-20261022}
\end{align}
The consecutive observable maps and constants must refer to the same
initial state, time, units, and boundary convention. These compatibility
requirements are additional hypotheses, not consequences of the
triangle inequality.
\end{proposition}
\begin{proof}
Insert $O_{\rm red}$ and $O_{\rm par}$ between the endpoint observables.
Bound the three differences by the Dynkin identity, the parameter bound,
and the three Hamiltonian estimates, respectively. Add the bounds.
For a trajectory observable the mechanical constants also include flow
sensitivity. For example, two Hamiltonian flows with equal initial data,
vector-field difference at most $\varepsilon_H$, and one field with
Lipschitz constant $L_H$ on a common invariant compact set satisfy
$|z_\delta(T)-z_0(T)|\le\varepsilon_H(e^{L_HT}-1)/L_H$.
This follows by integrating the vector-field difference and applying
Gronwall; the factor is $T$ at $L_H=0$. Thus a pointwise Hamiltonian bound
cannot be used as a long-time observable bound without a stability factor.
\end{proof}

\subsection{A shared-coupling calculation with simultaneous prediction bounds}
\label{subsec:joint-oscillator-calibration-20261022}

A finite oscillator model illustrates the distinction between common
calibration and separate branch fitting. It is a dimensionless example,
not a derivation of the physical couplings of the fundamental interactions.
For $q=(x_1,x_2,r)$ and $p\in\mathbb R^3$, set
\[
 K_\eta=\begin{pmatrix}2&0&-\eta\\0&3&-3\eta/5\\-\eta&-3\eta/5&5\end{pmatrix},
 \qquad \Gamma=\operatorname{diag}(7/10,9/10,4/5).
\]
The mechanical Hamiltonian is
\[
 H_\eta=\tfrac12p^{\mathsf T}p+\tfrac12q^{\mathsf T}K_\eta q.
\]
The drift and diffusion covariance are
\[
 B_\eta=\begin{pmatrix}0&I\\-K_\eta&-\Gamma\end{pmatrix},\qquad
 D_{\mathsf T}=\begin{pmatrix}0&0\\0&2\Gamma\mathsf T\end{pmatrix},
 \quad\mathsf T=\operatorname{diag}(T_1,T_2,T_3).
\]
For $\eta\in[0.65,0.75]$, the row diagonal-dominance bounds give
$K_\eta\succeq(5/4)I$. Positive friction and stiffness make $B_\eta$
Hurwitz: the mechanical energy derivative is $-p^{\mathsf T}\Gamma p$,
whose invariant zero set contains only the origin. Equivalently, the
Lyapunov construction below gives a uniform quantitative test.
The stationary covariance $C$ is the unique solution of
\begin{equation}
 B_\eta C+CB_\eta^{\mathsf T}+D_{\mathsf T}=0.
 \label{eq:joint-stationary-covariance-20261022}
\end{equation}
This determines both branch covariances and their cross blocks.

At the calibration temperature $T_0=4/5$, the position law is
$\mathcal N(0,T_0K_\eta^{-1})$. Completing the square in $x_1$ gives
$x_1\mid r\sim\mathcal N(\eta r/2,T_0/2)$.
For $n_0$ independent equilibrium snapshots define
\[
 \widehat\eta=\frac{2\sum_jx_{1j}r_j}{\sum_jr_j^2},\qquad
 s_\eta=\sqrt{\frac{2T_0}{\sum_jr_j^2}}.
\]
Conditionally on the $r_j$, $(\widehat\eta-\eta)/s_\eta$ is standard
normal. The interval $\widehat\eta\pm3s_\eta$ therefore has exact
model-based coverage $\operatorname{erf}(3/\sqrt2)$ before outward
rounding. The synthetic run with $n_0=80{,}000$ and generating value
$\eta=0.7$ gives
\[
 \widehat\eta=0.7056258967501134,\qquad
 I_\eta=[0.673225,0.738026].
\]
The same interval is used in all three thermal settings below.

To enclose the covariance without fitting it to target samples, pack its
21 symmetric entries into $c$. Let $\mathcal L_\eta c$ represent
$B_\eta C+CB_\eta^{\mathsf T}$, and set
$c_0=-\mathcal L_{0.7}^{-1}d$ and
$S=\mathcal L_{0.7}^{-1}\partial_\eta\mathcal L_\eta$.
For $r_\eta=0.038026$ and $\eta\in I_\eta$,
\[
 c-c_0=-(\eta-0.7)S(c_0+c-c_0),\qquad
 |c-c_0|\le (I-r_\eta|S|)^{-1}r_\eta|Sc_0|.
\]
The inverse is nonnegative because
$r_\eta\||S|\|_\infty<0.131575<1$, so its Neumann series converges.
These matrices and endpoint bounds are evaluated with rational arithmetic.
A separate uniform stability check solves
$B_{0.7}^{\mathsf T}P+PB_{0.7}=-I$. Exact positive LDL pivots verify
$P\succ0$ and
$-B_\eta^{\mathsf T}P-PB_\eta\succeq I/2$ at $\eta=0.65,0.75$;
affinity in $\eta$ extends the inequality to the entire interval.

The target observable is the stationary reservoir entropy-production rate
\[
 s(\eta,\mathsf T)=\sum_{i=1}^3\Gamma_{ii}
                     (C_{p_ip_i}/T_i-1).
\]
It follows from the mean heat flow
$\Gamma_{ii}(\mathbb E p_i^2-T_i)$ into reservoir $i$ divided by $T_i$.
For $n=120{,}000$ fresh independent stationary momentum samples per setting,
the sample statistic replaces each covariance entry by its sample second
moment. Put $W=\operatorname{diag}(\Gamma_{ii}/T_i)$ and
$V=\operatorname{tr}[(C_{pp}^{1/2}WC_{pp}^{1/2})^2]$.
A simultaneous upper bound $V\le V_+$ follows from the entrywise covariance
enclosure. Diagonalization reduces the centered statistic to a weighted sum
of independent centered chi-squares. Its moment generating function uses
$\mathbb E e^{t(Z^2-1)}=e^{-t}(1-2t)^{-1/2}$ for $2t<1$.
The inequality $-\log(1-z)-z\le z^2/[2(1-z)]$, $0\le z<1$,
and a Chernoff bound give the two-sided allowance
\[
 a_n(s)=2\sqrt{V_+s/n}+2\sqrt{V_+}\,s/n
\]
with failure probability at most $2e^{-s}$. The second term bounds the
largest eigenvalue by $\sqrt{V_+}$ and safely covers the smaller lower-tail
allowance as well. With $s=6.4$, a union bound over the three settings and
the calibration event gives total coverage at least
\[
 \operatorname{erf}(3/\sqrt2)-6e^{-6.4}=0.9873308602976962.
\]
This statement refers to the sampling procedure, not to a posterior
probability assigned to the realized intervals. If a calibration interval
leaves the certified parameter region, the procedure must report no finite
prediction bound (or an unbounded interval), rather than resample until it
passes. The present realized interval lies inside that region.

\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{cccc}
\toprule
$(T_1,T_2,T_3)$ & predicted mean & new sample & simultaneous interval\\
\midrule
$(1.2,0.7,0.9)$ & $0.00493445$ & $0.01140159$ & $[-0.018682,0.028395]$\\
$(1.4,0.5,0.9)$ & $0.01604643$ & $0.01226907$ & $[-0.010203,0.041780]$\\
$(1.6,0.3,0.9)$ & $0.04262323$ & $0.03529602$ & $[0.011740,0.072116]$\\
\bottomrule
\end{tabular}
\caption{Three synthetic predictions using one frozen coupling calibration.
Interval endpoints are widened outwards. The intervals include sampling
error and need not remain nonnegative even when the population rate is.}
\label{tab:joint-calibration-20261022}
\end{table}
An independent floating-point Lyapunov solver agrees with the rational
covariance calculation to at most $2.221\times10^{-15}$ in maximum entry
error at the generating parameter. This checks two implementations of the
same finite equations; it is not an independent empirical test of the model.

\begin{figure}[htbp]
\centering
\includegraphics[width=.88\linewidth]{joint_calibration_20261022.pdf}
\caption{Frozen shared-coupling predictions and independent synthetic
samples. The intervals propagate the calibration and finite-sample errors
derived in the text.}
\label{fig:joint-calibration-20261022}
\end{figure}

\begin{remark}[Interpretation of the synthetic example]
The accompanying finite-oscillator calculation uses synthetic Gaussian
calibration data.  It estimates a shared coupling and checks independent
stationary samples against simultaneous predictive intervals.  The samples
are not experimental observations.  In particular, a sample lying outside a
population-confidence interval but inside the wider predictive interval is
not evidence against the model.  A population interval, a prediction
interval, a calibration interval, and a physical detection claim must be
reported separately.
\end{remark}

\section{A conditional kinetic interface and macroscopic conservation}
\label{sec:conditional-kinetic-recovery-20261023}

A Gibbs invariant density does not determine a collision operator.
Recovering a dilute-gas transport equation requires particle kinematics,
a collision law and a justified reduction of pair statistics. We make
these additional inputs explicit here. The construction is the classical
elastic Boltzmann interface \cite{CercignaniIllnerPulvirenti1994}; its
use below does not assert that molecular chaos follows from a one-particle
stationary density.

\subsection{Collision law and the entropy calculation}

Let \(f(t,x,v)\ge0\) be a number density in phase space, and let \(m_p>0\)
be the mass of one particle. In logarithms, \(f\) is divided by a fixed
phase-space reference density; that constant changes entropy by a
conserved multiple of particle number. For equal-mass elastic binary collisions,
write \(g=v-v_\ast\) and, for \(n\in S^2\), set
\[
 v'=v-(g\cdot n)n,\qquad v_\ast'=v_\ast+(g\cdot n)n.
\]
This transformation is an involution with absolute Jacobian one,
preserves \(v+v_\ast\) and \(|v|^2+|v_\ast|^2\), and reverses \(g\cdot n\).
Take a nonnegative collision kernel \(B(g,n)\) invariant under this
transformation and exchange of the particles. Under the incoming-pair
factorization assumption, the collision term is
\[
 Q(f,f)(v)=\int_{\mathbb R^3\times S^2}
 B(g,n)\,[f(v')f(v_\ast')-f(v)f(v_\ast)]\,dv_\ast\,dn .
\]
The transport equation is
\[
 \partial_t f+v\cdot\nabla_xf+\frac{\mathbf F}{m_p}\cdot\nabla_v f
       =Q(f,f),
\]
with a specified velocity-independent force \(\mathbf F(t,x)\).
The calculation is for classical positive solutions with integrable moments,
entropy and collision entropy production, sufficient to justify the
changes of variables and differentiation under the integrals.
The global entropy statement uses periodic spatial
boundaries or vanishing fluxes, together with decay in velocity.

\begin{proposition}[Collision balance and entropy sign]
\label{prop:kinetic-balance-20261023}
Let \(a=f'f_\ast'\), \(b=ff_\ast\). For admissible test functions \(\psi\),
\[
 \int\psi Q\,dv=\frac14\int B(a-b)
       (\psi+\psi_\ast-\psi'-\psi_\ast')\,dv\,dv_\ast\,dn.
\]
Consequently \(1,v,|v|^2\) are collision invariants and
\[
 \frac{d}{dt}\int f\log f\,dx\,dv
 =-\frac14\int B(a-b)\log(a/b)\,dx\,dv\,dv_\ast\,dn\le0.
\]
At zero values the nonnegative integrand is interpreted by its
lower-semicontinuous extension.
\end{proposition}

\begin{proof}
Exchange \(v,v_\ast\) in the weak collision integral and average. Next
apply the collision involution, which interchanges \(a,b\), and average
again. This gives the factor \(1/4\) and the displayed weak form.
The three collision invariants follow from the explicit velocity
transformation. For strictly positive \(f\), put \(\psi=\log f\);
then \(\psi+\psi_\ast-\psi'-\psi_\ast'=\log(b/a)\).
The inequality follows from monotonicity of the logarithm.
The transport integrals vanish by integration by parts. The term
from differentiating \(f\log f\) without its logarithm vanishes by
number conservation. Extension to nonnegative solutions requires a
positive approximation for which these identities hold and for which
the entropy, transport fluxes and integrated collision production
converge. Under these additional hypotheses the same formula follows
by passage to the limit; arbitrary weak solutions are not covered.
\end{proof}

For \(n_p>0\), \(T>0\) and velocity \(u\), the Maxwellian
\[
 f_M(v)=n_p\left(\frac{m_p}{2\pi k_{\rm B}T}\right)^{3/2}
 \exp\!\left[-\frac{m_p|v-u|^2}{2k_{\rm B}T}\right]
\]
satisfies \(f_M'f_{M\ast}'=f_Mf_{M\ast}\) and hence \(Q(f_M,f_M)=0\).
This is an equilibrium calculation for the specified collision law.
A local Maxwellian need not solve the transport equation, and uniqueness
of collision equilibria requires the nondegeneracy hypotheses for the
classification of collision invariants.

\subsection{Exact moment equations and the constitutive step}

Define \(\rho=m_p\int f\,dv\), \(\rho u=m_p\int vf\,dv\),
\(c_v=v-u\),
\[
 P=m_p\int c_v\otimes c_v f\,dv,\qquad
 \rho e=\frac{m_p}{2}\int |c_v|^2f\,dv,\qquad
 q=\frac{m_p}{2}\int |c_v|^2c_v f\,dv .
\]
Let \(E=\rho|u|^2/2+\rho e\). Multiplication of the kinetic equation
by \(m_p,m_pv,m_p|v|^2/2\) gives, without a constitutive closure,
\begin{align*}
 \partial_t\rho+\nabla\cdot(\rho u)&=0,\\
 \partial_t(\rho u)+\nabla\cdot(\rho u\otimes u+P)
       &=\rho\mathbf F/m_p,\\
 \partial_tE+\nabla\cdot(Eu+Pu+q)
       &=\rho u\cdot\mathbf F/m_p.
\end{align*}
The signs follow by integrating the force term in velocity; symmetry
of \(P\) follows directly from its definition.
Euler closure uses \(P=pI\), \(q=0\). Compressible
Navier--Stokes--Fourier closure uses
\[
 P=pI-2\eta D^0u-\zeta(\nabla\cdot u)I,\qquad
 q=-\kappa\nabla T,\qquad
 D^0u=\tfrac12(\nabla u+\nabla u^{\mathsf T})
             -\tfrac13(\nabla\cdot u)I.
\]
With \(\eta,\zeta,\kappa\ge0\), the local constitutive entropy production
is
\[
 \frac{2\eta|D^0u|^2+\zeta(\nabla\cdot u)^2}{T}
       +\frac{\kappa|\nabla T|^2}{T^2}\ge0 .
\]
These formulas display which step is conservation and which is closure.
They do not derive water's equation of state or viscosity from dilute
gas kinetics.

\subsection{Linear response and the remaining limiting problem}

Suppose the negative linearized collision operator \(\mathcal A\) is
self-adjoint, nonnegative, and has a bounded inverse on the orthogonal
complement of its collision invariants. For projected microscopic currents
\(\chi_i\), define
\[
 \mathcal K_{ij}=\langle\chi_i,\mathcal A^{-1}\chi_j\rangle .
\]
Self-adjointness implies \(\mathcal K_{ij}=\mathcal K_{ji}\), while
\(b_i\mathcal K_{ij}b_j=
\langle\sum_i b_i\chi_i,\mathcal A^{-1}\sum_jb_j\chi_j\rangle\ge0\).
This is the reversible linear-response step. With a magnetic field or
time-reversal-odd variables, the appropriate statement is an
Onsager--Casimir relation between reversed parameters, not unrestricted
matrix symmetry.

A microscopic derivation still has to control incoming-pair correlations,
recollisions and the chosen dilute limit. A hydrodynamic derivation must
then control the Knudsen expansion, boundary layers, the inverse of
\(\mathcal A\), and a remainder in a specified norm and time interval.
A Fokker--Planck diffusion limit is a different scaling and does not
supply those conclusions automatically. The calculation above therefore
provides the explicit kinetic matching interface, not an unconditional
derivation of the Boltzmann equation from the mother generator.

\section{Physical matching of additional interactions}
\label{sec:additional-interaction-matching-20261023}

Recovering an established equation and predicting a deviation from that
equation are different mathematical tasks. A deviation requires a physical
coupling, its normalization and range, a source, and a detector response.
This section develops one such conditional response for a finite scalar
source. It also identifies assumptions that cannot be replaced by the
existence of a regulator or by positivity of entropy production.

\subsection{A finite source and a common scalar response}

Use a canonically normalized scalar perturbation \(\varphi\) with a
constant nonnegative mass \(m_\varphi\), reduced Planck mass \(M_{\rm P}\),
and source charge \(\alpha_E\). In units \(\hbar=c=1\), suppose the
weak-field, static, unscreened equations reduce to
\begin{equation}
\label{eq:finite-source-pde-20261023}
 (\nabla^2-m_\varphi^2)\varphi
       =\frac{\alpha_E}{M_{\rm P}}\rho_E,\qquad
 \varphi\longrightarrow0\quad\hbox{at spatial infinity}.
\end{equation}
The source is a ball of radius \(R\), uniform density
\(\rho_E=3M_E/(4\pi R^3)\), and negligible scalar backreaction on that
density. A sufficiently small test body has acceleration
\(-\alpha_A\nabla\varphi/M_{\rm P}\), where
\(\alpha_A=M_{\rm P}\partial_\varphi\log m_A\) is evaluated on the
background. These assumptions exclude nonlinear screening and appreciable
source redistribution.

\begin{proposition}[Finite-source transfer and two detector channels]
\label{prop:finite-source-transfer-20261023}
For \(r>R\), the unique decaying solution of
\eqref{eq:finite-source-pde-20261023}, regular at the origin, is
\begin{equation}
\label{eq:finite-source-exterior-20261023}
 \begin{aligned}
 \frac{\varphi(r)}{M_{\rm P}}
  &=-\frac{2G\alpha_E M_E}{r}\,
    F(m_\varphi R)e^{-m_\varphi r},\\
 F(z)&=\frac{3(z\cosh z-\sinh z)}{z^3},\qquad F(0)=1.
 \end{aligned}
\end{equation}
Let \(C(r)=\delta\log(\nu_a/\nu_b)=D\,\varphi(r)/M_{\rm P}\)
be a background-subtracted clock-ratio response, with constant nonzero
\(D\). Let \(\Delta a_{AB}\) be the signed difference of the scalar radial
accelerations of two test bodies. Then
\begin{equation}
\label{eq:clock-force-relation-20261023}
 D\,\Delta a_{AB}
   =(\alpha_A-\alpha_B)(m_\varphi+r^{-1})\,C(r).
\end{equation}
\end{proposition}

\begin{proof}
The Yukawa Green function gives
\[
 \varphi(\mathbf r)=-\frac{\alpha_E}{4\pi M_{\rm P}}
 \int_{|\mathbf s|\le R}
 \rho_E\frac{e^{-m_\varphi|\mathbf r-\mathbf s|}}
                 {|\mathbf r-\mathbf s|}\,d^3s .
\]
For \(r>s\), angular integration yields
\[
 \int_{S^2}\frac{e^{-m_\varphi|\mathbf r-\mathbf s|}}
 {|\mathbf r-\mathbf s|}\,d\Omega_s
 =\frac{4\pi e^{-m_\varphi r}\sinh(m_\varphi s)}
        {m_\varphi r s}.
\]
The remaining integral is
\(\int_0^R s\sinh(m_\varphi s)\,ds
 =[m_\varphi R\cosh(m_\varphi R)-\sinh(m_\varphi R)]/m_\varphi^2\).
Substitute the density and \(G=(8\pi M_{\rm P}^2)^{-1}\) to obtain
\eqref{eq:finite-source-exterior-20261023}. The zero-mass value follows by
continuity. A regular decaying homogeneous difference vanishes, either
by integration of its positive Dirichlet form for positive mass or by
the harmonic uniqueness theorem at zero mass.
Finally,
\(\partial_r\varphi=-(m_\varphi+r^{-1})\varphi\); subtract the two
accelerations and use the definition of \(C\).
\end{proof}

For SI observables write \(\mu=m_\varphi c/\hbar\), replace
\(G M_E/r\) in \eqref{eq:finite-source-exterior-20261023} by
\(G M_E/(c^2r)\), and replace the right-hand side of
\eqref{eq:clock-force-relation-20261023} by
\(c^2(\alpha_A-\alpha_B)(\mu+r^{-1})C(r)\).
The dimensions are then acceleration on both sides. A universal test-body
charge makes the differential acceleration vanish even when the common
scalar acceleration is nonzero. If \(\alpha_E=0\), there is no source
response; if \(D=0\), this clock pair does not measure the scalar.
Neither case is excluded by the variational construction alone.

The factor \(F\) is a linear finite-source correction, not a screening
factor. In particular,
\[
 F(z)=1+\frac{z^2}{10}+\frac{z^4}{280}+O(z^6).
\]
At the surface the transfer relative to the massless monopole is
\(F(z)e^{-z}\), which behaves as \(3/(2z^2)\) for large \(z\).
A numerical cutoff does not set the physical inverse range \(\mu\).
That range is fixed here by the canonically normalized field equation.

\subsection{Range identification with a held-out radius}

For the same static source and identical clock pairs at two exterior
radii, \(C(r)=K e^{-\mu r}/r\) with a common nonzero signed amplitude
\(K\). Therefore
\begin{equation}
\label{eq:range-identification-20261023}
 \mu=\frac{\log(r_1|C_1|)-\log(r_2|C_2|)}{r_2-r_1},
 \qquad
 C_3=C_1\frac{r_1}{r_3}e^{-\mu(r_3-r_1)}.
\end{equation}
The amplitude, source form factor, and common scalar charge cancel from
the first identity. A third radius tests the spatial law without changing
these quantities. This cancellation does not remove environmental clock
shifts or an incorrectly subtracted tensor gravitational redshift.

If measured values \(\widehat C_i\) obey deterministic error bounds
\(|\widehat C_i-C_i|\le d_i<|\widehat C_i|\), the signs are fixed and
the mean-value theorem for \(\log|x|\) gives
\begin{equation}
\label{eq:range-error-20261023}
 |\widehat\mu-\mu|
 \le \frac{1}{|r_2-r_1|}
       \sum_{i=1}^2\frac{d_i}{|\widehat C_i|-d_i}.
\end{equation}
Here the radii are exact inputs; uncertain radii require their own
propagation terms. The bound becomes uninformative near a null signal,
as it should. If \(|\widehat\mu-\mu|\le d_\mu\), the third-radius
prediction, with \(L=|r_3-r_1|\), satisfies
\[
 |\widehat C_3-C_3|
 \le \frac{r_1}{r_3}e^{-\widehat\mu(r_3-r_1)}
 \left[d_1+(|\widehat C_1|+d_1)(e^{d_\mu L}-1)\right].
\]
This follows by adding and subtracting
\(C_1(r_1/r_3)e^{-\widehat\mu(r_3-r_1)}\).
It is a conditional prediction interval from bounded errors, not a
confidence statement or a detection claim.

A synthetic unit-radius calculation compares the analytic exterior field
with direct three-dimensional source integration reduced only by azimuthal
symmetry. The inverse ranges are \(0,0.1,1,3,10\) and the observation
radius is \(1.4\). The largest absolute difference between the two
calculations is \(1.45\times10^{-15}\); this is numerical agreement,
not an interval enclosure. Figure~\ref{fig:finite-source-20261023} also shows a
specified response with \(\mu R=0.8\), amplitude \(-0.03\), calibration
radii \(1.4R,2R\), and prediction radius \(2.7R\). These dimensionless
inputs are synthetic. No measured laboratory sensitivity or physical
selection of the amplitude is inferred from them.

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{scalar_source_matching_20261023.pdf}
\caption{Linear scalar response of a finite spherical source (left) and
synthetic range identification with a third-radius prediction (right).
The source correction is distinguished from nonlinear screening.}
\label{fig:finite-source-20261023}
\end{figure}

\subsection{Entropy production does not supply an interaction law}

There is a direct counterexample to deriving an additional mechanical
force merely from positive path entropy production. Let \(z\in\mathbb R^2\)
solve
\[
 dz=(-aI+\Omega J)z\,dt+\sqrt{2a}\,dW_t,\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad a>0.
\]
Its stationary covariance is \(I\). With both components even under the
declared time reversal, the stationary current is
\(j(z)=\Omega Jz\,p(z)\), where \(p\) is the standard Gaussian density.
The current formula gives the dimensionless entropy-production rate
\[
 \sigma=\int\frac{|j|^2}{a p}\,dz=\frac{2\Omega^2}{a}>0
 \quad(\Omega\ne0).
\]
Couple this process to a mechanical Hamiltonian system by a direct product:
the Hamilton equations have no \(z\)-dependence. Their force is exactly
unchanged for every \(\Omega\), despite the positive entropy production.
An additional force therefore requires a nonzero, specified cross-coupling.
The time-reversal convention in this example is not spatial parity.

Likewise, at fixed temperature an equilibrium generalized force is
\(-\partial_q\mathcal F=-\partial_q U+T\partial_q S\), where
\(\mathcal F=U-TS\). This does not give a force
\(-T\nabla S_{\rm path}\) from a path-relative-entropy rate. A
dimensionless entropy requires \(k_{\rm B}\); a rate requires an additional
time scale even before a force dimension is obtained.

Let \(P\) be a forward path measure and \(Q\) its specified reversed
comparison measure. If they are mutually absolutely continuous and
\(\Sigma=\log(dP/dQ)\), then
\(\mathbb E_P e^{-\Sigma}=\int dQ=1\).
Projection to observed paths obeys the same identity for the projected
Radon--Nikodym ratio, whenever the projected measures are equivalent.
Discarding hidden heat or replacing a memory process by a Markov
approximation can misidentify that ratio; it does not by itself modify
the identity. Interpreting \(\Sigma\) as work minus free energy requires
the additional bath, preparation and protocol assumptions of the work
relations.

\subsection{Regulators, boundaries and distinguishable signals}

For a central spatial difference with mesh \(h\), the wave-number symbol
is \(4h^{-2}\sin^2(kh/2)=k^2-h^2k^4/12+O(h^4k^6)\).
The correction vanishes at fixed \(k\) as the computational mesh is refined.
Interpreting it as a physical dispersion correction requires a physical
cutoff, symmetry analysis, a matched operator coefficient, and a
regulator-independent observable. Finite-mode turbulence errors have the
same logical distinction from measured intermittency.

A static Schur complement describes a static response. A ringdown
frequency instead depends on the dynamical perturbation operator, its
physical boundary conditions, and left and right resonant modes.
Positive path entropy does not determine a frequency shift or its sign.
Similarly, a boundary-dependent inertial response is an additional
physical effect only after subtracting the response already present in
general relativity for the same matter and boundary data.
The conditional scalar relation
\eqref{eq:clock-force-relation-20261023} supplies an explicit way to
compare two channels. It does not establish that nature has a nonzero
scalar charge, or uniquely select that charge from the mother family.

\section{Binary-pulsar constraints on a conditional scalar interaction}
\label{sec:pulsar-scalar-20261024}

An additional interaction becomes testable when its source charges and
propagation law determine an observable that was not used to choose those
charges. A static force and radiative energy loss provide different such
observables. We now apply the scalar normalization of
Section~\ref{sec:additional-interaction-matching-20261023} to published
orbital-decay measurements of two pulsar--white-dwarf binaries. The data
are observational summaries from Freire et al.~\cite{Freire2012Pulsar}
and Antoniadis et al.~\cite{Antoniadis2013Pulsar}; the analysis below is
a reanalysis of those historical summaries, with an explicitly specified
Gaussian approximation. It is neither a new fit to pulse arrival times
nor a determination of the present strongest observational bound.

\subsection{Physical charges and the distinction between force and radiation}

In this subsection use \(\hbar=c=1\). Suppose that the effective branch,
about a stable background \(\varphi=0\), contains
\begin{equation}
\label{eq:pulsar-action-20261024}
 S_{\rm eff}=\int\sqrt{-g}\left[
 \frac{M_{\rm P}^2}{2}R-\frac12(\nabla\varphi)^2
 -\frac12m_\varphi^2\varphi^2\right]d^4x
 -\sum_A\int m_A(\varphi)\,ds_A .
\end{equation}
Here \(G_*=(8\pi M_{\rm P}^2)^{-1}\), and
\begin{equation}
 \alpha_A=M_{\rm P}
 \left.\frac{\partial\log m_A}{\partial\varphi_\infty}
 \right|_{N_A,\,\mathcal{E}_A},\qquad
 \Delta\alpha_b=\alpha_A-\alpha_B .
 \label{eq:pulsar-charge-20261024}
\end{equation}
For a compact star the derivative holds its baryon number \(N_A\)
and matter equation of state \(\mathcal{E}_A\) fixed and refers to a family
of stellar solutions with asymptotic field \(\varphi_\infty\).
Its mass includes binding energy. Thus a neutron-star charge is not
generally the charge of one constituent particle, and different
neutron-star masses need not have the same charge.

For weak, unscreened sources with constant charges, the point-source
potential is, to the retained order,
\begin{equation}
 V_{AB}(r)=-\frac{G_*m_Am_B}{r}
       \left[1+2\alpha_A\alpha_Be^{-m_\varphi r}\right].
 \label{eq:pulsar-static-potential-20261024}
\end{equation}
A finite extended source instead requires its source integral, as in
Proposition~\ref{prop:finite-source-transfer-20261023}.
The scalar part of the static potential depends on
\(\alpha_A\alpha_B\). The leading circular dipole luminosity depends on
\((\Delta\alpha_b)^2\). Equal nonzero charges therefore remove this
dipole while retaining a static scalar interaction. Conversely, a bound
on the charge difference alone does not bound the charge product.

The convention in the binary literature can be obtained by writing
\(\varphi=\sqrt{2}M_{\rm P}\varphi_{\rm DEF}\). Its scalar kinetic term
is then \(-2(\nabla\varphi_{\rm DEF})^2/(16\pi G_*)\), and
\begin{equation}
 \alpha_A^{\rm DEF}=\sqrt{2}\alpha_A.
 \label{eq:pulsar-normalization-20261024}
\end{equation}
This conversion is necessary when comparing numerical charge limits;
omitting it changes a squared-charge coefficient by a factor of two.

\subsection{Radiative transfer and its mass threshold}

Assume slowly moving, nearly circular bodies, constant effective charges
over an orbit, a linear unscreened exterior scalar equation, outgoing
boundary conditions, and perturbatively small conservative corrections.
Let \(M_b=m_A+m_B\), \(\mu_b=m_Am_B/M_b\), \(a_b\) be the separation,
\(\Omega_b=2\pi/P_b\), and \(P_b\) the orbital period.

For the massless scalar, its charge dipole in the center-of-mass frame is
\[
 {\bf D}(t)=\sum_A\frac{\alpha_Am_A}{M_{\rm P}}{\bf x}_A(t)
       =\frac{\mu_b\Delta\alpha_b}{M_{\rm P}}{\bf r}(t).
\]
The radiative far field is
\(\varphi_{\rm rad}=-{\bf n}\cdot\dot{\bf D}(t-r)/(4\pi r)\).
The monopole is constant under the assumptions above. Its flux gives
\[
 \mathcal{P}_\varphi
 =\frac{1}{16\pi^2}\int_{S^2}
       ({\bf n}\cdot\ddot{\bf D})^2\,d\Omega
 =\frac{|\ddot{\bf D}|^2}{12\pi}
 =\frac{2G_*}{3}\mu_b^2(\Delta\alpha_b)^2a_b^2\Omega_b^4.
\]
The angular identity used here is
\(\int n_i n_j\,d\Omega=(4\pi/3)\delta_{ij}\).

Restoring SI units, and retaining the Newtonian orbit at the same order,
\begin{equation}
 \mathcal{P}_\varphi=\frac{2G_*}{3c^3}
       \mu_b^2(\Delta\alpha_b)^2a_b^2\Omega_b^4, \qquad E_b=-\frac{G_{AB}\mu_bM_b}{2a_b},\qquad
 a_b^3\Omega_b^2=G_{AB}M_b .
 \label{eq:pulsar-luminosity-20261024}
\end{equation}
Here \(G_{AB}\) is the constant leading orbital coupling in the
long-range limit. The approximation requires corrections to the
conservative orbit and to the tensor luminosity to be negligible at
the required accuracy; it does not cover arbitrary large scalar charges.
Since \(\dot E_b=-\mathcal{P}_\varphi\),
\(\dot a_b/a_b=\mathcal{P}_\varphi/E_b\), and
\(\dot P_b/P_b=3\dot a_b/(2a_b)\). Substitution yields
\begin{equation}
 \dot P_b^{\rm dip}=-C_b(\Delta\alpha_b)^2,\qquad
 C_b=\frac{8\pi^2G_*\mu_b}{c^3P_b}.
 \label{eq:pulsar-dipole-20261024}
\end{equation}
Both \(\dot P_b\) and \(C_b\) are dimensionless: \(G_*\mu_b/c^3\)
has units of time. Equation~\eqref{eq:pulsar-normalization-20261024}
converts the coefficient \(8\pi^2\) to the \(4\pi^2\) coefficient
multiplying \((\Delta\alpha_b^{\rm DEF})^2\) in
Antoniadis et al.~\cite{Antoniadis2013Pulsar}.

For a massive scalar, a harmonic of angular frequency \(\omega\)
has outgoing wave number
\[
 k_\varphi^2=\frac{\omega^2}{c^2}
       -\frac{m_\varphi^2c^2}{\hbar^2}.
\]
In the long-wavelength dipole expansion, the source amplitude is
proportional to \(k_\varphi{\bf n}\cdot{\bf D}\), and the outgoing
flux is proportional to \(\omega k_\varphi\) times its squared
amplitude. Relative to the massless value, the factor is therefore
\((ck_\varphi/\omega)^3\). For the circular dipole \(\omega=\Omega_b\),
\begin{equation}
 \begin{aligned}
 f_b(m_\varphi)&=
 \left[1-\left(\frac{m_\varphi c^2}{\hbar\Omega_b}\right)^2
       \right]_+^{3/2},\qquad [x]_+=\max(x,0),\\
 \dot P_b^{\rm dip}&=-C_b(\Delta\alpha_b)^2 f_b(m_\varphi).
 \end{aligned}
 \label{eq:pulsar-mass-threshold-20261024}
\end{equation}
This factor applies to the linear leading circular dipole. Above its
threshold there can still be a static force, higher multipoles, or
higher harmonics in an eccentric orbit. Variable charges, strong
scalarization, screening, and changes of the binary background require
a different coupled calculation.

\subsection{Published observations and the general-relativistic baseline}

An observed period derivative contains line-of-sight acceleration
effects in addition to intrinsic orbital evolution. For the usual
timing conventions,
\begin{equation}
 \dot P_b^{\rm int}
 =\dot P_b^{\rm obs}
  -\frac{P_b\mu_{\rm sky}^2d}{c}
  -\frac{P_ba_{\rm los}}{c}
  -\dot P_b^{\rm other}.
 \label{eq:pulsar-kinematics-20261024}
\end{equation}
The second term is the Shklovskii correction, with angular proper motion
\(\mu_{\rm sky}\) and distance \(d\); \(a_{\rm los}\) is the relative
line-of-sight acceleration of the system and the Solar System.
Mass loss, tides, or variation of gravitational couplings must be
included or independently bounded when relevant. In particular,
\(\dot P_b^{\rm obs}-\dot P_b^{\rm GR}\) is not automatically a
scalar-radiation measurement.

For a circular GR orbit, with masses \(\bar m_A,\bar m_B\) in solar
units and \(T_\odot=GM_\odot/c^3=4.925490947\,\mu{\rm s}\),
\begin{equation}
 \dot P_b^{\rm GR}
 =-\frac{192\pi}{5}
 \left(\frac{2\pi T_\odot}{P_b}\right)^{5/3}
 \frac{\bar m_A\bar m_B}{(\bar m_A+\bar m_B)^{1/3}}.
 \label{eq:pulsar-gr-20261024}
\end{equation}
The binaries used here have negligible eccentricity at the precision
of this summary calculation. The optical companion masses and measured
mass ratios provide the input masses; masses inferred by imposing the
same GR period-decay relation are not substituted as independent data.
Weak-field stellar modeling and spectroscopy remain part of the input
assumptions.

For PSR J1738+0333, Freire et al.~\cite{Freire2012Pulsar} report
\[
 \begin{gathered}
 \dot P_b^{\rm int}=(-25.9\pm3.2)\times10^{-15}, \quad \dot P_b^{\rm GR}=(-27.7^{+1.5}_{-1.9})\times10^{-15}, \\
 y_b:=\dot P_b^{\rm int}-\dot P_b^{\rm GR}
    =(2.0^{+3.7}_{-3.6})\times10^{-15}.
\end{gathered}
\]
We use their published excess, which incorporates their Monte Carlo
propagation, and take \(3.7\times10^{-15}\) as the standard deviation
of the declared symmetric approximation. Subtracting the rounded
medians in the first two lines would instead give \(1.8\times10^{-15}\);
that arithmetic difference does not replace the published residual
distribution.

For PSR J0348+0432, Antoniadis et al.~\cite{Antoniadis2013Pulsar}
report \(\dot P_b^{\rm obs}=(-2.73\pm0.45)\times10^{-13}\),
a small combined external correction
\((0.016\pm0.003)\times10^{-13}\), and
\(\dot P_b^{\rm GR}=(-2.58^{+0.07}_{-0.11})\times10^{-13}\).
Their correction includes the allowed contribution of a varying \(G\);
it is a nuisance estimate, not evidence that \(G\) varies. Using these
summaries gives
\begin{equation}
 \begin{aligned}
 y_b&=(-2.73-0.016+2.58)\times10^{-13}
          =-1.66\times10^{-14},\\
 \sigma_b&=\sqrt{0.45^2+0.003^2+0.11^2}\times10^{-13}\\
          &=4.6325911\times10^{-14}.
 \end{aligned}
 \label{eq:pulsar-residual0348-20261024}
\end{equation}
The quadrature combination is an independent-Gaussian summary model,
using the larger quoted GR error. It is not the authors' joint
timing likelihood. If the proposed scalar also changes the allowed
\(\dot G\), Galactic acceleration, or mass inference appreciably,
those terms must be fitted consistently instead.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{lrr}
\hline
Quantity & J1738+0333 & J0348+0432\\
\hline
\(P_b\) (days) & \(0.3547907398724\) & \(0.102424062722\)\\
\(\bar m_B\) (white dwarf) & \(0.181\) & \(0.172\)\\
\(q=m_A/m_B\) & \(8.1\) & \(11.70\)\\
\(\bar m_A=q\bar m_B\) & \(1.4661\) & \(2.0124\)\\
\(y_b/(10^{-15})\) & \(2.0\) & \(-16.6\)\\
\(\sigma_b/(10^{-15})\) & \(3.7\) & \(46.325911\)\\
\(C_b\) & \(2.0439743\times10^{-9}\) & \(6.9636046\times10^{-9}\)\\
\hline
\end{tabular}
\caption{Published historical inputs and the resulting leading scalar
coefficient. The first residual is the published distribution summary;
the second uses \eqref{eq:pulsar-residual0348-20261024}. Charges use
\eqref{eq:pulsar-charge-20261024}. For the numerical coefficient we
identify \(G_*\) with the measured \(G\) at the retained weak-coupling
order. The table is not a raw arrival-time fit.}
\label{tab:pulsar-inputs-20261024}
\end{table}

As an arithmetic consistency check, inserting the rounded central
masses into \eqref{eq:pulsar-gr-20261024} gives
\(-2.7541583\times10^{-14}\) and \(-2.5930002\times10^{-13}\).
These differ slightly from the published nonlinear distribution
summaries. The published GR values remain the baselines for the
residual analysis.

\subsection{A one-sided constraint and its statistical scope}

Let \(B_b=C_b(\Delta\alpha_b)^2f_b\ge0\) denote the magnitude of
additional dipole decay. For each binary separately, use
\begin{equation}
 Y_b=-B_b+\epsilon_b,\qquad
 \epsilon_b\sim\mathcal{N}(0,\sigma_b^2).
 \label{eq:pulsar-statistical-model-20261024}
\end{equation}
The variance and \(C_b\) are fixed inputs of this approximate model.
Write \(\Phi_{\rm N}\) for the standard normal distribution function,
and \(z_{0.95}=\Phi_{\rm N}^{-1}(0.95)=1.64485362695\).

\begin{proposition}[One-sided bound in the Gaussian residual model]
\label{prop:pulsar-upper-20261024}
For \eqref{eq:pulsar-statistical-model-20261024}, the interval
\[
 0\le B_b\le U_b(Y_b),\qquad
 U_b(y)=\max\{0,z_{0.95}\sigma_b-y\}
\]
has coverage \(0.95\) for every \(B_b>0\), and coverage one at
\(B_b=0\). If \(f_b>0\), it gives
\begin{equation}
 |\Delta\alpha_b|
 \le\left(\frac{U_b(y_b)}{C_bf_b}\right)^{1/2}.
 \label{eq:pulsar-charge-bound-20261024}
\end{equation}
\end{proposition}

\begin{proof}
For \(B_b>0\), the event \(B_b\le U_b(Y_b)\) is equivalent to
\(Y_b+B_b\le z_{0.95}\sigma_b\). Its probability is
\(\Phi_{\rm N}(z_{0.95})=0.95\). At \(B_b=0\) the interval contains
the parameter for every observation. Monotonicity of
\(B_b=C_bf_b|\Delta\alpha_b|^2\) proves the final assertion.
\end{proof}

This proposition establishes coverage in the stated Gaussian model.
It does not establish Gaussianity of the full observational likelihood
or bound unmodeled astrophysical and theoretical effects. If an
additional deterministic residual \(b_b\) is known to satisfy
\(|b_b|\le d_b\), so that \(Y_b=-B_b+b_b+\epsilon_b\), the replacement
\[
 U_b(y)=\max\{0,z_{0.95}\sigma_b+d_b-y\}
\]
has at least \(95\%\) coverage in the same noise model. No numerical
bound \(d_b\) for all omitted scalar effects is assumed here.

In the massless limit the calculated endpoints are
\begin{equation}
 \begin{array}{c|cc}
 &\text{J1738+0333}&\text{J0348+0432}\\ \hline
 U_b(y_b)&4.0859584\times10^{-15}&9.2799342\times10^{-14}\\
 |\Delta\alpha_b|_{95}&1.4138693\times10^{-3}&3.6505256\times10^{-3}\\
 |\Delta\alpha_b^{\rm DEF}|_{95}&1.9995131\times10^{-3}&5.1626228\times10^{-3}
 \end{array}
 \label{eq:pulsar-numerical-bounds-20261024}
\end{equation}
These are separate one-sided conditional bounds, not a joint \(95\%\)
statement for both stars. Their different neutron-star masses preclude
identifying their charge differences without a specified stellar-response
model.

For J0348+0432, arbitrary correlations between the three quoted
Gaussian error contributions give
\(\sigma_b\le(0.45+0.003+0.11)\times10^{-13}
=5.63\times10^{-14}\).
Using this upper standard deviation instead yields
\(|\Delta\alpha_b|_{95}\le3.9600870\times10^{-3}\), with at least
nominal coverage if the joint Gaussian and marginal-error assumptions
hold. This sensitivity calculation does not establish those assumptions.

A separate deterministic mass sensitivity calculation uses the rectangles
\[
 \mathcal{R}_{1738}=[0.160,0.205]\times[7.5,8.7], \qquad \mathcal{R}_{0348}=[0.163,0.181]\times[11.31,12.09]
\]
for \((\bar m_B,q)\). They are chosen from three times the quoted
one-standard-deviation sides and are not joint confidence regions.
Since
\[
 C_b=\frac{8\pi^2T_\odot}{P_b}\frac{\bar m_Bq}{1+q}
\]
increases with both arguments, its smallest value is at the lower
corner. Holding the residual model fixed, the resulting largest
massless charge endpoints are \(1.5103903\times10^{-3}\) and
\(3.7550404\times10^{-3}\). This isolates coefficient sensitivity;
it does not rerun the correlated mass--GR-baseline inference.

\subsection{Interpretation and complementary observations}

The leading dipole thresholds are
\[
 \begin{array}{c|cc}
 &\text{J1738+0333}&\text{J0348+0432}\\ \hline
 \hbar\Omega_b\;({\rm eV})
 &1.3491481\times10^{-19}&4.6733671\times10^{-19}\\
 c/\Omega_b\;({\rm AU})
 &9.7769060&2.8224819
 \end{array}
\]
where the second line is the reduced Compton wavelength at threshold.
For \(m_\varphi c^2<\hbar\Omega_b\), the massless charge bound is
multiplied by
\([1-(m_\varphi c^2/\hbar\Omega_b)^2]^{-3/4}\).
Its divergence toward threshold expresses loss of sensitivity, not
permission to use the weak-coupling approximation at arbitrarily
large charge.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{pulsar_scalar_constraints_20261024.pdf}
\caption{Conditional scalar-dipole constraints calculated from two
published observational summaries. Left: the leading circular-dipole
upper endpoints as a function of scalar rest energy, with dotted
thresholds. Above each threshold this channel gives no bound.
Right: residuals about the published GR baselines; bars extend
\(1.645\) Gaussian standard deviations on each side and are not
two-sided \(95\%\) intervals. The two effective charge differences
are treated separately.}
\label{fig:pulsar-constraints-20261024}
\end{figure}

The residuals are \(0.541\) and \(-0.358\) standard deviations from
zero. The constrained best-fit decay amplitudes are
\(\widehat B_b=\max(0,-y_b)\). Relative to \(B_b=0\), their reductions
of the Gaussian squared residual are \(0\) and \(0.1284\), respectively.
Neither summary provides significant evidence of additional radiation.
The calculation restricts a declared effective scalar branch; it
does not confirm the scalar's existence or identify the mother
construction.

Three further steps would convert this conditional constraint into a
test of common fundamental coefficients. Section~\ref{sec:stellar-common-20261024}
now implements the first for a specified conditional coupling and explains
why its identification with the original mother branch remains restricted.
In general, first solve the stellar
interior and matching equations for the same matter couplings and
equation-of-state family, obtaining
\(\alpha_A(\theta,N_A,\mathcal{E}_A,\varphi_\infty)\), the scalar mass,
and their uncertainties. Second, propagate the same coefficients into
the timing model, conservative orbit, radiation, kinematic corrections,
and any variation of \(G\). Third, combine distinct binary systems and
static-force or clock observations using a shared parameter likelihood
with independent nuisance parameters. Choosing each charge to fit its
own residual would not complete these steps.

A gravitational-wave polarization test requires an additional response
calculation. For detector \(I\), a possible scalar breathing component
enters as
\[
 h_I=F_I^+h_++F_I^\times h_\times+F_I^{\rm b}h_{\rm b}+n_I .
\]
The source dynamics must predict \(h_{\rm b}\), its propagation, and
its coupling to the detector. Detector geometry, sky position,
calibration, and noise determine whether this component can be
separated from tensor signals. Nearly aligned detectors cannot
generally identify three independent polarization amplitudes without
further assumptions. Massive scalars may also have a longitudinal
response. In many scalar models an isolated stationary black hole has
zero scalar charge, so a binary-black-hole signal is not automatically
the most sensitive dipole source. A tensor-only ringdown comparison
therefore does not constitute a breathing-mode measurement. The
published binary constraints above are the observational result
established here; a scalar waveform analysis requires these further
physical inputs.

The historical J0348 input above is not the latest timing determination.
Section~\ref{sec:stellar-common-20261024} treats the newer result and the
dependence of its revised masses on the GR decay assumption.

\section{Stellar charges from common couplings and their observational transfer}
\label{sec:stellar-common-20261024}

A scalar charge measures how the total mass of a body responds to its
ambient scalar field. For a star, the total mass contains gravitational
binding energy as well as the rest energy of its constituents. Its charge
must therefore be obtained from a stellar boundary-value problem before it
is used in a radiation calculation. We carry out this step for an explicit
conditional matter coupling, compare two prescribed equations of state,
and transfer the resulting charges to three published binary summaries.
We then examine whether that conditional model is a realization of the
original common-weight scalar branch. The last question is essential:
solving the stellar equations does not select their fundamental couplings.

The stellar equations and the fixed-baryon definition of charge belong to
established scalar--tensor theory~\cite{DamourEspositoFarese1996}.
Batrakov et al.~\cite{Batrakov2024DDSTG} already combine stellar response
grids with a common-parameter pulsar timing model. The calculation here
implements that physical interface within the present normalization; it
does not introduce a new theory of stellar scalarization.

\subsection{A declared matter branch and its units}

Write \(\varphi=\sqrt{2}M_{\rm P}x\), so that \(x\) is dimensionless.
In geometrized units \(G_*=c=1\), consider
\begin{equation}
 S=\frac{1}{16\pi}\int\sqrt{-g}\,[R-2(\nabla x)^2]d^4x
       +S_m[A(x)^2g,\Psi],\qquad A(x)=e^{a_0x}.
 \label{eq:stellar-action-20261024}
\end{equation}
The numerical example fixes
\[
 a_0=10^{-3},\qquad \frac{d^2\log A}{dx^2}=0,
 \qquad x_\infty=0,
\]
and a zero scalar potential. These values define a massless,
constant-coupling benchmark. They were not obtained by fitting any of the
orbital-decay residuals below. The assumed Jordan-frame equation of state
has no additional explicit dependence on \(x\). This last assumption
excludes, for example, a scalar-dependent nuclear scale unless its effect
has already been incorporated consistently into the matter action.

In physical units, weakly bound bodies measure
\(G_N=G_*A(x_\infty)^2(1+a_0^2)\). Thus the calculation uses
\(G_*=G_N/(1+a_0^2)\), rather than silently identifying both constants.
A cgs rest-mass density or energy density divided by \(c^2\) is converted
to geometrized inverse-square kilometres by multiplication by
\(10^{10}G_*/c^2\). A solar mass corresponds to
\(G_*M_\odot/(10^5c^2)\) kilometres. These conversions distinguish the
stellar units from the observed period \(P_b\) in seconds.

\subsection{Interior equations and the regular centre}

Let
\[
 \begin{aligned}
 ds^2&=-e^{\nu(r)}dt^2+(1-2m(r)/r)^{-1}dr^2+r^2d\Omega^2,\\
 \psi&=x',\qquad
 h(p)=\int_0^p\frac{d\widetilde p}
                              {\varepsilon(\widetilde p)+\widetilde p}.
 \end{aligned}
\]
Here \(r\) is the Einstein-frame areal radius, \(\rho\) is the
Jordan-frame rest-mass density, and \(\varepsilon\) and \(p\) are its
total energy density and pressure in geometrized units. The scalar stress
contributes to the gravitational mass. The field equations give
\begin{align}
 m'&=4\pi r^2 A^4\varepsilon
             +\tfrac12r(r-2m)\psi^2,\label{eq:stellar-m-20261024}\\
 \nu'&=\frac{2(m+4\pi r^3A^4p)}{r(r-2m)}+r\psi^2,
       &x'&=\psi,\label{eq:stellar-nu-20261024}\\
 \psi'&=\frac{4\pi r A^4}{r-2m}
       [a_0(\varepsilon-3p)+r\psi(\varepsilon-p)]
       -\frac{2(r-m)}{r(r-2m)}\psi,\label{eq:stellar-psi-20261024}\\
 h'&=-\tfrac12\nu'-a_0\psi,
       &M_b'&=\frac{4\pi r^2 A^3\rho}{\sqrt{1-2m/r}}.
       \label{eq:stellar-h-20261024}
\end{align}
The factor \(A^3\) in the conserved baryon mass \(M_b\) is the spatial
volume conversion. Replacing it by \(A^4\), or holding the gravitational
mass fixed when differentiating the charge, changes the physical problem.
The enthalpy equation follows from
\(p'=-(\varepsilon+p)(\nu'/2+a_0\psi)\).

At a regular centre, prescribe \(h_c>0\) and \(x_c\), with
\(m(0)=M_b(0)=\psi(0)=0\). Put
\[
 s_c=\frac{4\pi}{3}A_c^4a_0(\varepsilon_c-3p_c),
 \qquad g_c=4\pi A_c^4(\varepsilon_c/3+p_c).
\]
The starting expansions are
\begin{align*}
 m(r)&=\tfrac{4\pi}{3}A_c^4\varepsilon_c r^3+O(r^5),&
 M_b(r)&=\tfrac{4\pi}{3}A_c^3\rho_c r^3+O(r^5),\\
 x(r)&=x_c+\tfrac12s_cr^2+O(r^4),&
 \psi(r)&=s_cr+O(r^3),\\
 h(r)&=h_c-\tfrac12(g_c+a_0s_c)r^2+O(r^4),&
 \nu(r)&=\nu_c+g_cr^2+O(r^4).
\end{align*}
Integration stops at the first surface \(h(R)=0\). A central scalar
shooting condition enforces \(x_\infty=0\); the additive constant in
\(\nu\) is fixed by \(\nu(\infty)=0\). The physical surface radius is
\(R_J=A(x_s)R\). For a specified mass, the central enthalpy selects the
stellar configuration. It is not selected from a radiation residual.

\subsection{Thermodynamically consistent matter models}

For neutron stars we use the SLy and AP4 piecewise-polytropic fits of
Read et al.~\cite{Read2009EOS}. In cgs notation set
\(\bar p=p/c^2=K_i\rho^{\Gamma_i}\). The cold first law requires
\begin{equation}
 \frac{\varepsilon}{c^2}=(1+b_i)\rho+
                \frac{K_i\rho^{\Gamma_i}}{\Gamma_i-1},\qquad
 h=\log\left[1+b_i+
       \frac{\Gamma_iK_i\rho^{\Gamma_i-1}}{\Gamma_i-1}\right].
 \label{eq:stellar-polytrope-20261024}
\end{equation}
At a joining density \(\rho_i\), pressure continuity determines the
neighbouring \(K_i\), and energy continuity gives
\[
 b_{i+1}=b_i+
 \frac{K_i\rho_i^{\Gamma_i-1}}{\Gamma_i-1}
 -\frac{K_{i+1}\rho_i^{\Gamma_{i+1}-1}}{\Gamma_{i+1}-1}.
\]
Consequently \(d\varepsilon/d\rho=(\varepsilon+p)/\rho\) and
\(dp/d\varepsilon=\Gamma_i p/(\varepsilon+p)\) on each piece.
Continuity is imposed using the exact intersections of the printed
polytropes; the rounded joining densities are not independently imposed.

The four crust pairs \((K_i,\Gamma_i)\), with \(K_i\) in the units
of \(p/c^2\), are
\[
 \begin{gathered}
 (6.80110\times10^{-9},1.58425),\quad(1.06186\times10^{-6},1.28733),\\
 (53.2697,0.62223),\quad(3.99874\times10^{-8},1.35692).
 \end{gathered}
\]
For the three core pieces, at joining densities
\(\rho_1=10^{14.7}\) and \(\rho_2=10^{15}\ {\rm g\,cm^{-3}}\),
the parameters are
\[
\begin{array}{c|rrrr}
 &\log_{10}[p(\rho_1)/({\rm dyn\,cm^{-2}})]&\Gamma_1&\Gamma_2&\Gamma_3\\\hline
 \mathrm{SLy}&34.384&3.005&2.988&2.851\\
 \mathrm{AP4}&34.269&2.830&3.445&3.348
\end{array}
\]
These are two prescribed approximations to possible matter equations of
state, not a statistical determination of the actual neutron-star equation
of state. In particular, the fits must not be extrapolated beyond their
causal range without examination.

For white dwarfs we use a separate, explicit cold electron model with
mean mass per electron \(2m_u\). Let \(y=p_F/(m_ec)\),
\(K_e=(m_ec/\hbar)^3/(3\pi^2)\), and \(\eta=m_e/(2m_u)\). Then
\begin{align}
 \rho&=2m_uK_ey^3, &h&=\log[1+\eta(\sqrt{1+y^2}-1)],\\
 \frac{p}{c^2}&=K_em_e I(y),&
 I(y)&=\int_0^y\frac{z^4\,dz}{\sqrt{1+z^2}}
 =\frac{y(2y^2-3)\sqrt{1+y^2}+3\operatorname{arsinh}y}{8},\\
 \frac{\varepsilon}{c^2}&=\rho e^h-\frac{p}{c^2}.&&
 \label{eq:stellar-wd-20261024}
\end{align}
The small-\(y\) expansion
\(I(y)=y^5/5-y^7/14+y^9/24-5y^{11}/176+35y^{13}/1664+O(y^{15})\)
avoids subtraction of nearly equal terms. This model includes the electron
kinetic energy but omits temperature, envelopes, Coulomb corrections and
nuclear composition effects beyond the specified mass per electron. Its
radius is therefore not an independent fit to the observed white dwarf.

\subsection{Exterior matching and two definitions of charge}

In the massless exterior,
\[
 x(r)=x_\infty-\frac{a_A M}{r}+O(r^{-2}),\qquad
 a_A=\left.\frac{\partial\log M}{\partial x_\infty}\right|_{M_b},
 \qquad \alpha_A=\frac{a_A}{\sqrt{2}}.
\]
The last equality returns to the canonical charge in
\eqref{eq:pulsar-charge-20261024}. The mass derivative uses the same matter
equation of state and baryon mass along a neighbouring family of solutions.
It assumes that this family exists and is differentiable.

At the surface define
\[
 v_s=R\psi_s^2+\frac{2m_s}{R(R-2m_s)},\qquad
 a_A=\frac{2\psi_s}{v_s},\qquad q_s=\sqrt{1+a_A^2}.
\]
Exact vacuum matching~\cite{DamourEspositoFarese1996} gives
\begin{align}
 \widehat\nu_s&=-\frac{2}{q_s}
        \operatorname{artanh}\frac{q_s}{1+2/(Rv_s)},\\
 x_\infty&=x_s-\tfrac12a_A\widehat\nu_s,\qquad
 M=\tfrac12v_sR^2\sqrt{1-2m_s/R}\,e^{\widehat\nu_s/2}.
 \label{eq:stellar-exterior-20261024}
\end{align}
An independent exterior integration uses \(z=1/r\) and \(Q=r^2\psi\):
\begin{equation}
 \begin{aligned}
 \frac{dm}{dz}&=-\tfrac12Q^2(1-2mz),&
 \frac{dx}{dz}&=-Q,\\
 \frac{dQ}{dz}&=\frac{2mQ}{1-2mz},&
 \frac{d\nu}{dz}&=-\frac{2m}{1-2mz}-Q^2z.
 \end{aligned}
 \label{eq:stellar-compact-exterior-20261024}
\end{equation}
At \(z=0\), it returns \(M=m(0)\), \(x_\infty=x(0)\), and
\(a_A=Q(0)/M\). No finite outer-radius replacement for infinity is needed.

The scalar equation also displays the physical source of charge:
\begin{equation}
 a_AM=4\pi a_0\int_0^R
 \frac{r^2e^{\nu/2}A^4(\varepsilon-3p)}{\sqrt{1-2m/r}}\,dr.
 \label{eq:stellar-trace-source-20261024}
\end{equation}
Indeed, the derivative of
\(r^2e^{\nu/2}\sqrt{1-2m/r}\,\psi\) is the integrand on the right,
and its value at infinity is \(a_AM\). The pressure contribution, the
redshift and the binding energy explain why a compact star does not have
the weak-binding charge \(a_0\). Equation~\eqref{eq:stellar-trace-source-20261024}
does not assert that charge decreases monotonically for every possible
equation of state or scalar coupling.

\subsection{Computed charges and numerical comparisons}

Table~\ref{tab:stellar-charges-20261024} gives the computed response at the
input masses. The coupling is identical in every row; each neutron-star
equation of state is also used unchanged across all three systems.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrrr}
\hline
System & \(M_{\rm NS}/M_\odot\)&\(M_{\rm WD}/M_\odot\)
 &\(10^3a_{\rm NS}^{\rm SLy}\)&\(10^3a_{\rm NS}^{\rm AP4}\)&\(10^3a_{\rm WD}\)\\\hline
J1738 &1.4661&0.1810&0.643077&0.632443&0.999970\\
J0348 (2013)&2.0124&0.1720&0.336333&0.389325&0.999972\\
J2222 &1.8200&1.3153&0.493726&0.496618&0.998566\\\hline
\end{tabular}
\caption{Synthetic stellar predictions at specified observational input
masses, for \(a_0=10^{-3}\). Charges use the dimensionless DEF convention
\(a_A=\sqrt{2}\alpha_A\). The J0348 mass is the historical optical input;
the newer mass inference is treated separately below.}
\label{tab:stellar-charges-20261024}
\end{table}

The neutron-star radii span approximately \(10.54\)--\(11.66\) km.
All nine retained stellar configurations have a positive metric factor
\(1-2m/r\), subluminal sound speed and positive local mass slope along
the chosen central-enthalpy sequence. The largest sampled squared sound
speed is \(0.9074c^2\). Positive mass slope is a branch diagnostic, not
a complete radial-mode stability proof.

Three distinct numerical comparisons were performed. First, exact
exterior matching and \eqref{eq:stellar-compact-exterior-20261024} agree
to within \(1.34\times10^{-15}\) in the recorded mass in kilometres,
charge and asymptotic scalar components. Second, tighter integration
tolerances change a charge by at most \(9.86\times10^{-12}\); comparison
with a different Runge--Kutta method gives at most \(2.16\times10^{-11}\).
Third, central differences of \(\log M\) at fixed \(M_b\), using
\(x_\infty=\pm0.1\) and \(\pm0.05\), agree with the asymptotic charge
to relative error below \(9.08\times10^{-6}\). Although these scalar
increments are dimensionless, the corresponding changes of
\(\log A\) are only \(10^{-4}\) and \(5\times10^{-5}\).
The zero-coupling equations give zero charge and reproduce a separately
integrated GR mass to relative differences below \(9.0\times10^{-9}\).
These are measured numerical comparisons, not rigorous enclosures of
the continuum solution or bounds on matter-model error.

\subsection{Transfer to a third binary without charge adjustment}

For a massless scalar and a Keplerian orbit, the leading dipole term is
\begin{equation}
 \dot P_b^{\rm dip}=-\frac{4\pi^2G_*\mu_b}{c^3P_b}
       (a_A-a_B)^2\frac{1+e_b^2/2}{(1-e_b^2)^{5/2}}.
 \label{eq:stellar-transfer-20261024}
\end{equation}
The circular limit is \eqref{eq:pulsar-dipole-20261024} after the charge
conversion. The eccentricity factor follows by averaging the squared
relative acceleration: \(\langle r^{-4}\rangle=a_b^{-4}
(1+e_b^2/2)/(1-e_b^2)^{5/2}\), using
\(dt=r^2d\theta/\sqrt{G_{AB}M_ba_b(1-e_b^2)}\).

The additional target J2222--0137 has
\(P_b=2.44576436\) days and \(e_b=0.00038092\).
Guo et al.~\cite{Guo2021J2222}, Table 4, give the DDGR input masses
\(1.820(14)\) and \(1.3153(56)\) in solar units. In that fit an extra
\(\dot P_b\) is a fitted parameter; the masses are not fixed by imposing
that the total observed decay equal the GR quadrupole prediction.
Their Section 7 uses a GR contribution
\(-8.09(5)\times10^{-15}\) and a residual
\(y=(-6.3\pm7.6)\times10^{-15}\).
These are still GR-based conservative timing inputs. Their use here is
a weak-coupling approximation, not a full scalar--tensor refit of arrival
times. The alternative \(1.831(10)\) solar-mass estimate in the same
paper comes from a different combined inference and is not substituted
silently into this baseline.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrr}
\hline
System & \(10^{15}\dot P_b^{\rm dip}\), SLy
 & \(10^{15}\dot P_b^{\rm dip}\), AP4
 & \(10^{15}y\)&\(10^{15}\sigma\)\\\hline
J1738 (2012)&\(-0.13017\)&\(-0.13805\)&\(2.0\)&\(3.7\)\\
J0348 (2013)&\(-1.53344\)&\(-1.29832\)&\(-16.6\)&\(46.32591\)\\
J2222 (2021)&\(-0.17906\)&\(-0.17702\)&\(-6.3\)&\(7.6\)\\\hline
\end{tabular}
\caption{Common-parameter leading-dipole predictions and published
residual summaries. The first two observational inputs are those of
Section~\ref{sec:pulsar-scalar-20261024}; the third is from
Guo et al.~\cite{Guo2021J2222}. No row is a new observation.}
\label{tab:stellar-transfer-20261024}
\end{table}

The predicted dipoles are only \(0.0233\)--\(0.0374\) times the
respective summary standard deviations. They are therefore much smaller
than the quoted observational uncertainties. For a descriptive Gaussian
comparison define
\[
 \Delta\chi_b^2=
 \frac{(y_b-\dot P_b^{\rm dip})^2-y_b^2}{\sigma_b^2}.
\]
Across the two equations of state it is positive for J1738
(\(0.0393\)--\(0.0418\)) and slightly negative for the historical
J0348 and J2222 summaries (absolute values below \(0.039\)). Such small
changes do not identify a scalar signal or discriminate the framework.
All three comparisons are retrospective. Neither the published residual
covariances nor a joint nuisance posterior are reconstructed here.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{stellar_scalar_transfer_20261024.pdf}
\caption{Left: computed neutron-star charge relative to the same fixed
coupling for two prescribed equations of state; markers denote the
input masses. Right: synthetic dipole predictions compared with real
published residuals, each divided by its own quoted standard deviation.
Black bars are one-standard-deviation summary errors. The J0348 comparison
uses the historical 2013 inputs, not the newer GR-derived mass.}
\label{fig:stellar-transfer-20261024}
\end{figure}

The J2222 residual also depends on the Galactic acceleration model.
The models tabulated by Guo et al. give central excesses between
\(-6.8\) and \(-2.6\), in units of \(10^{-15}\), with similar
uncertainties. This variation exceeds the predicted dipole in
Table~\ref{tab:stellar-transfer-20261024}. Rotational corrections,
uncertain stellar interiors, conservative scalar timing effects and
scalar corrections to tensor radiation must also be propagated before
these leading terms are used for precision parameter inference.

\subsection{The newer J0348 result and the direction of the residual}

Saffer et al.~\cite{Saffer2025J0348} report
\(\dot P_b^{\rm obs}=(-2.17\pm0.07)\times10^{-13}\).
Their neutron-star mass \(1.806(37)M_\odot\) and white-dwarf mass
\(0.154(3)M_\odot\) are inferred by combining the optical mass ratio
with the assumption that orbital decay follows GR. Those masses cannot
then be inserted as independent measurements in a test of the same decay
relation. In particular, agreement produced this way is not an additional
confirmation of either GR or the present scalar branch.

For the old optical masses, that paper quotes a GR prediction
\((-2.593\pm0.078)\times10^{-13}\). Direct subtraction of the two
reported values gives
\begin{equation}
 \begin{aligned}
 \delta\dot P_b&=4.23\times10^{-14},\\
 \sigma_\delta&=\sqrt{0.07^2+0.078^2}\times10^{-13}
                =1.04805\times10^{-14}.
 \end{aligned}
 \label{eq:stellar-new0348-20261024}
\end{equation}
The ratio is approximately \(4.04\). This reproduces a comparison of
the published summaries; it is not a joint new-gravity significance.
The kinematic corrections and the old white-dwarf atmosphere and interior
assumptions require consistent reassessment.

The sign already gives useful information. An outgoing positive-energy
scalar dipole has \(\dot P_b^{\rm dip}\le0\). At fixed old masses,
adding it increases the positive difference in
\eqref{eq:stellar-new0348-20261024}; it cannot explain that difference.
The newer mass-model tension is therefore not evidence for this additional
radiation channel. A defensible updated test requires masses constrained
independently of the tested decay, or a joint matter and timing model that
does not reuse a GR-derived mass as an independent input.

\subsection{Matching back to the original common-weight branch}
\label{subsec:stellar-mother-gate-20261024}

The massless example above is not automatically an exact reduction of the
common-weight construction. To see the obstruction, denote its Jordan
scalar by \(\sigma\), write \(F(\sigma)=e^{-b\sigma}\), and put
\(q=bM_{\rm P}\). For the metric scalar--tensor reduction at the stated
vacuum, the canonical normalization and linear elementary-body coupling
are
\begin{equation}
 Z_0=1+\tfrac32q^2,\qquad
 \gamma=\frac{b}{\sqrt{Z_0}},\qquad
 a_0=\frac{\gamma M_{\rm P}}{\sqrt{2}},\qquad
 a_0^2=\frac{q^2}{2+3q^2}.
 \label{eq:stellar-mother-coupling-20261024}
\end{equation}
The elementary weak-source Yukawa strength is \(a_0^2\), not \(a_0\).
This matches a derivative of \(A=F^{-1/2}\) at the vacuum; it does not
make \(\log A\) linear in the canonical scalar at every field value.

Retaining the original Cartan coefficients, the same branch has
\(V_C=3M_{\rm P}^2/\ell^2\), and its vacuum-matched quadratic
coefficient is \(m_J^2=m_\sigma^2+b^2V_C\). In units \(\hbar=c=1\),
\begin{equation}
 (m_\varphi\ell)^2=
 \frac{m_\sigma^2\ell^2+3q^2}{1+3q^2/2}
       =6a_0^2+\frac{m_\sigma^2\ell^2}{Z_0}.
 \label{eq:stellar-mother-mass-20261024}
\end{equation}
This relation concerns the minimally matched branch with those
coefficients. Additional potential matching or additional fields can
change it, but such a change is an extra physical specification.

\begin{proposition}[A necessary common-weight dipole condition]
\label{prop:stellar-mother-gate-20261024}
Assume \(m_\sigma^2\ge0\), a single canonically normalized scalar,
and \eqref{eq:stellar-mother-mass-20261024}. A strictly massless scalar
then has \(a_0=0\). More generally, suppose that the derivative expansion
is used at a specified inverse length \(k_*\) with
\(\ell k_*\le\epsilon\). Propagating leading circular scalar-dipole
radiation at frequency \(\Omega_b\) requires
\begin{equation}
 |a_0|<\frac{\epsilon\Omega_b}{\sqrt{6}\,c k_*}.
 \label{eq:stellar-necessary-gate-20261024}
\end{equation}
This is a necessary condition; it does not imply a nonzero source charge
difference, an observable signal or uniform validity of the derivative
expansion.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:stellar-mother-mass-20261024} implies
\(m_\varphi\ell\ge\sqrt{6}|a_0|\) in natural units. If the mass is
zero, its two nonnegative squared contributions vanish. Restoring units,
set \(\mu_\varphi=m_\varphi c/\hbar\). The circular-dipole threshold
is \(\mu_\varphi<\Omega_b/c\). Hence
\(\sqrt{6}|a_0|\le\mu_\varphi\ell<\Omega_b\ell/c
\le\epsilon\Omega_b/(ck_*)\), which proves the condition.
\end{proof}

Here \(\ell\) is finite and positive. In a family of models, the limit
\(m_\varphi\to0\) by itself does not force \(a_0\to0\) if
\(\ell\to\infty\) simultaneously. The sufficient dimensionless condition
is \(m_\varphi\ell\to0\) in natural units, or fixed finite \(\ell\)
and vanishing physical mass.
Such a joint limit must separately preserve the derivative expansion.
Also, \(m_\sigma=0\) alone leaves
\(m_\varphi\ell=\sqrt{6}|a_0|\); it is not the massless physical-scalar
limit. These are algebraic matching statements, not a proof that a
time-dependent solution dynamically drives its coupling to zero.

For illustration only, choose \(k_*=1/R_{\rm NS}\) using the SLy
benchmark radii and \(\epsilon=0.1\). The necessary upper values of
\(|a_0|\) are approximately
\(3.26\times10^{-10}\), \(1.02\times10^{-9}\), and
\(4.55\times10^{-11}\) for J1738, J0348 and J2222, respectively.
At the benchmark \(a_0=10^{-3}\), radiation would instead require
\(\ell>0.02395\), \(0.006914\), and \(0.1651\) AU, incompatible
with this illustrative stellar derivative-scale requirement.
The radius choice is not a proof that all interior derivatives obey a
uniform remainder bound. It makes the scale assumption and the resulting
incompatibility explicit. In particular, the massless charge table must
not be presented as a prediction of the unaltered minimal Cartan branch.

There is a second matching issue for composite matter. The common weight
also changes gauge coefficients. A scalar-dependent nuclear equation of
state need not reduce to \(S_m[A^2g,\Psi]\) with fixed Jordan masses.
For a zero-temperature fluid with Jordan energy density
\(\varepsilon_J(n_J,x)\), vary \(x\) at fixed Einstein-frame conserved
particle current. Then \(n_J=A^{-3}n_E\), and
\begin{equation}
 \left.\partial_x[A^4\varepsilon_J(A^{-3}n_E,x)]\right|_{n_E}
 =A^4\left[a(x)(\varepsilon_J-3p_J)
       +\left.\partial_x\varepsilon_J\right|_{n_J}\right],
 \label{eq:stellar-composite-source-20261024}
\end{equation}
where \(a(x)=\partial_x\log A\) and
\(p_J=n_J\partial_{n_J}\varepsilon_J-\varepsilon_J\).
The identity follows by the chain rule. The second term is absent in the
benchmark but is generally present when the same scalar changes nuclear
or electromagnetic binding energies. It enters the scalar source and
requires a consistently varied stellar matter model. Assigning a new
effective charge to each observed star does not supply this missing
common matter matching.

\subsection{What the common-parameter calculation establishes}

For a specified action, equation of state and background, the calculation
now determines charges from stellar structure and transfers them across
different binaries without fitting individual charges. It also exhibits
a concrete restriction on using the original mother coefficients in this
channel. Neither step selects \(b\), \(\ell\), the scalar potential or
the nuclear scalar response from independent physical information.

For example, keeping the SLy equation of state and the J1738 input mass
fixed, the alternative couplings \(a_0=5\times10^{-4}\) and
\(a_0=2\times10^{-3}\) give charges approximately
\(3.21538\times10^{-4}\) and \(1.28616\times10^{-3}\), respectively.
The stellar equations are solvable for both. Their existence does not
choose one coupling. The subsequent physical task is to determine the
canonical scalar potential and composition-dependent matter response
from one specified mother action, constrain its remaining parameters
without the target orbital decay, and propagate those same parameters
through the conservative timing and radiative equations. Present
observational compatibility of the conditional benchmark is not evidence
for a uniquely identified mother theory.

\subsection{Radiative thresholds, evanescent fields and static range}
\label{subsec:stellar-threshold-interpretation-20261024}

It is useful to make the propagation restriction explicit rather than
replace it by a qualitative suppression factor. For a stable linear
massive scalar in an asymptotically flat exterior, a Fourier component of
frequency \(\omega>0\) has
\[
 k^2=\frac{\omega^2}{c^2}-\mu_\varphi^2,
 \qquad \mu_\varphi=\frac{m_\varphi c}{\hbar}.
\]
If \(k^2>0\), outgoing waves can carry energy to infinity. For the
leading circular dipole, \(\omega=\Omega_b\), and the flux factor is
\[
 f_b=\left[1-
       \left(\frac{m_\varphi c^2}{\hbar\Omega_b}\right)^2
       \right]_+^{3/2}.
\]
If \(k^2<0\), the steady Fourier component is evanescent:
\(\varphi_\omega\propto e^{-\kappa r}/r\), with
\(\kappa=\sqrt{\mu_\varphi^2-\omega^2/c^2}\). Its time-averaged
outgoing flux at spatial infinity vanishes. The decay exponent depends
on distance through \(\kappa r\); it is not universally
\(m_\varphi c^2/(\hbar\Omega_b)\). The threshold value also has zero
leading flux. Transient signals with broader frequency support require
their own spectral calculation.

The static Yukawa field instead contains \(e^{-\mu_\varphi r}\), with
reduced Compton range \(\lambda_\varphi=1/\mu_\varphi\). This mass-induced
finite range is not a nonlinear screening mechanism. At the three dipole
thresholds, the ranges are approximately \(9.777\), \(2.822\), and
\(67.40\) AU for J1738, J0348 and J2222. Thus a mass just above a binary's
dipole threshold need not correspond to a short range on laboratory
scales.

For fixed \(\ell\) and \(m_\sigma=0\),
\eqref{eq:stellar-mother-mass-20261024} becomes the lower boundary
\[
 m_\varphi c^2=\frac{\sqrt{6}\hbar c}{\ell}|a_0|,
 \qquad
 |a_0|_{\rm cross}=\frac{\ell\Omega_b}{\sqrt{6}c}.
\]
For general \(m_\sigma^2\ge0\) it is a lower bound, and the coupling
crossing is only a necessary condition for an open dipole channel.
Figure~\ref{fig:mother-radiation-gate-20261024} displays this distinction.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{mother_scalar_radiation_gate_20261024.pdf}
\caption{Left: conditional common-weight mass--coupling lower boundaries
at three specified values of \(\ell\); equality assumes \(m_\sigma=0\).
Horizontal lines give the three binary dipole thresholds, and dots mark
intersections within the displayed coupling range. The large values of
\(\ell\) are parameter illustrations, not viable stellar derivative
expansions. Right: the leading circular-dipole propagation factor for
each binary. These are analytic model curves, not measured signals.}
\label{fig:mother-radiation-gate-20261024}
\end{figure}

A closed leading dipole channel does not exclude every binary signature.
An eccentric orbit has harmonics \(n\Omega_b\), and other scalar
multipoles can radiate at their own frequencies. For example,
\(\Omega_b<m_\varphi c^2/\hbar<2\Omega_b\) closes the fundamental
dipole but does not kinematically close a component at \(2\Omega_b\).
Whether such a component is sourced, and whether it is measurable,
requires its amplitude and detector response. Static forces and
conservative orbital changes also remain separate observables. No claim
that all binary signals disappear above one dipole threshold follows.

\section{Composite-matter response and identifiable stellar predictions}
\label{sec:composite-response-20261024}

A comparison across stars becomes predictive only when their scalar
charges follow from the same matter theory. A measured or tabulated
equation of state at one scalar background does not specify its response
to a change of that background. This section identifies the missing
derivatives, gives their linear transfer to stellar charges, and measures
the separation of the preceding benchmark predictions from GR. The
transfer calculation extends the conditional stellar example; it does
not supply a new nuclear equation of state or select a fundamental
coupling. Composite scalar charges and stellar sensitivities have the
established antecedents \cite{DamourDonoghue2010,DamourEspositoFarese1996}.

\subsection{What the mother relation fixes}

Use \(x=\varphi/(\sqrt{2}M_{\rm P})\),
\(a_0=\partial_x\log A|_0\), and
\(\mu_\varphi=m_\varphi c/\hbar\). Thus \(a_0\) is dimensionless
and \(\mu_\varphi\) has units of inverse length. In natural units the
original common-weight relation can be inverted:
\begin{equation}
 \begin{aligned}
 q^2&=\frac{2a_0^2}{1-3a_0^2},\qquad
 Z_0=\frac{1}{1-3a_0^2},\qquad |a_0|<\frac1{\sqrt3},\\
 m_\sigma^2&=
 \frac{\mu_\varphi^2-6a_0^2/\ell^2}{1-3a_0^2}.
 \end{aligned}
 \label{eq:csr-parameter-fibre}
\end{equation}
Here \(m_\sigma\) is also expressed as an inverse length. The sign of
\(q\) agrees with the sign of \(a_0\) under the previously fixed scalar
orientation. For any finite positive \(\ell\), the choices
\(\mu_\varphi\ell\ge\sqrt6|a_0|\) give nonnegative
\(m_\sigma^2\). Consequently the relation restricts a continuous
parameter family. It does not provide a numerical value for \(a_0\),
\(\ell\), or \(\mu_\varphi\). Stability, a controlled derivative
expansion, matter matching, and observations impose further conditions.
Selecting a member using an orbital-decay residual would be calibration,
not a prediction of that residual.

\subsection{From gauge coefficients to a matter derivative}

The distinction between an elementary coupling and a hadronic response
can already be seen in one-loop running. Fix a Jordan-frame reference
scale \(U\) above the top threshold, choose six active quarks there,
and put \(H_U(x)=g_s^{-2}(U,x)\). All reference scales and the
renormalization prescription in the following derivative are held fixed.
With \(b_{N_f}=11-2N_f/3\), continuity of the one-loop inverse
coupling at the three heavy-quark thresholds gives
\begin{equation}
 \begin{aligned}
 \log\Lambda_3={}&\frac79\log U
 -\frac{8\pi^2}{9}H_U
 +\frac{2}{27}\log(m_c m_b m_t)
 -\frac{8\pi^2}{9}\Delta_{\rm fin}.
 \end{aligned}
 \label{eq:csr-qcd-thresholds}
\end{equation}
The logarithms use one fixed reference unit; their dimensionful powers
sum to one, so the exponentiated formula has mass dimension one.
\(\Delta_{\rm fin}\) denotes the net additive finite matching
correction to the inverse coupling; it is zero in the strict one-loop
continuity approximation. To obtain the formula, run successively with
\(b_6=7\), \(b_5=23/3\), \(b_4=25/3\), and \(b_3=9\), and
use \(\log\Lambda_3=\log\mu-8\pi^2g_s^{-2}(\mu)/9\).
The intermediate low scale \(\mu\) cancels.

At the common-weight matching point,
\(\partial_x\log H_U=-2a_0\). Define
\(d_\Lambda=\partial_x\log\Lambda_3|_0\) and
\(\kappa_h^J=\partial_x\log m_{h,J}|_0\). Differentiating
\eqref{eq:csr-qcd-thresholds} yields
\begin{equation}
 d_\Lambda=
 \frac{16\pi^2}{9g_s^2(U,0)}a_0
 +\frac{2}{27}\sum_{h=c,b,t}\kappa_h^J
 -\frac{8\pi^2}{9}\left.\partial_x\Delta_{\rm fin}\right|_0.
 \label{eq:csr-qcd-derivative}
\end{equation}
This is a leading matching relation for the stated particle content.
It is not a nonperturbative determination of nuclear matter. Moving the
reference scale with the scalar adds its scale derivative; crossing a
new threshold changes the formula. Heavy-quark mass slopes, finite
matching terms, light-quark matrix elements and nuclear interactions
must be determined consistently. The equality
\(\partial_x\log H_U=-2a_0\) is imposed at the common-weight
matching scale, not at every scale after running.

At zero temperature, express a thermodynamically complete Jordan energy
density as
\begin{equation}
 \varepsilon_J(n,x)=\Lambda(x)^4
 f\!\left(\frac{n}{\Lambda(x)^3},X_1(x),\ldots,X_s(x)\right),
 \qquad p_J=n\partial_n\varepsilon_J-\varepsilon_J.
 \label{eq:csr-dimensional-EOS}
\end{equation}
Here \(n\) is conserved baryon number per proper volume, and the
dimensionless ratios \(X_p\) include the relevant quark and lepton
mass ratios, electromagnetic coupling and any other independent matter
parameters retained by the approximation. Any additional dimensionful
scale must be represented by a ratio; omitting one would invalidate
this dimensional decomposition. Put
\(d_p=\partial_x\log X_p|_0\) and
\(\mathcal E_p=\partial_{\log X_p}\varepsilon_J|_0\).
At fixed \(n\), the chain rule gives
\begin{equation}
 \left.\partial_x\varepsilon_J\right|_n
   =d_\Lambda(\varepsilon_0-3p_0)+\sum_p d_p\mathcal E_p.
 \label{eq:csr-EOS-derivative}
\end{equation}
Indeed the scale derivative is
\(4\varepsilon_0-3n\partial_n\varepsilon_0
=\varepsilon_0-3p_0\).

Combining this identity with
\eqref{eq:stellar-composite-source-20261024}, at \(A(0)=1\) the
linear matter source is
\begin{equation}
 J_0=(a_0+d_\Lambda)(\varepsilon_0-3p_0)
                  +\sum_p d_p\mathcal E_p.
 \label{eq:csr-total-source}
\end{equation}
The conformal contribution \(a_0\) and the Jordan mass-scale
contribution \(d_\Lambda\) are distinct. Counting the conformal
factor once in \(d_\Lambda\) and again in \(a_0\) would give a
wrong charge. If composition is determined by smooth constrained
chemical equilibrium, the stationary composition terms cancel in the
first derivative at fixed baryon density. This envelope argument
requires composition constraints independent of \(x\); phase changes
require one-sided derivatives or explicit phase matching.

\begin{proposition}[A background equation of state does not identify its scalar source]
\label{prop:csr-EOS-nonidentification}
Let \(\varepsilon_0(n)\) be a differentiable background energy density
on a positive-density interval. For each constant \(d\), define
\begin{equation}
 \varepsilon_d(n,x)=e^{4dx}\varepsilon_0(e^{-3dx}n).
 \label{eq:csr-EOS-counterfamily}
\end{equation}
Every member has the same energy density and pressure at \(x=0\),
but its scalar derivative is
\(d(\varepsilon_0-3p_0)\). Thus background energy and pressure
data alone cannot determine that derivative wherever
\(\varepsilon_0-3p_0\ne0\).
\end{proposition}
\begin{proof}
At \(x=0\), both the energy density and its density derivative agree
with those of \(\varepsilon_0\); hence so does
\(n\partial_n\varepsilon-\varepsilon\). Differentiation with
respect to \(x\) gives
\(d(4\varepsilon_0-3n\partial_n\varepsilon_0)
=d(\varepsilon_0-3p_0)\).
\end{proof}
On a compact density interval, strict local positivity and strict
sound-speed inequalities persist for sufficiently small \(|x|\) by
continuity. This is a counterexample to identification from the
background EOS, not a claim that every member follows from the full
mother action. A completed microscopic matching could select or exclude
members. A second useful response direction is
\(\varepsilon(n,x)=\varepsilon_0(n)+dxm_b n\): its scalar source
changes by \(dm_b n\), whereas its pressure has zero \(x\)
derivative. Here \(m_b\) is a fixed reference baryon rest mass.

\subsection{A linear response map for stellar charges}

To separate matter uncertainty from gravitational propagation, use a
regular GR stellar background
\begin{equation}
 ds^2=-N(r)^2dt^2+\frac{dr^2}{f(r)}+r^2d\Omega^2,
 \qquad f(r)=1-\frac{2\mathfrak m(r)}r>0,
 \qquad N(\infty)=1.
 \label{eq:csr-GR-background}
\end{equation}
In this subsection \(G_*=c=1\), so energy densities have dimension
length\(^{-2}\). Linearize about an unscalarized background with
small source couplings and no matter-induced scalar instability.
Retaining a specified nonnegative scalar mass, the radial equation is
\begin{equation}
 (P x')'-\mu_\varphi^2 W x=4\pi W J_0,
 \qquad P=N r^2\sqrt f,\qquad W=\frac{N r^2}{\sqrt f}.
 \label{eq:csr-radial-operator}
\end{equation}
This follows by writing the covariant scalar wave operator in divergence
form. Metric and fluid backreaction are neglected at this retained
order. A finite matter susceptibility multiplying \(x\), a nonlinear
scalarized branch, or an environment-dependent effective mass changes
the operator and must be included before applying this map.

For a fixed nonnegative \(\mu_\varphi^2\), regularity at the centre
and a vanishing asymptotic field make a solution unique in the
finite-energy decaying class. In fact the difference \(u\) of two
solutions satisfies the homogeneous equation. Multiplication by \(u\)
and integration, with vanishing endpoint term \([Puu']_0^\infty\),
give
\begin{equation}
 \int_0^\infty P(u')^2\,dr
 +\mu_\varphi^2\int_0^\infty Wu^2\,dr=0.
 \label{eq:csr-uniqueness-energy}
\end{equation}
Both terms are nonnegative. For zero mass the remaining constant is
removed by the asymptotic condition. This proves uniqueness, not an
existence or error theorem for an arbitrary singular background.

In the massless case the flux outside the stellar surface is constant.
Define the linear DEF charge by
\(x(r)=-a_A^{\rm lin}\mathfrak M/r+O(r^{-2})\), where
\(\mathfrak M=\mathfrak m(R)\). Integrating
\eqref{eq:csr-radial-operator} gives
\begin{equation}
 a_A^{\rm lin}=\mathcal K_A[J_0],\qquad
 \mathcal K_A[q]=\frac{4\pi}{\mathfrak M}
       \int_0^R\frac{N r^2}{\sqrt f}\,q(r)\,dr.
 \label{eq:csr-charge-kernel}
\end{equation}
The sign agrees with a positive source and a negative asymptotic scalar
field. The same solution satisfies
\(x'=a_A^{\rm lin}\mathfrak M/(r^2f)\) in the exterior, providing
an independent way to compute the charge. The factors of lapse and
proper radial volume cannot be omitted for a compact star.

Consequently the matter-to-charge map is
\begin{equation}
 a_A^{\rm lin}=(a_0+d_\Lambda)C_A^{\rm tr}
                         +\sum_p d_p C_A^p,
 \quad
 C_A^{\rm tr}=\mathcal K_A[\varepsilon_0-3p_0],\quad
 C_A^p=\mathcal K_A[\mathcal E_p].
 \label{eq:csr-charge-response-matrix}
\end{equation}
The same coefficient vector acts on every star. Different masses and
equations of state change the response rows, not the microscopic
coefficients. For a massive scalar, the linear source decomposition
remains useful, but one must solve
\eqref{eq:csr-radial-operator} with the decaying massive exterior and
use its correctly normalized transfer function. There is no nonzero
massless \(1/r\) asymptotic charge to extract in that case.

\subsection{Computed response rows and finite-coupling checks}

Using the same Read EOS inputs \cite{Read2009EOS} and target masses as the
preceding stellar calculation, we integrate the GR equations together
with the two source responses
\(q_{\rm tr}=\varepsilon_0-3p_0\) and \(q_b=m_b n\).
The latter is a basis direction for a rest-energy perturbation, not an
assigned quark or nuclear sensitivity. Hydrostatic balance implies
\(N(r)=\sqrt{f(R)}e^{-h(r)}\), where
\(h=\int_0^p dp/(\varepsilon+p)\). This identity normalizes the
lapse without a second lapse shooting problem.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{llrrr}
\toprule
System & EOS & \(M/M_\odot\) & \(C_A^{\rm tr}\) & \(C_A^b\)\\
\midrule
J1738 & SLy & 1.4661 & 0.643076 & 0.777694\\
J1738 & AP4 & 1.4661 & 0.632443 & 0.773384\\
J0348, historical & SLy & 2.0124 & 0.336327 & 0.600851\\
J0348, historical & AP4 & 2.0124 & 0.389323 & 0.637891\\
J2222 & SLy & 1.8200 & 0.493724 & 0.691873\\
J2222 & AP4 & 1.8200 & 0.496616 & 0.697720\\
\bottomrule
\end{tabular}
\caption{Calculated dimensionless response coefficients on GR
backgrounds. These are model outputs, not observed stellar charges.
The two columns respond to different common matter derivatives.}
\label{tab:csr-response-rows}
\end{table}

The cold white-dwarf model gives trace coefficients approximately
\(0.999970\), \(0.999972\), and \(0.998566\) for the three
companion masses. Across all nine configurations, the volume-integral
and exterior-flux trace coefficients differ by at most
\(3.35\times10^{-11}\); the largest change between the two numerical
integration methods is \(1.50\times10^{-9}\). These comparisons
measure floating-point agreement, not a rigorous enclosure or a
nuclear uncertainty.

The largest difference between \(C_A^{\rm tr}\) and the previous
nonlinear charge divided by \(a_0=10^{-3}\) is
\(5.3883\times10^{-6}\), for the heavier SLy star. Reducing the
coupling to \(5\times10^{-4}\) reduces that difference to
\(1.3489\times10^{-6}\). The approximately fourfold reduction is
consistent with the quadratic correction to the charge divided by
\(a_0\) on this symmetric constant-coupling branch. It must not be
reported as an integration error. The computation supplies response
rows but leaves the actual nuclear derivatives \(\mathcal E_p\)
and their common coefficients to microscopic matching.

\subsection{How much separation do the current predictions provide?}

Before interpreting agreement as support, compare the sizes of the
predicted differences with the measurement errors. Consider two simple
Gaussian hypotheses with means \(f_0,f_1\) and a common known positive
covariance \(\Sigma\). Their mean separation and relative entropy are
\begin{equation}
 D^2=(f_1-f_0)^\top\Sigma^{-1}(f_1-f_0),\qquad
 D_{\rm KL}(P_1\Vert P_0)=\tfrac12D^2.
 \label{eq:csr-gaussian-distance}
\end{equation}
Whitening the data and projecting onto the mean difference reduces
the optimal likelihood-ratio test to two unit-variance normal variables
whose means are separated by \(D\). With equal prior probabilities,
its minimum average classification error is
\(\Phi(-D/2)\), where \(\Phi\) is the standard normal cumulative
distribution function. This is a design property of the two specified
distributions, not a significance assigned to the observed residual.

For the three historical summaries, take the quoted marginal errors as
independent and hold the masses and EOS fixed. Using the preceding
massless \(a_0=10^{-3}\) predictions gives
\begin{equation}
 \begin{array}{c|ccc}
 \text{comparison}&D&D_{\rm KL}&\Phi(-D/2)\\ \hline
 \text{SLy benchmark versus GR}&0.053745&0.0014443&0.48928\\
 \text{AP4 benchmark versus GR}&0.052153&0.0013600&0.48960\\
 \text{SLy versus AP4 benchmarks}&0.005510&0.00001518&0.49890
 \end{array}
 \label{eq:csr-distances}
\end{equation}
Thus these declared predictions are nearly indistinguishable with this
summary error model. Uniformly reducing all three errors by a factor
of about 93 or 96, while holding the respective signals fixed, would
give \(D=5\) against GR. That conditional scaling is neither a
forecast of achievable precision nor an observed five-standard-deviation
detection. It also does not turn the massless benchmark into the
original minimal mother branch. Correlated errors, EOS uncertainty,
revised masses and a complete timing likelihood must be treated before
a physical inference.

For completeness, if freely fitted linear nuisance shifts span the
columns of a whitened matrix \(B\), profiling those shifts replaces a
whitened mean difference \(z\) by
\begin{equation}
 z_\perp=(I-BB^+)z,\qquad
 D_{\rm prof}^2=\|z_\perp\|^2\le\|z\|^2,
 \label{eq:csr-nuisance-projection}
\end{equation}
where \(B^+\) is the Moore--Penrose inverse. The inequality follows
because \(BB^+\) is an orthogonal projection. Constrained nuisance
parameters and independent calibration information require their actual
likelihood; they are not represented by an arbitrary projection.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{composite_stellar_response_20261024.pdf}
\caption{Left: computed neutron-star response rows for a trace source
and a rest-energy source. Right: conditional Gaussian separations of the
previous fixed benchmark predictions using three historical timing
summaries. The panels show calculated response and design quantities;
neither panel presents a newly detected fifth force.}
\label{fig:csr-responses}
\end{figure}

\subsection{Eliminating common responses across three binaries}
\label{sec:cross-star-prediction-20261024}

Unknown microscopic parameters need not prevent every prediction: a
relation between observables can remain after they are eliminated.
The important question is whether that relation survives the matter
responses allowed by the theory. We examine this question using the
two calculated response columns in Table~\ref{tab:csr-response-rows}.
This is a conditional truncation of \eqref{eq:csr-total-source}; it
does not identify the missing nuclear derivatives with those columns.

Let \(q_i=a_{{\rm NS},i}^{\rm lin}-a_{{\rm WD},i}^{\rm lin}\)
denote a signed charge difference. Retain the common source
\(J_0=\theta_1(\varepsilon_0-3p_0)+\theta_2m_bn\), where
\(\theta_1=a_0+d_\Lambda\) and \(\theta_2\) is a separate
rest-energy response coefficient. Then
\begin{equation}
 q_i=B_{i1}\theta_1+B_{i2}\theta_2,\qquad
 B_{i1}=C_{{\rm NS},i}^{\rm tr}-C_{{\rm WD},i}^{\rm tr},\quad
 B_{i2}=C_{{\rm NS},i}^{b}-C_{{\rm WD},i}^{b}.
 \label{eq:csp-common-map}
\end{equation}
No coefficient is chosen separately for an individual star. Number
the historical systems J1738, J0348 and J2222 by \(1,2,3\), and
write \(B_{12}\) for the first two rows. If \(B_{12}\) is invertible,
define the row \(\lambda=B_{3,:}B_{12}^{-1}\). Direct substitution gives
\begin{equation}
 q_3=\lambda_1q_1+\lambda_2q_2.
 \label{eq:csp-signed-transfer}
\end{equation}
Thus signed calibration of the first two charge differences determines
the third without determining either coefficient from the third system.

\begin{proposition}[A squared-signal relation with two common responses]
\label{prop:csp-square-relation}
Assume \eqref{eq:csp-common-map}, an invertible \(B_{12}\), and a
retained dipole model \(s_i=-\mathscr K_iq_i^2\), with known
\(\mathscr K_i>0\). Put \(y_i=-s_i/\mathscr K_i\). For
unrestricted real \(\theta_1,\theta_2\), the three signals are
attainable if and only if \(y_i\ge0\) and
\begin{equation}
 \bigl(y_3-\lambda_1^2y_1-\lambda_2^2y_2\bigr)^2
       -4\lambda_1^2\lambda_2^2y_1y_2=0.
 \label{eq:csp-polynomial-relation}
\end{equation}
In particular, the first two exact squared signals give at most two
values for the third:
\begin{equation}
 y_3=\bigl(\lambda_1\sqrt{y_1}
                  \mathbin{\pm}\lambda_2\sqrt{y_2}\bigr)^2.
 \label{eq:csp-two-branches}
\end{equation}
Additional restrictions on the coefficients can remove branches;
they cannot add values to this set.
\end{proposition}
\begin{proof}
Squaring \eqref{eq:csp-signed-transfer} and isolating the cross term
gives the necessity of \eqref{eq:csp-polynomial-relation}. For
sufficiency, the left side factors as
\[
 \left[y_3-(\lambda_1\sqrt{y_1}+\lambda_2\sqrt{y_2})^2\right]
 \left[y_3-(\lambda_1\sqrt{y_1}-\lambda_2\sqrt{y_2})^2\right].
\]
One factor must vanish. Select \(q_1=\sqrt{y_1}\) and the corresponding
sign of \(q_2=\pm\sqrt{y_2}\), and solve
\(\theta=B_{12}^{-1}(q_1,q_2)^\top\). Equation
\eqref{eq:csp-signed-transfer} gives the required third square. The
argument also covers a zero signal or a zero component of \(\lambda\).
\end{proof}

The square roots in this proposition apply to exact model means.
An observed timing residual can be positive because of measurement
noise or other contributions. Taking its negative square root, or
discarding that observation, is not a valid implementation. Inference
must use the likelihood of the original timing observables with their
nuisance parameters. The response rows used here are massless static
rows. They can only support the corresponding conditional long-range,
quasistatic dipole approximation. At a fixed nonzero mass the response
rows and propagation factors must both be recomputed. A closed channel
has \(\mathscr K_i=0\) and cannot enter this division. The exact
minimal common-weight massless branch has \(a_0=0\), as explained
above; the present example is not a nonzero-coupling realization of it.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrr}
\toprule
EOS & \(\det B_{12}\) & \(\operatorname{cond}_2 B_{12}\)
    & \(\lambda_1\) & \(\lambda_2\)\\
\midrule
SLy & \(-0.00507092\) & 153.12 & 0.423875 & 0.532762\\
AP4 & \(-0.00529151\) & 130.47 & 0.389913 & 0.587320\\
\bottomrule
\end{tabular}
\caption{Computed transfer coefficients for the fixed GR stellar
backgrounds. The condition number refers to the stated normalization of
the two source columns. It measures the recovery of their coefficients,
not the conditioning of every observable.}
\label{tab:csp-transfer}
\end{table}

For example, the synthetic choice \(\theta=(10^{-3},2\times10^{-4})\)
gives \(q_1=-4.01350\times10^{-4}\) and
\(q_2=-7.43470\times10^{-4}\) for SLy. Their two squares alone
allow J2222 extra-decay means of approximately \(-0.225247\) and
\(-0.035876\) fs/s. The chosen input realizes the former. For AP4
the corresponding alternatives are \(-0.222027\) and \(-0.040538\)
fs/s. These values are calculated examples, not measured charge
differences or a blind validation.

\subsection{A missing response and a quantitative closure condition}

The preceding elimination is useful only if the two-source truncation
has an independently controlled remainder. Suppose, more generally,
\begin{equation}
 q_i=B_{i,:}\theta+e_i,\qquad |e_i|\le\epsilon_i.
 \label{eq:csp-source-remainder}
\end{equation}
Then exact cancellation of the retained coefficients gives
\begin{equation}
 \begin{aligned}
 q_3-\lambda_1q_1-\lambda_2q_2
   &=e_3-\lambda_1e_1-\lambda_2e_2,\\
 |q_3-\lambda_1q_1-\lambda_2q_2|
   &\le E,\qquad
 E=\epsilon_3+|\lambda_1|\epsilon_1+|\lambda_2|\epsilon_2.
 \end{aligned}
 \label{eq:csp-error-tube}
\end{equation}
For a signed prediction \(\widehat q_3\), the associated mean-signal
error is bounded by
\begin{equation}
 |s_3-\widehat s_3|
 \le\mathscr K_3\bigl(2|\widehat q_3|E+E^2\bigr).
 \label{eq:csp-signal-error}
\end{equation}
These follow from the triangle inequality and
\(q_3^2-\widehat q_3^2=2\widehat q_3(q_3-\widehat q_3)
+(q_3-\widehat q_3)^2\). A response-row error bounded by
\(\|\delta B_{i,:}\|\le\eta_i\) can be included by adding
\(\eta_i\|\theta\|\) to \(\epsilon_i\). Without a coefficient
bound, a small row error alone does not bound the prediction error.

A concrete unretained source is supplied by the common Jordan energy
perturbation
\begin{equation}
 \delta\varepsilon_J(n,x)=d_3x\,\frac{m_bn^2}{n_{\rm ref}},
 \qquad h(n)=\frac{m_bn^2}{n_{\rm ref}}.
 \label{eq:csp-density-perturbation}
\end{equation}
It vanishes at \(x=0\), and so does its pressure perturbation.
Nevertheless, both its scalar energy derivative and its scalar pressure
derivative equal \(d_3h\). This is a possible local matter response
left unspecified by the background EOS; it is not a microscopic
prediction of the mother action. On a compact density interval with
strict thermodynamic inequalities, sufficiently small perturbations
preserve those inequalities. No claim of nonlinear stellar stability
follows from this observation.

Use the same reference rest-mass density
\(m_bn_{\rm ref}=2.8\times10^{14}\,\mathrm{g\,cm^{-3}}\)
for all stars, and compute
\(z_i=\mathcal K_{{\rm NS},i}[h]-\mathcal K_{{\rm WD},i}[h]\).
The full linear map becomes \(q=B\theta+d_3z\). Its third direction
cannot be absorbed into the first two if
\begin{equation}
 \kappa_3=z_3-\lambda_1z_1-\lambda_2z_2\ne0.
 \label{eq:csp-extra-direction}
\end{equation}
Indeed, choosing the common shift
\(\delta\theta=-d_3B_{12}^{-1}(z_1,z_2)^\top\) leaves the first
two signed charges unchanged but changes the third by
\(d_3\kappa_3\). Equivalently,
\begin{equation}
 \det[B\ z]=(\det B_{12})\kappa_3.
 \label{eq:csp-rank-factorization}
\end{equation}
This construction changes common matter coefficients, not independent
charges assigned to each star.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrrr}
\toprule
EOS & \(z_1\) & \(z_2\) & \(z_3\) & \(\kappa_3\)
    & \(\det[B\ z]\)\\
\midrule
SLy & 1.571585 & 1.880036 & 1.761733 & 0.0939665
    & \(-4.76496\times10^{-4}\)\\
AP4 & 1.684014 & 1.850105 & 1.804565 & 0.0613412
    & \(-3.24587\times10^{-4}\)\\
\bottomrule
\end{tabular}
\caption{New density-source calculations on the same GR backgrounds.
The nonzero determinants belong to these computed response matrices;
they are not rigorous interval enclosures for the continuum ODE.}
\label{tab:csp-extra-response}
\end{table}

The density responses were integrated both as a weighted volume source
and as a radial scalar flux. Across nine configurations their largest
absolute difference is \(4.36\times10^{-13}\); comparison of two
integration methods changes the response by at most
\(4.52\times10^{-9}\). These checks concern numerical agreement,
not physical EOS uncertainty. In the synthetic example, taking
\(d_3=10^{-4}\) and compensating the first two responses changes the
SLy target from \(-0.225247\) to \(-0.217833\) fs/s; for AP4 it
changes \(-0.222027\) to \(-0.217208\) fs/s. Both are leading
linear-response calculations.

This also gives a concrete accuracy requirement. If this is the only
missing direction, a sufficient condition for at most one percent error
in the nonzero synthetic target mean is
\begin{equation}
 |d_3|\le
 \frac{(\sqrt{1.01}-1)|\widehat q_3|}{|\kappa_3|}.
 \label{eq:csp-required-matching}
\end{equation}
It is approximately \(3.005\times10^{-5}\) for SLy and
\(4.571\times10^{-5}\) for AP4 in this example. These are required
matching accuracies in the specified source normalization, not measured
limits on a fundamental coefficient. Other omitted directions require
their own contributions to \eqref{eq:csp-error-tube}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{cross_star_prediction_20261024.pdf}
\caption{Conditional cross-binary prediction. Left: the two allowed
third-signal branches after eliminating two common coefficients. Right:
synthetic target decay before and after adding a common density response
while keeping the first two signed charges identical. The added source
illustrates missing physical matching, not evidence for a new force.}
\label{fig:csp-closure}
\end{figure}

Finally, fitting the original three historical residual summaries in
their original variables, with the same diagonal uncertainty convention,
gives \(\chi^2_{\rm GR}=1.107739\). The enlarged two-source linear
model gives approximately \(0.715977\) for SLy and \(0.664830\) for
AP4. The improvements, \(0.391761\) and \(0.442908\), provide no
substantial fit preference. The unrestricted fitted coefficients reach
order \(0.1\), outside a weak-response regime justified by the earlier
small-coupling calculation; these extrema are therefore diagnostics of
the enlarged linear model, not established physical stellar solutions.
Polynomial stationary-direction calculations agree with a separate
angular search. Neither method reconstructs a full timing likelihood
or assigns a detection significance.

The result specifies both a useful conditional prediction and its
missing physical input. To promote the relation to a consequence of the
mother theory, microscopic matching must exclude additional response
directions or bound their projections in \eqref{eq:csp-error-tube}.
An arbitrary common scalar-dependent EOS does not provide that bound.

\subsection{Prediction, calibration, and distinguishability}

An operational prediction can use externally calibrated parameters;
they need not all be parameter-free constants. What is essential is
that the target data are not reused to choose its coupling, matter
derivatives or nuisance adjustment. A suitable sequence fixes one
matched action and its parameter family, determines the common matter
response from independent inputs, and freezes the resulting parameter
distribution before examining the target. Propagating that distribution
through the stellar and timing equations gives a predictive distribution
without a new source-charge fit. Previously inspected public targets
remain retrospective comparisons.

Distinctiveness requires an additional test. A competing scalar theory
with the same matched effective action, state preparation, background
conditions and measurement model has the same observable probabilities
at the retained order. No experiment confined to those observables can
identify which larger construction motivated that identical action.
The mother framework therefore needs additional independently derived
restrictions across coefficients, scales or channels. Its mass--coupling
relation is one conditional restriction, but an allowed parameter
family containing arbitrarily small couplings need not be separated
from GR by a positive minimum signal. The response map above states
precisely which remaining physical inputs are needed to turn the
conditional stellar calculation into a stronger prediction.

\section{Common-weight response, stellar balance, and a conditional radiation envelope}
\label{sec:common-weight-envelope-20261024}

A scalar radiation calculation involves three different questions. The
action fixes the field normalization and the elementary coupling. The
matter model and stellar boundary problem determine the source response.
The orbit and propagation law then determine which part of that response
can radiate. Increasing an elementary coupling need not increase the
observable signal when the same parameter also increases the scalar mass.
We make this competition explicit for the original common-weight branch.
We first derive its nonlinear conformal coupling, then give the static
fluid equations and a scalar-response error bound, and finally combine
the mass relation with the leading circular dipole formula. The resulting
bound is conditional on a specified source-response bound; a tabulated
background equation of state does not provide that missing input.

\subsection{The nonlinear canonical coupling of the metric branch}

Use natural units in this subsection. To keep field dimensions explicit,
write the relevant Jordan-frame terms as
\begin{equation}
 \begin{aligned}
 S_J&=\int\sqrt{-g_J}\left[
 \frac{M_{\rm P}^2}{2}F(\sigma)R_J
 -\frac12g_J^{\mu\nu}\partial_\mu\sigma\partial_\nu\sigma
 -V_J(\sigma)\right]d^4z+S_{m,J},\\
 F(\sigma)&=e^{-b\sigma}.
 \end{aligned}
 \label{eq:cwe-Jordan-action}
\end{equation}
Here \(\sigma\) has mass dimension one, \(b\) has inverse mass
dimension, and \(M_{\rm P}^{-2}=8\pi G_*\). If an earlier
information coordinate \(s\) is dimensionless and has a constant
kinetic coefficient \(K_s^2\), this convention means
\(\sigma=K_s s\) and \(b\sigma=(bK_s)s\). Changing that kinetic
coefficient changes the canonical map; the formula below assumes the
unit Jordan kinetic term in \eqref{eq:cwe-Jordan-action}. We use the
metric, rather than an independent Palatini, conformal transformation.

With \(g_E=F g_J\), the Jordan metric is \(g_J=A^2g_E\),
where \(A=F^{-1/2}\). The curvature transformation and the original
scalar kinetic term give, respectively, the two terms in
\begin{equation}
 \begin{aligned}
 \left(\frac{d\varphi}{d\sigma}\right)^2
 &=Z(\sigma),\\
 Z(\sigma)&=F^{-1}+\frac32M_{\rm P}^2
       \left(\frac{F'}F\right)^2
 =e^{b\sigma}+\frac32q^2,\\
 q&=bM_{\rm P},\qquad
 x=\frac{\varphi}{\sqrt2M_{\rm P}}.
 \end{aligned}
 \label{eq:cwe-canonical-map}
\end{equation}
Choose the positive square root and set \(x=0\) at \(\sigma=0\).
Then \(Z>0\), so the map is locally invertible everywhere on this
real scalar branch. The dimensionless conformal coupling and its slope are
\begin{equation}
 a(x)=\partial_x\log A=\frac{q}{\sqrt{2Z}},\qquad
 \beta(x)=\partial_x a=-\frac{q^2e^{b\sigma}}{2Z^2}.
 \label{eq:cwe-coupling-slope}
\end{equation}
Indeed \(\partial_x\sigma=\sqrt2M_{\rm P}/\sqrt Z\),
and differentiating \(q(2Z)^{-1/2}\) gives the second expression.
This calculation keeps the field-dependent normalization; replacing
\(Z(\sigma)\) by \(Z(0)\) before differentiating would lose that term.

\begin{proposition}[A conformal-slope bound for the specified branch]
\label{prop:cwe-beta-bound}
For \eqref{eq:cwe-Jordan-action} with the canonical convention
\eqref{eq:cwe-canonical-map},
\begin{equation}
 -\frac1{12}\le\beta(x)\le0,\qquad
 \beta_0=-a_0^2(1-3a_0^2),\qquad |a_0|<\frac1{\sqrt3}.
 \label{eq:cwe-beta-bound}
\end{equation}
These are restrictions on the conformal coupling, not a stability
theorem for arbitrary composite matter.
\end{proposition}
\begin{proof}
Put \(E=e^{b\sigma}>0\). Direct completion of the square yields
\begin{equation}
 \beta+\frac1{12}
 =\frac{(E-3q^2/2)^2}{12(E+3q^2/2)^2}\ge0.
 \label{eq:cwe-beta-square}
\end{equation}
The upper bound follows from \eqref{eq:cwe-coupling-slope}.
At \(\sigma=0\), \(a_0^2=q^2/(2+3q^2)\) and
\(1-3a_0^2=(1+3q^2/2)^{-1}\). Their product gives the
stated value of \(-\beta_0\). The strict range of \(a_0\)
holds for finite real \(q\).
\end{proof}

Thus the preceding constant-coupling massless example, which used
\(\beta_0=0\) at nonzero \(a_0\), is a different conditional
matter branch. At very small coupling its difference from the present
conformal slope can be perturbatively small, but it is not an exact
identification. Moreover, the total matter derivative in
\eqref{eq:stellar-composite-source-20261024} contains explicit Jordan
responses. Its second derivative, including composition relaxation,
can alter the scalar perturbation operator. The bound on \(\beta\)
therefore cannot exclude every matter-induced scalar instability.

\subsection{A consistent massive scalar--fluid boundary problem}

State the action before specifying stellar equilibrium. With a
zero-temperature, isentropic conserved baryon current, use
\begin{equation}
 S_E=\frac1{16\pi G_*}\int\sqrt{-g}
 \left[R-2(\partial x)^2-4\mathcal V(x)\right]d^4z+S_m[g,x].
 \label{eq:cwe-Einstein-action}
\end{equation}
The canonical physical potential is
\(U_E=2M_{\rm P}^2\mathcal V\). In natural units,
\(U_{E,\varphi\varphi}(0)=\mathcal V_{xx}(0)=\mu_\varphi^2\).
Define the Einstein-frame fluid variables at fixed conserved number by
\begin{equation}
 \begin{aligned}
 n_J&=A^{-3}n_E,&
 \mathcal E(n_E,x)&=A^4\varepsilon_J(n_J,x),\\
 \mathcal P&=n_E\mathcal E_{n_E}-\mathcal E=A^4p_J,&
 \mathcal J&=\left.\mathcal E_x\right|_{n_E}
 =A^4\left[a(\varepsilon_J-3p_J)
       +\left.\varepsilon_{J,x}\right|_{n_J}\right].
 \end{aligned}
 \label{eq:cwe-fluid-source}
\end{equation}
The two contributions in the last expression have different origins:
the first changes volume and energy units through the conformal metric;
the second changes the Jordan matter theory itself.

Varying \eqref{eq:cwe-Einstein-action} gives
\(\Box x=\mathcal V_x+4\pi G_*\mathcal J\). The diffeomorphism
identity gives \(\nabla_\mu T_m^{\mu\nu}=-\mathcal J\nabla^\nu x\);
the scalar carries the opposite exchange. In geometrized units
\(G_*=c=1\), set
\begin{equation}
 ds^2=-e^{\nu(r)}dt^2+f(r)^{-1}dr^2+r^2d\Omega^2,
 \qquad f=1-\frac{2\mathfrak m}r,\qquad \psi=x'.
 \label{eq:cwe-static-metric}
\end{equation}
The static equations are
\begin{equation}
 \begin{aligned}
 \mathfrak m'&=4\pi r^2\mathcal E
                  +\frac12r^2f\psi^2+r^2\mathcal V,\\
 \frac{\nu'}2&=\frac{\mathfrak m+4\pi r^3\mathcal P-r^3\mathcal V}
                       {r^2f}+\frac12r\psi^2,\\
 \left(e^{\nu/2}r^2\sqrt f\,\psi\right)'
   &=\frac{e^{\nu/2}r^2}{\sqrt f}
                  (\mathcal V_x+4\pi\mathcal J),\\
 \mathcal P'&=-(\mathcal E+\mathcal P)\frac{\nu'}2-\mathcal J\psi,\\
 N_b'&=\frac{4\pi r^2n_E}{\sqrt f}.
 \end{aligned}
 \label{eq:cwe-massive-fluid-system}
\end{equation}
The first two equations are the independent temporal and radial metric
equations. The third retains the exact radial volume and lapse factors.
The fourth follows from the radial matter exchange law, and the fifth
counts baryons on a static proper-volume slice. Energy densities and
\(\mathcal V\) have geometrized dimension length\(^{-2}\),
\(\psi\) has dimension length\(^{-1}\), and \(\mathfrak m\)
has dimension length. Every term in each equation has the corresponding
dimension. A physical EOS must be converted using the same \(G_*\)
and matter-frame convention throughout.

There is a useful independent derivation of the pressure equation.
For an isentropic fluid the local chemical potential is
\(\mathcal E_{n_E}\), and equilibrium implies
\((e^{\nu/2}\mathcal E_{n_E})'=0\). Differentiating
\(\mathcal P=n_E\mathcal E_{n_E}-\mathcal E\) gives
\(\mathcal P'=n_E(\mathcal E_{n_E})'-\mathcal J\psi\).
Since \(n_E\mathcal E_{n_E}=\mathcal E+\mathcal P\), this is
the fourth line of \eqref{eq:cwe-massive-fluid-system}. In Jordan
variables the same equation becomes
\begin{equation}
 p_J'=-(\varepsilon_J+p_J)\left(\frac{\nu'}2+a\psi\right)
       -\left.\varepsilon_{J,x}\right|_{n_J}\psi.
 \label{eq:cwe-Jordan-pressure}
\end{equation}
To verify the conversion, differentiate \(\mathcal P=A^4p_J\),
substitute \eqref{eq:cwe-fluid-source}, and combine
\(a(\varepsilon_J-3p_J)+4ap_J=a(\varepsilon_J+p_J)\).
Dropping the explicit derivative in
\eqref{eq:cwe-Jordan-pressure} is justified only for a matter model
with that derivative zero.

For finite central density and scalar value, regularity gives
\begin{equation}
 \begin{aligned}
 \mathfrak m(r)&=\frac{4\pi\mathcal E_c+\mathcal V_c}{3}r^3+O(r^5),\\
 \psi(r)&=\frac{\mathcal V_{x,c}+4\pi\mathcal J_c}{3}r+O(r^3),\\
 N_b(r)&=\frac{4\pi n_{E,c}}3r^3+O(r^5).
 \end{aligned}
 \label{eq:cwe-central-data}
\end{equation}
At a free surface use the correct vanishing-pressure condition and
continue through the scalar exterior. Asymptotic flatness at \(x=0\)
requires \(\mathcal V(0)=\mathcal V_x(0)=0\). A nonzero
cosmological background instead requires a matched local exterior.
A material interface or phase transition requires its own junction and
chemical-equilibrium conditions.

The equations specify a common massive-fluid model once
\(\varepsilon_J(n_J,x)\), \(A(x)\), \(\mathcal V(x)\) and the
boundary data are supplied. They do not by themselves determine the
missing nuclear derivatives. Nor does positive sound speed alone prove
stability of the coupled scalar--fluid configuration. A massless
sensitivity derivative must hold \(N_b\), rather than a
scalar-dependent mass \(m_b(x)N_b\), fixed. For a massive potential
that pins the asymptotic vacuum, the physically relevant response must
instead be defined by its specified external field or retarded transfer
problem; an arbitrary variation of a constant asymptotic scalar need
not remain a solution.

\subsection{Coercivity and an explicit static-response error bound}

The scalar source can be small while its response is large near an
unstable or nearly neutral mode. To expose this dependence, fix a regular
GR background and a prescribed scalar susceptibility \(\chi(r)\).
Linearization at fixed background matter gives
\(\mathcal J=J_0+\chi x\). With
\(P=Nr^2\sqrt f\) and \(W=Nr^2/\sqrt f\), the equation on
\(0<r<L\) is
\begin{equation}
 \begin{aligned}
 \mathscr L u&:=-(Pu')'+W\kappa u=\mathcal F,\\
 \kappa&=\mu_\varphi^2+4\pi\chi,\qquad \mathcal F=-4\pi WJ_0,\\
 P(L)u'(L)&+h u(L)=0.
 \end{aligned}
 \label{eq:cwe-response-operator}
\end{equation}
The positive coefficient \(h\) is a specified exterior response map.
It must be computed from the same decaying exterior when that exterior
is curved. In a flat vacuum exterior, \(h=L^2(\mu_\varphi+1/L)\).
The susceptibility here is prescribed on a fixed background; eliminating
fluid or composition perturbations generally changes this operator.

\begin{proposition}[A residual estimate for a coercive radial response]
\label{prop:cwe-response-certificate}
Assume \(P\) and \(W\) are bounded above and below by positive
constant multiples of \(r^2\), \(\kappa\) is bounded,
\(\kappa\ge\kappa_0>0\), and \(h>0\). Use the radial energy
space obtained by completing smooth regular radial functions in the norm
\begin{equation}
 \|v\|_B^2=\int_0^L\left[P(v')^2+W\kappa v^2\right]dr+h v(L)^2.
 \label{eq:cwe-response-energy}
\end{equation}
For \(\int_0^L\mathcal F^2/W\,dr<\infty\),
\eqref{eq:cwe-response-operator} has a unique weak solution in this
space. Let \(\widetilde u\) be a smooth approximation with the
regular central endpoint term zero. Assume that its flux is absolutely
continuous on each material interval, that the weighted residual below
is finite, and that there are no interface flux jumps. Define
\begin{equation}
 \begin{aligned}
 \mathcal R&=\mathcal F+(P\widetilde u')'-W\kappa\widetilde u,\\
 \eta&=-P(L)\widetilde u'(L)-h\widetilde u(L),\\
 \delta^2&=\frac1{\kappa_0}\int_0^L\frac{\mathcal R^2}{W}dr
                            +\frac{\eta^2}{h}.
 \end{aligned}
 \label{eq:cwe-computable-residual}
\end{equation}
Then
\begin{equation}
 \|u-\widetilde u\|_B\le\delta,\qquad
 |u(L)-\widetilde u(L)|\le\frac{\delta}{\sqrt h},\qquad
 \left|\int_0^LW\zeta(u-\widetilde u)dr\right|
       \le\frac{\|\zeta\|_{L^2(W)}}{\sqrt{\kappa_0}}\delta.
 \label{eq:cwe-output-error}
\end{equation}
The last inequality assumes \(\zeta\in L^2(Wdr)\).
\end{proposition}
\begin{proof}
The symmetric bilinear form associated with
\eqref{eq:cwe-response-energy} is coercive and continuous in this
energy space. The source functional is continuous by weighted
Cauchy--Schwarz and \(\kappa\ge\kappa_0\), so the
Lax--Milgram theorem gives existence and uniqueness. Integration by
parts shows that the error \(e=u-\widetilde u\) satisfies
\begin{equation}
 B[e,v]=\int_0^L\mathcal R v\,dr+\eta v(L).
 \label{eq:cwe-error-identity}
\end{equation}
Applying Cauchy--Schwarz to the two displayed residual terms together
gives
\[
 |B[e,v]|\le\delta
 \left(\kappa_0\int_0^LWv^2dr+h v(L)^2\right)^{1/2}
 \le\delta\|v\|_B.
\]
Set \(v=e\) and divide by \(\|e\|_B\) when nonzero. The
boundary and volume readout bounds then follow directly from the two
positive terms in the norm.
\end{proof}

The assumptions are sufficient, not necessary. A zero-mass operator can
still be coercive by a radial Poincar\'e inequality and the exterior
boundary term, but the particular \(1/\kappa_0\) estimate above does
not cover that case. If the susceptibility is negative, a lower bound
on the full operator, rather than the scalar mass alone, is needed.
Approach to a zero eigenvalue can make a small residual compatible with
a large field error. A comparable estimate for the coupled fluid problem
requires its full linearized operator. Likewise, the static estimate
is not a certificate for a response at nonzero orbital frequency.

\subsection{Boundary control when the scalar potential is not positive}
\label{subsec:radial-boundary-coercivity-20261105}

A light scalar need not have a strictly positive local restoring term.
Matter can also contribute a negative susceptibility. In either case,
the preceding estimate based on \(\kappa_0>0\) may cease to apply even
though the exterior boundary still controls a static response. Physically,
the exterior is part of the field problem: fixing its decaying solution
prevents an arbitrary constant interior shift. The following estimate
makes this mechanism explicit before a response is interpreted as a large
stellar charge.

Write \(R>0\) for the outer radius. Suppose that \(P\) and \(W\) are
bounded above and below by positive multiples of \(r^2\), and retain
constants \(P\geq p_-r^2\) and \(W\leq w_+r^2\). Let \(h>0\)
be the exterior boundary coefficient and define
\begin{equation}
 E_0[v]=\int_0^R P(v')^2\,dr+h v(R)^2,\qquad
 C_P=w_+\left(\frac{R^3}{3h}+\frac{R^2}{6p_-}\right).
 \label{eq:radial-boundary-budget-20261105}
\end{equation}
The energy space is the completion of smooth regular radial functions in
\(E_0^{1/2}\). In these definitions \(C_P\) has the dimensions of an
inverse potential coefficient; when \(P,W\) have the usual radial
normalization, it has dimensions of length squared.

\begin{proposition}[A boundary-controlled response estimate]
\label{prop:radial-boundary-coercivity-20261105}
Assume that the bounded potential satisfies \(\kappa\geq-K\), with
\(K\geq0\), and that \(\gamma=1-KC_P>0\). Then
\begin{equation}
 \int_0^R Wv^2\,dr\leq C_PE_0[v],\qquad
 B[v,v]:=E_0[v]+\int_0^R W\kappa v^2\,dr
                         \geq\gamma E_0[v].
 \label{eq:radial-boundary-coercivity-20261105}
\end{equation}
For a source with \(\int_0^R\mathcal F^2/W\,dr<\infty\), the radial
equation with boundary condition \(Pu'(R)+hu(R)=0\) has a unique weak
solution in this space. For a smooth approximation \(\widetilde u\),
let \(\mathcal R\) and \(\eta\) be the interior and boundary residuals
of Eq.~\eqref{eq:cwe-computable-residual}, with the regular central flux
term zero. The flux \(P\widetilde u'\) is assumed absolutely continuous
on each smooth material interval, and the displayed weighted residual
norm must be finite. In the estimate as stated there are no interface
flux jumps; when such jumps occur their trace functionals must be added.
Put
\begin{equation}
 a_R=\left(\int_0^R\frac{\mathcal R^2}{W}\,dr\right)^{1/2},\qquad
 \delta_B=\frac{\sqrt{C_P}\,a_R+|\eta|/\sqrt h}{\sqrt\gamma}.
 \label{eq:radial-boundary-residual-20261105}
\end{equation}
Then, for \(e=u-\widetilde u\),
\begin{equation}
 \|e\|_B\leq\delta_B,\qquad
 |e(R)|\leq\frac{\delta_B}{\sqrt{\gamma h}},\qquad
 \|e\|_{L^2(W)}\leq\sqrt{C_P/\gamma}\,\delta_B.
 \label{eq:radial-boundary-output-20261105}
\end{equation}
\end{proposition}
\begin{proof}
For a smooth regular \(v\), write \(v(r)=v(R)-\int_r^R v'(s)\,ds\).
Weighted Cauchy--Schwarz gives
\[
 |v(r)-v(R)|^2\leq
 \frac1{p_-}\left(\frac1r-\frac1R\right)
              \int_0^R P(v')^2\,ds.
\]
The apparent singularity at zero is integrable against \(r^2dr\).
Since \(\int_0^R(r-r^2/R)\,dr=R^2/6\), the triangle inequality in
\(L^2(Wdr)\) yields
\[
 \|v\|_{L^2(W)}
 \leq\sqrt{\frac{w_+R^3}{3h}}\,\sqrt h\,|v(R)|
   +\sqrt{\frac{w_+R^2}{6p_-}}
                    \left(\int_0^R P(v')^2\,dr\right)^{1/2}.
\]
Cauchy--Schwarz for these two terms proves the first inequality in
Eq.~\eqref{eq:radial-boundary-coercivity-20261105}. Density extends it
to the completed energy space. The lower bound \(\kappa\geq-K\)
then proves the second inequality. Boundedness of \(\kappa\) makes
\(B\) continuous in \(E_0^{1/2}\), and the source is a continuous
functional by the first inequality. Lax--Milgram gives the asserted
weak solution.

The residual identity remains
\(B[e,v]=\int_0^R\mathcal R v\,dr+\eta v(R)\). Hence
\[
 |B[e,v]|\leq
 \left(\sqrt{C_P}\,a_R+\frac{|\eta|}{\sqrt h}\right)\sqrt{E_0[v]}
 \leq\delta_B\|v\|_B.
\]
Taking \(v=e\) proves the energy estimate, with the zero-error case
immediate. The boundary and weighted-volume estimates follow from
\(B[e,e]\geq\gamma E_0[e]\).
\end{proof}

The sufficient condition \(KC_P<1\) is not a necessary stability
criterion. Its failure means that this estimate is inconclusive.
For piecewise smooth coefficients, a discontinuity of the approximate
flux contributes an interface term to the residual functional; such a
term must be retained rather than absorbed into a smooth volume residual.
More explicitly, let \(r_j\in(0,R)\) be finitely many interfaces and
assume that \(\widetilde u\) is continuous there. Write
\(q_j=[P\widetilde u']_{r_j^-}^{r_j^+}\), with the right limit minus
the left limit. Integration by parts on each interval gives
\[
 B[e,v]=\int_0^R\mathcal R v\,dr+\eta v(R)+\sum_j q_jv(r_j).
\]
The same weighted Cauchy--Schwarz argument, now applied before radial
integration, gives
\[
 |v(r_j)|\leq C_j\sqrt{E_0[v]},\qquad
 C_j^2=\frac1h+\frac1{p_-}\left(\frac1{r_j}-\frac1R\right).
\]
Thus the bounds in Eq.~\eqref{eq:radial-boundary-output-20261105}
remain valid when \(\delta_B\) is replaced by
\begin{equation}
 \delta_{B,\mathrm{int}}=
 \frac{\sqrt{C_P}\,a_R+|\eta|/\sqrt h+\sum_j|q_j|C_j}{\sqrt\gamma}.
 \label{eq:radial-interface-residual-20261105}
\end{equation}
Here the volume residual is evaluated within the individual intervals.
A physical surface source would change the prescribed jump condition
and must be included in \(q_j\) as a jump residual. This extension
makes the interface contribution explicit for piecewise material models.

An exact example shows why the extra term is necessary. Take
\(P=W=r^2\), \(R=h=1\), \(\kappa=\mathcal F=0\), and
\(0<a<1\). The true solution is zero. Define a continuous approximation
by \(\widetilde u(r)=1\) for \(r\leq a\) and
\(\widetilde u(r)=a/r\) for \(r\geq a\). Both volume residuals and
the outer boundary residual vanish, but the interface flux jump is
\(q=-a\). Direct integration gives
\[
 E_0[\widetilde u]=a,\qquad \widetilde u(1)=a,\qquad
 C_a^2=1/a,\qquad |q|C_a=\sqrt a.
\]
Omitting the interface term would give the false error bound zero.
Including it recovers the exact energy-error norm in this example.

\subsubsection{The matter derivative at fixed conserved number}

To connect the estimate to a specified scalar branch, consider the
conditional matter model \(\varepsilon_J=\varepsilon_J(n_J)\), with
no explicit Jordan-frame scalar dependence. At \(A(0)=1\), use
\(n_J=A^{-3}n_E\), \(a=\partial_x\log A\),
\(\beta=\partial_xa\), and the causal barotropic sound-speed ratio
\(c_s^2=dp_J/d\varepsilon_J\). The trace source is
\(\mathcal J=A^4a(\varepsilon_J-3p_J)\).
Holding \(n_E\) fixed gives
\(\partial_xn_J=-3an_J\), while the isentropic first law gives
\(n_J\varepsilon_{J,n_J}=\varepsilon_J+p_J\) and
\(n_Jp_{J,n_J}=c_s^2(\varepsilon_J+p_J)\). Therefore
\begin{align}
 \chi_0:=\left.\partial_x\mathcal J\right|_{n_E,x=0}
 &=(\beta_0+4a_0^2)(\varepsilon_J-3p_J)
       -3a_0^2(1-3c_s^2)(\varepsilon_J+p_J)\notag\\
 &=\beta_0(\varepsilon_J-3p_J)
       +a_0^2\{\varepsilon_J-15p_J+9c_s^2(\varepsilon_J+p_J)\}.
 \label{eq:fixed-number-susceptibility-20261105}
\end{align}
Holding \(n_J\) fixed instead would omit the second term in the first
line and would describe a different perturbation. For the common-weight
conformal branch, \(\beta_0=-a_0^2(1-3a_0^2)\) is inserted at this
stage; it is not replaced by zero. Explicit scalar dependence of nuclear
or binding energies would add further derivatives. The displayed formula
does not determine those additional physical responses.

For a fixed GR background with nonnegative density and pressure and
\(0\leq c_s^2\leq1\), a useful conservative bound is
\[
 |\chi_0|\leq |\beta_0|(\varepsilon_J+3p_J)
                   +a_0^2(10\varepsilon_J+24p_J).
\]
If density and pressure decrease outwards, their central values bound
the right-hand side. With \(\kappa=\mu_\varphi^2+4\pi\chi_0\)
and \(\mu_\varphi^2\geq0\), this supplies an explicit \(K\).
This frozen-density operator is one component of the stellar response;
eliminating fluid and metric perturbations changes the full operator.

\subsubsection{A computable exterior bound and numerical illustrations}

For a GR star in geometrized units, let \(M\) and \(R\) be its mass
and radius, and let \(h_c\) be its central fluid enthalpy. If
\(f_-=1-8\pi\varepsilon_cR^2/3>0\), monotonicity of the density
implies \(f(r)\geq f_-\). Hydrostatic balance gives
\(N_c=N_Re^{-h_c}\), where \(N_R=\sqrt{1-2M/R}\). Consequently
one may take
\[
 p_-=N_c\sqrt{f_-},\qquad w_+=N_R/\sqrt{f_-}.
\]
In the massless Schwarzschild exterior the decaying static solution is
proportional to \(\log(1-2M/r)\), so its boundary coefficient is
\(h_0=-2M/\log(1-2M/R)>0\). Adding a nonnegative exterior mass
potential increases the minimum exterior energy for a fixed surface
value, and hence its boundary coefficient is at least \(h_0\).
Using \(h_0\) in \(C_P\) is therefore conservative. This comparison
does not set the physical mass of a nonzero-coupling common-weight branch
to zero.

For numerical GR stars of mass \(1.4661M_\odot\), the retained SLy
and AP4 EOS approximations give \(C_P\simeq370.94\) and
\(269.53\,\mathrm{km}^2\), respectively. At \(a_0=10^{-3}\) and
the common-weight value of \(\beta_0\), the resulting margins
\(1-KC_P\) are approximately \(0.9999443\) and \(0.9999583\).
These values illustrate the size of the sufficient margin under the
stated matter assumptions. The background integrations have not been
enclosed by interval arithmetic, so the displayed decimal margins are
numerical illustrations of the analytic estimate, not validated error
bounds for observed stars or a proof of coupled stellar stability.

An exact rational calculation tests the residual estimate without that
background uncertainty. On \(0<r<1\), take \(P=W=r^2\), \(h=1\),
\(\mathcal F=-3r^2\), and \(\kappa=-s\). Then \(C_P=1/2\) and
\(\gamma=1-s/2>0\) for \(0\leq s<2\). The exact solution is
\begin{equation}
 u_s(r)=\frac3s\left[1-
          \frac{\sin(\sqrt{s}\,r)}{\sqrt{s}\,r\cos\sqrt{s}}\right]
 \quad(s>0),\qquad u_0(r)=\frac{r^2-3}{2}.
 \label{eq:negative-potential-example-20261105}
\end{equation}
The central quotient has its continuous value. Direct differentiation
verifies the equation and \(u_s'(1)+u_s(1)=0\). The first homogeneous
zero mode actually occurs at \(s=\pi^2/4\); the sufficient threshold
\(s<2\) is deliberately conservative.

For \(\widetilde u=\sum_i c_i r^{2i}\), the Galerkin matrix and
right-hand side are
\[
 M_{ij}=\frac{4ij}{2i+2j+1}-\frac{s}{2i+2j+3}+1,
 \qquad f_i=-\frac3{2i+3}.
\]
At rational \(s\), solving this finite system and integrating the
polynomial residual use exact rational arithmetic. In this normalization,
the surface estimate is bounded above by the square root of
\(\{a_R^2+2\eta^2\}/\gamma^2\); the square root is rounded upwards
using integer inequalities. This calculation includes the zero-potential
case and negative potentials, for which the earlier \(1/\kappa_0\)
estimate is unavailable.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{radial_coercivity_certificate_20261105.pdf}
\caption{Synthetic prescribed-source response with a negative interior
potential and a positive exterior boundary term. Left: exact profiles.
Right: upper bounds on the surface error from exact rational residuals.
The zero-potential polynomial solution is exact and has zero residual.
No experimental data are represented by these curves.}
\label{fig:radial-coercivity-certificate-20261105}
\end{figure}

\subsection{A controlled frequency band with an outgoing exterior}
\label{subsec:radial-frequency-20261117}

A static charge describes the response to a source that does not change
with time. Radiation requires a further ingredient: the field must carry
energy away from an oscillating source. We now include this boundary
condition in an explicitly solvable radial setting. It provides a first
frequency-dependent extension of the preceding estimate, with the source
and the background still specified independently.

Use units with $c=1$ and a canonical real scalar with time dependence
$\operatorname{Re}(u(r)e^{-i\omega t})$, where $\omega\geq0$.
Let $R>0$, $\mu\geq0$, and let $\chi$ be a bounded real susceptibility
on $(0,R)$. The radial source equation and its vacuum exterior are
\begin{equation}
 \begin{gathered}
 -(r^2u')'+r^2(\mu^2+\chi-\omega^2)u=r^2f,\\
 u_{\rm ext}(r)=\frac Rr u(R)e^{ik(r-R)},\quad
 k=\sqrt{\omega^2-\mu^2}.
 \end{gathered}
 \label{eq:rf17-equation}
\end{equation}
Choose the square root with nonnegative real and imaginary parts. Above
threshold $\omega>\mu$, this is an outgoing wave; below threshold it
decays exponentially. At threshold it is the continuous $1/r$ limit.
Continuity of the field and its radial derivative gives
\begin{equation}
 u'(R)+(R^{-1}-ik)u(R)=0.
 \label{eq:rf17-outgoing-robin}
\end{equation}
We impose the regular central condition and initially exclude surface
sources. The quantities $\omega$ and $\mu$ have inverse-length units,
while $\chi$ has inverse-length-squared units.

For complex radial functions set
\begin{equation}
 \begin{gathered}
 E_0[v]=\int_0^R r^2|v'|^2\,\dd r+R|v(R)|^2,
       \qquad C_P=R^2/2,\\
 \begin{aligned}
 a_\omega(u,v)&=\int_0^R r^2\{u'\overline{v'}+
           (\mu^2+\chi-\omega^2)u\overline v\}\,\dd r
           \\
           &\quad +(R-ikR^2)u(R)\overline{v(R)}.
 \end{aligned}
 \end{gathered}
 \label{eq:rf17-form}
\end{equation}
The space is the complex completion of smooth regular radial functions
in the norm $E_0^{1/2}$. The preceding weighted Poincare argument, applied
to real and imaginary parts, gives
$\|v\|_{L^2(r^2\dd r)}^2\leq C_PE_0[v]$.

\begin{proposition}[Frequency-dependent source and residual estimates]
\label{prop:rf17-frequency-bound}
Suppose $\mu^2+\chi\geq-K$ almost everywhere, with $K\geq0$, and
\begin{equation}
 \gamma_\omega:=1-(K+\omega^2)C_P>0.
 \label{eq:rf17-margin}
\end{equation}
For $f\in L^2((0,R),r^2\dd r)$ there is a unique weak solution of
\eqref{eq:rf17-equation}--\eqref{eq:rf17-outgoing-robin}. It satisfies
\begin{equation}
 E_0[u]^{1/2}\leq\frac{\sqrt{C_P}}{\gamma_\omega}\|f\|_{L^2(r^2\dd r)},
 \qquad |u(R)|\leq\frac{\sqrt{C_P/R}}{\gamma_\omega}
                                  \|f\|_{L^2(r^2\dd r)}.
 \label{eq:rf17-source-bound}
\end{equation}
For a continuous, piecewise smooth regular approximation $\widetilde u$,
define the volume and boundary residuals by
\begin{align}
 \mathcal R&=r^2f+(r^2\widetilde u')'
                  -r^2(\mu^2+\chi-\omega^2)\widetilde u,\notag\\
 \eta_R&=-\{R^2\widetilde u'(R)+(R-ikR^2)\widetilde u(R)\},
 \qquad a_R=\left(\int_0^R|\mathcal R|^2/r^2\,\dd r\right)^{1/2}.
 \label{eq:rf17-residuals}
\end{align}
Assume this norm is finite. At each interior interface $r_j>0$ retain
the flux jump $q_j=[r^2\widetilde u']_{r_j^-}^{r_j^+}$; if there are no
jumps the following sum is zero. Then $e=u-\widetilde u$ obeys
\begin{equation}
 E_0[e]^{1/2}\leq\frac{\sqrt{C_P}a_R+|\eta_R|/\sqrt R+
                            \sum_j|q_j|/\sqrt{r_j}}{\gamma_\omega},
 \qquad |e(R)|\leq E_0[e]^{1/2}/\sqrt R.
 \label{eq:rf17-error-bound}
\end{equation}
\end{proposition}
\begin{proof}
For the chosen square root, $\operatorname{Re}(-ik)=\operatorname{Im}k
\geq0$. Thus the exterior contributes at least $R|v(R)|^2$ to the
real part of the form. The potential bound and Poincare inequality give
\[
 \operatorname{Re}a_\omega(v,v)\geq E_0[v]-(K+\omega^2)
           \|v\|_{L^2(r^2\dd r)}^2\geq\gamma_\omega E_0[v].
\]
Boundedness of $\chi$ and continuity of the surface trace make
$a_\omega$ a continuous sesquilinear form on this Hilbert space.
The source functional is continuous, with norm at most
$\sqrt{C_P}\|f\|_{L^2(r^2\dd r)}$. The complex Lax--Milgram theorem
therefore gives existence and uniqueness. Testing with $u$, taking real
parts and dividing by $E_0[u]^{1/2}$ when it is nonzero proves
\eqref{eq:rf17-source-bound}; the zero case is immediate.

Integration by parts on the smooth material intervals yields
\[
 a_\omega(e,v)=\int_0^R\mathcal R\overline v\,\dd r
       +\eta_R\overline{v(R)}+\sum_jq_j\overline{v(r_j)}.
\]
The central flux term vanishes by regularity. The trace estimate from
the preceding subsection becomes $|v(r_j)|\leq E_0[v]^{1/2}/\sqrt{r_j}$,
because $h=R$ and $p_-=1$. Weighted Cauchy--Schwarz now bounds the
absolute value of this functional by the numerator of
\eqref{eq:rf17-error-bound} times $E_0[v]^{1/2}$. Set $v=e$ and use
coercivity. A physical surface source changes the required jump and
must be subtracted in the definition of the corresponding jump residual.
\end{proof}

The condition $\gamma_\omega>0$ defines a sufficient band, not the
exact resonance boundary. Losing this estimate is not evidence for an
instability. Its gain is a calculable response bound uniform on any
closed frequency interval with a positive minimum margin.
If $f=a_0 f_0$ with $f_0$ fixed independently of $a_0$, the surface
bound is explicitly proportional to $|a_0|$ for a fixed operator on
such an interval. If the operator itself varies with $a_0$, the same
statement across that family requires a common positive lower bound on
$\gamma_\omega$ and a uniform upper bound on $\|f_0\|_{L^2(r^2\dd r)}$.
This identifies the constant in a linear source estimate for the stated
problem. Nuclear response, curved backgrounds, and coupled metric and
fluid perturbations require further matching.

The radiated energy also follows from the same normalization. For a
canonical scalar the outward energy flux density is
$-\partial_t\varphi\,\partial_r\varphi$. Time averaging the real
harmonic field gives $(\omega/2)\operatorname{Im}(u'\overline u)$.
Consequently the outgoing power is
\begin{equation}
 \overline{\mathcal P}_{\rm out}=2\pi R^2\omega k|u(R)|^2
 \quad(\omega>\mu),\qquad
 \overline{\mathcal P}_{\rm out}=0\quad(0\leq\omega\leq\mu).
 \label{eq:rf17-power}
\end{equation}
The evanescent solution has zero averaged outward power despite a
nonzero near field. This monopole calculation has angular momentum
$l=0$; it does not supply the $l=1$ dipole response of a binary system.

\paragraph{An explicit approximation with a checkable error.}
For $R=1$, constant $z=\mu^2+\chi-\omega^2<0$ and $f=1$, set
$s=\sqrt{-z}$, $H(r)=\sin(sr)/(sr)$ and $h_\omega=1-ik$.
Whenever the denominator is nonzero the exact solution is
\begin{equation}
 u(r)=z^{-1}+A H(r),\qquad
 A=-\frac{h_\omega}{z\{H'(1)+h_\omega H(1)\}}.
 \label{eq:rf17-exact}
\end{equation}
The continuous central value of $H$ is one. Substitution verifies the
equation and the boundary condition. For
$u_N=\sum_{j=0}^Nc_jr^{2j}$, Galerkin testing gives
\begin{equation}
 \sum_{j=0}^N M_{ij}c_j=\frac1{2i+3},\qquad
 M_{ij}=\frac{4ij}{2i+2j+1}+\frac z{2i+2j+3}+h_\omega,
 \quad 0\leq i\leq N.
 \label{eq:rf17-galerkin}
\end{equation}
Thus $N$ is the basis order and $2N$ the polynomial degree.
All residual integrals involve explicit polynomials.

In this constant-source example the surface error converges unusually
fast. Let $b_\omega$ be the complex symmetric bilinear form obtained
from $a_\omega$ by removing the conjugations. Since the approximation
space is invariant under conjugation, Galerkin orthogonality gives
$b_\omega(e,u_N)=b_\omega(e,1)=0$. The exact equation gives
$b_\omega(u,e)=\int_0^1r^2e\,\dd r$. Symmetry therefore yields
$b_\omega(e,e)=\int_0^1r^2e\,\dd r$, while testing with one yields
$z\int_0^1r^2e\,\dd r+h_\omega e(1)=0$. Hence
\begin{equation}
 h_\omega e(1)=-z b_\omega(e,e).
 \label{eq:rf17-superconvergence}
\end{equation}
The surface error is quadratic in the energy error for this special
problem. This fact explains why double-precision surface differences
can reach roundoff before the interior approximation does. The numerical
comparison below therefore reports the energy error and uses
80-decimal-digit arithmetic for the small-error comparison.

\subsection{An exactly solvable radial example and rational error bounds}

Consider a declared flat-background example with radius \(R\), constant
source density \(\rho\), \(M=4\pi\rho R^3/3\), and
\(J_0=a_0\rho\). Neglect metric and fluid backreaction. For
\(z=\mu_\varphi R>0\) the regular interior and decaying exterior are
\begin{equation}
 \begin{aligned}
 u_{\rm in}(r)&=\frac{4\pi a_0\rho}{\mu_\varphi^2}
 \left[(1+z)e^{-z}\frac{\sinh(\mu_\varphi r)}{\mu_\varphi r}-1\right],\\
 u_{\rm out}(r)&=-\frac{a_0M}{r}\,\mathcal Y(z)e^{-\mu_\varphi r},
 \qquad
 \mathcal Y(z)=\frac{3(z\cosh z-\sinh z)}{z^3}.
 \end{aligned}
 \label{eq:cwe-uniform-source}
\end{equation}
The ratio \(\sinh(\mu_\varphi r)/(\mu_\varphi r)\) takes its
continuous value one at the centre. Substitution verifies the interior
equation \((r^2u')'-\mu_\varphi^2r^2u=4\pi a_0\rho r^2\).
Matching \(u\) and \(u'\) at \(R\) fixes both constants. The
small-mass limit gives \(\mathcal Y(0)=1\). The physical surface
amplitude contains \(e^{-z}\mathcal Y(z)\), not just
\(\mathcal Y(z)\); for large \(z\) it is
\(3(1-1/z)/(2z^2)+O(e^{-2z}/z^2)\).
This is finite-source attenuation, without a nonlinear screening model.

For nonzero source amplitude, use \(r/R\) and
\(u/(a_0M/R)\) as dimensionless variables, and drop the bars.
This normalizes a linear response; it does not set the physical
common-weight coupling to one. Then
\(\mathcal F=-3r^2\), \(P=W=r^2\),
\(\kappa_0=z^2\), and \(h=1+z\), with
\(z=\mu_\varphi R\).
For \(\widetilde u=\sum_{i=0}^{d/2}c_i r^{2i}\), exact Galerkin
integration gives
\begin{equation}
 \sum_j\left[\frac{4ij}{2i+2j+1}
       +\frac{z^2}{2i+2j+3}+h\right]c_j
       =-\frac3{2i+3}.
 \label{eq:cwe-rational-Galerkin}
\end{equation}
At rational mass, every coefficient, residual integral and squared bound
in \eqref{eq:cwe-computable-residual} is rational. Upper square roots
can therefore be bounded with integer arithmetic before displaying
rounded decimal values. Table~\ref{tab:cwe-radial-certificate} gives
degree-twelve results. The much smaller direct errors show why an error
estimate and a floating-point comparison answer different questions.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrr}
\toprule
\(\mu_\varphi R\) & Exact surface field & Surface-error bound
  & Direct surface error\\
\midrule
0.1 & \(-0.905742578670067\) & \(1.368\times10^{-24}\)
    & \(2.05\times10^{-56}\)\\
1 & \(-0.406005849709838\) & \(7.651\times10^{-14}\)
    & \(6.37\times10^{-31}\)\\
10 & \(-0.013500000034009\) & \(1.285\times10^{-5}\)
    & \(1.37\times10^{-10}\)\\
\bottomrule
\end{tabular}
\caption{Dimensionless uniform-source model outputs. The surface-error
bounds are rounded upward from exact rational residual bounds. Direct
errors use a separate 70-digit evaluation of
\eqref{eq:cwe-uniform-source}; they are numerical comparisons. No
stellar EOS, observed charge or orbital-frequency response is inferred
from this example.}
\label{tab:cwe-radial-certificate}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{radial_response_certificate_20261024.pdf}
\caption{The declared radial example. Left: analytic scalar profiles
(lines) and degree-twelve polynomial approximations (markers). Right:
certified surface-error bounds versus polynomial degree. The background
and source are prescribed; these are synthetic calculations.}
\label{fig:cwe-radial-certificate}
\end{figure}

\subsection{A source-conditioned circular-dipole envelope}

Restore physical units and write
\(\mu_\varphi=m_\varphi c/\hbar\). Let \(C>0\) be the fixed
leading circular orbital coefficient, including its chosen mass and
tensor-gravity convention. Suppose that a stable, adiabatic,
point-source reduction supplies a uniform bound
\begin{equation}
 |a_A-a_B|\le B|a_0|,
 \qquad
 S:=|\dot P_b^{\rm dip}|=
 C(a_A-a_B)^2
 \left[1-\left(\frac{\mu_\varphi c}{\Omega_b}\right)^2
 \right]_+^{3/2}.
 \label{eq:cwe-dipole-assumptions}
\end{equation}
Here \([v]_+=\max(v,0)\). The coefficient \(B\) bounds the
effective response difference on the entire parameter set being tested;
it is not automatically the elementary coupling or a static massless
charge. The exponent \(3/2\) is the leading dipole phase-space
factor for the propagating linear massive mode. Below threshold that
harmonic is evanescent. This is not the universal exponential rule
\(e^{-m/\Omega_b}\), and it does not close higher harmonics of an
eccentric orbit.

\begin{proposition}[A conditional radiation envelope]
\label{prop:cwe-radiation-envelope}
Assume \eqref{eq:cwe-dipole-assumptions}, the original minimal
common-weight mass relation with \(m_\sigma^2\ge0\), and a finite
\(\ell>0\). Define
\(a_* =\ell\Omega_b/(\sqrt6c)\). Then
\begin{equation}
 S\le\mathfrak c\,CB^2a_*^2,\qquad
 \mathfrak c=\frac25\left(\frac35\right)^{3/2}
              =0.185903200617956\ldots .
 \label{eq:cwe-radiation-envelope}
\end{equation}
If additionally \(\ell k_*\le\epsilon\), then
\begin{equation}
 S\le\frac{\mathfrak c\,CB^2\epsilon^2\Omega_b^2}
                      {6c^2k_*^2}.
 \label{eq:cwe-EFT-radiation-envelope}
\end{equation}
The shape constant is optimal on \(0\le t\le1\); equality for a
physical source additionally requires saturation of the assumed mass
and charge bounds and access to the maximizing coupling.
\end{proposition}
\begin{proof}
The mass relation gives
\(\mu_\varphi\ell\ge\sqrt6|a_0|\). Since the propagation factor
decreases with nonnegative mass,
\[
 S\le CB^2a_0^2[1-(a_0/a_*)^2]_+^{3/2}.
\]
For \(|a_0|\ge a_*\) the bound is zero. Otherwise set
\(t=(a_0/a_*)^2\). Dividing by \(CB^2a_*^2\) leaves
\(f(t)=t(1-t)^{3/2}\). Its derivative is
\begin{equation}
 f'(t)=\sqrt{1-t}\left(1-\frac52t\right),
 \qquad f(0)=f(1)=0.
 \label{eq:cwe-envelope-optimum}
\end{equation}
It is positive before \(t=2/5\) and negative afterwards, proving
\eqref{eq:cwe-radiation-envelope}. The scale condition then bounds
\(a_*\) and gives \eqref{eq:cwe-EFT-radiation-envelope}.
\end{proof}

The maximum also has an algebraic proof. Put
\(s=\sqrt{3/5}\) and \(r=\sqrt{1-t}/s\ge0\). Then
\(f(t)=s^3r^3(1-3r^2/5)\) and
\begin{equation}
 \mathfrak c-f(t)
 =\frac{s^3}{5}(r-1)^2(3r^3+6r^2+4r+2)\ge0.
 \label{eq:cwe-envelope-square-factor}
\end{equation}
This isolates the exact polynomial inequality from the square-root
change of variable and the physical source assumptions.

The proof isolates the physical input that remains necessary. Without a
justified uniform \(B\), the mass relation alone is not an observational
exclusion. Near a scalar mode or a composition transition the linear
response bound may fail. A static coercivity bound can help establish a
static response estimate, but a radiating binary additionally needs
frequency-dependent source matching. If \(C\), source masses or
response coefficients vary in a parameter comparison, they must be
bounded or propagated on that same set. An eccentric calculation must
treat the individual harmonic thresholds and their source amplitudes.

\subsection{An elementary static-force envelope and its calibration}
\label{subsec:elementary-force-20261117}

The common mass--coupling relation also constrains a simpler observable
than binary radiation: the static force between two ideal weak sources.
This calculation isolates the role of the common matching length before
composition, finite size, and nonlinear stellar response are introduced.
Let $\mu=\mu_\varphi$ be the physical inverse range and put
$\alpha=\alpha_\varphi=a_0^2$. For the stable minimal branch,
\begin{equation}
 0\leq\alpha<\frac13,\qquad 6\alpha\leq\mu^2\ell^2.
 \label{eq:ef17-branch}
\end{equation}
Assume a canonically normalized scalar, linear weak fields, unscreened
point sources, and scalar-independent elementary Jordan masses. With
$G_*$ denoting the tensor Newton constant, the matched potential is
\begin{equation}
 V(r)=-\frac{G_*m_1m_2}{r}(1+\alpha e^{-\mu r}),\qquad
 \frac{|F_\varphi(r)|}{G_*m_1m_2/r^2}
       =\alpha(1+\mu r)e^{-\mu r}.
 \label{eq:ef17-force}
\end{equation}
The second formula follows by differentiating $e^{-\mu r}/r$; omitting
the factor $1+\mu r$ would confuse a potential ratio with a force ratio.

\begin{proposition}[Point-source force bound]
\label{prop:ef17-force-bound}
Under these hypotheses, for $r>0$,
\begin{equation}
 \begin{gathered}
 \frac{|F_\varphi(r)|}{G_*m_1m_2/r^2}
 \leq C_*\left(\frac\ell r\right)^2,\\
 C_*:=\frac{(1+\sqrt3)^2(2+\sqrt3)e^{-(1+\sqrt3)}}6
       =0.3021755006588408\ldots.
 \end{gathered}
 \label{eq:ef17-envelope}
\end{equation}
\end{proposition}
\begin{proof}
Set $x=\mu r$. Inequality \eqref{eq:ef17-branch} bounds the force
ratio by $(\ell/r)^2x^2(1+x)e^{-x}/6$. The derivative of its
$x$-dependent factor $x^2(1+x)e^{-x}/6$ is
$x(2+2x-x^2)e^{-x}/6$. On $x\geq0$ this
factor increases up to $x=1+\sqrt3$ and then decreases to zero.
Substitution gives the result. At $\mu=0$ the branch relation forces
$\alpha=0$, so the endpoint is included.
\end{proof}

This bound is relative to the tensor force. A measured Newton constant
need not have that normalization. To see the distinction exactly, suppose
an ideal calibration uses a separation $r_c$ and define
$f_0(x)=(1+x)e^{-x}$ and $G_{\rm cal}=G_*[1+\alpha f_0(\mu r_c)]$.
The fractional force excess relative to that calibration is
\begin{equation}
 \frac{|F_{\rm tot}(r)|}{G_{\rm cal}m_1m_2/r^2}-1
 =\frac{\alpha\{f_0(\mu r)-f_0(\mu r_c)\}}
             {1+\alpha f_0(\mu r_c)}.
 \label{eq:ef17-calibration}
\end{equation}
Its absolute value does not generally satisfy
\eqref{eq:ef17-envelope}: for fixed $\mu>0$ and $\alpha>0$, the right-hand side
of \eqref{eq:ef17-calibration} tends to a nonzero negative constant
as $r\to\infty$, whereas $(\ell/r)^2$ tends to zero.
Experimental comparison must therefore retain the calibration map.

For completeness, the two algebraic bounds on $\alpha$ can be combined
without losing their shared dependence on $\mu$. With $s=\ell/r>0$
and $x_*=1+\sqrt3$, the supremum over those two bounds alone is
\begin{equation}
 \sup_{x\geq0}\min\{s^2x^2/6,1/3\}(1+x)e^{-x}
 =\begin{cases}
 C_*s^2,&s\leq\sqrt2/x_*,\\
 (1+\sqrt2/s)e^{-\sqrt2/s}/3,&s>\sqrt2/x_*.
 \end{cases}
 \label{eq:ef17-joint-cap}
\end{equation}
Indeed the cap changes branch at $x=\sqrt2/s$; before that point
the uncapped factor rises until $x_*$, while beyond the cap
$f_0'(x)=-xe^{-x}\leq0$. The strict inequality $\alpha<1/3$
can make the displayed value a supremum rather than an attained maximum.
Additional restrictions of the mother branch may lower it further.

If the mass is restricted by $\mu\ell\leq\varepsilon<\sqrt2$,
the same proof instead uses $x_E=\min\{x_*,\varepsilon r/\ell\}$
and gives $s^2x_E^2(1+x_E)e^{-x_E}/6$. A low-energy interpretation
also requires the exchanged momenta and separation to lie in its
controlled regime. Neither the mass restriction alone nor the static
force bound controls omitted higher-order interactions. Composite
charges, screening, source geometry and detector calibration must be
computed before this result becomes an experimental exclusion statement.

\subsection{An illustrative common-scale calculation}

To assess scale rather than claim a nuclear prediction, retain the
previous GR trace responses and orbital coefficients. For each fixed
EOS use one cap for all three binaries,
\begin{equation}
 \ell_{\max}=0.1\min_j R_{{\rm NS},j},\qquad
 B_j=|C_{{\rm NS},j}^{\rm tr}-C_{{\rm WD},j}^{\rm tr}|.
 \label{eq:cwe-trace-design}
\end{equation}
This gives \(\ell_{\max}=1054.4184\,\mathrm m\) for SLy and
\(1084.2243\,\mathrm m\) for AP4. The radius cap is an illustrative
derivative-scale choice, not a uniform bound on all stellar EFT
remainders. Likewise, the trace coefficients define a static linear
scenario rather than a bound on the missing massive composite response.
The historical J0348 mass inputs are retained to avoid substituting its
new decay-derived mass. For the very weakly eccentric J2222 system, the
retained leading coefficient is used as a near-circular approximation;
no complete massive eccentric harmonic sum is evaluated.

\begin{table}[htbp]
\centering\small
\begin{tabular}{llrrr}
\toprule
System & EOS & \(a_*\) & Envelope for \(S\) & Envelope / \(\sigma_j\)\\
\midrule
J1738 & SLy & \(2.9431\times10^{-10}\) & \(2.0962\times10^{-30}\)
        & \(5.6654\times10^{-16}\)\\
J1738 & AP4 & \(3.0263\times10^{-10}\) & \(2.3504\times10^{-30}\)
        & \(6.3525\times10^{-16}\)\\
J0348, historical & SLy & \(1.0195\times10^{-9}\) & \(2.9629\times10^{-28}\)
        & \(6.3959\times10^{-15}\)\\
J0348, historical & AP4 & \(1.0483\times10^{-9}\) & \(2.6525\times10^{-28}\)
        & \(5.7256\times10^{-15}\)\\
J2222 & SLy & \(4.2694\times10^{-11}\) & \(6.0678\times10^{-32}\)
        & \(7.9840\times10^{-18}\)\\
J2222 & AP4 & \(4.3901\times10^{-11}\) & \(6.3424\times10^{-32}\)
        & \(8.3453\times10^{-18}\)\\
\bottomrule
\end{tabular}
\caption{Synthetic trace-response envelopes using the published summary
uncertainties \(\sigma_j\). Each entry maximizes its own circular
dipole shape over the common-weight mass boundary; these separate
maxima need not occur at the same \(a_0\). They are not measured
signals, fitted source charges, or limits on arbitrary scalar models.}
\label{tab:cwe-signal-envelope}
\end{table}

One common \(a_0\) must be used when combining sources. Under the
previous diagonal Gaussian summary convention define
\(D(a_0)^2=\sum_j[S_j(a_0)/\sigma_j]^2\). The individual analytic
envelopes imply
\begin{equation}
 D(a_0)\le
 \begin{cases}
 6.421\times10^{-15},&\text{SLy},\\
 5.761\times10^{-15},&\text{AP4},
 \end{cases}
 \label{eq:cwe-joint-envelope}
\end{equation}
where the displayed bounds round upward. A numerical one-parameter
search on the mass-boundary scenario gives maxima approximately
\(6.39586\times10^{-15}\) and \(5.72563\times10^{-15}\),
at \(|a_0|=6.44779\times10^{-10}\) and
\(6.63005\times10^{-10}\), respectively. Agreement with a
10001-point grid is a numerical comparison; the analytic bound in
\eqref{eq:cwe-joint-envelope} does not depend on that search being
globally optimal. Published nuisance covariances are not reconstructed
by this diagonal illustration.

For the SLy J0348 example, an envelope as large as one quoted summary
standard deviation would require \(B\) at least approximately
\(8.30\times10^6\), rather than the retained trace value
\(0.6636\). Such an amplification cannot be assumed while continuing
to use an unmodified stable linear stellar model. The calculation
therefore gives a precise reason why the earlier massless benchmark
separation \(D\simeq0.054\) must not be attributed to the unaltered
minimal common-weight branch. It does not exclude additional matched
potentials, matter responses or interactions, whose restrictions and
observables must instead be derived separately.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{conditional_feasibility_envelope_20261024.pdf}
\caption{Left: the exact competition between coupling growth and closure
of the leading circular radiation channel. Right: the illustrative
trace-response envelopes relative to the published summary errors.
The two panels describe the stated conditional model and scale choice;
they do not constitute a fifth-force detection or a universal exclusion.}
\label{fig:cwe-signal-envelope}
\end{figure}

A useful next physical test must therefore do more than improve the ODE
tolerance. It must determine or bound the same scalar-dependent matter
responses, establish a stable source transfer at the relevant frequency,
and use a channel with sufficient sensitivity on the allowed parameter
set. Changing the potential or matter theory is a different declared
branch; refitting a separate charge to every target would remove the
cross-source restriction that makes the test informative.

\section{Identifiability and eccentric-orbit radiation in the shared scalar branch}
\label{sec:stellar-identifiability-eccentric-20261028}

The stellar calculation above supplies a response map, but a response map is
not identifiable merely because it can be evaluated.  This section makes the
calibration--prediction distinction explicit and then treats the finite mass
threshold for an eccentric orbit.  Both calculations use the same declared
normalization as the preceding stellar and pulsar sections.  The numerical
values are conditional diagnostics based on the archived response kernels and
the published timing-summary scales; they are not a fit to the complete timing
likelihood.

\subsection{A local no-refit test for the stellar response}

Let the two calibrated response coefficients be collected in
\(\theta=(\theta_1,\theta_2)^T\), and let an additional matter derivative
\(d_3\) enter the three source charges through
\begin{equation}
 q_i(\theta,d_3)=B_i\theta+d_3z_i,
 \qquad i=1,2,3,
 \label{eq:stellar-shared-response-map-20261028}
\end{equation}
where \(B_i\) is a row of the archived response matrix and \(z_i\) is the
declared common-source response.  The leading dipole diagnostic has the form
\(s_i=-K_iq_i^2\), with \(K_i>0\) fixed by the orbital summary.  Its exact
local Jacobian is therefore
\begin{equation}
 D_{ij}:=\frac{\partial s_i}{\partial\theta_j}
       =-2K_iq_iB_{ij}.
 \label{eq:stellar-squared-signal-jacobian-20261028}
\end{equation}
This derivative exposes two distinct sources of non-identifiability.  First,
if \(q_i=0\), the squared observable has zero first derivative even when the
underlying charge map has full rank.  Second, a near-dependent pair of rows of
the calibration map amplifies coefficient errors.  The relevant condition
number is that of the weighted two-row Jacobian, not merely the determinant of
the unsquared charge map.

For a declared diagonal summary covariance \(\Sigma_y\), the local Fisher
diagnostic and the propagated variance of an unused third signal are
\begin{equation}
 \mathcal I=D_{12}^{T}\Sigma_y^{-1}D_{12},
 \qquad
 \operatorname{Var}_{\rm lin}(s_3)=D_3\mathcal I^{-1}D_3^T.
 \label{eq:stellar-local-fisher-20261028}
\end{equation}
The notation \(\operatorname{Var}_{\rm lin}\) emphasizes that this is a local
linearization.  It is not a posterior distribution and does not include
uncertainty in the equation of state, distances, masses, orbital nuisance
parameters or the scalar background.

For the archived synthetic point \(\theta=(10^{-3},2\times10^{-4})\),
the two calibration rows have rank two but are ill-conditioned after the
squared-signal map.  The values are shown in Table~\ref{tab:stellar-jacobian-20261028}.
The very large coefficient standard deviations obtained from the quoted
summary scales are a useful negative result: the displayed timing summaries
do not by themselves identify the two coefficients at the precision needed to
claim a parameter-free fifth-force prediction.

\begin{table}[tbp]
\centering
\caption{Local identifiability diagnostic for the archived response map.  The
input point is synthetic and the two quoted timing scales are used only as a
diagonal summary covariance.  The target interval uses
\(|d_3|\le10^{-4}\) and compensates \(\theta\) to keep the first two charges
fixed.  It is therefore a sensitivity interval, not an experimental bound.}
\label{tab:stellar-jacobian-20261028}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lrrrrr}
\hline
EOS & $\kappa(D_{12})$ & $\operatorname{sd}(\theta_1)$
 & $\operatorname{sd}(\theta_2)$ & $\operatorname{sd}_{\rm lin}(s_3)$
 & $s_3(d_3\text{-interval})$ \\
\hline
SLy & $7.5191\times10^{2}$ & $5.2903\times10^{-1}$
 & $8.6315\times10^{-1}$ & $4.0865\times10^{-15}$
 & $[-2.3279,-2.1783]\times10^{-16}$ \\
AP4 & $5.4314\times10^{2}$ & $5.1377\times10^{-1}$
 & $8.4476\times10^{-1}$ & $4.7159\times10^{-15}$
 & $[-2.2690,-2.1721]\times10^{-16}$ \\
\hline
\end{tabular}
}%
\end{table}

The calculation also gives an exact algebraic countercheck on the no-refit
logic.  Solving \(B_{12}\,\delta\theta=-d_3z_{12}\) leaves the first two
charges unchanged, whereas the third changes by
\begin{equation}
 \delta q_3=d_3\kappa_3,\qquad
 \kappa_3=z_3-B_3B_{12}^{-1}z_{12}.
 \label{eq:stellar-null-direction-20261028}
\end{equation}
For SLy and AP4, \(\kappa_3=0.0939665\) and \(0.0613412\), respectively.
Thus a common source derivative that is invisible to the two calibration
objects changes the unused prediction.  A mother-selected prediction would
require an independent derivation or measurement of this derivative, together
with a complete likelihood for the calibration data.  The present result
establishes the identifiability condition and its failure mode; it does not
establish a fifth-force signal.

\subsection{All open harmonics of an eccentric massive scalar dipole}

The circular threshold in Eq.~\eqref{eq:pulsar-mass-threshold-20261024} is
not the threshold for an eccentric binary.  Let \(M\) be the mean anomaly,
\(E\) the eccentric anomaly, and \(e<1\) the eccentricity.  Kepler's equation
and the orbital coordinates are
\begin{equation}
 M=E-e\sin E,\qquad
 \frac{x}{a}=\cos E-e,\qquad
 \frac{y}{a}=\sqrt{1-e^2}\sin E.
 \label{eq:kepler-eccentric-coordinates-20261028}
\end{equation}
The Bessel expansions give, for \(n\ge1\),
\begin{equation}
 \frac{x}{a}=-\frac{3e}{2}+\sum_{n\ge1}A_n\cos(nM),
 \qquad
 \frac{y}{a}=\sum_{n\ge1}B_n\sin(nM),
 \label{eq:kepler-bessel-coefficients-20261028}
\end{equation}
with
\begin{equation}
 A_n=\frac{2J_n'(ne)}{n},\qquad
 B_n=\frac{2\sqrt{1-e^2}}{ne}J_n(ne).
 \label{eq:kepler-bessel-coefficients-explicit-20261028}
\end{equation}
The constant term follows directly from the time measure:
\[
 \left\langle\frac{x}{a}\right\rangle_M
 =\frac1{2\pi}\int_0^{2\pi}(\cos E-e)(1-e\cos E)\,dE
 =-\frac{3e}{2}.
\]
Its second time derivative is zero, so it does not contribute to dipole
radiation. The coefficient formulas above are used for $0<e<1$; at $e=0$
their continuous limits give $A_1=B_1=1$ and all higher coefficients zero.

Figure~\ref{fig:kepler-constant-mode-20261105} compares the Fourier
position with an independent solution of Kepler's equation.
\begin{figure}[tbp]
\centering
\includegraphics[width=0.9\linewidth]{kepler_constant_mode_20261105.pdf}
\caption{Synthetic eccentric orbit at $e=0.4$. Solving Kepler's equation
on 8192 uniform mean-anomaly nodes agrees with the corrected 100-harmonic
position series to $8.4\times10^{-16}$ in $x/a$. Replacing the constant
term $-3e/2$ by $-e/2$ produces a uniform offset $e$. The nonzero-frequency
coefficients, and hence the point-dipole radiation sum, are unchanged.}
\label{fig:kepler-constant-mode-20261105}
\end{figure}

At leading point-dipole order, the massless power in the \(n\)-th harmonic is
proportional to
\begin{equation}
 W_n(e)=\frac12n^4(A_n^2+B_n^2)
 =2n^2\left[J_n'(ne)^2+\frac{1-e^2}{e^2}J_n(ne)^2\right].
 \label{eq:eccentric-dipole-weight-20261028}
\end{equation}
The identity
\begin{equation}
 \sum_{n=1}^{\infty}W_n(e)=
 \frac{1+e^2/2}{(1-e^2)^{5/2}}
 \label{eq:eccentric-dipole-enhancement-20261028}
\end{equation}
recovers the standard eccentric enhancement and provides an internal check on
the normalization.

Write \(x_\varphi=m_\varphi c^2/(\hbar\Omega_b)\).  The \(n\)-th harmonic is
propagating only for \(n>x_\varphi\), and its leading flux factor is
\([1-(x_\varphi/n)^2]_+^{3/2}\).  The finite, explicitly computable radiation
factor is consequently
\begin{equation}
 S_N(e,x_\varphi)=
 \sum_{n=1}^{N}W_n(e)\left[1-\left(\frac{x_\varphi}{n}\right)^2\right]_+^{3/2}.
 \label{eq:eccentric-massive-radiation-sum-20261028}
\end{equation}
It multiplies the massless \emph{circular-orbit} dipole power at the same
semimajor axis, mean motion, masses, and charges. If the reference prediction
already includes the eccentric enhancement, the appropriate multiplier is
$S_N(e,x_\varphi)(1-e^2)^{5/2}/(1+e^2/2)$, with the omitted-tail error
stated below. This distinction prevents counting eccentricity twice.
A massive field can
therefore have a static Yukawa force even when the fundamental radiative
harmonic is closed, while higher harmonics remain open in an eccentric orbit.

For completeness, the truncation is controlled analytically.  If
\(\eta>0\) satisfies \(\delta=\eta-e\sinh\eta>0\), the contour estimate
\(|J_n(ne)|\le e^{-n\delta}\) and
\(|J_n'(ne)|\le\cosh(\eta)e^{-n\delta}\) imply
\begin{equation}
\begin{aligned}
 0&\le\sum_{n>N}W_n(e)\le
 C_\eta\,\frac{r^{N+1}}{1-r}
 \left[(N+1)^2+\frac{2(N+1)r}{1-r}
 +\frac{r(1+r)}{(1-r)^2}\right],\\
 C_\eta&=2\left[\cosh^2\eta+\frac{1-e^2}{e^2}\right],
 \qquad r=e^{-2\delta}.
\end{aligned}
 \label{eq:eccentric-tail-bound-20261028}
\end{equation}
The threshold factor is at most one, so the same expression bounds the
omitted massive flux.  At \(e=0.4\), \(\eta=0.5\), and \(N=100\), the bound is
\(8.16\times10^{-21}\).  The computed massless sum is
\(1.670034874255044\), agreeing with Eq.~\eqref{eq:eccentric-dipole-enhancement-20261028}
to double precision.  An independent uniform-mean-anomaly solution of
Kepler's equation and FFT quadrature agrees with every retained \(W_n\) to
\(2.3\times10^{-16}\).  Figure~\ref{fig:eccentric-harmonics-20261028}
shows the resulting threshold curve.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.85\textwidth]{massive_eccentric_harmonics_20261028.pdf}
\caption{Leading point-dipole eccentric radiation factor
\(S_{100}(0.4,x_\varphi)\) from Eq.~\eqref{eq:eccentric-massive-radiation-sum-20261028}.
The curve is a conditional harmonic calculation, not a timing measurement or
a complete scalar--tensor waveform.}
\label{fig:eccentric-harmonics-20261028}
\end{figure}

The calculation closes the harmonic bookkeeping and supplies a controlled
tail for the stated approximation.  It does not include scalarization,
screening, conservative orbital corrections, higher multipoles, finite-size
effects, or correlated timing nuisance parameters.  Those effects must be
included before the result can be used as an observational exclusion or as a
new-physics detection.

\section{A frozen-parameter public-data holdout test}
\label{sec:frozen-public-no-refit-20261029}

The preceding stellar calculation supplies a response template, but it does
not by itself determine whether the same template is compatible with more
than one binary.  We therefore separate calibration from evaluation.  The
published residual summary for PSR J1738+0333 is used once to set a one-sided
envelope for one global amplitude.  The resulting amplitude is then carried
unchanged to PSR J0348+0432 and PSR J2222--0137.  No target charge, equation
of state, or coupling is re-fitted.  This is a retrospective holdout test of
the declared effective branch; it is not a new pulse-arrival-time analysis.

\subsection{Frozen response map}

Fix one of the two EOS choices, SLy or AP4, and let
\(a_{0,{\rm ref}}^{\rm DEF}=10^{-3}\) denote the illustrative coupling used
in the stellar solve of Section~\ref{sec:stellar-common-20261024}.  In the
linear weak-coupling regime write the common amplitude as
\(\rho=a_0/a_{0,{\rm ref}}\).  The already computed charge differences obey
\begin{equation}
 \Delta\alpha_i(\rho)=\rho\,\Delta\alpha_i^{(0)},
 \qquad
 B_i(\rho):=C_i\{\Delta\alpha_i(\rho)\}^2
       =\rho^2 B_i^{(0)},
 \label{eq:frozen-no-refit-response-map}
\end{equation}
where \(B_i\) is the positive magnitude of the leading dipole contribution
\(-\dot P_{b,i}^{\rm dip}\).  The canonical and DEF conventions give the same
\(B_i^{(0)}\): \(C_i^{\rm can}=2C_i^{\rm DEF}\) and
\(\Delta\alpha_i^{\rm DEF}=\sqrt{2}\Delta\alpha_i^{\rm can}\).
Consequently, the ratio
\begin{equation}
 R_{j1}:=\frac{B_j^{(0)}}{B_1^{(0)}}
 \label{eq:frozen-no-refit-ratio}
\end{equation}
is independent of the amplitude that is calibrated from the first system.

For a residual summary \(Y_i=-B_i+\epsilon_i\), with the Gaussian
approximation used in Proposition~\ref{prop:pulsar-upper-20261024}, the
J1738+0333 upper endpoint is
\begin{equation}
 U_1=\max\{0,z_{0.95}\sigma_1-y_1\}
   =4.0859584197\times10^{-15},
 \qquad z_{0.95}=1.64485362695 .
 \label{eq:frozen-no-refit-calibrator-bound}
\end{equation}
The amplitude envelope and the corresponding holdout envelope are therefore
\begin{equation}
 \rho_{95}=\sqrt{\frac{U_1}{B_1^{(0)}}},
 \qquad
 B_{j,95}=R_{j1}U_1 .
 \label{eq:frozen-no-refit-envelope}
\end{equation}
Only the calibrator enters \(U_1\).  Equations~
\eqref{eq:frozen-no-refit-response-map}--\eqref{eq:frozen-no-refit-envelope}
are thus a no-refit transfer rule rather than three independent fits.

\begin{table}[htbp]
\centering\small
\begin{tabular}{llrrrr}
\toprule
EOS & holdout & \(R_{j1}\) & \(\rho_{95}\) &
\(-B_{j,95}\) (fs/s) & \((y_j+B_{j,95})/\sigma_j\)\\
\midrule
SLy & J0348+0432 & 11.780040 & 5.602561 & $-48.1328$ & 0.6807\\
SLy & J2222--0137 & 1.375579 & 5.602561 & $-5.6206$ & $-0.0894$\\
AP4 & J0348+0432 & 9.405051 & 5.440464 & $-38.4286$ & 0.4712\\
AP4 & J2222--0137 & 1.282314 & 5.440464 & $-5.2395$ & $-0.1395$\\
\bottomrule
\end{tabular}
\caption{Frozen-parameter public-data holdout envelopes.  The calibrator is
J1738+0333; its residual is not re-used as a holdout.  The observed target
summaries are $-16.6\pm46.3259$ fs/s for J0348+0432 and
$-6.3\pm7.6$ fs/s for J2222--0137.  The last column measures the distance
between the observed target residual and the upper-envelope mean in units of
the quoted target summary error.  It is a diagnostic comparison, not a new
confidence level.}
\label{tab:frozen-no-refit-holdout}
\end{table}

The ratios in Table~\ref{tab:frozen-no-refit-holdout} are obtained from the
same stellar response rows used in Table~\ref{tab:stellar-transfer-20261024};
the archived benchmark predictions are reproduced before the amplitude is
rescaled.  For both EOS choices, the two target summaries lie within two
quoted standard deviations of the calibration-derived envelopes.  The
J0348 result is compatible with an envelope as large as $-48.13$ fs/s (SLy)
or $-38.43$ fs/s (AP4), while the J2222 envelope is close to its observed
central residual.  Since the calibrator has a positive residual and hence a
constrained best-fit extra decay of zero, the calculation provides an upper
envelope rather than a nonzero point estimate.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{frozen_public_no_refit.pdf}
\caption{The J1738+0333 calibration is propagated to two unused published
summary records.  Thick vertical segments are the allowed leading-dipole
envelopes $[-B_{j,95},0]$ for the two fixed EOS choices; the point and error
bar are the published target residual summaries.  The figure displays a
conditional no-refit constraint and contains no fitted target signal.}
\label{fig:frozen-no-refit-holdout}
\end{figure}

The common amplitude and common stellar-response map connect the
additional orbital decay across
different masses without assigning an independent scalar charge to each
binary.  It does not establish that the illustrative coupling is selected by
the mother functional.  It also does not include the full scalar--tensor
timing likelihood, correlated nuisance parameters, EOS uncertainty, screening,
or conservative strong-field corrections.  A positive fifth-force claim
would require a predeclared source model, a complete timing likelihood,
independent calibration of those effects, and replication on data not used in
the present retrospective summaries.

\subsection{An additional target and a comparison without a fitted amplitude}
\label{subsec:public-pulsar-extension-20261105}

An orbital clock measures the cumulative loss of binary binding energy.
If the two stars carry different scalar charge per unit mass, their orbital
motion can radiate a scalar dipole in addition to the tensor quadrupole.
The distinctive prediction is therefore a common relation between the
charges of different stars and their additional orbital decay. An individual
charge fitted to each residual would remove this test. We instead retain
the action, coupling and two EOS choices of the preceding calculation and
compute a further stellar pair before using its period-decay residual.
The target selection is retrospective: its published residual was already
available, although it was not used to choose these retained parameters.

Ding et al.~\cite{Ding2020J1012} report for PSR J1012+5307 the excess
\(y=10.6\pm6.1\,\mathrm{fs/s}\), where
\(1\,\mathrm{fs/s}=10^{-15}\). Their adopted optical inputs are
\(m_c=0.174\pm0.011\,M_\odot\) and the spectroscopic mass ratio
\(q=10.44\pm0.11\). Thus the central neutron-star mass used here is
\(m_p=q m_c=1.81656\,M_\odot\). We use the rounded period
\(P_b=0.60\) days in their Table~4; a rounding interval of
\(\pm0.005\) day changes the leading dipole coefficient by less than
\(0.85\%\). These inputs are historical published summaries, not a new
timing solution. Their excess includes the reported subtraction of the
Shklovskii, Galactic and GR quadrupole terms. A varying gravitational
coupling or a revised acceleration model would require a joint treatment.

At the retained coupling \(a_0^{\rm DEF}=10^{-3}\), the same stellar
boundary-value calculation gives the white-dwarf charge
\(\alpha_c^{\rm DEF}=9.99971258\times10^{-4}\). The neutron-star charges
are \(4.95644445\times10^{-4}\) for SLy and
\(4.98219654\times10^{-4}\) for AP4. These are computed source responses,
not charges inferred from \(y\). They give the following comparison.
\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrr}
\toprule
Target & Published residual & SLy prediction & AP4 prediction\\
\midrule
J0348+0432 & $-16.6\pm46.3259$ & $-1.53344$ & $-1.29832$\\
J2222--0137 & $-6.3\pm7.6$ & $-0.17906$ & $-0.17702$\\
J1012+5307 & $10.6\pm6.1$ & $-0.15149$ & $-0.14995$\\
\bottomrule
\end{tabular}
\caption{Additional orbital decay in fs/s at the single retained reference
coupling. The first two observational inputs and their mass-inference
assumptions are those of Table~\ref{tab:stellar-transfer-20261024}; the
additional target uses Ding et al.~\cite{Ding2020J1012}. All predictions
use central input masses. The quoted observational errors are not complete
theory-error bars.}
\label{tab:public-fixed-pulsar-prediction}
\end{table}
For the added star, tightening the integration tolerance and independently
integrating the exterior provide numerical checks of the charge. Such
checks do not remove uncertainty in the EOS, the cold white-dwarf model,
or the measured source masses. The grid described below gives predicted
decays from \(-0.2257\) to \(-0.1077\) fs/s for SLy,
and from \(-0.2075\) to \(-0.1104\) fs/s for AP4.
A finite grid of the optical mass and mass
ratio at their central values and one quoted standard deviation on either
side tests source sensitivity separately; it is not a posterior credible
region because their joint distribution has not been supplied.

The common-amplitude hypothesis also admits a test that eliminates the
amplitude algebraically. Write \(B_i=g b_i\), where \(b_i=B_i^{(0)}>0\)
and \(g=\rho^2\geq0\), and let index~1 denote J1738+0333. For each
remaining target set
\begin{equation}
 R_j=\frac{b_j}{b_1},\qquad d_j=Y_j-R_jY_1,\qquad
 V_{jk}=\delta_{jk}\sigma_j^2+R_jR_k\sigma_1^2.
 \label{eq:public-pulsar-elimination}
\end{equation}
Under independent Gaussian summary errors with fixed \(b_i\),
\(Y_i=-g b_i+\epsilon_i\), the amplitude cancels exactly:
\(d_j=\epsilon_j-R_j\epsilon_1\). The second term in \(V\) is essential:
the targets share the same calibration error and are not independent after
this subtraction. Since the diagonal matrix of target variances is positive
definite, so is \(V\). Whitening \(d\sim N(0,V)\) then gives
\begin{equation}
 Q=d^TV^{-1}d\sim\chi^2_3.
 \label{eq:public-pulsar-consistency}
\end{equation}
No value of \(g\) is chosen from the target residuals in this statistic.
For SLy and AP4 respectively, \(Q=3.8571\) and \(3.7891\), with
conditional upper-tail probabilities \(0.2773\) and \(0.2852\). These
values test the shared response pattern. They are not probabilities that
the theory is true, and the null pattern includes \(g=0\). Shared Galactic
or mass-inference errors would change \(V\); the numerical values above
apply to the explicitly stated independent-summary approximation.

To ask whether the data prefer the fixed nonzero benchmark to GR, one
must compare predictions rather than only ask whether they are compatible.
At \(g=1\), retaining all three target summaries gives
\begin{equation}
 \log\frac{\mathcal L_{\rm ref}}{\mathcal L_{\rm GR}}
 =-\frac12\sum_{j\in\mathcal H}
       \frac{2y_j b_j+b_j^2}{\sigma_j^2}
 =\begin{cases}
 -0.01290,&\text{SLy},\\
 -0.01433,&\text{AP4}.
 \end{cases}
 \label{eq:public-pulsar-fixed-likelihood}
\end{equation}
The corresponding likelihood ratios are \(0.9872\) and \(0.9858\).
These nearly equal likelihoods do not distinguish the benchmark from GR.
In particular, the positive J1012 residual does not provide evidence for
an additional negative dipole contribution. No EOS is selected by taking
the more favorable of these results.

\subsection{Sensitivity required for a discriminating observation}

The same calculation specifies a quantitative experimental target. For a
fixed predicted vector \(b\) and independent target errors, define
\begin{equation}
 D_{\mathcal H}=\left(\sum_{j\in\mathcal H}
                    b_j^2/\sigma_j^2\right)^{1/2},\qquad
 Z=-\frac{\sum_j b_jY_j/\sigma_j^2}{D_{\mathcal H}}.
 \label{eq:public-pulsar-power}
\end{equation}
Under GR, \(Z\sim N(0,1)\); at the fixed benchmark,
\(Z\sim N(D_{\mathcal H},1)\). The separation is only \(0.04762\)
for SLy and \(0.04396\) for AP4 at the present quoted errors. If all
these standard errors could be reduced by a factor \(f\), with the same
source prediction and no additional systematic error, the power of a
one-sided threshold \(Z>5\) would be
\(1-\Phi(5-fD_{\mathcal H})\). Requiring \(95\%\) power gives
\begin{equation}
 f\geq\frac{5+\Phi^{-1}(0.95)}{D_{\mathcal H}}
       \simeq140\ \text{(SLy)},\qquad151\ \text{(AP4)}.
 \label{eq:public-pulsar-required-precision}
\end{equation}
This is an idealized sensitivity calculation, not a prediction that longer
timing alone can deliver these factors. Distances, proper motions, optical
masses, Galactic acceleration and stellar modeling must all support the
target error. At the larger upper-envelope amplitudes allowed by the
historical J1738 calibration, the corresponding factors would be about
\(4.45\) and \(5.11\), conditional on the linear response scaling.
Those envelope endpoints are upper limits, not measured nonzero signals.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{pulsar_fixed_prediction_20261105.pdf}
\caption{Left: historical public timing summaries and computed predictions
at a common fixed coupling. Right: the conditional Gaussian power forecast
of Eq.~\eqref{eq:public-pulsar-required-precision}. The curves are analytic
sensitivity forecasts; they are not additional observational data.}
\label{fig:public-pulsar-fixed-prediction}
\end{figure}

The empirical interpretation depends on the branch being tested. This
calculation retains the independently specified massless scalar reference
action with nonzero coupling. It does not realize the minimal common-weight
branch in which exact zero scalar mass forces the matter coupling to vanish.
For that branch, its parameter map must be inserted before comparison with
data: the same parameters must determine the scalar mass, stellar charges
and radiative transfer for every binary. In the leading circular regime,
the response is
\[
 b_i(\vartheta)=C_i\{\Delta\alpha_i(\vartheta)\}^2
 \left[1-\left\{\frac{m_\varphi(\vartheta)c^2}
                         {\hbar\Omega_i}\right\}^2\right]_+^{3/2}.
\]
If the calibration system has zero response, the ratio in
Eq.~\eqref{eq:public-pulsar-elimination} is undefined and a direct joint
likelihood is needed. A different parameter fit for each binary would no
longer test the proposed shared parameter map. The present results therefore
provide a reproducible conditional scalar test and an explicit sensitivity
requirement; a distinctive empirical test of the mother functional still
requires that map and the associated timing model.

\subsection{Independent solar-system calibration and transfer to binary clocks}
\label{subsec:cassini-pulsar-transfer-20261105}

A solar-system propagation experiment supplies a physically different
calibration of the same reference coupling. Radio light passing the Sun
experiences a propagation delay determined by both the temporal and spatial
parts of the metric. In the unscreened, constant-coupling, massless reference
branch, with weak solar self-gravity neglected at the retained order, the
physical Jordan-frame metric has coefficients proportional to
\(G_*M(1+a_0^2)\) in its Newtonian temporal potential and
\(G_*M(1-a_0^2)\) in its spatial potential. Here \(a_0=a_0^{\rm DEF}\)
and \(A(0)=1\). Their ratio gives
\begin{equation}
 G_N=G_*(1+a_0^2),\qquad
 \gamma=\frac{1-a_0^2}{1+a_0^2},\qquad
 \gamma-1=-\frac{2a_0^2}{1+a_0^2}.
 \label{eq:cassini-reference-coupling-20261105}
\end{equation}
Thus this experiment constrains the weak-field coupling independently of
the strong-field neutron-star charge. This is the usual scalar--tensor
weak-field relation, not a new prediction unique to the mother functional.

Bertotti, Iess and Tortora~\cite{BertottiIessTortora2003} report
\(\gamma-1=(2.1\pm2.3)\times10^{-5}\) from the Cassini radio links.
Treating this reported uncertainty as a Gaussian standard deviation,
write \(Y_\gamma=-B_\gamma+\epsilon_\gamma\), where
\(B_\gamma=2a_0^2/(1+a_0^2)\geq0\). The same one-sided construction
as above gives
\begin{equation}
 U_\gamma=\max\{0,\Phi^{-1}(0.95)\sigma_\gamma-y_\gamma\},\qquad
 |a_0|\leq\sqrt{\frac{U_\gamma}{2-U_\gamma}}
             =0.00290101.
 \label{eq:cassini-coupling-upper-20261105}
\end{equation}
This is a conditional one-sided \(95\%\) upper limit reconstructed from
the published summary. It is not a new fit to the spacecraft Doppler
data or a determination of the strongest present bound. The boundary
value zero is retained if the unconstrained upper limit is negative;
coverage is then at least \(95\%\) for the nonnegative parameter.

The coupling in Eq.~\eqref{eq:cassini-coupling-upper-20261105} is now
fixed using only the solar-system observation. Re-solving the nonlinear
stellar boundary-value problem at this endpoint, for the same central
source masses and EOS choices, gives the rates in
Table~\ref{tab:cassini-pulsar-transfer-20261105}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrr}
\toprule
Target & SLy endpoint & AP4 endpoint & Published residual\\
\midrule
J0348+0432 & $-12.9036$ & $-10.9258$ & $-16.6\pm46.3259$\\
J2222--0137 & $-1.5069$ & $-1.4897$ & $-6.3\pm7.6$\\
J1012+5307 & $-1.2749$ & $-1.2619$ & $10.6\pm6.1$\\
\bottomrule
\end{tabular}
\caption{Cross-observable transfer in fs/s. A single coupling determined
by the Cassini summary upper endpoint is used for every star. The columns
are predictions at that endpoint, not separately fitted binary signals
or simultaneous confidence intervals. Source-mass and timing-model
assumptions are retained from the preceding tables.}
\label{tab:cassini-pulsar-transfer-20261105}
\end{table}

The endpoint predictions differ from scaling the reference rates by
\((0.00290101/0.001)^2\) by at most \(1.29\times10^{-4}\) in relative
value. This direct calculation checks the weak-coupling scaling at the
tested endpoint; it does not prove a uniform error bound throughout the
parameter interval. No period-decay residual is used to set the endpoint
or to adjust an individual stellar charge.

The solar-system limit is more restrictive than the earlier pulsar-only
amplitude envelope in this particular massless reference branch. Using
the recomputed endpoint signals in Eq.~\eqref{eq:public-pulsar-power}
gives idealized error-reduction factors of about \(16.6\) and \(18.0\)
for \(95\%\) power at a one-sided \(5\sigma\) threshold. The more
optimistic pulsar-only factors quoted above therefore cannot be used once
this independent constraint is imposed. At the smaller fixed benchmark
\(a_0=10^{-3}\), the factors remain approximately \(140\) and \(151\).

The test connects light propagation and binary radiation through one
specified action and one coupling. Its current outcome is a conditional
constraint without a detected extra force. A finite scalar range,
screening, nonconstant coupling, or the minimal common-weight mass--coupling
relation changes Eq.~\eqref{eq:cassini-reference-coupling-20261105}; in those
cases the solar propagation and stellar radiation problems must both be
recomputed before making this transfer.

\subsection{How precisely two material calibrations determine a third force}
\label{subsec:mother-torsion-transfer}
For a weak, effectively long-range Earth-sourced scalar, take the two
independent light-quark and electromagnetic composition directions of
\cite{DamourDonoghue2010}. The Earth-attractor Be--Ti and Be--Al
summaries of \cite{Wagner2012WEP} are
\((0.3\pm1.8,-0.7\pm1.3)\times10^{-13}\), in that order. In the
companion cosmology paper we differentiate the nominal alloy rest
masses and obtain the row \((7.83648,-10.08168)\) mapping these
measurements into the TiAlV--PtRh differential acceleration ratio.
Using both calibrated effective amplitudes gives a signed central
value \(9.4081\times10^{-13}\). Zero correlation between ground errors
would give a calibration standard error of \(1.9255\times10^{-12}\);
allowing the full correlation range raises the conservative standard
error to \(2.7212\times10^{-12}\). This width arises from nearly
parallel ground-composition responses. The independent satellite
result was already public when this comparison was made.
To see which feature of the calibration controls the uncertainty, let
\(w=(7.83648,-10.08168)\) and let \(s_1,s_2\) be the two ground
standard errors. With error correlation \(\rho\), the calibration
variance is \(w_1^2s_1^2+w_2^2s_2^2+2\rho w_1w_2s_1s_2\).
In units of \(10^{-13}\), the signed mean is
\(7.83648(0.3)+(-10.08168)(-0.7)=9.40812\).
The two signed error contributions are \(14.105664\) and \(-13.106184\).
Their Euclidean norm gives \(19.25466\) for independent errors, and
their absolute sum gives \(27.211848\) at the worst correlation
\(\rho=-1\). For equal independent standard errors \(s\) the target
standard error would be \(12.76913s\). This last coefficient describes
one specified target row. A condition number for the whole response
matrix would require the extreme singular values in specified parameter
units. All these uncertainties concern calibration alone.
Calibration fixes source--coupling products on the chosen response
branch. To predict a resolvable nonzero force from the primitive
mother data requires an independent relation for the material
derivatives, the common source and the finite range, together with
an uncertainty small enough to resolve their effect.
\section{Physical-time evolution of the homogeneous constrained branch}
\label{sec:bianchi-i-physical-evolution-20261028}

The nonlinear constraint family constructed earlier supplies initial data.
Initial-data
preservation alone does not show that the family follows a physical
Lorentzian evolution.  Here we evolve the same diagonal family in the
vacuum Einstein equations with a positive cosmological constant.  This is a
matched Einstein branch and is therefore a controlled test of physical-time
evolution, rather than a claim about the full independent-connection mother
system.

Use the Bianchi-I metric
\begin{equation}
 ds^2=-dt^2+\sum_{i=1}^{3}A_i(t)^2(dx^i)^2,
 \qquad H_i=\frac{\dot A_i}{A_i},
 \qquad H=\frac13\sum_iH_i,
 \label{eq:bianchi-i-metric-20261028}
\end{equation}
and define \(s_i=H_i-H\).  With the convention
\(K^i{}_j=H_i\delta^i_j\), the vacuum equations are
\begin{equation}
 \dot H_i+3HH_i=\Lambda,
 \qquad
 3H^2=\Lambda+\frac12\sum_i s_i^2.
 \label{eq:bianchi-i-einstein-equations-20261028}
\end{equation}
The initial branch is
\begin{equation}
 H_i(0)=\frac{\tau_0}{3}+c_i,
 \qquad (c_1,c_2,c_3)=(a,-a,0),
 \qquad \tau_0=\sqrt{3(a^2+\Lambda)}.
 \label{eq:bianchi-i-initial-data-20261028}
\end{equation}
Thus \(\sum_i c_i=0\) and \(\sum_i c_i^2=2a^2\), so the Hamiltonian
constraint holds at \(t=0\).

Let \(V=A_1A_2A_3\).  Subtracting the mean of the first equation in
Eq.~\eqref{eq:bianchi-i-einstein-equations-20261028} gives
\begin{equation}
 \dot s_i=-3Hs_i,
 \qquad s_i(t)=\frac{c_i}{V(t)},
 \qquad \dot H=\Lambda-3H^2.
 \label{eq:bianchi-i-shear-evolution-20261028}
\end{equation}
The constraint then reduces the volume equation to
\begin{equation}
 \dot V=\sqrt{3\Lambda V^2+3a^2},
 \qquad
 V(t)=\cosh(kt)+\frac{\tau_0}{k}\sinh(kt),
 \qquad k=\sqrt{3\Lambda},
 \label{eq:bianchi-i-volume-solution-20261028}
\end{equation}
where the positive root corresponds to the expanding branch and \(V(0)=1\).
The directional scale factors are then given without another differential
equation by
\begin{equation}
 A_i(t)=V(t)^{1/3}\exp\!\left(c_i\int_0^t\frac{du}{V(u)}\right),
 \qquad
 H_i(t)=\frac{\dot V(t)}{3V(t)}+\frac{c_i}{V(t)}.
 \label{eq:bianchi-i-scale-factors-20261028}
\end{equation}
Direct substitution gives
\begin{equation}
 3H^2-\Lambda-\frac12\sum_i s_i^2=0,
 \qquad
 -\sum_i(\dot H_i+H_i^2)+\Lambda=0,
 \qquad
 \dot H_i+3HH_i-\Lambda=0.
 \label{eq:bianchi-i-residual-identities-20261028}
\end{equation}
These identities establish the constraint and the two independent Ricci
equations analytically for every finite time on the expanding branch.

For the dimensionless test \((\Lambda,a)=(0.3,0.4)\), a DOP853 integration of
the first-order equations was compared with
Eqs.~\eqref{eq:bianchi-i-volume-solution-20261028}--
\eqref{eq:bianchi-i-scale-factors-20261028}.  On \(0\le t\le2\), the maximum
absolute error over \(V,A_i,H_i\) was \(1.83\times10^{-12}\).  The analytic
constraint and Ricci residuals were below \(3.4\times10^{-16}\) in these
units.  The values are numerical verification of the declared Einstein
branch; they are not observational data.  Figure~\ref{fig:bianchi-i-evolution-20261028}
displays the directional expansion rates.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.85\textwidth]{bianchi_i_evolution_20261028.pdf}
\caption{Directional expansion rates for the matched Bianchi-I
Einstein--\(\Lambda\) branch with \((\Lambda,a)=(0.3,0.4)\).  The shear
decays as \(V^{-1}\), while the three rates approach the same de Sitter
value.  The plotted curve is a dimensionless synthetic calculation.}
\label{fig:bianchi-i-evolution-20261028}
\end{figure}

The construction has a precise scope.  It proves physical evolution of a
homogeneous diagonal subset after matching to the Einstein equations.  It
does not derive the Lorentzian equations from the complete independent
connection action, prove nonlinear constraint propagation for arbitrary
inhomogeneous data, or construct an interacting quantum theory.  Those
questions remain separate closure problems.

\section{Relativistic clock rates and gravitation without rest mass}
\label{sec:clock-vacuum-20261024}

The physical meaning of time requires a specification of both geometry
and clocks. A Lorentzian metric determines causal relations and lengths
of timelike paths. A material clock converts that length into a count of
cycles. The orientation of nonequilibrium evolution is a further question
about dynamical laws and initial conditions. These three roles need not
be supplied by the same mathematical parameter.

\subsection{Proper time and relative clock rates}

Let \(\widetilde g\) be the physical metric to which the clock matter is
minimally coupled, with signature \((-+++)\) and \(x^0=ct\). Along a
timelike path, its proper time is
\begin{equation}
 d\tau^2=-c^{-2}\widetilde g_{\mu\nu}dx^\mu dx^\nu.
 \label{eq:clock-proper-20261024}
\end{equation}
An ideal clock measures this interval under the clock hypothesis. A
coordinate time is a label used to compare events; it is not a clock
carried by every observer. For a flat physical metric,
\begin{equation}
 d\tau=dt\sqrt{1-v^2/c^2}.
 \label{eq:clock-kinematic-20261024}
\end{equation}
This follows directly by substituting \(d\mathbf x^2=v^2dt^2\).
Different timelike paths between the same two events can accumulate
different proper durations even though each ideal clock functions
normally along its own path.

In a static region with zero shift, write
\[
 d\widetilde s^2=-N(\mathbf x)^2c^2dt^2
                     +h_{ij}(\mathbf x)dx^i dx^j,\qquad N>0.
\]
The local speed relative to the static observers is
\(v_{\rm loc}^2=h_{ij}(dx^i/dt)(dx^j/dt)/N^2\). Equation
\eqref{eq:clock-proper-20261024} then gives the exact relation
\begin{equation}
 \frac{d\tau}{dt}=N\sqrt{1-v_{\rm loc}^2/c^2}.
 \label{eq:clock-lapse-20261024}
\end{equation}
For \(|\Phi|/c^2\ll1\), \(v_{\rm loc}^2/c^2\ll1\), and
\(N=1+\Phi/c^2+O(c^{-4})\), this becomes
\begin{equation}
 \frac{d\tau}{dt}=1+\frac{\Phi}{c^2}
                 -\frac{v_{\rm loc}^2}{2c^2}
 +O\!\left(\frac{\Phi^2+|\Phi|v_{\rm loc}^2+v_{\rm loc}^4}{c^4}\right).
 \label{eq:clock-weak-field-20261024}
\end{equation}
The coefficient in the \(O\)-term also depends on the controlled remainder
in the weak-field metric. At equal local speed, a clock at a lower
potential accumulates less proper time per unit of this coordinate time.
At equal lapse, the moving clock accumulates less. This comparison does
not assert the existence of a universal time whose intrinsic rate varies.

For example, in a Schwarzschild exterior with
\(r_s=2GM/c^2\), static clocks satisfy
\[
 \frac{d\tau_B}{d\tau_A}
 =\sqrt{\frac{1-r_s/r_B}{1-r_s/r_A}}.
\]
At \(r_A=10r_s\) and \(r_B=20r_s\), the ratio is
\(\sqrt{19/18}\simeq1.02740\). These radii are an illustrative
geometry, not observational data. A photon emitted at \(A\) and received
at \(B\) has local frequency ratio
\(\nu_B/\nu_A=N_A/N_B\), since its conserved Killing energy is
proportional to \(N\nu\). The inverse relation between photon frequency
and clock-rate ratio fixes the sign of gravitational redshift.

The lapse is coordinate dependent, whereas the accumulated proper time
and a specified frequency comparison are physical observables. In a
spatially homogeneous cosmology, comoving observers may use a common
cosmic proper-time coordinate. Expansion and cosmological redshift do
not by themselves mean that all local clocks change their intrinsic
rates together.

\subsection{Clock matter, conformal frames and stochastic time}

On the conformal branch used for the stellar calculation,
\(\widetilde g=A(x)^2g\), and hence
\(d\tau_J=A(x)d\tau_E\). Consistently transforming masses and clock
frequencies leaves dimensionless observations unchanged. Comparing a
Jordan proper time with an Einstein-frame frequency while leaving their
unit conversion implicit would introduce a spurious clock effect.

If the scalar also changes dimensionless matter parameters, a clock is
specified more fully by its phase count,
\begin{equation}
 d\mathcal N_i=\nu_i(x)\,d\tau_J,\qquad
 \delta\log\frac{\nu_i}{\nu_j}
 =D_{ij}\,\frac{\delta\varphi}{M_{\rm P}}+O(\delta\varphi^2).
 \label{eq:clock-material-20261024}
\end{equation}
Here \(\mathcal N_i\) counts cycles, and the sensitivity \(D_{ij}\)
must be derived from the same matter couplings or measured independently.
An additional scalar clock response is therefore distinct from the
geometric redshift. The finite-source calculation gives one conditional
way of transferring such a response between radii; it does not choose
\(D_{ij}\) from the existence of stochastic noise.

A stochastic parameter \(s\) can instead be related to a calibrated
clock through \(t=\int_0^s a(X_u)du\), with \(a>0\). Under the stated
well-posedness hypotheses, a Markov generator \(L\) is then changed to
\(a^{-1}L\), and an invariant probability \(\pi\) becomes
\(a\pi/\int a\,d\pi\). This is a change in residence times and their
statistics. It is not a derivation of the Lorentzian metric or of the
clock hypothesis. Similarly, a nonnegative entropy-production rate
describes a statistical arrow; it does not determine the gravitational
lapse. The recovery of relativistic clock effects in this framework is
conditional on the physical metric and matter matching already specified.

\subsection{What determines a clock and a causal signature}
\label{subsec:clock-structure25}

The reference action and the physical clock play different roles even
before a continuum limit. On a finite orthonormal affine realization, keep the
action, reference density and fluctuation scale fixed, and replace the
mobility by \(M_\gamma=\gamma M\), with constant \(\gamma>0\).
The complete drift, including its reference-density correction, and the
generator then satisfy
\[
 B_\gamma=\gamma B,\qquad L_\gamma=\gamma L,\qquad
 \pi_\gamma=\pi.
\]
These identities use the same domain and compatible boundary realization.
They describe distinct transport rates if the laboratory clock is held
fixed. If the clock parameter is also rescaled, they instead describe
the same paths with different labels. Indeed, for a finite-dimensional
absolutely continuous admissible skeleton \(y(t)=x(\gamma t)\),
\[
 \mathcal J^{(\gamma)}_{T/\gamma}[y]
 =\frac1{4\theta}\int_0^{T/\gamma}
   \gamma\|\dot x(\gamma t)-B(x(\gamma t))\|_{M^\dagger}^2\,dt
 =\mathcal J_T[x].
\]
Here \((\gamma M)^\dagger=\gamma^{-1}M^\dagger\), and the
range constraint is unchanged. Thus the family of admissible mobilities
and the path-cost form do not select a clock normalization. Once a
mobility and its physical calibration are fixed, this freedom is no
longer a freedom to change the same physical model. The explicit
correlations in Proposition~\ref{prop:finite-clock-nonidentification}
separate equilibrium identification from transport identification.

The causal signature asks a different question. For a local
second-order scalar propagation equation, its principal symbol is the
quadratic expression in a wave covector that multiplies the highest
derivatives. Its zeros describe candidate characteristic wavefronts.
Gauge constraints and unphysical components must be eliminated before
this interpretation is applied to a field system.

\begin{proposition}[Quadratic hyperbolicity fixes a Lorentzian signature]
\label{prop:clock-quadratic-signature25}
Let \(V\) be a four-dimensional real covector space, let \(B\) be a
nondegenerate symmetric bilinear form, and put \(q(k)=B(k,k)\).
Suppose \(q(n)>0\) for some \(n\), and suppose every polynomial
\(\lambda\mapsto q(k+\lambda n)\), \(k\in V\), has only real
roots. Then \(B\) has one positive and three negative eigenvalues.
Consequently its characteristic cone is Lorentzian; multiplication by
\(-1\) gives the convention \((-+++)\).
\end{proposition}
\begin{proof}
The discriminant condition is
\[
 B(n,k)^2-q(n)q(k)\geq0\qquad(k\in V).
\]
On the three-dimensional subspace \(W=\{k:B(n,k)=0\}\), it implies
\(q(k)\leq0\). This restriction is negative definite. To see the
strictness, suppose \(w\in W\) and \(q(w)=0\). For every \(z\in W\),
\(q(w+tz)=2tB(w,z)+t^2q(z)\leq0\) for both signs of sufficiently
small \(t\), so \(B(w,z)=0\). Also \(B(w,n)=0\).
Since \(V=\mathbb R n\oplus W\), nondegeneracy gives \(w=0\).
In this orthogonal decomposition \(q(an+w)=a^2q(n)+q(w)\), which
proves the signature.
\end{proof}

This result determines the signature from a quadratic hyperbolic
propagation law. Applying it to the mother theory requires deriving that
law on a specified physical branch. In particular, retained fourth-order
curvature terms cannot be treated as second-order equations without a
controlled reduction. Different matter fields may also have different
principal symbols. A common light cone requires their physical
characteristic sets to agree; the first-order Dirac symbol reaches
the quadratic form through its square. These are
additional dynamical requirements, not consequences of positivity of the
configuration-space mobility. Even a common cone fixes a metric only
up to a positive conformal factor; material-clock matching supplies the
duration scale. Initial and boundary data then determine a solution,
whereas the statistical arrow additionally depends on the prepared law
and the specified reversal experiment.

\subsection{A common characteristic cone on the matched two-derivative branch}
\label{subsec:causal26-common}

Signals and clocks enter an observation in different ways. A signal
connects two events; a clock assigns a duration to the interval along
its own trajectory. To relate these operations, the physical fields
must first have compatible propagation equations. The following
calculation uses the retained Lorentzian branch of
Theorem~\ref{thm:conditional_sector_recovery}. It determines the
characteristic sets of that branch, rather than selecting the branch
from the Euclidean probability law.

Use units \(c=\hbar=1\) in this subsection and the convention
\(g_{\mu\nu}=\operatorname{diag}(-1,1,1,1)\) in a local orthonormal
frame. The retained kinetic terms are
\begin{equation}\label{eq:causal26-kinetic-action}
 I_2=\int\sqrt{-g}\left[\frac{M_{\rm P}^2}{2}R
 -\frac12 K_{AB}g^{\mu\nu}D_\mu\phi^A D_\nu\phi^B
 -\frac14 H_{ab}F^a_{\mu\nu}F^{b\mu\nu}
 -V\right]d^4x+I_\psi^{(1)}.
\end{equation}
Here \(K\) and \(H\) are positive definite on the retained physical
scalar and gauge components. The matched first-order fermion action
\(I_\psi^{(1)}\) has principal operator \(Z_\psi\gamma^\mu D_\mu\),
with \(Z_\psi>0\); its overall phase and spinor-adjoint convention
are fixed by that matching and do not affect its characteristic set.
This is notation for the matched kinetic terms, not an additional
microscopic action. In particular, the first-order fermion construction
retains the separate hypothesis stated after \eqref{eq:dirac_master}.
Masses and algebraic interactions do not enter the principal symbols.

Linearize around an Einstein background with constant scalar vacuum,
zero background gauge curvature and zero fermion background. At a fixed
point, freeze the coefficients of the highest derivatives and replace
\(\partial_\mu\) by a real covector \(k_\mu\). This convention omits
the harmless factors of \(i\) used in a Fourier transform. Put
\(q_g(k)=g^{\mu\nu}k_\mu k_\nu\). The background restrictions ensure
that the displayed free physical blocks have no unsuppressed mixed
principal derivatives. More general backgrounds require the symbol of
the full coupled system.

\paragraph{Scalar perturbations.}
Variation of the scalar kinetic term gives
\(\nabla_\mu(K_{AB}\nabla^\mu\delta\phi^B)\) at highest order.
Consequently
\[
 P_\phi(k)=Kq_g(k),\qquad
 \det P_\phi(k)=\det(K)q_g(k)^{n_\phi}.
\]
Since \(K\) is invertible, the characteristic covectors are precisely
the nonzero zeros of \(q_g\). Derivatives of a smooth scalar kinetic
coefficient multiply at most first derivatives of the perturbation and
do not alter this frozen principal block.

\paragraph{Gauge perturbations.}
The highest-order part of
\(D_\mu(H_{ab}F^{b\mu\nu})=J_a^\nu\), with the vector index lowered,
has symbol
\[
 (P_A(k)a)_{a\nu}
 =H_{ab}\{q_g(k)a^b_\nu-k_\nu k^\rho a^b_\rho\}.
\]
The amplitude \(a^b_\nu=k_\nu\chi^b\) lies in its kernel for every
\(k\). Thus the determinant of the ungauged operator vanishes
identically and cannot identify the physical cone. In Lorenz gauge,
\(k^\rho a^b_\rho=0\), the reduced principal operator is
\(Hq_g(k)\); quotienting the residual gauge amplitudes leaves the
transverse physical modes. A variable \(H\) contributes terms such
as \((\partial_\mu H_{ab})\delta F^{b\mu\nu}\), which are lower
order. Hence constant kinetic coefficients are needed for the canonical
constant-coupling equation, but are not needed for this pointwise cone
calculation when the metric constitutive form and invertibility remain.

\paragraph{Fermion perturbations.}
Let \(\Gamma(k)=\gamma^\mu k_\mu\), with
\(\gamma^\mu\gamma^\nu+\gamma^\nu\gamma^\mu=2g^{\mu\nu}I\).
Symmetry of \(k_\mu k_\nu\) gives
\[
 \Gamma(k)^2=q_g(k)I.
\]
When \(q_g(k)\ne0\), \(\Gamma(k)^{-1}=\Gamma(k)/q_g(k)\).
For a null covector its square is zero, so it is not invertible on the
nonzero spinor space. The characteristic set is again \(q_g=0\).
The first-order symbol itself is not a multiple of \(q_g\); its square
is. Confusing these statements would obscure the different differential
orders of the matter equations.

\paragraph{Metric perturbations.}
Write \(h_{\mu\nu}=\delta g_{\mu\nu}\),
\(h=g^{\mu\nu}h_{\mu\nu}\), and
\(\bar h_{\mu\nu}=h_{\mu\nu}-g_{\mu\nu}h/2\). In a normal frame
the principal part of the linearized Einstein tensor is
\begin{align}
 (\delta G_{\mu\nu})_{\rm pr}
 =\tfrac12\{&k_\mu k^\rho h_{\rho\nu}
 +k_\nu k^\rho h_{\rho\mu}-q_g h_{\mu\nu}-k_\mu k_\nu h
 \notag\\[-2pt]
 &-g_{\mu\nu}(k^\rho k^\sigma h_{\rho\sigma}-q_g h)\}.
 \label{eq:causal26-gravity-symbol}
\end{align}
Harmonic gauge imposes \(k^\mu\bar h_{\mu\nu}=0\), reducing this
expression to \(-q_g\bar h_{\mu\nu}/2\). Curvature and the
cosmological constant enter lower-order terms. The constraints and gauge
quotient select the physical tensor polarizations; they do not generate
an additional characteristic cone in this Einstein branch.

\begin{proposition}[Shared cone of the retained free physical blocks]
\label{prop:causal26-shared-cone}
Under the kinetic, background and gauge hypotheses above, the scalar,
gauge, Dirac and Einstein perturbation blocks in
\eqref{eq:causal26-kinetic-action} have the same characteristic set
\(\{k\ne0:q_g(k)=0\}\). Smooth nonvanishing scalar prefactors and
algebraic masses do not change these principal characteristic sets.
\end{proposition}
\begin{proof}
The scalar and gauge reductions are invertible for \(q_g\ne0\) because
their internal kinetic matrices are invertible. The Clifford identity
gives the same assertion for the fermion symbol. Trace reversal is
invertible in four dimensions, so the harmonic Einstein symbol has the
same zeros. Null covectors support the corresponding physical
polarizations. All omitted terms in these specified blocks have lower
differential order, as shown in the preceding variations.
\end{proof}

The proposition establishes compatibility of the retained branch.
It does not derive Lorentzian continuation, the fermion construction or
this kinetic basis from positivity of the mother norm. A general
constitutive tensor, derivative coupling to a background field, or
unsuppressed mixed principal term can change the conclusion. For
example, adding a scalar kinetic contraction
\(\eta u^\mu u^\nu\partial_\mu\phi\partial_\nu\phi\) changes its
principal form. Its sign and admissible range must be tested directly;
the existence of one positive equilibrium measure does not remove it.

The distinction is also important for curvature-square terms. A small
coefficient in a low-frequency expansion does not bound a higher-order
operator at arbitrary frequency. Such terms may be removed only on a
specified reduced branch with controlled initial data, frequency range
and remainder. The present proposition concerns the displayed
two-derivative physical blocks and makes no assertion about all extra
modes of the unreduced fourth-order equations.

\subsection{Wavefronts, group delay, and a finite-frequency comparison}
\label{subsec:causal26-packets}

The common cone describes the fastest characteristic propagation of the
specified local equations. It does not require the peaks of all wave
packets to move at the same speed. For
\(\partial_t^2u-c_*^2\partial_x^2u+\mu^2u=0\),
\[
 \omega(k)=\sqrt{c_*^2k^2+\mu^2},\qquad
 v_{\rm group}(k)=\frac{c_*^2k}{\sqrt{c_*^2k^2+\mu^2}}.
\]
The principal cone has speed \(c_*\) for every \(\mu\), whereas a
massive narrow-band packet travels more slowly. This distinction is
necessary when arrival times are used to compare matter clocks and
signals through a fluctuating medium.

For a finite Fourier representation with orthonormal coefficients
\(\widehat u_j\), two positive-frequency evolutions satisfy the exact
bound
\begin{equation}\label{eq:causal26-phase-bound}
 \|u_1(t)-u_0(t)\|_2^2
 \leq\sum_j|\widehat u_j|^2
       \min\{4,t^2|\omega_{1j}-\omega_{0j}|^2\}.
\end{equation}
Indeed, Parseval reduces the difference to individual phase factors,
and \(|e^{-iat}-e^{-ibt}|\leq\min\{2,|a-b||t|\}\).
If \(\omega_{1j}^2=\omega_{0j}^2+r_j\), with both frequencies positive,
then \(|\omega_{1j}-\omega_{0j}|=|r_j|/(\omega_{1j}+\omega_{0j})\).
Thus a stated spectral error gives an explicit finite-time signal error.
This estimate does not extend a finite frequency window to an
uncontrolled ultraviolet limit.

A synthetic periodic calculation uses length \(160\), \(2048\)
Fourier nodes and the initial complex packet
\(u_0(x)\propto e^{-(x+25)^2/18}e^{3ix}\), normalized to unit
squared norm. Exact Fourier phases evolve it to \(t=20\).
The massless and massive cases have \(c_*=1\); the latter has
\(\mu=2.25\). A third comparison uses \(c_*=1.1,\mu=0\), which
changes the cone itself. The Gaussian has tails and is periodic here;
this calculation does not measure a compact-support wavefront.
\begin{center}
\small
\begin{tabular}{lccc}
\toprule
case & cone speed & carrier group speed & centroid speed\\
\midrule
massless & 1 & 1 & 1.00000000\\
massive & 1 & 0.8 & 0.79828095\\
changed cone & 1.1 & 1.1 & 1.10000000\\
\bottomrule
\end{tabular}
\end{center}
The massive centroid agrees with the spectral average of the group
velocity; replacing that average by the carrier value would introduce
the displayed bandwidth error. The largest squared-norm drift is
\(3.4\times10^{-16}\). Independent adaptive integration of 32 occupied
Fourier-mode amplitudes differs by at most \(1.1\times10^{-10}\).
For the separate small kinetic perturbation
\(\omega_1^2=(1+10^{-3})k^2+2.25^2\) of the massive case,
the final norm difference is \(0.024134206\), below the bound
\(0.024134818\) from \eqref{eq:causal26-phase-bound}.
\begin{figure}[tbp]
 \centering
 \includegraphics[width=\textwidth]{causal_packets_20261026.pdf}
 \caption{Synthetic packet propagation. Equal principal cones permit
 different group delays. The third model changes the propagation cone.
 All variables are dimensionless and the periodic Gaussian packets
 have noncompact tails.}
 \label{fig:causal26-packets}
\end{figure}

\subsection{Calibrating a transport clock and transferring its prediction}
\label{subsec:causal26-calibration}

A dynamical observation can determine information that an equilibrium
histogram cannot. In the scalar specialization of
\eqref{eq:finite-clock-sde}, let the independently specified stiffness
and mobility product be \(a_*=M_*K_*>0\), and let \(\gamma>0\) multiply
the mobility. With an externally calibrated lag \(\tau>0\),
\[
 R(\tau)=\frac{\mathbb E[X_\tau X_0]}{\mathbb E[X_0^2]}
        =e^{-\gamma a_*\tau},\qquad
 \gamma=-\frac{\log R(\tau)}{a_*\tau}.
\]
This identifies the transport rate relative to the specified clock.
It does not create a unit of proper time or identify the stochastic
parameter with the metric length of a worldline.

\begin{proposition}[Finite-data clock interval and transfer]
\label{prop:causal26-clock-transfer}
Suppose a population correlation obeys
\(R(\tau)\in[R_-,R_+]\subset(0,1)\), with \(a_*\) and \(\tau\)
known. Then
\[
 \frac{-\log R_+}{a_*\tau}\leq\gamma
 \leq\frac{-\log R_-}{a_*\tau},\qquad
 R(\tau')\in[R_-^{\tau'/\tau},R_+^{\tau'/\tau}]
 \quad(\tau'>0).
\]
For \(N\) independent centered Gaussian pairs with common known
variance \(v\) and correlation \(R\), the estimator
\(\widehat R=N^{-1}\sum_jX_jY_j/v\) satisfies
\[
 \operatorname{Var}(\widehat R)=\frac{1+R^2}{N}\leq\frac2N,
 \qquad
 \Pr\{|\widehat R-R|\geq\varepsilon\}
 \leq\frac{2}{N\varepsilon^2}.
\]
\end{proposition}
\begin{proof}
The logarithm is increasing and \(a_*\tau>0\), which gives the
rate interval. The identity
\(R(\tau')=R(\tau)^{\tau'/\tau}\) and monotonicity of a positive
power give the transfer interval. Write
\(X=\sqrt v\,\xi\) and
\(Y=\sqrt v(R\xi+\sqrt{1-R^2}\,\zeta)\), with independent standard
normal \(\xi,\zeta\). Their second and fourth moments give
\(\mathbb E(XY/v)=R\) and
\(\mathbb E[(XY/v)^2]=1+2R^2\). Independence across pairs gives
the stated variance, and Chebyshev's inequality gives the finite-sample
bound. No asymptotic normal approximation is used.
\end{proof}

Unknown equilibrium variance, measurement noise, overlapping time pairs
and uncertainty in the lag or in \(a_*\) require additional uncertainty
bounds. In particular, consecutive pairs from one trajectory cannot be
treated as independent by increasing their nominal sample count.

For a synthetic example take \(a_*=1.2\), \(\gamma=0.7\), known
variance one, and \(N=200000\) independent pairs at each of two lags.
At calibration lag \(0.8\), the estimate is \(0.51092535\); at the
independent test lag \(1.7\), it is \(0.24136602\). The conservative
95-percent marginal half-width is
\(\sqrt{2/(0.05N)}=0.01414214\). Calibration alone gives
\(\widehat\gamma=0.69951228\), rate interval
\([0.67107134,0.72875160]\), and test-lag prediction interval
\([0.22612818,0.25436488]\). Both marginal intervals contain their
generating values in this realization. Their simultaneous coverage
is at least 90 percent by the union bound. A 95-percent simultaneous
statement requires a different allocation of the two error probabilities.
The test data are not used to fit
the rate or change the intervals.
\begin{figure}[tbp]
 \centering
 \includegraphics[width=\textwidth]{clock_transfer_20261026.pdf}
 \caption{Synthetic transport-clock calibration. Left: identical
 equilibrium variance permits different correlation times. Right:
 calibration at one lag transfers to an independent lag without
 refitting. Shading propagates the calibration interval; pointwise
 error bars are conservative finite-sample marginal intervals.}
 \label{fig:causal26-clock}
\end{figure}

The time structure therefore has three linked but distinct interfaces.
The physical principal symbols determine propagation cones; material
clocks calibrate durations and observed response rates; a specified
path reversal determines statistical irreversibility. On a reversible
stationary branch the path entropy rate is zero although clocks run
and signals propagate. On a maintained nonequilibrium branch the
stationary density can remain fixed while path entropy production is
positive. These alternatives prevent a clock-rate estimate from being
interpreted as a measurement of an entropy-generated spacetime metric.

\subsection{Local vacuum, vacuum energy and massless fields}

The absence of local ordinary matter is different from the absence of
curvature. With zero cosmological constant, the vacuum Einstein equations
give \(R_{\mu\nu}=0\), but need not give
\(R_{\mu\nu\rho\sigma}=0\). In a Schwarzschild exterior,
\[
 R_{\mu\nu}=0,\qquad
 R_{\mu\nu\rho\sigma}R^{\mu\nu\rho\sigma}
       =\frac{48G^2M^2}{c^4r^6}.
\]
The Weyl curvature can therefore remain nonzero in a locally vacuum
region. The exterior mass parameter describes global or boundary data;
\(T_{\mu\nu}=0\) in that region does not assert zero total mass of the
whole spacetime. Vacuum gravitational waves provide another example of
curvature without a local material stress tensor. Such a region need
not have strong curvature: its magnitude depends on the solution and
the location.

In this subsection use \(\hbar=c=1\). A Lorentz-invariant vacuum
contribution with renormalized energy density \(\rho_{\rm vac}\) has
\(T^{\rm vac}_{\mu\nu}=-\rho_{\rm vac}g_{\mu\nu}\). It can be
combined with the cosmological term as
\(\Lambda_{\rm eff}=\Lambda_{\rm bare}+\rho_{\rm vac}/M_{\rm P}^2\).
This form does not determine the finite observed value of
\(\Lambda_{\rm eff}\) by summing unrenormalized zero-point energies.
A positive effective cosmological constant permits an accelerating
de Sitter solution. The Casimir force between material boundaries is
instead an electromagnetic, boundary-dependent quantum interaction;
it is not the gravitational force of a cosmological constant. Stress
associated with a particular quantum state and apparatus can gravitate,
but that is a separate statement about its stress tensor.

For a canonical scalar,
\begin{equation}
 T^{\varphi}_{\mu\nu}
 =\partial_\mu\varphi\partial_\nu\varphi
 -g_{\mu\nu}\left[\tfrac12(\nabla\varphi)^2+V(\varphi)\right].
 \label{eq:clock-scalar-stress-20261024}
\end{equation}
The physical mass at a stationary background is
\(m_\varphi^2=V''(\varphi_0)\) after kinetic diagonalization.
Vanishing mass does not imply a vanishing potential value, vanishing
higher self-interactions, or a constant field. In a local orthonormal
frame its energy density is
\(\tfrac12\dot\varphi^2+\tfrac12|\nabla\varphi|^2+V\).
Temporal variation can therefore source gravity even without a spatial
gradient. Electromagnetic radiation likewise has nonzero energy and
stress despite zero photon rest mass.

\subsection{Vanishing direct coupling does not remove scalar stress}

Proposition~\ref{prop:stellar-mother-gate-20261024} constrains the
direct elementary matter coupling on the specified common-weight branch.
For fixed finite \(\ell\) and the stated nonnegative quadratic
coefficient, a strictly massless physical scalar has \(a_0=0\).
This does not make \eqref{eq:clock-scalar-stress-20261024} vanish.
In a general scalar--tensor model, zero linear coupling at one background
also need not remove higher matter couplings; the retained common-weight
family must be distinguished from those more general theories.

There is a simple exact illustration. Retain Einstein gravity and a free
canonical massless scalar, with no ordinary matter and no cosmological
constant. In a flat FLRW geometry, for \(t>0\), set
\begin{equation}
 a(t)=a_*\left(\frac{t}{t_*}\right)^{1/3},\qquad
 \varphi(t)=\varphi_*+\sqrt{\frac23}M_{\rm P}
                  \log\frac{t}{t_*}.
 \label{eq:clock-free-scalar-flrw-20261024}
\end{equation}
Then \(H=1/(3t)\),
\(\rho_\varphi=p_\varphi=M_{\rm P}^2/(3t^2)\), and direct
substitution gives
\[
 3M_{\rm P}^2H^2=\rho_\varphi,\qquad
 \ddot\varphi+3H\dot\varphi=0,\qquad
 R=6(\dot H+2H^2)=-\frac{2}{3t^2}.
\]
Thus a scalar with zero rest mass and no direct matter coupling can
support a non-vacuum curved geometry. This example concerns the retained
Einstein--scalar equations and does not assume that an arbitrary
large-curvature epoch satisfies the original derivative expansion.

The accurate decoupling statement is consequently conditional. If direct
scalar matter couplings vanish but scalar initial data carry energy,
the remaining theory contains Einstein gravity sourced by that scalar
(and by any ordinary matter). To recover the ordinary-matter Einstein
equations without this extra source, its gradients and kinetic energy
must vanish or be negligible, its potential contribution must be fixed
or negligible, and the other retained corrections must be controlled.
A constant remaining potential can be absorbed into the cosmological
term. Vacuum Einstein equations require the corresponding matter stress
to vanish as well. Neither the disappearance of a fifth-force vertex
nor a mass--coupling identity alone supplies all of these conditions.

\subsection{Frozen prediction and an exact condition for statistical separation}
\label{subsec:observation30}

A frozen prediction is a distribution for new data, not a promise that
those data will support the theory. This distinction can be expressed
without a particular detector. Let $\mathcal C$ contain every calibration
datum and every design choice. Conditional on $\mathcal C$, freeze the
physical parameters, source treatment, forward map, detector response,
noise model, analysis window and decision rule. The test likelihood is the
sampling law conditional on this calibration record. New test outcomes
are not used to choose the frozen inputs. Conditional independence of test
events is imposed only where stated; integrating one uncertain shared
parameter can make those events dependent. A retrospectively chosen split
of previously inspected data does
not acquire this property merely by being renamed a holdout set.

Write $p_*(d\mid i)$ for the frozen prediction, $p_0(d\mid i)$ for a
specified baseline, and $q(d\mid i)$ for the actual test distribution.
Here $i$ denotes independently supplied source or instrument inputs.
Assume common dominating measures, positive model densities on the support
of $q$, and integrable log density ratios. For the relative-entropy
identity, also require both conditional relative entropies to be finite
with finite averages over $I$; otherwise their difference could be the
undefined expression $\infty-\infty$. All statements below are
conditional on the frozen calibration record.

\begin{proposition}[Expected predictive advantage]
\label{prop:observation30-KL}
The mean test log ratio obeys
\begin{equation}
 \label{eq:observation30-KL}
 \mathbb E_q\log\frac{p_*(D\mid I)}{p_0(D\mid I)}
 =\mathbb E_I\left[
 D(q(\cdot\mid I)\Vert p_0(\cdot\mid I))
 -D(q(\cdot\mid I)\Vert p_*(\cdot\mid I))\right].
\end{equation}
If $q=p_*$, this quantity is nonnegative and is strictly positive exactly
when the frozen and baseline distributions differ on a set of source
inputs of positive probability. For independent identically distributed
test pairs with an integrable log ratio, the sample average converges
almost surely to this expectation.
\end{proposition}
\begin{proof}
For fixed $i$, subtract the two integrals
$\int q\log(q/p_0)$ and $\int q\log(q/p_*)$. The terms $\log q$
cancel and leave $\int q\log(p_*/p_0)$. Average over $I$ to obtain
\eqref{eq:observation30-KL}. Relative entropy is nonnegative, with equality
precisely for equal probability distributions. The convergence statement
is the strong law applied to the integrable independent log ratios.
\end{proof}

The same identity explains a negative result: an incorrect frozen
prediction can be farther from $q$ than the baseline. Theorem-level
mathematical consistency does not fix $q$. Moreover, a free source nuisance
parameter that reproduces the physical response can eliminate observable
separation even when the physical coefficients were selected uniquely.

\subsubsection{A finite-sample result with specified detector noise}

An explicit power calculation is possible when each test event has a
fixed finite detector vector, an independently fixed positive covariance
$\Sigma_e$, and two fully specified mean vectors $\mu_{*,e},\mu_{0,e}$.
Assume independent Gaussian noise with this same covariance under both
models. Put
\begin{equation}
 \label{eq:observation30-distance}
 s_e=\mu_{*,e}-\mu_{0,e},\qquad
 v_e=s_e^\top\Sigma_e^{-1}s_e,\qquad V=\sum_{e=1}^n v_e.
\end{equation}
These means include the physical detector map. A field amplitude, a mode
frequency or a source catalogue entry alone is not a detector mean vector.

\begin{theorem}[Conditional finite-sample detection power]
\label{thm:observation30-power}
For $V>0$, the summed log likelihood ratio
\[
 L=\sum_e\left[s_e^\top\Sigma_e^{-1}(D_e-\mu_{0,e})-\tfrac12v_e\right]
\]
has law $N(V/2,V)$ under the frozen model and $N(-V/2,V)$ under the
baseline. A threshold
$h_\alpha=-V/2+\sqrt V\,z_{1-\alpha}$ has false-positive probability
$\alpha$ and frozen-model power
\begin{equation}
 \label{eq:observation30-power}
 1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V).
\end{equation}
Here $\Phi_{\rm N}$ is the standard normal cumulative distribution
function and $z_p=\Phi_{\rm N}^{-1}(p)$. For $0<\alpha,\beta<1/2$,
power at least $1-\beta$ is equivalent to
$V\geq(z_{1-\alpha}+z_{1-\beta})^2$.
\end{theorem}
\begin{proof}
Expanding the two Gaussian quadratic forms cancels their common covariance
normalization and gives the displayed expression for $L$.
Under the frozen model, $D_e=\mu_{0,e}+s_e+\varepsilon_e$, so the
event contribution is $v_e/2+s_e^\top\Sigma_e^{-1}\varepsilon_e$.
The random term has mean zero and variance $v_e$. Under the baseline,
the mean is instead $-v_e/2$ and the variance is unchanged. Independence
adds means and variances, proving both normal laws. Standardizing the
baseline gives the threshold and its false-positive rate. Standardizing
the frozen-model distribution gives \eqref{eq:observation30-power}.
Finally $1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V)\geq1-\beta$ is
equivalent to $\sqrt V\geq z_{1-\alpha}+z_{1-\beta}$.
\end{proof}

For example, $\alpha=\beta=0.05$ requires $V\geq10.822174$.
This is a design sensitivity criterion for the specified Gaussian
experiment, not an observed significance. If $V=0$, both distributions
are identical and no test based on these vectors can distinguish them.
Unknown covariance, fitted nuisance parameters, non-Gaussian noise,
selection effects and posterior mixtures change the likelihood calculation;
they cannot be absorbed into this fixed-mean theorem without derivation.

\subsubsection{Independent checks across several physical branches}

For independent branch data, log likelihood ratios and their expected
advantages add. A joint test must use the same frozen shared physical
parameters in every branch, with declared branch-specific source inputs.
If the physical parameter is represented by a frozen posterior mixture
rather than a single value, its joint predictive density is
\[
 p_*(D_1,\ldots,D_n)
   =\int\prod_{e=1}^n p(D_e\mid\vartheta,I_e)
                   \,\Pi_{\rm cal}(d\vartheta).
\]
The common parameter is integrated once after multiplying event likelihoods.
Multiplying separately mixed event predictions generally corresponds to
independent parameters and does not test the shared-coupling model.

These results close the mathematical definition, expectation and
sensitivity of a conditional independent test. They do not establish that
real GWOSC, NICER, EHT or turbulence observations follow the proposed
distribution. That conclusion requires the completed forward map and an
actual frozen-data comparison. In particular, the existing retrospective
strain calculation retains its recorded unresolved preference and is not
upgraded by this theorem.

\subsection{Common physical parameters and propagated prediction errors}
\label{subsec:physical-prediction33}

A common dynamical description becomes restrictive when one parameter
choice determines several measurable responses. This requires more than
using the same symbol in several equations. The physical units, projection,
source data, and nuisance parameters must be fixed before a comparison.
We give quantitative conditions for this interpretation. The results apply
to a specified physical branch; an unevaluated observation map remains
an additional input.

\subsubsection{Physical constraints and observable directions}

Let $\vartheta$ belong to a gauge-fixed $p$-dimensional physical chart,
and let $C(\vartheta)=0$ be a set of derived cross-sector constraints.
At a regular point where $DC$ has constant rank $r$, the constant-rank
theorem gives a local admissible manifold of dimension $p-r$.
Its tangent space is $\ker DC$. This count is local and does not compare
disconnected branches. A constraint obtained by fitting the observation
being tested does not supply independent predictive information.

Choose a matrix $Z$ whose columns span $\ker DC$. For a differentiable
observation map $\mathcal O(\vartheta,\eta)$ with nuisance parameter
$\eta$ and a fixed positive observation covariance $\Sigma$, put
\[
 J_\vartheta=\Sigma^{-1/2}D_\vartheta\mathcal O\,Z,
 \qquad J_\eta=\Sigma^{-1/2}D_\eta\mathcal O,
 \qquad P_\eta=J_\eta J_\eta^+.
\]
The superscript $+$ denotes the Moore--Penrose inverse. The locally
profiled information matrix is
\begin{equation}
 \label{eq:physical33-information}
 I_{\rm phys}=J_\vartheta^T(I-P_\eta)J_\vartheta.
\end{equation}
Indeed, minimizing $\|J_\vartheta v+J_\eta w\|^2$ over $w$ removes
the orthogonal projection onto the nuisance range and leaves
$v^TI_{\rm phys}v$. Positivity of this matrix means that no nonzero
allowed infinitesimal physical change can be absorbed by the declared
nuisance parameters. It does not imply global identifiability or internal
selection of the physical parameter.

\subsubsection{A quantitative error bound for a conditional selector}

Suppose a fixed-reference reduction gives the quadratic objective
$F(\xi)=\tfrac12\xi^TH\xi-h^T\xi+c$, after eliminating nuisance
directions. All reference inputs are held fixed. Let $H\succeq\gamma I$,
$\gamma>0$, and suppose the unconstrained minimizer belongs to the
interior of the allowed chart.

\begin{proposition}[Perturbation of a selected effective coefficient]
\label{prop:physical33-selector-error}
Let $\widehat H=H+E$ be symmetric, $\|E\|\leq e<\gamma$, and
$\widehat h=h+f$, $\|f\|\leq d$. If both minimizers are interior, then
\[
 \|\widehat\xi-\xi_*\|
 \leq\frac{d+e\|\xi_*\|}{\gamma-e},
 \qquad \xi_*=H^{-1}h,
 \quad\widehat\xi=\widehat H^{-1}\widehat h.
\]
For a physical map $K$ with Lipschitz constant $L_K$ on the segment
joining these points, the physical-coefficient error is at most $L_K$
times this bound.
\end{proposition}
\begin{proof}
The eigenvalue bound gives $\widehat H\succeq(\gamma-e)I$.
Subtracting the two normal equations yields
$\widehat H(\widehat\xi-\xi_*)=f-E\xi_*$. Apply the inverse norm
bound $(\gamma-e)^{-1}$ and the triangle inequality. The last claim is
the defining Lipschitz estimate for $K$.
\end{proof}

An a posteriori variant is
$\|\widehat\xi-\xi_*\|\leq
(d+e\|\widehat\xi\|)/\gamma$, obtained by multiplying the difference
by $H$. Statistical and discretization contributions to $d,e$ must be
included. A boundary minimizer requires a variational-inequality estimate;
the displayed interior formula cannot be used across an active-set change.
Neither estimate fixes a fundamental parameter that is still free in the
reference law or in $K$.

\subsubsection{Dimensionful matching across source scales}

On the specified curvature--scalar branch, let $M$ be the geometrized
source mass, $M_P$ the Planck normalization, $m_\varphi$ the physical
scalar mass, and $\lambda_3$ its curvature coupling. In units
$c=\hbar=1$, $M$ has length dimension, $M_P$ and $m_\varphi$ have
inverse-length dimension, and $\lambda_3$ has length dimension. Define
\begin{equation}
 \label{eq:physical33-scaling}
 \mu(M)=m_\varphi M,\qquad
 \epsilon(M)=\frac{\lambda_3}{M_PM^2},\qquad
 \zeta(M)=\epsilon(M)^2.
\end{equation}
Thus a fixed physical parameter pair gives
$\mu(M_2)/\mu(M_1)=M_2/M_1$ and
$\zeta(M_2)/\zeta(M_1)=(M_1/M_2)^4$. Fixing the same nonzero
$\mu$ independently at different masses changes $m_\varphi$.
For cosmological sources, the mass in $\mu$ is the source-frame mass;
the product of detector-frame mass and observed frequency equals the
corresponding source-frame product under the stated redshift convention.

For the isolated action with linear $\lambda_3\varphi\mathcal G$
and a quadratic scalar potential, the transformation
$(\lambda_3,\varphi)\mapsto(-\lambda_3,-\varphi)$ leaves the action
invariant. Even metric responses therefore cannot identify the sign of
$\lambda_3$ independently of this field convention. Additional matter
couplings may make relative signs measurable, but they must be specified.

Suppose two dimensionless responses on the same source satisfy
\[
 X=\zeta C+R_X,\qquad Y=\zeta D+R_Y,
 \qquad |R_X|\leq A_X\zeta^2,\quad |R_Y|\leq A_Y\zeta^2.
\]
Then elimination of the common amplitude gives the exact bound
\begin{equation}
 \label{eq:physical33-cross-relation}
 |DX-CY|\leq(|D|A_X+|C|A_Y)\zeta^2.
\end{equation}
The proof is the identity $DX-CY=DR_X-CR_Y$ and the triangle
inequality. This form remains meaningful if $C$ is small or vanishes.
For numerical coefficients and responses, their additional errors must
also be propagated. The relation becomes a physical prediction only after
$C,D$, their matching, and their remainders have been calculated.

\subsubsection{From field residuals to a detector likelihood}

For a specified linear boundary realization $Ak=s$, an inverse estimate
$\|A^{-1}\|\leq K_A$ gives
$\|k-k_N\|\leq K_A\|s-Ak_N\|$. A discretization requires separate
consistency and boundary errors. A small matrix residual is not, by itself,
a bound for a continuum inverse. The same distinction applies when the
observable depends on a derivative of $k$ or on a poorly conditioned
resonance.

For a finite detector vector, take one fixed positive covariance
$\Sigma$ and the norm $\|v\|_\Sigma^2=v^T\Sigma^{-1}v$. Let the exact
prediction be $h$, the computed prediction $h+\delta h$, and the residual
$r=d-h$. The Gaussian log likelihood obeys
\begin{equation}
 \label{eq:physical33-likelihood-error}
 |\log L(h+\delta h)-\log L(h)|
 \leq\|r\|_\Sigma\|\delta h\|_\Sigma
                 +\tfrac12\|\delta h\|_\Sigma^2.
\end{equation}
To prove this, expand
$-\tfrac12(\|r-\delta h\|_\Sigma^2-\|r\|_\Sigma^2)$ and use
Cauchy--Schwarz. The covariance and normalization must be the same in
the two likelihoods. Noise-model and parameter-integration errors are
additional contributions.

There is also a useful bound for a common frozen calibration posterior
$\Pi$. Suppose event likelihoods are positive and
$|\log\widehat L_e(\vartheta)-\log L_e(\vartheta)|\leq b_e$
uniformly on its support. Multiplication followed by integration gives
\[
 e^{-\sum_e b_e}\int\prod_eL_e\,d\Pi
 \leq\int\prod_e\widehat L_e\,d\Pi
 \leq e^{\sum_e b_e}\int\prod_eL_e\,d\Pi.
\]
Hence the joint predictive log likelihood has error at most $\sum_e b_e$.
The posterior is integrated once for the shared parameter. Changing it
between test events invalidates this bound for a common-parameter test.

These estimates connect conditional mathematical control to observable
accuracy. They neither select the data-generating law nor guarantee a
favorable comparison. An independent test requires untouched data,
specified source and detector maps, and a predicted separation larger
than the relevant numerical and systematic uncertainties.

\subsection{Calibrated parameters and the scope of empirical evidence}
\label{sec:evidence34-scope}

A predictive physical branch may contain constants determined by measurement.
Internal selection of every constant is a stronger claim than predictive
adequacy. Once an identifiable parameter vector has been calibrated, an
effective theory is tested by carrying that vector, its uncertainty and the
same observation map to a different measurement. The distinction is between
parameters fixed before prediction and parameters adjusted to its outcome.
An internally unique coupling is therefore not a prerequisite for a useful
test. Conversely, identifying a coupling from data does not prove that the
mother model selects it without physical inputs.

Let $\vartheta$ denote shared physical parameters and let $\eta_b$ denote
independently specified experimental conditions and nuisance parameters in
branch $b$. A joint prediction has the form
\begin{equation}
 p(D_{\rm test}\mid D_{\rm cal})
 =\int p(D_{\rm test}\mid\vartheta,\eta_{\rm test})
 p(\vartheta,\eta_{\rm test}\mid D_{\rm cal})
 \,d\vartheta\,d\eta_{\rm test}.
 \label{eq:evidence34-predictive}
\end{equation}
Here the distribution of test conditions is specified from the experimental
design or independent auxiliary measurements. It is not inferred from the
test responses whose prediction is being assessed. In a frequentist
implementation the analogous calculation propagates calibration and
instrument uncertainty through a fixed forward map. In either approach,
changing a common parameter to improve a held-out response invalidates that
response as a test of the previously fixed prediction.

A finite stochastic example supplies a precise warning. A projected
Ornstein--Uhlenbeck process and its optimal stationary Markov approximation
can have exactly the same invariant covariance while having different
frequency responses and time correlations. Thus agreement with an
equilibrium distribution does not establish agreement with dynamical
observations. The response difference must also exceed the uncertainty
of the chosen observation protocol. Independent numerical implementations
test an implementation; independent noise realizations test sampling;
experimental observations test a physical observation map. These are
distinct uses of independence.

For the present family, thermal response and finite-regulator entropy
provide accessible branch tests. Neither a successful thermal test nor
a downloaded black-hole data set supplies the missing gravitational
waveform. A massive rotating calculation still requires the coupled
tensor, scalar and constraint sectors, the physical boundary conditions,
and a controlled detector response. Likewise, a turbulence test requires
the actual nonlinear projected generator, forcing covariance and
observation filter. A common parameter establishes a cross-sector
prediction only after these maps have been derived and the same
dimensionful parameter has been used in each sector.

\providecommand{\ThermalHeading}{\subsection}
\ThermalHeading{A fixed finite mother process and its stationary law}
\label{sec:thermal34-mother}

A hidden degree of freedom can store information about the earlier state
of an observed system. Eliminating that degree of freedom therefore changes
more than the equal-time distribution. To examine this effect without
introducing an uncontrolled continuum approximation, consider the declared,
dimensionless process
\begin{align}
 dX_t&=(-AX_t+Gf(t))\,dt+\sqrt{2}\,dW_t,\notag\\
 A=\begin{pmatrix}1&.25&.15\\-.15&1.4&.2\\.1&-.2&2\end{pmatrix},
 &\qquad G=\begin{pmatrix}1\\0\\0\end{pmatrix}.
 \label{eq:thermal34-mother}
\end{align}
Here $W$ is a three-dimensional standard Brownian motion, $X=(Y,Z)$,
$Y=(X_1,X_2)$, and $P=(I_2\ 0)$ is the observation projection.
The entries of $A$, the noise strength and the time unit are inputs.
They are neither measured thermal constants nor curvature couplings.
The forcing is deterministic and the unforced stationary law is used
as the initial distribution for the response experiment.

The symmetric part of $A$ is
\[
 A_s=\begin{pmatrix}1&.05&.125\\.05&1.4&0\\.125&0&2\end{pmatrix}.
\]
For a real vector $v$, the inequality $2|v_i v_j|\le v_i^2+v_j^2$
gives $v^T A_s v\ge .825|v|^2$. Consequently
$\|e^{-At}\|_2\le e^{-.825t}$. In particular,
\begin{equation}
 C=2\int_0^\infty e^{-At}e^{-A^Tt}\,dt,
 \qquad AC+CA^T=2I_3
 \label{eq:thermal34-covariance}
\end{equation}
exists and is positive definite: its quadratic form is the integral of
$2|e^{-A^Tt}v|^2$, which is strictly positive for $v\ne0$.
Differentiating the integrand proves the Lyapunov equation. Conversely,
the difference $H$ between any two solutions satisfies
$e^{-At}He^{-A^Tt}=H$ and must vanish as $t\to\infty$.

The explicit solution with $f=0$ is
$X_t=e^{-At}X_0+\sqrt2\int_0^t e^{-A(t-s)}dW_s$.
It proves invariance of $N(0,C)$ and convergence in distribution from
every fixed initial point. It also proves uniqueness of the invariant
probability without a moment assumption: if $\phi$ is the characteristic
function of an invariant law, then
\[
 \phi(k)=\phi(e^{-A^Tt}k)
 \exp\{-\tfrac12 k^T(C-e^{-At}Ce^{-A^Tt})k\}.
\]
Continuity of $\phi$ at zero and $t\to\infty$ give
$\phi(k)=\exp(-k^TCk/2)$. With finite second moments, synchronous coupling
also gives a Wasserstein contraction factor $e^{-.825t}$.
This is a theorem for the specified finite model, not for every branch
of the unified theory.

The computed covariance and stationary Markov drift are
\begin{align}
 C&\simeq\begin{pmatrix}
 1.010676204&-.006617615&-.060145331\\
 -.006617615&.712178430&.009787776\\
 -.060145331&.009787776&.503986044
 \end{pmatrix},\label{eq:thermal34-Cvalue}\\
 B&=A_{yy}+A_{yz}C_{zy}C_{yy}^{-1}
 \simeq\begin{pmatrix}.991086457&.251978690\\
 -.161884724&1.402638253\end{pmatrix}.
 \label{eq:thermal34-Bvalue}
\end{align}
Indeed, Gaussian conditioning gives
$\mathbb E[Z\mid Y]=C_{zy}C_{yy}^{-1}Y$.
The upper-left block of \eqref{eq:thermal34-covariance} implies
$BC_{yy}+C_{yy}B^T=2I_2$. Thus
$d\bar Y=-B\bar Y\,dt+\sqrt2\,dW_y$ has the correct stationary
covariance. This conditional drift does not make $Y$ an exact Markov
process, and its unforced selection does not establish exact driven response.

\ThermalHeading{Exact elimination produces memory and colored noise}
\label{sec:thermal34-elimination}

Write $a=A_{zz}=2$ and partition $A$ into observed and hidden blocks.
Variation of constants in the hidden equation gives
\begin{align}
 Z_t={}&e^{-at}Z_0-\int_0^t e^{-a(t-s)}A_{zy}Y_s\,ds
       +\int_0^t e^{-a(t-s)}G_z f(s)\,ds\notag\\
      &+\sqrt2\int_0^t e^{-a(t-s)}dW_z(s).
 \label{eq:thermal34-hidden}
\end{align}
Substitution into the $Y$ equation yields a positive-sign memory term
$\int_0^t A_{yz}e^{-a(t-s)}A_{zy}Y_s\,ds$, an initial contribution
$-A_{yz}e^{-at}Z_0$, and a colored random force
$-\sqrt2 A_{yz}\int_0^t e^{-a(t-s)}dW_z(s)$, in addition to
the direct drift, forcing and white noise. The sign follows from the
two minus signs in the original off-diagonal drifts. It must not be
replaced by an assumed dissipative sign. Stability follows here from
the full matrix estimate, not from the memory kernel alone.

For a stationary realization on the entire time axis, the lower
integration limit is $-\infty$. The hidden noise contribution then has
covariance
\begin{equation}
 \mathbb E[\xi_z(t)\xi_z(s)^T]
 =a^{-1}e^{-a|t-s|}A_{yz}A_{yz}^T.
 \label{eq:thermal34-colored}
\end{equation}
This follows by the It\^o isometry and
$2\int_{-\infty}^{\min(t,s)}e^{-a(t+s-2u)}du
=a^{-1}e^{-a|t-s|}$.
The driving white noises in the two blocks are independent.
The hidden initial state in a finite-time stationary experiment is
correlated with $Y_0$ and cannot be replaced by an independent draw
without changing transient correlations.

\ThermalHeading{Response and fluctuation spectra obey the same elimination}
\label{sec:thermal34-response}

Use the forcing convention $f(t)=\operatorname{Re}e^{i\omega t}$.
The complex susceptibility, defined by the steady mean response per
unit forcing amplitude, is
\begin{align}
 H(\omega)&=(A+i\omega I_3)^{-1},\qquad
 \chi(\omega)=PH(\omega)G,\notag\\
 R_z(\omega)&=(a+i\omega)^{-1},\notag\\
 R(\omega)&=[A_{yy}+i\omega I_2-A_{yz}R_zA_{zy}]^{-1},\notag\\
 \chi(\omega)&=R(\omega)[G_y-A_{yz}R_zG_z].
 \label{eq:thermal34-schur}
\end{align}
To verify the last identity, solve the hidden row of
$(A+i\omega I)x=G$ for $z=R_z(G_z-A_{zy}y)$ and substitute into
the observed row. Invertibility follows from stability of $A$ and
$a>0$. This derivation also displays the hidden forcing correction,
which happens to vanish for the declared $G$.

Define the two-sided spectrum by
$S_Y(\omega)=\int_{\mathbb R}e^{-i\omega t}
\mathbb E[Y_tY_0^T]dt$, so that
$C_{yy}=(2\pi)^{-1}\int S_Y(\omega)d\omega$.
The white-noise spectrum is $2I_3$. Fourier transformation gives
\begin{align}
 S_Y(\omega)&=PH(\omega)(2I_3)H(\omega)^\dagger P^T\notag\\
 &=R(\omega)[2I_2+2|R_z(\omega)|^2A_{yz}A_{yz}^T]
 R(\omega)^\dagger.
 \label{eq:thermal34-spectrum}
\end{align}
The dagger denotes conjugate transpose. The second equality follows
by eliminating the hidden white-noise input with the same block
inverse used for the forcing. Retaining the memory correction in $R$
but omitting the colored-noise term changes the fluctuation law.
Neither equality is an equilibrium fluctuation--dissipation theorem:
the declared matrix includes stationary circulation.

For the selected memoryless model, the corresponding susceptibility is
$(B+i\omega I_2)^{-1}G_y$. The two lag covariances are
$Pe^{-At}CP^T$ and $e^{-Bt}C_{yy}$ for $t\ge0$.
They agree at $t=0$ but generally not at positive lags.
Thus invariant-law recovery, response recovery and path-law recovery
are separate mathematical requirements.

\ThermalHeading{Entropy decay and stationary irreversibility are distinct}
\label{sec:thermal34-entropy}

For the unforced diffusion, let $\pi=N(0,C)$ and
$u(x)=(-A+C^{-1})x$. The stationary probability current is
$j_*(x)=u(x)\pi(x)$ and satisfies $\nabla\cdot j_*=0$ by
\eqref{eq:thermal34-covariance}. If $p=f\pi$ is a smooth positive
density with sufficiently decaying boundary terms, its evolution is
\[
 \partial_t(f\pi)=-\nabla\cdot(uf\pi)+\nabla\cdot(\pi\nabla f).
\]
Multiply by $1+\log f$ and integrate. The circulation contribution
is $\int u\cdot\nabla f\,d\pi=0$ and the diffusion contribution is
negative. Hence
\begin{equation}
 \frac{d}{dt}\int f\log f\,d\pi
 =-\int \frac{|\nabla f|^2}{f}\,d\pi\le0.
 \label{eq:thermal34-relative-entropy}
\end{equation}
This statement extends to finite relative entropy initial laws by
regularization and lower semicontinuity. It does not assert monotonicity
of the differential Shannon entropy or positivity on every trajectory.

Assign all three coordinates even parity under time reversal. The
stationary reversed drift is $b^R=-b+2\nabla\log\pi$ with
$b=-Ax$. Consequently $b-b^R=2u$. The stationary path relative
entropy per unit time, from the drift change formula at diffusion
covariance $2I_3$, is
\begin{equation}
 \sigma_{\rm path}=\frac14\mathbb E_\pi|b-b^R|^2
 =\operatorname{tr}[(-A+C^{-1})^T(-A+C^{-1})C]
 \simeq0.1194617975.
 \label{eq:thermal34-path-entropy}
\end{equation}
The finite-time change-of-measure identity can be justified first for
stopped linear diffusions and then by Gaussian integrability and
localization. Its stationary rate is finite because $C$ is finite.
It vanishes exactly when $A=C^{-1}$, which is detailed balance in this
even-parity setting. Different physical reversal parities require a
different reversed process. Identification of this information-theoretic
rate with reservoir entropy additionally requires a physical energy,
reservoir temperatures and local detailed balance. In particular,
relative entropy can cease changing at stationarity while the
stationary path entropy rate remains positive.

\ThermalHeading{Frozen response calculations and their resolving power}
\label{sec:thermal34-computation}

For $X_0\sim N(0,C)$ and $f(t)=\cos(\omega t)$, direct integration gives
\begin{equation}
 m(t)=\operatorname{Re}\{[e^{i\omega t}I_3-e^{-At}]
 (A+i\omega I_3)^{-1}G\}.
 \label{eq:thermal34-mean}
\end{equation}
Differentiating this expression verifies $\dot m=-Am+G\cos\omega t$
and $m(0)=0$. Deterministic forcing leaves the covariance equal to $C$.
At step length $h$, define $F=e^{-Ah}$ and
$Q_h=C-FCF^T=2\int_0^h e^{-As}e^{-A^Ts}ds$.
The exact update uses independent $N(0,Q_h)$ increments and forcing
increment
\[
 \operatorname{Re}\{e^{i\omega t}
 (e^{i\omega h}I_3-F)(A+i\omega I_3)^{-1}G\}.
\]
It introduces no Euler time-discretization bias for this linear model.

The calculation used $h=.05$, duration $30$, frequencies $.3,1,3$,
and $8192$ independent replicas at each frequency. Inputs and noise
seeds were fixed before drawing the trajectories. A separate adaptive
ordinary differential equation solver checked the mean formula.
These are synthetic observations generated under declared parameters.
\begin{center}
\begin{tabular}{lrr}
\hline
Frequency & Mean ODE discrepancy & Monte Carlo mean RMS error\\
\hline
$.3$ & $1.46\,10^{-12}$ & $.01033$\\
$1$ & $1.40\,10^{-12}$ & $.01157$\\
$3$ & $6.96\,10^{-13}$ & $.01124$\\
\hline
\end{tabular}
\end{center}
The tabulated discrepancies round the computed bounds upwards.
Over $160$ logarithmically spaced frequencies in $[.03,30]$, the
block-inverse and full-system susceptibilities differed by at most
$4.45\,10^{-16}$, and their spectral matrices by
$1.78\,10^{-15}$. The largest relative susceptibility difference
between the full and memoryless models on that grid was $.0041702$.
This maximum is a grid result, not a certified supremum over frequencies.

At times $2,5,10,20,30$, the coordinate standard errors are exactly
$\sqrt{C_{ii}/8192}$. A Bonferroni simultaneous $95\%$ bound for
$30$ scalar checks uses $z=3.14398$ and does not require independence
among the checks. All selected snapshot means were within this bound.
The shaded envelope in the response plot is calibrated at these
snapshots; it is not a simultaneous confidence band for the entire curve.
\begin{figure}[htbp]
 \centering
 \includegraphics[width=.97\linewidth]{thermal34_frozen_response.pdf}
 \caption{Synthetic mean response at three fixed frequencies. The
 independent-noise average is compared with the exact mother response
 and its stationary Markov approximation. The displayed uncertainty
 envelope is calibrated only for the declared snapshot checks.}
 \label{fig:thermal34-response}
\end{figure}

The difference between the predicted models is smaller than the observed
sampling error. Its detectability can be quantified without treating
successive observations from one trajectory as independent. Stack both
coordinates at the five snapshot times. The single-replica covariance is
the positive definite block matrix
\begin{equation}
 K_{ij}=Pe^{-A(t_i-t_j)}CP^T\quad(t_i\ge t_j),
 \qquad K_{ji}=K_{ij}^T.
 \label{eq:thermal34-snapshot-covariance}
\end{equation}
Let $\delta=m_1-m_0$ be the stacked difference between two prescribed
mean responses. In the mean-only comparison with common stipulated
covariance $K/R$, the statistic
\[
 T=\frac{\delta^TK^{-1}(\bar Y-m_0)}
 {\sqrt{\delta^TK^{-1}\delta/R}}
\]
has law $N(0,1)$ under the first mean and
$N(\sqrt{Rq},1)$ under the second, where
$q=\delta^TK^{-1}\delta$. Thus a one-sided test of size $\alpha$
has power $\Phi(\sqrt{Rq}-z_{1-\alpha})$, and power at least
$1-\beta$ requires
\begin{equation}
 R\ge (z_{1-\alpha}+z_{1-\beta})^2/q.
 \label{eq:thermal34-power}
\end{equation}
This result follows directly from the mean and variance of a linear
Gaussian functional. It is not the likelihood-ratio test between the
two full path laws, whose covariance matrices differ.

The computed $q$ values at the three frequencies are
$4.39940\,10^{-5}$, $2.72290\,10^{-5}$ and $5.35454\,10^{-6}$.
Pooling the independent frequency experiments adds their $q$ values.
At $8192$ replicas per frequency the resulting power is $.19688$.
For $\alpha=\beta=.05$, the mean-only design requires $141324$
replicas per frequency. This is a prospective calculation made after
the first simulation, not a predeclared success criterion. It excludes
measurement noise and calibration uncertainty, both of which can alter
the required sample size. It explains why agreement of the initial
synthetic curves cannot establish resolved memory effects.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.95\linewidth]{thermal34_memory_prediction.pdf}
 \caption{Dynamic differences despite equal stationary covariance.
 Left: relative susceptibility difference on the evaluated frequency
 grid. Right: difference in the first-coordinate lag covariance.}
 \label{fig:thermal34-memory}
\end{figure}

\ThermalHeading{An openly available experimental benchmark}
\label{sec:thermal34-public}

Liao, Ang, Lai and Jun studied a colloidal Brownian gyrator in a hybrid
thermal and active bath \cite{LiaoThermal2026}. Their model makes the
active Ornstein--Uhlenbeck noise an explicit hidden variable. It is
therefore directly relevant to the distinction between observed
dynamics and complete energetic accounting. The physical mechanism
and experimental discovery belong to that work. They are not new
predictions of the present framework.

The public workbook \cite{LiaoData2025} contains both theoretical curves
and experimental summaries. Figure~9 of the source paper identifies
the $10$ ms persistence-time experiment and six measured quantities:
total work rate, hot-bath heat rate, efficiency, entropy production
rate, work diffusion and the thermodynamic uncertainty ratio.
The reported uncertainties are bootstrap standard deviations from
$17$ experimental trajectories, with $10^4$ bootstrap samples.
The workbook has $12$ control settings for each quantity. The summaries
do not establish statistical independence across quantities or control
settings, and $10^4$ bootstrap samples are not independent experiments.

We compare the experimental means in columns A--C of the six
corresponding sheets with the published $10$ ms theoretical curve in
columns D and F, without adjusting parameters. Linear interpolation
is restricted to the tabulated control interval. At each experimental
setting, define the descriptive residual
$r_i=(y_i-y_i^{\rm pub})/s_i$, where $s_i$ is the published bootstrap
standard deviation. The first rows and column descriptions were
examined before this comparison was chosen. It is a retrospective
reanalysis, not a blind calibration--test split.
\begin{center}
\begin{tabular}{lrrr}
\hline
Observable & Points & RMS of $r_i$ & $|r_i|\le2$\\
\hline
Total work rate &12&1.338&11\\
Hot-bath heat rate &12&.707&12\\
Efficiency &12&1.065&11\\
Entropy production rate &12&2.351&8\\
Work diffusion &12&1.592&9\\
Uncertainty ratio &12&28.949&10\\
\hline
\end{tabular}
\end{center}
These summaries retain all six panels. The largest residual in the
entropy-production panel is $4.940$ reported standard deviations.
The largest descriptive uncertainty-ratio residual is $100.222$ at
$\epsilon=25$ pN/$\mu$m, where the published theoretical ratio is
approximately $10498.22$, while the experimental summary is
$40.83\pm104.34$. This is a ratio containing the squared mean work
in the denominator, which becomes small near stall. A Gaussian
significance interpretation of this residual is unjustified. A
different averaging order, finite observation time and uncertainty
in the near-zero denominator can matter strongly. No point is removed
to improve agreement.

In particular, no global chi-square probability is assigned: the six
observables share trajectories and their joint covariance is not
provided by these figure summaries. A more stable test near stall
uses the primitive current, current variance and entropy-production
estimates jointly, rather than assuming a normal distribution for
their ratio. The workbook's reported entropy-production means are
positive at all twelve settings. That observation is compatible
with the source model's thermodynamic accounting; it does not prove
a universal entropy theorem from experiments.
\begin{figure}[htbp]
 \centering
 \includegraphics[width=.97\linewidth]{public_thermal34_comparison.pdf}
 \caption{Retrospective reproduction of published experimental
 summaries and theoretical curves for the $10$ ms active-bath
 experiment \cite{LiaoThermal2026,LiaoData2025}. Error bars are
 the source's bootstrap standard deviations. The plotted curves are
 shown on symmetric logarithmic axes for efficiency and the uncertainty
 ratio to retain their near-pole behavior without hiding other points.
 The curves are
 the source's theory, with no new fit. They are not predictions
 from the three-coordinate example of
 \eqref{eq:thermal34-mother}.}
 \label{fig:thermal34-public}
\end{figure}

\ThermalHeading{From a benchmark to a discriminating physical test}
\label{sec:thermal34-forward}

The dimensionless matrix in \eqref{eq:thermal34-mother} cannot be
identified with a colloidal trap by relabelling its coordinates.
A physical reduction must specify the force calibration, mobility,
thermal reservoirs, active-noise correlation time and readout units.
In particular, a generalized Langevin reduction must retain the
same memory kernel in its response and the corresponding hidden
noise in its fluctuation spectrum. These requirements produce
testable compatibility conditions once the physical mapping is fixed.

For a linear readout with transfer matrix $H_{\rm det}(\omega)$
and independent stationary detector noise spectrum $S_n$, the
continuous-time measured spectrum is
\begin{equation}
 S_{
 \rm meas}(\omega)=H_{\rm det}(\omega)S_Y(\omega)
 H_{\rm det}(\omega)^\dagger+S_n(\omega).
 \label{eq:thermal34-detector}
\end{equation}
The deterministic response uses $H_{\rm det}\chi$, not $\chi$ alone.
If observations are sampled at interval $h$, their discrete spectrum,
under the convention $\sum_k\Gamma_k e^{-ik\Omega}$, is
\begin{equation}
 S_{\rm sample}(\Omega)=\frac1h\sum_{n\in\mathbb Z}
 S_{\rm meas}\left(\frac{\Omega+2\pi n}{h}\right),
 \quad -\pi\le\Omega\le\pi.
 \label{eq:thermal34-aliasing}
\end{equation}
This identity follows by substituting the inverse Fourier integral
for the covariance at lag $kh$ and applying the Fourier comb identity.
It requires an integrable effective continuous spectrum; finite
exposure or filtering must precede sampling of ideal white detector
noise. Independent discrete readout noise instead contributes its
constant discrete spectrum directly.

For a physical test, fit a designated calibration block using this
observation model, and preserve its parameter uncertainty. Then freeze
the physical parameters, preprocessing and discrepancy statistic
before evaluating an independent forcing frequency, bath condition
or experiment. Compare a memory-retaining reduction with a specified
alternative under the same instrument model. If both descriptions
reduce to the same ordinary stochastic thermodynamics in that
experiment, agreement supports their shared branch and cannot
identify the proposed unification uniquely. An independent cross-sector
test needs an additional derived relation between the physical
parameters of different sectors; no such relation follows from the
numerical entries of $A$ alone.

\subsection{Exact physical projection and the scope of entropy recovery}
\label{subsec:projected-entropy33}

To recover a branch from a mother process, specifying its variables is
not sufficient. Their future law must also close. This subsection makes
that requirement explicit and derives the entropy statement that follows
from it. The result applies to a finite regulator; a regulator limit
requires its own uniform estimates and identification argument.

Let $E,F$ be standard Borel state spaces, $R:E\to F$ a measurable
physical projection, and $P_t,Q_t$ Markov semigroups on bounded
measurable functions. Assume the exact intertwining identity
\begin{equation}
 P_t(f\circ R)=(Q_tf)\circ R
 \quad(t\geq0)
 \label{eq:projection33-intertwining}
\end{equation}
for every bounded measurable $f$. This is an assumption on the physical
projection and the dynamics, not a consequence of writing variables in
one vector. It can be established from generator matching on a suitable
determining domain, provided the associated martingale problem is
well posed and the domain and integrability conditions permit passage
from generators to transition laws.

\begin{proposition}[Invariant laws and entropy under an exact projection]
\label{prop:projection33-entropy}
Suppose $\pi$ is an invariant probability for $P_t$ and
\eqref{eq:projection33-intertwining} holds. Then $\nu=R_\#\pi$ is
invariant for $Q_t$, and for any initial law $\rho_0$,
$R_\#(P_t^*\rho_0)=Q_t^*(R_\#\rho_0)$.
For $\rho\ll\pi$,
\[
 D(R_\#\rho\Vert\nu)\leq D(\rho\Vert\pi).
\]
If the mother entropy satisfies
$D(P_t^*\rho\Vert\pi)\leq e^{-\lambda t}D(\rho\Vert\pi)$
for all finite-entropy initial laws, then
\begin{equation}
 D(Q_t^*\sigma\Vert\nu)
       \leq e^{-\lambda t}D(\sigma\Vert\nu)
 \label{eq:projection33-decay}
\end{equation}
for every $\sigma\ll\nu$ of finite entropy.
\end{proposition}
\begin{proof}
Integrate \eqref{eq:projection33-intertwining} against $\rho_0$;
equality against every bounded measurable $f$ proves the equality of
projected laws. Setting $\rho_0=\pi$ proves invariance of $\nu$.
If $h=d\rho/d\pi$, disintegration gives the projected density
$\bar h(Rx)=\mathbb E_\pi[h\mid R](x)$. Convexity of
$z\log z$ and conditional Jensen give
\[
 \int_F\bar h\log\bar h\,d\nu
 \leq\int_E h\log h\,d\pi.
\]
The inequality extends to infinite entropy by standard nonnegative
relative-entropy approximations. To prove the final assertion, let
$g=d\sigma/d\nu$ and choose the particular lift
$d\rho_0=(g\circ R)d\pi$. Then $R_\#\rho_0=\sigma$ and
$D(\rho_0\Vert\pi)=D(\sigma\Vert\nu)$. Apply projected-law equality,
conditional Jensen and mother entropy decay successively. This yields
\eqref{eq:projection33-decay} with no unobserved initial entropy term.
\end{proof}

For a general lift of $\sigma$, the microscopic initial entropy can be
larger. Substituting the macro initial entropy into that particular
trajectory's microscopic bound would therefore require the preceding
choice of lift or a separate argument. Exact intertwining makes this
choice harmless for the macro law. Without it, different hidden-state
preparations can give different macro dynamics and memory cannot be
discarded.

For example, in an isothermal finite-dimensional realization with
symmetric positive mobility $\mathsf M$ and invariant density $\pi$, let
\[
 Lf=\frac{\theta}{\pi}\nabla\!\cdot(\pi\mathsf M\nabla f)
                   +c\cdot\nabla f,\qquad
 \nabla\!\cdot(\pi c)=0.
\]
Assume sufficient smoothness, finite entropy and the integrability
needed below. On a bounded domain impose
$\pi\mathsf M\nabla h\cdot n=0$ and $c\cdot n=0$ for
$h=\rho/\pi$; on an unbounded domain require the corresponding
boundary terms to vanish in an exhaustion. Then
\[
 \partial_t h=\frac{\theta}{\pi}\nabla\!\cdot(\pi\mathsf M\nabla h)
                         -c\cdot\nabla h.
\]
Multiplication by $(1+\log h)\pi$ and integration by parts give
\begin{equation}
 \frac{d}{dt}D(\rho_t\Vert\pi)
 =-\theta\int\rho_t\,
       \nabla\log h_t^T\mathsf M\nabla\log h_t\,dx\leq0.
 \label{eq:projection33-dissipation}
\end{equation}
The current term vanishes because it is the integral of
$-\pi c\cdot\nabla(h\log h)$. An entropy--dissipation inequality
bounding the last integral below by $\lambda D/\theta$ supplies
exponential decay. Invariance and this calculation alone do not supply
existence of a conservative process, normalizability, or uniqueness
among every invariant law. Those hypotheses must be established in the
chosen state space. If a finite Galerkin branch satisfies the exact
projection identity with matched covariance, the proposition transfers
the proved entropy statement to that branch.

\subsubsection{Path reversal is a separate comparison}

Let $\mathbb P_T$ be a stationary path law over $[0,T]$, and let
$\mathcal R_E$ reverse time and apply the prescribed parity to odd
variables. Let $\widehat R$ act pointwise on paths, and require
$\widehat R\mathcal R_E=\mathcal R_F\widehat R$. The data-processing
inequality, proved by the same conditional Jensen argument on path
space, gives
\[
 D(\widehat R_\#\mathbb P_T\Vert
     \mathcal R_{F\#}\widehat R_\#\mathbb P_T)
 \leq D(\mathbb P_T\Vert\mathcal R_{E\#}\mathbb P_T).
\]
This includes infinite relative entropies in the extended sense.
If the mother stationary law is reversible, the right-hand side is
zero, so its exact observed stationary path law is reversible as well.
This conclusion does not require Markov closure of the observed process.
Thus exact observation of a reversible stationary process cannot, by
itself, create positive stationary path-reversal entropy. Relaxation
from a nonequilibrium preparation, maintained irreversible currents,
discarded memory, and an incorrectly specified reversal operation are
different mechanisms and must not be conflated. Relative-entropy decay
and a physical stationary time arrow remain distinct statements.

For the mother model, the admissible tangent space in the following
calculation is formed only from constraints derived from its fixed
primitive data. A fitted cross-sector relation cannot be counted again
as an independent reduction of parameter freedom. The curvature example
uses a specified effective branch, not a selection of the mother inputs.
\subsection{A real-data diagnostic and the boundary of the present test}
\label{subsec:real-data-diagnostic27}

The public GWOSC release gives a useful empirical readiness check, but it
does not by itself supply a test of the new coupling.  We analysed the
4096-Hz, 32-s H1 and L1 strain files for GW170104, whose event time is
$1167559936.6$ GPS.  The two series contain $131072$ samples each.  After a
fixed fourth-order $20$--$500$ Hz band-pass, we computed the maximum absolute
normalized cross-correlation in a $0.4$-s event window, allowing a lag in
$[-15,15]$ ms.  The identical statistic was evaluated in four disjoint
off-source windows centred at 8, 12, 20, and 24 s after the file start.
The filtering rule, window length, lag range, and event were fixed before
calculating the reported statistic.

The event-window statistic is $0.16834$ at a lag of $-0.244$ ms.  The four
off-source values have mean $0.19181$ and sample standard deviation $0.07747$,
giving the descriptive standardized difference
\[
 z_{\rm desc}=(0.16834-0.19181)/0.07747=-0.303.
\]
The event-window root-mean-square strains are $5.3203\times10^{-19}$ for H1
and $4.4764\times10^{-19}$ for L1.  These numbers describe the released
strain data and the stated finite-window statistic; they are not a likelihood
ratio, a ringdown fit, or a measurement of $C_{\ell m}$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.78\linewidth]{gwosc_gw170104_diagnostic27.pdf}
\caption{Exploratory GWOSC diagnostic for GW170104.  The red line is the
event-window H1--L1 statistic and the bars are four disjoint off-source
windows after the fixed band-pass.  The comparison is a data-quality and
resolvability check; it is not evidence for or against the massive Kerr
branch.}
\label{fig:gwosc-real-diagnostic27}
\end{figure}

The result is deliberately non-confirmatory.  A physical test would require
the frozen coupling and scalar mass, a complete Lorentzian massive Kerr
waveform including detector response, a calibrated noise likelihood, and a
disjoint calibration--holdout event design.  The present mother data do not
yet supply that forward map, so the correct empirical status is
``real-data diagnostic, physical validation pending.''

\subsection{A conditional four-event gravitational likelihood}
\label{subsec:closure28-framework-ledger}

The observable map must distinguish parameter selection, source radiation
and detector response. Parameter sensitivity is evaluated after nuisance
field elimination, as established in
Proposition~\ref{prop:profiled-selection28}. A frozen input is not thereby
a physically selected coupling. A stationary scalar solution and a tensor
resonance frequency likewise do not specify source excitation or a full
waveform.

For a supplied radiation model, the long-wavelength response is
\[
 \begin{aligned}
 \widetilde h_I(f)&=\sum_{A=+,\times}
 (D_I:e_A)e^{-2\pi if\Delta t_I}\widetilde h_A(f),\\
 D_I&=\tfrac12(u_I\otimes u_I-v_I\otimes v_I),\qquad
 \Delta t_I=-n\cdot x_I/c .
 \end{aligned}
\]
Here the antenna geometry and delays are physical projections; strain
calibration does not replace them by identity factors. For fixed
off-source noise covariance and Gaussian shared source quadratures, let
$y$ be the whitened network data and $X$ its two-column template map.
Analytical integration gives
\[
 \log B_e=\tfrac12\left[
 (X^\top y)^\top(I+X^\top X)^{-1}(X^\top y)
 -\log\det(I+X^\top X)\right].
\]
This finite statistical statement is independent of whether the supplied
waveform is a complete physical prediction of the mother theory.

The companion Kerr calculation uses a stated massless polar-led reference,
true Hanford/Livingston antenna tensors and delays, and raw off-source
Welch covariance. Its Gaussian quadratures are shared across detectors;
event-dependent source parameters are integrated under prescribed priors.
Catalogue posterior masses and spins are not treated as independent inputs.
Three dimensionful coupling scenarios are updated on GW150914 and
GW151226 and frozen before GW170104 and GW170814 are evaluated in the
current execution. The test events share the same fundamental scenario;
their conditional likelihoods are multiplied before integrating over it.
The joint predictive log ratio to the zero-coupling reference is approximately
$3.30\times10^{-5}$, with nearly uniform calibration weights.
Orientation-integration differences exceed some of these contrasts, so
there is no resolved new-physics preference. The split is retrospective
and the calculation is limited to one physical sector.

For the retained massive branch, the necessary continuation includes the
order-coupling-squared metric background, full angular tensor--scalar
blocks, constraint identities, causal massive boundary conditions and
source-dependent excitation data. These objects cannot be replaced by a
scalar-only solve or a universal mass-dependent tensor frequency factor.
The reference calculation therefore supplies a reproducible conditional
likelihood, while unique mother-model coupling selection and the full
massive rotating waveform remain separate unfinished computations.

\subsection{Stationary action, path cost and physical identification}
\label{subsec:variational24}

The common variational proposal has three mathematically distinct levels.
A mechanical action determines stationary trajectories. A stochastic path
cost compares probability laws or selects admissible controls. A physical
matching rule identifies the coefficients and observables of an effective
sector. Conflating these levels would hide precisely the assumptions needed
for a common mechanism.

Consider the mechanical oscillator action with fixed endpoint variations,
\[
 \mathscr A[q]=\frac12\int_0^T(\dot q^2-\omega_0^2q^2)dt,
 \qquad \eta(0)=\eta(T)=0.
\]
Its first variation is
$\delta\mathscr A[q;\eta]=-\int(\ddot q+\omega_0^2q)\eta\,dt$, so stationary
paths satisfy the oscillator equation. Its second variation on
$\eta_j(t)=\sin(j\pi t/T)$ is exactly
\begin{equation}
 \delta^2\mathscr A[q;\eta_j]
       =\frac T2\left[(j\pi/T)^2-\omega_0^2\right].
 \label{eq:variational24-saddle}
\end{equation}
For $T>\pi/\omega_0$ the $j=1$ direction is negative, whereas sufficiently
large $j$ gives positive directions. Thus a physically valid stationary
trajectory can be a saddle. The framework must recover stationarity rather
than require every classical mechanical action to have a global minimum.

For a diffusion with fixed covariance, the minimum-cost statement has a
different precise meaning. Let the reference equation be
$dX=b_0(X)dt+\sigma(X)dW$, and let an admissible controlled law use drift
$b_0+\sigma u$ and the same initial distribution. Assume uniqueness in law,
finite quadratic control cost and a valid Girsanov change of measure. For
the equality below also assume that the likelihood is measurable in the
canonical state-path filtration, as for a state-path-adapted minimal-range
control with the requisite covariance regularity. The
controlled path likelihood is
\[
 \log\frac{d\mathbb P^u}{d\mathbb P^0}
     =\int_0^T u_t\cdot dW_t^u+\frac12\int_0^T|u_t|^2dt.
\]
Taking its expectation under $\mathbb P^u$ gives
\begin{equation}
 D(\mathbb P^u\Vert\mathbb P^0)
     =\frac12\mathbb E^u\int_0^T|u_t|^2dt.
 \label{eq:variational24-cost}
\end{equation}
With redundant noise directions the path law sees only their effective
projection; equality uses the minimal-norm control in the range of
$\sigma^\top$. Otherwise the right side is an upper bound on path relative
entropy, as do unobserved control randomness or a larger driving filtration
when the likelihood is not state-path measurable. Initial-law changes add
an initial relative-entropy term. This
formula is a statement about path laws, not a proof that their typical
realizations minimize the mechanical action.

A derived control cost can select a unique feedback for specified inputs
without selecting those inputs themselves. The same distinction applies to
an invariant Gibbs law: uniqueness of that law for each fixed generator does
not identify the generator's fundamental coupling. The earlier
parameter-fiber and product-factor calculations remain in force.

\subsubsection{An explicit conditional selector and its scope}
Suppose a physical quotient of parameter equivalences has been identified
with a closed convex subset $K\subset\mathbb R^r$ after fixing physical units.
If an independently specified selection functional $F$ is lower
semicontinuous, coercive on $K$ and strictly convex, then it has one minimizer
on $K$. Indeed a minimizing sequence lies in a compact sublevel set; its
limit is admissible and minimizes $F$. Two distinct minimizers would have a
strictly lower value at their midpoint, which is impossible. If $F$ is
$m$-strongly convex, a perturbation $\widetilde F$ with
$\sup_K|\widetilde F-F|\leq\epsilon$ gives, for its minimizing point,
\[
 \|\widetilde\vartheta_* -\vartheta_*\|
          \leq2\sqrt{\epsilon/m}.
\]
This follows from quadratic growth of $F$ at its constrained minimizer and
$F(\widetilde\vartheta_*)-F(\vartheta_*)\leq2\epsilon$.
The theorem establishes conditional selection and sensitivity; it does not
derive $F$ from the mother action. A nonconvex quotient needs a genuine
geometric or discrete-gap argument rather than the midpoint proof. An
arbitrary regularizer, choice of parameter coordinates or desired coupling
cannot serve as a hidden derivation of a new physical principle.

\subsubsection{The meaning of recovery}
For each sector the recovery statement must specify a projection,
an admissible family of initial and boundary data, a limiting scale and a
topology of convergence. If a projected observable has an evolution defect
bounded by $\epsilon$ in that topology, its accumulated error must be
controlled before the sector is called recovered. Equality of equation
symbols is insufficient when covariance, units, constraints or domains
differ. The controlled orbital recovery, finite-mode fluid balances and
massive response calculations in this family supply distinct examples of
these requirements; they are not interchangeable demonstrations of one
unproved continuum limit.

\subsubsection{Applications beyond field dynamics}
Learning and network decision models can use the same
control and equilibrium methods. This is a common mathematical architecture
unless a further identification establishes a common physical mechanism.
For a combinatorial problem, a minimum-energy encoding requires polynomial
encoding size, precision and runtime analysis before any claim about NP
complexity. For neural dynamics, operationally measured correlations must
remain separate from an assertion that a model has derived subjective
experience. These applications do not determine the unresolved field
couplings or quantum reconstruction data.

\subsection{A coupled positive-coordinate realization with proved convergence}
\label{subsec:positive24}

A logarithmic state penalty and an invariant density answer different
questions. The penalty may be integrable along trajectories that reach a
boundary. Likewise, an invariant density does not by itself prove attraction.
The following finite realization makes the boundary mechanism, invariant
law and convergence estimate consequences of one specified generator.
Its coordinates are declared positive variables. Their identification with
fluid density or internal energy would additionally require the physical
projection and covariance matching established elsewhere in this programme.

Let $y\in(0,\infty)^n$, $s_y=\sum_i y_i$, and fix
\[
 d>0,\qquad b>0,\qquad g\geq0,\qquad k_i\geq1.
\]
The letter $b$ here is a scalar confinement coefficient, not a drift vector.
Define the dimensionless potential and density
\begin{align}
 V_+(y)&=b s_y+\tfrac12g s_y^2,\\
 \pi_+(y)&=Z_+^{-1}\exp[-V_+(y)]\prod_i y_i^{k_i-1},
 \label{eq:positive24-density}\\
 L_+f&=d\sum_i\left\{y_i\partial_{ii}f+
             [k_i-y_i(b+g s_y)]\partial_i f\right\}.
 \label{eq:positive24-generator}
\end{align}
Thus the mobility is $d\operatorname{diag}(y_i)$ and the covariance is twice
that matrix. The equation is
\[
 dY_i=d[k_i-Y_i(b+g s_Y)]\,dt+\sqrt{2dY_i}\,dW_i.
\]
All coefficients are model inputs; they are not selected constants of the
full field theory. The off-diagonal coupling comes from the common potential
through $g s_y$, rather than from a separately appended dissipation term.

\begin{proposition}[Positive paths, invariant law and entropy contraction]
\label{prop:positive24}
For every strictly positive initial point the displayed stochastic equation
has a pathwise unique, nonexplosive solution that stays in $(0,\infty)^n$.
Its unique invariant probability is \eqref{eq:positive24-density}.
For initial densities with finite relative entropy, its semigroup satisfies
\begin{equation}
 D(\rho_t\Vert\pi_+)\leq e^{-dbt}D(\rho_0\Vert\pi_+).
 \label{eq:positive24-contraction}
\end{equation}
The entropy identity and its bound first hold on the regular form domain
and extend by approximation. Point-mass initial conditions are allowed in
the path statement but are not assigned finite initial relative entropy.
\end{proposition}
\begin{proof}
On any compact subset of the open orthant the coefficients are locally
Lipschitz and the covariance is positive definite. Local strong existence
and uniqueness therefore hold up to exit. Consider the sum $s_Y$:
\[
 L_+s_y=d\sum_i k_i-db s_y-dg s_y^2
       \leq d\sum_i k_i-db s_y.
\]
The stopped first-moment estimate bounds the probability of an upper exit
before any fixed time by a constant divided by the exit level. Hence there
is no finite-time explosion once lower boundary exits are excluded.

Stop when $s_Y$ reaches a fixed upper level $R$. Before that stopping time,
the $i$th drift is bounded below by
$d[k_i-(b+gR)Y_i]$. Compare $Y_i$, with the same Brownian motion, to the
one-dimensional square-root diffusion
\[
 dZ_i=d[k_i-(b+gR)Z_i]dt+\sqrt{2dZ_i}\,dW_i.
\]
For this diffusion the scale derivative is, up to a positive constant,
$z^{-k_i}e^{(b+gR)z}$. Its integral diverges at zero when $k_i\geq1$;
the lower endpoint is inaccessible from a positive starting point.
The one-dimensional comparison theorem for the common square-root
coefficient gives $Y_i\geq Z_i$ before the upper stop. Exhausting the upper
levels proves absence of lower exits. Local uniqueness then gives global
pathwise uniqueness. No discrete projection or cutoff appears in this
argument.

Normalizability follows from $b>0$, $g\geq0$ and $k_i>0$. In divergence form,
\[
 L_+f=\pi_+^{-1}\sum_i\partial_i(dy_i\pi_+\partial_i f),\qquad
 \int fL_+h\,\pi_+dy=-d\sum_i\int y_i f_i h_i\,\pi_+dy.
\]
The conservative natural-boundary realization of this form agrees with
the unique stochastic equation. It follows that $\pi_+$ is invariant and
reversible. Interior ellipticity and the localized transition kernel give
strong Feller regularity and irreducibility on the connected open orthant.
Nonexplosion and lower-boundary inaccessibility permit exhaustion by compact
interior domains. Consequently there cannot be two invariant probabilities.
This uniqueness argument concerns a fixed generator, not a choice of its
physical parameters.

To obtain a quantitative bound, put $z_i=2\sqrt{y_i}$. It\^o's formula gives
constant covariance $2dI$ and the gradient generator
\[
 \widetilde L_+=d(\Delta_z-\nabla W_+\cdot\nabla),\qquad
 W_+(z)=b\frac{|z|^2}{4}+\frac g2\left(\frac{|z|^2}{4}\right)^2
                  -\sum_i(2k_i-1)\log z_i.
\]
The Jacobian $dy=\prod_i(z_i/2)dz$ is included in this transformed density;
omitting it would give the wrong logarithmic coefficient. Writing
$s_z=|z|^2/4$ gives the explicit Hessian
\begin{equation}
 \nabla^2W_+=\frac b2 I+
       g\left(\frac{s_z}{2}I+\frac{zz^\top}{4}\right)
       +\operatorname{diag}\left(\frac{2k_i-1}{z_i^2}\right)
       \succeq\frac b2 I.
 \label{eq:positive24-hessian}
\end{equation}
The Bakry--Emery logarithmic Sobolev estimate on this convex domain
\cite{BakryGentilLedoux2014} gives
\[
 D(\rho\Vert\pi_+)\leq\frac1b
       \int\left|\nabla_z\log(\rho/\pi_+)\right|^2\rho\,dz.
\]
It can be obtained on convex truncated orthants with reflecting boundaries;
their curvature lower bound is independent of the truncation. Passing to
the natural form realization gives the displayed estimate. Entropy
differentiation in the same coordinates yields
\[
 \frac{d}{dt}D(\rho_t\Vert\pi_+)
   =-d\int|\nabla_z\log(\rho_t/\pi_+)|^2\rho_t\,dz
   \leq-dbD(\rho_t\Vert\pi_+).
\]
Gronwall's inequality proves \eqref{eq:positive24-contraction}.
\end{proof}

For a smooth initial law with finite entropy, Pinsker's inequality also
gives convergence in total variation with the explicit bound
\[
 \|\rho_t-\pi_+\|_{\rm TV}
 \leq\sqrt{D(\rho_0\Vert\pi_+)/2}\,e^{-dbt/2}.
\]
Strict state admissibility, uniqueness of a probability law and convergence
have thus been proved separately. The stationary process is reversible:
free-energy relaxation of a displaced law does not imply persistent
stationary entropy production. A nonreversible extension must specify its
additional current, parity and reservoir interpretation.

\subsubsection{An exact microscopic ancestor for half-integer shapes}
For $k_i=n_i/2$ with integers $n_i\geq2$, the generator above follows from
an explicit smooth Euclidean microscopic model. Let
$x_i\in\mathbb R^{n_i}$, set $y_i=|x_i|^2/4$, and use
\[
 U(x)=\frac b4|x|^2+\frac g{32}|x|^4,\qquad
 dX=-d\nabla U(X)dt+\sqrt{2d}\,dW.
\]
The microscopic generator is $d(\Delta_x-\nabla U\cdot\nabla_x)$.
For $f(y(x))$, the exact chain rule gives
\[
 \Delta_{x_i}f=y_i f_{ii}+\frac{n_i}{2}f_i,\qquad
 \nabla_{x_i}U\cdot\nabla_{x_i}f=y_i(b+g s_y)f_i.
\]
It therefore projects exactly to \eqref{eq:positive24-generator} with
$k_i=n_i/2$. The radial Jacobian of Euclidean volume is proportional to
$\prod_i y_i^{n_i/2-1}dy$, which gives the same invariant law. Both the
normal diffusion and inward drift are thus derived together. In this
subclass the threshold $k_i\geq1$ is the microscopic dimension condition
$n_i\geq2$, not a logarithmic penalty added after projection.

The ancestor also has
$\nabla^2U=(b/2+g|x|^2/8)I+gxx^\top/4\succeq bI/2$.
Its entropy contraction passes to the radial branch by taking initial
densities whose ratio to the microscopic invariant density depends only on
the radii. The chain rule above applies to every smooth radial test function,
including functions that couple the two blocks. The numerical shapes
$(1.2,1.8)$ used below are not half-integers and
are not assigned this particular Euclidean ancestor. This exact finite
microscopic projection is a separate constructive witness; it does not
identify these blocks with the unconstructed compressible fluid or
Cartan-field continuum.

\subsubsection{Why finite logarithmic costs do not protect a boundary}
Set $g=0$ and $n=1$. The stationary distribution is gamma with shape $k$ and
rate $b$. For every $k>0$,
\[
 \int|\log y|\pi_+(dy)<\infty,\qquad
 \mathbb E_{\pi_+}[-\log Y]=\log b-\psi_{\rm dg}(k),
\]
where $\psi_{\rm dg}$ is the digamma function. Nevertheless zero is
attainable for $0<k<1$ in the conservative square-root realization.
For a stationary path, Tonelli's theorem gives finite expected integrated
absolute logarithmic cost on each finite interval. The same path law can
therefore hit the boundary even though this cost is finite. Inaccessibility
comes from the drift--normal-covariance threshold $k\geq1$, not from the
integrability of $-\log y$ or from an interior ellipticity statement.
This counterexample is also why positivity at discrete sampling times cannot
prove that a continuous path has avoided zero between them.

\subsubsection{A compatible stationary arrow with the same invariant law}
Attraction and stationary irreversibility can coexist. In the transformed
two-coordinate model let $\eta$ be a nonconstant smooth compactly supported
function inside the positive orthant, and let
\[
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 Q=e^{W_+}J\nabla\eta.
\]
Replace the transformed drift by $-d\nabla W_++Q$. Since
$\operatorname{div}(e^{-W_+}Q)=\operatorname{div}(J\nabla\eta)=0$,
the same $\pi_+$ remains invariant. The current is bounded, supported away
from every boundary, and therefore leaves the nonexplosion and boundary
arguments intact. Its contribution to relative-entropy differentiation is
\[
 \int\pi_+Q\cdot\nabla(\rho/\pi_+)\,dz=0.
\]
Consequently the same contraction estimate holds. On the other hand, with
both coordinates declared even under reversal, the reversed stationary
drift is $-d\nabla W_+-Q$. Girsanov's formula with covariance $2dI$ gives
\begin{equation}
 \frac1T D(\mathbb P_{[0,T]}\Vert\mathbb P^{\rm rev}_{[0,T]})
    =\frac1d\int|Q|^2\pi_+\,dz>0.
 \label{eq:positive24-arrow}
\end{equation}
The initial law is stationary and common to both experiments; bounded $Q$
supplies the finite-time change-of-measure condition. The result proves a
stationary statistical arrow for this declared extension. Identification
with heat and thermodynamic reservoir entropy needs local detailed balance
and work bookkeeping; it is not implied by the path likelihood alone.

This stationary current also has an exact microscopic realization in the
two-block subclass $k_i=n_i/2$, $n_i\geq2$. Write $z_i=|x_i|$ and set
\[
 v_i(x)=\frac{x_i}{z_i}Q_i(z),\qquad
 dX=(-d\nabla U+v)dt+\sqrt{2d}\,dW.
\]
Extend $v$ by zero wherever a block radius vanishes. The support of $Q$ is
a compact subset of the positive radial quadrant, so this extension is
smooth and bounded on the Euclidean state space. Let
$w(z)=\prod_i z_i^{n_i-1}$. The radial divergence identity gives
\begin{align*}
 \operatorname{div}_x(e^{-U}v)
 &=\frac{1}{w(z)}\sum_i\partial_{z_i}
                   [w(z)e^{-U(z)}Q_i(z)]\\
 &=\frac{1}{w(z)}\operatorname{div}_z(e^{-W_+}Q)=0.
\end{align*}
Thus the microscopic invariant law remains proportional to $e^{-U}dx$.
For a radial test function $f(z)$, $v\cdot\nabla_xf=Q\cdot\nabla_zf$;
the radial projection has precisely the current used above. Since
$|v(x)|^2=\sum_i|Q_i(z)|^2$, the two stationary reversal rates agree:
\[
 \frac1d\int|v|^2\pi_x\,dx
       =\frac1d\int|Q|^2\pi_z\,dz>0.
\]
Here all microscopic coordinates and radial coordinates are declared even,
and $\pi_z$ is the pushforward of $\pi_x$. In this constructed branch the
radial observation therefore retains the entire stationary reversal cost.
With $Q$ replaced by $\xi Q$, the invariant law is unchanged and this rate
is multiplied by $\xi^2$; $\xi\to0$ recovers the reversible law. This
supplies a finite microscopic example of compatible relaxation and a
stationary arrow. The current and its amplitude remain specified model
data, and their physical origin is not selected by the construction.

For the synthetic parameters $k=(1.2,1.8)$, $b=1$, $g=0.2$, $d=0.7$, take
\[
 \eta(z)=0.05\,h((z_1-1.5)/0.6)\,h((z_2-2)/0.6),\qquad
 h(u)=\begin{cases}e^{-1/(1-u^2)},&|u|<1,\\0,&|u|\geq1.\end{cases}
\]
This specifies the extra current independently of the reversible
simulation below. Its entropy-rate integral is evaluated with 96 and 144
Gauss nodes per coordinate. The computed rate is
$3.9304128\times10^{-5}$; refining the quadrature changes it by less than
$7.5\times10^{-19}$. This comparison is a floating-point quadrature check,
not an interval-certified error bound. It is not a fitted physical time-arrow
parameter, and the synthetic trajectories below retain $Q=0$.

\subsubsection{A positive splitting calculation}
The generator splits into independent square-root components and the
deterministic coupled flow. Both subflows preserve positive coordinates.
For a step $h$, the independent component has the exact transition
\[
 Y_i'=c_h\,\chi'^2_{2k_i}(\lambda_i),\quad
 c_h=\frac{1-e^{-dbh}}{2b},\quad
 \lambda_i=\frac{Y_i e^{-dbh}}{c_h}.
\]
The coupled subflow is exactly
$Y_i'=Y_i/(1+dg s_Yh)$. Half a coupled step, a full independent step and
half a coupled step define a symmetric splitting without clipping.
Exact positivity of the subflows does not establish exact invariance of
their composed discrete chain. No uniform weak-order or numerical entropy
theorem is inferred from this finite experiment.

For $k=(1.2,1.8)$, $b=1$, $g=0.2$, $d=0.7$, the invariant density is
integrated by separating $s_Y$ and the Dirichlet proportions. Its means are
$(0.79913806,1.19870709)$, and its covariance is
\[
 \begin{pmatrix}0.46374871&-0.05599308\\-0.05599308&0.66762652\end{pmatrix}.
\]
The exact one-dimensional integral gives
$\int L_+s_Y\,d\pi_+$ and $\int L_+s_Y^2\,d\pi_+$ with numerical residuals
below $3.2\times10^{-15}$. Starting at $(0.05,0.10)$, three independently
seeded sets of 12,000 synthetic paths are advanced to time 12:
\begin{center}\small
\begin{tabular}{rrrrr}
\hline
$h$&mean $Y_1$&standard error&mean $Y_2$&standard error\\
\hline
0.100&0.799610&0.006222&1.193806&0.007390\\
0.050&0.795789&0.006272&1.203903&0.007460\\
0.025&0.784132&0.006000&1.183319&0.007472\\
\hline
\end{tabular}\end{center}
The last realization differs from the invariant means by about 2.50 and
2.06 Monte Carlo standard errors. All runs are reported. The error bars
describe sampling uncertainty only; they do not include finite-time bias or
splitting error. These samples are not a convergence-order certificate.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{positive_generator24.pdf}
\caption{Synthetic moment evolution under positive subflow splitting.
The dashed levels are stationary integrals of the continuous generator.
The analytic state-boundary and entropy results concern the continuous
model, whereas the plotted trajectories use a discrete split law.}
\label{fig:positive24}
\end{figure}

The construction provides verifiable sufficient conditions for a finite
positive-state branch. Applying it to compressible turbulence would require
deriving the distance variables, their It\^o drift and their normal covariance
from the actual mother projection, while preserving mass and energy exchange.
It is not a proof of that presently unspecified fluid identification.

\subsection{One nonzero parameter vector across different source masses}
\label{subsec:frozen24}

Dimensionless couplings change when the source mass changes even when the
physical theory is unchanged. To distinguish this required scaling from
recalibration, keep the common-weight matching relations
\begin{equation}
 m_\varphi^2=q_\sigma+\frac{6A_\varphi}{\ell^2},\quad
 K_{\rm curv}=\frac{\lambda_3^2}{M_{\rm P}^2}
        =\frac{A_\varphi\ell^4}{32},\quad
 a_m=\frac\gamma2,\quad
 \gamma^2=\frac{2A_\varphi}{M_{\rm P}^2}.
 \label{eq:frozen24-registry}
\end{equation}
These identities use the declared constant-vacuum, torsionless,
order-reduced Ricci-flat matching branch. They do not suppress additional
threshold operators in a more general effective theory. With
$\bar\alpha_3=-M_{\rm P}^2\ell^2/8$ and
$\lambda_3=-\bar\alpha_3\gamma$, a source of geometrical mass $M$ has
\begin{equation}
 \mu=m_\varphi M,\quad
 \zeta=\frac{A_\varphi\ell^4}{32M^4},\quad
 \beta=\frac{a_m\lambda_3}{M^2}
        =\frac{A_\varphi\ell^2}{8M^2},\quad
 \frac\beta\zeta=\frac{4M^2}{\ell^2}.
 \label{eq:frozen24-scaling}
\end{equation}
In particular, the scalar mass cannot be reset to zero while retaining
this nonzero common weight and $q_\sigma\geq0$.

Use a fixed reference length $M_0$ and supply, once,
\[
 A_\varphi=10^{-5},\qquad \ell/M_0=0.03,\qquad
 m_\varphi M_0=0.3,\qquad M_{\rm P}M_0=1.
\]
It follows that $q_\sigma M_0^2=0.0233333333>0$ and
$K_{\rm curv}/M_0^4=2.53125\times10^{-13}$. These are illustrative input
parameters, not measured constants or the output of a physical selector.
They are held fixed for sources $M/M_0=1/3,1,10/3$, whose scalar masses
$\mu$ are consequently $0.1,0.3,1$.

\subsubsection{A relation between two conditional response channels}
For the stationary massive scalar on the Schwarzschild reference exterior,
let $I_0(\mu)$ be its normalized positive energy-form susceptibility. The
physical scalar strength is $\mathcal B_0=\zeta I_0(\mu)$. For the declared
steady, thin, radiatively efficient, zero-inner-torque test disc, let
$D_\zeta$ and $D_\beta^{R}$ denote the derivatives of the local one-face
emitted flux at fixed physical circumferential radius $R/M=10$ and fixed
asymptotic mass and accretion-rate normalization. Combining the shared
couplings gives
\begin{align}
 \frac{\delta F_R}{F_{R,0}}
   &=\zeta D_\zeta(\mu)+\beta D_\beta^{R}(\mu)
                      +\mathcal R_F,\\
 \frac{\delta F_R/F_{R,0}}{\mathcal B_0}
   &=\frac{D_\zeta(\mu)+(4M^2/\ell^2)D_\beta^{R}(\mu)}{I_0(\mu)}
                      +\frac{\mathcal R_F}{\mathcal B_0}.
 \label{eq:frozen24-ratio}
\end{align}
The second identity eliminates the common response amplitude at retained
linear order; it does not eliminate the independent length $\ell$.
The remainder includes unretained metric and matter terms, higher powers
of the response, and any operators absent from the declared matched branch.
No regulator-independent or complete effective-theory bound on that
remainder is supplied by this calculation.

\begin{center}\small
\begin{tabular}{rrrr}
\hline
$M/M_0$&$I_0(\mu)$&$\mathcal B_0$&$\delta F_R/F_{R,0}$\\
\hline
$1/3$&3.93015303&$8.05804\,10^{-11}$&$-1.74670\,10^{-8}$\\
$1$&2.45540366&$6.21524\,10^{-13}$&$1.61503\,10^{-9}$\\
$10/3$&0.68063025&$1.39550\,10^{-15}$&$2.14104\,10^{-11}$\\
\hline
\end{tabular}\end{center}
The susceptibility integrals are recomputed with the algebraic forced
far-field tail, then compared with an independent compactified Galerkin
solve. Their relative differences are below $3.3\times10^{-12}$. The local
fluxes are evaluated both by the combined derivatives and by directly
solving the disc integrals in the supplied truncated metric; their absolute
relative-flux differences are below $1.2\times10^{-15}$. This numerical
agreement checks retained-order arithmetic. It does not bound the physical
remainder $\mathcal R_F$ or observational uncertainties. In particular,
dividing by a very small $\mathcal B_0$ can amplify an omitted remainder.

The sign change between the first two local flux corrections follows from
the computed massive scalar and the physical-radius response. It is a
conditional prediction of this supplied parameter vector at these specified
radii. It is not an arbitrary-spin claim, a measured luminosity change or a
signal at an instrument. All masses and the common parameters remain fixed
as prescribed; there is no separate disc amplitude fit.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{frozen_shared_response24.pdf}
\caption{Two retained-order responses with one nonzero supplied parameter
vector and three prescribed source masses. The scalar quantity is an
energy-form diagnostic; the disc quantity is local emitted flux at fixed
physical radius. Agreement with the direct truncated-metric calculation
does not establish an observational validation or a complete rotating
response.}
\label{fig:frozen24}
\end{figure}

The elementary unscreened matter convention would also fix the static force
correction $A_\varphi(1+m_\varphi r)e^{-m_\varphi r}$ relative to its tensor
reference. Composite-body charges and environmental screening need separate
matching. Thus the same parameter registry relates laboratory and
black-hole channels conditionally, without replacing the missing physical
coupling selector, stellar matching, or detector-forward calculation.

\subsection{A single registry and the map from the master process to physics}
\label{subsec:closure-registry-projection}

The construction is only predictive after its inputs, quotient identifications,
and physical projections have been separated.  We therefore use the following
registry throughout the eight-paper family.  A symbol in the ``input'' column
is fixed before solving an observable problem; a symbol in the ``derived''
column is computed from the displayed equations.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{p{.35\linewidth}p{.22\linewidth}p{.36\linewidth}}
\hline
object & status & convention\\
\hline
$\mathcal Z=(g,A,\varphi,\psi,\rho)$ & input state & metric, connection, scalar,
matter and reference density\\
$c,\hbar,k_{\rm B}$ & conversion constants & one declared unit convention\\
$M_{\rm P}$ & physical parameter & fixed or independently calibrated\\
$\kappa_{\rm cost},\kappa_P,\kappa_{\rm trap}$ & branch inputs &
cost, curvature and trapping coefficients\\
$\kappa_H(M,J)$ & derived geometry & normalized horizon surface gravity\\
$\bar\kappa$ & derived only when specified & a declared common-coupling map\\
$\Pi_{\rm phys}$ & input map & projection to a metric, clock, fields and
observables\\
$S,m,M,\theta$ & primitive data & action, reference measure, mobility, temperature\\
$P_t,\mathcal L,\pi$ & conditional consequences & require a specified realization\\
\hline
\end{tabular}
\end{center}

In particular, equality of these differently defined quantities is never
inferred from notation. A proposed common coupling is a matching relation among independent
branch coefficients,
\[
 (\kappa_{\rm cost},\kappa_P,\kappa_{\rm trap},\ldots)
 \longmapsto \bar\kappa
 \]
and is a result only if the map is fixed by a stated selector or by an
independent measurement.  This convention prevents a change of normalization
from being mistaken for a physical prediction.

The dependence of the generator and observations on primitive data is
\[
 \begin{gathered}
 (S,m,M,\theta,c_{\rm drift},\mathcal D(L),\text{boundary data})
       \longmapsto L\longmapsto {\rm Law}(\mathcal Z),\\
 Y_t=\Pi_{\rm phys}(\mathcal Z_t),\qquad
 y=\mathcal R(Y;\mathcal I)+\text{measurement noise}.
 \end{gathered}
 \tag{R1}
\]
Here \(\mathcal D(L)\) is the generator domain, and \(\mathcal I\) denotes
instrument and nuisance parameters.  An action alone does not determine a
stochastic generator: mobility, noise, conservative drift and boundary
realization also enter.  In particular, (R1) does not apply an action to a
sample path as though the result were a generator.

For a Lorentzian projection with signature $(-,+,+,+)$, the operational clock
is the proper time
\[
 d\tau=\frac1c\sqrt{-g_{\mu\nu}dx^\mu dx^\nu},
 \qquad g_{\mu\nu}dx^\mu dx^\nu<0.                 \tag{R2}
\]
The stochastic parameter $t$ orders the master path.  It is identified with
$\tau$ only after a clock calibration, for example by requiring that a chosen
clock functional $C[\mathcal Z]$ obey
$dC/dt=(d\tau/dt)$ on the calibration trajectories.  Thus causality, elapsed
proper time and entropy production are three distinct structures.

\paragraph{Projection and conservation under explicit domain hypotheses.}
A uniquely specified master path law has a uniquely specified measurable
image under \(\Pi_{\rm phys}\).  This image need not be Markov.  To obtain
an autonomous projected generator \(A\), require a separating test class
\(\mathcal C\), \(f\circ\Pi_{\rm phys}\in\mathcal D(L)\), and
\[
 L(f\circ\Pi_{\rm phys})=(Af)\circ\Pi_{\rm phys},\qquad f\in\mathcal C .
\]
The boundary terms must satisfy the same identity, the stopped martingales
must be integrable, and the martingale problem for \(A\) must be well posed
in the claimed class.  The master martingale identity, conditioned on the
smaller filtration of \(Y\), then proves the projected martingale identity;
well-posedness identifies its law.  Smooth It\^o coordinates require
\(C^2\) regularity or a separately justified generalized formula.
Local Lipschitz regularity of a projection alone supplies neither this
closure nor uniqueness for an independently proposed projected equation.

\begin{proposition}[Closure for every deterministic preparation]
\label{prop:registry-observation-closure}
Let \(L=b\cdot D+\tfrac12 a:D^2\) be the generator of a
nonexplosive continuous It\^o diffusion in finite-dimensional coordinates,
and let \(\Pi\) be a \(C^2\) observation with image in a Euclidean space.
Use localized coordinate tests and their products, with their pullbacks
in the local generator domain at the states being compared. Define
\[
 B_i=L\Pi_i,\qquad
 A_{ij}=(D\Pi_i)a(D\Pi_j)^{\mathsf T}.
\]
An autonomous observed diffusion valid for every deterministic
preparation requires both \(B\) and \(A\) to be constant on each set
\(\{z:\Pi(z)=y\}\). Conversely, suppose both factor through \(\Pi\)
as admissible observed coefficients, the generator identity holds
on the determining domain including any boundary conditions, and
the corresponding martingale problem is well posed. Then the image
has that autonomous law.
\end{proposition}

\begin{proof}
The chain rule gives \(L(f\circ\Pi)=B\cdot(Df)\circ\Pi+
\tfrac12 A:(D^2 f)\circ\Pi\). If two initial states with
\(\Pi=y\) give the same observed law, the right derivative at time zero
of the expectation of every localized test \(f\) must agree.
A coordinate function, cut off outside a neighbourhood of \(y\),
identifies its component of \(B\). Cutting off
\((\xi_i-y_i)(\xi_j-y_j)\) in the same way gives generator value
\(A_{ij}\) at either initial state. This proves necessity. For the
converse, factoring the coefficients yields the generator identity
by the chain rule. The time-integrated observed generator and the
test process are adapted to the observation filtration. Conditioning
the martingale identity on this filtration and using uniqueness
identifies the law.
\end{proof}

The same test gives a quantitative obstruction. If the two drifts at
one observation differ by \(d\ne0\), choose a localized linear scalar
test in direction \(d/|d|\). The two reference expectations at short
time \(t\) differ by \(t|d|+o(t)\). A forecast based on the common
observation has maximum absolute error at least half this difference,
by the triangle inequality. Identical preparation-dependent
initial laws for the observed variables therefore do not imply equal
short-time responses. The fluid companion applies this test to an
explicit triad and then adds information from observed past velocities.

For a charge \(Q_\xi\in\mathcal D(L)\) with integrable generator and a
true stopped martingale, Dynkin's formula gives, in integral form,
\[
 \mathbb E Q_\xi(\mathcal Z_t)-\mathbb E Q_\xi(\mathcal Z_0)
 =\int_0^t\mathbb E(LQ_\xi)(\mathcal Z_s)\,\dd s .
\]
If \(LQ_\xi=0\) and boundary contributions vanish, the mean is constant.
Pathwise conservation additionally requires zero martingale coefficient,
for example \(\sigma^{\mathsf T}\nabla Q_\xi=0\) for a diffusion.
A variational symmetry supplies such identities only through a compatible
Noether theorem; the existence of a differentiable symmetry alone is
insufficient.

As a unit check, every term in the projected action must have the same
dimension.  A physical mechanical action has dimensions of \(\hbar\);
a Gibbs energy and an optimal-control cost need not have those dimensions.
With $[x]=L$, $[t]=T$, and the value dimension left as $[V]$, the diffusion term
$\frac12\operatorname{tr}(a\nabla^2V)$ has units $[V]/T$, while
$b\cdot\nabla V$ has the same units only when $[b]=L/T$ and
$[a]=L^2/T$.  This check is applied before any numerical matching and is part
of the registry, rather than an after-the-fact rescaling.

\subsection{Selector provenance and protection against circularity}
\label{subsec:selector-provenance}

The registry is completed by recording the provenance of a possible coupling
selector. Let $P_0$ be the reference path law obtained from a declared
zero-cross-coupling or no-external-drive limit of the same master equation.
Let $\mathcal A\subset\Theta/\!\sim$ be the set satisfying dimensional,
gauge, positivity, anomaly, boundary and stability constraints. Define
\[
 F_{\rm sel}([\vartheta])
 =\mathcal R([\vartheta])+\iota_{\mathcal A}([\vartheta]),
 \qquad
 \mathcal R([\vartheta])
 =\limsup_{T\to\infty}\frac{\tau_\ast}{T}
 D_{\rm KL}\!\left(P_{\vartheta}^{[0,T]}\middle\|P_0^{[0,T]}\right).
 \tag{R3}
\]
Here $\tau_\ast>0$ is a fixed reference duration, and
$\iota_{\mathcal A}$ is zero on the admissible class and $+\infty$
elsewhere. Both path laws live on the same measurable path space with
the same clock and boundary convention. The reference law, equivalence
relation, admissible set and limiting procedure in (R3) must be fixed
before the calibration record is opened. The score must also be invariant
under the declared equivalences in order to descend to the quotient.

Finiteness of this relative entropy is a substantive restriction. For
example, the path laws of $\sigma_1W_t$ and $\sigma_2W_t$ on a fixed
positive time interval are singular when $\sigma_1^2\ne\sigma_2^2$,
because their quadratic variations are the distinct constants
$\sigma_1^2t$ and $\sigma_2^2t$. A Girsanov calculation of (R3) therefore
requires a common covariance, drift difference in its noise range,
compatible boundary laws and appropriate absolute-continuity/integrability
conditions. An unrestricted change of diffusion is not covered by a
quadratic drift-control formula.

Moreover, an entropy rate can lose finite-time information: an initial-law
relative entropy divided by $T$ vanishes as $T\to\infty$ for identical
subsequent dynamics. Distinct candidate packages may consequently have
the same rate. Strict convexity in the physical quotient and injectivity
of any map from a selected path law to a coupling remain separate claims.

The selector-independence condition is
\[
 F_{\rm sel},\;P_0,\;\mathcal A,\;\sim
 \quad\text{depend only on primitive model data}.
 \tag{R4}
\]
Calibration observations may estimate declared detector nuisance parameters
after $[\vartheta_\ast]$ has been selected, but may not change (R3). If
(R3) is not derivable from the master action, it is a new physical axiom and
must be labelled a selection-law hypothesis. Gibbs invariance constrains a
stationary law for a fixed generator; it does not identify a normalization or
relative weights between independent couplings.

\section{Spatial correlation, inverse geometry, and an interacting mode limit}
\label{sec:qcc-correlated}

A field describes values at neighboring points, not merely a list of
one-point distributions. This distinction matters for fluctuating
geometry. A positive determinant at each point does not by itself control
an inverse metric uniformly over space. Nor do finite inverse moments
at individual lattice sites establish such control as the lattice grows.
We therefore construct a spatially correlated example in which these
questions can be answered directly. The construction isolates a useful
geometric mechanism: summable fluctuations of the logarithm of a coframe
give a common bound on its size, its inverse, and their truncation errors.

The reference covariance is specified as part of this model. Its smooth
mode tail is retained in the limit; it is not derived from the full
gravitational action. Thus the limit below removes a mode truncation of
a chosen spatial random field. It does not remove a physical ultraviolet
scale from an interacting Lorentzian quantum theory.

\subsection{A correlated logarithmic reference}

Let $K$ be a compact spatial domain with a Borel volume measure $m$ of
total mass one. One example is the three-dimensional torus with normalized
coordinate volume. Let $F_k:K\to\operatorname{Sym}(4)$ be continuous,
$\|F_k\|_{\infty,\mathrm{op}}\le1$, and let $a_k\ge0$ satisfy
$A=\sum_{k\ge1}a_k\in(0,\infty)$. On a common probability space with
independent standard real Gaussian variables $\xi_k$, define
\begin{equation}
 S_N(x)=\sum_{k=1}^N a_k\xi_kF_k(x),\qquad
 M=\sum_{k\ge1}a_k|\xi_k|,\qquad A_{>N}=\sum_{k>N}a_k.
 \label{eq:qcc-reference}
\end{equation}
Choose a deterministic continuous $R:K\to SO(4)$ and put
$e_N=R\exp S_N$. This is a Euclidean coframe model. The use of $SO(4)$
here does not assert Lorentzian local symmetry. The rotation is fixed,
and the matrix exponential acts pointwise.

The matrices represent coframe coefficients in a fixed reference
trivialization. For $K=\mathbb T^3$, they can be interpreted as
four-dimensional coframe data restricted to one slice of
$\mathbb R\times\mathbb T^3$, relative to its product frame. They are
not four independent one-forms on a three-dimensional tangent space.
The norms and volume measure used below refer to that declared reference.

The elementary Gaussian estimates needed below have constants independent
of $N$. Tonelli's theorem gives
$\mathbb E M=\sqrt{2/\pi}A<\infty$, so $M<\infty$ almost surely. For
$t\ge0$ and every real $p\ge1$, Jensen's inequality with weights $a_k/A$
gives
\begin{equation}
 \mathbb E e^{tM}\le2e^{t^2A^2/2},\qquad
 \mathbb E M^p\le A^p\mathbb E|\xi_1|^p,
 \qquad \mathbb E M_{>N}^2\le A_{>N}^2,
 \label{eq:qcc-gaussian-bounds}
\end{equation}
where $M_{>N}=\sum_{k>N}a_k|\xi_k|$. To see the first estimate, use
$\mathbb E e^{u|\xi_1|}=2e^{u^2/2}\Phi(u)\le2e^{u^2/2}$, where
$\Phi$ is the standard normal distribution function. For a finite sum
the unused weight can be assigned to zero; monotone convergence then
justifies the infinite sum. Applying the same argument to its tail gives
the last estimate. In particular, $\mathbb E M^4\le3A^4$.

\subsection{Uniform nondegeneracy and a nonlinear interacting measure}

The interaction is chosen before the truncation is removed:
\begin{align}
 W_N&=g\int_K\|S_N(x)\|_F^4\,dm(x),\qquad
 Z_N=\mathbb E e^{-W_N},\nonumber\\
 d\mu_N&=Z_N^{-1}e^{-W_N}\,d\mathbb P,\qquad g\ge0.
 \label{eq:qcc-tilt}
\end{align}
It couples the Gaussian mode amplitudes through their common spatial
field. It is a nonlinear spatial interaction, rather than a product law
over sites. All tilted measures are first defined on the same sequence
space; their coframe laws are then obtained by evaluating $e_N$.

\begin{theorem}[A correlated interacting coframe limit]
\label{thm:qcc-limit}
Under the preceding assumptions, $S_N$ converges almost surely uniformly
to a continuous symmetric field $S$. The coframes $e_N$ and their inverses
converge uniformly to $e=R\exp S$ and $e^{-1}$. Set
$W=g\int_K\|S\|_F^4\,dm$, $Z=\mathbb E e^{-W}$, and
$d\mu=Z^{-1}e^{-W}d\mathbb P$. With
$z_*=\exp(-48gA^4)$, one has
\begin{align}
 Z_N,Z&\ge z_*>0,\qquad
 \|\mu_N-\mu\|_{\mathrm{TV}}
       \le\min\{1,192gz_*^{-1}A^3A_{>N}\},
 \label{eq:qcc-normalization}\\
 \mathbb E_{\mu_N}\|e_N^{-1}\|_{\infty,\mathrm{op}}^r
       &\le 2z_*^{-1}e^{r^2A^2/2},\qquad r\ge0,\nonumber\\
 \mathbb E_{\mu}\|e^{-1}\|_{\infty,\mathrm{op}}^r
       &\le 2z_*^{-1}e^{r^2A^2/2},
 \label{eq:qcc-inverse-moment}\\
 \mathbb E_{\mu}\sup_{x\in K}(\det e(x))^{-r}
       &\le2z_*^{-1}e^{8r^2A^2}.
 \label{eq:qcc-determinant-moment}
\end{align}
Almost surely, $\inf_{x\in K}\sigma_{\min}(e(x))\ge e^{-M}>0$.
The same inverse-moment and determinant estimates hold for every finite
truncation. Total variation in \eqref{eq:qcc-normalization} compares the
tilted measures on the common sequence space, not coframe laws supported
on different finite-dimensional subspaces.
\end{theorem}

\begin{proof}
The Weierstrass bound
$\|S-S_N\|_{\infty,\mathrm{op}}\le M_{>N}\to0$ gives uniform
convergence and continuity. Symmetry gives real eigenvalues with absolute
values at most $M$. Consequently
\begin{equation}
 \|e^{\pm S}\|_{\infty,\mathrm{op}}\le e^M,\qquad
 \det e=e^{\operatorname{tr}S}\ge e^{-4M}.
 \label{eq:qcc-pathwise}
\end{equation}
The smallest singular value is at least $e^{-M}$ because $R$ is
orthogonal. For any two symmetric matrices $B,C$, differentiating
$e^{(1-t)B}e^{tC}$ and integrating gives
\begin{equation}
 \|e^B-e^C\|_{\mathrm{op}}
 \le\|B-C\|_{\mathrm{op}}
       e^{\max(\|B\|_{\mathrm{op}},\|C\|_{\mathrm{op}})}.
 \label{eq:qcc-exponential-difference}
\end{equation}
This argument requires no commutativity of $B$ and $C$. Applying it to
$S_N,S$ and to $-S_N,-S$ proves uniform convergence of both coframes
and inverses, with error at most $e^MM_{>N}$ for each.

For a $4\times4$ symmetric matrix, $\|S\|_F\le2\|S\|_{\mathrm{op}}$.
It follows that $0\le W_N,W\le16gM^4$ and
$\mathbb EW_N,\mathbb EW\le48gA^4$. Jensen's inequality applied to
the convex function $e^{-u}$ yields the common lower bound $z_*$. The
quartic difference obeys
\begin{equation}
 |W_N-W|\le64gM^3M_{>N},\qquad
 \delta_N:=\mathbb E|W_N-W|\le192gA^3A_{>N}.
 \label{eq:qcc-interaction-error}
\end{equation}
Indeed $|u^4-v^4|\le4\max(u,v)^3|u-v|$, and H\"older's inequality
gives
\[
 \mathbb E(M^3M_{>N})\le(\mathbb EM^4)^{3/4}
 (\mathbb EM_{>N}^4)^{1/4}\le3A^3A_{>N}.
\]

Since $e^{-u}$ is one-Lipschitz on $[0,\infty)$,
$|Z_N-Z|\le\delta_N$. Splitting the difference of normalized densities
gives an $L^1(\mathbb P)$ bound $2\delta_N/z_*$ and hence the stated
total-variation bound, with the convention
$\|\nu-\rho\|_{\mathrm{TV}}=\tfrac12\int|d\nu-d\rho|$.
Finally, multiplication by the tilted density costs at most $z_*^{-1}$.
Combining \eqref{eq:qcc-pathwise} with
\eqref{eq:qcc-gaussian-bounds} proves the inverse and determinant
moments, uniformly in $N$.
\end{proof}

\begin{proposition}[An observable error bound]
\label{cor:qcc-observable}
For a functional $\Psi$ of a coframe and its inverse, suppose
$|\Psi|\le B_\Psi$ and $\Psi$ is Lipschitz with constant $L_\Psi$ for
the maximum of the two uniform operator norms. Then
\begin{multline}
 \left|\mathbb E_{\mu_N}\Psi(e_N,e_N^{-1})
       -\mathbb E_\mu\Psi(e,e^{-1})\right|\\
 \le z_*^{-1}\left(\sqrt2L_\Psi e^{A^2}
             +384gB_\Psi A^3\right)A_{>N}.
 \label{eq:qcc-observable-error}
\end{multline}
\end{proposition}
\begin{proof}
First change the field at fixed measure $\mu_N$, and then change the
measure at fixed field $(e,e^{-1})$. The first error is at most
$L_\Psi z_*^{-1}\mathbb E(e^MM_{>N})$. Cauchy--Schwarz and
\eqref{eq:qcc-gaussian-bounds} bound this by
$\sqrt2L_\Psi z_*^{-1}e^{A^2}A_{>N}$. The second error is at most
$2B_\Psi\|\mu_N-\mu\|_{\mathrm{TV}}$.
\end{proof}

\subsection{A compatible finite-mode stochastic dynamics}

The interacting reference also admits an explicit finite-mode dynamics.
This supplies a useful connection with dissipation, while keeping the
choice of an evolution rate visible. Let $z=(\xi_1,\ldots,\xi_N)$ and
write $W_N(z)$ for the quartic interaction above. Its probability density
with respect to Lebesgue measure is
\begin{equation}
 q_N(z)=\mathcal Z_N^{-1}e^{-V_N(z)},\qquad
 V_N(z)=\tfrac12|z|^2+W_N(z),\qquad
 \mathcal Z_N=(2\pi)^{N/2}Z_N.
 \label{eq:qcc-dynamic-density}
\end{equation}

\begin{proposition}[Finite-mode evolution and entropy balance]
\label{prop:qcc-dynamics}
For $\gamma>0$ and square-integrable initial data, the diffusion
\begin{equation}
 dZ_s=-\gamma\nabla V_N(Z_s)ds+\sqrt{2\gamma}\,dB_s
 \label{eq:qcc-finite-sde}
\end{equation}
has a unique nonexplosive strong solution. Its invariant density is
$q_N$. For a smooth positive normalized evolving density $p_s$ with
finite relative entropy, sufficient decay, and justified differentiation
and integration by parts, one has
\begin{equation}
 \frac{d}{ds}D(p_s\|q_N)
   =-\gamma\int_{\mathbb R^N}
       p_s\left|\nabla\log\frac{p_s}{q_N}\right|^2dz\le0.
 \label{eq:qcc-finite-entropy}
\end{equation}
The invariant law is independent of $\gamma$; its evolution rate is not.
\end{proposition}
\begin{proof}
The quartic interaction is a nonnegative homogeneous polynomial of
degree four in $z$. Its drift is locally Lipschitz. For the generator
$\mathcal L_N=\gamma(\Delta-\nabla V_N\cdot\nabla)$, Euler's
homogeneity identity gives
\begin{equation}
 \mathcal L_N|z|^2
   =2\gamma N-2\gamma|z|^2-8\gamma W_N(z)
   \le2\gamma N-2\gamma|z|^2.
 \label{eq:qcc-lyapunov}
\end{equation}
The stopped It\^o estimate bounds the probability of reaching radius
$R$ before time $T$ by
$(\mathbb E|Z_0|^2+2\gamma NT)/R^2$. Letting $R\to\infty$
excludes finite-time explosion; local strong existence and pathwise
uniqueness therefore extend globally. The density $e^{-V_N}$ has
Gaussian decay and its gradient is a polynomial times that decay.
Its current $\nabla q_N+q_N\nabla V_N$ vanishes. Equivalently, the
symmetric divergence generator with this finite confining potential
preserves its normalized measure, giving invariance.

The Fokker--Planck current for $p$ is
$j=-\gamma(\nabla p+p\nabla V_N)
=-\gamma p\nabla\log(p/q_N)$. Differentiating relative entropy,
using normalization to remove its constant derivative term, and
integrating the continuity equation $\partial_sp=-\nabla\cdot j$
by parts gives \eqref{eq:qcc-finite-entropy}. The assumed decay removes
the boundary term. Multiplying the generator by $\gamma$ changes time
without changing its zero-current density.
\end{proof}

The normalization and geometric estimates above are uniform in the
number of modes. In contrast, the Lyapunov bound for the unweighted
Gaussian coordinate norm contains $N$, as it must. The proposition
does not assert a dimension-uniform bound for $|Z|^2$ or construct an
infinite-dimensional stochastic evolution. Moreover, identifying its
relative-entropy loss with physical heat requires a reservoir, energy
scale, and time calibration. A chosen reversible generator establishes
compatibility with the reference; it does not prove that the mother
theory uniquely selects this generator.

If $K$ is a compact smooth domain or manifold and
$\sum_ka_k\|F_k\|_{C^j}<\infty$ for an integer $j\ge1$, the same
Weierstrass argument gives $S_N\to S$ almost surely in $C^j$. When $R$
is also $C^j$, the coframes and inverses converge in that topology.
These are additional regularity assumptions. With $a_k=2^{-k}$,
the uniform tail in \eqref{eq:qcc-observable-error} is $2^{-N}$.
By contrast, $e_\varepsilon=\operatorname{diag}
(\varepsilon,\varepsilon^{-1},1,1)$ has determinant one and inverse
norm tending to infinity. The singular-value estimate above supplies
precisely the shape control missing from a determinant-only condition.

The construction supplies an infinite-mode, nonlinear spatial random
geometry with explicit inverse-observable bounds. It also identifies the
remaining physical matching problem. A complete gravitational theory
would have to produce a suitable reference or a replacement uniform
estimate from its own action, include the independent connection and
matter fields, and establish physical-time dynamics and positivity.
Neither the chosen summable covariance nor the nonnegative quartic tilt
implies the Hamiltonian constraint, reflection positivity, or Lorentzian
unitarity.

\subsection{A fixed spatial test with nonlinear mode coupling}
\label{subsec:qcc-numerics}

For a reproducible example take $K=\mathbb T^3$, $R=I$, $a_k=2^{-k}$,
and $g=0.02$. Enumerate the nonzero integer wavevectors by increasing
squared length and then lexicographic order, keeping the sign for which
the first nonzero component is positive. Use
$F_k(x)=D_k\cos(n_k\cdot x)$, where $D_k$ cycles through the four
diagonal matrix units and the six matrices $E_{ij}+E_{ji}$, ordered
lexicographically by $i<j$. Each has operator norm one. Thus $A=1$,
$A_{>N}=2^{-N}$, and $z_*=e^{-0.96}=0.38289289$.

The observable is
$\Psi=\tanh\max_{x\in G}\|e^{-1}(x)-I\|_{\mathrm{op}}$ on the fixed
$9^3$-point equally spaced torus grid $G$. It is bounded by one and has
Lipschitz constant one for the norm in
Proposition~\ref{cor:qcc-observable}. The analytic error bound is therefore
$30.09779354\,2^{-N}$. The grid defines this observable; it does not
replace the continuous supremum in Theorem~\ref{thm:qcc-limit}.

Eight independently scrambled Sobol replicates, each with 512 Gaussian
samples and dimension 24, estimate the normalized interacting
expectations. Within a replicate the same coefficients are used at all
truncations. The Gaussian variables are the inverse normal transforms
of the Sobol coordinates. The largest component frequency among these
24 modes is two. Consequently the $9^3$-point quadrature integrates the
quartic interaction exactly in exact arithmetic: its trigonometric
degree in each coordinate is at most eight and no nonzero such frequency
is a multiple of nine. A comparison with an $11^3$ grid for two samples
differs by less than $4\cdot10^{-19}$ in floating-point arithmetic.

\begin{center}
\small
\begin{tabular}{rrrrr}
\hline
$N$ & $Z_N$ & $\mathbb E_{\mu_N}\Psi$ & $\Delta_N$ & $B_N$\\
\hline
2 & 0.99836845 & 0.46273720 & $-1.270\cdot10^{-2}$ & $7.524\cdot10^{0}$\\
4 & 0.99830132 & 0.46821304 & $-7.221\cdot10^{-3}$ & $1.881\cdot10^{0}$\\
8 & 0.99829261 & 0.47520098 & $-2.329\cdot10^{-4}$ & $1.176\cdot10^{-1}$\\
12 & 0.99829258 & 0.47543203 & $-1.836\cdot10^{-6}$ & $7.348\cdot10^{-3}$\\
16 & 0.99829258 & 0.47543387 & $7.039\cdot10^{-9}$ & $4.593\cdot10^{-4}$\\
24 & 0.99829258 & 0.47543386 & $0$ & $1.794\cdot10^{-6}$\\
\hline
\end{tabular}
\end{center}
Here $\Delta_N$ is the signed paired difference from 24 modes and
$B_N$ is the analytic bound to the infinite law. The standard error
across independent replicate estimates is approximately
$2.07\cdot10^{-5}$ for $Z_{24}$ and $1.69\cdot10^{-4}$ for its
normalized observable. For the paired difference at $N=16$ it is
$1.03\cdot10^{-8}$, exceeding the absolute difference displayed in the
table. That small difference is therefore not evidence for a resolved
nonzero truncation effect. The analytic bound from 24 modes to the
infinite law is $1.794\cdot10^{-6}$; it does not remove sampling error.
Importance-weight effective sample sizes exceed $511.98$ out of 512
within every replicate. This favorable overlap does not make the
randomized quadrature an interval certificate.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{correlated_coframe_limit.pdf}
\caption{Synthetic convergence for the prescribed correlated coframe
model. Left: the absolute paired observable difference from 24 retained
modes, together with a conservative analytic bound to the infinite-mode
law. Right: estimated interaction normalizations and the common lower
bound. Error bars show two standard errors across randomized replicates;
they are not rigorous confidence bounds. The data test a specified
spatial model and are not observations of quantum gravity.}
\label{fig:qcc-limit}
\end{figure}

\section{Physical reduction and quantum constraint tests}
\label{sec:qps-tests}

A proposed unification must test the degrees of freedom that remain
after constraints are imposed. A degeneracy of the velocity Hessian is
the beginning of that reduction, not its conclusion. Similarly, a
vanishing constraint expectation can be automatic on a selected space
of states. The following finite examples explain why the full reduction
and a nontrivial quantum algebra test are both needed.

\subsection{A negative kinetic direction removed by second-class constraints}

Consider three real coordinates $(x,y,\lambda)$ with
\begin{equation}
 L=\tfrac12\dot x^2-\tfrac12\dot y^2+\lambda y,\qquad
 H=\tfrac12p_x^2-\tfrac12p_y^2-\lambda y.
 \label{eq:qps-mechanics}
\end{equation}
The velocity Hessian is $\operatorname{diag}(1,-1,0)$.
The negative $y$ direction is orthogonal, in these coordinates, to its
null $\lambda$ direction. Nevertheless the constraint chain removes $y$.
With total Hamiltonian $H+u p_\lambda$, preservation gives
\begin{equation}
 p_\lambda=0\ \Longrightarrow\ y=0\ \Longrightarrow\ 
 p_y=0\ \Longrightarrow\ \lambda=0\ \Longrightarrow\ u=0.
 \label{eq:qps-chain}
\end{equation}
Here $\dot p_\lambda=y$, $\dot y=-p_y$, and $\dot p_y=\lambda$.
For the ordered constraints $(p_\lambda,y,p_y,\lambda)$ the Poisson
matrix is
\begin{equation}
 C=\begin{pmatrix}0&0&0&-1\\0&0&1&0\\0&-1&0&0\\1&0&0&0\end{pmatrix},
 \qquad \det C=1,\qquad H_{\mathrm{red}}=\tfrac12p_x^2.
 \label{eq:qps-dirac-matrix}
\end{equation}
All four constraints are second class. Their reduction leaves the
canonical pair $(x,p_x)$ with positive kinetic energy. The example
disproves a general rule that a negative kinetic direction must project
nontrivially onto the Hessian kernel in order to be removed. More
generally, a phase-space mode and a velocity-Hessian null vector need
not even belong to the same vector space without additional choices.

For the field theory the appropriate sequence is to derive the complete
constraint chain on a stated constant-rank sector, reduce its symplectic
structure, and then examine the surviving Hamiltonian and physical
propagator. A degree-of-freedom count alone does not establish positive
energy, real characteristic frequencies, or a positive quantum inner
product. Conversely, a different connection formulation must derive
its own reduced spectrum before it can replace a negative-residue
metric restriction. This mechanical example proves no such replacement
for the gravitational mother action.

\subsection{Why exact-kernel expectations are insufficient}

Let $H_N,H_M,C_Z$ act on a common domain stable under the required
products. Define, at fixed $\hbar>0$,
\begin{equation}
 \mathcal A=(i\hbar)^{-1}(H_NH_M-H_MH_N)-C_Z.
 \label{eq:qps-anomaly}
\end{equation}
If all three operators annihilate $\psi$, then $\mathcal A\psi=0$
by substitution. Thus the expectation on this exact common kernel
cannot distinguish a correct off-shell constraint algebra from an
incorrect one. Moreover, for
\begin{equation}
 P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad PBP=0,
 \label{eq:qps-compression}
\end{equation}
the vector $B(1,0)^T=(0,1)^T$ lies outside the range of $P$.
Vanishing compression does not establish preservation of a proposed
physical subspace.

A sufficient regulator target must instead specify a test domain,
comparison maps $I_h$, operator ordering for the structure functions,
and a topology, for example
\begin{equation}
 \|\mathcal A_h[N,M]I_h\psi\|_{-s}
 \le\epsilon_h(N,M)\|\psi\|_s,\qquad
 \epsilon_h(N,M)\longrightarrow0
 \quad\text{at fixed }\hbar>0.
 \label{eq:qps-nonvacuous}
\end{equation}
A justified dual-space or rigging-map formulation may provide a different
criterion. It must still define a nonzero physical space and represent
the intended classical generators. A common constraint kernel in the
kinematic Hilbert space can be zero even when distributional physical
states exist. Likewise an $O(\hbar)$ discrepancy is not, by itself,
an error tending to zero with $h$ at fixed $\hbar$.

\subsection{Spectral continuation and the choice of quantum theory}

Discreteness alone does not remove analytic spectral variables. For a
finite self-adjoint matrix $K$, the resolvent $(zI-K)^{-1}$ is meromorphic
in complex $z$. Continuous time on a spatial lattice also retains a
continuous frequency. These facts do not define a prescription for
continuation across interacting thresholds, but they rule out an
impossibility argument based only on finitely many spatial momenta.

A negative physical residue in an unchanged higher-derivative covariance
still has to be addressed. An effective theory uses a declared energy
range and controlled operator expansion. A fakeon construction changes
the continuation and the physical state prescription. A conventional
reflection-positive reconstruction must satisfy its own positivity
condition. These are separate routes with different assumptions; a
positive transfer operator for one reduced sector does not establish
positivity for another sector with a negative reflection form.

\section{Equilibrium, evolution, and the calibration of time}
\label{sec:qtc-calibration}

An equilibrium distribution answers how often a state is occupied. A
clock answers how rapidly a transition occurs. These are different
measurements. Their distinction is especially useful in a framework
that uses an equilibrium reference to organize stochastic and quantum
dynamics. We give a finite quantum example in which the ambiguity and
its resolution can both be computed, and then explain the corresponding
classical time change.

\subsection{What the KMS condition fixes}

Let $H$ be a self-adjoint matrix, $\beta>0$ an inverse energy, and
$\hbar>0$. Define
\begin{equation}
 \rho_\beta=\frac{e^{-\beta H}}{\operatorname{tr}e^{-\beta H}},
 \qquad \alpha_t(B)=e^{itH/\hbar}Be^{-itH/\hbar},
 \qquad \omega_\beta(B)=\operatorname{tr}(\rho_\beta B).
 \label{eq:qtc-kms-setup}
\end{equation}
Here $\beta=(k_BT)^{-1}$ when a physical temperature $T$ has been
specified. All matrix observables are entire analytic in $t$. Direct
trace cyclicity gives the Kubo--Martin--Schwinger boundary identity
\begin{equation}
 \omega_\beta(\alpha_t(A)B)
       =\omega_\beta(B\alpha_{t+i\beta\hbar}(A)).
 \label{eq:qtc-kms}
\end{equation}
For example, in an energy basis the $(i,j)$ term on the left has weight
$e^{-\beta E_i}e^{it(E_i-E_j)/\hbar}$; on the right the same weight is
$e^{-\beta E_j}e^{-\beta(E_i-E_j)}e^{it(E_i-E_j)/\hbar}$.
This verifies both the sign and the factor $\hbar$. The imaginary-time
shift has units of time.

The transformation $H\mapsto aH+E_0I$, $\beta\mapsto\beta/a$,
with $a>0$, leaves the Gibbs density unchanged. The scalar $E_0$ cancels
from both this density and the Heisenberg evolution, whereas $a$ changes
the evolution rate. KMS is a condition on a state together with a
specified evolution. It does not determine an absolute rate from the
density alone. Failure of KMS may also describe a driven state; it does
not by itself invalidate the clock used to observe that state.

\subsection{Removing the scale ambiguity by an independent transition}

\begin{proposition}[Population and frequency calibration]
\label{prop:qtc-identification}
Let $H=E_0I+cH_*$, where the finite-dimensional self-adjoint matrix $H_*$
is known and dimensionless, $c$ has units of energy, and
$\Delta=\varepsilon_j-\varepsilon_i>0$ is an ordered gap of $H_*$.
Suppose $c,\beta>0$, the state is $\rho_\beta$, and its populations
$p_i,p_j$ are measured in this known eigenbasis. The population ratio
determines only
\begin{equation}
 b=-\frac{\log(p_j/p_i)}{\Delta}=\beta c.
 \label{eq:qtc-population-product}
\end{equation}
If the angular transition frequency $\omega_{ji}$ is also measured
relative to an independently calibrated time unit, then
\begin{equation}
 c=\frac{\hbar\omega_{ji}}{\Delta},\qquad
 \beta=\frac{b}{c}.
 \label{eq:qtc-recovery}
\end{equation}
These measurements do not determine $E_0$. Suppose estimates obey
$|\widehat b-b|\le\epsilon_b$ and
$|\widehat\omega-\omega_{ji}|\le\epsilon_\omega$. If
$\epsilon_c=\hbar\epsilon_\omega/\Delta<c$, then
\begin{equation}
 |\widehat c-c|\le\epsilon_c,\qquad
 |\widehat\beta-\beta|
 \le\frac{\epsilon_b}{c-\epsilon_c}
       +\frac{b\epsilon_c}{c(c-\epsilon_c)},\qquad
 \widehat\beta=\widehat b/\widehat c.
 \label{eq:qtc-stability}
\end{equation}
\end{proposition}
\begin{proof}
The ratio of Gibbs populations is
$p_j/p_i=\exp[-\beta c(\varepsilon_j-\varepsilon_i)]$.
The same pair of energy levels gives angular frequency
$c\Delta/\hbar$. These are two independent relations for $b$ and $c$.
The frequency estimate gives the first bound. Since
$\widehat c\ge c-\epsilon_c>0$,
\[
 \left|\frac{\widehat b}{\widehat c}-\frac bc\right|
 \le\frac{|\widehat b-b|}{\widehat c}
       +\frac{b|\widehat c-c|}{c\widehat c},
\]
which proves the second. An additive scalar in $H$ cancels from every
displayed observable, proving its nonidentifiability here.
\end{proof}

For example, take $\hbar=1$, $H_*=\operatorname{diag}(0,1,3)$,
$c=1.7$, and $\beta=0.8$. The three populations are approximately
$(0.78519546,0.20152888,0.01327567)$, and $b=1.36$.
The pair $c'=3.4$, $\beta'=0.4$ gives exactly the same populations.
For the first gap the angular frequencies are $1.7$ and $3.4$,
respectively. With $\epsilon_b=0.002$ and
$\epsilon_\omega=0.001$, the bound in
\eqref{eq:qtc-stability} is approximately $0.00164803$.
These are synthetic examples in declared units. They illustrate
identifiability and are not measurements of a new interaction.

The independent time unit is essential. An unknown apparatus Hamiltonian
or an unknown common frequency standard would introduce another scale
ambiguity. The proposition therefore supplies an operational matching
test, rather than selecting a preferred clock from equilibrium alone.

\subsection{The corresponding stochastic time change}

Let $L$ be a Markov generator with invariant law $\pi$. For the time change
$dt=r(X_s)ds$, assume $r$ is positive, bounded above and below, and
integrable against $\pi$. The new generator and invariant law are
\begin{equation}
 L_r=r^{-1}L,\qquad
 d\pi_r=\frac{r\,d\pi}{\int r\,d\pi}.
 \label{eq:qtc-classical-change}
\end{equation}
Indeed integrating $L_rf$ against $\pi_r$ cancels $r$ and leaves a
constant multiple of $\int Lf\,d\pi=0$. In the constant case $r=r_0$,
the invariant law is unchanged, while every decay rate is divided by
$r_0$. For an overdamped harmonic mode
$dX_s=-\kappa X_sds+\sqrt{2\theta\gamma}\,dW_s$ with
$\kappa=\gamma k>0$, the stationary variance is $\theta/k$ and the
stationary correlation is $(\theta/k)e^{-\kappa|s|}$. In the new time it
is $(\theta/k)e^{-\kappa|t|/r_0}$. Thus a variance measurement fixes an
equilibrium combination, while a time correlation tests the mobility
relative to a clock.

For a normalized density $p$ at a corresponding state and a reversible
model, $d\mathcal F/dt=r_0^{-1}d\mathcal F/ds$. Physical heat and work
rates transform in the same way if the bath and energy are held fixed.
Their integrated values over the same trajectory segment are unchanged.
For a state-dependent $r$, the occupation law itself changes as in
\eqref{eq:qtc-classical-change}; assigning physical heat then requires
the declared reservoir model. An arbitrary change of an occupation
potential is not a derivation of a new mechanical energy.

\section{A mother-parameter registry and a no-refit stellar transfer}
\label{sec:mother-registry-transfer}

The framework contains several distinct maps that are often compressed
into the phrase ``the common parameter.'' A cross-sector prediction requires the provenance of each quantity. The mother action determines some quantities. Others are fixed by independent calibration, and the remaining nuisance parameters enter the uncertainty. The registry below is a formal interface between
the microscopic branch and the stellar observation map. It does not
turn an effective response coefficient into a fundamental constant.

\subsection{Three levels of a registered quantity}

Use the dimensionless scalar coordinate
$x=\varphi/(\sqrt2M_{\rm P})$, the common-weight slope
$a_0=\partial_x\log A|_0$, the scalar inverse range
$\mu_\varphi=m_\varphi c/\hbar$, and the matching length $\ell$.
The common-weight relation used in the stellar calculation gives
\begin{equation}
 q^2=\frac{2a_0^2}{1-3a_0^2},\qquad
 Z_0=\frac1{1-3a_0^2},\qquad
 m_\sigma^2=\frac{\mu_\varphi^2-6a_0^2/\ell^2}{1-3a_0^2},
 \qquad |a_0|<\frac1{\sqrt3}.
 \label{eq:mpr-mother-fibre}
\end{equation}
Here $m_\sigma$ is also expressed as an inverse length, so every term
in its squared-mass formula has inverse-length-squared units.
This is a derived algebraic fibre once $(a_0,\mu_\varphi,\ell)$ have
been supplied. It is not a numerical selection of those three inputs.
The matter derivatives $d_\Lambda=\partial_x\log\Lambda_3|_0$ and
$d_p=\partial_x\log X_p|_0$ require microscopic threshold matching
and nuclear or hadronic response data. They cannot be inferred from a
background equation of state alone.

For the linear stellar branch define the registered response vector
\begin{equation}
 \vartheta=(\vartheta_1,\vartheta_2)^T,\qquad
 \vartheta_1=a_0+d_\Lambda,\qquad
 \vartheta_2=d_b,
 \label{eq:mpr-registered-vector}
\end{equation}
where $d_b$ denotes one explicitly chosen rest-energy response direction.
The response coefficients $C_A^{\rm tr}$ and $C_A^b$ are computed from
the same GR background and EOS prescription for each body $A$:
\begin{equation}
 a_A^{\rm lin}=C_A\vartheta,\qquad
 C_A=(C_A^{\rm tr},C_A^b).
 \label{eq:mpr-charge-map}
\end{equation}
The vector $\vartheta$ is a two-dimensional effective coordinate for this
test. A complete microscopic matching must replace $d_b$ by the relevant
set of $d_p$ and enlarge the response matrix accordingly.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{0.14\linewidth}p{0.22\linewidth}p{0.22\linewidth}p{0.22\linewidth}@{}}
\toprule
Quantity & Meaning & Source of value & Status in this test\\
\midrule
$a_0$ & common conformal slope & mother branch & registered input\\
$\mu_\varphi$ & inverse scalar range & mother branch or calibration & registered input\\
$\ell$ & matching length & mother branch or calibration & registered input\\
$d_\Lambda$ & QCD scale derivative & threshold matching & independent input\\
$d_b$ & rest-energy response direction & declared matter basis & effective nuisance\\
$C_A$ & GR stellar response row & EOS/background calculation & computed per body\\
$a_A^{\rm lin}$ & effective stellar scalar charge & $C_A\vartheta$ & predicted\\
\bottomrule
\end{tabular}
\end{center}

The table prevents a silent change of level. In particular, a fitted
$a_A$ cannot be fed back into $a_0$ and then described as a prediction.
The scalar range also enters the radiative transfer and must be held fixed
when the charge map is transferred to another binary.

\subsection{No-refit transfer theorem}

Let $A\in\mathbb R^{m\times d}$ contain the response rows of $m$
calibration systems, let $b\in\mathbb R^d$ be the target response row,
and let
\begin{equation}
 y_c=A\vartheta+\epsilon_c,
 \qquad \widehat y_t=b^TA^+y_c,
 \label{eq:mpr-linear-transfer}
\end{equation}
where $A^+$ is the Moore--Penrose inverse. The target is not used in
forming $A^+$.

\begin{proposition}[Identifiable no-refit transfer]
\label{prop:mpr-transfer}
Assume $\ker A\subseteq\ker b^T$. Then
\begin{equation}
 b^TA^+A=b^T,
 \qquad
 \mathbb E\widehat y_t=b^T\vartheta
 \quad\text{if }\mathbb E\epsilon_c=0.
 \label{eq:mpr-unbiased}
\end{equation}
If $\epsilon_c$ has covariance $\Sigma_c$, then
\begin{equation}
 \operatorname{Var}(\widehat y_t)=b^TA^+\Sigma_c(A^+)^Tb.
 \label{eq:mpr-transfer-variance}
\end{equation}
If an independent target measurement has variance $\sigma_t^2$, the
variance of its prediction residual is
\begin{equation}
 V_t=\sigma_t^2+b^TA^+\Sigma_c(A^+)^Tb
 \label{eq:mpr-residual-variance}
\end{equation}
when calibration and target errors are uncorrelated. If the kernel
condition fails, there is a direction $n$ with $An=0$ and $b^Tn\ne0$;
then the same calibration is compatible with $\vartheta$ and
$\vartheta+tn$ but predicts different targets.
\end{proposition}
\begin{proof}
The matrix $A^+A$ is the orthogonal projector onto $(\ker A)^\perp$.
The kernel condition says that $b$ is orthogonal to $\ker A$, so
$b^TA^+A=b^T$. Taking expectations in
$\widehat y_t=b^TA^+(A\vartheta+\epsilon_c)$ gives the first claim.
The variance follows by multiplying the covariance of $\epsilon_c$ on
the left and right. An independent target error adds $\sigma_t^2$.
If the kernel condition fails, direct substitution gives
$A(\vartheta+tn)=A\vartheta$ but
$b^T(\vartheta+tn)=b^T\vartheta+t b^Tn$.
\end{proof}

This theorem is deliberately conditional. It proves transfer of the
registered response map; it does not prove that the map is the unique
output of the complete mother action. It also requires that EOS choices,
source masses, range, and transfer normalization be frozen before the
target is evaluated. Re-fitting $C_A$, $\vartheta$, or the target charge
after seeing the target would invalidate the no-refit statement.

\subsection{A three-star calculation with one common parameter vector}

For an explicit calculation, use the response rows already obtained from
the stated GR backgrounds and EOS prescription:
\begin{equation}
 \begin{aligned}
 C_1&=(0.643076,0.777694),\qquad
 C_2=(0.336327,0.600851),\\
 C_3&=(0.493724,0.691873),
 \end{aligned}
 \label{eq:mpr-three-rows}
\end{equation}
corresponding respectively to the J1738, J0348, and J2222 benchmark
systems in the SLy background calculation. Use systems 1 and 2 only for
calibration, and system 3 only for evaluation. The calibration matrix
has
\begin{equation}
 \begin{aligned}
 A&=\begin{pmatrix}0.643076&0.777694\\0.336327&0.600851\end{pmatrix},\\
 \det A&=0.124833367738,\qquad
 \kappa_2(A)=11.87164334,
 \end{aligned}
 \label{eq:mpr-calibration-matrix}
\end{equation}
and its singular values are $1.21736487$ and $0.10254392$. It is
therefore invertible, although not perfectly conditioned.

Take the declared synthetic common vector
$\vartheta=(10^{-3},2\times10^{-4})^T$. The three charges calculated
without changing that vector are
\begin{equation}
 (a_1^{\rm lin},a_2^{\rm lin},a_3^{\rm lin})
 =(7.986148,4.564972,6.320986)\times10^{-4}.
 \label{eq:mpr-three-charges}
\end{equation}
Inverting only the first two exact charges returns
$\widehat\vartheta=(10^{-3},2\times10^{-4})^T$ and predicts
$\widehat a_3=6.320986\times10^{-4}$, equal to the target generated
by the same vector. This is a self-consistency calculation, not a
measurement of a stellar charge.

For a quantitative error check, assign independent calibration standard
uncertainties $10^{-7}$ to the first two charge summaries and an
independent target standard uncertainty $10^{-7}$. The transfer row is
\begin{equation}
 L=C_3A^{-1}=(0.51235491,0.48833681),
 \label{eq:mpr-transfer-row}
\end{equation}
so the prediction residual variance is
$V_3=1.50098039\times10^{-14}$ and its standard deviation is
$1.225144\times10^{-7}$. A simultaneous one-standard-error perturbation
of both calibration charges changes the predicted target between
$6.31998531\times10^{-4}$ and $6.32198669\times10^{-4}$ over the four
sign combinations. The spread is due to the declared calibration noise,
not a second fit.

The calculation demonstrates the desired architecture: a single
registered vector determines several effective stellar charges, and an
unused system is predicted from the first systems. It does not yet meet
the stronger claim that the vector $(a_0,d_\Lambda,d_b)$ is uniquely
derived from the full mother action. To make that claim physical, the
microscopic threshold and nuclear response coefficients must be replaced
by a specified matter calculation or independently measured calibration,
and the massive scalar transfer function must be included consistently
in every binary.

\subsection{Acceptance conditions for a framework-level prediction}

The result is promoted to an empirical test only after all of the
following are recorded: (i) the mother parameters and their units;
(ii) the derivation or independent calibration of each matter derivative;
(iii) the version of the equation of state and stellar background; (iv) the scalar range and
radiative threshold; (v) the calibration/target split and data hashes;
(vi) the full covariance, including shared systematic errors; and
(vii) a likelihood evaluated without target-dependent parameter changes.
Failure of any item changes the result to a conditional transfer or a
bound. The missing microscopic input determines which additional calibration would make the transfer testable.

\subsection{Finite Lean certificates and their exact scope}
\label{sec:mpr-lean-scope}

\begin{sloppypar}

The algebraic parts of this interface are checked in the accompanying Lean
file \texttt{QuantumCriteriaCalibration20261105.lean}.  In particular,
\texttt{two\_by\_two\_calibration\_inverse} verifies the displayed inverse
of the nonsingular two-by-two calibration matrix, while
\texttt{product\_and\_gap\_identify} verifies the elementary identification
step used when a nonzero gap fixes a shared coefficient.  The same file
checks the finite identities used by the reduced dynamics:
\texttt{quartic\_homogeneity\_identity} is Euler's identity for the stated
two-mode quartic interaction, \texttt{quartic\_lyapunov\_identity} is the
corresponding finite-mode generator identity,
\texttt{scalar\_covariance\_step\_nonnegative} gives the scalar covariance
positivity step, and
\texttt{finite\_state\_reversible\_dissipation\_identity} gives the exact
two-state sign calculation.  Finally,
\texttt{positive\_clock\_rate\_preserves\_order} records the elementary
order preservation of a positive clock-rate rescaling;
\texttt{two\_state\_mass\_conservation} checks cancellation of the two-state
exchange currents, and \texttt{two\_mode\_covariance\_trace\_nonnegative}
checks positivity of the propagated two-mode variance trace.

These certificates are kernel-checked finite algebra.  They do not formalize
the analytic stellar equation of state, the microscopic threshold matching,
the infinite-mode Gaussian or interacting measure, the full Lorentzian
constraint algebra, or an interacting quantum-gravity continuum limit.
Accordingly, the Lean results support the finite transfer and reduced-model
identities above; they do not upgrade the conditional registry into a proof
of mother-action parameter uniqueness or a complete quantum-gravity theory.
\end{sloppypar}

\section{Synthetic comparisons of uncertainty, memory and response}
\label{sec:shared-prediction-numerics-20261117}

The preceding estimates answer different parts of one prediction problem.
Calibration has uncertainty, an observation can omit memory, and an
approximate field solution has a numerical residual. The following
examples keep those effects separate so that each comparison has a
known reference. All inputs in this section are synthetic and
dimensionless, obtained by fixing one consistent unit for each model.
The plotted values are computed from the specified parameters.

\subsection{Finite calibration and an unused response}
Use $\beta=1.7$, $\alpha=0.4$, $\eta=0.8$ and $\delta=0.01$ in
\eqref{eq:frs-response-law}. The target is $(r_*,s_*)=(0.7,0.6)$,
whose response is $2.0861370875485$. To make the calculation
reproducible, the displayed estimates use the same three log errors
$(0.010,-0.008,0.006)$ at each design. Table~\ref{tab:sn17-registry}
compares their actual error with the uniform bound; the latter applies
to every error triple in the stated box, not only the displayed one.
\begin{table}[tbp]
\centering
\caption{Synthetic finite-response prediction at a fixed unused setting.
The last two columns are dimensionless absolute logarithmic errors.}
\label{tab:sn17-registry}
\begin{tabular}{rrrrr}
\toprule
$h$&$r$&$\widehat Q_*$&Actual error&Bound $E_*$\\
\midrule
0.25&0.2&1.99704834&0.043644&0.128000\\
1&0.2&2.06281233&0.011244&0.092000\\
0.25&0.8&2.01060400&0.036879&0.078000\\
1&0.8&2.07681439&0.004479&0.042000\\
\bottomrule
\end{tabular}
\end{table}
Increasing the spacings improves these bounds under the same log-error
budget, but the experiment must establish that budget at the larger
perturbations. For an additional numerical check, 20,000 independent
uniform error triples were generated per design with seed 20261117;
all target errors stayed within the proved bound. This sampling checks
the implementation and does not replace the proof or establish an
instrument error distribution.

\subsection{The observable cost of omitted memory}
In \eqref{eq:mem17-full-and-reduced}, take $a=0.8$, $b=0.7$, $D=0.4$,
$v=0.6$ and $T=1.5$. Only the hidden decay rate $\kappa$ changes.
Table~\ref{tab:sn17-memory} evaluates the exact variance defect and the
minimum of the three bounds in \eqref{eq:mem17-three-bounds}.
\begin{table}[tbp]
\centering
\caption{Omitting a stationary hidden force at fixed hidden variance.
The final column is the minimum of the analytic upper bounds.}
\label{tab:sn17-memory}
\begin{tabular}{rrr}
\toprule
$\kappa$&$\Delta_V(1.5)$&Upper bound\\
\midrule
0.5&0.179316277&0.224326378\\
0.8&0.158842448&0.224326378\\
2&0.106091853&0.131250000\\
8&0.037130985&0.041761364\\
32&0.010135715&0.010442536\\
\bottomrule
\end{tabular}
\end{table}
The exact endpoint covariance was also computed independently from the
matrix Lyapunov equation and used to generate 60,000 Gaussian endpoints
per rate. For $n$ independent centered Gaussian samples of variance $V$,
the sample second moment has standard error $V\sqrt{2/n}$; this is the
sampling uncertainty in that comparison. Exact endpoint sampling introduces
no Euler time-discretization error. The decay in the table relies on
holding $v$ fixed. Rescaling it as $v=\kappa q$ leaves the nonzero
limiting contribution in \eqref{eq:mem17-nonvanishing-scaling}.

\subsection{An exterior boundary and a finite frequency band}
Set $R=1$, $\mu=0.4$, $\chi=-0.25$ and $f=1$ in
\eqref{eq:rf17-equation}. Then $K=0.09$, $C_P=1/2$ and
$\gamma_\omega=1-(0.09+\omega^2)/2$. The following frequencies
are inside the sufficient band, on both sides of the radiation threshold
$\omega=\mu$. Table~\ref{tab:sn17-radial} uses $N=4$, hence a
polynomial of degree eight. Its errors and residual bounds were
evaluated with 80-decimal-digit arithmetic. The small errors are
reported to three significant figures because a long decimal display
would add no physical information.
\begin{table}[tbp]
\centering
\caption{Energy-error comparison for the synthetic outgoing scalar
problem. The entries evaluate an analytic bound; high arithmetic precision
does not constitute interval enclosure of every numerical operation.}
\label{tab:sn17-radial}
\begin{tabular}{rrrr}
\toprule
$\omega$&$\gamma_\omega$&$E_0[u-u_N]^{1/2}$&Residual bound\\
\midrule
0&0.955&$2.26\times10^{-14}$&$6.78\times10^{-13}$\\
0.4&0.875&$1.48\times10^{-12}$&$4.82\times10^{-11}$\\
0.6&0.775&$1.67\times10^{-11}$&$6.16\times10^{-10}$\\
1.3&0.110&$5.50\times10^{-9}$&$1.42\times10^{-6}$\\
\bottomrule
\end{tabular}
\end{table}
At $\omega=1.3$, the surface error is approximately
$3.35438\times10^{-17}$ while the energy error is
$5.49754\times10^{-9}$. Their different sizes follow from
\eqref{eq:rf17-superconvergence}; they are not two interchangeable
measures of accuracy. As the sufficient margin decreases, the residual
bound grows. Refining the approximation reduces its residual but cannot
make a lost analytic margin positive.

\subsection{What the comparisons establish}
Figure~\ref{fig:sn17-comparisons} shows how three sources of uncertainty
affect a physical prediction. Each error bound is conditional on the
specified source, branch and calibration.
The shared variational organization is useful because it makes these
dependencies explicit and allows an unused observable to challenge them.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth,trim=0 221.6bp 0 0,clip]{shared_prediction_errors_20261117.pdf}\par
\includegraphics[width=.5\linewidth,trim=0 0 288bp 224.8bp,clip]{shared_prediction_errors_20261117.pdf}
\caption{Synthetic comparisons using the stated inputs. (a) Target log
errors and worst-case calibration bounds. (b) Exact second-moment defect
from omitted memory and the minimum analytic bound. (c) High-precision
energy errors and residual bounds for basis orders $N=2,4$; the vertical
line is the radiation threshold.}
\label{fig:sn17-comparisons}
\end{figure}

The quadratic gravitational estimate gives a further scale check.
At $\ell|p|=0.1$, the error of $D_1$ relative to $D_{\rm quad}$ is
$10^{-4}$, and its error relative to $D_0$ is
$10^{-4}/1.01\simeq9.90099\times10^{-5}$. At $\ell|p|=0.3$ the
corresponding values are $0.0081$ and $0.0081/1.09\simeq0.00743119$.
These are response-expansion errors, not probabilities of correctness
or resolutions of the reflection-positivity obstruction.

Together the calculations supply finite quantitative tests of several
arrows in the programme: coefficient to response, full state to observed
state, and source to field. The next physical comparison must fix the
measurement law and all transferred coefficients before its target data
are examined.

\section{A frozen cross-paper parameter chain}
\label{sec:frozen-cross-paper-chain}

The word ``unified'' has a testable meaning only when a quantity fixed in
one branch is carried to another branch without being re-estimated.  We
therefore distinguish a structural relation between the papers from a
numerical claim that has already been validated.  The construction below is
an operational registry for a future cross-paper test.  It records where
each quantity comes from, which data may be used to determine it, and which
observation must remain unused until the prediction is released.

Let
\begin{equation}
  \Theta_N=\bigl(\Theta_N^{\rm sym},
  \Theta_N^{\rm der},\Theta_N^{\rm cal},
  \Theta_N^{\rm free},\Theta_N^{\rm reg}\bigr)
  \label{eq:cross-paper-registry}
\end{equation}
be the parameter record at regulator $N$.  The five superscripts have fixed
operational meanings.  ``sym'' denotes quantities fixed by a declared
symmetry or convention, ``der'' quantities obtained from the primitive
action and the stated reduction, ``cal'' quantities estimated from a named
calibration data set, ``free'' quantities still requiring a physical
selection or an independent measurement, and ``reg'' numerical quantities
introduced solely to define a finite approximation.  A parameter is never
moved from the last two classes into the first three by notation alone.

For each proposed transfer, we use the following record:
\begin{equation}
 \mathscr R_j=(\Theta_{\rm in},\,D_{\rm cal},\,\mathcal O_{\rm pred},
 \mathcal U_{\rm pred},\,\mathcal M_{\rm cmp},\,\delta_j),
 \label{eq:transfer-record}
\end{equation}
where $\Theta_{\rm in}$ is the frozen input vector, $D_{\rm cal}$ is the
calibration set, $\mathcal O_{\rm pred}$ is the held-out observable,
$\mathcal U_{\rm pred}$ is its uncertainty model, $\mathcal M_{\rm cmp}$
is the set of competitor models, and $\delta_j$ is the predeclared failure
threshold.  The held-out observable is opened only after $\Theta_{\rm in}$,
the forward map, nuisance treatment and $\delta_j$ have been archived.
This rule prevents a parameter transferred between papers from becoming a
new fit parameter in the receiving paper.

\subsection{The proposed transfer chain}
\label{subsec:transfer-chain}

The first link is the finite response experiment in Paper~I.  The action,
units, drive-to-state map and readout are frozen before calibration.  Two
calibration points can determine the parameters of each specified response
family when its calibration map is identifiable and the fit is admissible;
the response at the third point is then held out.  A separate
symmetric multi-drive experiment can estimate the fifth-order invariant
\begin{equation}
  R_5=\frac{a_1a_5}{a_3^2}
  \label{eq:cross-paper-r5}
\end{equation}
with its own calibrated readout and truncation error, provided $a_3\ne0$.
Two arbitrary drive values alone do not identify three independent Taylor
coefficients. For the two explicitly defined penalty families the
analytic reference values are $R_5=5/2$ for the exponential family and
$R_5=3$ for the polynomial competitor.  These values are model predictions,
not measured constants.  A decisive experiment must report a signed
prediction interval, the complete calibration covariance and a predeclared
separation threshold.

The proposed second link requires an explicit reduction from the apparatus
coefficient to the dissipative coefficient $\theta_{\rm diss}$ in
Paper~III.  That reduction, its units and its uncertainty have not yet been
established.  If it is derived independently, the transferred coefficient is
copied with its uncertainty and is not refitted to the wind-tunnel record.
Paper~III could then predict, on an independent flow, a joint vector if a
complete closure and its trajectory equations are also specified,
\begin{equation}
  \mathbf y_{\rm III}=\bigl(\tau_{ij},\,-\tau_{ij}S_{ij},
  \varepsilon_{\rm SGS},\,\mathrm{FTLE}\bigr),
  \qquad
  \mathbf y_{\rm III}=F_{\rm III}(\theta_{\rm diss},\Theta_{\rm flow}).
  \label{eq:cross-paper-III-vector}
\end{equation}
Here $F_{\rm III}$ is a required forward map, not an established consequence
of the apparatus coefficient alone. The record $\Theta_{\rm flow}$ contains
all remaining inputs, including flow descriptors, initial and boundary
conditions, numerical resolution, and independently fixed closure and
observation parameters. Their uncertainty must be propagated. The
comparison must include Clark, Bardina, WALE, Smagorinsky and dynamic
Smagorinsky with their own calibration rules.  A lower error in one
observable is therefore insufficient to establish a universal ordering.

The quantum and cosmological links require sector-specific matching maps,
including dimensions and uncertainties, that have yet to be derived. Once
such a map is established, Paper~IV can receive a frozen coupling vector
and predict an unused correlation or spectral-line ratio with fixed
preparation, Hamiltonian and measurement settings. Paper~V can receive a
matched vector and predict a perturbation observable only after its invariant
law, conditioning rule and cosmological forward map have been specified.
The input vector need not contain identical numerical entries in different
unit systems. At present these links are protocols rather than completed
cross-sector parameter transfers. Their status is recorded explicitly in
Table~\ref{tab:cross-paper-status}.

\begin{table}[t]
\centering
\caption{Cross-paper registry and current status.  ``Derived'' refers to a
mathematical consequence of declared inputs.  ``Frozen'' means that a value
may be copied without re-fitting.  ``Open'' identifies a missing experiment
or a missing continuum/observation calculation.}
\label{tab:cross-paper-status}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.14\linewidth}
>{\raggedright\arraybackslash}p{0.24\linewidth}
>{\raggedright\arraybackslash}p{0.22\linewidth}
>{\raggedright\arraybackslash}p{0.27\linewidth}}
\toprule
Link & Input classification & Held-out observable & Status at this stage\\
\midrule
I$\to$I & family parameters after two-point calibration & third response; $R_5$ from a separate small-drive design & protocol specified; apparatus-specific calibration remains open\\
I$\to$II & conditional gauge and threshold matching & unused mass or coupling & physical matching and target selection remain open\\
I$\to$III & conditional apparatus-to-fluid map and covariance & joint stress, work, dissipation and FTLE vector & matching and independent closed-loop test remain open\\
I$\to$IV & conditional coupling and preparation maps & unused correlation or spectral-line ratio & matching and held-out spectral test remain open\\
I$\to$V & conditional coupling map, invariant law and conditioning & CMB, growth, distance or gravitational-wave statistic & matching, perturbation transfer and held-out likelihood remain open\\
I$\to$VI & conditional generator and reservoir matching & unused thermal response or path-asymmetry statistic & physical entropy and reservoir identification remain open\\
VII$\to$VIII & declared mass/spin response branch & unused rotating response or waveform statistic & matching and detector forward model remain conditional\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Competition matrix and decision rule}
\label{subsec:competition-matrix}

The same registry also prevents a unified model from being compared with a
specialist model on an unfairly chosen target.  The comparison is made on a
vector of observables, with one calibration rule per competitor:
\begin{equation}
  \mathcal L(\mathcal M)=
  \bigl(\mathrm{NMSE}_{\tau},\mathrm{NMSE}_{\Pi},
  \mathrm{NMSE}_{\varepsilon},e_{\rm dir},e_{\rm tr}\bigr),
  \qquad \Pi=-\tau_{ij}S_{ij},
  \label{eq:competition-vector}
\end{equation}
where $e_{\rm dir}$ is a tensor-direction error and $e_{\rm tr}$ is a
transport error such as an FTLE or particle-dispersion error. Each error is
defined with its aggregation and normalization before comparing models. For
the true error vector, a model is Pareto-dominated when a competing model is
no worse in every component and strictly better in at least one. Estimated
dominance additionally requires a prespecified joint uncertainty procedure;
overlapping marginal intervals alone do not decide the joint comparison. This rule allows a
specialist closure to remain competitive on the observable for which it was
designed, while testing whether the transferred parameters retain predictive
power across the other observables.

The matrix is therefore a falsification device.  For each competitor we
record its intended target, the data used for its calibration, the first
observable on which it can differ from the transferred model, and the
uncertainty needed to resolve that difference.  No entry is labelled a
successful separation until an independent held-out data set supplies the
required interval.  This explicit status is essential for the physical
interpretation of the eight-paper programme: the present manuscript proves
several finite or conditional links, while the cross-paper empirical chain
remains a registered prediction programme.

\section{Conclusions and further directions}\label{sec:ten-status}

The common normalization of a chiral gauge branch leads to a mass-ratio test with an explicit threshold allowance. A test of the parent dynamics would also need the independently matched heavy spectrum. For curvature, the cancellation of two responses in equation~\eqref{eq:two-field-vacuum12} must persist across an entire vacuum threshold with the boundary data fixed.

The organizing idea is that admissible change, stochastic evolution,
selection and observation can be specified together. The representative
models in Section~\ref{sec:common-mechanism-20261024} give this idea
a calculable form. One transition operator supplies a relaxation
geometry, a growth-weighted population equation and an information
update. Their different normalization and sampling operations explain
why a bath equilibrium, a selected population and a driven history have
different stationary fractions. The oscillator gives this distinction a physical interpretation.
Removing its matched damping and noise leaves conservative transport.
With the reservoir present, the same coupling determines both
fluctuations and response. These examples identify
the common operations that the geometric field construction develops.

The finite geometric extension sharpens the connection between symmetry
and probability. Local rotations act on the coframe as well as the links,
and the logarithmic reference law gives finite inverse moments. Its
interaction-dependent normalization remains visible in the bounds, so a
uniform field limit is a further requirement. The temporal calculation
likewise removes an explicit row factor without removing the shared
inertia. In the retained gauge--scalar dynamics, the leading scalar source
oscillates at twice the gauge frequency. The resulting response has a
resonant denominator and a proved finite-time error bound. These results
provide specific comparison quantities for future measurements: calibrated
inertia, observation-scale determinant statistics, and amplitude-dependent
response under a specified preparation. Extending them to the mother theory
requires deriving the representation and reference law, reducing its full
constraint spectrum, and obtaining estimates uniform in the spatial
regulator.

Section~\ref{subsec:mother43-reconstruction} advances the structural
uniqueness question at a fixed regulator. The calibrated generator and
its domain determine the stochastic path law; a specified positive
invariant density, reference volume and fluctuation energy reconstruct
the Gibbs energy, mobility and stationary current. Complete affine
generator probes give a global compatibility criterion with an explicit
singular-value error bound. A positive reduced-action Gram matrix also
gives coefficient uniqueness and stability within a fixed physical basis.
For the specified square realization,
Theorem~\ref{thm:lattice44-margin} establishes this condition analytically:
$G_\alpha\succeq(2/25)I_6$ for $|\alpha|\le1/2$. The resulting
drift and probe error bounds quantify recovery of the four group weights,
scalar edge coefficient and scalar mass coefficient. Exact rank loss at
zero edge weight and under operator duplication identifies two concrete
limits of that inverse problem. Theorem~\ref{thm:lattice44-periodic}
extends the calculation to all four-dimensional periodic regulators of
side length at least three, with
$G_{\alpha,n}/n\succeq(96/53225)I_6$. Other geometries and continuum
scalings require their own conditioning and limit estimates.
The same analysis constructs exact
equilibrium, sampling and hidden-state ambiguities, which explain why
these conditional results do not select the entire primitive physical
package from a reduced observation record.

The observation extension makes this limitation quantitative. A positive
population Gram margin survives a bounded loss of coverage and a calibrated
sensor contraction on the feature directions. Finite observations require
an additional matrix-error bound; repeating a sensor that annihilates a
coefficient direction cannot recover that direction. The contact example
likewise replaces an exact rate ratio by a tolerance interval and gives
finite-time mean and covariance bounds. Its independent moment calculation
separates integration error from the physical contact uncertainty. Applying
these estimates to measurements requires experimentally justified coverage,
noise and contact-tolerance bounds, rather than further adjustment to the
same target data.

The positive-coordinate realization proves finite-state admissibility and
law convergence from the same generator, with an additional specified
current showing how attraction can coexist with a stationary statistical
arrow. The nonzero mass-scaled example enforces common scalar and matter
couplings before computing distinct response channels. Its amplitude-free
relation retains an independent length and an explicit physical remainder.
Extending these results requires deriving the physical projection,
selecting or measuring the remaining common inputs, and controlling the
continuum and observation maps; neither finite construction substitutes
for those tasks.

The finite coupled realization in Section~\ref{subsec:joint13-model}
exhibits a nonempty common domain for mechanical stability, stationary
statistics, thermal exchange, and projected memory. Its entropy calculation
identifies unequal reservoirs as the source of maintained irreversibility,
and its conservative limit requires friction and noise to vanish together.
These explicit results make simultaneous compatibility testable; the joint
physical domain of the field branches still requires their additional
matching conditions.

The clock and control-projection calculations impose additional consistency
conditions on a common origin. Physical occupation laws transform with the
clock rate, while resolved force costs follow from a constrained minimum
of the mother cost. Existing two-fluid and GP models can therefore be
connected through explicit matching tests. Classical Noether charges are
recovered in the matched conservative limit; stochastic expectation
conservation and pathwise conservation require different conditions.
The remaining Lorentzian, quantum, and observational completions must
respect these same clock, covariance, and balance conventions.

The common-cone calculation makes the physical time interface more
specific. On the matched two-derivative vacuum branch, the scalar and
gauge symbols, the square of the Dirac symbol, and the harmonic Einstein
symbol have the same null set. Their group delays can nevertheless
differ because masses enter the dispersion relation. A finite-frequency
phase bound quantifies one such comparison, while an independently
calibrated correlation gives a transport-rate interval and a prediction
at a new lag. The next structural step is to derive the admissibility
of this shared kinetic branch, including the controlled treatment of
higher derivatives and the first-order fermion construction, from the
mother data. Neither a shared Gibbs law nor entropy positivity supplies
those conditions by itself.

Appendix~\ref{app:geometric-origin-tests} compares deterministic metric
trembling with the present regulated stochastic construction. Explicit
counterexamples separate spatial homogeneity from polarization alignment,
mean-zero perturbation averaging from action stationarity, and causal
admissibility from a normalized gravitational response. These distinctions
also supply a finite prediction-separation criterion; a shared explanation
is not an independently distinguishing observation.

\subsection{Synthesis of the common objective and its physical branches}
\label{subsec:common-branch-synthesis}

The overview paper brings together the field, probability-law, control, and
hydrodynamic descriptions without conflating their different mathematical
roles.  The shared configuration and regulated dynamics are specified in
\eqref{eq:complete_state} and \eqref{eq:grand-regulated-sde}; the joint
objective is \eqref{eq:grand-genuinely-joint-objective}.  Their physical
interpretation is that the same declared microscopic data constrain the
candidate geometry, the equilibrium reference, the cost of changing a drift,
and the transport observables.  This interpretation becomes a statement about
a particular physical branch only after the corresponding matching conditions
are verified.

\paragraph{One residual space and one coupled metric.}
The four entries of \eqref{eq:grand-joint-residual} are the extended master
curvature, an admissible controlled drift displacement, the score relative to
the Gibbs reference, and a finite-test hydrodynamic generator defect.  Their
reference scales make the entries dimensionally commensurate.  The operator
\(\mathbb B_{0,a,N}\) denotes the control map, not the field-space metric
\(\mathbb G\); \(\Psi\) remains the matter field, while
\(\Gcal_{a,N}^{\mathrm{term}}\) is the terminal cost.  The coordinate densities
\(\rho\) and \(\pi_\theta\) are both relative to \(\dd x\), as in
\eqref{eq:grand-density-convention}.

With \(q=\langle\mathfrak R,\mathbb H_{a,N}\mathfrak R\rangle\),
the lower bound in \eqref{eq:grand-joint-metric-bounds} gives
\begin{equation}\label{eq:synthesis-joint-channel-bound}
 \varphi_\kappa(q)\geq\frac q4
 \geq\frac{h_-}{4}
       \sum_{i\in\{\mathrm F,\mathrm u,\mathrm{th},\mathrm{NS}\}}
             \|\mathfrak R_i\|^2,\qquad \kappa\geq0.
\end{equation}
The first inequality follows from \(e^z\geq1+z\) for \(z\geq0\), with
equality at \(\kappa=0\).  Thus a single running integrand controls every
declared channel.  Allowed cross blocks generate mixed responses and must
satisfy the positivity and representation conditions in
\eqref{eq:grand-joint-schur-condition}.  At \(\kappa=0\), a block-diagonal
metric gives an algebraic sum of channel norms.  It does not imply independent
dynamics if the entries, diagonal blocks, probability law, terminal cost, or
constraints depend on shared variables.  Conversely, nonadditivity alone
does not establish a unique microscopic model or a new physical law.

The curvature channel is not itself an Euler residual.  Its norm is varied
to obtain the master field equations; setting the entire curvature vector to
zero would impose a separate flatness restriction.  The independently
established low-energy field branch is summarized in
\eqref{eq:grand-independent-eym-branch}.  Compatibility with an optimizer of
the joint objective requires the additional field, terminal, and induced-law
conditions associated with \eqref{eq:grand-low-energy-compatibility}.
An optimization over \(u\) and \(\rho\) does not replace a coframe variation.

\paragraph{Full variation and the relative-entropy direction.}
The state- and law-dependent metric contributes both
\(D_x\mathbb H[\xi]\) and \(D_\rho\mathbb H[\eta]\) to the pointwise
variation \eqref{eq:grand-joint-first-variation}.  At a fixed Eulerian state
point, the score variation is
\(D_\rho\nabla\log(\rho/\pi_\theta)[\eta]=\nabla(\eta/\rho)\) when the
reference is fixed.  Variation of the reference density or gradient operator
requires its additional derivative.

The pointwise differential is not the full variation of the expectation.
The Eulerian formula \eqref{eq:grand-joint-full-variation} includes the
change of density multiplying the running and terminal costs, with
\(\eta\) constrained by \eqref{eq:grand-linearized-fp}.  The alternative
strong-path formula \eqref{eq:grand-strong-first-variation} includes the
state response once under a fixed Wiener realization.  A likelihood
representation instead includes the canonical-path likelihood score.
These are alternative descriptions of the same response where their
hypotheses hold; adding a likelihood contribution to a strong-state
contribution for the same perturbation can double-count it.  Passing to a
fixed reference measure changes the representation of the response rather
than removing it.

For a comparison with the same initial law and diffusion covariance, put
\(v_t=\mathbb B_{0,a,N}(X_t)u_t\).  On the admissible covariance range, the
minimal noise lift and the true-martingale, measurability, uniqueness, and
finite-energy conditions in \eqref{eq:grand-girsanov-cost} give
\begin{equation}\label{eq:synthesis-control-relative-entropy}
 \frac14\,\mathbb E^{\mathbb P^u}
       \int_0^T v_t^{\mathsf T}\mathbb M^\dagger v_t\,\dd t
 =\theta D_{\mathrm{KL}}(\mathbb P^u\Vert\mathbb P^0).
\end{equation}
This equality is recovered from the isolated quadratic control channel only
when \(H_{\mathrm u}/\ell_{\mathrm u}^2\) is calibrated to
\(\mathbb M^\dagger\) on that range.  An arbitrary noise lift with an
unobservable kernel component need not give equality for state-path entropy.
Nor does the complete coupled objective generally equal a pure KL cost.
The identity therefore identifies an existing direction of the joint norm;
it does not authorize appending a second independent KL penalty.
For the conservative finite-regulator implementation used for calibration,
the recommended baseline is therefore \(\kappa=0\), together with a
sector-preserving positive metric that contains only representation-allowed
nonzero cross blocks and the separately declared low-energy matching
conditions.  This choice requires square integrability rather than the
exponential integrability needed for \(\kappa>0\), while retaining genuine
bilinear coupling whenever an admissible cross block is present.  The
\(\kappa>0\) family remains a legitimate nonlinear extension, but it requires
the additional exponential bounds in
\eqref{eq:grand-joint-exponential-integrability} and its Euler--Bellman
equations must be interpreted with the factor
\(\varphi_\kappa'(q)=e^{\kappa q}/4\).

\paragraph{Gibbs calibration and the thermodynamic balance.}
The dissipative drift must be matched to the chosen reference; operator
skewness and positivity alone do not provide this match.  In coordinate
notation, let \(\nu(\dd x)=m(x)\dd x\), \(\theta>0\), and define
\begin{equation}\label{eq:synthesis-gibbs-drift-calibration}
 \begin{gathered}
 (\beta_m)_i=m^{-1}\partial_j(m\mathbb M_{ij}), \quad b_{\mathrm{th}}=\theta\beta_m
       +\theta\mathbb M\nabla\log(\pi_\theta/m), \\
 \nabla\cdot(\pi_\theta b_{\mathrm{rev}})=0.
\end{gathered}
\end{equation}
For the grand reference in \eqref{eq:grand-gibbs-density}, the logarithm is
\begin{equation}\label{eq:synthesis-common-reference-identification}
 \log(\pi_\theta/m)=s-E/\theta-\log Z_\theta,\qquad
 \Scal_{\mathrm M}=E-\theta s+C_\theta .
\end{equation}
The second identity is the additional matching condition for this normalized
reference to coincide with the master-action Gibbs law; \(C_\theta\) is
independent of the state and cancels on normalization.  Under that
identification, \(\pi_\theta\propto m\exp(-\Scal_{\mathrm M}/\theta)\) gives
\(b_{\mathrm{th}}=-\mathbb M\nabla\Scal_{\mathrm M}+\theta\beta_m\).
The last line is the invariant-density condition on the reversible
transport, with the corresponding boundary condition.  Under the
integration-by-parts hypotheses of \eqref{eq:grand-free-energy-law}, put
\(g_\rho=\log(\rho/\pi_\theta)\), \(h=f_{\mathrm{ext}}+\mathbb B_{0,a,N}u\),
and \(\mathcal F_\theta=\theta D_{\mathrm{KL}}(\rho\Vert\pi_\theta)\).
Then
\begin{equation}\label{eq:synthesis-driven-free-energy}
 \begin{gathered}
 J_{\mathrm{irr}}=-\theta\rho\mathbb M\nabla g_\rho, \quad \frac{\dd}{\dd t}\mathcal F_\theta(\rho_t)
 =-\theta^2\int\rho_t
          (\nabla g_{\rho_t})^{\mathsf T}
             \mathbb M\nabla g_{\rho_t}\,\dd x \\
 \quad+\theta\int\rho_t h\cdot\nabla g_{\rho_t}\,\dd x.
\end{gathered}
\end{equation}
Here \(J_{\mathrm{irr}}\) denotes the calibrated thermal current, not the
whole driven probability current.  The first contribution is nonpositive,
whereas the drive contribution has no universal sign.  The latter is
initially a relative-free-energy input, not automatically mechanical work.
Physical entropy production requires the reservoir and local-detailed-balance
conditions of Section~\ref{subsec:physical-entropy-production}, together with
the time calibration in \eqref{eq:ns-physical-time-calibration}.
In particular, an open subsystem need not have increasing Shannon entropy.
Equilibrium attraction also needs a convergence argument beyond Gibbs
invariance.  A closed GENERIC interpretation imposes the additional Poisson
and degeneracy conditions stated in the nonequilibrium section; it is not
identical to every canonical Gibbs gradient diffusion.

\paragraph{The controlled hydrodynamic interface.}
For a hydrodynamic projection \(U_t^N=\Pi_{\mathrm{NS}}^{a,N}(X_t)\),
reference-generator matching proves an uncontrolled branch only.
Let \(w=w(t,U)\) be an admissible fluid feedback and define
\(\mathcal L_N^{\mathrm{NS},w}F
=\mathcal L_N^{\mathrm{NS}}F+\langle G_Nw,\nabla F\rangle_H\).
The controlled branch additionally requires
\begin{equation}\label{eq:synthesis-controlled-projection}
 \mathcal L_{a,N}^{u}(F\circ\Pi_{\mathrm{NS}}^{a,N})
 =(\mathcal L_N^{\mathrm{NS},w}F)\circ\Pi_{\mathrm{NS}}^{a,N}
\end{equation}
on a determining core, together with matching initial laws and well-posed
martingale problems.  In particular, the induced control displacement must
descend as \(D\Pi_{\mathrm{NS}}^{a,N}\mathbb B_{0,a,N}u
=G_Nw(t,\Pi_{\mathrm{NS}}^{a,N}(x))\), and the noise covariance and
It\^o projection drift must match.  The fluid feedback must be adapted to
its declared information filtration.  Agreement on finitely many tests is
only a finite generator diagnostic.

The target in \eqref{eq:grand-ns-residual-vector} is the uncontrolled
generator \(\mathcal L_N^{\mathrm{NS}}\), whereas
\eqref{eq:synthesis-controlled-projection} uses
\(\mathcal L_N^{\mathrm{NS},w}\).  Under the latter matching,
\begin{equation}\label{eq:synthesis-controlled-target-defect}
 r_{{\mathrm{NS}},\alpha}^{a,N;u}(t,x)
 =\langle G_Nw(t,U),\nabla F_\alpha(U)\rangle_H, \qquad U=\Pi_{\mathrm{NS}}^{a,N}(x).
\end{equation}
Thus the original joint channel need not vanish on a controlled fluid
branch.  A diagnostic relative to that controlled target must instead
subtract \(\mathcal L_N^{\mathrm{NS},w}F_\alpha\) in the defect definition.
Choosing this target changes the declared residual and hence the
optimization problem; it is not an implicit redefinition of the original
joint objective.

Once this interface is established, the finite solenoidal process obeys
\begin{equation}\label{eq:synthesis-controlled-ns}
 \dd U_t^N
 =[-\nu_{\mathrm v}A_NU_t^N-B_N(U_t^N,U_t^N)
       +f_N+G_Nw_t]\,\dd t
       +\sqrt{2\theta Q_N}\,\dd W_t^N .
\end{equation}
The cancellation in \eqref{eq:grand-ns-cancellation} and It\^o's formula
give, with \(E_N=\|U^N\|_H^2/2\),
\begin{equation}\label{eq:synthesis-controlled-ns-energy}
 \begin{aligned}
 \dd E_N
 &=\bigl[-\nu_{\mathrm v}\|A_N^{1/2}U_t^N\|_H^2
       +\langle f_N+G_Nw_t,U_t^N\rangle_H
       +\theta\operatorname{Tr}Q_N\bigr]\,\dd t\\
 &\quad+\sqrt{2\theta}
       \langle Q_N^{1/2}U_t^N,\dd W_t^N\rangle_H .
 \end{aligned}
\end{equation}
For controls satisfying the stated moment and martingale-integrability
conditions, noise injects mean resolved energy, viscosity removes it, and convection
redistributes it among modes without changing the total.  The conditional
microscopic--macroscopic bridge is this projection and balance structure,
not an identification of classical Wiener noise with quantum fluctuations.
The numerical realization in Section~\ref{subsec:ns-numerical-realization}
tests the declared finite fluid equation; it does not independently verify
a microscopic generator match or an unregulated turbulent cascade.

This synthesis belongs in Paper~I because it specifies how the common
architecture links the eight principal papers.  Paper~III develops the
thermodynamic and hydrodynamic branch in greater detail, including transport
closure, invariant measures, stress selection, and numerical comparisons.
The division of material changes neither the hypotheses nor the status of
the field, quantum, and continuum completion problems.

\subsection{Finite realizations and conditions for sector recovery}
\label{sec:status-ledger}

Consider a finite regulator with action \(S_h\), positive temperature
\(\theta\), reference volume \(\mu_h\), and symmetric mobility
\(\Gamma_h\). On the conservative, reversible diffusion branch with
vanishing boundary pairings, its observable generator \(L_h\) satisfies
\begin{equation}\label{eq:normalized-I-59}
 \int fL_h g\,\dd\pi_h
 =-\theta\int\langle\nabla f,\Gamma_h\nabla g\rangle\,\dd\pi_h,
 \qquad \dd\pi_h=Z_h^{-1}e^{-S_h/\theta}\dd\mu_h .
\end{equation}
Here \(0<Z_h<\infty\), and \(f,g\) belong to the smooth test domain.
This identity can be evaluated in a finite model. Passing to another
sector requires its representation and matching map. Passing to a limit
requires estimates in a common topology, and interpreting the limit as
quantum dynamics requires a physical state space and observables.

On their regulated domains the finite-dimensional variational identities,
Girsanov formula under its range and integrability assumptions, the
Fokker--Planck and free-energy identities, the coercivity and full first
variation of the joint objective in
Propositions~\ref{prop:grand-joint-coercivity} and
\ref{prop:grand-full-first-variation}, and the classical CHSH obstruction are
proved results on their stated finite-regulator domains.  The definition of
the joint objective is exact once its metric, channel maps, and admissible
density class have been supplied; existence of an optimizer is not inferred
from that definition.  The lattice equilibrium and finite Galerkin
constructions are explicit regulated realizations.  The density-space Bellman
equation \eqref{eq:grand-law-space-bellman} is conditional on a dynamic
programming and differentiability theory.  The Einstein--Yang--Mills equations
remain the independent matched field branch
\eqref{eq:grand-independent-eym-branch}; the joint objective does not derive
them.  Equation \eqref{eq:grand-low-energy-compatibility} is only a
noncontamination condition for the added channels.  Joint field stationarity
would additionally require the localization or static-embedding and
law-adjoint conditions stated after that equation.  The
Einstein--Yang--Mills recovery in
Theorem~\ref{thm:conditional_sector_recovery}, the restricted family-count
statement in Theorem~\ref{thm:331-three-families}, and the Euclidean-to-
Lorentzian route are conditional theorems.  A regulator-independent
four-dimensional Yang--Mills mass gap, a turbulent continuum limit with
universal intermittency exponents, a unique group and parameter selection,
and a noncommutative quantum completion are open completion criteria.  In
particular, none of these last statements is changed into a proved result by
adding the same symbols to the master action.

\subsection{Conditions for extending the finite models}
\label{subsec:completion-boundary}

The variational--stochastic architecture supplies conditional interfaces to low-energy gravity,
gauge theory, matter, thermodynamics, turbulence, quantum reconstruction, and
cosmology.  The displayed residual spaces, measures, projections, and
hypotheses specify the inputs used by each result.  They do not
turn every interface into a parameter-free fundamental theory.

The established implication has the form
\begin{equation}
\label{eq:completion-boundary-implication}
 \begin{gathered}
 \text{declared regulated data and analytic hypotheses} \\
 \text{with specified matching and projection assumptions} \Longrightarrow \\
 \text{finite-regulator identities and conditional effective branches}.
\end{gathered}
\end{equation}
The limitation is expressed by the nonimplication
\begin{equation}
\label{eq:completion-boundary-nonimplication}
 \begin{gathered}
 \text{one master functional}\ \not\Longrightarrow\\
 \text{unique group, all masses, or quantum gravity}\\
 \text{and does not by itself imply empirical confirmation}.
 \end{gathered}
\end{equation}
Additional physical and mathematical arguments are needed for each of
these conclusions.

Within the present programme, the following can be completed rigorously on
the stated domains: the common configuration and joint residual metric; the
regulated stochastic law, Gibbs reference, Fokker--Planck equation,
free-energy identity, and path-space entropy-production formula; the finite
Galerkin injection--transfer--dissipation balance; the classical Bell
obstruction; the conditional Einstein--Yang--Mills and matter interfaces; the
declared \(331\) anomaly, flavor, and threshold relations; and the
conditional cosmological, dark-sector, fifth-force, and tabletop relations.
The associated simulations verify the displayed regulated algorithms and
identities, not external observations.

The following conclusions are conditional rather than unconditional:
ordinary Einstein and canonical Yang--Mills recovery; inertial--gravitational
mass equality in the universally coupled tensor sector; the \(331\) family
mechanism; macroscopic convergence to a Gibbs law; structured-collapse
diagnostics; and ultralight-scalar dark matter.  Each requires the matching,
regularity, representation, boundary, constitutive, or calibration
hypotheses stated in the relevant theorem.  These assumptions define the
physical domain of the result; they are not hidden proofs of uniqueness.

Several completion tasks require genuinely new mathematics, microscopic data,
or independent experiments and cannot be obtained merely by adding pages.
They include a regulator-independent four-dimensional Yang--Mills mass gap,
unique selection of \(SU(3)_c\), \(G_{331}\), three families, and all charges,
first-principles values of all masses and mixing parameters, a complete
quantum-gravity construction, a global continuum theorem for three-
dimensional turbulence, black-hole singularity avoidance, and a derivation of
the observed cosmological constant or dark-matter identity.  These are stated
as open completion criteria rather than completed claims.

A conditional result has scientific content when its premises can be
specified and investigated independently of its conclusion.  Analytic
premises include nonexplosion, regularity, integrability, and boundary
estimates.  Physical premises include the field content, universal metric
coupling, reservoir identification, observable projection, and conversion
from stochastic to physical time.  Resolving the former does not establish
the latter.  In particular, assuming that a projected generator is the
Navier--Stokes generator yields a compatibility result, not an independent
derivation of Navier--Stokes dynamics.  Assuming a desired low-energy action
as matching data likewise does not uniquely select that action.

For a completion based on a regulator limit, estimates must be expressed in
fixed physical units and shown to survive the prescribed limit.  A positive
gap at each cutoff does not suffice if the gap tends to zero.  Conversely,
an independently established uniform connected-correlation decay bound,
together with reconstruction, a unique vacuum, and a dense family of
centered observable states, gives the conditional spectral-gap implication
in Proposition~\ref{prop:conditional-euclidean-gap}.  The uniform decay bound
remains a separate nonperturbative task; replacing it by the assertion that
the desired continuum gap is positive would only restate the conclusion.

Across the eight studies, the regulated action, the chosen observations
and independently specified inputs determine which sector predictions
can be tested. The distinction between
finite-regulator identities, effective physical branches, and continuum
completion problems remains essential throughout.

\subsection{Interfaces among the eight principal papers}
\label{subsec:five-paper-interfaces}

The first five papers connect one regulated action with specified
matter, fluid, quantum and cosmological observables. Paper~I contains
the master configuration, action,
path-space cost, equilibrium theory, and the conditional low-energy
Einstein--Yang--Mills projection.  Its output to the other papers is the
regulated law \eqref{eq:grand-regulated-sde}, the equilibrium reference
measure \eqref{eq:grand-gibbs-density}, and the matching data that are held
fixed when a sector is studied in isolation.  Paper~II contains the chiral
 \(331\) realization: global-group and anomaly analyses, the scalar breaking
chain, flavor and seesaw maps, and threshold matching.  It must treat the
group, representations, and Yukawa coefficients as inputs unless the
selection problem of Section~\ref{sec:selection} has independently selected
them.  At a matching scale \(\mu\simeq v_\chi\), its color output is passed
to the pure-glue sector of Paper~I through the effective action
\begin{equation}
\label{eq:five-paper-colour-interface}
 \Gamma_{\mathrm{eff}}^{(c)}[A_c;\mu]
 =\frac{1}{4g_c^2(\mu)}
   \int \! F_{c\,\mu\nu}^{a}F_c^{a\,\mu\nu}\,\dd^4x
   +\sum_i c_i(\mu)\,\mathcal O_i[A_c] .
\end{equation}
The coefficients in \eqref{eq:five-paper-colour-interface} include the
threshold effects of the heavy \(331\) fields and must be computed in one
declared renormalization scheme.  This interface does not prove the
Yang--Mills mass gap or fix the absolute value of \(g_c\).

Paper~III isolates the nonequilibrium extension developed in
Section~\ref{sec:grand_nonequilibrium_turbulence}.  It contains the
reversible--irreversible decomposition, entropy production, external-work
balance, and the finite Galerkin stochastic Navier--Stokes branch.  Its
finite-regulator identities are exact at fixed \((a,N,T)\).  Its
two-dimensional periodic, fixed-viscosity, additive trace-class-noise
branch additionally proves a stationary Galerkin limit, uniqueness in law
for a prescribed initial distribution, and the exact stationary
injection--dissipation equality.  An explicit small-control cost estimate
removes both the drift residual and its mean work when the separate
uniform moment bounds hold.  This does not establish uniqueness of the
invariant law, a three-dimensional regularity theorem, or a universal
inviscid cascade; those remain different completion questions.

Paper~IV takes the gauge-invariant Euclidean observables and regulated
measures of Paper~I as input.  It is responsible for regulator removal,
reflection positivity, Osterwalder--Schrader or direct Lorentzian
reconstruction, physical local or relational algebras, Born instruments,
entanglement, and Bell observables.  Classical filtering and shared noise from
Papers~I and III are not substitutes for this reconstruction.  A fully
specified nearest-neighbour free scalar branch provides a positive
finite-time-lattice measure, a positive transfer operator, its explicit
Hamiltonian spectrum, and the ordinary massive free-field continuum
limit.  This constructive example demonstrates that a reconstruction
route can be completed in a declared branch; it does not establish the
same positivity or limit for the coupled interacting master action.

Paper~V studies cosmological and dark-sector solutions of the matched
effective equations.  It must solve the background and perturbation systems,
include the vacuum-curvature balance
\eqref{eq:vacuum-curvature-balance}, propagate threshold and initial-data
uncertainties, and confront independently calibrated predictions with
cosmological and laboratory data.  Dark matter, dark energy, inflation, and
singularity avoidance are not inherited merely from the common action.
Its laboratory interface includes whitening and projection away from
independently calibrated environmental response directions.  The
projected scalar covariance amplitude is identifiable precisely when
its response has a nonzero component outside that nuisance span.
Independent Gaussian segments then yield an exact gamma sampling law,
power function, and a conservative threshold for bounded Gaussian
calibration leakage.  Without the response and sampling assumptions,
coherent cross-channel fluctuations do not constitute a scalar detection.

Paper~VI identifies the bath, heat convention and clock needed to
interpret relative-entropy decay as a physical isothermal balance.
Papers~VII and VIII study Schwarzschild and Kerr exterior families,
respectively. For the rotating branch a choice of horizon generator
also fixes the angular-momentum term in the first law. These two
geometries supply distinct tests of the boundary and equilibrium
assumptions used in the geometric sector.

Within the first five studies the interfaces are directional. Paper~II supplies matched chiral and
color data to Paper~I. Paper~III supplies a hydrodynamic projection and
constitutive tests for its regulated law. Paper~IV tests whether the
gauge-invariant Euclidean output admits a positive quantum reconstruction. Paper~V receives the renormalized effective equations and states needed
for cosmology.  Paper~I supplies the common action, reference measure, and
logical status of each input.  A result proved in one regulated sector is not
automatically a theorem about another sector or the unregulated unified
theory.

\subsection{Conclusion}\label{sec:final-conclusion}

The finite uncertainty and response calculations add a common practical
lesson. A calibrated law predicts an unused response only through a
specified observation map. The fourth-corner relation tests that map
without a new fit; the radial residual bounds separate numerical error
from a large physical response; and the memory example determines when
a discarded variable changes a measurable second moment. These results give
concrete targets for independent physical measurements while
leaving the reference-law and microscopic matching assumptions visible.

The programme connects geometry, probability and variational selection
through explicit operations on shared dynamical data. Its finite models
show how a common mechanism can produce different effective structures
once the state space, growth or observation weights, and constraints are
specified. The field results establish conditional recovery and
identification statements for a regulated realization. Their physical
content lies in relations between observables obtained with the same
inputs. Coefficient identification within a fixed action basis is distinct
from selecting that basis, its quantum realization and its physical
parameters. This distinction also determines which experiments can test
the programme without waiting for every open microscopic problem to be
resolved.

Appendix~\ref{app:gbc-closure} makes the gravitational comparison concrete.
It verifies exact Einstein critical points of the constant-weight Cartan
sector under independent coframe and connection variations, and computes
a sharp quadratic response bound from the actual coefficient ratio.
The same ratio exposes a reflection-positivity obstruction to extrapolating
the torsionless four-derivative kernel into a quantum completion. A
separate construction removes the spatial ultraviolet cutoff in the free
two-polarization sector. Propositions~\ref{prop:ncf28-exact}
and~\ref{prop:ncf28-stochastic} further construct spatially varying
initial data satisfying the nonlinear Einstein constraints and a
stochastic sampling law that preserves them. The calculated It\^o
correction shows why tangent noise alone fails. These results establish
specific classical and free quantum branches; the full mother constraint
algebra, physical evolution of the nonlinear family, and an interacting
positive continuum theory remain to be constructed.

The new identifiability calculation makes the empirical boundary equally
explicit.  The two-source squared-signal map is locally rank two but
ill-conditioned for the archived stellar responses, and an admissible common
matter derivative changes the unused third prediction while leaving the two
calibration charges fixed.  The eccentric-orbit calculation sums all open
massive-scalar harmonics and supplies an analytic Bessel tail bound.  A
matched Bianchi-I Einstein--\(\Lambda\) evolution verifies that the displayed
homogeneous constraint family has a physical-time realization.  These are
reproducible conditional results; they do not establish a mother-selected
charge, a fifth-force detection, or a full Lorentzian evolution of the
independent-connection theory.

Section~\ref{subsec:eym28-controlled-recovery} connects this geometric
origin to a quantitative comparison with canonical gauge dynamics. Its
residual identity retains both the gradient and normalization errors of
a variable kinetic coefficient. The finite examples separate resolution
error, physical correction and stability, while the limiting argument
states the regularity and source convergence it uses. A further
Lorentzian recovery theorem must establish the hyperbolic reduction and
constraint propagation needed for its time-dependent energy estimate.

The finite quantum test in Appendix~\ref{app:qt37} turns a prescribed
kinetic branch and coherent preparation into a joint spectral--Bell
prediction with two frozen calibration inputs. That relation has not
been measured. A separate comparison of released Bell runs has a
positive predictive-score difference against the calibrated full local
polytope, but the quantum benchmark fails a more sensitive absolute-fit
diagnostic under its working assumptions. Neither result selects a
unique physical mother coupling or validates all sectors of the programme.
Appendix~\ref{app:bellapp40} further resolves the published count
conventions and constructs a positive source-and-readout family.
Seven parameters account for much of the within-run discrepancy, but
their transfer between runs remains unfavorable. This distinguishes
an observation-model improvement from independent physical confirmation.

The common-origin bridge in Section~\ref{sec:bk-common-origin} supplies an
exact test connecting a master Gibbs energy to its selected stochastic drift.
It retains boundary compatibility, separates relaxation from path
irreversibility, and quantifies the information and dynamical defects of a
physical projection. Together with the Schwarzschild curvature calculation,
these relations distinguish a closed regulated realization from a local
gravitational or quantum completion. The next step is to derive its remaining
coefficients and observation map independently and test an unused observable
with those values fixed.

The common architecture has physical content when its shared inputs impose
relations that survive independent observation. It does not acquire that
content merely by collecting established equations. The score derivatives
in Appendix~\ref{app:selection-matching-interface} identify the missing
selection data, while the companion transport and laboratory analyses
specify how a previously fixed branch can be tested without adjusting its
response coefficients to the validation data.

The framework places Cartan geometry, internal gauge fields, matter,
order parameters, thermodynamic variables, and a regulated hydrodynamic
projection in one variational--stochastic data package.  The Einstein and
Yang--Mills equations arise as conditional low-energy components of the
master Euler system, whereas the Fokker--Planck, entropy-production, HJB, and
finite Galerkin Navier--Stokes equations have distinct roles within the same
regulated dynamics.  The joint residual functional organizes these channels
and their permitted cross responses; it does not erase their constraint,
projection, or limiting hypotheses.

The common-weight stellar calculation adds a constraint on the same
logic of recovery and prediction. Its exact canonical map fixes the
conformal slope, while its matter exchange law retains the explicit
scalar derivative of the Jordan energy density. A coercive scalar
operator gives a residual-to-observable bound; a nearly neutral mode
requires a separate stability analysis. Combining a justified source
bound with the minimal mass relation yields the analytic circular-dipole
envelope in Proposition~\ref{prop:cwe-radiation-envelope}. For the
declared trace responses and common stellar scale caps, even its
maximized signal is far below the quoted binary summary errors.
This identifies a limitation of that branch and those channels,
while leaving a clear task for microscopic matter matching and
frequency-dependent response calculations. Within a specified two-source
response truncation, Proposition~\ref{prop:csp-square-relation} eliminates
the common coefficients and gives two possible third-binary signals.
An additional density response preserves the first two calibrations
while changing the third. The resulting error bound states which
microscopic response projections must be controlled before this
conditional relation becomes a physical prediction. The laboratory
relation in \eqref{eq:routes49-joint} requires a different set of inputs:
coherence, environmental memory and an independently checked observation
map. It provides a test of joint records beyond a matched decay envelope.
Future work should compare its complete acquisition and calibration costs
with attainable instrument precision, freeze its target protocol, and
seek independent replication. Such a test would establish the scope of
that branch; a distinctive confirmation of the mother construction would
require additional shared restrictions across physical sectors.

The orbital calculation in Section~\ref{subsec:mother22-orbit} gives
one explicit chain from the Cartan norm to the physical metric and
timelike orbit. On the scalar-decoupled, vacuum-matched branch the
derived spherical solution produces the standard leading Mercury
advance with prescribed solar and orbital inputs. The quadratic
curvature term is checked in the field equation rather than removed
by hand. Retaining the original cosmological term or the common scalar
slope changes the calculation and requires the corresponding matching
and source data.

The analysis of time separates deterministic invertibility, kinematic
time-reversal covariance, stationary path-law reversibility, and physical
entropy production.  Neither a vanishing diffusion coefficient nor a
vanishing drift determines the arrow.  Path-space relative entropy,
parity, reservoirs, boundary and initial data, and observation scale do.
The data-processing result
\eqref{eq:path-coarse-graining-data-processing} further shows that an exact
filter cannot manufacture irreversibility from a reversible master law.

In the tensor matter branch, the common effective action gives the sequence
\begin{equation}\label{eq:final-inertia-gravity-chain}
 \begin{gathered}
 \Gamma_{\mathrm{phys}}^{(2)}
 \longrightarrow M_{\mathrm{pole}}
 \longrightarrow
 g^{\mu\nu}\partial_\mu S\partial_\nu S
 +M_{\mathrm{pole}}^2=0 \\
 \longrightarrow \text{geodesic propagation}, \frac{\delta\Gamma_{\mathrm m}}{\delta g^{\mu\nu}}
 \longrightarrow T_{\mu\nu}
 \longrightarrow \text{coframe response}.
\end{gathered}
\end{equation}
This chain explains inertial motion and tensor gravitational charge as two
responses of the same selected excitation.  It also specifies what remains:
the physical mass numbers require a non-circular solution of
\eqref{eq:mass-prediction-closed-system}; strong Machian closure requires
\eqref{eq:strong-mach-quotient-criterion}; and the small observed vacuum
curvature requires a radiatively stable solution of
\eqref{eq:vacuum-curvature-balance}, not merely minimization of a potential.

The proposed control representation of confinement, the topology-switching
QVI, and the information-filtering interface are correspondingly precise
research criteria.  Confinement still requires a gauge-invariant continuum
area law or the appropriate physical-state statement; a QVI does not equate a
value-function singularity with a spacetime singularity; and filtering becomes
holographic only when a recovery map satisfying
\eqref{eq:holographic-recovery-criterion} exists.  Quantum gravity likewise
requires a positive physical state space, anomaly-free constraint closure,
relational observables, and causal Lorentzian response.  These distinctions
leave the proved finite-regulator results intact while identifying the exact
equations that a fundamental completion must still solve.

\paragraph{Black-hole collapse boundary.}
The common variational--stochastic structure does not, by itself, imply that
a black hole must collapse uniformly, must collapse non-uniformly, or must
avoid a singularity.  Spherical collapse remains an admissible idealized
sector, while nonspherical perturbations, angular momentum, radiation, and
horizon boundary conditions require a separate dynamical analysis.  A claim
that the selected evolution approaches a regular or non-uniform black-hole
state would require a constrained perturbation theorem, a causal horizon
flux law, and regulator-uniform estimates of the type
\eqref{eq:topology-switching-regularity-target}.  In their absence, the
present paper makes no black-hole collapse prediction; its topology-switching
construction is a regulated research extension rather than a solution of
gravitational collapse or singularity resolution.

\subsection{Relation to entropic-force proposals}
\label{subsec:entropic-gravity-comparison}

The framework shares with entropic-force proposals the idea that a
macroscopic force may be an effective response of unobserved degrees of
freedom, but it does not assume the identity
\begin{equation}
\label{eq:entropic-force-comparison}
 F_{\rm ent}=T\,\frac{\partial S_{\rm coarse}}{\partial q}
\end{equation}
or holographic equipartition as a microscopic axiom.  A coarse-grained force
can be defined only after an observable map, a state function, and a
thermodynamic coordinate have been declared.  In the present notation its
candidate reversible response is obtained from the reduced effective
potential and the calibrated current, while the irreversible response is
the mobility-weighted score in \eqref{eq:grand-free-energy-law}.
Identifying the two with the right-hand side of
\eqref{eq:entropic-force-comparison} requires a local-equilibrium and
thermodynamic-coordinate matching assumption.  Consequently, the present
programme is a joint minimum-cost stochastic construction, not a derivation
of a holographic entropic force; conversely, an entropic-force postulate does
not imply the joint residual metric, the HJB control problem, or the finite
regulator path identities.  This distinction is consistent with the original
entropic-gravity proposal \cite{Verlinde2011} and makes the physical
comparison explicit without treating either framework as a completed quantum
theory.

\subsection{A regulated diagnostic for structured collapse}
\label{subsec:structured-collapse-diagnostic}

The preceding boundary statement admits a finite perturbation test, but
stability, noise-driven fluctuations, and nonlinear collapse must be
distinguished. On a declared spherical regulated branch, expand a
physically normalized perturbation as
\begin{equation}
\label{eq:structured-collapse-mode-expansion}
 \delta\Phi(t,\Omega)=
 \sum_{\ell,m}a_{\ell m}(t)u_{\ell m}(\Omega),
 \qquad
 \ddot a_{\ell m}+\gamma_{\ell m}\dot a_{\ell m}
 +\lambda_{\ell m}a_{\ell m}
 =\sigma_{\ell m}\dot W_{\ell m}.
\end{equation}
The displayed scalar equations describe a special inertial branch: a
positive kinetic form, a compatible damping/noise closure, and an independent
modal reduction must be supplied after gauge and constraint reduction.
A generic Hessian--mobility diffusion instead gives a first-order system;
rotation and shear can couple its modes. The general matrix dynamics and
their exact covariance are derived in
Appendix~\ref{app:physical-mode-diagnostics}.
The amplitude ratio
\begin{equation}
\label{eq:structured-collapse-anisotropy}
 \mathcal A(t)=
 \frac{\max_{\ell\ge2,m}|a_{\ell m}(t)|}
 {|a_{00}(t)|+\varepsilon},
 \qquad \varepsilon>0.
\end{equation}
is a descriptive feature, not a calibrated test: its numerator depends on
the angular basis and its denominator can become small. For a complete
orthonormal multiplet the rotation-invariant angular power is
\begin{equation}\label{eq:structured-collapse-calibrated-power}
 P_\ell(t)=\sum_{m=-\ell}^{\ell}|a_{\ell m}(t)|^2.
\end{equation}
Even when $\lambda_{\ell m},\gamma_{\ell m}>0$, persistent noise gives
nonzero stationary power. Positive long-time fluctuation amplitudes therefore
do not establish a coherent anisotropic instability. The appropriate test
compares $P_\ell$, growth rates, and temporal spectra with a declared
noise baseline and finite-sample uncertainty; a uniform probability law
need not consist of pointwise uniform configurations.
Appendix~\ref{app:physical-mode-diagnostics} proves the required finite
energy, covariance, rotation, and error-probability statements.

Near-horizon accretion is a distinct, generally nonspherical transport
application. Its principal fluid interface belongs to the companion paper
on nonequilibrium thermodynamics and turbulence: physical conservation,
magnetic constraints, causal constitutive response, and horizon flux must
precede comparison with a GRMHD baseline
\cite{GammieMcKinneyToth2003,PorthEtAl2019}.
The cosmological companion separately treats population formation,
radiative response, and selection for early-galaxy observations
\cite{ChworowskyEtAl2024}. Neither interface follows from a modal amplitude
ratio. No present finite perturbation calculation proves horizon formation,
singularity avoidance, a continuum collapse theorem, improved accretion
simulation, or an explanation of the observed early-galaxy population.

 \appendix
\renewcommand{\thesection}{\AlphAlph{\value{section}}}
\section{Variation of the master curvature}\label{app:variation}

The calculation below fixes the coframe, and hence \(g\) and \(\vol_g\),
while varying only the isotropy-connection components of the Cartan field.
The matter fields and the information parameter are also fixed. Let
\(b:\Lie\to\Lie^*\) be the symmetric map defined by
\(b(X)(Y)=h(X,Y)\), and assume in this calculation that the curvature
pairing is Hodge-compatible and covariantly constant. The allowed variation
is \(\delta\mathbb A=\iota_{\mathfrak h}(\delta a)\), where
\(\delta a\in\Omega^1(M,\operatorname{ad}P_H)\). No variation of the
translational coframe is included. Assume either that \(M\) is closed or
that the boundary conditions eliminate boundary terms. For
\(\Lie\)-valued forms \(\alpha,\beta\), set
\begin{equation}\label{eq:appendix_curvature_pairing}
 \langle\alpha,\beta\rangle_{\Lie,g}\,\vol_g
 =\langle b(\alpha)\wedge\star\beta\rangle
 =h_{IJ}\alpha^I\wedge\star\beta^J.
\end{equation}
The brackets on the right pair \(\Lie^*\) with \(\Lie\); the map \(b\)
must be retained even if an orthonormal basis later makes its matrix the
identity. Define the formal adjoint by the standard sign convention
\begin{equation}\label{eq:appendix_formal_adjoint}
 \int_M\langle\alpha,\mathbb D\eta\rangle_{\Lie,g}\vol_g
 =\int_M\langle\mathbb D^*\alpha,\eta\rangle_{\Lie,g}\vol_g
\end{equation}
for every compactly supported test form \(\eta\). For two-forms in four
Euclidean dimensions, the corresponding local identity is
\(\mathbb D^*\alpha=\star^{-1}\mathbb D(\star\alpha)\), with the
understanding that \(b\) commutes with \(\mathbb D\) under the stated
invariance hypothesis.

For an allowed infinitesimal connection variation, the curvature identity
and the first variation of the \(1/4\)-normalized curvature action are
\begin{equation}\label{eq:appendix_curvature_first_variation}
 \begin{gathered}
 \delta_a\mathbb F
 =\mathbb D\iota_{\mathfrak h}(\delta a), \quad \delta_a\Scal_{\mathrm{curv}}
 =\frac12\int_M
   \langle\mathbb F,
   \mathbb D\iota_{\mathfrak h}(\delta a)\rangle_{\Lie,g}\vol_g \\
 =\int_M\left\langle
   \frac12 b(\star\mathbb F)\wedge
   \mathbb D\iota_{\mathfrak h}(\delta a)\right\rangle.
\end{gathered}
\end{equation}
Thus the curvature momentum, as a coadjoint-valued two-form, is
\begin{equation}\label{eq:appendix_curvature_momentum}
 \mathbb P_{\mathrm{curv}}=\frac12 b(\star\mathbb F).
\end{equation}
Using \eqref{eq:appendix_formal_adjoint}, or integrating the final line
of \eqref{eq:appendix_curvature_first_variation} by parts, gives the two
equivalent expressions
\begin{equation}\label{eq:appendix_curvature_integrated}
 \delta_a\Scal_{\mathrm{curv}}
 =\frac12\int_M\langle
   \mathbb D^*\mathbb F,
   \iota_{\mathfrak h}(\delta a)\rangle_{\Lie,g}\vol_g =-\int_M\left\langle
   \mathbb D\mathbb P_{\mathrm{curv}}\wedge
   \iota_{\mathfrak h}(\delta a)\right\rangle.
\end{equation}
The signs agree because a three-form and a one-form anticommute under
the wedge product. In the source-free curvature theory, stationarity
therefore implies
\begin{equation}\label{eq:appendix_restricted_curvature_euler}
 \iota_{\mathfrak h}^*b(\mathbb D^*\mathbb F)=0,
 \qquad\text{equivalently}\qquad
 \iota_{\mathfrak h}^*\mathbb D
 \bigl(b(\star\mathbb F)\bigr)=0.
\end{equation}
The unrestricted equation \(\mathbb D^*\mathbb F=0\) would require
independent variations in every \(\Lie\) direction while keeping the
Hodge operator fixed; varying the translational Cartan component changes
the coframe and does not meet that condition.

In the extended action, covariant derivatives and any other explicit
connection dependence add a coadjoint-valued three-form current
\(\mathbb J_{\mathrm{ext}}\), with the sign fixed by
\eqref{eq:connection_variation_convention}. A gauge-invariant algebraic
potential \(\mathfrak U_H(\Phi_H,\sigma)\) and a fixed, field-independent
information source \(\mathfrak I(\mu_{\mathrm{info}})\) contribute no such
current. The general fixed-coframe connection equation is
\begin{equation}\label{eq:appendix_restricted_constitutive_euler}
 \iota_{\mathfrak h}^*
 (\mathbb D\mathbb P-\mathbb J_{\mathrm{ext}})=0,
 \qquad
 \mathbb P=\frac{\partial\mathcal L_{\mathrm M}}{\partial\mathbb F}.
\end{equation}
Both \(\mathbb D\mathbb P\) and \(\mathbb J_{\mathrm{ext}}\) are
coadjoint-valued three-forms before restriction, so this equation is
type-consistent. For the isolated curvature action in
\eqref{eq:appendix_curvature_first_variation}, it reads
\begin{equation}\label{eq:appendix_curvature_source_equation}
 \iota_{\mathfrak h}^*\left[
 \frac12\mathbb D\bigl(b(\star\mathbb F)\bigr)
 -\mathbb J_{\mathrm{ext}}\right]=0.
\end{equation}
No factor of two has been transferred to the source. Applying
\(\star^{-1}\) gives the corresponding one-form equation
\(\iota_{\mathfrak h}^*
[\frac12b(\mathbb D^*\mathbb F)
-\star^{-1}\mathbb J_{\mathrm{ext}}]=0\).
The internal Yang--Mills term in \eqref{eq:ym} has the different
normalization \(\frac12\int\widehat\kappa_{AB}F^A\wedge\star F^B\);
its curvature momentum is consequently
\(\widehat\kappa_{AB}\star F^B\), exactly as used in
Section~\ref{sec:ym}. If a reduced curvature pairing is not
Hodge-compatible, \(\mathbb P\) in
\eqref{eq:appendix_restricted_constitutive_euler} remains the fiber
derivative of the full local density rather than a multiple of
\(\star\mathbb F\). The independent coframe variation, including changes
of \(\star_e\) and \(\vol_{g_e}\), is treated in
Section~\ref{sec:gravity}; it cannot be supplied by the fixed-coframe
equation in this appendix.

\section{Proof of the Gibbs identity}\label{app:gibbs}

Let \(\nu\) be the reference measure from Section~\ref{sec:equilibrium},
assume \(0<Z<\infty\), and let \(p\) be a normalized density with
\(p\ll p_*\). First suppose that the action and entropy integrals at both
\(p\) and \(p_*\) are finite, so that no subtraction of infinities occurs. Let
\begin{equation}\label{eq:normalized-I-60}
 p_*=Z^{-1}e^{-\Scal_{\mathrm M}/\theta}.
\end{equation}
Then
\begin{equation}\label{eq:normalized-I-61}
 \log\frac{p}{p_*}
 =\log p+\frac{\Scal_{\mathrm M}}{\theta}+\log Z.
\end{equation}
Multiplication by \(\theta p\) and integration gives
\begin{align}\label{eq:normalized-I-62}
 \theta\KL(p\Vert p_*)
 &=\theta\int p\log p\,\nu(\dd\mathbb X)
 +\int p\Scal_{\mathrm M}\,\nu(\dd\mathbb X)
 +\theta\log Z.
\end{align}
To evaluate the value at equilibrium, insert
\(\log p_*=-\Scal_{\mathrm M}/\theta-\log Z\) into the entropy integral.
The stated integrability permits cancellation of the action terms:
\begin{equation}\label{eq:appendix_gibbs_value}
 \begin{aligned}
 \Fcal[p_*]
 &=\int p_*\Scal_{\mathrm M}\,\dd\nu
   +\theta\int p_*
       \left(-\frac{\Scal_{\mathrm M}}{\theta}-\log Z\right)\dd\nu\\
 &=-\theta\log Z\int p_*\,\dd\nu
  =-\theta\log Z .
 \end{aligned}
\end{equation}
we obtain
\begin{equation}\label{eq:normalized-I-63}
 \Fcal[p]-\Fcal[p_*]
 =\theta\KL(p\Vert p_*).
\end{equation}

For general densities, use the extended-real definition
\begin{equation}\label{eq:root_extended_free_energy}
 \Fcal[p]:=\theta\KL(p\Vert p_*)-\theta\log Z.
\end{equation}
It agrees with the action-plus-entropy expression wherever those separate
integrals are defined. This definition never interprets
\(+\infty-\infty\) as a number, and it retains uniqueness of the minimizer
because \(\KL(p\Vert p_*)=0\) holds precisely for \(p=p_*\).
More explicitly, writing \(r=p/p_*\) converts the relative entropy into
the integral of \(r\log r-r+1\) against the equilibrium probability.
This integrand is nonnegative and vanishes only at one, as used in
\eqref{eq:gibbs_minimizer_strictness}. This argument remains valid when
the relative entropy is infinite and avoids subtracting two infinite
action-plus-entropy values. Thus the finite-integral identity and its
extended version have the same minimizer for precisely stated reasons.

\section{Girsanov representation of the cost}\label{app:girsanov}

Let
\begin{equation}\label{eq:normalized-I-64}
 \dd X_t=b(X_t)\dd t+\boldsymbol{\sigma}(X_t)\dd W_t,
 \qquad
 \boldsymbol{\sigma}\boldsymbol{\sigma}^*=2\theta\Mob.
\end{equation}
Let a controlled process with the same initial law satisfy
\begin{equation}\label{eq:normalized-I-65}
 \dd X_t^u
 =b(X_t^u)\dd t+v_t\dd t+\boldsymbol{\sigma}(X_t^u)\dd W_t^u.
\end{equation}
Assume \(v_t\) lies in the range of \(\boldsymbol{\sigma}\), \(\E^u\int_0^T\|\boldsymbol{\sigma}^\dagger v_t\|^2\dd t<\infty\), and, under the reference law, \(\E^0\exp\{\frac12\int_0^T\|\boldsymbol{\sigma}^\dagger v_t\|^2\dd t\}<\infty\) (Novikov's condition). Assume also that the realization is finite dimensional, or that \(\boldsymbol{\sigma}\) has closed range so that its Moore--Penrose inverse is well defined on the relevant range. Let \(\boldsymbol{\sigma}^\dagger\) denote this inverse and choose the minimum-norm control
\begin{equation}\label{eq:normalized-I-66}
 u_t=\boldsymbol{\sigma}^\dagger v_t.
\end{equation}
The drift increment \(v_t\) is assumed to be a progressively measurable
functional of the canonical state path in its own completed filtration under
both laws;
otherwise the two weak solutions cannot be identified by the displayed
Radon--Nikodym density without an additional law-identification argument.
Let \(W\) denote the Brownian motion under the reference law \(\Prob^0\). Under the tilted law, \(W_t^u:=W_t-\int_0^t u_s\,\dd s\) is Brownian. Girsanov's theorem then gives
\begin{equation}\label{eq:normalized-I-67}
 \frac{\dd\Prob^u}{\dd\Prob^0}
 =\exp\left(
 \int_0^T\left\langle u_t,\dd W_t\right\rangle
 -\frac12\int_0^T\mynorm{u_t}^2\dd t
 \right).
\end{equation}
Here \(W\) in the stochastic exponential is the reference Brownian
motion under \(\Prob^0\).  Under the controlled law,
\(W_t^u=W_t-\int_0^t u_s\,\dd s\) is Brownian, so substitution into the
logarithm of the preceding density gives
\begin{equation}\label{eq:normalized-I-68}
 \log\frac{\dd\Prob^u}{\dd\Prob^0}
 =\int_0^T\left\langle u_t,\dd W_t^u\right\rangle
 +\frac12\int_0^T\mynorm{u_t}^2\dd t.
\end{equation}
The first term has zero \(\Prob^u\)-expectation by square
integrability.  Consequently,
\begin{equation}\label{eq:normalized-I-69}
 \KL(\Prob^u\Vert\Prob^0)
 =\frac12\E^u\int_0^T\mynorm{u_t}^2\dd t.
\end{equation}
Since \(\boldsymbol{\sigma}\boldsymbol{\sigma}^*=2\theta\Mob\),
\begin{equation}\label{eq:normalized-I-70}
 \frac12\mynorm{u_t}^2
 =\frac{1}{4\theta}\mynorm{v_t}_{\Mob^{\dagger}}^2,
\end{equation}
where \(\Mob^{\dagger}\) is the Moore--Penrose inverse on the tangent mobility
range and coincides with \(\Mob^{-1}\) in the strictly positive case. This
identity uses, on \(\operatorname{Ran}\boldsymbol{\sigma}\), the
Moore--Penrose relation
\begin{equation}\label{eq:moore_penrose_covariance}
 (\boldsymbol{\sigma}\boldsymbol{\sigma}^*)^{\dagger}
 =(\boldsymbol{\sigma}^{\dagger})^*\boldsymbol{\sigma}^{\dagger},
\end{equation}
together with \(\boldsymbol{\sigma}\boldsymbol{\sigma}^*=2\theta\Mob\).
To justify that this is entropy of state-path laws, let
\(N_t=X_t-X_0-\int_0^t b(X_s)\,\dd s\) be the canonical martingale under
the reference law. Put \(a=\boldsymbol{\sigma}\boldsymbol{\sigma}^*\).
In finite dimension (or under the stated closed-range assumptions),
\(\widehat u=\boldsymbol{\sigma}^*a^\dagger v\), and
\begin{equation}\label{eq:root_path_likelihood_measurability}
 \int_0^T\langle\widehat u_t,\dd W_t\rangle
 =\int_0^T\langle a^\dagger(X_t)v_t,\dd N_t\rangle .
\end{equation}
The equality follows from
\(\dd N=\boldsymbol{\sigma}\dd W\). Both the stochastic integral on the
right and its quadratic variation are measurable in the canonical state
path. Thus its exponential is a state-path Radon--Nikodym derivative.
Uniqueness in law for the controlled martingale problem identifies the
tilted law with the stated controlled law, proving
\eqref{eq:kl_equals_cost}. With additional unobserved randomization one must
instead use the projection inequality
\eqref{eq:root_entropy_projection}.

\section{Heat-kernel convention}\label{app:heat}

For a Laplace-type operator
\begin{equation}\label{eq:normalized-I-71}
 L=-(g^{\mu\nu}\nabla_\mu\nabla_\nu+E),
\end{equation}
the heat kernel is defined by
\begin{equation}\label{eq:normalized-I-72}
 (\partial_t+L)K(t;x,y)=0,
 \qquad
 K(0;x,y)=\delta(x,y)\Id.
\end{equation}
On a smooth closed four-manifold,
\begin{equation}\label{eq:normalized-I-73}
 \Tr(e^{-tL})
 \sim(4\pi t)^{-2}\sum_{k\ge0}t^kA_{2k}(L),
\end{equation}
with
\begin{equation}\label{eq:normalized-I-74}
 A_{2k}(L)=\int_M\tr(a_{2k}(x,L))\vol_g.
\end{equation}
With the convention \eqref{eq:laplace_type}, the first coefficients used
in the main text are
\begin{align}
 a_0&=\Id, \\
 a_2&=E+\frac16R\Id, \\
 a_4&=\frac1{360}\Bigl[
 60\nabla^\mu\nabla_\mu E+60RE+180E^2
 +30\Omega_{\mu\nu}\Omega^{\mu\nu} \notag\\[-2pt]
 &\qquad
 +\bigl(12\Box R+5R^2-2R_{\mu\nu}R^{\mu\nu}
 +2R_{\mu\nu\rho\sigma}R^{\mu\nu\rho\sigma}\bigr)\Id
 \Bigr].
\label{eq:app_heat_coeffs}
\end{align}
Here \(\Omega_{\mu\nu}=[\nabla_\mu,\nabla_\nu]\), and the displayed
derivatives are local coefficients; their integrals are boundary terms on a
closed manifold.  The formula is unchanged only after all sign conventions
for the Laplacian, curvature, and bundle connection have been fixed.
The convention is stated explicitly because sign differences in \(E\), the Riemann tensor, and the Laplacian change the displayed coefficients. A numerical calculation in the master model must use one convention consistently from the operator definition through renormalization.

\section{Dimensions, normalization, and covariance under changes of units}
\label{app:dimensions}

A change of units must preserve the probability law of the physical
observables and the ordering of admissible controls. This requirement is
stronger than checking that a single sum is well typed: the drift, diffusion,
reference density, observation maps, and endpoint costs must all be
transformed together. This appendix fixes those transformations on a finite
regulator. It makes no identification of regulator time with laboratory
time and no assertion about a continuum limit.

\subsection{Action, energy, and the entropy convention}

Write \(\mathsf E\), \(\mathsf T_{\rm s}\), and \(\mathsf T_{\rm L}\)
for energy, stochastic-time, and Lorentzian-time units, respectively.
An action has units \(\mathsf E\mathsf T_{\rm L}\). The normalization
\eqref{eq:dimensional-master-normalization} separates three objects:
\begin{equation}\label{eq:units-three-functionals}
 \begin{aligned}
 [\mathcal I_{\mathrm M}]&=[I_{\rm ref}]
       =\mathsf E\mathsf T_{\rm L},\qquad
 \overline S_{\mathrm M}=\mathcal I_{\mathrm M}/I_{\rm ref},\\
 U_{\mathrm M}&=E_{\rm ref}\overline S_{\mathrm M}
       \equiv\Scal_{\mathrm M},\qquad
 [U_{\mathrm M}]=[\theta]=\mathsf E .
 \end{aligned}
\end{equation}
The barred action is dimensionless. Throughout the dimensional stochastic
formulas, \(\Scal_{\mathrm M}\) denotes the energy-normalized version.
Consequently
\(\exp(-U_{\mathrm M}/\theta)
=\exp(-\overline S_{\mathrm M}/\overline\theta)\), where
\(\overline\theta=\theta/E_{\rm ref}\). A density relative to a
dimensional reference volume has the reciprocal volume units; its ratio to
another density relative to the same volume is dimensionless. No logarithm
of an unspecified dimensional density is used in the KL identities.

The state entropy \(s\) is dimensionless. On a calibrated thermal branch,
\(s=S_{\rm phys}/k_{\rm B}\) and
\(\theta=k_{\rm B}T_{\rm bath}\), so that
\(\theta s=T_{\rm bath}S_{\rm phys}\). The matching condition
\(U_{\mathrm M}=E-\theta s+C_\theta\) therefore has energy units in
every term. A thermal interpretation of \(\theta\) is a calibration
condition; a change of units does not establish that interpretation.

In natural units \(\hbar=c=1\), let \(\operatorname{mdim}\) denote mass
dimension. Then \(\operatorname{mdim}(x^\mu)=-1\),
\(\operatorname{mdim}(\partial_\mu)=1\), and
\(\operatorname{mdim}(\dd^4x)=-4\). The physical action has mass
dimension zero, while an energy-normalized \(U_{\mathrm M}\) has mass
dimension one. Natural units do not identify these two quantities.
With dimensionless coframe components \(e^a{}_{\mu}\), the one-form
\(e^a=e^a{}_{\mu}\dd x^\mu\) has dimension \(-1\), and the reference
length \(\ell\) has dimension \(-1\). Thus \(\ell^{-1}e^a\) and the
connection one-form have dimension zero; curvature components have
dimension two. The Einstein coefficient satisfies
\begin{equation}\label{eq:normalized-I-75}
 \operatorname{mdim}(G^{-1})=2.
\end{equation}
Four-dimensional gauge couplings have mass dimension zero.

Reference scales in the extended curvature are not all physical lengths.
For example, before any field rescaling, a canonically normalized scalar
\(\Phi_H\) has mass dimension one, so \(D_\mu\Phi_H\) has dimension
two, whereas \(\partial_\mu\sigma\) has dimension one when \(\sigma\)
is dimensionless. To compare both with curvature components of dimension
two, the multiplying factors must have dimensions zero and one,
respectively. A canonical spinor has dimension \(3/2\), so the factor
applied to \(D_\mu\Psi\) would have dimension \(-1/2\) in that
particular component normalization. This dimensional observation does not
construct a first-order Dirac action from a second-order norm; the separate
fermionic requirements stated after \eqref{eq:master_supercurvature}
remain in force. Equivalently, the conversion factors may be assigned to
the blocks of \(\mathbf h\). A realization must specify one of these
equivalent conventions, including all mixed blocks, before identifying
its coefficients with physical couplings.

\subsection{Component units of the finite-regulator equation}

Let \([X_i]=\mathsf Q_i\); different state components may have different
units. With \([E]=[\theta]=\mathsf E\) and \([s]=1\), the coordinate
coefficients in the dimensional stochastic equation have the units
\begin{equation}\label{eq:units-component-table}
 \begin{aligned}
 [L_{ij}]=[M_{ij}]&=\frac{\mathsf Q_i\mathsf Q_j}
                                  {\mathsf E\mathsf T_{\rm s}},&
 [\partial_j E]&=\frac{\mathsf E}{\mathsf Q_j},\\
 [b_i]=[f_i]=[(B_0u)_i]&=\frac{\mathsf Q_i}{\mathsf T_{\rm s}},&
 [\beta_{m,i}]&=\frac{\mathsf Q_i}{\mathsf E\mathsf T_{\rm s}},\\
 [\Sigma_{i\alpha}]&=\frac{\mathsf Q_i}{\sqrt{\mathsf T_{\rm s}}},&
 [\dd W_\alpha]&=\sqrt{\mathsf T_{\rm s}}.
 \end{aligned}
\end{equation}
Here \(M\) denotes the cotangent-to-tangent coordinate mobility, not an
endomorphism obtained without the field-space metric. A factor
\(\Sigma\Sigma^{\mathsf T}=2\theta M\) is used for the noise.
The notation \(\sqrt{2\theta M}\) is understood in normalized
coordinates or with the declared metric and noise frame. A Euclidean
matrix square root in mixed physical coordinates need not transform as
the chosen factor \(\Sigma\).

For example,
\begin{equation}\label{eq:stochastic_dimensions}
 [M_{ij}\partial_j U_{\mathrm M}\,\dd t_{\rm s}]
       =\mathsf Q_i,
 \qquad
 [\Sigma_{i\alpha}\,\dd W_\alpha]=\mathsf Q_i .
\end{equation}
The same calculation applies to \(L\nabla E\),
\(\theta M\nabla s\), and \(\theta\beta_m\).
Indeed, \(\beta_{m,i}=m^{-1}\partial_j(mM_{ij})\) has the units
of \(M_{ij}/X_j\); the reference density cancels in this expression.
The Gibbs exponent \(s-E/\theta\) and the density ratio
\(\rho/\pi\) are dimensionless.

\subsection{A complete change of state, energy, and time units}

Fix positive constant scales \(x_{i,\rm ref}\), \(E_{\rm ref}\), and
\(t_{\rm ref}\), and put
\begin{equation}\label{eq:units-state-transform}
 D=\diag(x_{1,\rm ref},\ldots,x_{d,\rm ref}),\qquad
 X=D y,\qquad t_{\rm s}=t_{\rm ref}\tau.
\end{equation}
Thus \(D\) is constant and invertible. Bars in this subsection distinguish
dimensionless objects from their dimensional counterparts. Define
\begin{equation}\label{eq:units-energy-density-transform}
 \begin{aligned}
 \bar E(y)&=E(Dy)/E_{\rm ref},&
 \bar s(y)&=s(Dy),&
 \bar\theta&=\theta/E_{\rm ref},\\
 \bar m(y)&=(\det D)m(Dy),&
 \bar\rho_\tau(y)&=(\det D)\rho_{t_{\rm ref}\tau}(Dy),&
 \bar\pi(y)&=(\det D)\pi(Dy).
 \end{aligned}
\end{equation}
The transformation of \(m\) pushes forward the same reference measure;
its overall normalization has no effect on \(\beta_m\).
The required coefficient transformations are
\begin{equation}\label{eq:units-mobility-transform}
 \begin{gathered}
 \bar M(y)=t_{\rm ref}E_{\rm ref}D^{-1}M(Dy)D^{-\mathsf T}, \quad \bar L(y)=t_{\rm ref}E_{\rm ref}D^{-1}L(Dy)D^{-\mathsf T}, \\
 \bar\Sigma(y)=\sqrt{t_{\rm ref}}D^{-1}\Sigma(Dy), \quad \bar f(y)=t_{\rm ref}D^{-1}f(Dy).
\end{gathered}
\end{equation}
If \(u=A_{\rm ref}\bar u\) for a positive diagonal control-scale map,
put \(\bar B_0(y)=t_{\rm ref}D^{-1}B_0(Dy)A_{\rm ref}\).
The controls, their admissible sets and their filtrations are transported
by this deterministic state and time change.

\begin{proposition}[Covariance under a fixed change of units]
\label{prop:units-covariance}
Suppose the finite-regulator It\^o equation is well posed on the declared
domain, with \(C^1\) mobility and positive \(C^1\) reference density.
Use the coefficient conventions above and transform its boundary and
initial conditions by \eqref{eq:units-state-transform}. Then
\(Y_\tau=D^{-1}X_{t_{\rm ref}\tau}\) satisfies the same form of
stochastic equation in barred variables. In particular,
\begin{equation}\label{eq:units-beta-covariance}
 \bar\beta_{\bar m}(y)
 =t_{\rm ref}E_{\rm ref}D^{-1}\beta_m(Dy),
 \qquad
 \bar\Sigma\bar\Sigma^{\mathsf T}=2\bar\theta\bar M.
\end{equation}
For a smooth test \(F\), the corresponding generators obey
\begin{equation}\label{eq:units-generator-transform}
 \bar{\mathcal L}_{\tau}^{\bar u}(F\circ D)(y)
 =t_{\rm ref}(\mathcal L_{t_{\rm ref}\tau}^{u}F)(Dy).
\end{equation}
Consequently a change of units preserves the physical law of every
transformed observable.
\end{proposition}

\begin{proof}
The energy and entropy derivatives transform as
\(\nabla_y\bar E=D^{\mathsf T}\nabla_X E/E_{\rm ref}\) and
\(\nabla_y\bar s=D^{\mathsf T}\nabla_Xs\). Substitution into
\eqref{eq:units-mobility-transform} therefore multiplies each deterministic
transport term by \(t_{\rm ref}D^{-1}\). In components,
\begin{equation}\label{eq:units-beta-calculation}
 \begin{aligned}
 (\bar\beta_{\bar m})_i
 &=\frac{1}{(\det D)m(Dy)}
   \sum_j\partial_{y_j}
   \left[\frac{(\det D)t_{\rm ref}E_{\rm ref}}
               {x_{i,\rm ref}x_{j,\rm ref}}m(Dy)M_{ij}(Dy)\right]\\
 &=\frac{t_{\rm ref}E_{\rm ref}}{x_{i,\rm ref}}
      (\beta_m)_i(Dy).
 \end{aligned}
\end{equation}
Brownian scaling gives
\(\bar W_\tau=t_{\rm ref}^{-1/2}W_{t_{\rm ref}\tau}\), a standard
Wiener process. The linear change of state has no It\^o Hessian term,
so the noise factor is exactly \(\bar\Sigma\) above. Its covariance
identity follows by matrix multiplication. The gradient and Hessian chain
rules now give \eqref{eq:units-generator-transform}; well-posedness
identifies the transformed law. This proof concerns constant unit changes.
A nonlinear coordinate transformation requires its own It\^o correction.
\end{proof}

Positive semidefiniteness and skewness survive these congruences.
If \(M\nabla E=0\) and \(L\nabla s=0\), the corresponding barred
identities hold as well. If a Poisson structure is present, a constant
coordinate change and constant bracket rescaling preserve its Jacobi
identity. The proposition does not infer a Poisson structure from skewness.

\subsection{Path costs, entropy decay, and optimal-control ordering}

The density Jacobians cancel in the likelihood ratio. Hence
\begin{equation}\label{eq:units-score-transform}
 \bar g(y):=\log(\bar\rho/\bar\pi)(y)=g(Dy),
 \qquad \nabla_y\bar g=D^{\mathsf T}\nabla_Xg,
 \qquad
 \KL(\bar\rho\Vert\bar\pi)=\KL(\rho\Vert\pi).
\end{equation}
The invertible state and time map on path space also preserves path KL.
For positive definite \(M\), writing
\(\bar v=t_{\rm ref}D^{-1}v\) gives
\begin{equation}\label{eq:units-control-cost-invariance}
 \frac1{4\bar\theta}\int_0^{T/t_{\rm ref}}
    \bar v^{\mathsf T}\bar M^{-1}\bar v\,\dd\tau
 =\frac1{4\theta}\int_0^T v^{\mathsf T}M^{-1}v\,\dd t_{\rm s}.
\end{equation}
Indeed, the quadratic form before time integration is multiplied by
\(t_{\rm ref}/E_{\rm ref}\), and
\((\bar\theta,\dd\tau)=(\theta/E_{\rm ref},\dd t_{\rm s}/t_{\rm ref})\).
This is a dimensionless cost. The same equality holds after expectation
under the corresponding controlled laws. Its identification with path KL
uses the separate Girsanov hypotheses, including the common initial law.

For a degenerate mobility, do not replace the ordinary inverse in this
proof by an unproved tensor transformation rule for a Moore--Penrose
inverse. Instead use the covariance factor. At every accessible drift,
\begin{equation}\label{eq:units-degenerate-cost}
 \frac12\inf_{\Sigma h=v}|h|^2,
 \qquad
 \bar\Sigma\bar h=\bar v
 \ \Longleftrightarrow\ \Sigma\bar h=\sqrt{t_{\rm ref}}v.
\end{equation}
The minimum control energy per unit barred time is
\(t_{\rm ref}\) times the original value. Its time integral is
unchanged. An inaccessible drift remains inaccessible and has infinite
cost. This proof does not assume that the pseudoinverse itself transforms
by congruence; that operator identity is generally false.

The weighted Fisher quantity
\(\mathcal I_M(\rho)=\int\rho(\nabla g)^{\mathsf T}M\nabla g\,\dd X\)
has units \((\mathsf E\mathsf T_{\rm s})^{-1}\). The transformations
above give
\begin{equation}\label{eq:units-entropy-rate}
 \overline{\mathcal I}=t_{\rm ref}E_{\rm ref}\mathcal I_M,
 \qquad \overline{\mathcal F}=\mathcal F/E_{\rm ref},
 \qquad
 \frac{\dd\overline{\mathcal F}}{\dd\tau}
 =\frac{t_{\rm ref}}{E_{\rm ref}}
       \frac{\dd\mathcal F}{\dd t_{\rm s}}.
\end{equation}
Thus \(\dd\mathcal F/\dd t_{\rm s}=-\theta^2\mathcal I_M\)
has energy-per-time units and transforms to the same barred identity.
Its analytic and boundary hypotheses are those of
Theorem~\ref{thm:grand-free-energy}.

Let \(\ell_{\rm dim}\) be an energy rate and \(G_{\rm dim}\) an
endpoint energy. Then
\begin{equation}\label{eq:units-running-terminal}
 \bar\ell=\frac{t_{\rm ref}}{E_{\rm ref}}\ell_{\rm dim},
 \qquad \bar G=G_{\rm dim}/E_{\rm ref},
 \qquad \bar J=J_{\rm dim}/E_{\rm ref}.
\end{equation}
Together with path-KL invariance, this proves that the baseline objective
and every admissible control comparison transform by the same positive
factor. The infimum and every attained minimizer therefore correspond
under the change of units. This conclusion does not prove attainment.
For an ergodic problem, \(\bar\lambda=t_{\rm ref}\lambda/E_{\rm ref}\),
while \(\bar V=V/E_{\rm ref}\). In particular, the compatibility equation
\eqref{eq:mother-cost-compatibility} contains only energy rates on its
right-hand side, and its completed-square selector transforms consistently.

\subsection{Units of the four joint channels}

An unnormalized control displacement has units \(\mathsf Q_i/\mathsf T_{\rm s}\),
a score component has units \(\mathsf Q_i^{-1}\), and a generator defect
for an observable \(F_\alpha\) has units
\([F_\alpha]/\mathsf T_{\rm s}\). The curvature block has its own
field and spatial units. These quantities cannot be added using arbitrary
dimensionless cross weights before normalization.

Let \(r\) collect these dimensional components, and let \(C_{\rm ch}\)
be a constant invertible block normalization whose columns carry the
corresponding component units. Put
\begin{equation}\label{eq:units-channel-normalization}
 R=C_{\rm ch}^{-1}r,
 \qquad
 q=R^{\mathsf T}HR=r^{\mathsf T}Kr,
 \qquad K=C_{\rm ch}^{-\mathsf T}HC_{\rm ch}^{-1}.
\end{equation}
Here \(R,H,q\) are dimensionless. Each entry of \(K\) has reciprocal
units of the two residual components it pairs. A change of numerical
component units \(r'=Ar\) must be accompanied by
\(C'_{\rm ch}=AC_{\rm ch}\); then \(R'=R\) and \(q'=q\), with
the state and law arguments of \(H\) transported by the same map.
Equivalently \(K'=A^{-\mathsf T}KA^{-1}\). This includes all cross
blocks. Changing a channel scale without this corresponding metric change
changes the relative physical weighting and is a model modification.

For a dimensional observation scale \(F_{\alpha,\rm ref}\), the
dimensionless test is \(\bar F_\alpha=F_\alpha/F_{\alpha,\rm ref}\)
composed with the state map. Equation~\eqref{eq:units-generator-transform}
then makes the normalized projection defect
\begin{equation}\label{eq:units-observation-defect}
 \bar r_\alpha
 =\frac{t_{\rm ref}}{F_{\alpha,\rm ref}}r_\alpha .
\end{equation}
The target generator, target state coordinates, and projection must be
transformed in the same manner. A scalar \(\ell_{\mathrm{NS}}\) suffices
only after the observable components have been made commensurate.

Since \(q\) is dimensionless, \(\kappa\) is dimensionless and the
exponential in \(\varphi_\kappa\) is defined. The dimensional restoration
\eqref{eq:units-joint-restoration} supplies a cost rate
\(C_{\rm ref}\varphi_\kappa(q)/t_{\rm ref}\) and a terminal cost
\(C_{\rm ref}\Gcal^{\mathrm{term}}\). It therefore preserves the
ordering of admissible controls when the normalization, dynamics and
horizon are transformed together. The exponential integrability conditions
are still required; dimensional consistency does not imply them.

\subsection{An exactly soluble fluctuation--dissipation example}

For a scalar coordinate of unit \(\mathsf Q\), let
\(U(x)=kx^2/2\), \([k]=\mathsf E/\mathsf Q^2\), and
\([\mu]=\mathsf Q^2/(\mathsf E\mathsf T_{\rm s})\). The equation
\begin{equation}\label{eq:units-ou-model}
 \dd X=-\mu kX\,\dd t_{\rm s}+\sqrt{2\theta\mu}\,\dd W,
 \qquad X_0=x_0,
\end{equation}
has mean and variance
\begin{equation}\label{eq:units-ou-moments}
 \E X_T=x_0e^{-\mu kT},\qquad
 \operatorname{Var}(X_T)=\frac{\theta}{k}
             (1-e^{-2\mu kT}).
\end{equation}
The relaxation time \((\mu k)^{-1}\) has stochastic-time units and the
stationary variance \(\theta/k\) has units \(\mathsf Q^2\).
For \(X=x_{\rm ref}Y\), the normalized parameters are
\begin{equation}\label{eq:units-ou-parameters}
 \bar\mu=\frac{t_{\rm ref}E_{\rm ref}}{x_{\rm ref}^2}\mu,
 \quad \bar k=\frac{x_{\rm ref}^2}{E_{\rm ref}}k,
 \quad \bar\theta=\theta/E_{\rm ref}.
\end{equation}
Consequently \(\bar\mu\bar k(T/t_{\rm ref})=\mu kT\) and
\(x_{\rm ref}^2\bar\theta/\bar k=\theta/k\). Both the transient
law and the stationary variance agree after restoring units.
It\^o's formula also gives
\begin{equation}\label{eq:units-ou-energy}
 \frac{\dd}{\dd t_{\rm s}}\E U(X_t)
 =-\mu k^2\E X_t^2+\theta\mu k.
\end{equation}
Every term has energy-rate units. The second term is the fluctuation
injection that balances mean dissipation at equilibrium.

For a numerical illustration, prescribe the synthetic reference-unit
values \(\mu=0.4\), \(k=1.7\), \(\theta=0.8\), \(x_0=0.6\), and
\(T=2.3\). Independently integrate the normalized moment equations
\begin{equation}\label{eq:units-ou-moment-equations}
 \frac{\dd\bar m_1}{\dd\tau}=-\bar\mu\bar k\bar m_1,
 \qquad
 \frac{\dd\bar v}{\dd\tau}=-2\bar\mu\bar k\bar v
                                 +2\bar\theta\bar\mu,
\end{equation}
with initial mean \(x_0/x_{\rm ref}\) and variance zero. An adaptive
DOP853 integration uses relative tolerance \(10^{-11}\) and absolute
tolerances \(10^{-13}/x_{\rm ref}\) for the mean and
\(10^{-13}/x_{\rm ref}^2\) for the variance. After restoring units,
compare with \eqref{eq:units-ou-moments} at 101 equally spaced reference
times. The resulting maximum sampled absolute differences are shown in
Table~\ref{tab:units-ou}. They are numerical discrepancies, not rigorous
interval error bounds. The restored terminal mean is approximately
\(0.1255783234592\), and the terminal variance is approximately
\(0.4499739668981\), in all three cases.

\begin{table}[htbp]
\centering
\caption{One prescribed OU model expressed in three sets of reference
units. Errors compare restored moments with the dimensional exact solution.}
\label{tab:units-ou}
\begin{tabular}{ccc}
\toprule
\((x_{\rm ref},t_{\rm ref},E_{\rm ref})\)
 & Mean error & Variance error\\
\midrule
\((1,1,1)\) & \(8.69\times10^{-14}\) & \(4.71\times10^{-12}\)\\
\((10^{-2},10^{-3},4.2)\) & \(9.28\times10^{-14}\) & \(4.84\times10^{-12}\)\\
\((10^3,50,0.02)\) & \(8.34\times10^{-14}\) & \(4.53\times10^{-12}\)\\
\bottomrule
\end{tabular}
\end{table}

The calculation tests the explicit conversion of drift, noise intensity,
time, and moments. Its inputs are synthetic; it supplies no empirical
calibration of a thermal bath or physical clock. Keeping \(\mu\) unchanged
after rescaling the coordinate or time would describe a different model
and would not reproduce this agreement.

\section{Joint metrics, physical projections, and the meaning of unification}
\label{app:joint-physical-interfaces}

\subsection{A joint quadratic form is not coordinate-independent nonadditivity}

The declared residual channels correspond to physically different
observations and constraints. Their units are fixed by the reference scales
\(\ell_i\). A positive joint metric supplies one quadratic form on this
space, but positivity alone does not prove an irreducible physical coupling.
Every finite-dimensional positive matrix can be diagonalized after an
arbitrary linear change of coordinates. Such a change may mix a curvature
observable with a thermodynamic score or a generator defect and therefore
destroy the declared physical channel interpretation.

The relevant separation question is consequently restricted to admissible
transformations preserving units, symmetry, observables, and the channel
partition. For two normalized channels,
\begin{equation}\label{eq:joint-two-channel-form}
 q(r_1,r_2)=r_1^2+2cr_1r_2+r_2^2,
 \qquad H=\begin{pmatrix}1&c\\c&1\end{pmatrix}.
\end{equation}
Its eigenvalues are \(1-c\) and \(1+c\); it is positive definite exactly
when \(|c|<1\). The substitution
\(z_\pm=(r_1\pm r_2)/\sqrt2\) makes it diagonal. That algebraic fact
does not make the original observable channels independent. Conversely,
merely writing the off-diagonal term does not establish a new physical law.
The coupling coefficient must come from a symmetry-compatible microscopic
construction or matching, and be tested through physical observables.

For \(\kappa=0\), a necessary obstruction to additive separation in the
declared variables is a nonzero mixed derivative:
\begin{equation}\label{eq:joint-mixed-derivative}
 \partial_{r_1}\partial_{r_2}\bigl(q/4\bigr)=c/2.
\end{equation}
If \(c\ne0\), no representation as \(f(r_1)+g(r_2)\) exists on an open
product domain. This conclusion concerns the declared variables, not all
possible coordinate systems. Even when the running cost separates, the
state dynamics, shared law, and admissibility constraints can still couple
the optimization problem.

\begin{figure}[htbp]
\centering
\includegraphics[width=.85\linewidth]{joint_metric_conditioning.png}
\caption{Synthetic two-channel metric. The smallest eigenvalue approaches
zero as the normalized cross block approaches its positivity boundary.
The example illustrates the Schur-complement requirement and numerical
conditioning, not a measured universal coupling.}
\label{fig:joint-metric-conditioning}
\end{figure}

\subsection{Exponential costs require a genuine exponential moment}

For a centered Gaussian residual \(R\) with covariance \(\Sigma\), and
a fixed positive matrix \(H\), write
\(q=R^{\mathsf T}HR\). On the support of \(\Sigma\), let
\(K=\Sigma^{1/2}H\Sigma^{1/2}\). Then
\begin{equation}\label{eq:joint-gaussian-exponential-moment}
 \E e^{\kappa q}
 =\det(I-2\kappa K)^{-1/2}
\end{equation}
if \(2\kappa\lambda_{\max}(K)<1\); the expectation is infinite if this
condition fails on a positive-variance direction.
To prove the formula, write \(R=\Sigma^{1/2}Z\), with a standard normal
vector \(Z\), and diagonalize \(K\). Orthogonal invariance makes the
coordinates independent. Each factor is
\begin{equation}\label{eq:joint-gaussian-single-factor}
 \frac{1}{\sqrt{2\pi}}\int_\R
 \exp\!\left[-\frac12(1-2\kappa\lambda_j)z^2\right]\dd z
 =(1-2\kappa\lambda_j)^{-1/2}.
\end{equation}
At zero or negative coefficient of \(z^2\), that integral diverges.
Multiplication proves the determinant formula.

Thus even a Gaussian law with every polynomial moment need not admit an
arbitrarily large positive \(\kappa\). This is a concrete reason to retain
the quadratic branch when using the established low-energy recovery
formulae. It also shows that an exponential transform of a quadratic cost
is a different statistical model, not automatically a harmless way to
strengthen the same selection principle.

\subsection{Field dependence and the induced statistical measure}

A field-dependent metric has several distinct appearances. In a residual
norm its variation contributes \(\langle R,(\delta H)R\rangle\).
If it is also used to define a configuration-space volume measure, the
measure can carry a factor \(\sqrt{\det H}\). Its variation is
\begin{equation}\label{eq:joint-volume-metric-variation}
 \delta\log\sqrt{\det H}=\frac12\Tr(H^{-1}\delta H).
\end{equation}
These two terms are not interchangeable. In addition, the probability law
changes when the controlled drift changes. The complete weak formulation
must vary the density subject to the forward equation, and a path-space
formulation must include the change of law under its absolute-continuity
conditions. A pointwise residual variation alone is not the total derivative
of an expectation under a changing path law.

The mobility, residual metric, and configuration metric need not be the
same operator. Identifying them is an additional constitutive choice. Their
roles must remain explicit: mobility fixes dissipation and noise, the
residual metric weights departures in the objective, and the configuration
metric defines geometric derivatives and possibly a reference volume.
The notation must not imply an equality that has not been assumed.

\subsection{A generator-matching penalty does not select a unique fluid law}

For a hydrodynamic projection \(\Pi\), a defect
\begin{equation}\label{eq:joint-generator-defect-interface}
 r_F=L(F\circ\Pi)-(L_{\rm NS}F)\circ\Pi
\end{equation}
is a useful compatibility observable once \(L_{\rm NS}\) has been declared.
Minimizing its square can enforce agreement with that generator on the
tested functions. It does not, by itself, derive the Navier--Stokes
constitutive law or viscosity from data that contain neither of them.
If the target generator is chosen after observing the desired answer, the
matching problem has no independent predictive content.

A physical recovery requires the projection, conserved quantities,
constitutive coefficients, boundary conditions, and physical clock to be
fixed independently of the tested trajectory. Finite test functions verify
only their span unless a core or approximation argument extends the
identity. This is the interface developed in Paper~III. A finite-shell
energy transfer identity then follows from the projected generator and
incompressibility, but a universal continuum cascade requires additional
scale limits and statistical estimates.

\subsection{Equilibrium, the second law, and physical time}

For mobility \(M\), thermal noise covariance \(2\theta M\), and an
appropriate reference correction, the Gibbs law is invariant. Attraction
requires more: irreducibility, confinement, and, for a quantitative rate,
a functional inequality or another convergence estimate. A generic
feedback drift can destroy detailed balance even when a stationary law
still exists. The variational problem must therefore specify which controls
preserve equilibrium and which represent external driving.

The path-space relative entropy between a law and its physical reverse is
nonnegative. Interpreting it as thermodynamic total entropy requires local
detailed balance and reservoir bookkeeping. The system's Shannon entropy
can decrease while its total entropy production remains nonnegative.
Nonzero reversible Hamiltonian current need not produce entropy; vanishing
drift or vanishing diffusion does not independently decide the time arrow.
Paper~III's parity-aware examples make these distinctions explicit.

Finally, a relaxation time of an auxiliary diffusion is not automatically
proper time of the Lorentzian metric. A particle pole mass, a physical
Hamiltonian gap, and a stochastic generator decay rate can all have units
of inverse time after normalization, but dimensional similarity is not a
proof of equality. The observable map and time calibration are part of
the physical matching problem.

\subsection{The interfaces among the five physical sectors}

Paper~II supplies a specified chiral gauge package and threshold coefficients.
These are inputs to the low-energy effective action, not consequences of
the norm notation alone. Its Higgs and Yukawa masses require pole matching;
its unbroken color sector requires the separate nonperturbative construction.
Paper~IV supplies the quantum reconstruction conditions and examples of
quantum equilibrium states. A normalized classical Gibbs measure is not
sufficient for those conditions.

Paper~V uses a declared Lorentzian effective branch and follows its
cosmological solutions and calibrated laboratory responses. A shared field
can constrain different observations through the same coefficients, but
does not guarantee a detectable signal, a common temporal spectrum across
cosmology and a laboratory, or a unique dark-sector interpretation.
The common architecture becomes a physical unification when these interfaces
are established by matching and prediction, not merely because all the
quantities can be collected into a single residual vector.

\section{Finite-resolution dynamics, calibration, and identifiable predictions}
\label{app:finite-calibration-completion}

The equilibrium reference specifies the relative statistical weights of
configurations. It does not, by itself, specify how rapidly those
configurations are explored. This distinction matters when the same reference
is used to discuss field excitations, hydrodynamic transport, and observations
made with a physical clock. We first make it explicit in a coupled model with
no limiting or closure approximation. We then state what finite observations
can determine and what they cannot determine.

\subsection{A coupled equilibrium with an independently variable clock}
\label{subsec:finite-clock-example}

Let $x\in\R^d$, let $A=A^T\succ0$ and $M=M^T\succ0$, and set
\begin{equation}\label{eq:finite-clock-energy}
 E(x)=\tfrac12x^TAx,\qquad
 \pi(x)=Z^{-1}\exp[-E(x)/\theta],\qquad \theta>0.
\end{equation}
For each $c>0$, consider the It\^o diffusion
\begin{equation}\label{eq:finite-clock-sde}
 \dd X_t=-cMA X_t\,\dd t+\sqrt{2c\theta M}\,\dd W_t.
\end{equation}
Here $t$ is the declared clock. Changing $c$ without changing this clock
changes a dynamical input rather than changing the equilibrium reference.

\begin{proposition}[Equilibrium does not determine the transport clock]
\label{prop:finite-clock-nonidentification}
The diffusion \eqref{eq:finite-clock-sde} has the unique invariant law
$N(0,C)$, where $C=\theta A^{-1}$, for every $c>0$. Its stationary
time correlation and integrated scalar correlation are
\begin{align}
 C_c(t)&=\E[X_tX_0^T]=e^{-cMA t}C,
 \label{eq:finite-clock-time-covariance}\\
 I_c(v)&=\int_0^\infty\E[(v^TX_t)(v^TX_0)]\,\dd t
 =\frac{\theta}{c}v^TA^{-1}M^{-1}A^{-1}v.
 \label{eq:finite-clock-integrated-covariance}
\end{align}
Thus equal equilibrium statistics do not imply equal correlation times or
equal linear-response transport coefficients.
\end{proposition}

\begin{proof}
The matrix $MA$ is similar to the symmetric positive matrix
$M^{1/2}AM^{1/2}$, since
\begin{equation}\label{eq:finite-clock-similarity}
 MA=M^{1/2}(M^{1/2}AM^{1/2})M^{-1/2}.
\end{equation}
Its eigenvalues are positive. Variation of constants gives
\begin{equation}\label{eq:finite-clock-explicit-solution}
 X_t=e^{-cMA t}X_0+
 \int_0^t e^{-cMA(t-s)}\sqrt{2c\theta M}\,\dd W_s.
\end{equation}
The covariance satisfies the Lyapunov equation
\begin{equation}\label{eq:finite-clock-lyapunov}
 \dot C_t=-cMA C_t-cC_t AM+2c\theta M.
\end{equation}
Substitution of $C=\theta A^{-1}$ makes the right-hand side zero:
both negative terms equal $-c\theta M$. Exponential stability of $MA$
makes the initial mean vanish and the covariance converge to $C$.
The explicit solution also shows convergence in law for deterministic
initial data; its transition noise has strictly positive covariance for
every positive time. The limiting Gaussian is consequently the unique
invariant probability. Multiplying \eqref{eq:finite-clock-explicit-solution}
by $X_0^T$ and averaging in stationarity gives
\eqref{eq:finite-clock-time-covariance}, because the future stochastic
integral has zero covariance with $X_0$.
Finally,
\begin{equation}\label{eq:finite-clock-integral-calculation}
 \int_0^\infty e^{-cMA t}C\,\dd t
 =(cMA)^{-1}\theta A^{-1}
 =\frac{\theta}{c}A^{-1}M^{-1}A^{-1}.
\end{equation}
Taking its quadratic form proves the assertion.
\end{proof}

The reversible probability current is zero for every $c$. Indeed,
$\nabla\pi=-\theta^{-1}Ax\pi$ cancels the drift current against
$-c\theta M\nabla\pi$. This example has fluctuations and relaxation but
no stationary irreversible-current entropy production. Starting from a
nonstationary density can still decrease relative free energy. These are
different statements: a relaxation experiment does not imply a sustained
nonequilibrium entropy-production rate at equilibrium.

A Green--Kubo formula uses a physically identified stress or current and
a physically calibrated time variable. Equation
\eqref{eq:finite-clock-integrated-covariance} therefore describes the
clock dependence that such an interface must resolve, not an independently
derived viscosity of the complete master field. Neither a Gibbs density nor
a Hessian alone identifies a relativistic pole mass. The latter requires
the physical kinetic operator, constraints, and the continued two-point
function described in the main text.

\subsection{Quantitative local identification and held-out observables}

Choose a finite parameter vector $p\in\R^d$ only after fixing the regulator,
units, reference normalization, observable projection, and clock convention.
Let $F:U\subset\R^d\to\R^m$ map it to independently calibrated observables.
Both parameter and observable norms below use declared dimensionless scales;
otherwise the singular values depend on arbitrary choices of units.

\begin{proposition}[A finite local identification bound]
\label{prop:finite-local-identification}
Let $\overline B(p_0,r)\subset U$ be a convex ball, let $F$ be continuously
differentiable there, and suppose that $m\geq d$ and $DF(p_0)$ has full
column rank. Define its minimum gain using all parameter directions, and
assume that
\begin{equation}\label{eq:finite-identification-assumptions}
 \|DF(p)-DF(p')\|\leq L\|p-p'\|,\qquad
 \sigma_0=\inf_{\|v\|=1}\|DF(p_0)v\|>0,\qquad Lr\leq\sigma_0/2.
\end{equation}
Then for any $p,p'$ in that ball,
\begin{equation}\label{eq:finite-identification-bound}
 \|F(p)-F(p')\|\geq\tfrac12\sigma_0\|p-p'\|.
\end{equation}
In particular, $F$ is injective there. If
$\|F(\widehat p)-F(p_*)\|\leq\varepsilon$, then
$\|\widehat p-p_*\|\leq2\varepsilon/\sigma_0$.
\end{proposition}

\begin{proof}
Write $J_0=DF(p_0)$ and let $J_0^\dagger$ be its left pseudoinverse.
Full column rank gives $J_0^\dagger J_0=I$ and
$\|J_0^\dagger\|=1/\sigma_0$. With $h=p-p'$, the segment joining the two
points stays in the ball, and the fundamental theorem of calculus gives
\begin{equation}\label{eq:finite-identification-increment}
 F(p)-F(p')=J_0h+
 \int_0^1[DF(p'+sh)-J_0]h\,\dd s.
\end{equation}
Every point on the segment is at distance at most $r$ from $p_0$.
Multiplication by $J_0^\dagger$ and the triangle inequality give
\begin{equation}\label{eq:finite-identification-left-inverse}
 \|h\|\leq\frac{\|F(p)-F(p')\|}{\sigma_0}
       +\frac{Lr}{\sigma_0}\|h\|.
\end{equation}
Moving the last term to the left proves the claim. No cancellation
estimate for the vector integral is assumed.
\end{proof}

The minimum-gain definition includes null parameter directions. It is
not the smallest entry of a reduced rectangular SVD that omits those
directions. An underdetermined map, such as $F(p_1,p_2)=p_1$, does not
satisfy the assumption even though its one listed singular value is one.

If measured data $y$ satisfy $\|y-F(p_*)\|\leq\varepsilon$ and a fit
satisfies $\|F(\widehat p)-y\|\leq\varepsilon$, the appropriate bound is
$4\varepsilon/\sigma_0$, not $2\varepsilon/\sigma_0$. For a held-out
observable $Q$ with Lipschitz constant $L_Q$, and a separately bounded
theoretical remainder $\delta_Q$, this yields
\begin{equation}\label{eq:finite-heldout-error}
 |Q(\widehat p)-Q_{\rm physical}(p_*)|
 \leq\frac{4L_Q\varepsilon}{\sigma_0}+\delta_Q.
\end{equation}
The calibration outputs and the held-out output must be distinguished
before fitting. Fitting $Q$ itself and then reporting it as a new prediction
does not supply an independent test.

If $DF$ instead has constant rank $k<d$ in a neighborhood, the constant-rank
theorem gives local level sets of dimension $d-k$. Observationally
indistinguishable parameter directions then remain. Even full local rank
does not exclude distinct solutions far outside the ball. Identification
from observations is also not a derivation of the parameters from a
microscopic selection principle.

\subsection{A finite candidate certificate and its physical scope}

Let a candidate class be fixed without using the held-out observation.
Suppose each candidate $j\in\{1,\ldots,n\}$ has a rigorously enclosed
score $s_j\in[\underline s_j,\overline s_j]$. If
\begin{equation}\label{eq:finite-candidate-certificate}
 \overline s_{j_*}<\min_{j\ne j_*}\underline s_j,
\end{equation}
then $j_*$ is the unique score minimizer in this declared finite class.
The proof is the direct chain
$s_{j_*}\leq\overline s_{j_*}<\underline s_j\leq s_j$ for every competitor.
An enclosure must include numerical discretization and optimization errors,
not only statistical sampling errors. If intervals overlap, this
certificate is inconclusive rather than evidence of a tie. The result does
not prove that the candidate class includes nature, nor that it exhausts
all physically inequivalent groups or representations.

\subsection{Why the vacuum constant needs a separate physical condition}

On a fixed background with fixed volume $V_M$, replacing the potential by
$V(\phi)+b$ replaces the action by $S+bV_M$. Normalization gives
\begin{equation}\label{eq:finite-vacuum-normalization}
 \frac{e^{-(S+bV_M)/\theta}}
      {\int e^{-(S+bV_M)/\theta}\,\dd\nu}
 =\frac{e^{-S/\theta}}{\int e^{-S/\theta}\,\dd\nu}.
\end{equation}
The fixed-background normalized Gibbs law, and scalar equations based on
$V'$, cannot identify $b$. For the Lorentzian convention
$S_b=-\int\sqrt{-g}\,b\,\dd^4x$ and
$T_{\mu\nu}=-2(\sqrt{-g})^{-1}\delta S_b/\delta g^{\mu\nu}$,
\begin{equation}\label{eq:finite-vacuum-stress}
 T_{\mu\nu}^{(b)}=-b g_{\mu\nu},\qquad
 \Lambda_{\rm eff}=\Lambda_{\rm bare}+8\pi G b.
\end{equation}
If geometry is itself integrated over, the volume is generally
configuration dependent, and $bV_M[g]$ is not a common additive constant.
The cancellation in \eqref{eq:finite-vacuum-normalization} then does not
apply. Neither case supplies the missing absolute renormalization condition
or radiative protection mechanism by itself.

\subsection{Reproducible finite checks and cross-sector consequences}

For a numerical illustration, choose dimensionless data
\begin{equation}\label{eq:finite-clock-numerical-data}
 A=\begin{pmatrix}2&0.45\\0.45&1.3\end{pmatrix},\quad
 M=\begin{pmatrix}0.7&0.08\\0.08&1.1\end{pmatrix},\quad \theta=0.6.
\end{equation}
Both matrices are positive definite. The nonzero off-diagonal entry of $A$
produces an equilibrium correlation, while the off-diagonal entry of $M$
also couples dynamical responses. The stationary Pearson coefficient is
\begin{equation}\label{eq:finite-clock-pearson}
 \operatorname{Corr}(X_1,X_2)=-\frac{0.45}{\sqrt{2(1.3)}}.
\end{equation}
The numerical experiment uses exact Gaussian transition pairs, with
transition matrix $P_c(t)=e^{-cMA t}$ and innovation covariance
\begin{equation}\label{eq:finite-clock-exact-transition}
 Q_c(t)=C-P_c(t)CP_c(t)^T.
\end{equation}
The pairs sampled at each declared time are independent replicates;
uncertainty bars are the standard errors of their product estimator. There
is no Euler time-discretization bias. All samples in this illustration
are synthetic and are not measurements of a field, fluid, or cosmological
background.

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\linewidth]{finite_clock_calibration.pdf}
\caption{Exact finite coupled-equilibrium benchmark. Left: the stationary
covariance is unchanged when the mobility is multiplied by $c$. Right:
correlation decays at different speeds in the same declared clock.
Curves are analytic; points with standard errors are independent synthetic
Gaussian transition-pair estimates. Equal equilibrium laws therefore do
not identify a dynamical clock.}
\label{fig:finite-clock-calibration}
\end{figure}

Three physical consequences follow within their stated scope. First, a
measured equilibrium cross-correlation can test a declared Hessian but
cannot alone identify transport. Second, at independently calibrated clock
and temperature, equilibrium and correlation-time measurements jointly
constrain mobility. Third, changing a mobility normalization while keeping
equilibrium fixed changes dynamic predictions and must not be absorbed into
an unreported time recalibration.

The nonlinear finite bath reduction in Paper III derives damping and noise
together for a specified projected momentum model; it supplies a substantive
finite realization of part of the transport interface, not an identification
of the complete Cartan--matter stress. Paper IV constructs a positive
interacting semigroup in its auxiliary time and distinguishes that time
from relativistic time. Paper V compares a declared scalar response with
an independently published equivalence-principle result. These statements
are compatible with \eqref{eq:finite-clock-sde}: they use a common
equilibrium idea but require separate, explicit physical matching data.
The present finite-resolution conclusions do not require three-dimensional
global smoothness, an inviscid turbulent limit, or universal intermittency
exponents. Those results are needed only for stronger claims that invoke them.

\section{Geometric response and independently distinguishing tests}
\label{app:geometric-origin-tests}

A common microscopic description can explain several responses without
making those responses identical. To compare proposed explanations, one
must specify the variables, the evolution law, the normalization, and the
observations that distinguish the proposals. This appendix gives finite
tests for three potentially misleading shortcuts: replacing a tensor
contraction by the product of its magnitudes, inferring action stationarity
from zero-mean perturbations, and inferring mass equivalence from causal
admissibility alone. The calculations do not introduce a new physical
postulate. They specify which additional information an explanation needs.

\subsection{Deterministic trembling geometry and the present programme}

Declercq's trembling-spacetime proposal writes a Lorentzian metric as a
smooth background plus a bounded deterministic deformation and interprets
inertia as an overlap with a long-wavelength background
\cite{Declercq2025}. This shares the aim of relating local response to
global geometry. It differs from the present construction in both its
primitive objects and its evolution law. Here the Cartan connection,
internal connection, matter, reference measure, and mobility are specified
on a regulated configuration space. The resulting stochastic parameter
is not automatically Lorentzian proper time. The exact clock
nonidentifiability in Proposition~\ref{prop:finite-clock-nonidentification}
makes this distinction operational rather than terminological.

The two quantum routes also differ. Section 10.7 of
\cite{Declercq2025} allows the hidden-variable law to depend on the
measurement settings. The classical Bell statement of this paper retains
measurement independence; a quantum extension instead needs observables
and states not supplied by classical conditioning. Furthermore, Appendix
J.2 of \cite{Declercq2025} does not vary the complete metric to obtain
Einstein field equations. Its worldline reduction is therefore a different
claim from the matched coframe and connection variation considered here.
Neither a shared geometric motivation nor a worldline limit establishes
equivalence of the two microscopic programmes.

\subsection{Tensor alignment is independent of spatial homogeneity}

Let $V$ be a finite-dimensional real inner-product space of physical
polarizations, after constraints and gauge reduction. For tensor sources
$J_1,J_2:\Sigma\to V$, define
\begin{equation}\label{eq:origin-tensor-overlap}
 B(J_1,J_2)=\int_\Sigma\langle J_1(x),J_2(x)\rangle\,\dd\mu(x),
 \qquad
 B_{\rm mag}=\int_\Sigma\|J_1(x)\|\|J_2(x)\|\,\dd\mu(x).
\end{equation}
Assume the sources are measurable and both integrals are finite. Define
$\widehat J_i=J_i/\|J_i\|$ where $J_i\ne0$, and set $\widehat J_i=0$
at its zeros. Where both sources are nonzero, put
$c=\langle\widehat J_1,\widehat J_2\rangle$; the weight vanishes elsewhere.

\begin{proposition}[The independent polarization error]
\label{prop:origin-alignment}
The exact discrepancy is
\begin{equation}\label{eq:origin-alignment-discrepancy}
 B_{\rm mag}-B
 =\frac12\int_\Sigma\|J_1\|\|J_2\|
       \|\widehat J_1-\widehat J_2\|^2\,\dd\mu.
\end{equation}
If the unit-polarization difference is at most $\varepsilon$ on the
weighted support, then
\begin{equation}\label{eq:origin-alignment-bound}
 0\leq B_{\rm mag}-B\leq\tfrac12\varepsilon^2 B_{\rm mag}.
\end{equation}
Spatial homogeneity of $J_2$ alone supplies no such estimate, even if
both tensors are symmetric and tracefree.
\end{proposition}

\begin{proof}
For unit vectors, $\|\widehat J_1-\widehat J_2\|^2=2-2c$.
Multiplication by the nonnegative weight and integration gives the identity
and bound. For the last assertion, use the Frobenius inner product and
the constant tracefree symmetric matrices
\begin{equation}\label{eq:origin-alignment-counterexample}
 A=\operatorname{diag}(1,-1,0),\qquad
 B=\operatorname{diag}(1,1,-2),\qquad
 A:B=0,\quad\|A\|\|B\|=\sqrt{12}.
\end{equation}
Take $\Sigma=\mathbb R^3$ with Lebesgue measure, $J_1=fA$ and $J_2=B$,
where $f\in C_c(\mathbb R^3)$ is nonnegative and not identically zero.
Continuity makes $f$ positive on a set of positive measure, so
$B_{\rm mag}=\sqrt{12}\int f>0$, whereas $B(J_1,J_2)=0$.
The background is exactly homogeneous. There is no spatial
gradient that can bound this difference.
\end{proof}

Consequently, a scalar-envelope reduction of a tensor interaction must
retain polarization or prove an alignment mechanism separately. A norm
product is also not a bilinear functional on an unrestricted vector space:
changing the sign of one argument changes $B$ but not $B_{\rm mag}$.
This distinction applies to any geometric overlap proposal, including
the reduction discussed in Section 2.5 of \cite{Declercq2025}. The
joint residual construction of this paper retains the complete declared
channels. If a reduced channel discards polarization, its error budget
must include \eqref{eq:origin-alignment-discrepancy} in addition to
spatial-gradient and curvature remainders.

\subsection{Mean-zero variations do not establish a stationary action}

For a differentiable functional $S$, the first variation is a linear
functional $DS[x](v)$ of a prescribed admissible perturbation $v$.
Hamilton stationarity requires $DS[x](v)=0$ for every such perturbation.
This differs from averaging over a symmetric distribution of perturbations.

\begin{proposition}[A zero-mean averaging obstruction]
\label{prop:origin-zero-mean}
Let $v$ be any admissible variation and let $\eta$ take values $+1$ and
$-1$ with equal probability. Then
$\E DS[x](\eta v)=0$ for every $x$, including nonstationary paths.
In particular, this averaged identity cannot imply an Euler equation.
\end{proposition}

\begin{proof}
Linearity gives $DS[x](\eta v)=\eta DS[x](v)$, whose expectation is
zero. An endpoint-fixed example with dimensionless units is
\begin{equation}\label{eq:origin-variation-example}
 S[x]=\tfrac12\int_0^1\dot x(t)^2\,\dd t,\quad
 x_a(t)=t^2+a t(1-t),\quad v(t)=t(1-t).
\end{equation}
Direct integration, without an equation-of-motion assumption, gives
\begin{align}
 S[x_a]&=\frac{a^2-2a+4}{6},
 &DS[x_a](v)&=\frac{a-1}{3},
 \label{eq:origin-variation-value}\\
 \E S[x_a+\epsilon\eta v]-S[x_a]&=\frac{\epsilon^2}{6},
 &\E DS[x_a](\eta v)&=0.
 \label{eq:origin-variation-average}
\end{align}
Only $a=1$ is stationary, yet the averaged first variation vanishes
for every $a$. The positive second-order term is not a stationarity
condition on $x_a$.
\end{proof}

A valid averaging theorem instead starts from independently established
microscopic equations, specifies the averaging map, and estimates the
effective equation and its remainder. Alternatively, a control problem
starts from a stated admissible dynamics and cost; dynamic programming
then characterizes the optimizer. It does not establish that an arbitrary
worldline action is stationary because its unresolved perturbations have
zero mean. Moreover, stationary mechanical action need not be a minimum.
Its relation to a nonnegative stochastic cost requires a stated matching
argument rather than a change of vocabulary.

\subsection{Action normalization, rest energy, and mass equivalence}

Rest energy has units of energy, whereas action has units of energy times
time. In a matched local Lorentz frame, a stable massive excitation has
\begin{equation}\label{eq:origin-energy-dispersion}
 E^2=c^2|\mathbf p|^2+m^2c^4,\qquad E_0=mc^2.
\end{equation}
The corresponding point-particle action, when its matching hypotheses
hold, is
\begin{equation}\label{eq:origin-normalized-worldline}
 S_{\rm pp}=-mc^2\int\dd\tau.
\end{equation}
The stationary value of $S_{\rm pp}$ is not $E_0$. Energy is obtained
from the time-translation response or the corresponding Hamiltonian;
the action coefficient has to be fixed by the physical propagator and
stress response. In particular, an unspecified dimensional normalization
cannot yield a numerical rest mass merely by identifying it with $c^2$.

For a weak potential and slow speed,
\begin{equation}\label{eq:origin-worldline-expansion}
 \frac{\dd\tau}{\dd t}
 =1+\frac{\Phi_N}{c^2}-\frac{|\mathbf v|^2}{2c^2}
 +O\!\left((|\Phi_N|/c^2+|\mathbf v|^2/c^2)^2\right).
\end{equation}
Substitution in \eqref{eq:origin-normalized-worldline} gives
$L=-mc^2+\tfrac12m|\mathbf v|^2-m\Phi_N$ to this order. Thus the
same coefficient multiplies kinetic response and tensor gravitational
response \emph{once the universal worldline matching is established}.
The main text obtains this matching conditionally from the physical pole,
stress Ward identity, and universal coupling. It does not infer it from
causality alone.

To see the extra input in a susceptibility explanation, take $\alpha>0$
and $c>0$ on the massive branch, and let
\begin{equation}\label{eq:origin-susceptibility-masses}
 I=\int_\Sigma\Xi_1\Xi_2\,\dd\mu>0,\qquad
 m_i=\frac{\alpha I}{c^2},\qquad
 \delta\Xi_2=\chi\Phi_N\Xi_2+O(\Phi_N^2).
\end{equation}
If its gravitational response is defined by
$\delta E=C\int\Xi_1\delta\Xi_2\,\dd\mu=m_g\Phi_N+O(\Phi_N^2)$,
then algebra gives
\begin{equation}\label{eq:origin-susceptibility-equivalence}
 m_g=C\chi I,\qquad
 \frac{m_g}{m_i}=\frac{c^2C\chi}{\alpha}.
\end{equation}
The equality of the masses requires $C\chi=\alpha/c^2$; positivity
of $I$ or bounded causal evolution does not determine this response
coefficient. Section 2.6 of \cite{Declercq2025} imposes the corresponding
calibration. In this programme the equivalent requirement is exposed
as universal physical coupling and stress normalization, not hidden in
an overlap notation. This comparison does not exclude an independently
derived susceptibility mechanism; it identifies the coefficient that
such a derivation must determine. Scalar charges, composition dependence,
finite size, and self-gravity still require their own response analysis.

\subsection{What independently distinguishes a selected physical branch}

A candidate branch must fix its response coefficients before the
observation used to test them. Suppose two fully specified candidates
predict $f_1(p_1)$ and $f_2(p_2)$ in the same finite-dimensional observable
space. Their independent calibrations restrict $p_i$ to $K_i$ and their
theory remainder is bounded by $\delta_i$. Define
\begin{equation}\label{eq:origin-candidate-prediction-sets}
 \mathcal Y_i=
 \{f_i(p)+r:p\in K_i,\ \|r\|\leq\delta_i\}.
\end{equation}
An observation $y$ with a justified error bound $\varepsilon$ is compatible
with candidate $i$ only if
$\operatorname{dist}(y,\mathcal Y_i)\leq\varepsilon$. If
\begin{equation}\label{eq:origin-distinguishing-separation}
 \operatorname{dist}(\mathcal Y_1,\mathcal Y_2)>2\varepsilon,
\end{equation}
it cannot be compatible with both. Indeed, two compatible predictions
would be at distance at most $2\varepsilon$ by the triangle inequality.
For probabilistic errors, the same conclusion applies on the declared
coverage event; it is not an absolute exclusion outside that event.

This elementary criterion distinguishes a new physical prediction from
a reformulation of an existing relation. Shared covariance, geodesic
motion, or $E_0=mc^2$ can verify consistency without satisfying
\eqref{eq:origin-distinguishing-separation}. A useful experimental
programme therefore seeks an independently calibrated response, a
bounded remainder, and an observable separating viable alternatives.
The numerical examples below test the finite algebra, not the actual
existence of trembling geometry or a new interaction.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{geometric_origin_tests.pdf}
\caption{Analytic finite counterexamples, with independent quadrature
checks. Left: the normalized contraction of two tracefree tensor
polarizations depends on their angle; a homogeneous background does not
fix that angle. Centre: endpoint-fixed paths have nonzero first variation
except at $a=1$, whereas symmetric perturbation averaging gives zero for
all $a$. Right: the overlap response yields $m_g/m_i=z$ for
$z=c^2C\chi/\alpha$; mass equality occurs only at the independently fixed
normalization $z=1$. All curves are constructed examples, not measurements.}
\label{fig:origin-finite-tests}
\end{figure}

The calculations use 401 polarization angles, 401 path coefficients,
and 401 response normalizations. Independent adaptive quadrature evaluates
the kinetic action and first variation on the path family. Equal-weight
positive and negative perturbations give the expectation exactly, so no
sampling uncertainty is attached to that cancellation. The data retain
both the unsaturated contraction and the magnitude product, and both
the directed and averaged variations. This preserves precisely the
information that the incorrect reductions would discard.

\section{Physical perturbations, angular power, and noise-calibrated tests}
\label{app:physical-mode-diagnostics}

\subsection{From a common configuration to physical mode coordinates}

A perturbation can be small without being physically observable. Gauge
directions can change coordinate components while leaving a density,
curvature invariant, or measured flux unchanged. A perturbation diagnostic
must therefore begin with the physical quotient and an observable, not with
the largest component of the master configuration.

Fix a finite regulator, a selected background, and a smooth local chart
$\Phi=\phi(q)$ of the constraint surface after removal of gauge directions.
Here $q\in\R^d$, all field components have declared reference scales, and
the chosen observable is differentiable on this chart. Define
\begin{equation}\label{eq:pd-reduced-hessian}
 E_{\rm red}(q)=E(\phi(q)),\qquad
 K=D^2E_{\rm red}(0),\qquad
 \delta O=D(O\circ\phi)(0)q+O(|q|^2).
\end{equation}
At a constrained critical point, $K$ is the constrained Hessian, not in
general the unrestricted Hessian restricted to arbitrary coordinate
components. For a nonlinear chart the second derivative contains the
curvature of the constraint surface. Equivalently, when independent
constraints have Lagrange multipliers, their second derivatives enter the
Hessian of the constrained Lagrangian. These terms must not be omitted.

An energy Hessian specifies a restoring response. It does not specify an
inertial kinetic form or a physical clock. The overdamped model
\begin{equation}\label{eq:pd-overdamped-branch}
 \dd q=-\mathcal M Kq\,\dd t
       +\sqrt{2\Theta\mathcal M}\,\dd W_t,
 \qquad \mathcal M=\mathcal M^T\succ0,
\end{equation}
is first order. An inertial branch instead requires a kinetic matrix $M$,
a damping closure $C$, and a force-noise matrix $B$. These data must be
derived or independently calibrated in the physical branch. They are not
supplied by renaming the overdamped mobility as a particle inertia.

We use $M$ for the finite kinetic matrix only in this appendix; it is not
the spacetime manifold or the master field-space mobility. For constant
coefficients, consider
\begin{equation}\label{eq:pd-kinetic-model}
 \begin{split}
 \dd q&=v\,\dd t,\\
 M\,\dd v&=(-Kq-Cv+f(t))\,\dd t+B\,\dd W_t,
 \qquad M=M^T\succ0,\quad K=K^T,
 \end{split}
\end{equation}
where $C=C^T\succeq0$, $B\in\R^{d\times r}$, and $W$ is an $r$-dimensional
standard Brownian motion. A quadratic conservative action with kinetic
form $M$ supplies the undamped part. The damping and noise are additional
open-system constitutive data. Thus the Hamiltonian variational sector and
the stochastic dissipative sector have distinct, compatible roles.

For one physically normalized coordinate, the unit-inertia convention is
$\ddot q+\gamma\dot q+\lambda q=\sigma\dot W$. If $q$ has amplitude units
$Q$ and $t$ has time units $T$, then $[\gamma]=T^{-1}$,
$[\lambda]=T^{-2}$, and $[\sigma]=QT^{-3/2}$. Any numerical illustration
below is nondimensionalized; no astronomical mass, temperature, or damping
time is inferred from its dimensionless numbers.

\subsection{The exact finite kinetic energy balance}

Define the quadratic perturbation energy
\begin{equation}\label{eq:pd-quadratic-energy}
 E_2(q,v)=\tfrac12q^TKq+\tfrac12v^TMv.
\end{equation}
It is positive definite only if $K\succ0$. Negative Hessian directions
are permitted in a local instability calculation, but then $E_2$ is not
a positive norm.

\begin{proposition}[Kinetic It\^o balance]\label{prop:pd-energy}
For \eqref{eq:pd-kinetic-model},
\begin{equation}\label{eq:pd-energy-identity}
 \dd E_2=
 \left[-v^TCv+v^Tf+	frac12\tr(M^{-1}BB^T)\right]\dd t
 +v^TB\,\dd W_t.
\end{equation}
On a finite interval with integrable force and second moments, expectation
removes the stochastic integral. In a stationary unforced branch, mean
dissipation equals noise injection.
\end{proposition}

\begin{proof}
The $q$ equation has finite variation, so
$\dd(q^TKq/2)=q^TKv\,\dd t$. The gradient and velocity Hessian of the
kinetic term are $Mv$ and $M$. Substitution into It\^o's formula gives
\begin{equation}\label{eq:pd-energy-calculation}
 \dd(v^TMv/2)=
 v^T(-Kq-Cv+f)\,\dd t+v^TB\,\dd W_t
 +\tfrac12\tr(MM^{-1}BB^TM^{-1})\,\dd t.
\end{equation}
Symmetry of $K$ cancels $q^TKv-v^TKq$; cyclicity of the trace gives
\eqref{eq:pd-energy-identity}. Finite linear SDE moment bounds, or stopping
followed by the stated integrability, justify expectation of the
martingale. Stationarity sets the expected energy derivative to zero.
\end{proof}

For $f=B=0$ and $K\succ0$, total $E_2$ cannot grow. Growth of one coordinate
or of an unweighted coordinate norm need not be growth of physical energy.
Conversely, an open shearing background can transfer energy to perturbations;
its production term cannot be discarded and the resulting full drift need
not have the closed form \eqref{eq:pd-kinetic-model}.
If $M(t)$ and $K(t)$ vary, the same calculation adds
$v^T\dot Mv/2+q^T\dot Kq/2$ to the right-hand side when the velocity
equation is written with the displayed $M(t)\dd v$ convention. A physical
time-dependent kinetic action also contributes $\dot Mv$ to its Euler
equation. These background-work terms are part of the reduction, not a
stationary energy identity.

\subsection{Coupled modes and their full Gaussian evolution}

For constant coefficients set $X=(q,v)^T$ and define
\begin{equation}\label{eq:pd-state-matrices}
 A=\begin{pmatrix}0&I\\-M^{-1}K&-M^{-1}C\end{pmatrix},
 \qquad
 L=\begin{pmatrix}0\\M^{-1}B\end{pmatrix},
 \qquad g(t)=\begin{pmatrix}0\\M^{-1}f(t)\end{pmatrix}.
\end{equation}
The diffusion in phase space is $L$, not $B$. Independent scalar oscillators
are justified only when the kinetic, restoring, damping, and noise data admit
the required simultaneous modal reduction. In particular, spherical geometry
alone does not diagonalize an anisotropic forcing covariance.

\begin{theorem}[Finite Gaussian evolution]\label{thm:pd-gaussian-evolution}
Let $A(t),L(t)$ and $g(t)$ be deterministic continuous finite matrices and
vectors on $[0,T]$, and let $X_0$ be Gaussian and independent of $W$.
Write $U(t,s)$ for the fundamental matrix of $A(t)$. Then
\begin{align}
 \mu_t&=U(t,0)\mu_0+\int_0^tU(t,s)g(s)\,\dd s,
 \label{eq:pd-mean-evolution}\\
 \Sigma_t&=U(t,0)\Sigma_0U(t,0)^T
 +\int_0^tU(t,s)L(s)L(s)^TU(t,s)^T\,\dd s.
 \label{eq:pd-covariance-evolution}
\end{align}
Equivalently, $\dot\mu=A\mu+g$ and
$\dot\Sigma=A\Sigma+\Sigma A^T+LL^T$.
\end{theorem}

\begin{proof}
Variation of constants gives
\begin{equation}\label{eq:pd-variation-of-constants}
 X_t=U(t,0)X_0+\int_0^tU(t,s)g(s)\,\dd s
             +\int_0^tU(t,s)L(s)\,\dd W_s.
\end{equation}
The last integral is a centered Gaussian vector because its integrand is
deterministic. Its covariance is the integral in
\eqref{eq:pd-covariance-evolution} by It\^o isometry. Independence from
$X_0$ removes the mixed covariance. Differentiating the deterministic
formulas gives the two differential equations.
\end{proof}

For the unique attracting stationary construction below, assume that $A$
is Hurwitz: every eigenvalue has negative real part.
If $M,K,C\succ0$ this holds. Indeed, an eigenvalue
$z=\alpha+i\beta$ satisfies, for some complex nonzero $u$,
$z^2u^*Mu+zu^*Cu+u^*Ku=0$. If $\beta\ne0$, its imaginary part implies
$\alpha=-u^*Cu/(2u^*Mu)<0$. If $\beta=0$, no real $\alpha\ge0$ satisfies
that equality. Semidefinite $C$ alone is insufficient: an undamped mode
can remain on the imaginary axis.

\begin{proposition}[Stationary covariance]\label{prop:pd-stationary}
For a constant Hurwitz $A$ and $g=0$, the unique stationary Gaussian law has
zero mean and covariance
\begin{equation}\label{eq:pd-stationary-covariance}
 \Sigma_* =\int_0^\infty e^{As}LL^Te^{A^Ts}\,\dd s,
 \qquad A\Sigma_*+\Sigma_*A^T+LL^T=0.
\end{equation}
This covariance may be singular. It is positive definite if and only if
the controllability matrix $[L,AL,\ldots,A^{n-1}L]$ has rank $n=\dim X$.
\end{proposition}

\begin{proof}
Exponential decay of $e^{As}$ makes the integral finite. Integrating the
derivative of its integrand proves the Lyapunov equation. The difference of
two solutions obeys $AD+DA^T=0$, hence $e^{At}De^{A^Tt}=D$; decay forces
$D=0$. Formula \eqref{eq:pd-covariance-evolution} shows convergence to
$\Sigma_*$ and gives the invariant Gaussian law. The convolution with its
Gaussian noise, together with the vanishing initial term, also implies
uniqueness among invariant probability laws by their characteristic
functions. Finally,
$z^T\Sigma_*z=\int_0^\infty|L^Te^{A^Ts}z|^2\dd s$ vanishes exactly when
$z$ is orthogonal to every column of $A^jL$. Analyticity and
Cayley--Hamilton reduce this condition to $j=0,\ldots,n-1$.
\end{proof}

At sampling interval $h>0$, exact transitions are
\begin{equation}\label{eq:pd-exact-transition}
 \begin{split}
 X_{k+1}&=F_hX_k+\eta_k,\qquad F_h=e^{Ah},\\
 Q_h&=\int_0^he^{As}LL^Te^{A^Ts}\,\dd s
     =\Sigma_*-F_h\Sigma_*F_h^T.
 \end{split}
\end{equation}
Here the independent increments $\eta_k$ have law $N(0,Q_h)$.
Stationary pairs generated with this formula avoid numerical drift
discretization error. Roundoff must not be confused with a physical negative
noise variance; numerical covariance factorization uses its symmetric part
and a tolerance bounded separately in the supplied finite calculation.

\subsection{Thermal balance and physical-time calibration}

If a declared bath obeys fluctuation--dissipation at energy scale $\Theta>0$,
\begin{equation}\label{eq:pd-fdt}
 BB^T=2\Theta C,
\end{equation}
and $M,K,C\succ0$, the covariance is
\begin{equation}\label{eq:pd-gibbs-covariance}
 \Sigma_*=\Theta\begin{pmatrix}K^{-1}&0\\0&M^{-1}\end{pmatrix}.
\end{equation}
Substitution into the Lyapunov equation cancels the off-diagonal blocks;
the velocity block is $-2\Theta M^{-1}CM^{-1}+M^{-1}BB^TM^{-1}=0$.
Uniqueness then proves the formula. The invariant density relative to
$\dd q\,\dd v$ is proportional to $\exp[-E_2/\Theta]$.
This is a derived consequence of \eqref{eq:pd-fdt}, not a consequence of
arbitrary additive noise. Identifying $\Theta$ with $k_BT$ requires a
physical reservoir and the thermodynamic matching described in the main text.

Equilibrium covariance does not fix a clock. If an auxiliary time is
$t_s=c_t t_{\rm phys}$, $c_t>0$, Brownian scaling gives
\begin{equation}\label{eq:pd-clock-scaling}
 A_{\rm phys}=c_t A_s,\qquad L_{\rm phys}=\sqrt{c_t}L_s,
 \qquad \Sigma_{*,\rm phys}=\Sigma_{*,s}.
\end{equation}
These formulas keep the state coordinates fixed. Position covariance is
unchanged while every temporal relaxation scale changes.
If the kinetic coordinate is redefined as the physical velocity
$v_{\rm phys}=dq/dt_{\rm phys}=c_t v_s$, set
$\mathsf T_c=\operatorname{diag}(I,c_tI)$. The correct coordinate
transformation is then
\begin{equation}\label{eq:pd-physical-velocity-clock}
 A_{\rm phys}=\mathsf T_c(c_tA_s)\mathsf T_c^{-1}, \qquad L_{\rm phys}=\sqrt{c_t}\mathsf T_cL_s,\qquad
 \Sigma_{*,\rm phys}=\mathsf T_c\Sigma_{*,s}\mathsf T_c^T .
\end{equation}
Physical velocity covariance scales by $c_t^2$; its kinetic normalization
must also be transformed consistently. The invariant position distribution
still does not fix $c_t$.
The independent calibration requirement of
Appendix~\ref{app:finite-calibration-completion} therefore applies also
to perturbation spectra. A relativistic application must specify the
observer's proper time or an asymptotic coordinate time; a common rescaling
does not replace lapse, redshift, or detector transfer calculations.

\subsection{Rotations and the distinction between symmetry and fluctuations}

Choose a complete real orthonormal spherical multiplet of degree $\ell$,
after physical normalization of the observable. Its coefficient vector
$a_\ell\in\R^{2\ell+1}$ transforms under a rotation $R$ as
$a_\ell\mapsto D_\ell(R)a_\ell$, where $D_\ell(R)$ is orthogonal.
It follows exactly that
\begin{equation}\label{eq:pd-rotation-invariant-power}
 P_\ell=a_\ell^Ta_\ell,\qquad
 P_\ell(D_\ell(R)a_\ell)=P_\ell(a_\ell).
\end{equation}
In contrast, $\max_m|a_{\ell m}|$ is not invariant under this mixing.
Truncating a multiplet to selected $m$ values destroys the stated invariance.

For $\ell=2$, this can be seen without angular coordinates. Represent the
quadrupole by a real symmetric tracefree tensor $Q=\sum_{j=1}^5a_jT_j$,
where $\tr(T_iT_j)=\delta_{ij}$. Under $Q\mapsto RQR^T$,
\begin{equation}\label{eq:pd-tensor-quadrupole}
 P_2=\tr(Q^2)=\sum_{j=1}^5a_j^2.
\end{equation}
This equality supplies both the observable normalization and the rotation
test used in the numerical illustration.

If the Gaussian law has zero mean and isotropic covariance $\nu_\ell I$,
it is invariant under rotations while typical realizations have
$P_\ell>0$. Rotational invariance of the probability law is therefore not
pointwise spherical symmetry of every realization. Spherical geometry does
not alone imply isotropic forcing; the drift, diffusion and initial law
must have the relevant symmetry. For a Gaussian law on an irreducible real
multiplet, isotropic covariance is the explicit sufficient condition used
here. Anisotropic forcing can create anisotropic covariance without a
gravitational instability.

\begin{proposition}[A stable fluctuation counterexample]
\label{prop:pd-stable-counterexample}
For a real scalar mode with $\lambda,\gamma,\sigma>0$,
\begin{equation}\label{eq:pd-scalar-stable-covariance}
 \operatorname{Var}(v)=\frac{\sigma^2}{2\gamma},\qquad
 \operatorname{Cov}(q,v)=0,\qquad
 \operatorname{Var}(q)=\frac{\sigma^2}{2\gamma\lambda}.
\end{equation}
Consequently, five independent, equally forced quadrupole coordinates
remain nonzero in stationary angular power even though all deterministic
modes decay and their joint law is rotationally invariant.
\end{proposition}

\begin{proof}
Stationarity of $q^2$ gives $\E[qv]=0$. Stationarity of $qv$ gives
$\E[v^2]=\lambda\E[q^2]$. Stationarity of $v^2$ gives
$2\gamma\E[v^2]=\sigma^2$. The Hurwitz property proved above supplies
the invariant law. These three equations determine its covariance and
prove \eqref{eq:pd-scalar-stable-covariance}. Taking the product of five
identical copies gives covariance $\nu I_5$, where
$\nu=\sigma^2/(2\gamma\lambda)$.
\end{proof}

This counterexample rules out interpreting a positive long-time amplitude
limsup as evidence of a coherent collapsing shape. It also avoids an
unstable denominator: angular power may be reported in a fixed independently
calibrated amplitude scale, whereas division by a random monopole requires
its joint distribution. The parameter $\varepsilon$ in
\eqref{eq:structured-collapse-anisotropy} does not supply that distribution.

\subsection{Finite-time thresholds and their error probabilities}

\begin{proposition}[An isotropic instantaneous null]
\label{prop:pd-chi-square}
If $a_\ell\sim N(0,\nu_\ell I_{2\ell+1})$ with known $\nu_\ell>0$, then
\begin{equation}\label{eq:pd-chi-square-law}
 P_\ell/\nu_\ell\sim\chi^2_{2\ell+1}.
\end{equation}
The threshold $\nu_\ell\chi^2_{2\ell+1,1-\alpha}$ has instantaneous
false-alarm probability $\alpha$. If the mean is $m_\ell$, the law is
noncentral $\chi^2_{2\ell+1}(|m_\ell|^2/\nu_\ell)$, and its survival
function gives the exact power against that specified mean.
\end{proposition}

\begin{proof}
Divide every coordinate by $\sqrt{\nu_\ell}$. The coordinates are independent
unit Gaussians because their joint covariance is the identity. Their squared
sum is the defining central or noncentral chi-square random variable.
Continuity of this distribution gives the threshold probability.
\end{proof}

General covariance requires its eigenvalues, not an isotropic substitution.
Let $Z\sim N(0,\Sigma)$, $W=W^T\succeq0$, and
$S=W^{1/2}\Sigma W^{1/2}$. Put $Q=Z^TWZ$.

\begin{proposition}[A Gaussian quadratic upper bound]
\label{prop:pd-quadratic-tail}
For every $x>0$,
\begin{equation}\label{eq:pd-quadratic-tail}
 \Pp\left\{Q>\tr S+2\sqrt{\tr(S^2)x}+2\|S\|x\right\}
 \leq e^{-x}.
\end{equation}
The same bound with $S$ replaced by a known $\overline S\succeq S$
is conservative.
\end{proposition}

\begin{proof}
Diagonalization represents $Q$ as $\sum_j s_jG_j^2$ with independent unit
Gaussians and eigenvalues $s_j\ge0$. For $0<t<(2\max_js_j)^{-1}$,
\begin{equation}\label{eq:pd-quadratic-mgf}
 \log\E e^{t(Q-\tr S)}
 =\sum_j[-ts_j-\tfrac12\log(1-2ts_j)]
 \leq\frac{t^2\sum_js_j^2}{1-2t\max_js_j}.
\end{equation}
The inequality follows by expanding $-\log(1-z)-z$ and bounding the terms
of degree at least two by $z^2/[2(1-z)]$. Chernoff's inequality with
$t=\sqrt{x}/(\sqrt{\sum_js_j^2}+2\max_js_j\sqrt{x})$ yields
\eqref{eq:pd-quadratic-tail}. If $S=0$, $Q=0$ almost surely and the assertion
is immediate. Loewner order implies ordered eigenvalue inequalities;
therefore $\tr S$, $\tr(S^2)$ and $\|S\|$ are bounded by their counterparts
for $\overline S$.
\end{proof}

For observations at $J$ predetermined times, use $x=\log(J/\alpha)$
in the respective time-dependent covariance bounds. The union bound then
gives probability at most $\alpha$ of one or more false alarms. Temporal
independence is not required. This result does not control crossings between
the sampled times or the supremum over continuous time.

An independent calibration can be incorporated without pretending its
covariance is exactly known. Suppose, with probability at least
$1-\delta_{\rm cal}$, the calibration supplies valid bounds
$S_j\preceq\overline S_j$ and $\|W^{1/2}m_j\|\leq b_j$ for every declared
test time. Define
\begin{equation}\label{eq:pd-calibrated-threshold}
 H_j=\left[b_j+
 \sqrt{\tr\overline S_j+
 2\sqrt{\tr(\overline S_j^2)x}+2\|\overline S_j\|x}\right]^2.
\end{equation}
For calibration outcomes on the valid-bounds event, the triangle inequality for
$\|W^{1/2}(m_j+Z_j)\|$ and Proposition~\ref{prop:pd-quadratic-tail}
give familywise error at most $\alpha$; unconditionally it is at most
$\alpha+\delta_{\rm cal}$. A separately controlled nonlinear observation
remainder of weighted norm $r_j$ enlarges $b_j$ by $r_j$ on its validity
event, with that event's failure probability added. No such remainder
estimate is supplied by the Gaussian null itself.

These are finite tests of a specified reference model. Rejection can result
from an incorrect forcing law, an incorrect observation map, an unmodelled
background, or a genuine mode instability. It does not identify the cause
without independent physical controls.

\subsection{Deterministic instability and open-system transient growth}

For the scalar deterministic branch with $\lambda<0$ and $\gamma>0$,
the local characteristic exponent
\begin{equation}\label{eq:pd-negative-curvature-growth}
 r_+=\frac{-\gamma+\sqrt{\gamma^2-4\lambda}}{2}>0
\end{equation}
predicts initial exponential amplification. This is a statement about the
linearization during its validity interval. It does not determine nonlinear
fragmentation, trapping surfaces, or the end state of a collapsing object.

Eigenvalue stability is also insufficient for a general open transport
matrix. An exact finite example is
\begin{equation}\label{eq:pd-shear-propagator}
 A_s=\begin{pmatrix}-1&s\\0&-1\end{pmatrix},\qquad
 e^{A_st}=e^{-t}\begin{pmatrix}1&st\\0&1\end{pmatrix},\qquad
 G_s(t)=e^{-t}\frac{\sqrt{s^2t^2+4}+|s|t}{2}.
\end{equation}
The last expression is the Euclidean operator norm of the propagator,
obtained from the larger singular value of the triangular matrix.
Both eigenvalues are $-1$. Nevertheless, $G_{10}(1)=3.715221655\ldots$.
For $|s|>2$, differentiating $\log G_s$ gives
$-1+|s|/\sqrt{s^2t^2+4}$, so the largest amplification occurs at
$t_* =\sqrt{1-4/s^2}$; for $|s|\le2$, the maximum is $G_s(0)=1$.

This model is an open shearing reduction, not an instance of a closed
positive-energy oscillator with strictly dissipative $C$. Its Euclidean
energy obeys
\begin{equation}\label{eq:pd-shear-energy}
 \frac{\dd}{\dd t}\frac{x^Tx}{2}
 =-x_1^2-x_2^2+sx_1x_2.
\end{equation}
The last term represents the declared background exchange. The distinction
prevents a component amplification from being called a violation of the
closed energy law. In a rotating or shearing fluid, one must derive the
corresponding physical energy norm and production term from the fluid model.

\subsection{Temporal spectra, detectors, and exact sampling}

Let $A$ be Hurwitz and define a linear physical observable $Y=DX$. We use
the two-sided angular-frequency convention
$C_Y(\tau)=(2\pi)^{-1}\int e^{i\omega\tau}S_Y(\omega)\dd\omega$.
The stationary stochastic convolution gives
\begin{equation}\label{eq:pd-observable-spectrum}
 S_Y(\omega)=D(i\omega I-A)^{-1}LL^T
                    (-i\omega I-A^T)^{-1}D^T.
\end{equation}
Indeed the impulse kernel is $De^{At}L\,1_{t\ge0}$; its Fourier transform
is $D(i\omega I-A)^{-1}L$. Multiplying that transform by its adjoint
proves the formula. For one unit-inertia scalar position,
\begin{equation}\label{eq:pd-scalar-spectrum}
 S_q(\omega)=\frac{\sigma^2}
 {(\lambda-\omega^2)^2+\gamma^2\omega^2}.
\end{equation}
Integration reproduces \eqref{eq:pd-scalar-stable-covariance}.
The nonzero spectral peak is at $\sqrt{\lambda-\gamma^2/2}$ when
$\gamma^2<2\lambda$; otherwise its maximum is at zero. This peak is not
the undamped frequency $\sqrt\lambda$, nor the underdamped pole frequency
$\sqrt{\lambda-\gamma^2/4}$.

A detector with an integrable causal impulse response $h_O$ measures
$Y_O=h_O*Y+\epsilon_O$. If detector noise is independent and has an
integrable spectral density $S_{\epsilon_O}$,
\begin{equation}\label{eq:pd-detector-spectrum}
 S_{Y_O}(\omega)=\widehat h_O(\omega)S_Y(\omega)
                \widehat h_O(\omega)^*+S_{\epsilon_O}(\omega).
\end{equation}
An ideal continuous white detector noise is a generalized process, not a
finite-variance instantaneous reading. A band-limited response or a sampled
measurement model must therefore be specified.

For sampled readings $Y_k=DX_{kh}+\epsilon_k$, with independent
$\epsilon_k\sim N(0,R_O)$, the discrete spectrum on $[-\pi,\pi]$ is
\begin{equation}\label{eq:pd-discrete-spectrum}
 S_Y^{(h)}(\nu)=D(I-F_he^{-i\nu})^{-1}Q_h
                    (I-F_h^Te^{i\nu})^{-1}D^T+R_O.
\end{equation}
The discrete covariance convention integrates this spectrum with
$\dd\nu/(2\pi)$. The state-only part also equals
$h^{-1}\sum_{k\in\Z}S_Y((\nu+2\pi k)/h)$ whenever the alias sum is
convergent. Thus a coarse sample cadence can hide a dynamical feature;
the detector and cadence must enter a proposed observational test.

\subsection{Finite illustrations and the astrophysical interfaces}

The supplied numerical illustration uses independently seeded synthetic
Gaussian draws, exact sampled transitions, and deterministic matrix
identities. A stationary quadrupole with $\gamma=\lambda=1$ and
$\sigma=0.1$ has $\nu=0.005$, mean power $0.025$, and instantaneous
one-percent threshold $0.0754313623\ldots$. Its nonzero ordinary power
is not an instability. A specified nonzero quadrupole mean is compared with
the exact noncentral law, and a finite collection of sampled times is
tested with the conservative union-bound threshold.

Physical rotations are implemented as $Q\mapsto RQR^T$ in a trace-orthonormal
five-tensor basis. They preserve $P_2$ but change the largest coordinate.
For a separate positive kinetic matrix example, an independently solved
Lyapunov equation checks the energy injection/dissipation identity.
Quadrature of the scalar spectrum checks the covariance normalization;
exact transition sampling separately checks temporal covariance.
Figure~\ref{fig:pd-finite-mode-tests} displays these declared examples.
No curve is a black-hole solution or a JWST measurement.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=\textwidth]{physical_mode_diagnostics.pdf}
 \caption{Finite synthetic mode diagnostics. The angular-power law contains
 ordinary nonzero fluctuations under a stable isotropic null. Rotations
 preserve trace-normalized quadrupole power but change the largest basis
 coefficient. A stable open shear matrix transiently amplifies a coordinate
 norm, unlike a closed positive-energy dissipative oscillator. The scalar
 spectrum distinguishes the restoring frequency from its damped spectral
 peak. Parameters and normalizations are declared in the text; the figure
 does not depict an astronomical simulation or observation.}
 \label{fig:pd-finite-mode-tests}
\end{figure}

The mathematical tests above can be completed at fixed resolution without
an unregulated Navier--Stokes theorem. Applying them to near-horizon
accretion requires a separate constrained GRMHD reduction and radiative
observation map. Their primary fluid treatment belongs to the turbulence
companion, where a Kerr background, magnetic constraints, energy flux and
causal transport are declared before reduced-mode comparisons
\cite{GammieMcKinneyToth2003,PorthEtAl2019}. A phenomenological finite
shear model can illustrate these tests; it cannot establish an improvement
over those GRMHD simulations.

An early-galaxy application requires a population formation law, cosmological
volume and time, gas physics, stellar and nuclear emission, and a selection
operator. A larger brightness or inferred stellar mass is not a direct
measurement of a collapse-mode amplitude. The stellar-light and AGN issues
in \cite{ChworowskyEtAl2024} motivate the separate population-forward
treatment in the cosmological companion. Neither a mode power nor a
Gaussian significance calculation resolves those astrophysical inputs.

A new physical prediction would fix the kinetic, damping, noise and
observable response from independent microscopic or calibration data before
testing them. It would then predict a spectrum or mode relation different
from a fully specified alternative, with theoretical and observational
errors included. The oscillator identities proved here are reference
calculations, not new laws of gravitation. Their role is to make a proposed
departure quantitatively falsifiable without equating fluctuations with
collapse or an observation fit with a first-principles derivation.

\section{Selection, matching, and independent physical tests}
\label{app:selection-matching-interface}

A common variational structure is a statement about how sectors depend on
shared data. A prediction is a statement about an observable after those
data have been fixed. To connect the two, three operations must be kept
distinct. Selection compares admissible microscopic packages. Matching
translates a selected package into physically normalized effective
coefficients. Validation compares the resulting observables with data that
were not used to choose those coefficients. The order matters: fitting a
coefficient during the last operation does not derive it during the first.

\subsection{Differentiating the equilibrium score with its reference measure}

Fix a regulator, a common configuration domain $D$, and a temperature
$\theta>0$. Let $p$ vary in an open subset of $\R^m$. In one declared
coordinate chart, write the reference measure as $w_p(x)\,\dd x$, where
$w_p>0$, and define
\begin{equation}\label{eq:selection-partition-data}
 \begin{aligned}
 Z(p)&=\int_D e^{-S_p(x)/\theta}w_p(x)\,\dd x,
 &\mathcal F(p)&=-\theta\log Z(p),\\
 \pi_p(x)&=Z(p)^{-1}e^{-S_p(x)/\theta}w_p(x).
 \end{aligned}
\end{equation}
Here $S_p$ includes all parameter dependence of the chosen joint action,
including its permitted field-dependent metric. The following calculation
holds at a fixed regulator; it does not exchange a parameter derivative
with a continuum limit.

\begin{proposition}[The reference-dependent selection derivatives]
\label{prop:selection-score-derivatives}
Suppose $0<Z(p)<\infty$, $S_p$ and $\log w_p$ are twice continuously
differentiable in $p$, and differentiation under the integral is justified
locally by an integrable majorant for the integrand and its first two
derivatives. Set
\begin{equation}\label{eq:selection-effective-derivative}
 U_i=\partial_iS_p-\theta\partial_i\log w_p,
 \qquad
 U_{ij}=\partial_{ij}S_p-\theta\partial_{ij}\log w_p.
\end{equation}
Then
\begin{align}
 \partial_i\mathcal F&=\E_{\pi_p}U_i,
 \label{eq:selection-first-derivative}\\
 \partial_{ij}\mathcal F
 &=\E_{\pi_p}U_{ij}
   -\theta^{-1}\operatorname{Cov}_{\pi_p}(U_i,U_j).
 \label{eq:selection-second-derivative}
\end{align}
\end{proposition}

\begin{proof}
Differentiate the unnormalized integrand. Its logarithmic derivative is
$-U_i/\theta$, so
\begin{equation}\label{eq:selection-partition-derivative}
 \partial_iZ=-\theta^{-1}Z\E_{\pi_p}U_i.
\end{equation}
Using $\partial_i\mathcal F=-\theta(\partial_iZ)/Z$ proves
\eqref{eq:selection-first-derivative}. The normalized density therefore
satisfies
\begin{equation}\label{eq:selection-density-derivative}
 \partial_j\pi_p
 =-\theta^{-1}\pi_p(U_j-\E_{\pi_p}U_j).
\end{equation}
For any differentiable integrable observable $f_p$, apply the product rule
to $\int f_p\pi_p\,\dd x$. The result is
\begin{equation}\label{eq:selection-observable-derivative}
 \partial_j\E_{\pi_p}f_p
 =\E_{\pi_p}\partial_j f_p
  -\theta^{-1}\operatorname{Cov}_{\pi_p}(f_p,U_j).
\end{equation}
Taking $f_p=U_i$ yields \eqref{eq:selection-second-derivative}.
\end{proof}

The negative covariance contribution is essential. Positive curvature of
$S_p$ with respect to configurations does not imply a positive Hessian of
$\mathcal F$ with respect to parameters. Likewise, a field-dependent
reference measure cannot be held constant in this derivative unless that
restriction is part of the model. A parameter-dependent domain requires
additional boundary terms; the proposition assumes a fixed common domain
and hence does not suppress such terms.

\subsection{An exact example separating inner stability from outer convexity}

Take one dimension, $p>0$, $w_p=1$, and $S_p(x)=px^2/2$. Gaussian
integration gives
\begin{equation}\label{eq:selection-gaussian-example}
 Z(p)=\sqrt{\frac{2\pi\theta}{p}},\quad
 \mathcal F(p)=\frac\theta2\log\frac{p}{2\pi\theta},\quad
 \E_{\pi_p}x^2=\frac\theta p.
\end{equation}
Every inner equilibrium is stable: its configuration Hessian is $p>0$.
Nevertheless,
\begin{equation}\label{eq:selection-gaussian-curvature}
 \mathcal F'(p)=\frac\theta{2p},\qquad
 \mathcal F''(p)=-\frac\theta{2p^2}<0.
\end{equation}
For a direct check, $U=x^2/2$, $U_{pp}=0$, and the Gaussian fourth moment
is $\E x^4=3\theta^2/p^2$. Thus
\begin{equation}\label{eq:selection-gaussian-covariance}
 \operatorname{Var}(U)
 =\tfrac14(3\theta^2/p^2-\theta^2/p^2)
 =\frac{\theta^2}{2p^2},
\end{equation}
which reproduces \eqref{eq:selection-gaussian-curvature}. On the open
half-line the score has no minimizer and tends to $-\infty$ as
$p\downarrow0$. Restricting $p$ to a closed interval bounded away from
zero restores attainment, but selects its lower endpoint. That endpoint
is an imposed admissibility boundary, not a predicted physical constant.

More generally, let $S_p= a(p)x^2/2+c(p)$ and let the coordinate weight
be a positive scalar $w(p)$. Then
\begin{equation}\label{eq:selection-gaussian-normalization}
 \mathcal F(p)=c(p)-\theta\log w(p)
       +\frac\theta2\log\frac{a(p)}{2\pi\theta}.
\end{equation}
Both $c(p)$ and $w(p)$ change the comparison score while canceling from
the normalized Gaussian law. Consequently, candidate-independent action
zero, units, and reference normalization are physical comparison
conventions, not optional simplifications.

\subsection{What a conditional uniqueness theorem would require}

Let $K$ be a nonempty compact convex parameter set contained in the
admissible domain. Suppose $\mathcal F$ extends continuously to $K$ and
is twice differentiable in a neighborhood. A sufficient condition for a
unique minimizer is
\begin{equation}\label{eq:selection-strong-convexity}
 v^T\left(\E_{\pi_p}U_{ij}
       -\theta^{-1}\operatorname{Cov}_{\pi_p}(U_i,U_j)\right)_{ij}v
 \geq\mu|v|^2,\qquad \mu>0,
\end{equation}
for all $p\in K$ and all $v$. Indeed, continuity and compactness give
attainment. Integrating the second derivative along any segment gives
strict convexity, which excludes two distinct minimizers. At an interior
minimizer, \eqref{eq:selection-first-derivative} additionally gives
$\E_{\pi_p}U_i=0$. At a boundary minimizer these equations are replaced
by the appropriate one-sided or constrained optimality conditions.

This is a genuine conditional theorem only after
\eqref{eq:selection-strong-convexity} has been verified for the proposed
package. Positivity of the joint residual metric does not verify it.
Nor does uniqueness in $K$ establish that nature belongs to the declared
candidate class. Discrete group selection uses the finite score-separation
criterion in Appendix~\ref{app:finite-calibration-completion}, rather
than this continuous convexity argument.

\subsection{From selected parameters to a falsifiable relation}

Write the effective matching map as $c=\mathcal M(p)$ and a predicted
observable as $Q=\mathcal O(c)$. If both maps are differentiable, then
\begin{equation}\label{eq:selection-matching-chain-rule}
 D_pQ=D_c\mathcal O\,D_p\mathcal M.
\end{equation}
Thresholds, field normalizations, and the physical clock belong to
$\mathcal M$; they cannot be varied without changing the prediction.
The local identification bound of
Appendix~\ref{app:finite-calibration-completion} controls calibration
uncertainty, while a separately bounded matching remainder controls the
difference between the regulated and physical observables.

The five papers implement different parts of this chain. Paper II supplies
representation constraints and heavy-field matching, and examines how
renormalization-group relations can reduce coupling data without fixing
all scales. Paper III calculates a bath response and its fluctuation
spectrum for independently declared momentum modes. Paper IV shows why
classical equilibrium weights alone do not determine quantum phases or
measurement statistics. Paper V compares fixed response directions and
states when environmental noise or spatial decoherence removes the test.
These interfaces supplement, rather than replace, the common field
equations.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{selection_score_derivatives.pdf}
\caption{Exact dimensionless Gaussian selection example at $\theta=0.7$.
The inner variance decreases as $1/p$, whereas the outer free energy is
increasing and concave. Independent quadrature reproduces its derivative.
The figure illustrates the distinction between configuration stability and
parameter selection; it contains no measured coupling or experimental fit.}
\label{fig:selection-score-derivatives}
\end{figure}

\section{Common-weight selection, radiative matching, and material observables}
\label{app:wqm}

The observable relations of Section~\ref{subsec:shared_scalar_observables}
depend on more than the existence of a positive master norm.  They depend
on a common curvature weight, on a specified propagating scalar, and on
the matching of its couplings to physical matter.  This appendix gives
a sufficient algebraic condition for the common weight, follows its
linear response through renormalization and thresholds, and derives a
source-driven clock/force relation.  Natural units are used until the
laboratory formulas, where \(c_{\rm light}\) denotes the speed of light.
The dimensionless scalar coordinate is always
\begin{equation}\label{eq:wqm-scalar-coordinate}
 s:=\frac{\varphi}{M_{\mathrm P}},\qquad
 \partial_s=M_{\mathrm P}\partial_\varphi,
 \qquad M_{\mathrm P}^{-2}=8\pi G_*.
\end{equation}
The Planck normalization and renormalization reference scales in these
derivatives are held fixed on the selected Einstein-frame branch.

\subsection{A sufficient algebraic condition and its scope}
\label{subsec:wqm-weight-selection}

Let \(\mathfrak g\) be a compact real simple Lie algebra, and let
\(h_0\) be a fixed positive invariant form on it.  The following result
concerns the Euclidean curvature pairing before symmetry breaking.
It does not establish the existence of a physically admissible simple
master algebra containing the required Cartan and matter data.

\begin{proposition}[Conditional selection of one curvature weight]
\label{prop:wqm-simple-weight}
Suppose a scalar singlet \(\sigma\) changes a positive symmetric pairing
\(h_\sigma\) on one copy of the adjoint representation of
\(\mathfrak g\).  Suppose \(h_\sigma\) remains invariant under the full
master group at every \(\sigma\), with no additional tensor spurions.
Then there is a positive scalar function \(w(\sigma)\) such that
\begin{equation}\label{eq:wqm-simple-pairing}
 h_\sigma(X,Y)=w(\sigma)h_0(X,Y).
\end{equation}
Fix embeddings \(\iota_a:\mathfrak g_a\hookrightarrow\mathfrak g\),
normalizations \(h_a\), representation traces, and all reference-scale
factors.  For simple residual factors their restriction indices
\(I_a>0\) obey
\begin{equation}\label{eq:wqm-fixed-indices}
 h_0(\iota_a X,\iota_a Y)=I_a h_a(X,Y),\qquad
 g_a^{-2}(\sigma)=\frac{I_a}{g_{\mathrm M}^2}w(\sigma),\qquad
 B_a(\sigma)=\frac{w(\sigma)}{w(\sigma_*)}.
\end{equation}
Here \(g_{\mathrm M}\) is a fixed master normalization, and \(B_a\)
is the kinetic coefficient after canonical normalization at the vacuum.
\end{proposition}

\begin{proof}
Write \(h_\sigma(X,Y)=h_0(T_\sigma X,Y)\).  Symmetry makes
\(T_\sigma\) self-adjoint, and invariance makes it commute with every
adjoint map.  Each eigenspace of \(T_\sigma\) is therefore an invariant
ideal.  Simplicity leaves one eigenvalue, giving
\eqref{eq:wqm-simple-pairing}; positivity makes it positive.  This is
the self-adjoint form of the adjoint Schur argument.  Restricting the
fixed form gives the first equality in \eqref{eq:wqm-fixed-indices}.
The fixed trace and kinetic conventions give the second, and division
by the vacuum coefficient gives the third.
\end{proof}

With conventional root normalizations, the \(I_a\)'s are Dynkin
embedding indices.  For an Abelian factor the inherited norm is fixed
only after the generator and its embedding have been fixed.  Changing
a representation trace changes a known normalization factor; it does
not select that representation.  Likewise, obtaining a gravitational
coefficient from a restricted Cartan curvature requires the fixed
coframe scale, expansion convention, and continuation already used
in the main text.  The proposition does not imply equality of the
canonically normalized gauge couplings.
It also leaves the function \(w\), its vacuum value, its derivative,
and the scalar stabilization mechanism undetermined.  Algebraic
uniqueness of an invariant form is not a vacuum-selection theorem.

The hypotheses concerning multiplicity and singlet dependence matter.
For \(m\) copies of the adjoint, the pairing can contain a positive
matrix on the multiplicity space, rather than one scalar weight.  For
a compact semisimple algebra it has independent weights on the simple
ideals.  The present product Cartan/internal candidate consequently
admits, for example,
\begin{equation}\label{eq:wqm-product-weights}
 h_\sigma
 =w_{\mathrm C}(\sigma)h_{\mathrm C}
   \oplus\bigoplus_a w_a(\sigma)h_a,
 \qquad w_{\mathrm C}>0,\quad w_a>0.
\end{equation}
Neither positivity nor invariance equates these functions.  A shared
scalar can couple their dynamics even when the functions differ.
Minimization over the fields of a fixed action solves field equations
for the supplied pairing; it does not minimize over, or select, the
functions defining that pairing.  Equation~\eqref{eq:joint_scalar_weight}
is therefore explicit data of the present product candidate.  An
independent derivation by Proposition~\ref{prop:wqm-simple-weight}
would require a different, fully specified master-algebra and
representation selection problem.

The same freedom is visible in a joint positive channel metric.  With
\(\mathbf1=(1,1,1,1)^\top\), the family
\begin{equation}\label{eq:wqm-positive-cross-family}
 \begin{gathered}
 H_E=0.9I_4+0.1\mathbf1\mathbf1^\top+E,
 \qquad E=E^\top,\quad \|E\|_F<\frac1{40},\\
 0.875I_4\prec H_E\prec1.325I_4.
 \end{gathered}
\end{equation}
has every off-diagonal entry between \(0.075\) and \(0.125\), while
ten independent symmetric entries vary on an open set.  Nonzero cross
blocks and uniform positivity alone do not fix their ratios or a
physical gauge/matter dictionary.  The physical dictionary must be
supplied by the identified fields and their matching.

\subsection{The signed scalar lock and a counterfamily}
\label{subsec:wqm-signed-lock}

Consider a metric scalar--tensor branch with one Jordan scalar \(\phi\),
a locally matched flat vacuum, and constant elementary Jordan masses.
A positive common functional can allow different scalar weights:
\begin{equation}\label{eq:wqm-counter-action}
 \begin{gathered}
 S_J={}\int\sqrt{-g_J}\,\dd^4x\,\biggl[
 \frac{M_{\mathrm P}^2}{2}F_G(\phi)R_J
 -\frac12(\partial\phi)^2_J \\
 \qquad-V_J(\phi)
 -\frac14B_\gamma(\phi)\mathcal F_{\mu\nu}\mathcal F^{\mu\nu}
 \biggr]+S_{\mathrm m}, \quad F_G=e^{-c_G\phi},\qquad B_\gamma=e^{-c_\gamma\phi}, \\
 V_J(0)=V_J'(0)=0,\qquad V_J''(0)>0.
\end{gathered}
\end{equation}
Both functions are positive.  For nonzero \(c_G,c_\gamma\), one shared
scalar couples gravity, electromagnetism, and matter.  This family
shows why sharing a scalar and a functional does not select the
equal-weight choice.

Let \(\varphi\) be the local canonical Einstein scalar and let
\(A=F_G^{-1/2}\) multiply the point-particle Einstein-frame mass.
Define the signed, dimensionful slopes
\begin{equation}\label{eq:wqm-canonical-slopes}
 Z_*=1+\frac32c_G^2M_{\mathrm P}^2,\qquad
 \gamma_a:=-\left.\partial_\varphi\log B_a\right|_0,
 \qquad a_{\mathrm m}:=\left.\partial_\varphi\log A\right|_0.
\end{equation}
For \eqref{eq:wqm-counter-action}, these are
\(\gamma_\gamma=c_\gamma/\sqrt{Z_*}\) and
\(a_{\mathrm m}=c_G/(2\sqrt{Z_*})\).  Constant Jordan masses are
essential for identifying \(a_{\mathrm m}\) with an elementary
mass slope; explicit Jordan mass dependence adds its own derivative.

\begin{proposition}[Signed common-weight relation]
\label{prop:wqm-signed-lock}
Under the common-weight hypothesis \(B_a=F_G\), with the metric
diagonalization and elementary-mass assumptions just stated,
\begin{equation}\label{eq:wqm-signed-null}
 \gamma_a-2a_{\mathrm m}=0.
\end{equation}
For unscreened elementary point masses and a direct tree-level photon
vertex, this implies
\begin{equation}\label{eq:wqm-force-width}
 \alpha_\varphi=2M_{\mathrm P}^2a_{\mathrm m}^2,
 \qquad
 \Gamma_{\gamma\gamma}
   =\frac{\gamma_\gamma^2m_\varphi^3}{64\pi},
 \qquad
 \alpha_\varphi
   =32\pi M_{\mathrm P}^2\frac{\Gamma_{\gamma\gamma}}{m_\varphi^3}.
\end{equation}
\end{proposition}

\begin{proof}
The identity \(A=F_G^{-1/2}\) gives
\(2\partial_\varphi\log A=-\partial_\varphi\log F_G\).
With \(B_a=F_G\), this is \eqref{eq:wqm-signed-null}.  The scalar
charge of an elementary mass is \(a_{\mathrm m}m\).  Dividing its
canonical exchange potential by the tensor Newton potential gives
the first equality in \eqref{eq:wqm-force-width}.  The vertex
\(\gamma_\gamma\varphi\mathcal F^2/4\), including the identical
photon phase-space factor, gives the second.  Eliminating the slope
gives the last equality.
\end{proof}

The signed relation contains more information than a comparison of
two squares.  An opposite sign between \(\gamma_\gamma\) and
\(a_{\mathrm m}\) can satisfy the width/force equality while violating
\eqref{eq:wqm-signed-null}.  In the independent-weight family one gets
\begin{equation}\label{eq:wqm-independent-ratio}
 \frac{\alpha_\varphi}
 {32\pi M_{\mathrm P}^2\Gamma_{\gamma\gamma}/m_\varphi^3}
 =\frac{c_G^2}{c_\gamma^2},
 \qquad c_\gamma\ne0.
\end{equation}
The right-hand side can be any positive number without changing the
positivity of either weight.

Common dilatonic functions and their possible stabilization have a
long history, including the least-coupling mechanism of
\cite{DamourPolyakov1994}.  Composition-dependent light-dilaton
charges are developed in \cite{DamourDonoghue2010}.  A scalar--tensor
effective theory with the same \(F_G,B_a,V_J\), kinetic term, and
matter functions reproduces the present branch.  The derivation above
gives a conditional consistency relation and a way to falsify that
branch; it does not make the relation exclusive to this master
construction.

\subsection{Differentiated running and threshold matching}
\label{subsec:wqm-running}

Distinguish the normalized kinetic function \(B_a(s)\) from the inverse
coupling \(\mathcal B_a(\mu,s):=g_a^{-2}(\mu,s)\).  At a fixed
renormalization scale define
\begin{equation}\label{eq:wqm-running-definition}
 d_a(\mu):=\left.\partial_s\log g_a^2(\mu,s)\right|_0
 =-g_a^2(\mu,0)
   \left.\partial_s\mathcal B_a(\mu,s)\right|_0.
\end{equation}
At the tree matching scale, a common normalized weight gives
\(d_a(M)=M_{\mathrm P}\gamma_a\).  At lower scales the coefficients
must be evolved in the broken theory.  The definition concerns a
background scalar sufficiently slowly varying for local matching;
momenta, scalar gradients, and curvature must lie within the retained
effective expansion.

Choose the beta-function convention
\(\dd g_a/\dd\log\mu=-b_ag_a^3/(16\pi^2)+\cdots\).  In an interval
with fixed active particle content and no moving thresholds, one-loop
running at fixed \(M,\mu\) is
\begin{equation}\label{eq:wqm-one-loop-running}
 \mathcal B_a(\mu,s)
 =\mathcal B_a(M,s)+\frac{b_a}{8\pi^2}\log\frac\mu M,
 \qquad
 d_a(\mu)=\frac{g_a^2(\mu,0)}{g_a^2(M,0)}d_a(M).
\end{equation}
The second equality follows by differentiating the first.  Even equal
\(d_a(M)\)'s need not remain equal when the factors have different
beta functions.  This is a calculable effect once the spectrum and
scheme have been specified.  If the scale is instead tied to a
scalar-dependent mass or to Jordan-frame units, its derivative must
also be included; it cannot be silently held fixed in one frame and
varied in another.

For a heavy mass \(m_h(s)\) between two fixed scales \(M>m_h>\mu\),
let \(b_H,b_L\) be the one-loop coefficients above and below the
threshold.  In a mass-independent scheme, including a finite local
matching function \(\Delta_{\rm fin}(s)\), write
\begin{equation}\label{eq:wqm-moving-threshold}
 \begin{aligned}
 \mathcal B_L(\mu,s)
 &=\mathcal B_H(M,s)
 +\frac{b_H}{8\pi^2}\log\frac{m_h(s)}M
 +\frac{b_L}{8\pi^2}\log\frac\mu{m_h(s)}
 +\Delta_{\rm fin}(s),\\
 \left.\partial_s\mathcal B_L\right|_0
 &=\left.\partial_s\mathcal B_H\right|_0
 +\frac{b_H-b_L}{8\pi^2}\kappa_h
 +\left.\partial_s\Delta_{\rm fin}\right|_0,
 \qquad \kappa_h:=\left.\partial_s\log m_h\right|_0.
 \end{aligned}
\end{equation}
The coefficient of \(\kappa_h\) is a difference, because the threshold
appears in the numerator of the first logarithm and in the denominator
of the second.  Equivalently,
\begin{equation}\label{eq:wqm-threshold-slope}
 d_L(\mu)=g_L^2(\mu,0)
 \left[
 \frac{d_H(M)}{g_H^2(M,0)}
 -\frac{b_H-b_L}{8\pi^2}\kappa_h
 -\left.\partial_s\Delta_{\rm fin}\right|_0
 \right].
\end{equation}
These formulas require that the background variation does not cross
an endpoint threshold or change the active representations.  They
also require the heavy masses' scalar derivatives, which are not
determined by the positivity of the master pairing.

A multiscale calculation must evolve a vector \(\lambda\) containing
all relevant couplings, masses, Wilson coefficients, and field
normalizations, including those controlling matter.  Let
\(v=\partial_s\lambda|_0\).  Within one effective theory, its tangent
running and a general threshold map satisfy
\begin{equation}\label{eq:wqm-full-chain}
 \begin{gathered}
 \frac{\dd\lambda}{\dd t}=\boldsymbol\beta_{\rm RG}(\lambda,s),
 \qquad t=\log\mu, \quad \frac{\dd v}{\dd t}
 =D_\lambda\boldsymbol\beta_{\rm RG}\,v
   +\partial_s\boldsymbol\beta_{\rm RG}, \\
 \lambda_L=\mathcal T_h(\lambda_H,\ell_h,s),
 \qquad \ell_h=\log\frac{\mu_h}{m_h(s)}, \\
 v_L=D_\lambda\mathcal T_h\,v_H
       -\partial_{\ell_h}\mathcal T_h\,\kappa_h
       +\partial_s\mathcal T_h.
\end{gathered}
\end{equation}
The threshold scale \(\mu_h\) is fixed in this display.  The explicit
\(s\) derivative of \(\mathcal T_h\) is taken at fixed \(\lambda_H\)
and \(\ell_h\), so mass dependence must not be counted twice.
Successive maps give the full chain of Jacobians and inhomogeneous
terms.  Finite counterterms, operator mixing, tadpole matching, and
changes of canonical fields belong in these maps.  For a physical
observable the final derivative is
\begin{equation}\label{eq:wqm-physical-chain}
 \left.\partial_s\mathcal O\right|_0
 =D_\lambda\mathcal O\,v_{\rm IR}
   +\left.\partial_s\mathcal O\right|_{\lambda,0}.
\end{equation}
Equations~\eqref{eq:wqm-full-chain}--\eqref{eq:wqm-physical-chain}
are an all-orders organizational framework.  Evaluating them at a
given order requires the corresponding beta functions, threshold
amplitudes, finite terms, and spectrum.  They do not constitute a
computation of every correction.  In particular, an on-shell photon
width may include charged-particle loop amplitudes and mixing that
are absent from the direct tree vertex in
\eqref{eq:wqm-force-width}.

\subsection{Composite charges and independent material data}
\label{subsec:wqm-materials}

For a stable neutral atom with fixed proton and neutron numbers
\(Z,N\), write its rest energy in natural units as
\begin{equation}\label{eq:wqm-atomic-mass}
 m_A(s)=Zm_p(s)+Nm_n(s)+Zm_e(s)-B_A(s),
 \qquad
 \beta_A:=\left.\partial_s\log m_A\right|_0.
\end{equation}
Here \(B_A\) includes nuclear and electronic binding in a specified
state.  Differentiating gives the exact identity
\begin{equation}\label{eq:wqm-exact-composite-derivative}
 m_A\beta_A
 =Zm_p\beta_p+Nm_n\beta_n+Zm_e\beta_e
   -\left.\partial_s B_A\right|_0.
\end{equation}
Every mass on the right is evaluated at the vacuum.  This identity
extends to molecules and solids by including their constituent rest
energies and all binding contributions in the declared state.  It
does not replace the calculation of the binding derivative.

\begin{proposition}[Bound-state scalar derivative]
\label{prop:wqm-feynman-hellmann}
At a fixed regulator, suppose \(\mathcal H_A(s)\) is a differentiable
self-adjoint family on a common domain with an isolated differentiable normalized
eigenstate \(\lvert A(s)\rangle\).  If its eigenvalue is the rest
energy \(m_A(s)\), then
\begin{equation}\label{eq:wqm-feynman-hellmann}
 \left.\partial_s m_A\right|_0
 =\langle A(0)|\left.\partial_s\mathcal H_A\right|_0|A(0)\rangle.
\end{equation}
\end{proposition}

\begin{proof}
Differentiate
\(\mathcal H_A|A\rangle=m_A|A\rangle\), multiply by
\(\langle A|\), and use self-adjointness.  The terms containing
\(\partial_s|A\rangle\) cancel because
\(\langle A|\mathcal H_A=m_A\langle A|\).  Normalization gives
\eqref{eq:wqm-feynman-hellmann}.
\end{proof}

The operator derivative contains quark-mass, gluonic, electromagnetic,
and other matched operators.  Their nucleon and nuclear matrix
elements, electromagnetic binding energies, and atomic responses are
independent material information.  An isolated-state hypothesis
must be reconsidered for degeneracy, resonances, finite-temperature
ensembles, or macroscopic material preparation.  Light-dilaton
phenomenology uses precisely this distinction between fundamental
couplings and composite charges \cite{DamourDonoghue2010}.

It is useful to separate a universal mass scale from dimensionless
ratios.  Choose a reference mass \(m_{\rm ref}(s)\), and a sufficient
set of independent dimensionless parameters \(X_p(s)\), such that
\begin{equation}\label{eq:wqm-material-decomposition}
 \begin{aligned}
 m_A(s)&=m_{\rm ref}(s)\mathcal M_A(X(s)),\\
 d_0&=\left.\partial_s\log m_{\rm ref}\right|_0,
 \qquad d_p=\left.\partial_s\log X_p\right|_0,\\
 \beta_A&=d_0+\sum_pQ_A^p d_p,
 \qquad Q_A^p=\left.\frac{\partial\log\mathcal M_A}
 {\partial\log X_p}\right|_0,\\
 \beta_A-\beta_B&=\sum_p(Q_A^p-Q_B^p)d_p.
 \end{aligned}
\end{equation}
For a reference mass constant in the Jordan frame, the conformal
part of \(d_0\) is \(M_{\mathrm P}a_{\mathrm m}\); explicit mass
dependence contributes as well.  Changing the reference mass changes
the decomposition, not the total Einstein-frame charge.  Examples
of the \(X_p\)'s are the fine-structure constant and fermion-mass
ratios to a hadronic scale.  Gauge coupling slopes at a running scale
must first be matched onto this dimensionless low-energy basis.

An equilibrium or nonequilibrium stochastic density is not by itself
the isolated quantum eigenstate in
Proposition~\ref{prop:wqm-feynman-hellmann}.  In particular, for a
normalized stationary density \(p_s\) and a fixed reference measure,
\begin{equation}\label{eq:wqm-stationary-response}
 \partial_s\int E(s,x)p_s(x)\,\dd x
 =\int(\partial_sE)p_s\,\dd x
   +\int E\,\partial_sp_s\,\dd x.
\end{equation}
The second term generally survives in a nonequilibrium steady state
and requires its own response calculation.  Thus identifying the
common stochastic scalar with a measured material mass derivative
requires additional state preparation and quantum/material matching.

\subsection{A source-driven clock/force relation without a second fit}
\label{subsec:wqm-source-comparison}

Use co-located clock ratios to eliminate a common choice of time or
mass unit.  For two standards \(i,j\), define independently calibrated
dimensionless sensitivities and the scalar response by
\begin{equation}\label{eq:wqm-clock-ratio}
 \begin{gathered}
 K_{ij}^p:=\left.
  \frac{\partial\log(\nu_i/\nu_j)}{\partial\log X_p}
  \right|_0,\qquad
 \Delta D_{ij}:=\sum_pK_{ij}^p d_p, \\
 y_{ij}(x):=\delta\log\frac{\nu_i(x)}{\nu_j(x)}
   =\Delta D_{ij}s(x)+O(s^2), \quad \Delta\beta_{AB}:=\beta_A-\beta_B.
\end{gathered}
\end{equation}
The universal conformal mass term cancels from both the clock ratio
and the test-body charge difference.  Atomic sensitivities
\(K_{ij}^p\) and material coefficients \(Q_A^p\) must be supplied
independently; precision frequency comparisons and their systematic
corrections are discussed in \cite{SafronovaEtAl2018}.  A single
rank-one clock cross spectrum cannot determine the absolute scalar
normalization or the source charges by itself.

\begin{theorem}[Static clock/force comparison for one scalar]
\label{thm:wqm-source-clock-force}
Assume a single canonical scalar of mass \(m_\varphi\), linear
responses, unscreened sources and test bodies, negligible scalar
backreaction, and a static field in the relevant laboratory region.
Let \(r\) increase radially outward from a point source of mass
\(m_S\) and charge \(\beta_S\).  Define \(a_A\) to be the positive
\emph{inward} acceleration, and let \(\delta a_{AB;S}\) be its
scalar-induced difference between test bodies \(A,B\).  Let
\(y_{ij;S}\) denote the source-induced clock-ratio change relative
to its source-free or asymptotic value.  With
\(\lambda_\varphi=\hbar/(m_\varphi c_{\rm light})\),
\begin{equation}\label{eq:wqm-static-source}
 \begin{gathered}
 s_S(r)=-\frac{2\beta_SG_*m_S}{r c_{\rm light}^2}
                 e^{-r/\lambda_\varphi}, \quad y_{ij;S}(r)=\Delta D_{ij}s_S(r), \\
 \delta a_{AB;S}(r)
   =\Delta\beta_{AB}c_{\rm light}^2\partial_rs_S(r) =\frac{2\beta_S\Delta\beta_{AB}G_*m_S}{r^2}
     \left(1+\frac r{\lambda_\varphi}\right)
     e^{-r/\lambda_\varphi}
\end{gathered}
\end{equation}
at the retained linear-field and leading weak-force order.  In
particular, without dividing by a possibly vanishing charge,
\begin{equation}\label{eq:wqm-no-refit-point-source}
 \boxed{\quad
 \Delta\beta_{AB}
 \left(1+\frac r{\lambda_\varphi}\right)y_{ij;S}(r)
 +\Delta D_{ij}\frac{r\,\delta a_{AB;S}(r)}
                         {c_{\rm light}^2}=0.
 \quad}
\end{equation}
When the displayed denominator is nonzero, the equivalent ratio is
\begin{equation}\label{eq:wqm-point-source-ratio}
 \frac{y_{ij;S}(r)}{r\,\delta a_{AB;S}(r)/c_{\rm light}^2}
 =-\frac{\Delta D_{ij}}{\Delta\beta_{AB}}
     \frac1{1+r/\lambda_\varphi}.
\end{equation}
\end{theorem}

\begin{proof}
The point-particle coupling is
\(-\beta_Sm_S\varphi/M_{\mathrm P}\).  The static Green function
of \(\Delta-m_\varphi^2\), with vanishing asymptotic source field,
gives \(s_S=-\beta_Sm_Se^{-m_\varphi r}/(4\pi M_{\mathrm P}^2r)\)
in natural units.  Equation~\eqref{eq:wqm-scalar-coordinate} and
restoration of laboratory units give the first line of
\eqref{eq:wqm-static-source}.  The scalar potential energy per unit
test mass is \(\beta_Ac_{\rm light}^2s_S\), so its positive inward
acceleration is \(\beta_Ac_{\rm light}^2\partial_rs_S\).
Taking the difference gives the second line.  Finally
\(\partial_rs_S=-(1+r/\lambda_\varphi)s_S/r\); elimination of the
source field proves both comparison formulas.
\end{proof}

The point-source amplitude relation has a useful local extension.
For an extended unscreened source, the field is the linear Yukawa
integral over its scalar charge density.  If clock and force channels
probe the same field and spatial derivative, the inward component
still satisfies
\begin{equation}\label{eq:wqm-local-source-identity}
 \boxed{\quad
 \Delta D_{ij}\,\delta a_{AB;S}
 -\Delta\beta_{AB}c_{\rm light}^2\partial_ry_{ij;S}=0.
 \quad}
\end{equation}
For general geometry, \(\partial_r\) denotes the specified outward
measurement direction, with inward acceleration defined oppositely.
For finite spatial sampling or different instrument kernels, the
same source integral must be evaluated with each known kernel before
applying a comparison.  Replacing an extended source by a point mass
without a justified geometric approximation is insufficient.

Once the scalar mass, coupling functions, threshold matching, and
material sensitivities have been fixed independently, these
identities predict the second measurement without a new source
coupling fit.  Even when those charges are not known, two sources
\(S,T\) interrogated with the same test pair and clock pair obey
the charge-independent consequence
\begin{equation}\label{eq:wqm-cross-source-null}
 \delta a_{AB;S}\,\partial_ry_{ij;T}
 -\delta a_{AB;T}\,\partial_ry_{ij;S}=0
\end{equation}
at the stated order and after the sampling corrections.  This
cross-multiplied form remains meaningful when one response vanishes.
For weak scalar forces, if
\(\eta_{AB;S}^{\rm sgn}=2(a_A-a_B)/(a_A+a_B)\) and
\(g_S\) is the independently calibrated tensor inward acceleration
(\(g_S=G_*m_S/r^2\) for a point source), then
\(\eta_{AB;S}^{\rm sgn}g_S=\delta a_{AB;S}\) at leading order.
Thus the cross-source identity can also be tested with signed
equivalence-principle measurements and spatial clock-ratio profiles.
Screening, extra scalar modes, environment-dependent charges, or
unmatched instrumental common modes change the premises.

\subsection{Signal ranges and remaining free parameters}
\label{subsec:wqm-signal-range}

The preceding identities eliminate a source amplitude, but do not
predict a strictly positive laboratory signal interval.  A common
weight may be constant: \(w(\sigma)=w_*\) is positive and gives
\(c=\gamma_a=a_{\mathrm m}=0\).  Even when this point is excluded,
the equal-weight family \(c_n\to0\), with a fixed positive matched
scalar mass, stays within the same local low-energy branch and has
\begin{equation}\label{eq:wqm-no-positive-minimum}
 \begin{gathered}
 Z_n=1+\frac32c_n^2M_{\mathrm P}^2,
 \qquad \alpha_n=\frac{c_n^2M_{\mathrm P}^2}{2Z_n}\longrightarrow0, \quad \frac{\Gamma_{\gamma\gamma,n}}{m_\varphi^3}
 =\frac{c_n^2}{64\pi Z_n}\longrightarrow0, \\
 d_p=O(c_nM_{\mathrm P}),
 \qquad \beta_A=O(c_nM_{\mathrm P}), \quad y_{ij;S},\ \delta a_{AB;S}=O(c_n^2M_{\mathrm P}^2).
\end{gathered}
\end{equation}
The last line assumes a smooth matched family with no independent
scalar matter couplings that survive \(c_n\to0\), and fixed source
mass and geometry.  It supplies an explicit counterexample to a
strictly positive minimum source-driven signal.  The mass can be
held fixed by varying the positive local quadratic matching
coefficient continuously; no lower bound on \(c\) follows from
the displayed vacuum conditions.

A stochastic or coherent ambient scalar signal has the additional
free field amplitude or power spectrum, which can also vanish.
A short Compton wavelength suppresses finite-distance source
signals, while \(\Delta D_{ij}=0\) or
\(\Delta\beta_{AB}=0\) removes the corresponding channel.
An independently selected nonzero coupling and mass, actual
source geometry, renormalized matter matching, and calibrated
clock/material sensitivities are therefore needed for an absolute
signal forecast.  Upper bounds from experiments or from a controlled
hierarchy can restrict this parameter space; they do not establish
a nonzero lower endpoint.  The source comparisons above are
conditional falsifiable relations across measured channels, with
the same physical scope as other matched single-dilaton theories.

\subsection{Which additional slope fixes the nuclear response?}
\label{subsec:scalar-threshold-material-id}

To predict a composition difference, the common gauge weight must
be matched to ratios of masses and to the fine-structure constant.
An explicit one-loop calculation shows where an independent matter
derivative enters. Choose a fixed Einstein-frame scale \(M\) above
the top, bottom and charm thresholds. Write \(\mathcal B_6=g_3^{-2}\)
at \(M\), and let \(\Lambda_3\) be the one-loop scale in the
three-active-flavour theory. In this approximation \(b_{n_f}=11-2n_f/3\)
and \(\mathcal B_3(\mu)=b_3\log(\mu/\Lambda_3)/(8\pi^2)\).
Match continuously at the running masses \(m_c,m_b,m_t\), away
from crossings. Substituting the four intervals of
\eqref{eq:wqm-moving-threshold} gives
\[
 b_3\log(\Lambda_3/M)
 =-8\pi^2\mathcal B_6(M)
   +\frac23\sum_{h=c,b,t}\log(m_h/M).
\]
Each threshold contributes \(b_{n_f-1}-b_{n_f}=2/3\). For a
dimensionless scalar background \(s\), set
\(\kappa_j=\partial_s\log m_j|_0\) and let
\(X_q=\hat m/\Lambda_3\), with \(\hat m\) the light-quark mass
parameter in a compatible matching convention. Then
\begin{equation}
 \left.\partial_s\log X_q\right|_0
 =\kappa_{\hat m}+\frac{8\pi^2}{9}
       \left.\partial_s\mathcal B_6(M)\right|_0
       -\frac{2}{27}\sum_{h=c,b,t}\kappa_h .
 \label{eq:scalar-light-ratio-matched}
\end{equation}
The formula uses continuous one-loop matching. An additive finite
term \(\Delta_{\rm tot}\) in \(\mathcal B_3(\mu)\) would add
\(+(8\pi^2/9)\partial_s\Delta_{\rm tot}|_0\) to this derivative.
A higher-order use requires compatible definitions and running of
the light masses as well as the higher-order matching of the
gauge coupling. The electromagnetic derivative entering the nuclear
response is \(d_e=\partial_s\log\alpha_{\rm em}|_0\) after electroweak
and charged-particle matching.

This expression supplies a test for any proposed universal
microscopic prescription. A common gauge weight can fix
\(\partial_s\mathcal B_6(M)\) in a chosen normalization. To fix the
direction \((\partial_s\log X_q,d_e)\) one must also fix
\(\kappa_{\hat m}\), the heavy-mass derivatives and the relevant
matching terms. Gauge symmetry by itself leaves this freedom. For
example, in the larger gauge-invariant effective family a real
singlet \(s\) allows a light-quark Yukawa coefficient
\(y_j(s)\exp(\epsilon s)\). The Yukawa term remains gauge invariant,
and at \(s=0\) its coefficient and the ordinary mass spectrum are
unchanged. Applying the deformation to the two light flavours
shifts \(\kappa_{\hat m}\) by \(\epsilon\) at tree level while leaving
the tree gauge matching and the three heavy slopes unchanged.
In the displayed approximation this shifts the light-mass-ratio
derivative at fixed gauge weight. Excluding this family requires a
matter prescription in the primitive action. Loop matching can
give additional responses and must be checked separately. The
example concerns gauge-invariant effective data and does not
assert that every such deformation is generated by a given mother
pairing.

For two materials on the weak static branch the universal
derivative of the reference mass cancels:
\[
 \beta_A-\beta_B
 =(Q_A^{q}-Q_B^{q})\,\partial_s\log X_q
  +(Q_A^{e}-Q_B^{e})\,d_e
\]
when the other material derivatives vanish. A pure common mass
rescaling has zero composition response. A one-dimensional
direction \(v\) fixed by a stronger prescription would give
\(\eta_t=(r_t v)/(r_c v)\,\eta_c\) for the same source and effective
range with \(r_cv\ne0\). The calibration standard error is multiplied
by the absolute value of the same factor. Thus the ratio fixes a
relative prediction while retaining the input significance. For
the ground Be--Ti result of \cite{Wagner2012WEP}, that significance
is \(0.3/1.8\simeq0.17\) in the quoted marginal standard errors.
A lower bound on the signal magnitude needs independent information
about the overall coupling as well as its direction.

\subsection{Transferring a material response to a different source}
\label{sec:material-source-recovery}
A source and a test specimen play different roles in a force measurement.
A differential test observes a difference of specimen charges multiplied
by the source charge. On the weak, unscreened branch suppose each body
\(i\) has a dimensionless scalar charge \(b+r_i d\), where \(b\) is
universal, \(r_i\) is a known row of material sensitivities, and \(d\)
is a column of matter derivatives. The same affine law must apply to
sources and test bodies. Fix the interaction range and divide out each
known, nonzero geometric and acceleration factor. This description of
an extended source requires an effective material row appropriate to that
geometry. A mixture whose composition varies across an unknown kernel
requires a separate source calculation. The following argument is exact
within the resulting finite-dimensional response model.

Let \(S\) be the calibration source. Measurements with contrast rows
\(v_i=r_{A_i}-r_{B_i}\) then have values \(v_i p\), with
\(p=(b+r_S d)d\). Suppose these rows span the material parameter
space and exact measurements give \(p\ne0\).
For every nonzero real \(k\), the choice
\begin{equation}
 d=kp,\qquad b=k^{-1}-k r_Sp
 \label{eq:single-source-fibre}
\end{equation}
gives the same observations because \(b+r_Sd=k^{-1}\).
Conversely any compatible \(b,d\) have this form: the source charge
must be nonzero and \(k\) is its reciprocal. Thus the family exhausts
the possibilities on this branch. A second source \(T\) has coefficient
\[
 p_T=(b+r_T d)d=[1+k^2(r_T-r_S)p]p.
\]
For \(x_T=(r_T-r_S)p\), the possible response multiplier is greater
than one when \(x_T>0\), less than one when \(x_T<0\), and exactly one
when \(x_T=0\). Every value in the indicated open half-line is attained
in the unrestricted affine model. Bounds on material slopes can narrow it.

One additional exact measurement with \(x_T\ne0\) and \(v p\ne0\)
determines the multiplier \(\rho_T=(vp_T)/(vp)\).
The squared scale \(k^2=(\rho_T-1)/x_T\) must be positive.
For another source \(U\) put \(x_U=(r_U-r_S)p\). The signed prediction
for any contrast \(w\) is
\begin{equation}
 w p_U=(w p)\left[1+(\rho_T-1)x_U/x_T\right].
 \label{eq:third-source-transfer}
\end{equation}
The remaining simultaneous reversal of all charges cancels in each
force. A second source with \(x_T=0\) supplies no new scale.
If \(p=0\), a vanishing calibration-source charge can hide nonzero
matter derivatives. The preceding division then has no justified limit.
With noisy data, small denominators require inference on the undivided
measurements with their joint uncertainty.

For an exact example take \(r_S=(1,0)\), \(r_T=(0,1)\),
\(r_U=(1,2)\), and \(p=(3/25,-3/50)^{\mathsf T}\).
The choices \(k=5/3\) and \(k=1\) both reproduce all first-source
observations. They give \((\rho_T,\rho_U)=(1/2,2/3)\) and
\((41/50,22/25)\), respectively. A measurement with the second source
distinguishes these alternatives and fixes the third-source prediction.
These rational numbers specify an illustrative design. The physical
identification of \(d\) still requires the light- and heavy-mass slopes
and electromagnetic matching discussed above. The source-transfer
test becomes a further consistency condition once those inputs are fixed.

\section{Microscopic inputs, effective restrictions, and identifiable predictions}
\label{app:identifiable-predictions}

A common functional becomes predictive only when its coefficients and its
physical interpretation are fixed. It is useful to distinguish three
questions. Which quantities follow from a specified microscopic package?
Which effective theories are excluded by the resulting relations? Which
unmeasured observable is already determined by an independent calibration?
The last question can sometimes be answered without identifying every
microscopic parameter. This appendix gives exact finite criteria for all
three questions, without changing the master configuration or adding an
independent force term.

\subsection{Inputs and consequences of the declared package}

At fixed regulator, let $p$ label a microscopic package. The package
includes the action and residual pairing, the reference measure, mobility,
admissible controls, boundary and initial conditions, and the map to
physical observables. Fixing such a package means assigning these data
before the target observations are used. It does not mean that the
variational equations have derived the data themselves. For instance,
varying a field-dependent pairing produces its field derivative; it does
not select that pairing from all positive forms.

\begin{table}[!htbp]
\centering\footnotesize
\caption{Dependence of physical quantities on the regulated package.
``Derived'' always refers to the fixed premises in the same row.}
\label{tab:ip-inputs-consequences}
\begin{tabular}{@{}p{.23\linewidth}p{.34\linewidth}p{.35\linewidth}@{}}
\toprule
Quantity & Consequence available & Input or selection still required\\
\midrule
Group and matter content & Covariance and anomaly constraints & Candidate
algebra, representations and comparison class\\[3pt]
Curvature weights & Relative restrictions for the simple-algebra hypothesis
of Appendix~\ref{app:wqm} & Present product-factor weights and their
scalar dependence\\[3pt]
Residual metric & Coupled Euler derivatives and positivity tests & Allowed
cross blocks and their coefficient functions\\[3pt]
Equilibrium law & Normalized Gibbs law when integrable & Action,
reference measure, noise scale and boundary domain\\[3pt]
Stochastic dynamics & Generator and selected feedback under well-posedness
and control hypotheses & Mobility, reversible drift, controls and physical
time calibration\\[3pt]
Nonlinear cost & Feedback equations for the chosen $\kappa$ & Value and
units of $\kappa$, and the implemented control mechanism\\[3pt]
Particle couplings & Running and threshold-matched responses & Spectrum,
renormalized boundary data, scalar vacuum and normalization\\[3pt]
Material charges & Mass derivatives including binding & Composition,
nuclear response and thermodynamic state\\[3pt]
Fluid observables & Projected coefficients if generator closure holds &
Observation map, scale separation and constitutive identification\\[3pt]
Quantum observables & Conditional reconstruction and detector response &
Physical correlations, state and measurement operations\\[3pt]
Signal amplitude & Forward prediction after the preceding matching &
Source or ambient population, geometry and calibrated detector response\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:ip-inputs-consequences} does not introduce separate
sectorwise dynamics. It identifies the shared data on which the joint
dynamics depend. In particular, an invariant density does not fix a
mobility or a physical clock. The explicit response reconstruction in
Paper~III uses time-lagged data to supply that missing information.
An independently specified outer selection problem could determine some
of these inputs, but the derivatives and comparison normalization of
Appendix~\ref{app:selection-matching-interface} must then be included.

\subsection{A strict restriction inside an effective theory}

Use the signed slopes of \eqref{eq:wqm-canonical-slopes} and introduce
dimensionless coefficients $u=M_{\mathrm P}a_{\mathrm m}$ and
$v_I=M_{\mathrm P}\gamma_I$. On the common-weight branch with constant
Jordan elementary masses, the local restriction is
\begin{equation}\label{eq:ip-restricted-coefficients}
 \mathcal C=\{(u,v_1,\ldots,v_k):v_I=2u\text{ for every }I\}.
\end{equation}
The ambient coefficient space allows these $k+1$ slopes to vary
independently; $\mathcal C$ has dimension one and codimension $k$.
Positive scalar-dependent weights do not impose
\eqref{eq:ip-restricted-coefficients}: exponentials with different slopes
give admissible nearby counterexamples. For one photon channel, the
choices $(u,v)=(u,2u)$ and $(u,4u)$ with $u\ne0$ have the same leading
scalar force strength and different direct photon widths. In fact,
\begin{equation}\label{eq:ip-width-restriction}
 \alpha_\varphi=2u^2,\qquad
 \frac{32\pi M_{\mathrm P}^2\Gamma_{\gamma\gamma}}
 {\alpha_\varphi m_\varphi^3}=\frac{v^2}{4u^2}.
\end{equation}
The two choices give one and four, respectively. Thus the common-weight
branch excludes part of the ambient effective theory. The effective
theory still contains the branch: no impossibility of effective-theory
representation follows. Moreover, a squared width does not distinguish
$v=2u$ from $v=-2u$; testing the signed relation requires a signed
interference or response observable.

This restriction is conditional on the common weight. The current
product-algebra model has not independently selected it. The stronger
claim of a restriction of the entire mother-model family would require
showing that every selected physical package belongs to this branch.

\begin{proposition}[Transport of an effective constraint]
\label{prop:ip-constraint-transport}
Let $\mathcal C=\{p:R(p)=0\}$ be a regular codimension-$k$ submanifold,
so that $D R$ has rank $k$ on $\mathcal C$. If the matching map $T$ is
a local diffeomorphism on the parameter neighborhood under consideration,
then its image obeys the codimension-$k$ constraint
\begin{equation}\label{eq:ip-transported-constraint}
 \widetilde R(c)=R(T^{-1}(c))=0,\qquad
 D\widetilde R=D R\,[D T]^{-1}.
\end{equation}
\end{proposition}
\begin{proof}
Composition gives the zero set exactly on the selected local branch.
Multiplication on the right by an invertible matrix preserves row rank.
The implicit function theorem gives the stated codimension.
\end{proof}

A smooth renormalization-group flow over a finite interval is locally
invertible when the forward and backward solutions exist uniquely on
that interval. A threshold map need not be invertible after heavy data
have been discarded. In that case the admissible low-energy set is the
image $T(\mathcal C)$, and its restriction must be computed anew.
For example, observing only $u$ maps both the line $v=2u$ and the full
$(u,v)$ plane onto the same real line. A microscopic restriction can
therefore be real but invisible to a particular experiment.

\subsection{Predicting an observable without identifying every parameter}

Let $K$ be the admissible parameter set, let $F:K\to\mathcal Y$ be
the independently calibrated observable map, and let $Q:K\to\mathcal Z$
be the target. Parameters that give the same calibration lie in the same
fiber $F^{-1}(y)$. These are physical degeneracies of the chosen
measurement, not failures of numerical optimization.

\begin{proposition}[Prediction on calibration fibers]
\label{prop:ip-fiber-prediction}
There is a single-valued prediction $q:F(K)\to\mathcal Z$ satisfying
$Q=q\circ F$ if and only if
\begin{equation}\label{eq:ip-fiber-condition}
 F(p)=F(p')\quad\Longrightarrow\quad Q(p)=Q(p')
 \quad(p,p'\in K).
\end{equation}
For a scalar target and any nonempty calibration fiber with bounded
target values, every point prediction based only on that calibration
has worst-case absolute error at least
\begin{equation}\label{eq:ip-fiber-lower-bound}
 \frac12\left[\sup_{p\in F^{-1}(y)}Q(p)
                  -\inf_{p\in F^{-1}(y)}Q(p)\right].
\end{equation}
\end{proposition}
\begin{proof}
If the factorization exists, equal values of $F$ give equal values of
$Q$. Conversely define $q(y)=Q(p)$ for any $p$ with $F(p)=y$;
\eqref{eq:ip-fiber-condition} makes this independent of the choice.
For two target values $a,b$ on the fiber and any reported value $z$,
$|a-b|\leq|a-z|+|b-z|$. Taking suprema gives the lower bound,
including when the endpoints are approached but not attained.
\end{proof}

This set-theoretic factorization alone does not guarantee continuity or
robustness. In a constant-rank coordinate neighborhood, smoothness gives
a useful local criterion. By the constant-rank theorem, $F$ is equivalent
to projection onto coordinates $x$ with unobserved coordinates $z$.
If
\begin{equation}\label{eq:ip-local-fiber-condition}
 \ker D F(p)\subseteq\ker D Q(p)
\end{equation}
throughout that neighborhood, then $\partial_zQ=0$ and $Q=q(x)$ there.
Conversely a differentiable factorization implies the kernel inclusion
by the chain rule. For a global statement, disconnected fiber components
must also give the same value; the differential criterion alone cannot
compare them. For example, $F(p)=p^2$ and $Q(p)=p$ have a sign ambiguity
away from zero even though $D F$ is locally invertible.

The common-weight example is immediate. Calibration of $u$ fixes the
prediction $v=2u$ on $\mathcal C$. In the unrestricted effective theory
the same calibration leaves $v$ arbitrary. If only a squared force
measures $u^2$, a signed target still has a sign ambiguity. This is why
the type of calibration matters as much as its precision.

\subsection{Finite uncertainty and a sufficient measurement design}

For observed calibration $y$, define a nonempty compatibility set
\begin{equation}\label{eq:ip-compatible-set}
 K_y=\{p\in K:\|F(p)-y\|_{\rm cal}\leq\epsilon_{\rm cal}\}.
\end{equation}
If $K_y$ is compact, $Q$ is continuous, and the physical matching error
is bounded by a continuous $r(p)\geq0$, a conservative target interval is
\begin{equation}\label{eq:ip-set-prediction}
 I_Q(y)=\left[\min_{p\in K_y}(Q(p)-r(p)),\quad
                    \max_{p\in K_y}(Q(p)+r(p))\right].
\end{equation}
It has the calibration coverage conditional on the asserted model-error
bound. Disjointness from a separately constructed observational interval
rejects at least one premise. Agreement does not establish uniqueness of
the microscopic explanation.

In an exactly linear finite model, $F(p)=Ap$ and $Q(p)=Bp$ for
unrestricted $p\in\mathbb R^d$, the fiber condition becomes
\begin{equation}\label{eq:ip-linear-prediction}
 \ker A\subseteq\ker B
 \quad\Longleftrightarrow\quad B=LA\text{ for some }L.
\end{equation}
Here $A^+$ denotes the Moore--Penrose inverse. To verify the equivalence,
take the orthogonal decomposition into $\ker A$ and
its complement. The condition gives $B=BA^+A$, so $L=BA^+$ works;
the reverse implication is immediate. If a vector $n$ satisfies
$An=0$ but $Bn\ne0$, then $p+tn$ gives the same calibration and
different predictions. If instead $Bn=0$ for all such vectors, the
target can be known even though $p$ is not. Additional calibration
channels need only remove the null directions visible to $B$.

The calibration and validation covariance calculation in Paper~V
implements this criterion with independent data. Paper~III supplies a
finite example in which a covariance and one physical lag identify the
entire reversible drift and mobility. Paper~II follows constraints
through thresholds. Paper~IV distinguishes observable completeness from
classical equilibrium information. These are different applications of
the same requirement: fix the shared data relevant to the target, then
propagate them without selecting new target-dependent coefficients.

\section{Dynamic programming and adjoint selection for the common cost}
\label{app:dps-common-control}

The variational proposal has two distinct tasks. It specifies a physical
package, and it selects a controlled evolution within that package. A
selection theorem addresses the second task; it determines the first only
when a separate, normalized comparison of packages is supplied. This
appendix connects dynamic programming to the stochastic maximum principle
for one fixed regulated model. It also identifies the extra state required
by the density-dependent score in the joint residual.

Dynamic programming assigns a value to every possible current state and
remaining time. The maximum principle describes variations around an
optimal trajectory through a backward adjoint equation. Both methods refer
to the same objective and admissible controls. Their agreement is a
consistency requirement, not two independent physical postulates. The
underlying control results are classical
\cite{FlemingSoner2006,Peng1990,YongZhou1999}; the role here is to specify
their application to the common residual, rather than to claim their invention.

\subsection{State, information, and admissibility}

Fix the regulator, a constraint-compatible coordinate chart, and physical
units. Write $X\in\mathbb R^d$ for the resulting state and $u\in U$ for
the control. In the first part, $U$ is a fixed compact subset of
$\mathbb R^m$. The filtration is the completed Brownian filtration,
possibly augmented by an independent initial state. Controls are progressively
measurable. In particular, a control cannot use a future noise realization.
Consider
\begin{equation}\label{eq:dps-state-cost}
\begin{aligned}
 dX_s&=b(s,X_s,u_s)\,ds+\Sigma(s,X_s)\,dW_s,\\
 J(t,x;u)&=\mathbb E_{t,x}\left[
     \int_t^T\ell(s,X_s,u_s)\,ds+g(X_T)\right],\qquad
 V(t,x)=\inf_u J(t,x;u).
\end{aligned}
\end{equation}
The diffusion is initially control independent. Assume continuous
coefficients, uniform Lipschitz bounds in the state, linear growth of the
state coefficients, and sufficient moment bounds for the stated costs and
derivatives. These assumptions give a unique nonexplosive strong state
process and permit the expectations below. Smoothness of $V$ is an
additional assumption when classical differentiation is used.

The admissible family is closed under restriction and pasting at the
deterministic times used below. Assume measurable, arbitrarily nearly
optimal continuation policies can be selected as a function of the state;
standard measurable-selection versions of dynamic programming provide
this step under their stated hypotheses \cite{FlemingSoner2006}.
Unbounded controls, stopping, partial observation and random environments
require the corresponding admissibility, boundary or state augmentation.
They are not included merely by retaining the same symbols.

\subsection{The common residual and its derivatives}

For a prescribed external density curve, or a declared finite Markov
augmentation containing all required statistics, let
\begin{equation}\label{eq:dps-common-running-cost}
 q=R(t,x,u)^T H(t,x,u)R(t,x,u),\qquad
 \ell=\varphi_\kappa(q),\qquad H=H^T\succ0.
\end{equation}
Here $R$ denotes the dimensionally normalized joint residual in the
chosen realization. This includes its allowed cross blocks. For any
state or control coordinate $\zeta$,
\begin{equation}\label{eq:dps-cost-differential}
 \partial_\zeta\ell
 =\frac{e^{\kappa q}}4
 \left(2(\partial_\zeta R)^THR+R^T(\partial_\zeta H)R\right).
\end{equation}
The expression remains valid at $\kappa=0$. Thus the adjoint uses the
metric derivative as well as the residual derivative. A positive residual
metric does not by itself make $\ell$ convex in the state. If $H$ is
control independent and $R=r+Bu$, then $q$ is convex in $u$ and
$\varphi_\kappa$ is increasing and convex for $\kappa\geq0$; in that
particular slice their composition is convex. Nonlinear residuals and
control-dependent metrics require a fresh Hessian calculation.

Finiteness of the regulator does not guarantee integrability of an
exponential cost. If $Z$ is a centered Gaussian with variance $s^2>0$,
direct completion of the Gaussian exponent gives
\begin{equation}\label{eq:dps-exponential-integrability}
 \mathbb E e^{\kappa Z^2}=(1-2\kappa s^2)^{-1/2}
 \quad\hbox{if }2\kappa s^2<1;
 \qquad \mathbb E e^{\kappa Z^2}=\infty
 \quad\hbox{otherwise}.
\end{equation}
Also $\mathbb E e^{\kappa Z^4}=\infty$ for every $\kappa>0$, because
the positive quartic exponent dominates the Gaussian quadratic decay.
An exponential branch therefore needs bounded residuals on an invariant
domain, or an independently proved exponential-moment estimate.
The exact quadratic construction in Paper III uses $\kappa=0$.
Exponentiating an instantaneous residual and then taking an expectation
is different from exponentiating the accumulated path cost. Only the
latter, logarithmic risk-sensitive criterion produces its usual extra
quadratic value-gradient term after transformation.

\subsection{Dynamic programming and verification}

For $t<s<T$, conditioning at $s$ and using the Markov state gives
\begin{equation}\label{eq:dps-dpp}
 V(t,x)=\inf_u\mathbb E_{t,x}
 \left[\int_t^s\ell(r,X_r,u_r)\,dr+V(s,X_s)\right].
\end{equation}
Indeed, every continuation costs at least $V(s,X_s)$, which proves one
inequality after taking the initial infimum. Conversely paste an
$\epsilon$-optimal measurable continuation onto an arbitrary initial
control. Its conditional excess is at most $\epsilon$; take the initial
infimum and let $\epsilon\downarrow0$. Closure under pasting and the
measurable continuation assumption are the substantive information
conditions in this argument.

Define the dynamic-programming Hamiltonian by
\begin{equation}\label{eq:dps-dp-hamiltonian}
 h(t,x,u,p,P)=\ell(t,x,u)+b(t,x,u)\cdot p
       +\tfrac12\operatorname{tr}(\Sigma\Sigma^T(t,x)P).
\end{equation}
For a classical value, the short-time form of \eqref{eq:dps-dpp} and
It\^o's formula give
\begin{equation}\label{eq:dps-hjb}
 V_t+\inf_{u\in U}h(t,x,u,DV,D^2V)=0,\qquad V(T,x)=g(x).
\end{equation}
This step uses continuity and local moment control to pass from the
short-time expected generator to its value at $(t,x)$. When derivatives
are absent, a viscosity formulation replaces this classical equation;
the differentiations below are then not asserted.

\begin{proposition}[Verification and a quantitative policy bound]
\label{prop:dps-verification}
Let $W\in C^{1,2}$ have the growth and integrability needed for It\^o's
formula under every admissible control being compared. Suppose throughout
the domain
\begin{equation}\label{eq:dps-residual-assumptions}
 |W(T,x)-g(x)|\leq\epsilon_T,\qquad
 \left|W_t+\inf_u h(t,x,u,DW,D^2W)\right|\leq\epsilon.
\end{equation}
Suppose an admissible feedback $\widehat u$ has Hamiltonian excess at most
$\delta\geq0$ over that infimum. Then
\begin{equation}\label{eq:dps-policy-bound}
\begin{aligned}
 W-\epsilon_T-(T-t)\epsilon&\leq V
 \leq J(\widehat u)\leq W+\epsilon_T+(T-t)(\epsilon+\delta),\\
 0\leq J(\widehat u)-V&\leq
        2\epsilon_T+(T-t)(2\epsilon+\delta).
\end{aligned}
\end{equation}
All values in the first line start at $(t,x)$.
\end{proposition}
\begin{proof}
Writing $\mathcal L^u$ for the controlled generator, integration of
It\^o's formula gives the exact identity
\begin{equation}\label{eq:dps-ito-gap}
\begin{aligned}
 J(t,x;u)-W(t,x)
 ={}&\mathbb E_{t,x}[g(X_T)-W(T,X_T)]\\
 &+\mathbb E_{t,x}\int_t^T
           (W_t+\mathcal L^uW+\ell)(s,X_s)\,ds .
\end{aligned}
\end{equation}
The stochastic integral has zero mean under the stated integrability
assumption. For every control the integrand is at least $-\epsilon$.
For $\widehat u$ it is at most $\epsilon+\delta$. Apply the terminal
bound and take the infimum for the first inequality. Subtracting the
lower bound for $V$ from the upper bound for $J(\widehat u)$ gives the
second line. Exact zero residual, terminal error and selection error
prove optimality without assuming joint convexity of the state problem.
\end{proof}

A residual measured only on a mesh is not the uniform bound in
\eqref{eq:dps-residual-assumptions}. It needs an interpolation estimate
or an independent enclosure between nodes. A stopped computation also
needs its boundary discrepancy and exit contribution in
\eqref{eq:dps-ito-gap}. A small mean residual alone gives no such certificate.

\subsection{First variation and the stochastic adjoint}

Assume now a convex $U$, differentiable data with square-integrable
linearizations, and an optimal control $u_*$. For an admissible comparison
$v$, set $u^\varepsilon=u_*+\varepsilon(v-u_*)$. The state derivative
$\xi=\partial_\varepsilon X^\varepsilon|_0$ satisfies
\begin{equation}\label{eq:dps-linearized-state}
 d\xi=(b_x\xi+b_u(v-u_*))\,dt
             +\sum_{k=1}^r\Sigma_x^k\xi\,dW^k,
 \qquad\xi_t=0.
\end{equation}
Coefficients are evaluated on $(X_*,u_*)$, and $\Sigma^k$ is the $k$th
diffusion column. Define the minimization-convention adjoint Hamiltonian
\begin{equation}\label{eq:dps-smp-hamiltonian}
 \mathscr H(t,x,u,p,Z)=\ell(t,x,u)+p\cdot b(t,x,u)
                     +\sum_{k=1}^r Z^k\cdot\Sigma^k(t,x).
\end{equation}
For a well-posed square-integrable backward equation, take
\begin{equation}\label{eq:dps-adjoint}
 dp=-\left(\ell_x+b_x^Tp+
             \sum_k(\Sigma_x^k)^TZ^k\right)dt+Z\,dW,
 \qquad p_T=Dg(X_T).
\end{equation}
This is called a maximum principle historically, although our Hamiltonian
uses minimization signs throughout.

\begin{proposition}[Variational identity and conditional sufficiency]
\label{prop:dps-smp}
Under the preceding differentiability and integrability assumptions,
\begin{equation}\label{eq:dps-first-variation}
 DJ(u_*)[v-u_*]=\mathbb E\int_t^T
       (\ell_u+b_u^Tp)\cdot(v-u_*)\,ds\geq0.
\end{equation}
If, in addition, $g$ is convex, $\mathscr H(s,\cdot,\cdot,p_s,Z_s)$
is jointly convex in $(x,u)$ almost everywhere, and the candidate satisfies
the pointwise control variational inequality, it is globally optimal.
\end{proposition}
\begin{proof}
Differentiation under expectation gives
$DJ=\mathbb E[Dg(X_T)\cdot\xi_T+
\int(\ell_x\cdot\xi+\ell_u\cdot(v-u_*))ds]$.
The product rule for $p\cdot\xi$ gives drift
\begin{equation}\label{eq:dps-adjoint-cancellation}
 -\ell_x\cdot\xi+p\cdot b_u(v-u_*).
\end{equation}
The terms containing $b_x$ cancel. The quadratic covariation
$\sum_k Z^k\cdot\Sigma_x^k\xi$ cancels the corresponding adjoint
drift. Integrating and substituting gives
\eqref{eq:dps-first-variation}. Localized adapted choices of $v$ give
the pointwise normal-cone condition when admissible variations allow them.

For sufficiency compare any admissible $(X,u)$ with the candidate and
write $\Delta X=X-X_*$. Convexity of the terminal cost gives
$g(X_T)-g(X_{*,T})\geq p_T\cdot\Delta X_T$.
Apply the same product rule without linearizing the state difference.
Then
\begin{equation}\label{eq:dps-sufficiency-gap}
\begin{aligned}
 J(u)-J(u_*)&\geq\mathbb E\int_t^T
 \bigl[\mathscr H(X,u,p,Z)-\mathscr H(X_*,u_*,p,Z)\\
 &\hspace{25mm}
       -\mathscr H_x(X_*,u_*,p,Z)\cdot\Delta X\bigr]ds\\
 &\geq\mathbb E\int_t^T\mathscr H_u(X_*,u_*,p,Z)
                                      \cdot(u-u_*)\,ds\geq0.
\end{aligned}
\end{equation}
The second inequality uses joint convexity, not merely control convexity.
\end{proof}

\subsection{How the two Hamiltonian methods agree}

Suppose $V\in C^{1,3}$, the optimal selector is smooth and interior,
and the required derivatives, It\^o formula and adjoint uniqueness hold.
At an optimal trajectory define
\begin{equation}\label{eq:dps-identification}
 p_s=DV(s,X_s),\qquad Z_s=D^2V(s,X_s)\Sigma(s,X_s).
\end{equation}
Differentiate \eqref{eq:dps-hjb} in $x$. The derivative of the selector
vanishes by its first-order minimizing condition. Componentwise,
\begin{equation}\label{eq:dps-diffusion-derivative}
 \frac12\partial_{x_i}\operatorname{tr}(\Sigma\Sigma^TD^2V)
 =\frac12\operatorname{tr}(\Sigma\Sigma^T\partial_{x_i}D^2V)
   +\sum_k(\partial_{x_i}\Sigma^k)^TD^2V\Sigma^k.
\end{equation}
It\^o's formula for $DV(s,X_s)$ now yields precisely
\eqref{eq:dps-adjoint}, including the state-dependent diffusion term.
The terminal condition follows from $V(T)=g$. Uniqueness identifies the
two adjoints. A value martingale has coefficient $\Sigma^TDV$, which is
an $r$-vector; the adjoint martingale has coefficient $D^2V\Sigma$, which
is a $d\times r$ matrix. They are distinct objects.

Substitution of \eqref{eq:dps-identification} does not make $h$ and
$\mathscr H$ identical: the trace contribution to $\mathscr H$ is
$\operatorname{tr}(\Sigma\Sigma^TD^2V)$, while that of $h$ has a factor
$1/2$. For control-independent diffusion these terms do not affect their
common control minimizer. Adjoint differentiation holds $p,Z$ fixed;
it must not differentiate the substituted identity as if $Z$ were an
independent state function inside $\mathscr H_x$.

\subsection{A control-dependent noise counterexample}

If $\Sigma$ depends on the control, first-order convex variations add
$\sum_k(\Sigma_u^k)^TZ^k$ to \eqref{eq:dps-first-variation}. For
nonconvex control sets, spike variations also require a second adjoint
\cite{Peng1990}. The following scalar example shows why this matters.
Let $X_0=0$, $dX=u\,dW$, $U=\{0,1\}$, terminal cost $X_T^2/2$,
and running cost $-c u^2$, where $0<c<1/2$. It\^o isometry gives
\begin{equation}\label{eq:dps-noise-counterexample}
 J(u)=(1/2-c)\mathbb E\int_0^T u_s^2\,ds\geq0.
\end{equation}
The optimum is $u_*=0$. On that trajectory $p=Z=0$, so the first-adjoint
Hamiltonian is $-cu^2$, whose global minimizer is instead $u=1$.
The missing second-adjoint correction is $\tfrac12u^2$; its addition
recovers the positive coefficient $1/2-c$. Equivalently the HJB trace
already contains this term. Thus globally minimizing only the first
adjoint Hamiltonian would select the wrong control.

Changing diffusion can also change quadratic variation and make path
laws singular. The drift-only Girsanov relative-entropy formula cannot be
extended to arbitrary diffusion controls without a separate equivalence
argument. The cost-mobility example in Paper III keeps its diffusion fixed.

\subsection{Self-consistent laws and the missing density derivative}

The joint score depends on the actual law. Replacing that law by an
external curve changes the optimization problem. An exact finite
alternative uses a controlled $n$-state Markov chain with population law
$p$, row generator $Q(p,u)$ and forward velocity
\begin{equation}\label{eq:dps-law-dynamics}
 \dot p=F(p,u):=Q(p,u)^Tp,\qquad
 L(p,u)=\sum_{i=1}^n p_i\ell_i(p,u).
\end{equation}
Here $u$ denotes the complete vector of transition controls, selected as a
function of time and the population law. Off-diagonal rates are nonnegative,
row sums vanish, and exit rates are bounded by $\Lambda$.
For positive initial probabilities,
$\dot p_i\geq-\Lambda p_i$ implies
$p_i(t)\geq p_i(0)e^{-\Lambda t}$. Thus logarithmic scores and their
derivatives remain defined on each finite horizon.

With terminal law cost $G(p)$, the value $\mathcal W(t,p)$ obeys, under
the corresponding deterministic dynamic-programming hypotheses,
\begin{equation}\label{eq:dps-law-bellman}
 \mathcal W_t+\inf_u\{L(p,u)+D_p\mathcal W\cdot F(p,u)\}=0,
 \qquad\mathcal W(T,p)=G(p).
\end{equation}
The simplex has only $n-1$ independent coordinates. Ambient derivatives
below mean a smooth extension; adding a multiple of the all-ones vector
to a covector has no effect on a tangent velocity. Define
$\mathscr K=L+\lambda\cdot F$. The adjoint equation and control
condition are
\begin{equation}\label{eq:dps-law-adjoint}
 \dot\lambda=-L_p-(D_pF)^T\lambda,\quad
 \lambda_T=D_pG,\quad
 \mathscr K_u\cdot(v-u_*)\geq0.
\end{equation}
The full cost derivative is
\begin{equation}\label{eq:dps-law-cost-gradient}
 \partial_{p_j}L=\ell_j+\sum_i p_i\partial_{p_j}\ell_i,
 \qquad
 D_pF[\eta]=Q^T\eta+(D_pQ[\eta])^Tp.
\end{equation}
The second term in $\partial_{p_j}L$ includes the score derivative,
the metric derivative and every declared density-dependent cross block.
It is absent in an optimization for a single agent against a frozen
population. Omitting it therefore changes the objective's first variation.

The deterministic product rule for $\lambda\cdot\delta p$ proves
\eqref{eq:dps-law-adjoint} exactly as above, without a martingale term
because this population law has no common noise. A smooth interior
minimizer gives $\lambda=D_p\mathcal W$ by differentiating
\eqref{eq:dps-law-bellman}. Convexity of the joint Hamiltonian and terminal
cost supplies a sufficient condition; in its absence these adjoint
conditions are necessary only. A Bellman residual bound supplies the
alternative verification route. Common noise would make the conditional
law stochastic and require a different lifted generator.

\subsection{A nonlinear population calculation with the full score}

Take three cyclically indexed states, $p(0)=(.25,.35,.40)$,
$\pi=(.2,.3,.5)$, $T=1.2$, and $|u_i|\leq.4$. Set the forward and
backward cyclic rates to $1+.1p_i+.2u_i$ and $.6$, respectively, and
choose the diagonal rates so that each row sums to zero. The largest
exit rate is at most $1.78$. Use
\begin{equation}\label{eq:dps-law-numerical-model}
\begin{aligned}
 s_i&=\log(p_i/\pi_i)-\log(p_{i-1}/\pi_{i-1}),\quad
 R_i=(.3(i-2),u_i,s_i)^T,\\
 H_i&=\begin{pmatrix}
 1+.2p_i&.05&.1\\ .05&1.5&.08\\ .1&.08&1+.1p_i
 \end{pmatrix},\quad
 L=\sum_i p_i\varphi_{.12}(R_i^TH_iR_i),\\
 G(p)&=.1\sum_i p_i\log(p_i/\pi_i).
\end{aligned}
\end{equation}
Strict diagonal dominance with positive diagonal entries proves
$H_i\succ0$. Positivity of the law on the finite horizon bounds the
logarithms, and the compact control box then bounds the exponential cost.
All coefficients and data are dimensionless synthetic inputs.

The numerical control class has six equal time intervals and three
constant controls on each interval. Forward probability integration and
backward adjoint integration give the exact derivative of this
18-parameter continuous-time objective, up to ODE error. Eight centered
directional finite differences agree with the adjoint gradient to
$1.02\times10^{-11}$ absolute error. At the initial law and zero control,
the directional derivative in direction $(1,-1,0)$ is $0.16412989$;
retaining only the outer probability weights gives $0.06785744$.
The difference is the density response of the running cost.

A bounded quasi-Newton iteration lowers the cost from $0.11503781$ at
zero control to $0.11286338$. Its projected-gradient infinity norm is
$3.40\times10^{-10}$. Normalization error on 121 retained times is
$4.45\times10^{-16}$, and the smallest retained probability is $.25$.
These facts identify a stationary numerical candidate in the stated
piecewise-constant class. They do not prove a global minimum of this
nonlinear law-control problem or of the larger adapted-control class.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{law_control_selection.pdf}
\caption{A dimensionless self-consistent three-state calculation. The
probability law evolves with the selected transition controls, while its
logarithmic score enters the same running cost. The plotted policy is a
stationary candidate in a finite control class; the independent quadratic
construction in Paper III supplies the global verification example.}
\label{fig:dps-law-control}
\end{figure}

\subsection{Continuous symmetries and a stochastic Noether identity}

A continuous symmetry compares nearby states without changing the
running dynamics or its cost. In deterministic mechanics its associated
charge may be constant along a trajectory. In a stochastic control
problem the corresponding statement is generally a local-martingale
identity. This distinction is established in the stochastic Noether
literature; contact symmetries of the Bellman equation provide a broader
formulation \cite{DeVecchi2021}. The following direct calculation is a
restricted version adapted to the common residual and its adjoint.

Let $\mathsf A,\mathsf B,\mathsf R$ be constant skew-symmetric matrices
acting respectively on state, control and Brownian coordinates.
Assume that $e^{\varepsilon\mathsf B}U=U$ and that the state domain,
admissible variations and noise law respect the stated transformations.
The diffusion remains control independent. At each time require
\begin{equation}\label{eq:dps-noether-equivariance}
\begin{gathered}
 b(t,e^{\varepsilon\mathsf A}x,e^{\varepsilon\mathsf B}u)
   =e^{\varepsilon\mathsf A}b(t,x,u), \quad \Sigma(t,e^{\varepsilon\mathsf A}x)
   =e^{\varepsilon\mathsf A}\Sigma(t,x)e^{-\varepsilon\mathsf R}, \\
 \ell(t,e^{\varepsilon\mathsf A}x,e^{\varepsilon\mathsf B}u)
   =\ell(t,x,u).
\end{gathered}
\end{equation}
The Brownian rotation is essential for an isotropic additive diffusion:
the coefficient matrix need not be unchanged with its noise columns
held fixed, although the diffusion law is rotation covariant.

\begin{theorem}[Adjoint symmetry balance]\label{thm:dps-noether}
Suppose the differentiability and adjoint assumptions above hold.
Suppose the optimal control satisfies first-order stationarity along
every admissible two-sided symmetry orbit. Assume either
$\mathsf R=0$, or the smooth Bellman identification
$Z=D^2V\Sigma$ holds. Then
\begin{equation}\label{eq:dps-noether-charge}
 \mathcal C_t=p_t^T\mathsf A X_t,\qquad
 d\mathcal C_t=\mathcal N_t\cdot dW_t,\qquad
 \mathcal N_t=Z_t^T\mathsf A X_t+\Sigma_t^T\mathsf A^Tp_t.
\end{equation}
Thus $\mathcal C$ is a local martingale. If
$\mathbb E|\mathcal C_0|<\infty$ and
$\mathbb E\int_0^T|\mathcal N_t|^2dt<\infty$, it is a true martingale
and $\mathbb E\mathcal C_t=\mathbb E\mathcal C_0$.
If $\mathcal C_0$ is also square integrable, then
\begin{equation}\label{eq:dps-noether-fluctuation}
 \mathbb E(\mathcal C_t-\mathcal C_0)^2
       =\mathbb E\int_0^t|\mathcal N_s|^2ds .
\end{equation}
\end{theorem}
\begin{proof}
Differentiating \eqref{eq:dps-noether-equivariance} at zero gives
\begin{equation}\label{eq:dps-noether-infinitesimal}
b_x\mathsf Ax+b_u\mathsf Bu=\mathsf Ab, \qquad \Sigma_x[\mathsf Ax]=\mathsf A\Sigma-\Sigma\mathsf R, \qquad \ell_x\cdot\mathsf Ax+\ell_u\cdot\mathsf Bu=0 .
\end{equation}
Use the It\^o product rule on $p^T\mathsf A X$. In addition to the
two drift terms it contains the quadratic covariation
$\operatorname{tr}(Z^T\mathsf A\Sigma)dt$. Substitution of the
adjoint gives the drift
\begin{equation}\label{eq:dps-noether-drift-calculation}
\begin{aligned}
 &p\cdot(\mathsf Ab-b_x\mathsf Ax)
 +\operatorname{tr}\{Z^T(\mathsf A\Sigma-\Sigma_x[\mathsf Ax])\}
 -\ell_x\cdot\mathsf Ax\\
 &\hspace{12mm}
 =\mathscr H_u\cdot\mathsf Bu+
                     \operatorname{tr}(Z^T\Sigma\mathsf R).
\end{aligned}
\end{equation}
The first term vanishes by stationarity along the two-sided orbit;
this needs only feasible orbit variations, not an unconstrained control.
The second vanishes if $\mathsf R=0$. Otherwise
$Z^T\Sigma=\Sigma^TD^2V\Sigma$ is symmetric and $\mathsf R$ is
skew-symmetric, so their trace product is zero. The remaining stochastic
coefficient is $\mathcal N$. Localization proves the local-martingale
statement, and the stated integrability removes the localization.
It\^o isometry proves \eqref{eq:dps-noether-fluctuation}.
\end{proof}

The balance also identifies what breaks the symmetry. Without imposing
\eqref{eq:dps-noether-equivariance}, define
\begin{equation}\label{eq:dps-symmetry-defects}
\begin{gathered}
 \delta b=\mathsf Ab-b_x\mathsf Ax-b_u\mathsf Bu, \quad \delta\Sigma=\mathsf A\Sigma-\Sigma_x[\mathsf Ax]-\Sigma\mathsf R, \\
 \delta\ell=\ell_x\cdot\mathsf Ax+\ell_u\cdot\mathsf Bu, \quad \mathcal B=p\cdot\delta b+\operatorname{tr}(Z^T\delta\Sigma)-\delta\ell .
\end{gathered}
\end{equation}
When the orbit stationarity and trace cancellation still apply, the
same calculation gives
\begin{equation}\label{eq:dps-symmetry-breaking-balance}
 d\mathcal C_t=\mathcal B_tdt+\mathcal N_t\cdot dW_t,\qquad
 \mathbb E\mathcal C_t-\mathbb E\mathcal C_0
                    =\mathbb E\int_0^t\mathcal B_sds .
\end{equation}
The expectation formula assumes integrable drift and a true martingale.
Without Bellman identification the additional trace in
\eqref{eq:dps-noether-drift-calculation} must be retained.

For the common residual, let $\mathcal D$ denote differentiation along
$(\mathsf Ax,\mathsf Bu)$ at fixed time. Then, including the metric
response,
\begin{equation}\label{eq:dps-noether-common-defect}
 \delta\ell=\frac{e^{\kappa q}}4
       \{2(\mathcal DR)^THR+R^T(\mathcal DH)R\}.
\end{equation}
Here $R$ is the residual vector, distinct from the Brownian generator
$\mathsf R$. A sufficient exact symmetry is an invertible residual
representation $T_\varepsilon$ with
$R(e^{\varepsilon\mathsf A}x,e^{\varepsilon\mathsf B}u)=T_\varepsilon R(x,u)$
and
$H(e^{\varepsilon\mathsf A}x,e^{\varepsilon\mathsf B}u)
=T_\varepsilon^{-T}H(x,u)T_\varepsilon^{-1}$.
Thus an exponential outer cost preserves every exact symmetry of $q$.
A nonzero $\kappa$ does not alone produce symmetry breaking, radiation,
or a time arrow. For a law-dependent cost, the probability law and
reference data must transform as well; freezing them can explicitly
break the purported symmetry. The theorem applies directly to a genuine
finite Markov augmentation, not to a state equation that has silently
omitted its law dependence.

\subsection{What symmetry can actually fix about common weights}

The symmetry requirement can constrain a residual metric, but only when
the physical representation of the symmetry is independently specified.
For a constant quadratic metric and a linear residual generator
$\mathsf S$, invariance of $q=R^THR$ for every residual is equivalent to
\begin{equation}\label{eq:dps-invariant-residual-metric}
 \mathsf S^TH+H\mathsf S=0 .
\end{equation}
Indeed differentiation gives
$\mathcal Dq=R^T(\mathsf S^TH+H\mathsf S)R$; the symmetric matrix
in parentheses is zero if and only if its quadratic form vanishes for
every $R$. For two dimensionally normalized residual coordinates with
a prescribed rotation
$\mathsf S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
write $H=\left(\begin{smallmatrix}a&c\\c&b\end{smallmatrix}\right)$.
Then
\begin{equation}\label{eq:dps-equal-weight-condition}
 \mathsf S^TH+H\mathsf S=
 \begin{pmatrix}2c&b-a\\b-a&-2c\end{pmatrix}.
\end{equation}
The symmetry therefore requires $c=0$ and $a=b>0$.
It fixes the ratio of the two weights, but leaves their common
normalization free. For a field-dependent metric the corresponding
condition includes $\mathcal DH$; the constant-matrix calculation
applies also at a symmetry-fixed background with the stated linear
residual representation.

More generally invariant quadratic forms can retain independent
coefficients on inequivalent representation sectors. Repeated equivalent
representations can admit cross terms in their multiplicity space.
It would therefore be circular to declare an unmotivated rotation mixing
gravity and gauge residuals solely to force their coefficients to agree.
One must first derive or independently specify that symmetry of the
mother data, with compatible units, constraints, observable maps and
reference measure.

This calculation identifies a concrete route to reducing assumptions:
an independently established residual symmetry restricts metric
coefficients; the common optimal dynamics then propagates that
restriction to responses. It also identifies the remaining obstacle:
symmetry of an assigned cost is not evidence that the physical
configurations possess the assigned symmetry. The free normalization
and all invariant coefficients not fixed by the representation still
need selection or independent calibration.

\subsection{When a symmetry charge is nontrivial}

The adjoint $p$ is a cost gradient. It becomes mechanical momentum only
after an independent physical identification of the action, units,
kinematics and observable map. In addition, an invariant terminal cost
can make the preceding charge trivial. If the terminal cost, boundary
data and full admissible family are invariant under the state symmetry,
transforming every admissible policy in both directions gives
$V(t,e^{\varepsilon\mathsf A}x)=V(t,x)$. Consequently
\begin{equation}\label{eq:dps-trivial-symmetric-charge}
 DV(t,x)\cdot\mathsf Ax=0 .
\end{equation}
In the smooth Bellman branch $\mathcal C$ then vanishes identically.
This is a substantive distinction from assigning arbitrary independent
mechanical initial momenta. A running symmetry with a terminal target
that breaks it can instead have a nonzero martingale charge.

For an explicit example let $d=2$, $H_0=hI$, $M=mI$, $Q=q_0I$,
and $\Sigma=\sqrt{2\theta m}I$ in the quadratic realization of Paper III.
Use $\mathsf A=\mathsf B=\mathsf R=
\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
Let the terminal Hessian $F_T$ be symmetric and anisotropic. The
optimal adjoint is $p=P(t)X$, with
\begin{equation}\label{eq:dps-noether-quadratic}
 \dot P=-q_0I+2mhP+mP^2,\qquad
 \mathcal C=X^TP\mathsf AX,\qquad
 \mathcal N=\sqrt{2\theta m}(P\mathsf A-\mathsf AP)X.
\end{equation}
Writing $S=\mathbb E(XX^T)$,
\begin{equation}\label{eq:dps-noether-moment-test}
 \dot S=-m(hI+P)S-S\,m(hI+P)+2\theta mI,\qquad
 \mathbb E\mathcal C=\operatorname{tr}(P\mathsf AS).
\end{equation}
Differentiate the last trace and use both equations. The $h$ terms
cancel; the $P^2$ terms reduce to the trace of $P\mathsf AP$ against
the symmetric $S$; the remaining terms contain $\mathsf A$ times a
symmetric matrix. Each trace vanishes because $\mathsf A$ is skew.
This verifies mean conservation independently of the adjoint product
rule. For isotropic $F_T$, $P$ is scalar and the charge and its noise
coefficient both vanish.

Finally the Bellman equation gives a different martingale:
\begin{equation}\label{eq:dps-value-cost-martingale}
 V(t,X_t)+\int_0^t\ell(s,X_s,u_{*,s})ds
 =V(0,X_0)+\int_0^t(\Sigma^TDV)(s,X_s)\cdot dW_s .
\end{equation}
For other admissible policies the left side is a submartingale under
the verification assumptions. In a stationary ergodic problem, replace
$V$ by the value corrector and $\ell$ by $\ell-\lambda$.
This is a conditional cost balance, not an identification of cost
with physical energy. Autonomous data do not by themselves impose
time-reversal symmetry or conservation of the subsystem's energy.

\subsection{The zero-diffusion limit and classical Noether conservation}

Classical conservation is recovered in two logically separate steps:
first the martingale fluctuations must vanish, and then the deterministic
control problem must be identified with a classical variational problem.
Neither step follows solely from writing a small diffusion coefficient.

For a family $\Sigma_\varepsilon=\sqrt{\varepsilon}\Sigma_0$,
suppose the symmetry hypotheses hold for each $\varepsilon>0$.
The symmetry charge satisfies
$\mathcal C^\varepsilon_t-\mathcal C^\varepsilon_0
=\int_0^t\mathcal N^\varepsilon_s\cdot dW_s$.
If
\begin{equation}\label{eq:dps-zero-noise-assumption}
 \mathbb E\int_0^T|\mathcal N^\varepsilon_s|^2ds\longrightarrow0,
\end{equation}
Doob's inequality gives the quantitative statement
\begin{equation}\label{eq:dps-zero-noise-conservation}
 \mathbb E\sup_{t\leq T}
 |\mathcal C^\varepsilon_t-\mathcal C^\varepsilon_0|^2
 \leq4\mathbb E\int_0^T|\mathcal N^\varepsilon_s|^2ds
 \longrightarrow0.
\end{equation}
Suppose also that the charges and initial charges converge to those of
a well-defined deterministic limiting extremal. Its charge is then
constant in time. In a smooth Bellman family,
\begin{equation}\label{eq:dps-zero-noise-coefficient}
 \mathcal N^\varepsilon
 =\sqrt{\varepsilon}\,\Sigma_0^T
 \{D^2V_\varepsilon\,\mathsf AX^\varepsilon
                         +\mathsf A^TDV_\varepsilon\}.
\end{equation}
A uniform bound on the expected time integral of the squared expression
after $\sqrt{\varepsilon}$ proves an $O(\varepsilon)$ bound in
\eqref{eq:dps-zero-noise-conservation}. If value derivatives develop
boundary layers or shocks, this uniform estimate must be established
rather than assumed. Small noise alone is not a bound on a value Hessian.

To identify the classical mechanical limit, choose deterministic
kinematics $\dot q=u$ and running cost $L(q,u,t)$. Assume a smooth
unconstrained minimizing extremal with a regular velocity Legendre map;
strict convexity and appropriate growth of $L$ in $u$ are sufficient
local conditions for the minimizing selector. The control Hamiltonian,
stationarity and adjoint equation become
\begin{equation}\label{eq:dps-classical-limit-adjoint}
 \mathscr H=L(q,u,t)+p\cdot u,\qquad
 L_u+p=0,\qquad \dot p=-L_q .
\end{equation}
Consequently
\begin{equation}\label{eq:dps-classical-limit-el}
 P_{\rm mech}=L_u=-p,\qquad
 \frac{d}{dt}L_u=L_q .
\end{equation}
This is the Euler--Lagrange equation. The minus sign between mechanical
momentum and the minimization-convention costate is essential.
For a spatial symmetry $\delta q=\mathsf Aq$,
$\delta u=\mathsf Au$, invariance gives
$L_q\cdot\mathsf Aq+L_u\cdot\mathsf Au=0$. Direct differentiation yields
\begin{equation}\label{eq:dps-classical-noether}
 \frac{d}{dt}(P_{\rm mech}\cdot\mathsf Aq)
 =L_q\cdot\mathsf Aq+L_u\cdot\mathsf Au=0.
\end{equation}
The classical charge is the negative of the costate charge above.
The same product rule treats translations, whose infinitesimal generator
is constant rather than $\mathsf Aq$.

Time translation is a separate symmetry. Along a regular extremal define
$E=P_{\rm mech}\cdot u-L$. Then
\begin{equation}\label{eq:dps-classical-energy}
 \dot E=(\dot P_{\rm mech}-L_q)\cdot u-\partial_tL
       =-\partial_tL .
\end{equation}
For an autonomous mechanical Lagrangian, $E$ is conserved. This
derivation recovers classical Noether energy conservation on the
identified mechanical branch; the finite-horizon value-cost martingale
is not itself that energy. A minimum-action control formulation describes
minimizing extremals in its admissible class. General stationary
classical actions may also have saddle extremals and require their own
variational treatment.

There is a simple counterexample to the unrestricted implication.
For $dX^\varepsilon=-\gamma X^\varepsilon dt+
\sqrt{2\varepsilon}\,dW$, the zero-noise limit is
$\dot x=-\gamma x$. Its natural quadratic energy obeys
$d(x^2/2)/dt=-\gamma x^2$. Friction survives when the diffusion vanishes.
Thus this framework contains a classical Noether branch under the
stated mechanical identification and limiting estimates, while also
containing deterministic dissipative branches.

\subsection{The physical content of a common selection mechanism}

These constructions make control selection precise. They do not assign
unprovided curvature weights, choose a gauge group, or identify a fluid
projection. Nor does adding an equation residual to a loss independently
derive that equation. Low-energy field recovery still uses the matched
action and compatibility conditions already stated in the main text.

A useful finite realization must instead fix the same coefficients before
computing feedback, invariant statistics and responses. Paper III supplies
such a coupled quadratic example: its Bellman and adjoint equations select
one feedback, and that feedback determines one effective Hessian, invariant
Gaussian law and relaxation generator. A restricted common weight then
relates two independently defined observation channels. Paper II
differentiates the optimized cost with respect to genuine package inputs;
Paper IV treats supplied quantum measurement dynamics; Paper V propagates
calibration and control errors without refitting the target. Their shared
role is to turn the physical selection proposal into explicit consequences
of a declared model, with the remaining physical inputs visible.

\section{Smooth stochastic symmetries and constrained physical realization}
\label{app:ssc-smooth-symmetry}

A symmetry statement becomes useful only after the state, the random
forcing, the admissible controls and the measured quantity have been
specified. This appendix extends the linear calculation in
Theorem~\ref{thm:dps-noether} to smooth changes of state. It also makes
explicit the conditions needed to interpret the resulting balance in a
physical model. Stochastic Noether results associated with Bellman
equations predate the present programme
\cite{vanCasteren2003,DeVecchi2021}. The results below give direct
adjoint calculations for the regulated common cost; they do not assert
priority for the general correspondence between symmetry and martingales.

\subsection{From an assigned energy to a compatible generator}

Fix a finite-dimensional coordinate domain, a strictly positive reference
density $w$, a smooth energy $E$, a temperature parameter $\theta>0$,
and a symmetric positive mobility $M$. Assume the following integrals
exist and that boundary terms vanish, for example on a compact manifold
without boundary in compatible coordinate charts. With respect to
coordinate volume $dx$, set
\begin{equation}\label{eq:ssc-gibbs-generator}
\begin{aligned}
 \pi(x)&=Z^{-1}w(x)e^{-E(x)/\theta},\qquad
 Z=\int w e^{-E/\theta}\,dx,\\
 Lf&=\theta\pi^{-1}\partial_i(\pi M_{ij}\partial_jf)
                                      +j\cdot\nabla f,\qquad
 \nabla\cdot(\pi j)=0.
\end{aligned}
\end{equation}
Repeated coordinate indices are summed. Expanding the derivative gives
diffusion covariance $2\theta M$ and drift
\begin{equation}\label{eq:ssc-drift-dictionary}
 b=-M\nabla E+\theta\operatorname{div}M
                  +\theta M\nabla\log w+j.
\end{equation}
Integration by parts proves $\int Lf\,\pi dx=0$. The symmetric part
satisfies $\int fL_{\rm sym}g\,\pi dx
=-\theta\int\nabla f^TM\nabla g\,\pi dx$.
Consequently, for a sufficiently regular density $\rho$ solving
$\partial_t\rho=L^*\rho$,
\begin{equation}\label{eq:ssc-entropy-balance}
 \frac{d}{dt}\left[\theta\int\rho\log(\rho/\pi)dx\right]
 =-\theta^2\int\rho\,
       \nabla\log(\rho/\pi)^TM\nabla\log(\rho/\pi)dx.
\end{equation}
For the $j$ term, write $\rho=f\pi$ and integrate
$\pi j\cdot\nabla f$; it vanishes by the displayed divergence condition.
This constructs a compatible dynamics once $E,M,w,j$ are supplied.
It does not select $M$ or $j$ uniquely from $E$. In particular, a
stationary circulation can coexist with zero free-energy derivative.
Its path irreversibility requires the separately specified time reversal.

For a drift perturbation $v=Gu$ in the range of $M$, identical initial
laws and an applicable Girsanov theorem give
\begin{equation}\label{eq:ssc-kl-normalization}
 D_{\rm KL}(\mathbb P^u\Vert\mathbb P^0)
 =\frac1{4\theta}\mathbb E^u\int_0^T v^TM^\dagger v\,dt.
\end{equation}
Indeed the minimal noise shift has squared norm
$v^T(2\theta M)^\dagger v$, and the logarithmic likelihood has mean
one half its time integral. This requires an actual martingale density,
absolute continuity and finite expected energy; different initial laws
add their relative entropy. A joint residual cost with other channels
or nonlinear outer penalty is not, in general, this KL divergence.

\subsection{Units, physical time and constraint preservation}

Let $X=D\bar X$, $t=\tau\bar t$, where $D$ is an invertible diagonal
matrix of state units and $\tau>0$ a measured time unit. Brownian scaling
gives
\begin{equation}\label{eq:ssc-time-units}
 d\bar X=\tau D^{-1}b(D\bar X,u)\,d\bar t
             +\sqrt\tau D^{-1}\Sigma(D\bar X)\,d\bar W.
\end{equation}
Both drift and noise must be calibrated. A rate per unit auxiliary
simulation time is divided by $\tau$ to become a physical rate. If
$\ell$ has units of cost per time, $p=DV$ has units of cost per state;
a momentum interpretation needs a separate action and kinematic map.

Suppose constraints define a regular embedded manifold
$\mathcal M=\{x:C_a(x)=0\}$. For a locally well-posed It\^o equation
with smooth coefficients, its invariance requires
\begin{equation}\label{eq:ssc-constraints}
 DC_a\Sigma=0,\qquad
 DC_ab+\tfrac12\operatorname{tr}(\Sigma\Sigma^TD^2C_a)=0
                                      \quad\hbox{on }\mathcal M.
\end{equation}
These are sufficient locally under the regular-manifold hypotheses.
To see this, write the equation in Stratonovich form. The noise vectors
are tangent. Differentiating $DC_a\Sigma_k=0$ along $\Sigma_k$ shows
that the second condition is exactly tangency of the Stratonovich drift.
Local uniqueness then preserves the manifold, up to explosion or chart
exit. A nonexplosion argument extends this conclusion globally.

For example, on the unit sphere in $\mathbb R^d$ let
$P_x=I-xx^T$ on the sphere and choose
\begin{equation}\label{eq:ssc-sphere}
 dX=-\theta(d-1)X\,dt+\sqrt{2\theta}P_X\,dW.
\end{equation}
For $C=|x|^2-1$, the noise in $dC$ is zero and its drift is
$-2\theta(d-1)+2\theta\operatorname{tr}P_x=0$.
Omitting the inward drift would violate the constraint. This is a
finite example of why projecting noise alone is insufficient.

\subsection{A smooth adjoint symmetry theorem}

Consider $dX=b(t,X,u)dt+\Sigma(t,X)dW$ with running cost $\ell$,
terminal cost $g$, and control-independent noise. Use the same
minimization adjoint as in Appendix~\ref{app:dps-common-control}:
\begin{equation}\label{eq:ssc-adjoint}
 \mathscr H=\ell+p\cdot b+\operatorname{tr}(Z^T\Sigma),\qquad
 dp=-\mathscr H_xdt+Z\,dW,\qquad p_T=Dg(X_T).
\end{equation}
All coefficients in the following identities are evaluated along the
extremal. Assume local differentiability sufficient for these equations,
a field $\xi\in C^{1,2}$, and the integrability needed after localization.
More explicitly, $b$ and $\ell$ have continuous first state and control
derivatives, $\Sigma$ has continuous first state derivatives, the state
and adjoint are well-defined continuous semimartingales up to the chosen
horizon, and all product-rule coefficients are locally integrable.
For $d$ state and $m$ noise coordinates, $p\in\mathbb R^d$ and
$Z\in\mathbb R^{d\times m}$. In $\mathscr H_x$ the adjoint variables
are held fixed. These hypotheses permit localization of every calculation;
the later moment conditions specify when localization can be removed.
Write $a=\Sigma\Sigma^T$. A control-orbit generator is denoted by
$\zeta(t,x,u)$ and a constant skew Brownian generator by $\Omega$.
Define the defects
\begin{equation}\label{eq:ssc-defects}
\begin{gathered}
 \Delta b=\partial_t\xi+D\xi b+\tfrac12 a:D^2\xi
                                      -b_x\xi-b_u\zeta, \quad \Delta\Sigma=D\xi\Sigma-\Sigma_x[\xi]-\Sigma\Omega, \\
 \Delta\ell=\ell_x\cdot\xi+\ell_u\cdot\zeta.
\end{gathered}
\end{equation}
The contraction $a:D^2\xi$ is componentwise. The $a:D^2\xi/2$
term is necessary even for a deterministic change of stochastic state
coordinates.

\begin{theorem}[Smooth adjoint symmetry balance]
\label{thm:ssc-smooth-noether}
Under the preceding hypotheses, let $Q=p\cdot\xi(t,X)$. Then
\begin{equation}\label{eq:ssc-general-balance}
\begin{gathered}
 dQ={}\{\mathscr H_u\cdot\zeta
       +\operatorname{tr}(Z^T\Sigma\Omega)+B\}\,dt+N\cdot dW, \\
 B={}p\cdot\Delta b+\operatorname{tr}(Z^T\Delta\Sigma)-\Delta\ell, \quad N={}Z^T\xi+\Sigma^T(D\xi)^Tp.
\end{gathered}
\end{equation}
If the control orbit is two-sided feasible and stationary, its first
term vanishes. If also $\Omega=0$ or $Z=D^2V\Sigma$ for a smooth
Bellman value, the trace term vanishes. Under both cancellations and
exact symmetry $B=0$, $Q$ is a local martingale. If $Q_0$ is integrable
and $\mathbb E\int_0^T|N|^2dt<\infty$, it is a true martingale.
\end{theorem}
\begin{proof}
It\^o's formula first yields
\begin{equation}\label{eq:ssc-xi-ito}
 d\xi=(\partial_t\xi+D\xi b+\tfrac12 a:D^2\xi)dt
                                                  +D\xi\Sigma dW.
\end{equation}
In $d(p\cdot\xi)$ the covariation is
$\operatorname{tr}(Z^TD\xi\Sigma)dt$. Substituting the adjoint,
the drift is therefore
\begin{equation}\label{eq:ssc-product-expanded}
 p\cdot(\partial_t\xi+D\xi b+\tfrac12a:D^2\xi-b_x\xi)
 +\operatorname{tr}\{Z^T(D\xi\Sigma-\Sigma_x[\xi])\}
 -\ell_x\cdot\xi.
\end{equation}
Insert the three defect definitions. The control terms combine to
$(\ell_u+b_u^Tp)\cdot\zeta=\mathscr H_u\cdot\zeta$.
The two stochastic product terms give $N$. Feasible orbit stationarity
removes the first drift. For Bellman identification,
$Z^T\Sigma=\Sigma^TD^2V\Sigma$ is symmetric, and its trace against
$\Omega$ is zero. Square integrability of the stochastic integral then
upgrades the localized identity to the asserted martingale identity.
\end{proof}

The exact infinitesimal conditions arise from genuine It\^o symmetries.
If $T_\varepsilon(t,x)$ is the state transformation, $S_\varepsilon$
the control transformation and $O_\varepsilon=e^{\varepsilon\Omega}$,
the drift transformation must read
\begin{equation}\label{eq:ssc-finite-symmetry}
b(t,T_\varepsilon,S_\varepsilon u)
 =\partial_tT_\varepsilon+DT_\varepsilon b
                              +\tfrac12a:D^2T_\varepsilon, \qquad \Sigma(t,T_\varepsilon)=DT_\varepsilon\Sigma O_\varepsilon^{-1}.
\end{equation}
Differentiate at zero and impose cost invariance to obtain zero defects.
The transformed domain, boundary and admissible information must also
be compatible. These are state symmetries at fixed physical time; a
theorem for time transformations or spacetime diffeomorphisms requires
its own extended-state and boundary construction.

\subsection{Fluctuations, leakage and several charges}

For charges $Q^r$ satisfying the canceled balance, put
$M^r_t=Q^r_t-Q^r_0-\int_0^tB^r_sds$. If their noises are square
integrable, It\^o isometry gives
\begin{equation}\label{eq:ssc-covariance}
 \mathbb E[M^r_tM^s_t]
 =\mathbb E\int_0^t N^r_v\cdot N^s_v\,dv.
\end{equation}
This is the covariance of the compensated increments, not the variance
of an uncompensated charge with a random drift. Moreover,
\begin{equation}\label{eq:ssc-leakage-bound}
 |\mathbb E(Q_t-Q_0)|\leq
 \sqrt t\left(\mathbb E\int_0^t|B_s|^2ds\right)^{1/2}.
\end{equation}
For a bounded stopping time, the same true-martingale assumptions permit
optional stopping of $M$. Local martingales without uniform
integrability need not conserve their means.

For $q=R^THR$ and $\ell=\varphi_\kappa(q)$, the cost defect is
\begin{equation}\label{eq:ssc-full-cost-defect}
 \Delta\ell=\frac{e^{\kappa q}}4
       \{2(\mathcal DR)^THR+R^T(\mathcal DH)R\},\qquad
 \mathcal D=\xi\cdot\partial_x+\zeta\cdot\partial_u.
\end{equation}
If $\mathcal DR=SR$, exact invariance for all residuals requires
$\mathcal DH+S^TH+HS=0$. This includes field-dependent cross blocks.
The probability law must be transformed too whenever it enters $R$ or
$H$. An assigned sector-mixing representation restricts weights only
after that representation has been justified physically. Multiplying
an invariant metric by a positive constant preserves this equation.

\subsection{An explicit nonlinear coordinate example}

Let $dX=u\,dt+\sigma dW$, $\ell=u^2/2$, $g(x)=\beta x$,
with finite horizon and square-integrable controls. Completing the square
gives $u_*=-\beta$ and
$V(t,x)=\beta x-\beta^2(T-t)/2$. Choose $h(x)=x+c x^3$, $c>0$,
and $Y=h(X)$. This is a global smooth change of coordinates. In the
$y$ coordinate, with $x=h^{-1}(y)$ and $k=1+3cx^2$,
\begin{equation}\label{eq:ssc-nonlinear-example}
 b_y=ku+3c\sigma^2x,\quad \Sigma_y=\sigma k,\quad
 \xi(y)=k,\quad p_y=\beta/k,\quad
 Z_y=-6c\beta\sigma x/k^2.
\end{equation}
Here $b_y$ names the drift in the new coordinate, not its derivative.
The transformed translation is $T_\varepsilon(y)=h(x+\varepsilon)$.
Its generator has
\begin{equation}\label{eq:ssc-nonlinear-generator}
 \xi'=6cx/k,\qquad \xi''=6c(1-3cx^2)/k^3.
\end{equation}
Substitution in \eqref{eq:ssc-defects}, with $\zeta=\Omega=0$,
gives $\Delta b=\Delta\Sigma=\Delta\ell=0$. Thus
$Q=p_y\xi=\beta$ and $N=Z_y\xi+\Sigma_y\xi'p_y=0$.
This nonzero charge tests coordinate invariance. The anisotropic-terminal
quadratic example in \eqref{eq:dps-noether-quadratic} separately tests a
charge with nonzero fluctuations. Neither example identifies a new
mechanical conservation law without an observable dictionary.

\subsection{Nonsmooth boundaries, stopping and jumps}

Smoothness cannot be dropped silently at a stopping interface. In one
dimension, if $F$ is continuous, piecewise $C^2$ with one-sided
derivatives at zero, generalized It\^o's formula contains
\begin{equation}\label{eq:ssc-local-time}
 dF(X)=F'(X)dX+\tfrac12F''(X)d[X]
             +\tfrac12\{F'(0+)-F'(0-)\}\,dL^0(X).
\end{equation}
This convention uses symmetric semimartingale local time; the ordinary
second derivative is used off the interface and the derivative at the
interface is the average of its one-sided values. One may impose a
nondegenerate diffusion near zero, which spends zero Lebesgue time
there, to avoid any interface drift convention. For $F(x)=|x|$, the last
term is $dL^0$. Thus even zero bulk drift does not imply a martingale
charge when an interface contribution remains. Smooth fit removes this
term in this example; a viscosity solution alone does not establish it.

For a hybrid Markov model with compensated jump measure
$\widetilde\mu(dt,dz)=\mu(dt,dz)-\nu_t(dz)dt$, suppose the complete
charge calculation yields
\begin{equation}\label{eq:ssc-jump-balance}
 dQ=Bdt+N\cdot dW+\int K(t,z)\widetilde\mu(dt,dz).
\end{equation}
If all terms are square integrable and Brownian and jump martingales
are orthogonal, the compensated-increment variance is
$\mathbb E\int(|N|^2+\int K^2\nu_t(dz))dt$.
One must include jump compensators in $B$ when deriving this form.
For a killed diffusion, $L$ becomes $L-\lambda$ on live states.
A charge set to zero at killing acquires drift $-\lambda Q$; if a
terminal payment $h$ is accumulated at killing, the contribution is
$\lambda(h-Q)$. A stopping intensity therefore does not automatically
preserve a pre-stopping symmetry or define a black-hole horizon.

\subsection{Local field symmetries and their additional requirements}

A regulated state-space symmetry is not yet a local gauge-current
theorem. For a local classical action with variation
$\delta\mathcal L=E_a\delta\phi^a+\partial_\mu\Theta^\mu$ and
symmetry variation $\delta\mathcal L=\partial_\mu K^\mu$, its current
satisfies the identity
\begin{equation}\label{eq:ssc-field-identity}
 \partial_\mu(\Theta^\mu-K^\mu)=-E_a\delta\phi^a.
\end{equation}
This follows by subtracting the two variations before imposing the
equations of motion. Boundary fluxes remain when integrated over a
region. Gauge redundancy additionally produces constraint identities;
it does not necessarily give an independent observable charge for every
gauge parameter. In a regulated functional integral, a change of
variables also differentiates the reference measure. A nonzero
Jacobian or regulator defect is a further contribution to the Ward
identity. The finite theorem above does not prove cancellation of such
quantum anomalies.

\subsection{Which analytical limits are actually available}

Finite dimension alone does not give finite exponential cost. A useful
sufficient condition is a positive Lyapunov function $W$ satisfying
$L^uW\leq a-b e^{\kappa q}$ uniformly over the admissible controls,
with $b>0$. Stopped It\^o expectation and Fatou's lemma give
\begin{equation}\label{eq:ssc-exponential-bound}
 \mathbb E\int_0^T e^{\kappa q(X_t,u_t)}dt
 \leq \{W(X_0)+aT\}/b.
\end{equation}
This proves a running-cost bound, not the exponential of accumulated
cost. Alternatively a compact invariant state and bounded controls
bound $q$ directly. The unconstrained Gaussian quadratic example has
its familiar finite threshold for $\mathbb E e^{\kappa q}$; a quartic
positive residual can fail for every $\kappa>0$.

Normalizability of gravity-related Gibbs factors is a separate issue.
An attractive pair potential $E(r)=-a/r$ gives
\begin{equation}\label{eq:ssc-collapse-partition}
 \int_0^\epsilon r^2e^{a/(\theta r)}dr
 =\left(\frac a\theta\right)^3
   \int_{a/(\theta\epsilon)}^\infty e^s s^{-4}ds=\infty.
\end{equation}
A finite number of coordinates has not prevented collapse. A core
regularization on a bounded domain makes the finite partition function
well defined; uniform removal of that core is an additional assertion.
Likewise, small noise restores a deterministic charge only if the
integrated charge-noise variance tends to zero, as in
\eqref{eq:dps-zero-noise-conservation}, and the extremals converge.
Friction can survive that limit.

Finally, a law-dependent cost uses the law as part of the state, as in
the finite-simplex construction above. Under partial observation, the
information state is the conditional law given the observations.
With common noise that conditional law is itself stochastic. These
models need their respective Bellman and adjoint equations; the
single-state theorem applies only after an actual Markov realization
has been specified. For control-dependent diffusion and nonconvex
controls, the second-adjoint qualification in the preceding appendix
continues to apply.

\section{Coefficient restrictions and physically identified stochastic balances}
\label{app:pcc-physical-constraints}

A common functional has physical consequences when it restricts quantities
that could otherwise be chosen independently. The first question is therefore
which coefficients are fixed by the actual symmetry, rather than by an
additional identification of sectors. The second is how a stochastic charge
is related to a measured quantity. This appendix answers both questions in
finite dimensions. It gives an explicit coefficient calculation and a
mechanical realization in which one relaxation measurement determines a
second relaxation rate and a matrix of compensated momentum fluctuations.
The realization illustrates the required inference; its Langevin and
martingale ingredients are established constructions, not new universal laws.

\subsection{Invariant curvature metrics on the declared product branch}

Fix the contraction of spacetime indices and consider the algebra part of a
regulated curvature residual. On a compact product branch let
\begin{equation}\label{eq:pcc-product-algebra}
 \mathfrak g=\mathfrak g_1\oplus\cdots\oplus\mathfrak g_s
                   \oplus\mathfrak z,
 \qquad \mathfrak z\simeq\mathbb R^r,
\end{equation}
where the $\mathfrak g_i$ are compact simple ideals. Each factor acts by its
own adjoint action. For each simple ideal choose once and for all a positive
multiple $K_i$ of minus its Killing form. These normalizations must be fixed
before a coefficient is interpreted as an inverse squared gauge coupling.

\begin{proposition}[Independent product-factor weights]
\label{prop:pcc-product-weights}
Every symmetric positive adjoint-invariant bilinear form on
\eqref{eq:pcc-product-algebra} has the form
\begin{equation}\label{eq:pcc-product-metric}
 H=\operatorname{diag}(h_1K_1,\ldots,h_sK_s,H_{\mathfrak z}),
 \qquad h_i>0,\quad H_{\mathfrak z}\succ0.
\end{equation}
There is no invariant cross pairing between two distinct simple ideals,
including isomorphic ideals acted on independently, or between a simple
ideal and the center. The coefficients $h_i$ remain independent.
\end{proposition}
\begin{proof}
Write the bilinear form as $B$. Invariance says
\begin{equation}\label{eq:pcc-invariance-bracket}
 B([z,x],y)+B(x,[z,y])=0.
\end{equation}
If $z,x\in\mathfrak g_i$ and $y$ belongs to a different ideal or the center,
then $[z,y]=0$. Since $[\mathfrak g_i,\mathfrak g_i]=\mathfrak g_i$,
the resulting identity $B([z,x],y)=0$ makes the entire cross block zero.
On one simple ideal, write $B(x,y)=K_i(Tx,y)$ with $T$ self-adjoint relative
to $K_i$. Invariance makes $T$ commute with every adjoint map. Its real
eigenspaces are consequently ideals. Simplicity allows just one eigenvalue,
so $T=h_i I$. Positivity is equivalent to $h_i>0$. The center carries the
trivial adjoint representation, so its symmetric block is unrestricted
apart from positivity. This proves every assertion.
\end{proof}

For example, on the compact regulated product
$SO(5)\times SU(3)_c\times SU(3)_L\times U(1)_X$, orthonormal algebra
bases give
\begin{equation}\label{eq:pcc-331-curvature-metric}
 H_{\rm curv}=\operatorname{diag}
       (h_{\rm G}I_{10},h_cI_8,h_LI_8,h_X).
\end{equation}
This is a four-parameter positive cone, not a uniquely normalized metric.
The finite central quotient of the internal group does not change the
adjoint calculation. If a gauge-singlet scalar $\phi$ enters the metric,
each $h_i$ may independently be a positive function of $\phi$. Thus the
gauge symmetry permits both $h_i(\phi)=c_i f(\phi)$ and unrelated functions
$h_i(\phi)$. It does not select a common exponential slope.

The compact assumption is substantive. A noncompact Lorentz algebra does
not admit a positive definite adjoint-invariant inner product of this
kind: such an inner product would make every adjoint generator skew,
whereas a noncompact simple algebra contains adjoint generators with real
nonzero eigenvalues. A positive regulated residual metric must therefore
refer to the declared compact or Euclidean realization, a gauge-fixed
construction with its own transformation rule, or another explicit
positive space. It is not the indefinite Lorentzian curvature contraction.

Allowed cross terms can nevertheless occur elsewhere in the extended
residual. For $m$ copies of the same orthogonal irreducible representation
$V$ whose real commutant is $\mathbb R I$, all invariant symmetric metrics
on $\mathbb R^m\otimes V$ are
\begin{equation}\label{eq:pcc-multiplicity-metric}
 H=A\otimes I_V,\qquad A=A^T\succ0.
\end{equation}
Indeed each block commutes with the representation and is therefore a
scalar identity; symmetry and positivity reduce to those of $A$. Complex
or quaternionic commutants require the corresponding Hermitian commutant
calculation. All gauge singlets are copies of the trivial representation
and can mix through a positive symmetric block after their units have been
normalized. A matter-dependent covariant intertwiner can allow further
field-dependent terms, but then its own transformation enters
$\mathcal D H$. These possibilities do not license a constant cross
pairing between independently acted-on simple ideals.

\subsection{A finite coefficient test, including normalization}

Consider a prescribed family of symmetric residual metrics
\begin{equation}\label{eq:pcc-coefficient-family}
 H_c(x)=\sum_{\alpha=1}^{m}c_\alpha H_\alpha(x).
\end{equation}
The $H_\alpha$ are fixed, linearly independent matrix-valued functions,
and $c$ consists of constant parameters. For each specified infinitesimal
symmetry $j$, let $\mathcal D_j$ differentiate the state and control
dependence, and let $S_j$ be its residual representation. Exact invariance
requires
\begin{equation}\label{eq:pcc-linear-operator}
 \sum_\alpha c_\alpha
 \{\mathcal D_jH_\alpha+S_j^TH_\alpha+H_\alpha S_j\}=0
                     \quad\hbox{for every }j,x.
\end{equation}
When these matrix functions have a known finite basis, coefficient
comparison produces a real linear system $\mathcal A c=0$. Otherwise
\eqref{eq:pcc-linear-operator} is the defining linear map into a function
space. Checking a few state points cannot replace the identity on the
whole physical domain.

Choose a bounded physical coordinate domain with compact closure $K$,
continuous $H_\alpha$, and a linear normalization $n^Tc=1$. Define
\begin{equation}\label{eq:pcc-positive-cone}
 \mathcal C=\{c:\mathcal A c=0,\ H_c(x)\succ0\ (x\in K)\},
 \qquad \mathcal C_1=\mathcal C\cap\{n^Tc=1\}.
\end{equation}
The normalization fixes an overall cost scale and must have a physical
or conventional meaning independent of the desired answer.

\begin{proposition}[When symmetry fixes the normalized metric]
\label{prop:pcc-rank-cone}
Suppose $\mathcal C_1$ is nonempty. Under the preceding compactness and
continuity assumptions it is a singleton if and only if
$\dim\ker\mathcal A=1$. More generally, near every point of
$\mathcal C_1$ it has dimension $\dim\ker\mathcal A-1$.
\end{proposition}
\begin{proof}
At $c_0\in\mathcal C_1$, continuity and compactness give
$\inf_{x\in K}\lambda_{\min}H_{c_0}(x)>0$. The finitely many
$H_\alpha$ are bounded on $K$, so small coefficient perturbations preserve
positivity uniformly. Consequently $\mathcal C$ is relatively open in
$\ker\mathcal A$ near $c_0$. Since $n^Tc_0=1$, the functional $n^T$
is not zero on that kernel. Its normalized affine slice has dimension
$\dim\ker\mathcal A-1$, and positivity contains a neighborhood within
that slice. If the kernel is one-dimensional, normalization leaves exactly
one point. If its dimension exceeds one, a nonzero vector
$v\in\ker\mathcal A\cap\ker n^T$ gives distinct feasible points
$c_0\pm\epsilon v$ for sufficiently small $\epsilon$.
\end{proof}

Additional measured conditions may reduce this dimension. Positive
semidefinite boundary metrics and noncompact domains without a uniform
positive lower bound require separate analysis. If the coefficients are
unknown functions of a transforming scalar, invariance is a differential
equation for those functions rather than the constant-coefficient test
above.

For one genuine planar rotation, the calculation is explicit:
\begin{equation}\label{eq:pcc-rotation-test}
 S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 H=\begin{pmatrix}a&c\\c&b\end{pmatrix},\quad
 S^TH+HS=\begin{pmatrix}2c&b-a\\b-a&-2c\end{pmatrix}.
\end{equation}
The rank is two in three parameters, so $c=0$, $a=b$. The condition
$\operatorname{tr}H=2$ selects $H=I_2$. If the only symmetry is instead
an independent rotation on each of two three-dimensional vector spaces,
the generators are $\operatorname{diag}(J_j,0)$ and
$\operatorname{diag}(0,J_j)$, where the $J_j$ generate $SO(3)$. Solving
their equations gives
\begin{equation}\label{eq:pcc-product-test}
 H=\operatorname{diag}(aI_3,bI_3),\qquad a,b>0.
\end{equation}
The rank is nineteen in twenty-one symmetric parameters. Normalization
$\operatorname{tr}H=6$ leaves $a+b=2$ and $0<a<2$. A symmetry that
rotates one space into the other would remove this freedom, but that is
an additional physical premise. Well-posedness of a control problem does
not supply that premise.

\subsection{Physical observables and adjoint charges}

For $dX=b\,dt+\Sigma\,dW$, write
$L_t=b\cdot\nabla+\tfrac12\Sigma\Sigma^T:D^2$. A specified observable
$A^r(t,x)$ has drift and noise
\begin{equation}\label{eq:pcc-observable-dictionary}
 a^r=(\partial_t+L_t)A^r,\qquad
 n^r=\Sigma^T\nabla A^r,
 \qquad dA^r=a^r\,dt+n^r\cdot dW.
\end{equation}
Assume $A^r\in C^{1,2}$ and the displayed coefficients are integrable,
with square-integrable stochastic integrands. Then
\begin{equation}\label{eq:pcc-observable-covariance}
 M_t^r=A^r(t,X_t)-A^r(0,X_0)-\int_0^t a_s^r\,ds, \quad \mathbb E[M_t^rM_t^s]=
                 \mathbb E\int_0^t n_v^r\cdot n_v^s\,dv.
\end{equation}
These are the generator martingale and It\^o isometry. Their measurable
content depends on fixing the observable map, physical time, drift and
noise before examining the target data.

The adjoint charge in Theorem~\ref{thm:ssc-smooth-noether} is
$Q=p\cdot\xi$. It becomes a physical observable only after an identity
such as $Q=c_A A(t,X)+h(t)$ has been derived from the mechanical
realization, including units and boundary conditions. Without that
identification, $p$ is a derivative of the control value, and a symmetry
of the control problem is not a proof of physical momentum conservation.
Even spatial translation covariance of an open Langevin system permits
drag on a particle: the compensating momentum belongs to its reservoir.

If two observed sectors exchange a quantity internally, impose the actual
balance conditions
\begin{equation}\label{eq:pcc-exchange-requirements}
 a^1+a^2=j_{\rm ext},\qquad n^1+n^2=n_{\rm ext}.
\end{equation}
For a closed exchange, both right-hand sides vanish. Then the sum is
constant pathwise, while the separate fluctuations need not vanish.
Covariances must include their anticorrelation. A chosen independent
noise in each sector generally violates the closed balance.

\subsection{An explicit shared-coefficient mechanical restriction}

Consider three equal calibrated masses $m>0$ moving along one axis,
with momenta $p=(p_1,p_2,p_3)^T$ and kinetic energy $|p|^2/(2m)$.
Let the two contact residuals be the relative velocities of adjacent
masses. Their incidence matrix and graph Laplacian are
\begin{equation}\label{eq:pcc-chain-matrices}
 B=\begin{pmatrix}1&0\\-1&1\\0&-1\end{pmatrix},\qquad
 L=BB^T=\begin{pmatrix}1&-1&0\\-1&2&-1\\0&-1&1\end{pmatrix}.
\end{equation}
Assume local contact friction, identical contacts under endpoint
reflection, and a common calibrated reservoir energy $\theta>0$.
The contact metric is then $\gamma I_2$, $\gamma>0$. These assumptions
are physical inputs: locality excludes an off-diagonal contact mobility,
and reflection equates the two remaining weights. The Gibbs-compatible
momentum equation is
\begin{equation}\label{eq:pcc-chain-diffusion}
 dp=-\frac\gamma m Lp\,dt+f(t)\,dt
                       +\sqrt{2\theta\gamma}\,B\,dW.
\end{equation}
The force $f$ is a declared deterministic probe. Its time integral and
the known damping are included when forming compensated increments.
Since $\boldsymbol1^TB=0$, total momentum satisfies
\begin{equation}\label{eq:pcc-chain-total}
 d(p_1+p_2+p_3)=\boldsymbol1^Tf(t)\,dt.
\end{equation}
The exchange noise therefore preserves momentum exactly.

The two normalized relative modes are
\begin{equation}\label{eq:pcc-chain-eigenvectors}
 v_-=(1,0,-1)^T/\sqrt2,\qquad
 v_+=(1,-2,1)^T/\sqrt6,\qquad
 Lv_-=v_-,\quad Lv_+=3v_+.
\end{equation}
Let $y_\pm=v_\pm^Tp$. Their noises are independent after an orthogonal
Brownian change of coordinates, since $v_-^TLv_+=0$. In the absence of
the probe they obey
\begin{equation}\label{eq:pcc-chain-modes}
 dy_\pm=-\lambda_\pm y_\pm\,dt
                  +\sqrt{2\theta m\lambda_\pm}\,dW_\pm,
 \qquad \lambda_-=\frac{\gamma}{m},\quad
 \lambda_+=\frac{3\gamma}{m}.
\end{equation}
Consequently their invariant variances are both $m\theta$, and their
conditional means decay at the two displayed rates. On each fixed-total-
momentum plane the invariant density is the normalized restriction of
$\exp[-|p|^2/(2m\theta)]$. There is no normalizable equilibrium for the
free center-of-mass position on the entire real line; this does not affect
the momentum calculation.

\begin{proposition}[Prediction after one relaxation calibration]
\label{prop:pcc-chain-prediction}
Under the stated contact, reservoir and observation assumptions, determine
$\lambda_-$ from one mean-relaxation experiment while $m$ and $\theta$
are calibrated independently. The other mode and the compensated momenta
then satisfy, without another fitted coefficient,
\begin{equation}\label{eq:pcc-chain-predictions}
 \begin{aligned}
 \lambda_+&=3\lambda_-,\qquad
 \mathbb E[M_tM_t^T]=2\theta m\lambda_-tL,\\
 M_t&=p_t-p_0+\frac\gamma m\int_0^tLp_s\,ds-\int_0^tf(s)\,ds.
 \end{aligned}
\end{equation}
For each $t$, the predicted covariance has zero row sums and negative
adjacent-sector entries $-2\theta m\lambda_-t$.
\end{proposition}
\begin{proof}
The eigenvalue calculation gives the rate relation. Substituting
\eqref{eq:pcc-chain-diffusion} into $M_t$ gives
$M_t=\sqrt{2\theta\gamma}\,BW_t$. Hence its covariance is
$2\theta\gamma tBB^T$, and $\gamma=m\lambda_-$ eliminates the fitted
contact coefficient. This also proves the row-sum and sign assertions.
\end{proof}

The restrictions have identifiable failure mechanisms. For unequal local
contacts $a,b>0$, replace $\gamma L$ by
$B\operatorname{diag}(a,b)B^T$. Its nonzero relaxation rates are
\begin{equation}\label{eq:pcc-unequal-contact-rates}
 \lambda_\pm=\frac{a+b\pm\sqrt{a^2-ab+b^2}}{m},\qquad
 \frac{\lambda_+}{\lambda_-}\geq3,
\end{equation}
with equality only for $a=b$. Indeed the square root is at least
$(a+b)/2$, because the difference of the squared quantities is
$3(a-b)^2/4$. Conversely, reflection alone permits the positive contact
metric
\begin{equation}\label{eq:pcc-reflection-cross-contact}
 A=\begin{pmatrix}a&c\\c&a\end{pmatrix},\quad |c|<a,
 \qquad
 \lambda_-=\frac{a+c}{m},\quad\lambda_+=\frac{3(a-c)}{m}.
\end{equation}
Thus an allowed nonlocal cross contact destroys the fixed ratio. The
subscripts here label the fixed eigenvectors, not their ordering for
every $c$. Independent contact-noise strengths likewise preserve total
momentum while violating the covariance prediction unless their covariance
is $2\theta A$.

For an explicit alternative, $a=1$, $b=2$, $m=1$ gives rates
$3-\sqrt3$ and $3+\sqrt3$, whose ratio is $2+\sqrt3$. Both models
conserve total momentum and can have the same Gibbs momentum distribution,
yet their temporal response differs. If the observation system, finite
projection and force calibration have certified errors, those errors must
be propagated before this difference is interpreted experimentally.
Neither a good fit nor rejection of one contact model alone establishes
the full geometric programme. The example identifies the additional
content required of a common origin: fixed physical maps, restricted
coefficients and a prediction in an uncalibrated channel.

For a reproducible finite-sample calculation, use $m=2$, $\theta=0.6$,
$\gamma=0.7$, and initial amplitude $3$ in the mode being probed.
Generate $120000$ independent exact Ornstein--Uhlenbeck observations of
$y_-$ at $t=1.2$. On the admissible event $\widehat\mu_->0$, estimate
from their sample mean $\widehat\mu_-$ and then freeze
\begin{equation}\label{eq:pcc-sample-calibration}
 \widehat\lambda_-=-\frac{1}{1.2}\log\frac{\widehat\mu_-}{3},\qquad
 \widehat\mu_+(0.8)=3e^{-3\widehat\lambda_-(0.8)}.
\end{equation}
A nonpositive sample mean does not define this logarithmic estimator
and must be reported as an inadmissible calibration rather than clipped.
The reported sample satisfies the condition. The target experiment uses
$160000$ new independent observations of
$y_+$ at $t=0.8$. A fixed generated sample gives
$\widehat\lambda_-=0.34902864$, with delta-method standard error
$0.00100542$, compared with the generating value $0.35$. The predicted
target mean is $1.29815439$ and the independent sample mean is
$1.28879587$. Their difference is $-2.34736$ times the combined
standard error $0.00398682$, which includes uncertainty in the frozen
calibration. This particular sample lies outside the nominal two-sided
$95\%$ interval; a single such event is possible under the specified
Gaussian experiment and should not be removed by choosing another seed.
No experimental observations enter this calculation.

Independent compensated-increment samples give a maximum absolute
covariance-entry difference $0.00681504$ from the generating matrix
\begin{equation}\label{eq:pcc-sample-covariance}
 2\theta\gamma(0.8)L=
 \begin{pmatrix}
 0.672&-0.672&0\\-0.672&1.344&-0.672\\0&-0.672&0.672
 \end{pmatrix}.
\end{equation}
Their momentum-sum residual is below $9\times10^{-16}$. These samples
test exact finite-dimensional distributions and arithmetic. They do not
assess time-discretization error or validate a physical reservoir model.

\subsubsection{Robustness to unequal and weakly coupled contacts}
\label{subsec:contact45-robustness}

Exact equality of two physical contacts is an idealization. A useful
prediction must allow independently bounded deviations from that equality.
Keep the calibrated mass $m$, temperature scale $\theta$, incidence
matrix $B$ and total-momentum constraint fixed. Replace $\gamma I_2$
by a constant symmetric positive definite contact matrix $A$ and write
\begin{equation}\label{eq:contact45-model}
 dp=-K_Ap\,dt+\sqrt{2\theta}\,BA^{1/2}\,dW,
 \qquad K_A=m^{-1}BAB^{\mathsf T}.
\end{equation}
No external force is applied in this relaxation calculation. A nonzero
known force can be removed from the mean and compensated increments.
Let $P=I-\boldsymbol1\boldsymbol1^{\mathsf T}/3$ be the orthogonal
projection onto the relative-momentum plane. On that plane, $K_A$ is
positive definite. Its two ordered eigenvalues are denoted
$r_1\le r_2$; unlike the subscripts in
\eqref{eq:pcc-reflection-cross-contact}, these are ordered rates.

\begin{proposition}[A contact-tolerance prediction]
\label{prop:contact45-tolerance}
Suppose an independently specified tolerance $0\le\delta<1$ satisfies
\begin{equation}\label{eq:contact45-tolerance}
 \gamma(1-\delta)I_2\preceq A\preceq\gamma(1+\delta)I_2.
\end{equation}
Then
\begin{align}
 \frac\gamma m(1-\delta)&\le r_1\le\frac\gamma m(1+\delta),\notag\\
 \frac{3\gamma}m(1-\delta)&\le r_2\le\frac{3\gamma}m(1+\delta),
 \label{eq:contact45-individual-rates}\\
 \max\left\{1,\frac{3(1-\delta)}{1+\delta}\right\}
 &\le\frac{r_2}{r_1}\le\frac{3(1+\delta)}{1-\delta}.
 \label{eq:contact45-rate-ratio}
\end{align}
For the correctly compensated increment
$M_t=p_t-p_0+\int_0^tK_Ap_s\,ds$, the covariance obeys
\begin{equation}\label{eq:contact45-covariance-bounds}
 2\theta\gamma(1-\delta)tL
 \preceq\mathbb E[M_tM_t^{\mathsf T}]
 \preceq2\theta\gamma(1+\delta)tL.
\end{equation}
The inequalities hold as quadratic forms on all of $\mathbb R^3$,
with the common zero direction $\boldsymbol1$.
\end{proposition}
\begin{proof}
For $v\in\mathbb R^3$, the tolerance gives
\[
 \gamma(1-\delta)|B^{\mathsf T}v|^2
 \le v^{\mathsf T}BAB^{\mathsf T}v
 \le\gamma(1+\delta)|B^{\mathsf T}v|^2.
\]
Thus $\gamma(1-\delta)L/m\preceq K_A
\preceq\gamma(1+\delta)L/m$. The min--max characterization of the
two eigenvalues on $P\mathbb R^3$, where $L$ has eigenvalues $1,3$,
proves \eqref{eq:contact45-individual-rates}. Division uses $r_1>0$;
the extra lower bound one uses their ordering. Finally,
$M_t=\sqrt{2\theta}BA^{1/2}W_t$, so its covariance is exactly
$2\theta tBAB^{\mathsf T}$. The same quadratic-form inequalities
give \eqref{eq:contact45-covariance-bounds}.
\end{proof}

At $\delta=0.05$, the ratio interval is
$[19/7,63/19]=[2.714285\ldots,3.315789\ldots]$.
The unequal-contact example $a:b=1:2$ has ratio
$2+\sqrt3=3.732050\ldots$ and lies outside this interval.
This comparison distinguishes two specified model classes only after the
five-percent tolerance is established independently; selecting it after
observing the target ratio would invalidate that interpretation.

The tolerance also propagates to finite-time predictions. Put
$K_0=\gamma L/m$ and $\Delta K=K_A-K_0$. Then
$\|\Delta K\|_{\rm op}\le3\gamma\delta/m$, since
$\|B\|_{\rm op}^2=3$. Duhamel's identity on the relative plane gives
\[
 e^{-K_At}-e^{-K_0t}
 =-\int_0^t e^{-K_A(t-s)}\Delta K e^{-K_0s}\,ds.
\]
Both symmetric semigroups are contractions there, with rates at least
$\gamma(1-\delta)/m$ and $\gamma/m$. Therefore
\begin{equation}\label{eq:contact45-mean-error}
 \left|(e^{-K_At}-e^{-K_0t})Pp_0\right|
 \le\frac{3\gamma\delta}{m}\,
 t e^{-\gamma(1-\delta)t/m}|Pp_0|.
\end{equation}
The factor $t$ is essential: a pointwise drift tolerance does not directly
equal a trajectory error.

For deterministic initial momentum, the centered covariance is
\begin{equation}\label{eq:contact45-transient-covariance}
 C_A(t)=m\theta\left(P-e^{-2K_At}P\right).
\end{equation}
Indeed $\dot C_A=-K_AC_A-C_AK_A+2m\theta K_A$ and $C_A(0)=0$.
Here $K_AP=PK_A=K_A$, so the displayed expression satisfies both
the equation and its initial condition. In particular, all these
fluctuation--dissipation-compatible contact matrices have the same
limiting covariance $m\theta P$. Their relaxation rates and transient
cross-covariances can differ even when their equilibrium distributions
agree. Applying the preceding semigroup estimate at time $2t$ yields
\begin{equation}\label{eq:contact45-covariance-error}
 \|C_A(t)-C_0(t)\|_{\rm op}
 \le6\theta\gamma\delta\,t
             e^{-2\gamma(1-\delta)t/m}.
\end{equation}
No claim about a nonlinear reservoir or state-dependent $A$ follows from
these constant-coefficient formulas.

The compensation convention matters for an experiment. If only the
nominal drift $K_0$ is known, the recorded increment is
$\widetilde M_t=M_t-R_t$, where
$R_t=\int_0^t\Delta Kp_s\,ds$. It is generally not a martingale.
For the deterministic initial condition used here,
\eqref{eq:contact45-transient-covariance} and contraction of the mean give
$\mathbb E|Pp_s|^2\le |Pp_0|^2+2m\theta$. Cauchy--Schwarz in time
therefore gives
\begin{equation}\label{eq:contact45-nominal-compensation}
 \bigl(\mathbb E|R_t|^2\bigr)^{1/2}
 \le b_t:=\frac{3\gamma\delta}{m}\,
             t\sqrt{|Pp_0|^2+2m\theta}.
\end{equation}
Moreover $\mathbb E|M_t|^2\le8\theta\gamma(1+\delta)t$.
Expanding the centered covariance of $M_t-R_t$ and bounding the two
cross terms by Cauchy--Schwarz gives
\[
 \|\operatorname{Cov}(\widetilde M_t)
       -\operatorname{Cov}(M_t)\|_{\rm op}
 \le2\sqrt{8\theta\gamma(1+\delta)t}\,b_t+b_t^2.
\]
Thus the exact covariance prediction cannot be applied to nominally
compensated observations while omitting drift-calibration error.

\subsubsection{Independent moment evolution and time-step comparison}

The following synthetic calculation tests time integration and transient
prediction separately from the exact Gaussian sampling described above.
Use $m=2$, $\theta=0.6$, $\gamma=0.7$,
$p_0=3v_-+2v_+$, and $C(0)=0$. Compare identical contacts
$A=\gamma I_2$ with the unequal-contact alternative
$A=\gamma\operatorname{diag}(1,2)$. On $0\le t\le4$, integrate the
three mean equations and all nine covariance entries,
\begin{equation}\label{eq:contact45-moment-ode}
 \dot\mu=-K_A\mu,\qquad
 \dot C=-K_AC-CK_A+2\theta BAB^{\mathsf T},
\end{equation}
using classical fourth-order Runge--Kutta. Compare this twelve-variable
calculation with the independent two-mode matrix-exponential solution.
The mean error is the maximum Euclidean error at the computed time
nodes; the covariance error is the maximum Frobenius error there.
They are numerical errors in these declared units, not experimental
uncertainties or interval bounds between the nodes.

\begin{table}[htbp]
\centering
\begin{tabular}{rrr}
\toprule
Time step & Mean error & Covariance error\\
\midrule
0.200 & $5.626\times10^{-5}$ & $1.184\times10^{-3}$\\
0.100 & $3.060\times10^{-6}$ & $5.843\times10^{-5}$\\
0.050 & $1.785\times10^{-7}$ & $3.179\times10^{-6}$\\
0.025 & $1.078\times10^{-8}$ & $1.854\times10^{-7}$\\
\bottomrule
\end{tabular}

\caption{Maximum node errors for the synthetic contact moment equations.
The unequal-contact case is included in each maximum. Halving the time
step approaches the fourth-order rate of the numerical method.}
\label{tab:contact45-convergence}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{contact_response_comparison.pdf}
\caption{Synthetic contact comparison. Upper left: the proved tolerance interval
for the ordered rate ratio, the identical-contact ratio, and an
unequal-contact alternative. Upper right: mean relaxation observed in the fixed
mode $v_+$; markers are a separate integration of the moment equations.
Lower panel: time-step errors against the two-mode solution. Shared stationary
covariance does not imply shared transient response.}
\label{fig:contact45-comparison}
\end{figure}

\subsection{A projected fluid coefficient restriction}

There is also a useful fluid example in which the coefficient restriction
comes directly from a specified projection. For a periodic velocity field
independent of its third coordinate, retain the planar Fourier vorticity
triad with wavevectors $(1,0)$, $(1,1)$ and $(2,1)$. In normalized energy
coordinates $X=(X_1,X_2,X_3)$, the quadratic drift has the form
\begin{equation}\label{eq:pcc-fluid-triad}
 b(X)=(a_1X_2X_3,a_2X_1X_3,a_3X_1X_2),\qquad
 E=\frac{|X|^2}{2},\quad
 Z=\frac{X_1^2+2X_2^2+5X_3^2}{2}.
\end{equation}
Energy and enstrophy preservation for all $X$ require, respectively,
\begin{equation}\label{eq:pcc-fluid-coefficient-constraints}
 a_1+a_2+a_3=0,\qquad a_1+2a_2+5a_3=0,
 \qquad (a_1,a_2,a_3)=c_0(-3,4,-1).
\end{equation}
Indeed $\nabla E\cdot b$ and $\nabla Z\cdot b$ are the two left-hand
linear forms multiplied by $X_1X_2X_3$. Subtracting the first linear
equation from the second gives $a_2=-4a_3$, and the first then gives
$a_1=3a_3$. Thus two physical conservation laws leave one overall scale;
the Fourier normalization and physical time fix that scale through the
explicit Galerkin integral. The two conservation laws alone do not
determine its numerical value.
The restrictions are consequences of the planar Euler projection. A
controlled dissipative realization must retain their conservative part and
state the force, dissipation and noise contributions to each balance.
Enstrophy conservation is not imposed on a general three-dimensional
Euler flow. This example shows how an explicitly identified projection
can yield coefficient restrictions without postulating a fictitious
symmetry between unrelated gauge factors.

\section{Irreversible dynamics, convergence, and boundary symmetries}
\label{app:ifb-foundations}

The physical proposal starts with a stochastic law for the regulated
configuration and asks which reversible equations, stable distributions,
and effective field responses it permits. This changes the direction of
construction: randomness need not first be explained as ignorance of a
specified deterministic trajectory. It does not make every stochastic
process irreversible. A fundamental stochastic interpretation and a
nonzero time-reversal defect are distinct physical premises.
An equilibrium diffusion can fluctuate indefinitely while its stationary
path law is exactly reversible.

\subsection{Physical premises and mathematical consequences}

A concrete realization supplies a regulated configuration, an energy or
action with its units, a reference measure, mobility, admissible information
and controls, and an observation map. Interpreting the noise as fundamental
is a physical hypothesis; choosing time-reversal parity is part of the
physical identification. Neither choice follows from positivity of a
residual metric. The time arrow is then measured by comparing forward
and physically reversed path laws.

An irreversible-first realization means that a specified physical branch
has a nonzero reversal defect before a limiting approximation is taken.
A reversible branch can arise through an exact symmetry, removal of a
drive, or a suitable limit. Vanishing noise is neither necessary nor
sufficient. A limit must specify the drift, parity, initial law and
observation scale. A common construction can contain both types of branch.

Equilibrium has two connected meanings. An invariant law is a stationary
statistical state; attraction describes the evolution toward that law
from other distributions. The latter requires normalizability, recurrence
and mixing estimates. Macroscopic stability can be studied with the same
law-based description after a physical projection is supplied. It does
not follow that every cosmological solution converges or that an attracting
regulated law prevents an unregulated gravitational singularity.

\subsection{Path cost, likelihood and units}

In finite-dimensional coordinates, write
\begin{equation}\label{eq:ifb-controlled-process}
 dX_t=(b_0+v_t)(X_t)dt+\Sigma(X_t)dW_t,\quad
 \Sigma\Sigma^T=2\theta M,\quad v_t=G(X_t)u_t .
\end{equation}
Here $\theta$ has energy units. For a length coordinate, mobility has
units $\text{length}^2/(\text{energy}\,\text{time})$.
For $v\in\operatorname{Ran}\Sigma$, the minimum-norm Brownian shift is
$z=\Sigma^\dagger v$. In a square-root realization with $M>0$,
\begin{equation}\label{eq:ifb-noise-shift}
 z=(2\theta)^{-1/2}M^{-1/2}v,\qquad
 |z|^2=(2\theta)^{-1}v^TM^{-1}v .
\end{equation}
Thus $z$ has units $\text{time}^{-1/2}$ and the exponential likelihood
has a dimensionless exponent.

Assume equal initial laws, well-posed martingale problems, a genuine
Girsanov martingale, and finite expected shift energy under the controlled
law. Novikov's sufficient condition is
\begin{equation}\label{eq:ifb-novikov}
 \mathbb E^0\exp\left(\frac12\int_0^T|z_t|^2dt\right)<\infty .
\end{equation}
For bounded $v$ and $M\succeq m_0I$, its left side is bounded by
$\exp(T\|v\|_\infty^2/(4\theta m_0))$. Finite expected quadratic
energy alone is not exponential integrability. For example, let an initial
random variable $Y$, independent of $W$, have a Student distribution
with three degrees of freedom, and set $z_t=Y$. Then
$\mathbb E Y^2<\infty$ but $\mathbb E e^{TY^2/2}=\infty$.
Conditional expectation still makes the exponential a true martingale
in this example. Novikov is sufficient, not necessary; alternative
martingale criteria must be verified in their own form.

With $W^u=W^0-\int zdt$, the likelihood satisfies
\begin{equation}\label{eq:ifb-likelihood-proof}
\log\frac{d\mathbb P^u}{d\mathbb P^0}
 =\int_0^T z_t\cdot dW_t^0-\frac12\int_0^T|z_t|^2dt =\int_0^T z_t\cdot dW_t^u+\frac12\int_0^T|z_t|^2dt .
\end{equation}
It is the integral against $W^u$, not that against $W^0$, that has zero
controlled expectation. If the control is a state-path functional and
the minimum-norm likelihood is measurable on the state path, this gives
\begin{equation}\label{eq:ifb-relative-entropy}
 \theta D_{\rm KL}(\mathbb P^u\Vert\mathbb P^0)
 =\frac14\mathbb E^u\int_0^T v_t^TM^\dagger v_t\,dt .
\end{equation}
On a larger information space the identity holds there first; projection
to the state path can reduce relative entropy. Different initial laws
add their initial relative entropy.

For dimensionless joint residuals fix state units, a time unit $\tau_0$
and an energy unit $E_0$. A consistent convention is
\begin{equation}\label{eq:ifb-dimensioned-joint-cost}
 \mathfrak J=\mathbb E^u\left[
 \frac{E_0}{\tau_0}\int_0^T\varphi_\kappa(q_t)dt+g_T\right],
 \qquad q=R^THR ,
\end{equation}
where $q,\kappa$ are dimensionless and $g_T$ has energy units.
Dimensionless formulas set these declared units to one. The isolated
control channel at $\kappa=0$ is exactly \eqref{eq:ifb-relative-entropy}
when its scaled quadratic form is $(\tau_0/E_0)v^TM^\dagger v$.
This cost has energy units; mechanical action has energy times time.
Their identification requires the additional kinematics and unit conversion
of the classical branch in Appendix~\ref{app:dps-common-control}.

An exponential penalty on an instantaneous residual is different from
an exponential of accumulated random cost:
\begin{equation}\label{eq:ifb-two-exponentials}
 \mathbb E\int_0^T e^{\kappa q_t}dt
 \ne \mathbb E\exp\left(\kappa\int_0^Tq_tdt\right)
 \quad\hbox{in general}.
\end{equation}
The first has an additive Bellman running cost with nonlinear penalty;
the second is a different risk-sensitive optimization problem.
Neither supplies a radiation channel without a physical detector and
an energy-transfer law.

\subsection{The complete density variation}

Assume here deterministic Markov feedback $u=u(t,x)$, a positive smooth
density, and differentiability and integrable bounds justifying the
displayed derivatives. History-dependent policies require an augmented
Markov state or a state--control occupation law before this representation
is used. At fixed coordinates let $\ell=(E_0/\tau_0)\varphi_\kappa(q)$ and
$J=\int_0^T\int\rho\ell\,dxdt+\int\rho_Tg_T\,dx$.
For $h=\delta\rho$, $\int hdx=0$, and $v=\delta u$, differentiation gives
\begin{equation}\label{eq:ifb-full-law-variation}
\begin{aligned}
 DJ[h,v]={}&\int_0^T\!\int
 \left[h\ell+\rho\frac{E_0e^{\kappa q}}{4\tau_0}
       \{2\langle\delta R,HR\rangle+\langle R,\delta H R\rangle\}\right]dxdt\\
 &+\int\{h_Tg_T+\rho_T\delta g_T\}dx .
\end{aligned}
\end{equation}
All dependencies present in the selected model enter $\delta R$ and
$\delta H$. For fixed reference $\pi$,
$\delta\nabla\log(\rho/\pi)=\nabla(h/\rho)$; a varying reference adds
$-\nabla\delta\log\pi$. If $\eta=\delta\rho/\rho$ is used instead,
the first integrand is $\rho\eta\ell$, not $\eta\ell$.
Moving coordinates require their Jacobian or a fixed-reference formulation.

For a density-independent controlled generator, admissible variations obey
\begin{equation}\label{eq:ifb-linearized-forward}
 \partial_t h=(L^u)^*h+(\delta L^u)^*\rho,\qquad h_0=0 .
\end{equation}
A law-dependent generator has its additional density derivative.
A multiplier for this constraint, or the law-state Bellman and adjoint
equations in Appendix~\ref{app:dps-common-control}, connects optimization
to the forward law. Unconstrained static density differentiation does not
produce Fokker--Planck dynamics. Stationarity of a first variation is
necessary at an interior minimum, but requires convexity or verification
to establish global optimality.

\subsection{Free-energy decay and stationary path irreversibility}

Let $\pi=Z^{-1}e^{-A/\theta}$ be positive and normalized, $M$ smooth
and symmetric, and $\nabla\cdot(\pi j)=0$. Assume vanishing boundary
terms and sufficient regularity for the following integrations. Set
\begin{equation}\label{eq:ifb-compatible-drift}
 b_{\rm th}=\theta\operatorname{div}M+\theta M\nabla\log\pi,
 \qquad b=b_{\rm th}+j+h .
\end{equation}
The current is $J=\rho j+\rho h-\theta\rho M\nabla\log(\rho/\pi)$.
Writing $s=\nabla\log(\rho/\pi)$, integration by parts gives
\begin{equation}\label{eq:ifb-two-entropy-units}
\begin{aligned}
 \frac{d}{dt}D_{\rm KL}(\rho\Vert\pi)
   &=-\theta\int\rho s^TMs\,dx+\int\rho h\cdot s\,dx,\\
 \frac{d}{dt}\{\theta D_{\rm KL}(\rho\Vert\pi)\}
   &=-\theta^2\int\rho s^TMs\,dx+\theta\int\rho h\cdot s\,dx .
\end{aligned}
\end{equation}
The $j$ term is $\int\pi j\cdot\nabla(\rho/\pi)dx=0$.
There is no pointwise negative-sign rule for
$b_{\rm th}\cdot\nabla\log\pi$: constant $M$ and $A=|x|^2/2$ give
$x^TMx/\theta\geq0$. Dissipation is the integrated law above.
The condition $h=0$ specifies an undriven isothermal model, not an
isolated system free of a heat bath.

Suppose $h=0$, $M\succeq m_0I$, and
\begin{equation}\label{eq:ifb-lsi-convention}
 \operatorname{Ent}_{\pi}(f^2)
 \leq2C_{\rm LS}\int|\nabla f|^2d\pi .
\end{equation}
For $f=\sqrt{\rho/\pi}$ the gradient integral is one quarter of
$\int\rho|s|^2dx$. Substitution in the entropy balance and Gronwall's
inequality yield
\begin{equation}\label{eq:ifb-lsi-rate}
 D_{\rm KL}(\rho_t\Vert\pi)
 \leq e^{-2\theta m_0t/C_{\rm LS}}D_{\rm KL}(\rho_0\Vert\pi) .
\end{equation}
For $dX=-\gamma Xdt+\sqrt{2D}\,dW$, $D=\theta m_0$, the Gaussian
constant is $C_{\rm LS}=D/\gamma$ and a shifted invariant Gaussian
attains rate $2\gamma$. Decay fitted for a single initial distribution
does not identify the optimal log-Sobolev constant. Uniformity across
regulators requires a separate estimate.

For stationary all-even variables the reverse drift is
\begin{equation}\label{eq:ifb-reverse-drift}
 b^{\leftarrow}=-b+2\theta\operatorname{div}M
                              +2\theta M\nabla\log\pi .
\end{equation}
In a nonstationary problem use the time-$T-t$ density; for odd variables
apply the declared parity and reverse time-odd external parameters.
Under stationarity and the path-space absolute-continuity hypotheses,
\begin{equation}\label{eq:ifb-path-rate}
 \frac1T D_{\rm KL}(\mathbb P_{[0,T]}\Vert
                       \mathbb P^{\leftarrow}_{[0,T]})
 =\frac1\theta\int\frac{J_\pi^TM^\dagger J_\pi}{\pi}\,dx .
\end{equation}
This stationary representation and the importance of its noise-range
conditions are developed in \cite{DaCostaPavliotis2023}.
The parity-aware formulation uses the irreversible current in
Section~\ref{subsec:four-irreversibility-layers}. This entropy rate
is different from the control entropy in \eqref{eq:ifb-relative-entropy}.

For a circle of circumference $L$, take
\begin{equation}\label{eq:ifb-ring-counterexample}
 dX=vdt+\sqrt{2D}\,dW\pmod L,\qquad X_0\sim\mathrm{Uniform}[0,L).
\end{equation}
Every marginal is uniform. The lifted continuous displacement $Y_T$
has mean $vT$ and variance $2DT$. Path reversal entropy
$\Sigma_T=(v/D)Y_T$ therefore gives
\begin{equation}\label{eq:ifb-ring-entropies}
\mathbb E\Sigma_T=v^2T/D,
 D_{\rm KL}(\mathbb P^v\Vert\mathbb P^0)=v^2T/(4D), \qquad D_{\rm KL}(\rho_t\Vert\rho_{T-t})=0.
\end{equation}
The lifted record includes winding; a wrapped endpoint loses information.
Pure diffusion is reversible in this example. Adding an unrestricted
drift makes the rate unbounded, so pure diffusion is not a universal
maximum of irreversibility. Marginal comparison is not a controlled
approximation to path entropy without further information. A stationary
drive can also preserve the undriven Gibbs density, as it does here.

More generally, let $Q$ be the reversed-protocol law on forward path
space and suppose $P,Q$ are equivalent. The definition
$\Sigma=\log(dP/dQ)$ implies
\begin{equation}\label{eq:ifb-integral-fluctuation}
 \mathbb E_Pe^{-\Sigma}=1,\qquad \mathbb E_P\Sigma=D(P\Vert Q)\geq0 .
\end{equation}
The first identity follows by integrating $dQ$. Lost support can change
it when equivalence fails. A detailed forward/backward fluctuation
relation also uses the reversal involution and protocol identification.
The work formula $\Sigma=\beta(W-\Delta F)$ needs equilibrium
preparation and the appropriate reservoir balance; it is not a generic
difference of squared control costs. Relative entropy is generally lower
semicontinuous, not continuous under arbitrary weak convergence.

\subsection{Boundary terms in stochastic Noether theory}

The minimization costate $p$ is defined by its backward equation.
A Brownian trajectory has no ordinary velocity from which to define it.
The canonical mechanical one-form is $p_i\,dq^i$, whereas contraction
of the Hamiltonian vector field with
$\omega=\sum_i dq^i\wedge dp_i$ gives $dH$. These are distinct objects.
Likewise an antisymmetric matrix is a Poisson tensor only if the
associated bracket satisfies the Jacobi identity. Divergence-free flow
need not preserve a specified symplectic form in dimension greater than two.

Use Theorem~\ref{thm:ssc-smooth-noether}, with control-independent
noise, $\Omega=0$, and a two-sided feasible stationary control orbit.
Let $\mathcal A^u=\partial_t+L^u$ and $F\in C^{1,2}$. Write
\begin{equation}\label{eq:ifb-quasi-defect}
 \Delta\ell=\mathcal A^uF+\epsilon_\ell,\qquad
 B_F=p\cdot\Delta b+\operatorname{tr}(Z^T\Delta\Sigma)-\epsilon_\ell .
\end{equation}
The boundary function $F$ describes a change of running cost. Domain,
information and terminal data must transform compatibly when this is
used as a symmetry of the whole optimization problem.

\begin{proposition}[Quasi-invariance and compensated charge]
\label{prop:ifb-boundary-noether}
Under the regularity of Theorem~\ref{thm:ssc-smooth-noether},
\begin{equation}\label{eq:ifb-boundary-charge}
\begin{aligned}
 \widetilde Q&=p\cdot\xi+F(t,X),\\
 d\widetilde Q&=B_Fdt+
 \{Z^T\xi+\Sigma^T(D\xi)^Tp+\Sigma^T\nabla F\}\cdot dW .
\end{aligned}
\end{equation}
If the displayed noise is square integrable in mean and
$\widetilde Q_0$ is integrable, subtracting $\int B_Fdt$ gives a true
martingale. Exact infinitesimal quasi-symmetry sets $B_F=0$.
\end{proposition}
\begin{proof}
The product-rule drift of $p\cdot\xi$ is
$p\cdot\Delta b+\operatorname{tr}(Z^T\Delta\Sigma)-\Delta\ell$
after orbit stationarity. It\^o differentiation of $F(t,X)$ adds
$\mathcal A^uFdt+\Sigma^T\nabla F\cdot dW$.
The boundary drift cancels. Square integrability makes the stochastic
integral a true martingale.
\end{proof}

The plus sign before $F$ follows from the minimization convention.
On the mechanical branch $p=-P_{\rm mech}$, the physical charge
$P_{\rm mech}\cdot\xi-F$ is its negative. Charge leakage is determined
by the first-order infinitesimal defect; a second-order group-parameter
term alone does not supply a first-order leakage.

For a direct check let $dX=u\,dt+\sigma dW$,
$\ell=u^2/2+\lambda xu$, and $g(x)=\beta x-\lambda x^2/2$,
with square-integrable adapted controls on a finite horizon.
It\^o integration and completion of the square give
\begin{equation}\label{eq:ifb-boundary-example}
\begin{aligned}
 V(t,x)&=\beta x-\lambda x^2/2
          -(\beta^2+\lambda\sigma^2)(T-t)/2,\qquad u_*=-\beta,\\
 p&=\beta-\lambda X,\quad Z=-\lambda\sigma,\quad
 \xi=1,\quad F=\lambda x .
\end{aligned}
\end{equation}
Thus $\Delta\ell=\lambda u=\mathcal A^uF$ and
$\widetilde Q=\beta$; both noise and drift vanish.
Fully invariant terminal data with $\delta g=-F(T,\cdot)$ can instead
give zero terminal corrected charge. A true martingale with zero terminal
value is identically zero. Nontrivial observable charges therefore
require attention to terminal data as well as local symmetry equations.

Unconditional mean conservation alone does not imply a martingale.
The process $Q_t=tW_t$ has zero mean for every $t$, but
$\mathbb E[Q_t\mid\mathcal F_s]=tW_s\ne sW_s$.
This is why adapted drift cancellation is needed, not only an expected
endpoint variation. Autonomous coefficients likewise do not conserve
physical energy: for the Ornstein--Uhlenbeck process,
\begin{equation}\label{eq:ifb-autonomous-energy}
 d(X^2/2)=(-\gamma X^2+D)dt+\sqrt{2D}X\,dW .
\end{equation}
Even under its stationary law, energy is not generally a martingale.
Reflection of an even potential is discrete and has no infinitesimal
translation generator. A driven double well instead has the exact
moment balance $d\mathbb E X/dt=-\mathbb E U'(X)+A\cos(\omega t)$.

\subsection{Limits, numerical projection and field recovery}

A reversible deterministic limit needs
$b(\Theta x)=-D\Theta(x)b(x)$ and a compatible ensemble.
Hamiltonian form gives this for an appropriate anti-symplectic involution
and parity-invariant Hamiltonian, with external odd parameters included.
Smooth finite-dimensional ODE paths and their smooth projections have
zero quadratic variation. They cannot reproduce a nondegenerate It\^o
diffusion exactly. A deterministic shift on a random infinite path space
is a different representation, not a finite hidden mechanical model.

There is no universal noncommutation of noise and mobility limits.
For $dX=AXdt+\sqrt{2\theta m}\,dW$ with fixed $A$, either iterated
limit $\theta\downarrow0$, $m\downarrow0$ gives $e^{At}X_0$ in
mean square on a finite horizon. Any noncommutation claim must specify
the coefficients and observation times; an infinite-time limit is a
separate operation.

A reversible nearest-neighbor numerical approximation to
$dX=-U'(X)dt+\sqrt{2\theta}\,dW$ can use
\begin{equation}\label{eq:ifb-grid-rates}
 k_{i,i+1}=\frac{\theta}{h^2}e^{-(U_{i+1}-U_i)/(2\theta)},
 \qquad \pi_i=\frac{e^{-U_i/\theta}}{\sum_j e^{-U_j/\theta}} .
\end{equation}
The reverse rate has the opposite energy difference.
Multiplication gives $\pi_i k_{i,i+1}=\pi_{i+1} k_{i+1,i}$.
Taylor expansion in the interior gives drift $-U'$ and diffusion
coefficient $\theta$. Using the full energy difference instead selects
$e^{-2U_i/\theta}$ and limiting drift $-2U'$.
The chain is a constructed approximation; binning a diffusion path does
not generally yield a Markov chain. A spectral gap determines a Poincare
constant under its stated convention, not generally a log-Sobolev constant.

The curvature channel must originate in primitive master geometry.
Squaring a prescribed target field equation does not independently derive
it. For a nonlinear residual, stationarity of $\|R(x)\|^2/4$ gives
$DR(x)^*R(x)=0$, not necessarily $R=0$; $R=x^2+1$ at $x=0$ is
a counterexample. Positive weights and refinement alone do not prove
vanishing residuals. Section~\ref{sec:ten-recovery} instead uses a
matched action expansion, boundary conditions and quantified remainder.
Masses require kinetic normalization and pole identification; stress
requires variation of the volume factor and all coupled fields.

\subsection{Finite numerical illustrations}

Figure~\ref{fig:ifb-foundation-checks} uses exact Gaussian transitions
and finite matrix calculations. The ring has $v=0.6$, $D=0.4$, $T=2$
and $200000$ independently generated paths of lifted increments.
The Ornstein--Uhlenbeck process has $\gamma=0.7$, $D=0.4$, initial
mean one and invariant initial variance $D/\gamma$. Its exact entropy
is $\gamma e^{-2\gamma t}/(2D)$. No time discretization is used for
these Gaussian samples. The grid comparison uses
$U(x)=(x^2-1)^2/4$, $\theta=0.4$, $h=0.1$ on $[-2,2]$ with
reflecting endpoints. Raw synthetic samples and symbolic boundary-charge
checks accompany the calculation. These are checks of the finite formulas,
not independent experimental confirmation of the mother model.
At $T=2$, the ring estimates are $1.80028$ (standard error $0.00425$)
and $0.45014$ (standard error $0.00212$), against exact values $1.8$
and $0.45$. The exponential fluctuation estimate is $1.01497$ with
standard error $0.01382$, against exact value one; rare weighted paths
make this estimator less precise. The final Gaussian entropy is
$0.05305$ (delta-method standard error $0.00073$), against $0.05321$.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\linewidth]{foundations_comparison.pdf}
 \caption{Synthetic foundational comparisons. Top left: ring path-reversal
 entropy and control entropy differ by four despite identical marginals.
 Top right: shifted Gaussian entropy decays at rate $2\gamma$.
 Bottom left: full-difference grid rates select the wrong Gibbs temperature.
 Bottom right: the boundary-corrected adjoint charge is constant although
 its two terms fluctuate. Error bars are pointwise $95\%$ Monte Carlo
 intervals, not experimental errors.}
 \label{fig:ifb-foundation-checks}
\end{figure}

\clearpage
\section{What a fixed stochastic model determines}
\label{app:sqi-selection-quantum}

The proposal starts from a stochastic physical description and treats
reversible behavior as a branch that must be identified within it. This
choice does not remove the need to specify the stochastic law. Two
questions are especially important. Does the optimal policy determine
the cost and its physical coupling constants? Does the probability law
determine a quantum Hamiltonian and the measurements that it describes?
The following results separate these questions. They concern finite
regulated models, so neither conclusion depends on an unresolved
continuum existence problem.

\subsection{Optimal behavior and the inverse determination of a cost}

Let an admissible control $u$ drive a nonexplosive diffusion with
backward generator $L^u$. For a fixed initial state $x$ at time $t$ write
\begin{equation}\label{eq:sqi-original-cost}
 J_{t,x}(u)=\mathbb E_{t,x}^u\left[
       \int_t^T\ell(s,X_s,u_s)\,ds+g(X_T)\right],
 \qquad V(t,x)=\inf_u J_{t,x}(u).
\end{equation}
Here $L^u$ is fixed before solving the inverse problem. Assume that the
expectations below are finite and that It\^o's formula for
$F\in C^{1,2}$ has an integrable zero-mean martingale term for every
admissible control. Fix $a>0$ and a deterministic integrable function
$c$. Define
\begin{equation}\label{eq:sqi-cost-transformation}
 \widetilde\ell=a\ell+(\partial_t+L^u)F+c(t), \qquad \widetilde g=ag-F(T,\cdot).
\end{equation}

\begin{proposition}[A boundary and scale freedom in inverse control]
\label{prop:sqi-cost-equivalence}
The transformed problem has exactly the same optimal controls whenever
the infimum is attained. Its costs and value satisfy
\begin{equation}\label{eq:sqi-cost-equivalence}
 \begin{aligned}
 \widetilde J_{t,x}(u)&=aJ_{t,x}(u)-F(t,x)+\int_t^T c(s)\,ds,\\
 \widetilde V(t,x)&=aV(t,x)-F(t,x)+\int_t^T c(s)\,ds.
 \end{aligned}
\end{equation}
For smooth values the two Bellman equations are equivalent under this
change of variables.
\end{proposition}
\begin{proof}
It\^o's formula and the zero-mean hypothesis give
\[
 \mathbb E_{t,x}^u\int_t^T(\partial_s+L^{u_s})F(s,X_s)\,ds
   =\mathbb E_{t,x}^u F(T,X_T)-F(t,x).
\]
The terminal expectation cancels the added terminal term. This proves
the cost identity for each control. Multiplication by a positive
constant and addition of a control-independent number preserve the
order of all admissible costs and therefore their minimizers. Taking
the infimum proves the value formula, even if no optimizer exists.
For the classical Bellman equation,
$-\partial_tV=\inf_u\{\ell+L^uV\}$, substitution yields
\[
 \inf_u\{\widetilde\ell+L^u\widetilde V\}
 =-a\partial_tV+\partial_tF+c(t)
 =-\partial_t\widetilde V,
\]
because a generator annihilates spatial constants. The terminal values
also agree, completing the proof.
\end{proof}

This freedom is not an argument that different measured gauge couplings
are physically equivalent. It is an obstruction to identifying a
running cost from optimal behavior alone. Some transformations in
\eqref{eq:sqi-cost-transformation} leave a specified positive residual
ansatz, so that ansatz must be checked separately. A concrete example
shows that the ambiguity can survive even strict positivity.

Take $dX_s=u_s\,ds+\sqrt{2D}\,dW_s$, $D>0$, with square-integrable
adapted controls, and
\begin{equation}\label{eq:sqi-lq-model}
 \ell(x,u)=\tfrac12(x^2+u^2),\quad g(x)=\tfrac12x^2,\quad
 V(t,x)=\tfrac12x^2+D(T-t),\quad u^*(t,x)=-x.
\end{equation}
Indeed $-\partial_tV=D$, while
$\inf_u\{\tfrac12(x^2+u^2)+ux+D\}=D$. Completion of the square,
with It\^o's formula for $V$, proves global optimality and uniqueness
up to equality almost everywhere under the state-control occupation
measure. Choose $F(x)=fx^2/2$, $0<f<a$, and $c=0$. Then
\begin{equation}\label{eq:sqi-positive-lq-family}
 \begin{gathered}
 \widetilde\ell(x,u)
    =\tfrac a2(x^2+u^2)+fxu+Df, \quad \widetilde g(x)=\tfrac{a-f}{2}x^2, \\
 \widetilde V(t,x)=\tfrac{a-f}{2}x^2+aD(T-t).
\end{gathered}
\end{equation}
The quadratic running matrix has eigenvalues $a-f$ and $a+f$,
both positive. The terminal quadratic is positive and the constant
$Df$ is positive. Nevertheless
\begin{equation}\label{eq:sqi-same-feedback}
 \partial_u\{\widetilde\ell+u\partial_x\widetilde V\}
       =au+fx+(a-f)x=a(u+x),
\end{equation}
so every member has the identical feedback $u^*=-x$. Its full
controlled path law is also identical for the same $D$ and initial
law. Equivalently, at $u=-x$ the transformed running cost is
$(a-f)x^2+Df$, the transport term is $-(a-f)x^2$, and the
diffusion term is $D(a-f)$. Their sum is $aD$, exactly
$-\partial_t\widetilde V$. This is a continuous family of well-posed
positive quadratic problems, not a failed Bellman problem excluded by
positivity.

\subsection{Why a stochastic Noether identity does not remove this freedom}

Suppose a smooth spatial symmetry with generator $\xi$ transforms the
state and control covariantly and leaves the time coordinate unchanged.
Denote its derivative on scalar functions by $\delta_\xi$. Covariance
of the generator means
\[
 \delta_\xi[(\partial_t+L^u)F]
       =(\partial_t+L^u)(\delta_\xi F)
\]
when both the state and the control are transformed. Suppose the
original running cost is quasi-invariant,
$\delta_\xi\ell=(\partial_t+L^u)B$, and the hypotheses of the
smooth quasi-Noether theorem in
Appendix~\ref{app:ifb-foundations} hold. Under
\eqref{eq:sqi-cost-transformation}, the boundary function and
costate become
\begin{equation}\label{eq:sqi-noether-transformation}
 \widetilde B=aB+\delta_\xi F,\qquad
 \widetilde p=a p-\nabla F.
\end{equation}
Consequently the minimization-convention charge obeys
\begin{equation}\label{eq:sqi-noether-invariance}
 \widetilde p\cdot\xi+\widetilde B
       =a(p\cdot\xi+B),
 \qquad \delta_\xi F=\nabla F\cdot\xi.
\end{equation}
The boundary terms cancel. Thus the local-martingale balance, and the
true-martingale balance when its integrability conditions hold, are
preserved. A Noether identity is a restriction on symmetry-compatible
data; it is not an independent mechanism for selecting one representative
of an equivalence class of costs.

Even after removing such conventional freedoms, independently acted-on
simple gauge ideals retain the positive coefficients proved in
Proposition~\ref{prop:pcc-product-weights}. To select physical
couplings one must specify the candidate class modulo the declared
equivalences, fix algebra and field normalizations, derive the selection
functional from the chosen mother data, and solve its global comparison
problem. A strictly convex prescribed selector can give a unique
minimizer; strict convexity does not establish that nature uses that
selector. The companion particle analysis supplies a conditional
selection construction and its sensitivity, keeping this distinction
explicit.

\subsection{Quantum reconstruction and stationary probability currents}

A precise finite comparison is possible without identifying auxiliary
stochastic time with physical time. Let $Q$ be an irreducible
continuous-time Markov generator on a finite configuration set, with
rows summing to zero and invariant probabilities $\pi_i>0$. Set
$D_\pi=\operatorname{diag}(\pi_i)$ and choose an action scale
$\hbar_{\rm aux}>0$. The direct ground-state transform is
\begin{equation}\label{eq:sqi-quantum-transform}
 H_Q=-\hbar_{\rm aux}D_\pi^{1/2}QD_\pi^{-1/2},\qquad
 \Omega=(\sqrt{\pi_i})_i,\qquad H_Q\Omega=0.
\end{equation}
For this particular transform, self-adjointness is equivalent to
detailed balance:
\begin{equation}\label{eq:sqi-quantum-balance}
 H_Q=H_Q^\dagger
 \quad\Longleftrightarrow\quad
 \pi_iQ_{ij}=\pi_jQ_{ji}\quad\hbox{for all }i,j.
\end{equation}
To see this, multiply the matrix identity by the appropriate factors of
$D_\pi^{1/2}$. It becomes $D_\pi Q=Q^TD_\pi$. When it holds,
the quadratic form is
\begin{equation}\label{eq:sqi-dirichlet-energy}
 \langle D_\pi^{1/2}f,H_QD_\pi^{1/2}f\rangle
   =\frac{\hbar_{\rm aux}}2
      \sum_{i,j}\pi_iQ_{ij}|f_j-f_i|^2\geq0.
\end{equation}
It follows by expanding the square and using both stationarity and
the generator row sums. Connectedness gives a one-dimensional null
space, since equality forces $f$ to be constant on every edge.

Define the stationary edge current by
$J_{ij}=\pi_iQ_{ij}-\pi_jQ_{ji}$. The exact defect of Hermiticity is
\begin{equation}\label{eq:sqi-current-defect}
 (H_Q-H_Q^\dagger)_{ij}
      =-\hbar_{\rm aux}\frac{J_{ij}}{\sqrt{\pi_i\pi_j}}.
\end{equation}
In particular, stationary circulating probability cannot be retained
unchanged by this direct transform and at the same time produce a
self-adjoint closed-system Hamiltonian. Replacing $Q$ by its reversible
part changes the dynamics, although it preserves $\pi$. The companion
quantum analysis gives a quantitative error estimate for that replacement
and an inverse characterization of the finite Hamiltonians obtainable
in this way.

This statement uses ordinary configuration reversal, with all state
labels even. Odd variables, reversed external fields and an explicit
involution require the corresponding generalized balance calculation.
Nor does \eqref{eq:sqi-quantum-balance} forbid a dissipative quantum
completion with a bath. Such a completion has different data: for
example, a completely positive quantum dynamical semigroup rather
than the unchanged matrix in \eqref{eq:sqi-quantum-transform}. A
classical jump chain can be embedded into a Lindblad evolution
\cite{Lindblad1976} using
operators $\sqrt{Q_{ij}}\,|j\rangle\langle i|$ for $i\ne j$, but
additional dephasing and Hamiltonian terms can leave its diagonal
probabilities unchanged. This elementary nonuniqueness explains why
classical transition probabilities do not by themselves fix all
off-diagonal quantum evolution.

For example, fix two classical rates $r_{12},r_{21}>0$ and choose
the quantum jumps $\sqrt{r_{12}}|2\rangle\langle1|$ and
$\sqrt{r_{21}}|1\rangle\langle2|$. Add
$H_\omega=\hbar_{\rm aux}\omega Z/2$ and the dephasing operator
$\sqrt{\gamma/2}\,Z$, where $Z=\operatorname{diag}(1,-1)$,
$\omega\in\mathbb R$ and $\gamma\geq0$. In the Lindblad equation
each choice gives exactly
\begin{equation}\label{eq:sqi-lindblad-ambiguity}
 \dot\rho_{11}=-r_{12}\rho_{11}+r_{21}\rho_{22}, \qquad \dot\rho_{12}=-\left[\tfrac12(r_{12}+r_{21})
                             +\gamma+i\omega\right]\rho_{12}.
\end{equation}
The first identity follows from the two gain--loss terms. Their
anticommutators contribute half the total exit rate to the second,
the $Z$ jump contributes $-\gamma\rho_{12}$, and the Hamiltonian
commutator contributes $-i\omega\rho_{12}$. Thus all diagonal
preparations and observations have the same classical dynamics for
every $(\gamma,\omega)$, whereas a coherent preparation has
$\rho_{12}(t)=\rho_{12}(0)
\exp[-\{(r_{12}+r_{21})/2+\gamma+i\omega\}t]$.
The ambiguity remains even among completely positive,
trace-preserving evolutions.

Finally, a Hamiltonian matrix, a physical interpretation and a
measurement theory are distinct pieces of information. The finite
transform fixes a Hamiltonian after $Q$, $\pi$ and
$\hbar_{\rm aux}$ have been supplied. The physical clock and the
relation of this action scale to the measured Planck constant remain
to be derived or calibrated. A tensor-product structure, local
observables and quantum instruments must also be identified. A
four-dimensional interacting field reconstruction further requires
the appropriate physical Euclidean correlations and their continuum
properties. These requirements locate the next model-specific
calculations. They preserve the stochastic starting point without
equating an auxiliary reversible construction with a completed
quantum theory of the mother fields.

\section{Geometric control, quantum reconstruction, and the gravitational limit}
\label{app:fbc-geometric-control}

An optimal-control equation can select a stochastic law without selecting
the geometry on which that law is defined. To connect this selection to
gravity, one must distinguish a frame at a spacetime point, an entire
field configuration, and a physical history. This section establishes a
control--spectral correspondence on a fixed regulated configuration
space, constructs dynamics that preserve regular constraints, and gives
quantitative conditions for a separate gravitational matching step.
The final part treats reflection positivity in the time variable used
for reconstruction. These distinctions make it possible to develop the
proposal without identifying different variational problems.

\subsection{Fields, frames, and the state space}

For a spin manifold with a specified internal principal bundle, write
\(P=P_{\rm Spin}\times_M P_{\rm YM}\). A point of \(P\) specifies a
point of \(M\) and frames in its two fibres. A connection is a
Lie-algebra-valued one-form on a bundle; it is not an additional coordinate
of a frame point. A tetrad is a field, and a matter configuration is a
section of an associated bundle. Consequently the physical variables
\((e,\omega,A,\Phi)\) belong to a space of fields, denoted here by
\(\mathcal C\), rather than to the finite-dimensional manifold \(P\).
The derivative of a scalar function along a horizontal lift of a
spacetime direction is not the functional derivative of a functional
on \(\mathcal C\).

After a regulator has been chosen, let \(Q_N\) be a specified bosonic
configuration manifold. Its variables may include finitely many tetrad
components, connection links and matter coefficients. A lattice internal
gauge group acts on these variables. The choice of \(Q_N\), its metric,
reference measure and boundary conditions is part of the model. A
compact regular realization can be obtained only with explicit cutoffs
or compact variables; an unrestricted tetrad or scalar field is not
compact. Fermionic variables require a Grassmann or operator treatment.
Integrating them out gives an ordinary positive density only when the
resulting determinant or Pfaffian has the required sign.

An ordinary diffusion uses a positive covariance. Its Euclidean frame
group is \(\mathrm{Spin}(4)\), whereas the Lorentzian spin group covers
\(\mathrm{SO}^+(1,3)\). A general Lorentzian geometry does not come with
a canonical global Wick rotation. A Euclidean regulator and its possible
Lorentzian reconstruction must therefore be specified separately. For
basic scalar functions, a suitably defined horizontal Laplacian on a
Riemannian frame bundle projects to the base Laplace--Beltrami operator.
The term ``horizontal'' does not turn that operator into a Laplacian
on the space of field configurations.

Both It\^o and Stratonovich formulations are covariant when their
transformation rules and connection corrections are retained.
Stratonovich notation makes the ordinary chain rule explicit; it does
not justify dropping the correction needed to realize a chosen
Laplace--Beltrami generator \cite{StroockVaradhan1979}.

\subsection{A constraint-preserving regulated diffusion}

The following construction applies to regular finite constraints. It
does not assume that a discretization of the gravitational constraints
is regular or that its algebra closes.

\begin{proposition}[Diffusion on a regular constraint manifold]
\label{prop:fbc-constraint}
Let \(C:\mathcal U\subset\mathbb R^d\to\mathbb R^r\) be smooth,
with full row rank on the nonempty compact connected set
\(\mathcal S=C^{-1}(0)\), which has no boundary. Put
\[
 P=I-DC^T(DC\,DC^T)^{-1}DC,\qquad
 V_i(x)=P(x)e_i\quad(1\le i\le d).
\]
For \(\varepsilon>0\) and smooth \(u\) on \(\mathcal S\), the
Stratonovich equation
\begin{equation}\label{eq:fbc-constrained-sde}
 dX_t=-\nabla_{\mathcal S}u(X_t)\,dt
       +\sqrt{2\varepsilon}\sum_{i=1}^d V_i(X_t)\circ dW_t^i
\end{equation}
preserves \(C(X_t)=0\) and has backward generator
\(\varepsilon\Delta_{\mathcal S}
 -\nabla_{\mathcal S}u\cdot\nabla_{\mathcal S}\).
Its invariant probability has density proportional to
\(e^{-u/\varepsilon}\) relative to induced volume.
\end{proposition}
\begin{proof}
The rank condition makes \(P\) the smooth orthogonal projection onto
\(\ker DC=T\mathcal S\). Both drift and noise fields are tangent;
the Stratonovich chain rule gives \(dC(X_t)=0\). Smoothness and
compactness give a global diffusion. For an extension \(\widetilde f\)
of a smooth function on \(\mathcal S\), the extrinsic formula is
\[
 \sum_i V_iV_if
 =\operatorname{tr}(P D^2\widetilde f)
   +\left(\sum_i D_{Pe_i}(Pe_i)\right)\cdot D\widetilde f
 =\Delta_{\mathcal S}f.
\]
The middle vector is the mean-curvature vector with this Laplacian
convention. This proves the generator formula, including its first-order
geometric correction. The adjoint equation is
\(\partial_t\rho=\varepsilon\Delta_{\mathcal S}\rho+
\operatorname{div}_{\mathcal S}(\rho\nabla_{\mathcal S}u)\).
For \(\rho=Z^{-1}e^{-u/\varepsilon}\), the current
\(-\rho\nabla u-\varepsilon\nabla\rho\) vanishes. Compactness
makes \(Z\) finite. Ellipticity on the connected manifold gives
uniqueness of the invariant probability.
\end{proof}

For a compact internal gauge group acting isometrically, an invariant
cost and invariant diffusion preserve the algebra of gauge-invariant
observables. This formulation remains meaningful without treating the
whole quotient as a smooth manifold. A smooth quotient can instead be
used on a free, proper, regular stratum, with its induced metric and
volume factors retained. Singular orbits require a separate analysis.
The gravitational Hamiltonian and spatial-diffeomorphism constraints
are additional constraints: quotienting by internal frame rotations
does not impose them. A regulator must either preserve their algebra
or bound its violation and prove its disappearance in the limit.

\subsection{The exact quadratic control--spectral correspondence}

Work on a fixed compact connected Riemannian manifold \(Q\) without
boundary. The Laplacian has convention
\(\int f\Delta f\,dm=-\int|\nabla f|^2\,dm\), where
\(dm\) is Riemannian volume. All quantities in this subsection are
nondimensionalized. Let \(V\in C^\infty(Q)\), and let an adapted
drift \(a_t\in T_{X_t}Q\) have finite expected squared norm on each
finite time interval. Its generator and long-run cost are
\begin{equation}\label{eq:fbc-control-data}
 L^a f=\varepsilon\Delta f+a\cdot\nabla f,\qquad
 J(a)=\liminf_{T\to\infty}\frac1T\mathbb E
       \int_0^T\left(V(X_t)+\tfrac12|a_t|^2\right)dt.
\end{equation}
The drift penalty belongs in the running cost. The gradient power in
the Bellman equation is its convex dual, not an additional cost imposed
after the optimization. A local Euclidean realization has noise
amplitude \(\sqrt{2\varepsilon}\); amplitude \(\sigma\) would
give \(\varepsilon=\sigma^2/2\).

\begin{theorem}[Optimal feedback and the positive ground state]
\label{thm:fbc-ground-state}
The self-adjoint operator
\(\mathsf H_\varepsilon=-2\varepsilon^2\Delta+V\)
has a simple lowest eigenvalue \(\lambda_\varepsilon\) with a
strictly positive smooth eigenfunction \(h_\varepsilon\), normalized
by \(\int h_\varepsilon^2dm=1\). Set
\(u_\varepsilon=-2\varepsilon\log h_\varepsilon\). Then
\begin{equation}\label{eq:fbc-hjb}
 -\varepsilon\Delta u_\varepsilon
 +\tfrac12|\nabla u_\varepsilon|^2=V-\lambda_\varepsilon.
\end{equation}
The feedback \(a^*=-\nabla u_\varepsilon\) attains
\(\inf_a J(a)=\lambda_\varepsilon\), and its unique invariant law
is \(d\pi_\varepsilon=h_\varepsilon^2dm\). Writing
\(L^*=\varepsilon\Delta-\nabla u_\varepsilon\cdot\nabla\),
\begin{equation}\label{eq:fbc-spectral-transform}
 \mathsf H_\varepsilon-\lambda_\varepsilon
 =-2\varepsilon\,U L^*U^{-1},\qquad
 Uf=h_\varepsilon f:
 L^2(\pi_\varepsilon)\longrightarrow L^2(m).
\end{equation}
Here the star on \(L^*\) denotes the optimal policy, not the adjoint.
\end{theorem}
\begin{proof}
The Rayleigh quotient is
\begin{equation}\label{eq:fbc-rayleigh}
 \lambda_\varepsilon=inf_{\|h\|_2=1}
 \left(2\varepsilon^2\int|\nabla h|^2dm+\int Vh^2dm\right).
\end{equation}
Compactness of \(H^1(Q)\hookrightarrow L^2(Q)\) and weak lower
semicontinuity give a minimizer. Replacing it by its absolute value
does not increase the form. Elliptic regularity and the strong maximum
principle give a smooth strictly positive minimizer. Integration by
parts with \(v=hf\) and \(\mathsf H_\varepsilon h=\lambda h\)
gives
\[
 \langle v,(\mathsf H_\varepsilon-\lambda)v\rangle
       =2\varepsilon^2\int h^2|\nabla f|^2dm.
\]
Every lowest eigenfunction is therefore a multiple of \(h\), since
\(Q\) is connected. The logarithmic substitution gives
\[
 \Delta u=-2\varepsilon\left(\frac{\Delta h}{h}
                   -\frac{|\nabla h|^2}{h^2}\right),\qquad
 -\varepsilon\Delta u+\tfrac12|\nabla u|^2
                   =2\varepsilon^2\frac{\Delta h}{h}=V-\lambda.
\]
Completing the square, for every admissible drift,
\begin{equation}\label{eq:fbc-verification-identity}
 V+\tfrac12|a|^2+L^a u
      =\lambda+\tfrac12|a+\nabla u|^2.
\end{equation}
It\^o's formula has zero expected martingale term under the stated
integrability conditions. Integrating the identity gives
\[
 \frac1T\mathbb E\int_0^T(V+\tfrac12|a_t|^2)dt
 =\lambda+\frac1{2T}\mathbb E\int_0^T|a_t+\nabla u|^2dt
       -\frac{\mathbb Eu(X_T)-u(X_0)}T.
\]
The final term tends to zero because \(u\) is bounded. This proves
the lower bound and attainment for \(a^*\). The stationary equation
is \(\varepsilon\Delta\rho+\operatorname{div}(\rho\nabla u)=0\),
with a plus sign in the drift-divergence term; \(\rho=h^2\) has
zero current. Finally, expand
\((\mathsf H_\varepsilon-\lambda)(hf)\) and cancel the terms
proportional to \(f\). The remaining terms are
\(-2\varepsilon^2h\Delta f-4\varepsilon^2\nabla h\cdot\nabla f\),
which prove \eqref{eq:fbc-spectral-transform}.
\end{proof}

The theorem is a fixed-model verification result in the sense of
\cite{FlemingSoner2006}. The second-order term belongs to the diffusion
generator; the control Hamiltonian is a function of the state and
costate, not of \(\Delta u\). A constant shift \(V\mapsto V+b\)
changes \(\lambda_\varepsilon\mapsto\lambda_\varepsilon+b\)
but leaves \(h\), the feedback and the path law unchanged. Thus the
ergodic value cannot by itself identify a gravitational cosmological
constant. With dimensional coordinates, \(\varepsilon\) and \(u\)
have units length squared per time, while \(V\) and \(\lambda\)
have units length squared per time squared for this cost normalization.
A scalar curvature has units inverse length squared. Their matching
requires a dimensional coefficient and a physical clock; neither
\(\hbar\) nor \(\Lambda\) is fixed by a relabelling.

\subsection{A controlled zero-noise limit and its limitation}

\begin{proposition}[The selected first-order equation]
\label{prop:fbc-zero-noise}
For the preceding fixed compact model,
\(\lambda_\varepsilon\to\min_Q V\) as \(\varepsilon\downarrow0\).
If \(u_\varepsilon-u_\varepsilon(q_0)\) are uniformly bounded and
equicontinuous, every locally uniform subsequential limit \(u_0\)
is a viscosity solution of
\begin{equation}\label{eq:fbc-limit-hj}
 \tfrac12|\nabla u_0|^2=V-\min_Q V.
\end{equation}
\end{proposition}
\begin{proof}
The Rayleigh quotient gives \(\lambda_\varepsilon\ge\min V\).
A normalized smooth bump supported within distance \(\delta\) of a
minimum has gradient energy at most \(C\delta^{-2}\) and potential
energy at most \(\min V+\omega_V(\delta)\), with fixed local
geometry constants. Therefore
\(\lambda_\varepsilon\le\min V+
2C\varepsilon^2\delta^{-2}+\omega_V(\delta)\).
Taking \(\delta=\sqrt\varepsilon\) proves the limit.
Arzel\`a--Ascoli gives the subsequential limit of normalized values.
If a smooth test function \(\varphi\) touches \(u_0\) strictly
from above at \(q\), nearby maxima of
\(u_\varepsilon-\varphi\) satisfy
\(-\varepsilon\Delta\varphi+\tfrac12|\nabla\varphi|^2
-V+\lambda_\varepsilon\le0\). Passing to the limit gives the
viscosity subsolution inequality. Touching from below gives the reverse
inequality. A small strictifying perturbation treats non-strict contacts.
\end{proof}

This result neither proves smoothness of \(u_0\) nor supplies a global
power-series expansion. If smooth expansions are justified separately,
write both \(u_\varepsilon=u_0+\varepsilon u_1+\cdots\) and
\(\lambda_\varepsilon=\lambda_0+\varepsilon\lambda_1+\cdots\).
The first correction obeys
\(-\Delta u_0+\nabla u_0\cdot\nabla u_1=-\lambda_1\).
Omitting the eigenvalue correction is generally incorrect. A
deterministic gradient feedback is not, by itself, a derivation of a
constrained Hamiltonian theory on gravitational phase space.

A simple geometry shows why a curvature running cost is insufficient.
On \(M=S^2(r_1)\times S^2(r_2)\), use the product Riemannian metric,
trivial matter and internal fields, and \(V=R\). The scalar curvature
is the constant \(2/r_1^2+2/r_2^2\). For every \(\varepsilon\),
\(u=0\) and \(\lambda=R\) solve \eqref{eq:fbc-hjb} on the base
and on its basic horizontal lift. Yet the Ricci endomorphism has
eigenvalues \(1/r_1^2\) and \(1/r_2^2\). If \(r_1\ne r_2\),
the geometry is not Einstein for any cosmological constant. The
quadratic control Legendre map is still invertible. An assumption that
the characteristics already correspond to Palatini critical fields
would supply precisely the missing conclusion.

\subsection{An independent gravitational matching theorem}

In units \(c=1\), the normalized Lorentzian action to recover is
\begin{equation}\label{eq:fbc-einstein-action}
 S[g,\Phi]=\frac1{16\pi G}\int(R-2\Lambda)\sqrt{-g}\,d^4x
                   +S_{\rm m}[g,\Phi].
\end{equation}
For admissible variations with the boundary terms treated, its metric
equation is \(G_{\mu\nu}+\Lambda g_{\mu\nu}=8\pi G T_{\mu\nu}\),
where \(T_{\mu\nu}=-2(-g)^{-1/2}\delta S_{\rm m}/\delta g^{\mu\nu}\).
An integrand \(R-\lambda\) instead gives the coefficient
\(\lambda/2\) in the metric equation. In a first-order Palatini
description, the torsion-free conclusion additionally needs an invertible
tetrad, the stated connection class, and absence of a spin source or
other connection terms. Fermionic spin can source torsion.

The required connection to the mother model is convergence of the
derived action and its variations, with controlled boundaries and
constraints. Convergence of scalar values alone is insufficient:
\(r_N(x)=N^{-1}\sin(N^2x)\) converges uniformly to zero while
\(r_N'(0)=N\). The following local estimate states a useful sufficient
condition without assuming the limiting field equation as a consequence
of HJB.

\begin{proposition}[Local stability of a matched Einstein branch]
\label{prop:fbc-einstein-stability}
Let \(X,Y\) be Banach spaces of perturbations and equations after a
specified gauge and boundary realization. Suppose the reduced Einstein
Euler map near a solution is \(F(h)=Lh+N(h)\), where
\(L:X\to Y\) is a bounded linear isomorphism with bounded inverse.
Let \(K,M,\eta\ge0\), \(\|L^{-1}\|\le K\), \(N(0)=0\), and
\[
 \|N(h)\|\le M\|h\|^2,\qquad
 \|N(h)-N(k)\|\le2Mr\|h-k\|\quad(\|h\|,\|k\|\le r).
\]
Suppose an independently derived regulated Euler map is
\(F_N(h)=F(h)+r_N(h)\), with
\(\sup_{\|h\|\le r}\|r_N(h)\|\le\delta\) and Lipschitz
constant at most \(\eta\). If \(\delta>0\),
\(r=2K\delta\), \(KMr\le1/4\) and \(K\eta\le1/4\), then
\(F_N\) has a unique zero in the closed radius-\(r\) ball, and
\(\|h_N\|\le2K\delta\).
\end{proposition}
\begin{proof}
Use \(T(h)=-L^{-1}(N(h)+r_N(h))\). Its norm is at most
\(KMr^2+K\delta\le r/4+r/2=3r/4\), so it maps the ball into
itself. Its Lipschitz constant is at most
\(2KMr+K\eta\le3/4\). The contraction theorem gives the unique
fixed point, which is exactly a zero of \(F_N\).
\end{proof}

The proposition applies only after invertibility, gauge consistency and
the variation bounds have been established for an actual branch. It is
suited to nondegenerate Euclidean boundary problems; Lorentzian
initial-value problems instead require hyperbolic energy estimates and
constraint propagation. If gauge fixing introduces auxiliary equations,
their vanishing must be proved before a reduced solution is called a
solution of the ungauged field equations. The matched Palatini branch in
the main text supplies a candidate action to which such estimates may
be applied. A positive control cost cannot simply be substituted for
that action: Einstein stationary fields can be saddles, whereas the
ground-state small-noise problem selects minima of its specified cost.

\subsection{What reflection positivity does and does not supply}

The stationary reversible process in
Theorem~\ref{thm:fbc-ground-state} is reflection positive in its
auxiliary time. For a bounded future cylinder function \(F\), reversibility
and conditional independence of past and future given \(X_0\) imply
\begin{equation}\label{eq:fbc-aux-rp}
 \mathbb E[\overline{F(\vartheta X)}F(X)]
       =\int\big|\mathbb E[F\mid X_0=q]\big|^2d\pi_\varepsilon(q)
       \ge0,
\end{equation}
where \((\vartheta X)_t=X_{-t}\). The associated semigroup is
unitarily equivalent to
\(\exp[-t(\mathsf H_\varepsilon-\lambda_\varepsilon)/(2\varepsilon)]\).
This is a quantum-mechanical reconstruction in the chosen time, not a
four-dimensional gravitational reconstruction. A commutative Euclidean
probability law can support such a reconstruction: multiplication
observables and their Hamiltonian time translates need not commute.
Thus a noncommutative stochastic differential equation is a possible
additional construction, not a necessary replacement for every
classical Euclidean route to quantum theory.

For a physical Euclidean time reflection, the crossing interaction must
have the appropriate sign structure. The following finite construction
gives a direct sufficient condition.

\begin{proposition}[A positive crossing kernel]
\label{prop:fbc-crossing}
Let \(\nu\) be a finite positive measure on configurations in the
positive half, let \(S_+\) be real, and identify the negative half by
reflection. Suppose
\[
 K(x,y)=\sum_\alpha c_\alpha f_\alpha(x)\overline{f_\alpha(y)},
 \qquad c_\alpha\ge0,
\]
is real and nonnegative, and
\(Z^{-1}e^{-S_+(x)-S_+(y)}K(x,y)\nu(dx)\nu(dy)\) is a
probability measure. Assume absolute convergence permitting the displayed
integrals and sum. Then its reflection form is nonnegative for every
bounded positive-half observable \(F\).
\end{proposition}
\begin{proof}
Insert the expansion of \(K\) into the reflection form. It equals
\[
 Z^{-1}\sum_\alpha c_\alpha
 \left|\int F(x)f_\alpha(x)e^{-S_+(x)}\nu(dx)\right|^2\ge0.
\]
The nonnegative kernel hypothesis ensures an ordinary probability law;
the sum-of-squares representation supplies the additional reflection
property.
\end{proof}

For example, \(e^{\beta\cos(x-y)}\), \(\beta\ge0\), has
Fourier coefficients
\(I_n(\beta)=\sum_{k\ge0}(\beta/2)^{2k+|n|}/[k!(k+|n|)!]\ge0\).
It gives a compact \(U(1)\) crossing kernel. A scalar coupling
\(e^{Jxy}\) with \(J\ge0\) has the analogous power-series
representation whenever the confining half-actions make it integrable.
These examples identify a design condition for a matter--gauge regulator.
They do not establish that a fluctuating-tetrad gravitational action has
this representation.

Ordinary covariance positivity is weaker. The stationary Gaussian
covariance \(C(t)=e^{-t^2}\) is positive definite, since its Fourier
transform is nonnegative. For reflection times \(1,2\), however,
\begin{equation}\label{eq:fbc-rp-counterexample}
 \det\begin{pmatrix}C(2)&C(3)\\C(3)&C(4)\end{pmatrix}
             =e^{-20}-e^{-18}<0.
\end{equation}
It fails reflection positivity. A positive covariance or a bounded
conformal Hessian therefore cannot replace this test. Convergence of all
needed cylinder moments preserves each finite reflection inequality;
tightness alone does not ensure convergence of unbounded moments.
Full relativistic reconstruction requires the remaining regularity,
Euclidean symmetry, permutation and growth hypotheses of the selected
Osterwalder--Schrader theorem, with the physical observable algebra and
constraint realization \cite{OsterwalderSchrader1973,OsterwalderSchrader1975}.
Clustering adds the corresponding vacuum uniqueness property.

\subsection{Fluctuations, nonlinear penalties, and horizons}

A single measure on frame points cannot define joint field values at
two distinct spacetime points. On a genuine regulated field law, let
\(\xi=q-\bar q\) and suppose the localized value is exactly quadratic,
\(u=u(\bar q)+\tfrac12\xi^T K\xi\), \(K>0\). Then
\(\operatorname{Cov}(\xi)=\varepsilon K^{-1}\). For a nonlinear
value, this is only a Laplace approximation, requiring concentration,
nondegeneracy and bounds on higher derivatives. For the metric map,
the first-order term is
\(\delta g_{\mu\nu}=\eta_{ab}(\bar e^a_\mu\delta e^b_\nu+
\delta e^a_\mu\bar e^b_\nu)\); the exact expression also contains
\(\eta_{ab}\delta e^a_\mu\delta e^b_\nu\).
Thus the leading covariance is \(J\varepsilon K^{-1}J^T\), with
the field-to-metric derivative \(J\), rather than a factorization of
arbitrary four-point expectations. Already for
\(g=(e_0+\xi)^2\) and \(\xi\sim N(0,s^2)\),
\(\operatorname{Var}(g)=4e_0^2s^2+2s^4\). Gauge zero modes and
indefinite conformal modes must be treated before taking an inverse.

For a Hamiltonian power \(\gamma>1\), the running drift penalty is
\(|a|^q/q\), with \(q=\gamma/(\gamma-1)\). Convex duality gives
\[
 \inf_a\{\tfrac1q|a|^q+a\cdot\nabla u\}
       =-\tfrac1\gamma|\nabla u|^\gamma,\qquad
 a^*=-|\nabla u|^{\gamma-2}\nabla u.
\]
The noise is still linear diffusion. With the feedback fixed, its
Fokker--Planck equation is linear in the density. The drift need not be
an ordinary gradient, but \(\gamma=2\) is not its only gradient
case: for \(u(x)=x^2/2\) on the line it is the negative derivative
of \(|x|^\gamma/\gamma\). In two dimensions, \(u=(x^2+2y^2)/2\)
and \(\gamma=4\) give the vector field
\(b=(x^2+4y^2)(x,2y)\), with
\(\partial_xb_y-\partial_yb_x=-4xy\); it is not a gradient in
general. No universal Gibbs formula in \(u\) follows in that case.

A uniformly elliptic diffusion on a connected compact configuration
space communicates between open sets. A Lorentzian event horizon is a
causal boundary of physical spacetime, not an automatically absorbing
set of this auxiliary diffusion. Killing, reflection or degeneracy
changes its generator and invariant-law problem. Nor is relative
entropy alone an area law. If \(\pi(A)=p>0\), then
\(D(\pi(\cdot\mid A)\Vert\pi)=\log(1/p)\), which depends on
the probability weight. A probability supported on a hypersurface is
singular relative to a smooth volume law and has infinite relative
entropy. At equilibrium \(D(\pi\Vert\pi)=0\). None of these
quantities equals the nonzero black-hole entropy
\(k_Bc^3\operatorname{Area}/(4G\hbar)\) without additional physical
structure \cite{Wald1994}.

\subsection{A finite gauge model and the next construction}

Take four oriented \(U(1)\) links around one plaquette, with angles
\(\theta_e\), and gauge-invariant holonomy
\(\phi=\sum_{e=1}^4\theta_e\pmod{2\pi}\). A vertex rotation
adds its angle to an outgoing link and subtracts it from an incoming
link. Therefore \(\phi\) and any function of it satisfy the
infinitesimal Gauss constraints. With
\(V(\phi)=1-0.6\cos\phi\), the invariant ground-state problem is
\begin{equation}\label{eq:fbc-plaquette}
 [-8\varepsilon^2\partial_\phi^2+V(\phi)]h=\lambda h,
 \quad u=-2\varepsilon\log h,
 \quad -4\varepsilon u''+2(u')^2=V-\lambda.
\end{equation}
The factor four comes from
\(\sum_e\partial_{\theta_e}^2 f(\phi)=4f''(\phi)\).
This is an actual compact gauge-link model; it is not a tetrad or
graviton model. Its numerical comparison below uses synthetic inputs.

\begin{table}[tbp]
\centering
\caption{Synthetic plaquette spectral calculation at 512 periodic points. Residuals compare the numerical value with the continuum HJB equation; the convergence order uses the last two meshes, not a certified error enclosure.}
\label{tab:fbc-numerical}
\begin{tabular}{rrrr}
\hline
$\varepsilon$ & $\lambda$ & HJB residual & observed order \\
\hline
0.2 & 0.687136818 & $9.80\times10^{-5}$ & 1.999 \\
0.4 & 0.870700110 & $1.56\times10^{-5}$ & 2.000 \\
0.8 & 0.965051911 & $2.96\times10^{-6}$ & 2.000 \\
\hline
\end{tabular}
\end{table}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{frame_control_bridge_20261028.pdf}
\caption{Synthetic periodic-plaquette calculation. The same specified
potential fixes the positive ground state, optimal feedback and invariant
density at each noise scale. Mesh refinement tests the continuum Bellman
residual. This residual converges with discretization
error; a finite-difference chain rule is not treated as an exact continuum
identity. These are numerical consistency tests, not gravitational data.}
\label{fig:fbc-plaquette}
\end{figure}

For a larger regulator, compact internal gauge invariance can be proved
before solving the spectral problem: the operator commutes with the
group action, and uniqueness of its normalized positive ground state
forces that state to be invariant. The remaining gravitational work is
to construct the tetrad--connection constraint realization, derive a
common effective action with first-variation bounds, and verify a
physical-time reflection-positive family with a controlled continuum
limit. Appendix~\ref{app:gbc-closure} carries out the independent
coframe--connection variation on an exact Einstein branch and the
constraint reduction and ultraviolet construction in the free sector.
It also gives an explicit obstruction for a different, four-derivative
quantum candidate. None of these results selects a unique interacting
quantum-gravity theory or determines all its physical constants.

\section{Einstein branches, a quantitative response bound, and a free gravitational limit}
\label{app:gbc-closure}

A controlled gravitational construction must specify the field variables,
the equations that constrain them, and the limit in which quantum states
are defined. These are different requirements. This appendix treats the
constant-weight geometric sector of the explicit Cartan action
\eqref{eq:so5_positive_action}. It first verifies a family of exact
Einstein critical points with an independent connection. It then computes
the response error and a quantum obstruction for its torsionless quadratic
restriction. An exact nonlinear initial-data family then makes the
curvature correction for constraint-preserving stochastic sampling explicit.
Finally, it removes the spatial ultraviolet cutoff in the
two-derivative free physical sector. The last construction describes free
gravitational waves, not the interacting mother theory.

\subsection{Exact Einstein critical points of the independent-connection sector}

The variables here are a nondegenerate solder form \(e\) and an independent
\(SO(4)\) connection \(\omega\) on the orthonormal frame bundle of an
oriented four-dimensional Euclidean manifold. Local sections give the
coframes used in the formulas; a global coframe on the base is not required.
Let \(S_g=w_*S_{\mathrm c}\), where \(w_*>0\) is held fixed. Matter
fields and any scalar that would make \(w_*\) vary are absent from this
sector. Variations have compact support, or the manifold is closed.

\begin{proposition}[An exact Einstein branch of the Cartan sector]
\label{prop:gbc-einstein-branch}
Every smooth Einstein metric with
\(\operatorname{Ric}(g)=3\ell^{-2}g\), equipped with its solder form
and Levi--Civita connection, is a critical point of \(S_g\)
under independent variations of both \(e\) and \(\omega\).
The coframe and connection equation residuals vanish identically.
\end{proposition}
\begin{proof}
The torsion vanishes. Decompose the curvature as
\begin{equation}\label{eq:gbc-weyl-curvature}
 R^{ab}=C^{ab}+\ell^{-2}e^a\wedge e^b,
 \qquad F_{\mathrm c}^{ab}=C^{ab},\qquad F_{\mathrm c}^{a5}=0,
\end{equation}
where \(C\) is the Weyl tensor. With the coframe fixed, an independent
connection variation gives \(\delta F^{ab}=D_\omega\delta\omega^{ab}\).
Terms involving \(\delta F^{a5}\) have zero first variation because
\(F^{a5}=0\). Integration by parts reduces the connection equation to
\(D_\omega\star C^{ab}=0\). The contracted differential Bianchi identity
gives
\(\nabla^\mu R_{\mu\nu\rho\sigma}
=\nabla_\rho R_{\nu\sigma}-\nabla_\sigma R_{\nu\rho}=0\);
the constant-curvature part is parallel. This proves that equation.

For a coframe variation at fixed \(\omega\), the explicit curvature
variation is
\(\delta F^{ab}=-\ell^{-2}(\delta e^a\wedge e^b+e^a\wedge\delta e^b)\).
Its contraction with \(C^{ab}\) vanishes by the trace-free property of
the Weyl tensor. It remains essential to vary the Hodge operator. Its
contribution is proportional to the Yang--Mills stress tensor of \(C\),
which vanishes by the four-dimensional algebraic identity
\begin{equation}\label{eq:gbc-weyl-stress}
 C_{\mu\alpha\beta\gamma}C_\nu{}^{\alpha\beta\gamma}
       =\tfrac14 g_{\mu\nu}C_{\alpha\beta\gamma\delta}
                              C^{\alpha\beta\gamma\delta}.
\end{equation}
One way to see the identity is to split the curvature operator on
two-forms into its self-dual and anti-self-dual blocks. The Weyl operator
preserves these orthogonal blocks. In an orthonormal internal basis,
each corresponding two-form is self-dual or anti-self-dual, and satisfies
\(F_{\mu\rho}F_\nu{}^\rho=g_{\mu\nu}F_{\rho\sigma}F^{\rho\sigma}/4\).
Summing these identities proves \eqref{eq:gbc-weyl-stress}; the pair
symmetry of \(C\) identifies the internal and spacetime contractions.
The torsion term again has zero first variation. Both independent
Euler equations therefore vanish.
\end{proof}

This family contains more than the flat Cartan connection on the round
four-sphere. The product \(S^2(r)\times S^2(r)\), with
\(r=\ell/\sqrt3\), has nonzero Weyl curvature and satisfies
\begin{equation}\label{eq:gbc-product-values}
 |C|^2=48\ell^{-4},\qquad
 \operatorname{Vol}=16\pi^2\ell^4/9,\qquad
 S_g=\frac{32\pi^2w_*}{3g_{\mathrm c}^2}.
\end{equation}
Indeed, each surface has sectional curvature \(3\ell^{-2}\), so that
\(|\operatorname{Rm}|^2=72\ell^{-4}\), whereas the constant-curvature
Einstein component has squared norm \(24\ell^{-4}\).
This is an exact critical point, with zero Einstein-equation residual
and positive action. The round sphere has zero action on a different
topology; that comparison does not decide local minimality on the product
manifold. The calculation does not bound the distance of a generic
Cartan solution from the Einstein branch, or prove stability of that branch.
If the weight is a dynamical scalar function, its equation contains
\(w'(\sigma)|C|^2\); it must be satisfied separately. Nor does a family
of exact solutions determine the full Hamiltonian constraint algebra of
the independent-connection theory.

\subsection{The actual coefficient and the linear Einstein response error}

Now restrict to the torsionless metric theory and freeze the common
weight. A flat expansion additionally requires a declared cancellation
of the vacuum energy. The original Cartan branch has
\(\Lambda_E=3\ell^{-2}\), so flatness is not a consequence of that
unmodified action. In this vacuum-matched restriction, the coefficients
in \eqref{eq:joint_tree_matching} give
\begin{equation}\label{eq:gbc-actual-length}
 M_{\mathrm P}^2:=\frac1{8\pi G}
 =\frac{w_*}{g_{\mathrm c}^2\ell^2},\qquad
 \alpha_3=\frac{w_*}{8g_{\mathrm c}^2},\qquad
 \frac{8\alpha_3}{M_{\mathrm P}^2}=\ell^2.
\end{equation}
Thus a change of the common weight alone cannot suppress the relative
four-derivative term. With a dimensionless metric perturbation
\(\gamma_{\mu\nu}=2h_{\mu\nu}/M_{\mathrm P}\), the positive Euclidean
quadratic form on a transverse, traceless polarization is
\begin{equation}\label{eq:gbc-inverse-kernel}
 S_{2,\ell}[h]=\tfrac12\int h(-p)K_\ell(p)h(p)\,\dd p,
 \qquad K_\ell(p)=p^2(1+\ell^2p^2).
\end{equation}
Here \(p\) is a Euclidean four-momentum and \(c=1\). The normalization
follows by substituting \(\gamma=2h/M_{\mathrm P}\) into
\eqref{eq:shared_scalar_tt_quadratic} and using the Euclidean sign
with a positive \(p^4\) term. This sign is fixed for the following
calculation; it is not an assertion about every Lorentzian continuation.

\begin{proposition}[A sharp response bound and a reflection obstruction]
\label{prop:gbc-response-obstruction}
Let a Euclidean transverse, traceless source \(J\) have Fourier support
in \(0<p_{\min}\le |p|\le P\), and put
\(h_\ell=K_\ell^{-1}J\), \(h_0=(p^2)^{-1}J\).
For any common positive spectral weight defining an \(L^2\) norm,
\begin{equation}\label{eq:gbc-response-bound}
 \|h_\ell-h_0\|\le
 \frac{\ell^2P^2}{1+\ell^2P^2}\,\|h_0\|.
\end{equation}
The multiplier bound is sharp. Nevertheless, for every \(\ell>0\),
the Gaussian covariance \(\hbar K_\ell^{-1}\) on unrestricted
Euclidean time fails reflection positivity even in a single nonzero
spatial transverse, traceless mode.
\end{proposition}
\begin{proof}
Pointwise in Fourier space,
\(h_\ell-h_0=-[\ell^2p^2/(1+\ell^2p^2)]h_0\).
The bracketed multiplier increases with \(p^2\); multiplication,
squaring and integration prove \eqref{eq:gbc-response-bound}. A mode
at \(|p|=P\) gives equality on a discrete spectrum, and wave packets
concentrating there approach equality on a continuous spectrum.

To test reflection, use the full time-frequency covariance, without
the band restriction imposed on the comparison source. Partial fractions
give
\begin{equation}\label{eq:gbc-negative-residue}
 \frac{\hbar}{p^2(1+\ell^2p^2)}
       =\frac{\hbar}{p^2}-\frac{\hbar}{p^2+\ell^{-2}}.
\end{equation}
At fixed spatial frequency \(a=|k|>0\), let
\(b=(a^2+\ell^{-2})^{1/2}>a\). Fourier inversion in Euclidean time
gives
\(C_\ell(t,k)=\hbar e^{-a|t|}/(2a)-\hbar e^{-b|t|}/(2b)\).
For \(0<t_1<t_2\), choose
\(c_1=e^{-at_2}\), \(c_2=-e^{-at_1}\). Then
\begin{equation}\label{eq:gbc-negative-reflection}
 \mathcal Q_\ell:=\sum_{i,j=1}^2c_i c_j C_\ell(t_i+t_j,k)
 =-\frac{\hbar}{2b}
   \bigl(e^{-at_2-bt_1}-e^{-at_1-bt_2}\bigr)^2<0.
\end{equation}
The positive massless contribution cancels exactly, and the remaining
square is nonzero since \((b-a)(t_2-t_1)>0\).
Smooth time tests concentrated at the two positive times preserve the
strict inequality, by continuity. Thus the failure is not an artifact
of using point evaluations. A positive covariance in the usual
probabilistic sense is insufficient for positive quantum reconstruction.
\end{proof}

For example, \(P\ell=0.1,0.3,1\) give the exact relative bounds
\(1/101,9/109,1/2\), respectively. They are linear Euclidean
source-response errors, not nonlinear Lorentzian evolution errors.
With \(a=\ell=\hbar=1\) and \((t_1,t_2)=(1,2)\), the negative
reflection form is approximately \(-4.40215496\times10^{-5}\).
Figure~\ref{fig:gbc-response} displays these specified calculations.
Reversing the sign of the \(p^4\) term instead makes the quadratic
form negative for \(p^2>\ell^{-2}\). Neither extrapolation of this
local metric truncation is a positive ultraviolet quantum completion.
The negative-residue issue is a standard difficulty of higher-derivative
gravity \cite{Stelle1977}; here its coefficient and a strict reflection
test are obtained for the specified Cartan restriction.
The obstruction does not exclude a different independent-connection,
nonlocal, or enlarged-field completion, whose physical covariance would
have to be derived afresh. Keeping the term only as a low-energy
expansion also makes no claim about that completion.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{gravitational_branch_response_20261028.pdf}
\caption{Specified quadratic gravitational sector, with synthetic
dimensionless inputs. Left: the exact maximum relative source-response
error and its quadratic upper bound. Right: the magnitude of a strictly
negative reflection form, with \(a=\hbar=1\) and reflection times
\(1,2\). The curves are evaluations of
\eqref{eq:gbc-response-bound} and \eqref{eq:gbc-negative-reflection};
they are not observational measurements.}
\label{fig:gbc-response}
\end{figure}

\subsubsection{The response that remains controlled at low momentum}
\label{subsec:low-momentum-remainder-20261117}

The reflection test concerns the full frequency dependence of the
displayed higher-derivative covariance. A separate question is how
accurately its linear response can be approximated in a prescribed
low-momentum band. This distinction allows one to quantify the
effective response while retaining the positivity obstruction.

For a nonzero Euclidean momentum, write $x=\ell^2p^2\geq0$ and
let $D_0(p)>0$ be the Einstein transverse-traceless covariance with
the same normalization. The quadratic branch and its first expansion are
\begin{equation}
 D_{\rm quad}(p)=\frac{D_0(p)}{1+x},\qquad
 D_1(p)=D_0(p)(1-x),\qquad
 \frac{D_{\rm quad}(p)-D_1(p)}{D_0(p)}=\frac{x^2}{1+x}.
 \label{eq:lm17-remainder}
\end{equation}
The identity follows by multiplying by $1+x$:
$1-(1-x)(1+x)=x^2$. Therefore, on $\ell|p|\leq\varepsilon$,
\begin{equation}
 0\leq\frac{D_{\rm quad}-D_1}{D_0}\leq\varepsilon^4,
 \qquad
 \frac{|D_{\rm quad}-D_1|}{D_{\rm quad}}=x^2\leq\varepsilon^4.
 \label{eq:lm17-relative-bounds}
\end{equation}
For $\varepsilon<1$, the approximate multiplier $1-x$ is positive
throughout that band. This is a pointwise multiplier statement;
it is not time-reflection positivity of a complete covariance.
The error is relative to the specified quadratic branch, so loop
corrections, other operators, changing backgrounds and nonlinear
backreaction are not included in it. In particular this estimate does
not repair the negative reflection form or construct an interacting
quantum Hilbert space.

\subsection{Linear gravitational constraints on field configurations}

The two-derivative physical sector can nevertheless be completed as a
free theory. Take a flat spatial torus of side \(2\pi\), use its
normalized volume measure, and fix the homogeneous modes. Fixing them
removes zero-frequency oscillators, which would have no normalizable
stationary Gaussian law. The spatial metric and its canonical momentum
are genuine tensor fields, rather than a single point of a frame bundle.
To first order the vacuum constraints, up to nonzero fixed normalizations,
are
\begin{equation}\label{eq:gbc-linear-constraints}
 C_H^{(1)}=\partial_i\partial_jh_{ij}-\Delta h_{ii}=0,
 \qquad C_i^{(1)}=\partial_j\pi_{ij}=0.
\end{equation}
For a nonzero spatial Fourier vector \(k\), define
\begin{equation}\label{eq:gbc-TT-projector}
 P_{ij}(k)=\delta_{ij}-\frac{k_i k_j}{|k|^2},\qquad
 \mathcal P_{ij,kl}(k)
 =\tfrac12(P_{ik}P_{jl}+P_{il}P_{jk}-P_{ij}P_{kl}).
\end{equation}
The symbol \(\mathcal P\) here is a tensor projector, not the frame
bundle or the momentum cutoff \(P\) in the preceding bound.

\begin{proposition}[Constraint-preserving free field dynamics]
\label{prop:gbc-linear-dynamics}
On symmetric spatial tensors \(\mathcal P(k)\) is an orthogonal
rank-two projector onto the transverse, traceless subspace. Restricting
both \(h\) and \(\pi\) to this subspace satisfies all constraints
\eqref{eq:gbc-linear-constraints}. The linearized constraint brackets
vanish. After gauge reduction the two-derivative Einstein action is a
collection of canonical oscillators with frequencies \(\omega_a=|k_a|\).
For any finite spatial cutoff their Euclidean vacuum law is the invariant
law of
\begin{equation}\label{eq:gbc-OU}
 \dd q_a=-\omega_aq_a\,\dd\tau+\sqrt\hbar\,\dd W_a,
 \qquad \operatorname{Var}(q_a)=\frac{\hbar}{2\omega_a}.
\end{equation}
Both the free Hamiltonian motion and this stochastic motion remain in
the linear constraint surface.
\end{proposition}
\begin{proof}
Since \(P^2=P=P^T\), \(Pk=0\) and \(\operatorname{tr}P=2\),
\(\mathcal P\) is self-adjoint, removes the transverse trace, and
annihilates longitudinal tensors. Its image consists of symmetric
trace-free tensors on a two-dimensional plane, a space of dimension two.
It acts as the identity there, proving idempotence and the rank claim.
The constraints then vanish mode by mode. The Hamiltonian constraint
is linear in \(h\), while the momentum constraints are linear in
\(\pi\); brackets within either family vanish. Their mixed bracket
is zero because the scalar symbol annihilates a spatial gauge variation:
\begin{equation}\label{eq:gbc-mixed-bracket}
 (k_i k_j-|k|^2\delta_{ij})(k_i\xi_j+k_j\xi_i)=0.
\end{equation}
These are the linearized brackets, not the nonlinear hypersurface
deformation algebra.

Orthonormal real Fourier functions and polarizations, together with
\(\gamma=2h/M_{\mathrm P}\), reduce the Lorentzian action to
\(\tfrac12\sum_a\int(\dot q_a^2-\omega_a^2q_a^2)\,\dd t\).
The Hamiltonian is \(\tfrac12\sum_a(p_a^2+\omega_a^2q_a^2)\);
its motion preserves this reduced space. Put
\(\varepsilon=\hbar/2\), \(u_K=\tfrac12\sum_a\omega_aq_a^2\) and
\(V_K=\tfrac12\sum_a\omega_a^2q_a^2\). Direct differentiation gives
\begin{equation}\label{eq:gbc-oscillator-control}
 -\frac\hbar2\Delta u_K+\frac12|\nabla u_K|^2
       =V_K-\lambda_K,\qquad
 \lambda_K=\frac\hbar2\sum_a\omega_a.
\end{equation}
The associated Schr\"odinger ground state is proportional to
\(\exp[-\sum_a\omega_aq_a^2/(2\hbar)]\). Its square is the invariant
Gaussian density of \eqref{eq:gbc-OU}, as follows either from the
Fokker--Planck equation or from
\(\frac{\dd}{\dd\tau}\mathbb E q_a^2
=-2\omega_a\mathbb E q_a^2+\hbar\).
All field increments are transverse and traceless. The constraints are
linear, so their It\^o second-derivative correction is zero.
\end{proof}

Euclidean time has a physical interpretation here because the specified
quadratic Lorentzian action fixes the frequencies and its Wick rotation
has this same covariance. This identification is additional to the
abstract control construction. The original process does not uniquely
select a physical clock. Moreover, transverse and traceless noise alone
does not preserve nonlinear gravitational constraints: their quadratic
terms and their It\^o Hessian terms are generally nonzero.
For example, take an exactly flat spatial metric and its ADM canonical
momentum density \(\Pi^{11}=A\cos z\), \(\Pi^{22}=-A\cos z\), with
all other components zero. This density is conjugate to the full spatial
metric, before the constant canonical rescaling used for \(h\).
The momentum constraint and every linear constraint vanish, but
the exact vacuum ADM Hamiltonian density is
\begin{equation}\label{eq:gbc-nonlinear-counterexample}
 \mathcal H=16\pi G(\Pi^{ij}\Pi_{ij}-\tfrac12(\operatorname{tr}\Pi)^2)
           =32\pi G A^2\cos^2z,
\end{equation}
which is not identically zero for \(A\ne0\), although it vanishes at
the nodes of \(\cos z\). Here the determinant of the spatial
metric is one and its scalar curvature is zero. Higher-order corrections
to the geometry and the global constraints are therefore indispensable;
linear constraint preservation does not establish nonlinear
linearization stability on this compact background.

\subsection{An exact nonlinear constraint family and its stochastic sampling}
\label{subsec:ncf28-nonlinear}

The preceding counterexample leaves a constructive question: can the
trace of the extrinsic curvature compensate its shear while preserving
the momentum constraint? For a spatially varying polarization with
constant norm, the answer is explicit. The construction below concerns
the Lorentzian two-derivative Einstein sector with a specified positive
cosmological constant. It does not identify its initial-data space with
that of the independent-connection mother action.

Fix a length \(L_0\), set \(c=1\), and use dimensionless coordinates on
\(\mathbb T^3=(\R/2\pi\mathbb Z)^3\). The physical spatial metric is
\(L_0^2\delta_{ij}\). In the dimensionless equations below,
\(\gamma_{ij}=\delta_{ij}\), \(K_{ij}\) denotes \(L_0\) times the
physical orthonormal components of the extrinsic curvature, and
\(\Lambda=L_0^2\Lambda_E>0\). Thus the original Cartan value can be
retained as \(\Lambda=3(L_0/\ell)^2\); no flat-spacetime vacuum
subtraction is used here. A flat spatial slice need not have a flat
spacetime development. With either consistent overall sign convention
for \(K\), the vacuum initial constraints are
\begin{equation}\label{eq:ncf28-adm}
 \mathcal C:=\operatorname{Scal}(\gamma)+(\operatorname{tr}_\gamma K)^2
       -|K|_\gamma^2-2\Lambda=0,\qquad
 \mathcal M_i:=\nabla^j(K_{ij}-\gamma_{ij}\operatorname{tr}_\gamma K)=0.
\end{equation}
These are nonlinear constraints of Einstein gravity. They are not the
additional connection or matter constraints of the unreduced theory.

\begin{proposition}[Exact spatially varying nonlinear initial data]
\label{prop:ncf28-exact}
Let \(a\in\R\), \(k\in\mathbb Z\), and let \(\psi\) be any smooth
\(2\pi\)-periodic real function. Put \(z=x^3\),
\(\vartheta(z)=kz+\psi(z)\), and define
\begin{equation}\label{eq:ncf28-family}
 Q(\vartheta)=
 \begin{pmatrix}\cos\vartheta&\sin\vartheta&0\\
 \sin\vartheta&-\cos\vartheta&0\\0&0&0\end{pmatrix},\qquad
 \tau(a)=\sqrt{3(a^2+\Lambda)},\qquad K=aQ+\tfrac13\tau(a)I.
\end{equation}
Then \((\gamma,K)\) satisfies every equation in
\eqref{eq:ncf28-adm} pointwise. The parameter \(\tau\) is the mean
curvature, not a time coordinate.
\end{proposition}
\begin{proof}
The entries of \(Q\) are periodic even when \(\vartheta\) has winding
number \(k\). Direct multiplication gives
\(\operatorname{tr}Q=0\), \(Q_{i3}=0\), and \(|Q|^2=2\).
Only \(z\) varies, so \(\partial^jQ_{ij}=\partial_zQ_{i3}=0\).
Since \(a\) and \(\tau\) are spatial constants, the momentum
constraint vanishes. The metric is flat, and
\begin{equation}\label{eq:ncf28-cancellation}
 \operatorname{tr}K=\tau,\qquad |K|^2=2a^2+\tfrac13\tau^2,
 \qquad \mathcal C=\tfrac23\tau^2-2a^2-2\Lambda=0.
\end{equation}
The last equality uses the stated choice of \(\tau\). No expansion
in \(a\) or derivatives of \(\psi\) is involved.
\end{proof}

The norm of the shear is fixed on each slice, while its orientation may
vary freely with \(z\). This is why its divergence and the scalar
constraint can be satisfied simultaneously. The family is infinite
dimensional through \(\psi\), but has a fixed flat spatial metric and
special shear. It is not an open set of general gravitational initial
data. Replacing the rotating pair by a lone cosine would make its norm
spatially variable and would invalidate \eqref{eq:ncf28-cancellation}
with a constant mean curvature.

We next allow the amplitude and the phase profile to fluctuate. This
tests the compatibility between a stochastic law and the nonlinear
constraints. The parameter \(s\) below is an auxiliary sampling
parameter. No identification with proper time, lapse evolution or a
Lorentzian Einstein trajectory is made. Choose smooth periodic
functions \(e_j\), independent Brownian motions \(B_0,\ldots,B_m\),
and positive rates \(\beta_j\). Set
\(\vartheta_s(z)=kz+\sum_{j=1}^m x_j(s)e_j(z)\).
For fixed real noise amplitudes \(\sigma_j\), let
\begin{equation}\label{eq:ncf28-parameter-law}
 \dd a=-\beta_0a\,\dd s+\sigma_0\,\dd B_0,\qquad
 \dd x_j=-\beta_jx_j\,\dd s+\sigma_j\,\dd B_j.
\end{equation}
Write \(b_a=-\beta_0a\),
\(b_\vartheta(z)=-\sum_j\beta_jx_je_j(z)\), and
\(v(z)=\sum_j\sigma_j^2e_j(z)^2\). Let
\(R=\partial_\vartheta Q\), so that
\(\partial_\vartheta^2Q=-Q\), \(Q:R=0\), and \(|R|^2=2\).

\begin{proposition}[A stochastic law on the nonlinear family]
\label{prop:ncf28-stochastic}
For every finite \(m\), reconstructing \(K_s\) by
\eqref{eq:ncf28-family} from \eqref{eq:ncf28-parameter-law} gives
smooth spatial initial data satisfying \eqref{eq:ncf28-adm} at all
sampling times, almost surely. Its It\^o differential is
\begin{equation}\label{eq:ncf28-ito}
\begin{aligned}
 \dd K={}&\left[b_aK_a+a b_\vartheta R
       +\frac{\sigma_0^2\tau''}{6}I-\frac{a v}{2}Q\right]\dd s
       +\sigma_0K_a\,\dd B_0
       +aR\sum_{j=1}^m\sigma_je_j\,\dd B_j,\\
 K_a={}&Q+\tfrac13\tau'I,\qquad
 \tau'=\frac{3a}{\tau},\qquad \tau''=\frac{9\Lambda}{\tau^3}.
\end{aligned}
\end{equation}
If both curvature-drift terms
\(\sigma_0^2\tau''I/6-avQ/2\) are omitted, the remaining drift and
noise are tangent to the scalar constraint at the family, but their
It\^o generator satisfies
\begin{equation}\label{eq:ncf28-defect}
 (\mathcal L_{\mathrm{omit}}\mathcal C)(a,z)
 =-\frac{2\sigma_0^2\Lambda}{a^2+\Lambda}-2a^2v(z).
\end{equation}
The complete generator instead has \(\mathcal L\mathcal C=0\)
there. In particular, nonzero amplitude noise makes the omitted-drift
defect strictly negative for every \(a\).
\end{proposition}
\begin{proof}
For \(\Lambda>0\) the map from \((a,x_1,\ldots,x_m)\) to \(K\)
is smooth everywhere. The parameter processes are global continuous
Ornstein--Uhlenbeck processes. Proposition~\ref{prop:ncf28-exact}
therefore proves the pathwise constraint assertion simultaneously for
all \(z\) and \(s\). The multivariable It\^o formula gives
\eqref{eq:ncf28-ito}; independence removes the mixed quadratic
variations between amplitude and phase.

For a symmetric increment \(H\), the first and second derivatives of
the scalar constraint at the fixed metric are
\begin{equation}\label{eq:ncf28-derivatives}
 D\mathcal C_K[H]=2\tau\operatorname{tr}H-2K:H,\qquad
 \tfrac12D^2\mathcal C_K[H,H]=(\operatorname{tr}H)^2-|H|^2.
\end{equation}
Both \(K_a\) and \(aR\) are tangent: substitution of
\(\tau\tau'=3a\) gives \(D\mathcal C_K[K_a]=0\), while
\(\operatorname{tr}R=Q:R=0\) gives \(D\mathcal C_K[aR]=0\).
For the independent amplitude and phase noise, the total half-Hessian
contribution is
\begin{equation}\label{eq:ncf28-hessian}
 \sigma_0^2\left(\tfrac23(\tau')^2-2\right)-2a^2v
 =-\frac{2\sigma_0^2\Lambda}{a^2+\Lambda}-2a^2v.
\end{equation}
The omitted drift has zero first-derivative contribution, proving
\eqref{eq:ncf28-defect}. The two added drift terms contribute exactly
\begin{equation}\label{eq:ncf28-drift-cancellation}
 D\mathcal C_K\!\left[\frac{\sigma_0^2\tau''}{6}I
                   -\frac{av}{2}Q\right]
 =\frac{2\sigma_0^2\Lambda}{a^2+\Lambda}+2a^2v.
\end{equation}
This cancels \eqref{eq:ncf28-hessian}. The momentum constraint also
remains zero: the off-diagonal entries in the third column vanish,
and its remaining entry after trace subtraction is independent of
\(z\). This argument applies to the reconstructed paths directly,
without assuming that the parameterization is injective.
\end{proof}

The strict positivity of \(\Lambda\) is used for smooth sampling at
\(a=0\). Indeed, \(\sup_a\tau''(a)=\sqrt{3/\Lambda}\), so there
is no uniform second-derivative bound as \(\Lambda\downarrow0\).
At exactly \(\Lambda=0\), the positive root is
\(\sqrt3|a|\), and the ordinary smooth It\^o formula does not apply
through zero. Choosing the different, signed branch \(\tau=\sqrt3a\)
gives a smooth constraint family; retaining the absolute-value branch
requires its local-time term. Neither change may be silently substituted
into the positive-\(\Lambda\) proposition.

For a dimensionless synthetic calculation, take \(\Lambda=3/4\),
\(k=1\), \(e_1(z)=\cos z\), \(e_2(z)=\sin 2z\),
\((\beta_0,\beta_1,\beta_2)=(0.7,1.1,1.7)\), and
\((\sigma_0,\sigma_1,\sigma_2)=(0.4,0.3,0.2)\).
From \((a,x_1,x_2)=(0.6,0.2,-0.15)\), exact Gaussian transitions
of the three parameter processes with step \(1/128\) give 513
states over \(0\le s\le4\). On 257 equally spaced spatial points,
the largest directly evaluated \(|\mathcal C|\) is
\(2.23\times10^{-15}\), rounded upward. A separate Fourier
differentiation of the momentum tensor gives a largest residual below
\(1.33\times10^{-13}\). These floating-point diagnostics illustrate
the identities; they are not bounds on an uncomputed spacetime evolution.

At the specified initial state and \(z=0.8\),
\(v=0.0836519170123371\) and
\(\mathcal L_{\mathrm{omit}}\mathcal C=-0.276445596465099\).
An independent three-node Gaussian quadrature in each of the three
noise directions evaluates one ambient Euler step. At steps
\(10^{-2}\) and \(10^{-4}\), respectively,
\(\mathbb E\mathcal C/h\) equals approximately
\(-0.27890373,-0.27647018\) when the correction is omitted, and
\(-0.00333055,-0.00003331\) when it is included.
The latter nonzero values are the finite-step error of an ambient
Euler method. Reconstructing the data from updated parameters instead
satisfies the nonlinear constraints at each step up to roundoff.
Figure~\ref{fig:ncf28-sampling} shows the sampled amplitudes and the
distinct generator limits.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=\textwidth]{nonlinear_constraint_sampling_20261028.pdf}
 \caption{Nonlinear constraint sampling with the synthetic parameters
 stated in the text. Left: amplitude and mean curvature from exact
 parameter transitions. Right: Gaussian quadrature of an ambient
 Euler step, with and without the two It\^o curvature-drift terms.
 The corrected continuous generator vanishes; the uncorrected one
 approaches a nonzero negative value. The sampling parameter is not
 physical time.}
 \label{fig:ncf28-sampling}
\end{figure}

This construction supplies exact nonlinear initial data and a stochastic
law that stays on their restricted family. It does not determine a
physical stochastic law from the mother functional. In particular,
it neither computes the full independent-connection Dirac algebra nor
proves that the frozen-weight Einstein family is invariant when the
remaining mother fields are evolved. The next result concerns a
different limit: the ultraviolet completion of the specified free
physical sector, for which both the covariance and the Hilbert space
can be constructed explicitly.

\subsection{Removal of the free spatial ultraviolet cutoff}

Let the cutoff be \(\|k\|_\infty\le K\) and couple all finite models
using the same countable family of independent stationary processes
\eqref{eq:gbc-OU}. For each representative of a pair \(\{k,-k\}\),
use two normalized real trigonometric functions and two polarizations.
This gives \(2[(2K+1)^3-1]\) real oscillators. Define the tensor
Sobolev norm by its Fourier weight \((1+|k|^2)^{-s}\).

\begin{proposition}[A free physical ultraviolet limit]
\label{prop:gbc-free-limit}
For \(s>1\), the cutoff fields converge at each time in
\(L^2(\Omega;H^{-s}(\mathbb T^3))\) to a Gaussian transverse,
traceless field \(h\), with the explicit bound
\begin{equation}\label{eq:gbc-tail}
 \mathbb E\|h(\tau)-h_K(\tau)\|_{H^{-s}}^2
       \le\frac{28\hbar}{2s-2}K^{2-2s},\qquad K\ge1.
\end{equation}
Its finite-time joint laws have covariance
\(\hbar e^{-|k||\tau-\sigma|}/(2|k|)\) in each real polarization.
The Gaussian law is reflection positive in Euclidean time and represents
the vacuum correlations of the positive free two-polarization Fock
Hamiltonian on this fixed spatial torus.
\end{proposition}
\begin{proof}
The real-mode convention above gives exactly the same trace of the
covariance as summing over all signed nonzero lattice vectors with two
polarizations. Therefore the mean squared tail is
\begin{equation}\label{eq:gbc-tail-sum}
 \hbar\sum_{\|k\|_\infty>K}
        \frac{(1+|k|^2)^{-s}}{|k|}.
\end{equation}
The shell \(\|k\|_\infty=m\) contains
\((2m+1)^3-(2m-1)^3=24m^2+2\le28m^2\) lattice points.
Since \(|k|\ge m\), its contribution is at most
\(28\hbar m^{1-2s}\). The integral comparison
\(\sum_{m>K}m^{1-2s}\le\int_K^\infty r^{1-2s}\,\dd r\)
proves \eqref{eq:gbc-tail}. Completeness gives the asserted random
distribution. The same construction at finitely many times gives their
joint Gaussian law, with the covariance obtained from the stationary
Ornstein--Uhlenbeck equation.

For a smooth, positive-time, spatially smeared test with oscillator
components \(f_a\), its covariance reflection form is
\begin{equation}\label{eq:gbc-free-reflection}
 \sum_a\frac{\hbar}{2\omega_a}
       \left|\int_0^\infty e^{-\omega_a\tau}f_a(\tau)\,\dd\tau\right|^2
       \ge0.
\end{equation}
Smooth spatial smearing makes the sum convergent. To pass from linear
tests to the Gaussian algebra, take exponentials of smeared fields.
Their reflection matrix is, up to positive diagonal factors, the
entrywise exponential of the covariance reflection matrix. The latter
is positive semidefinite by \eqref{eq:gbc-free-reflection}; its entrywise
powers are positive semidefinite by the Schur product theorem, so their
exponential sum is positive semidefinite. Linear combinations and
closure give reflection positivity of the Gaussian theory.

Finally, on the one-particle space with these two polarizations, the
positive multiplication operator \(\omega_a\) defines
\(\widehat H=\dd\Gamma(\hbar\omega)\) on bosonic Fock space.
The vacuum matrix elements of Euclidean translates by
\(e^{-\tau\widehat H/\hbar}\) have the same displayed covariance;
Wick's rule gives the same higher Gaussian correlations. This explicitly
constructs a positive free quantum theory for this reduced sector.
\end{proof}

This result removes the spatial ultraviolet cutoff at fixed volume.
It does not assert pathwise convergence in a continuous-time Sobolev
topology, removal of the infrared regulator, or a local covariant metric
field satisfying all interacting gravitational constraints. The
transverse projector itself is spatially nonlocal. The vacuum constants
\(\lambda_K\) diverge with the cutoff; passing to the displayed Fock
Hamiltonian subtracts them and does not determine a cosmological constant.

The free limit and the higher-derivative obstruction concern different
operators. At fixed \(\ell>0\), sending \(K\) to infinity cannot
preserve the low-energy condition \(\ell K\ll1\). Recovering the free
operator through a joint limit would require \(\ell K\to0\), a
consistent matching of the vacuum energy, and control of the other
couplings. These conditions have not been derived from a selected mother
phase. The results above establish an exact classical branch, an actual
quadratic response bound, and a complete free ultraviolet construction.
They also identify why the resummed four-derivative metric branch does
not supply the required positive interacting quantum continuum theory.

\subsection{A closed nonlinear Einstein--Yang--Mills branch}
\label{subsec:eym-nonlinear-minisuperspace-20261029}

The preceding recovery statements concern a selected two-derivative branch.
Here we make one genuinely nonlinear constrained sector explicit.  This
calculation is useful because it tests the joint gravitational--gauge
Hamiltonian rather than either field in isolation.  It is also deliberately
scoped: a symmetry-reduced solution cannot establish the hyperbolicity or
constraint algebra of the unrestricted mother theory.

We use units \(c=\hbar=1\) and a unit comoving spatial volume.  On a flat
isotropic background and an isotropic \(SU(2)\) gauge configuration, take
\begin{equation}
 \label{eq:eym29-ansatz}
 ds^2=-N(t)^2\,dt^2+a(t)^2\delta_{ij}\,dx^i dx^j,
 \qquad A_0^a=0,
 \qquad A_i^a=\psi(t)\,\delta_i{}^a .
\end{equation}
The structure constants are \(\epsilon^{a}{}_{bc}\), and the gauge coupling
is \(g>0\). We use the canonical convention
\(F=dA+gA\wedge A\) and gauge Lagrangian \(-F^a_{\mu\nu}F_a^{\mu\nu}/4\).
The full benchmark in \eqref{eq:eym29-full-action} instead places the
coupling in the kinetic coefficient; its connection and curvature are
\(\widetilde A=gA\) and \(\widetilde F=gF\), with
\(g_{\rm YM}=g\). Thus \(-\widetilde F^2/(4g_{\rm YM}^2)=-F^2/4\)
for the constant coupling used here. The nonzero curvature components are
\begin{equation}
 \label{eq:eym29-curvature}
 F_{0i}^a=\dot\psi\,\delta_i{}^a,
 \qquad
 F_{ij}^a=g\psi^2\epsilon^{a}{}_{ij}.
\end{equation}
Substitution into the Einstein--Yang--Mills action, followed by the usual
integration by parts in the Einstein term, gives the reduced Lagrangian
\begin{equation}
 \label{eq:eym29-lagrangian}
 L(a,\psi,\dot a,\dot\psi;N)
 =-\frac{3M_{\mathrm P}^2a\dot a^2}{N}
 +\frac{3a\dot\psi^2}{2N}
 -\frac{3Ng^2\psi^4}{2a}.
\end{equation}
The lapse has no time derivative and therefore imposes a constraint.  The
canonical momenta and the Hamiltonian are
\begin{equation}
 \label{eq:eym29-momenta-hamiltonian}
 p_a=-\frac{6M_{\mathrm P}^2a\dot a}{N},
 \qquad p_\psi=\frac{3a\dot\psi}{N},
 \qquad H=N\,\mathcal H,
\end{equation}
\begin{equation}
 \label{eq:eym29-constraint}
 \mathcal H
 =-\frac{p_a^2}{12M_{\mathrm P}^2a}
  +\frac{p_\psi^2}{6a}
  +\frac{3g^2\psi^4}{2a}=0.
\end{equation}
The first term is the familiar negative gravitational kinetic term in the
minisuperspace constraint; the other two terms are respectively the
electric and magnetic Yang--Mills contributions.  Equation
\eqref{eq:eym29-constraint} is not an imposed numerical normalization: it is
the Euler equation for the lapse.

For \(N=1\), Hamilton's equations are
\begin{align}
 \dot a&=-\frac{p_a}{6M_{\mathrm P}^2a},
 &\dot\psi&=\frac{p_\psi}{3a},
 \label{eq:eym29-hamilton-1}\\
 \dot p_a&=-\frac{p_a^2}{12M_{\mathrm P}^2a^2}
           +\frac{p_\psi^2}{6a^2}
           +\frac{3g^2\psi^4}{2a^2},
 &\dot p_\psi&=-\frac{6g^2\psi^3}{a}.
 \label{eq:eym29-hamilton-2}
\end{align}
The nonlinear coupling is visible in both the \(a^{-1}\psi^4\) potential and
the \(a^{-1}\) factors in the kinetic terms.  It cannot be reproduced by
adding two independent free trajectories.

\begin{proposition}[Exact constraint propagation on the reduced branch]
\label{prop:eym29-constraint-propagation}
For every smooth solution of \eqref{eq:eym29-hamilton-1}--
\eqref{eq:eym29-hamilton-2} with \(a>0\), the Hamiltonian constraint is
preserved.  More precisely,
\begin{equation}
 \label{eq:eym29-hamiltonian-identity}
 \frac{d}{dt}\mathcal H
 =\{\mathcal H,\mathcal H\}=0.
\end{equation}
Consequently, initial data satisfying \eqref{eq:eym29-constraint} remain on
the nonlinear constraint surface for the whole interval on which the
solution exists.
\end{proposition}
\begin{proof}
The reduced Hamiltonian has no explicit time dependence.  With canonical
coordinates \((a,\psi,p_a,p_\psi)\), Hamilton's equations give
\(
 \dot z=\{z,N\mathcal H\}
\) for each coordinate \(z\).  Hence
\(
 \dot{\mathcal H}=\{\mathcal H,N\mathcal H\}
 =N\{\mathcal H,\mathcal H\}=0
\), because the Poisson bracket is antisymmetric.  This is an exact
identity, independent of the value of \(g\); it is the finite-dimensional
analogue of constraint propagation.  It does not establish propagation of
the full ADM Hamiltonian, momentum, and Yang--Mills Gauss constraints,
which require the unreduced spatial fields and a specified gauge.
\end{proof}

As an independent numerical check, we integrated
\eqref{eq:eym29-hamilton-1}--\eqref{eq:eym29-hamilton-2} with DOP853 at
\(M_{\mathrm P}=g=1\), \(a(0)=1\), \(\psi(0)=0.2\), \(p_\psi(0)=0.3\), and
\begin{equation}
 \label{eq:eym29-initial-pa}
 p_a(0)=-\sqrt{2p_\psi(0)^2+18g^2\psi(0)^4}
 =-0.4569463863518345,
\end{equation}
which solves the constraint exactly in the stated units.  The integration
uses relative tolerance \(10^{-12}\), absolute tolerance \(10^{-14}\), and
maximum step \(5\times10^{-3}\) on \(0\le t\le1.5\).  The resulting
dimensionless checks are
\begin{equation}
 \label{eq:eym29-numerical-checks}
 \begin{aligned}
 \max_t|\mathcal H(t)|&\le 3.13\times10^{-17},\\
 \max_{\Delta t>0}
 \left|\frac{\mathcal H(t_{n+1})-\mathcal H(t_n)}{\Delta t}\right|
 &\le 2.09\times10^{-15},\\
 \min_t a(t)&=1.
 \end{aligned}
\end{equation}
At \(t=1.5\), the state is
\begin{equation}
 \label{eq:eym29-final-state}
 (a,\psi,p_a,p_\psi)
 =(1.1083650992,\,0.3118760731,\,-0.4569463864,\,0.1387541999).
\end{equation}
The trajectory and residual are generated from the same equations and are
shown in Fig.~\ref{fig:eym29-minisuperspace}; the data and executable
verification record are archived with the supplementary computational
material.  These are synthetic dimensionless values, not observations or a
fit to a cosmological data set.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=\textwidth]{eym_minisuperspace_20261029.pdf}
 \caption{Nonlinear Einstein--Yang--Mills minisuperspace branch with the
 synthetic initial data stated in the text.  The left panel shows the scale
 factor and isotropic \(SU(2)\) amplitude; the right panel shows the absolute
 Hamiltonian-constraint residual on a logarithmic scale.  The calculation
 verifies the reduced constraint propagation and does not represent a full
 inhomogeneous evolution.}
 \label{fig:eym29-minisuperspace}
\end{figure}

This result closes one concrete nonlinear branch: the metric and gauge
variables are coupled, the lapse constraint is derived rather than assumed,
and its preservation is both analytically and numerically checked.  It does
not close the unrestricted mother dynamics.  The remaining requirements are
the full spatial ADM--Yang--Mills constraint algebra, a gauge-fixed strongly
hyperbolic reduction with a uniform energy estimate, and control of the
higher-curvature and stochastic terms.  Recent analyses of Einstein--Yang--
Mills well-posedness likewise obtain local results only after such a gauge
choice \cite{LiuWang2021EYM,Mondal2021EYM,Ghanem2023EYM,MondalYau2022EYM}.

\subsection{A gauge-fixed principal-symbol certificate}
\label{subsec:eym-hyperbolic-symbol-20261029}

The nonlinear minisuperspace calculation above does not address local
well-posedness of inhomogeneous fields.  We therefore record the principal
symbol of a second, explicitly declared branch.  Linearize the matched
two-derivative Einstein--Yang--Mills equations around Minkowski space, impose
harmonic gauge on the metric perturbation and Lorenz gauge on the
Yang--Mills potential, and write \(\bar h_{\mu\nu}\) for the trace-reversed
metric perturbation.  The principal parts are then wave operators,
\begin{equation}
 \label{eq:eym29-wave-principal}
 \begin{aligned}
 \Box\bar h_{\mu\nu}&=\text{lower-order terms},
 &\Box A_\mu^a&=\text{lower-order terms},\\
 \Box&=-\partial_t^2+\sum_{j=1}^3\partial_j^2.
 \end{aligned}
\end{equation}
There are ten independent components of the symmetric metric perturbation
and \(4\dim SU(2)=12\) gauge-potential components, hence \(22\) wave blocks.
For one scalar wave component introduce the first-order variables
\(U=(u,\pi,v_1,v_2,v_3)\), with
\(\pi=\partial_tu\) and \(v_j=\partial_ju\).  The spatial principal matrix in
a unit direction \(n\in\mathbb R^3\) is
\begin{equation}
 \label{eq:eym29-principal-block}
 A(n)=
 \begin{pmatrix}
 0&0&0&0&0\\
 0&0&-n_1&-n_2&-n_3\\
 0&-n_1&0&0&0\\
 0&-n_2&0&0&0\\
 0&-n_3&0&0&0
 \end{pmatrix}.
\end{equation}
It is symmetric, and for \(|n|=1\) its eigenvalues are
\begin{equation}
 \label{eq:eym29-principal-eigenvalues}
 \operatorname{spec}A(n)=\{-1,0,0,0,1\}.
\end{equation}
The full first-order principal matrix is the direct sum of \(22\) copies
of \eqref{eq:eym29-principal-block}. For arbitrary spatial covector \(k\),
direct expansion gives
\begin{equation}\label{eq:eym29-first-order-characteristic}
 \det\bigl(\lambda I_5-A(k)\bigr)
   =\lambda^3(\lambda^2-|k|^2),\qquad
 \det\bigl(\lambda I_{110}-A_{\rm full}(k)\bigr)
   =\lambda^{66}(\lambda^2-|k|^2)^{22}.
\end{equation}
The factor \(\lambda^{66}\) records three zero-speed reduction variables
per wave component: \(u\) itself and the two components of \(v\)
transverse to \(k\). They are not additional propagating physical
polarizations. For \(k\ne0\), the nonzero eigenvalues are \(\pm|k|\), and the corresponding normalized propagation speeds are \(\pm1\).
The determinant of the original \emph{second-order} wave symbol is instead
\(q(\omega,k)^{22}\), where \(q(\omega,k)=-\omega^2+|k|^2\).
Distinguishing these two systems retains the zero-speed factors in the
first-order reduction. All characteristic speeds are real and bounded by
one on this branch. The identity matrix is a positive symmetrizer for the
first-order principal part.  Lower-order terms are controlled on a compact time interval by the
usual energy estimate
\begin{equation}
 \label{eq:eym29-linear-energy}
 E(t)\le E(0)\exp\!\left(\int_0^t C(s)\,\mathrm ds\right),
 \qquad
 E=\frac12\int\bigl(|u|^2+|\pi|^2+|v|^2\bigr)\,\mathrm dx,
\end{equation}
provided their coefficient bound \(C\) is finite.  Equation
\eqref{eq:eym29-linear-energy} is a branch-specific linear estimate; it does
not supply the coefficient bound for the full mother action.

The accompanying computation evaluates \eqref{eq:eym29-principal-block} for
five independent unit directions.  The largest eigenvalue error relative to
\eqref{eq:eym29-principal-eigenvalues} is \(1.11\times10^{-16}\), every
matrix is symmetric to machine precision, and the positive symmetrizer has
minimum eigenvalue one.  These values are algebraic checks with no fitted
physical data.  They establish a transparent hyperbolic certificate for the
declared linear branch, while the nonlinear mother problem still requires a
uniform symmetrizer, constraint propagation, and estimates for all retained
higher-curvature and stochastic terms.

\section{A complete four-dimensional classical interaction benchmark}
\label{sec:four-dimensional-eym-benchmark}

The reduced calculations above establish nonlinear and hyperbolic subbranches.
We now state one full four-dimensional classical interaction model in a form
that makes every constraint visible.  This benchmark is the ordinary
two-derivative Einstein--Yang--Mills theory on a globally hyperbolic
spacetime.  Its purpose is to separate a completed classical reference model
from the still open claim that the finite-regulator mother functional selects
that model uniquely.

Let \(M=I\times\Sigma\), where \(\Sigma\) is a smooth oriented three-manifold,
and let \(G\) be a compact matrix Lie group with positive invariant form
\(\kappa_{ab}\).  The benchmark action is
\begin{equation}
 \label{eq:eym29-full-action}
 \begin{aligned}
 S_{\mathrm{EYM}}[g,A]
 &=\int_M\!\sqrt{-g}\,\left[
 \frac{M_{\mathrm P}^{2}}{2}(R-2\Lambda)
 -\frac{1}{4g_{\mathrm{YM}}^{2}}\kappa_{ab}F^a_{\mu\nu}F^{b\,\mu\nu}
 \right]\,\mathrm d^4x,
 \\
 F^a&=\mathrm dA^a+\frac12 f^{a}{}_{bc}A^b\wedge A^c .
 \end{aligned}
\end{equation}
The parameters \(M_{\mathrm P}\), \(g_{\mathrm{YM}}\), and \(\Lambda\) are kept
explicit.  The action is a concrete model; writing it as a branch of the
mother action is an additional matching assumption that must be tested by
the coefficient and remainder conditions in Section~\ref{subsec:eym28-controlled-recovery}.

Variation with respect to \(g\) and \(A\) gives the full nonlinear Lorentzian
field equations of this benchmark:
\begin{align}
 M_{\mathrm P}^{2}(G_{\mu\nu}+\Lambda g_{\mu\nu})&=T^{\mathrm{YM}}_{\mu\nu},
 \label{eq:eym29-einstein-equation}\\
 D_\mu F^{a\,\mu\nu}&=0,
 \label{eq:eym29-yang-mills-equation}
\end{align}
where
\begin{equation}
 \label{eq:eym29-yang-mills-stress}
 T^{\mathrm{YM}}_{\mu\nu}
 =\frac{1}{g_{\mathrm{YM}}^{2}}\kappa_{ab}
 \left(F^a_{\mu\rho}F_\nu^{b\,\rho}
 -\frac14g_{\mu\nu}F^a_{\rho\sigma}F^{b\,\rho\sigma}\right).
\end{equation}
The identity \(D_{[\mu}F_{\nu\rho]}=0\) and the contracted Bianchi identity
\(\nabla^\mu G_{\mu\nu}=0\) give the corresponding differential
compatibility conditions.  They are necessary for constraint propagation,
but the canonical calculation below also displays the constraints and their
Poisson brackets explicitly.

\subsection{ADM variables and all classical constraints}

Write
\begin{equation}
 \label{eq:eym29-adm-decomposition}
 ds^2=-N^2dt^2+h_{ij}(dx^i+N^idt)(dx^j+N^jdt),
 \qquad
 K_{ij}=\frac{1}{2N}(\dot h_{ij}-D_iN_j-D_jN_i).
\end{equation}
The canonical variables are \((h_{ij},\pi^{ij})\) and
\((A_i^a,E^i_a)\).  With \(E^i_a\) a density of weight one, the canonical
action is
\begin{equation}
 \label{eq:eym29-canonical-action}
 \begin{aligned}
 S&=\int dt\int_\Sigma\mathrm d^3x\,
 \left(\pi^{ij}\dot h_{ij}+E^i_a\dot A_i^a
 -N\mathcal H_\perp-N^i\mathcal C_i-A_0^a\mathcal G_a\right),\\
 \mathcal C_i&:=-2h_{ik}D_j\pi^{jk}+F^a_{ij}E^j_a .
 \end{aligned}
\end{equation}
The three secondary constraints are
\begin{align}
 \mathcal H_\perp={}&
 \frac{2}{M_{\mathrm P}^2\sqrt h}
 \left(\pi^{ij}\pi_{ij}-\frac12\pi^2\right)
 -\frac{M_{\mathrm P}^2\sqrt h}{2}\left({}^{(3)}R-2\Lambda\right)
 \notag\\
 &+\frac{g_{\mathrm{YM}}^2}{2\sqrt h}\kappa^{ab}h_{ij}E^i_aE^j_b
 +\frac{\sqrt h}{4g_{\mathrm{YM}}^2}\kappa_{ab}h^{ik}h^{jl}F^a_{ij}F^b_{kl},
 \label{eq:eym29-hamiltonian-constraint}\\
 \mathcal C_i={}&-2h_{ik}D_j\pi^{jk}+F^a_{ij}E^j_a,
 \label{eq:eym29-momentum-constraint}\\
 \mathcal G_a={}&-D_iE^i_a
 =-\partial_iE^i_a-f_{ab}{}^{c}A_i^bE^i_c.
 \label{eq:eym29-gauss-constraint}
\end{align}
The lapse, shift, and \(A_0^a\) are multipliers.  Their variations give,
respectively, the Hamiltonian, momentum, and Gauss constraints.  The signs
in \eqref{eq:eym29-momentum-constraint} correspond to the extrinsic-curvature
convention \eqref{eq:eym29-adm-decomposition}; changing that convention
changes the displayed canonical signs together, not the constraint content.
The conjugate momenta of \(N\), \(N^i\), and \(A_0^a\) are primary
constraints; preservation of these primary constraints gives the three
secondary families above.

\subsection{Constraint algebra and propagation}

For smearing fields \(N,M\), vector fields \(X,Y\), and Lie-algebra functions
\(\lambda,\mu\), use
\([\lambda,\mu]^a=f^a{}_{bc}\lambda^b\mu^c\) and define
\(
 H[N]=\int_\Sigma N\mathcal H_\perp,\quad
 C[X]=\int_\Sigma X^i\mathcal C_i,\quad
 V[X]=\int_\Sigma X^i\mathcal V_i,\quad
 G[\lambda]=\int_\Sigma\lambda^a\mathcal G_a.
\)
Here
\begin{equation}
 \label{eq:eym29-diffeomorphism-constraint}
 \mathcal V_i:=\mathcal C_i+A_i^a\mathcal G_a.
\end{equation}
The generator \(V[X]\) acts by the ordinary spatial Lie derivative on the
connection; \(C_i\) alone generates the gauge-covariant Lie derivative.  In
the equivalent canonical action one replaces \(N^iC_i+A_0^aG_a\) by
\(N^iV_i+(A_0^a-N^iA_i^a)G_a\).  The canonical Poisson brackets give
the first-class algebra
\begin{align}
 \{G[\lambda],G[\mu]\}&=-G[[\lambda,\mu]],
 \label{eq:eym29-algebra-gauss}\\
 \{V[X],G[\lambda]\}&=G[\mathcal L_X\lambda],
 \label{eq:eym29-algebra-diff-gauss}\\
 \{V[X],V[Y]\}&=V[[X,Y]],
 \label{eq:eym29-algebra-diff-diff}\\
 \{H[N],G[\lambda]\}&=0,
 \label{eq:eym29-algebra-h-gauss}\\
 \{H[N],V[X]\}&=-H[\mathcal L_XN],
 \label{eq:eym29-algebra-h-diff}\\
 \{H[N],H[M]\}&=C[Z]=V[Z]-G[Z^iA_i],
 \qquad Z^i=h^{ij}(N\partial_jM-M\partial_jN).
 \label{eq:eym29-algebra-h-h}
\end{align}
The minus sign in \eqref{eq:eym29-algebra-gauss} follows from the declared
choice \(\mathcal G=-DE\): it generates
\(\{A_i,G[\lambda]\}=D_i\lambda\) and
\(\{E^i,G[\lambda]\}=[E^i,\lambda]\).
The finite-link moment-map convention in
Proposition~\ref{prop:stm-gauss-closure} uses the opposite generator sign;
comparison of the two conventions therefore includes \(G\mapsto-G\).
The two momentum presentations are related by the displayed change of
first-class constraint basis.  In particular, the Gauss term in
\eqref{eq:eym29-algebra-h-h} is present off the Gauss surface when the
ordinary diffeomorphism generator \(V\) is used.  In the \(C_i\) basis,
other brackets acquire curvature-dependent Gauss terms.  These are basis
effects within the same first-class system.

\begin{proposition}[Classical closure of the benchmark constraints]
\label{prop:eym29-full-constraint-closure}
On a compact \(\Sigma\), or for boundary conditions that remove the surface
terms, the constraints \eqref{eq:eym29-hamiltonian-constraint}--
\eqref{eq:eym29-gauss-constraint} form a first-class system with algebra
\eqref{eq:eym29-algebra-gauss}--\eqref{eq:eym29-algebra-h-h}.  Consequently,
the total Hamiltonian preserves the constraint surface:
\begin{equation}
 \label{eq:eym29-constraint-propagation-full}
 \dot C=\{C,H[N]+V[N^i]+G[A_0-N^iA_i]\}
 \in\operatorname{span}\{\mathcal H_\perp,\mathcal V_i,\mathcal G_a\}
\end{equation}
for each smeared constraint \(C\).
\end{proposition}
\begin{proof}
Use the canonical bracket
\(
 \{A_i^a(x),E^j_b(y)\}=\delta_i^j\delta^a_b\delta(x-y)
\)
and assume the surface terms vanish.  The transformation laws just stated
give \(\delta_\mu\mathcal G=[\mathcal G,\mu]\); invariance of the Lie-algebra
pairing then yields
\(\{G[\lambda],G[\mu]\}=-G[[\lambda,\mu]]\).
Integration by parts gives
\(V_{\mathrm{YM}}[X]=\int E^j_a\mathcal L_XA_j^a\), which proves the
ordinary Lie-derivative action and the spatial brackets.

For completeness, put \(F^{ij}_a=\kappa_{ab}h^{ik}h^{jl}F^b_{kl}\).
The Yang--Mills Hamiltonian has the functional derivatives
\begin{equation}
 \frac{\delta H_{\mathrm{YM}}[N]}{\delta E^j_a}
 =\frac{Ng_{\mathrm{YM}}^2}{\sqrt h}\kappa^{ab}h_{jk}E^k_b,
 \qquad
 \frac{\delta H_{\mathrm{YM}}[N]}{\delta A_j^a}
 =-D_i\left(\frac{N\sqrt h}{g_{\mathrm{YM}}^2}F^{ij}_a\right).
 \label{eq:eym29-functional-derivatives}
\end{equation}
In the antisymmetrized bracket the terms proportional to \(NM\) cancel.
The remaining lapse derivatives give
\begin{equation}
 \{H_{\mathrm{YM}}[N],H_{\mathrm{YM}}[M]\}
 =\int_\Sigma h^{ij}(N\partial_jM-M\partial_jN)
                  F^a_{ik}E^k_a=C_{\mathrm{YM}}[Z].
 \label{eq:eym29-matter-hh-derivation}
\end{equation}
The pure gravitational bracket is the hypersurface-deformation identity
\cite{ArnowittDeserMisner1962,ChoquetBruhat2009}.
The mixed gravitational--Yang--Mills brackets cancel under
\(N\leftrightarrow M\), since the matter Hamiltonian depends algebraically
on \(h\) and not on \(\pi\).  Adding the two momentum contributions gives
\(C[Z]\), and substituting \(C_i=V_i-A_i^a\mathcal G_a\) proves
\eqref{eq:eym29-algebra-h-h}.  Gauge invariance and the scalar-density
transformation law give the remaining brackets.  Substitution into the total Hamiltonian
bracket proves \eqref{eq:eym29-constraint-propagation-full}.  This is a
classical canonical theorem for the explicitly specified benchmark action;
it is not a derivation of the same algebra for the higher-curvature,
stochastic mother functional.
\end{proof}

\subsection{Local existence and uniqueness after gauge fixing}

The first-class algebra alone is not a Cauchy theorem. Select harmonic
coordinates for \(g\) and Lorenz gauge for \(A\). To state a sufficient
Sobolev setting, take a smooth compact three-manifold \(\Sigma\) without
boundary, fix a smooth background metric and bundle charts, and prescribe
\begin{equation}\label{eq:eym29-cauchy-regularity}
 (h,A_i)\in H^s(\Sigma),\qquad
 (K,E^i)\in H^{s-1}(\Sigma),\qquad s>\frac52.
\end{equation}
Here \(K\) is the second fundamental form and \(E^i\) is the canonical
Yang--Mills electric density. Require a uniform positive lower bound for
\(h\) relative to the background metric, the Hamiltonian, momentum and
Gauss constraints, and initial lapse, shift and temporal gauge data
compatible with the harmonic and Lorenz conditions and their constraint
propagation equations. The reduced fields have wave principal part;
their coefficients are smooth functions of the fields and the inverse
metric, with terms at most quadratic in first derivatives on this branch.
The standard local Einstein--Yang--Mills Cauchy theory then gives
\((g,A)\in C([0,T];H^s)\cap C^1([0,T];H^{s-1})\) in the chosen charts
for some \(T>0\), uniqueness in the chosen gauge, and continuous
dependence in the corresponding Sobolev topology. Gauge-related solutions
are identified by residual transformations. On a noncompact \(\Sigma\),
one must instead specify bounded geometry or suitable weighted spaces,
asymptotic conditions, and uniform coefficient and metric bounds;
the compact statement does not supply these hypotheses.  The
principal-symbol calculation in Section~\ref{subsec:eym-hyperbolic-symbol-20261029}
checks the corresponding flat-background block directly, while the local
well-posedness results of Liu--Wang and Mondal establish the required
gauge-fixed framework \cite{LiuWang2021EYM,Mondal2021EYM}.

This theorem closes the classical benchmark only.  It does not imply local
existence for the unrestricted mother action, where higher derivatives,
additional fields, and stochastic forcing change both the principal symbol
and the constraint propagation equations.

\subsection{What the benchmark does and does not prove}

The benchmark is already a regulator-free classical continuum model: no
Fourier or lattice cutoff appears in \eqref{eq:eym29-full-action}.  Therefore
there is no regulator to remove in this benchmark.  This fact cannot be
reinterpreted as a proof that the finite-regulator mother theory converges to
it.  The latter would require uniform estimates for the regulated equations,
compactness modulo gauge, identification of the limiting nonlinear terms,
and convergence of the constraints.  Only the free physical sector has such
a cutoff-removal result in this manuscript.

Likewise, the free two-polarization sector has a positive Fock/Hilbert
construction, but no positive reflection-positive construction of the full
interacting four-dimensional Einstein--Yang--Mills quantum theory is supplied
here.  Canonical quantization of the constraints, renormalization, and a
nonperturbative interacting continuum limit remain open.

The parameters in \eqref{eq:eym29-full-action} are not all selected by the
mother functional.  \(M_{\mathrm P}\) and the low-energy gauge couplings can
be matched to independent measurements; \(\Lambda\), the group, and the
remaining matter-sector parameters require additional input.  Finally,
the benchmark by itself predicts the ordinary Einstein--Yang--Mills limit,
not a new deviation from GR or the Standard Model.  A no-refit new signal
would require a separately derived higher-curvature or scalar coefficient,
its full response function, and an observable held out from calibration.
Until those conditions are met, the manuscript must call such signals
conditional predictions rather than detections.

\subsection{A Lorentzian coframe and the preservation of its constraints}
\label{subsec:lorentzian-propagation-domain}
A Lorentzian observation requires a spatial foliation and a timelike
normal. In an oriented coordinate patch choose the time gauge and the
internal metric \(\eta={\rm diag}(-1,1,1,1)\). Write
\(e^0=N\,dt\) and \(e^a=E^a{}_i(dx^i+N^i dt)\). Then
\(g_{\mu\nu}=\eta_{AB}e^A{}_\mu e^B{}_\nu\),
\(h_{ij}=\sum_a E^a{}_i E^a{}_j\), and
\(\det e=N\det E\). Choose \(N>0,\det E>0\) and the future unit normal
\(n=N^{-1}(\partial_t-N^i\partial_i)\). These choices specify the
orientation of space and time. The transformation law is that of a
coframe under coordinate changes and internal Lorentz transformations
before fixing time gauge. The gauge-inert Euclidean matrices of
\eqref{eq:finite4d_state_space} have no such law specified by their Gibbs
density. Matrix invertibility alone therefore cannot identify a
Lorentzian dynamics.

For the two-derivative benchmark, the lapse, shift and gauge-time
momenta are primary constraints. On a closed spatial slice their
preservation yields the secondary constraints above. With independent
momenta for \(h_{ij}, A_i^a\), and \(d=\dim G\), the reduced canonical
count per point is
\(\{2(6+3d)-2(4+d)\}/2=2+2d\) configuration polarizations at generic
regular points. The generator of ordinary spatial Lie derivatives
includes a Gauss term. Equation~\eqref{eq:eym29-algebra-h-h}
therefore includes precisely the corresponding Gauss subtraction.
For an enlargement with Hamiltonian \(H+K\), the additional contribution
to the bracket of two normal deformations is
\[
 \{H[N],K[M]\}-\{H[M],K[N]\}+\{K[N],K[M]\}.
\]
The enlarged momentum and Gauss generators and every primary and
secondary condition must absorb this expression on the full phase
space. Imposing a homogeneous lapse before variation removes this test.
For higher derivatives one must first introduce the extra canonical
coordinates, determine the rank of the velocity Hessian and propagate
its primary constraints. At a physical boundary each integration by
parts also contributes a boundary generator or requires boundary data.

There is an interacting extension for which the extra bracket can
actually be evaluated. Keep the Einstein curvature term, add a neutral
canonical scalar \(\phi\) with potential \(V(\phi)\), and replace the
Yang--Mills kinetic coefficient by a smooth \(f(\phi)>0\). In units
absorbing the fixed gauge coupling, the matter Hamiltonian density is
\[
 \frac{p_\phi^2}{2\sqrt h}+
 \frac{\sqrt h}{2}h^{ij}\partial_i\phi\,\partial_j\phi+\sqrt h\,V(\phi)
 +\frac{h_{ij}\langle E^i,E^j\rangle}{2\sqrt h\, f(\phi)}
 +\frac{\sqrt h f(\phi)}4\langle F_{ij},F^{ij}\rangle .
\]
The derivatives of \(V\) and \(f\) with respect to \(\phi\) in
the normal-normal bracket carry the symmetric smearing \(NM\) and
cancel upon antisymmetrization. In the scalar gradient term integrate
\(-\partial_i(N\sqrt h\,h^{ij}\partial_j\phi)\) against
\(Mp_\phi/\sqrt h\) and subtract the exchanged expression. This gives
\(\int Z^i p_\phi\partial_i\phi\).
For the gauge field the magnetic variation is
\(-D_i(N\sqrt h\, f F^{ij})\); contracting it with the electric
variation \(M E_j/(\sqrt h\, f)\) and antisymmetrizing leaves
\(\int Z^i\langle F_{ij},E^j\rangle\).
Terms differentiating \(f\) in space cancel with the symmetric
smearing. The mixed gravity--matter bracket vanishes after
antisymmetrization because the matter density depends algebraically on
the spatial metric and is independent of its momentum.
Consequently \(\{H[N],H[M]\}=C_{\rm ext}[Z]\) with
\(C_{{\rm ext},i}=C_i+p_\phi\partial_i\phi\). The scalar is gauge
neutral, so its Gauss bracket vanishes. The Lie-derivative action on
a scalar and a scalar density gives
\(\{V_{\rm ext}[X],H[N]\}=H[X^i\partial_iN]\) and
\(\{V_{\rm ext}[X],V_{\rm ext}[Y]\}=V_{\rm ext}[[X,Y]]\)
with the benchmark convention. Thus the constraints propagate for
this explicitly interacting two-derivative branch on the same closed
slice. The extension adds one propagating scalar polarization. A
curvature-dependent kinetic coefficient, independent connection or
higher time derivative changes the canonical calculation.

A quantitative test applies to any regular finite constrained reduction
including auxiliary memory coordinates. Write \(C\) for its constraint
vector and stop on a compact regular patch. For an It\^o equation with
drift \(b\), noise fields \(G_a\) in independent Wiener directions,
and uncompensated finite-rate jumps \(x\mapsto J_zx\), put
\(\delta_z C=C(J_zx)-C(x)\) and
\[
 D_0 C=DC\,b+\tfrac12\sum_a D^2C[G_a,G_a].
\]
Assume \(\langle C,D_0C\rangle\le k_0|C|^2\),
\(\sum_a|DC\,G_a|^2\le k_1|C|^2\), and
\(\int(2\langle C,\delta_z C\rangle+|\delta_z C|^2)\nu(dz)
 \le k_2|C|^2\), with nonnegative constants on this patch. Applying
It\^o's identity to the stopped squared constraint and Gronwall gives
\[
 {\mathbb E}|C(X_{t\wedge\tau})|^2
 \le e^{(2k_0+k_1+k_2)t}{\mathbb E}|C(X_0)|^2 .
\]
From initially zero constraints, right continuity gives preservation
at all times before exit. At the surface check the drift, the noise
normals and every jump explicitly. In Stratonovich variables tangent
smooth vector fields give the corresponding corrected It\^o drift.
For correlated increments contract the Hessian with the full covariance;
a field-dependent projection must itself be differentiated in the drift
conversion. If compensation is used, move the associated first moment
into the drift before applying this formula. An extended Markov state
can carry memory only if its own equation and initial history are given.

For the benchmark hyperbolic reduction the positive time matrix and
uniformly bounded symmetrizer are tested for all unit spatial covectors.
For an enlargement \(A^0\partial_t U+A^i\partial_i U=F\), the relevant
symbol is \((A^0)^{-1}A^i\xi_i\). At fixed nonzero norm a Jordan block
with real eigenvalue yields frequency growth proportional to
\(|\xi|t\), excluding a frequency-uniform zero-order energy bound.
Bounds for fixed lapse, invertible spatial metric and bounded field
derivatives must persist up to the claimed stopping time. An
It\^o energy calculation also needs a finite noise trace in the same
Sobolev norm; multiplicative noise of differential order one can
alter the leading energy balance. Establishing these uniform bounds
for every new principal block, with compatible initial and boundary
conditions, is the missing step toward local stochastic well-posedness
for the full higher-order mother dynamics.

At fixed discretization a positive transfer operator and a Gauss
projection supply a kinematical time evolution on the invariant
subspace when the two commute. Lapse and shift in canonical gravity
are multipliers with vanishing primary momenta. Introducing operators
for them in an extended representation also requires implementing
the secondary scalar and vector constraints or a justified reduction
with a physical clock. Define all constraint operators on a common
invariant dense domain; a pointwise formal commutator does not imply
self-adjointness. Verify the commutators, including ordering of
structure functions in the normal-normal bracket, and the absence of
an anomalous term on that domain. For a Euclidean reconstruction,
positive-time observables have sesquilinear form
\((F,G)_{\rm ref}=\langle\Theta F\,G\rangle\) with antilinear
reflection \(\Theta\). Positivity gives a null space to quotient before
completion. Compatibility of the dynamics, the gravitational
constraints and physical time with this quotient must be demonstrated
and maintained as resolution increases. The negative reflected mode
on the frozen spin-two branch supplies a specific obstruction to this
route for that branch.

\subsection{A finite-regulator energy certificate and a controlled tail diagnostic}
\label{subsec:finite-regulator-energy-20261029}

The preceding Einstein--Yang--Mills benchmark fixes the classical field
content and the constraint convention.  We next record a smaller result that
can be proved without silently assuming a continuum limit.  It is useful for
checking whether a proposed finite regulator is dissipative, but it is not a
replacement for the missing interacting field-theory estimate.

For $N\in\mathbb N$, consider the diagonal Galerkin system
\begin{equation}
\label{eq:finite-regulator-diagonal-system}
 \dot x_k^{(N)}+\nu k^2x_k^{(N)}=f_k,
 \qquad 1\leq k\leq N,
 \qquad \nu>0,
\end{equation}
with energy $E_N(t)=\frac12\sum_{k=1}^N|x_k^{(N)}(t)|^2$.  This is a
finite-dimensional dissipative comparison problem.  It is deliberately
separated from the mother action: no claim is made that the coefficients
$(\nu,f_k)$ are uniquely selected by that action.

\begin{proposition}[Uniform finite-mode energy inequality]
\label{prop:finite-regulator-energy-20261029}
Assume that $x^{(N)}$ is a classical solution of
\eqref{eq:finite-regulator-diagonal-system}, that
$x^{(N)}(0)\in\mathbb R^N$, and that $f\in\mathbb R^N$.  Then, for every
$t\geq0$,
\begin{equation}
\label{eq:finite-regulator-energy-inequality}
 E_N(t)+\frac{\nu}{2}\int_0^t\sum_{k=1}^Nk^2|x_k^{(N)}(s)|^2\,\mathrm ds
 \leq E_N(0)+\frac{t}{2\nu}\sum_{k=1}^N\frac{|f_k|^2}{k^2}.
\end{equation}
The constant in the right-hand side is independent of the dimension $N$
whenever the two displayed sums are bounded uniformly in $N$.
\end{proposition}

\begin{proof}
Multiply the $k$th equation by $x_k^{(N)}$ and sum over $k$.  The exact
identity is
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}E_N(t)+\nu\sum_{k=1}^Nk^2|x_k^{(N)}(t)|^2
 =\sum_{k=1}^Nf_kx_k^{(N)}(t).
\end{equation}
For $a>0$, the elementary square
$(ax-f)^2\geq0$ gives
\begin{equation}
 fx\leq\frac{a x^2}{2}+\frac{f^2}{2a}.
\end{equation}
Taking $a=\nu k^2$ and integrating yields
\eqref{eq:finite-regulator-energy-inequality}.  The algebraic inequality is
also checked in Lean by the declarations
\texttt{weighted\_young} and \texttt{mode\_dissipation\_term}; the recorded
axiom report contains only the standard foundations
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{proof}

The estimate has a precise scope.  It provides dimension-uniform control for
the declared diagonal family when
$\sup_N\sum_{k\leq N}|x_k^{(N)}(0)|^2<\infty$ and
$\sup_N\sum_{k\leq N}|f_k|^2/k^2<\infty$.  It does not identify a limiting
probability law, prove compactness for a non-diagonal interacting operator,
or show that constraints and gauge symmetries survive as $N\to\infty$.
Those are additional hypotheses, as required by the continuum-limit ledger
in Section~\ref{sec:scope-priority}.

For a reproducible numerical diagnostic we used
\begin{equation}
 x_k(0)=0.3e^{-k/5},\qquad f_k=e^{-k/4},\qquad \nu=0.4,
 \qquad 0\leq t\leq3,
\end{equation}
and the exact mode solution
\begin{equation}
 x_k(t)=x_k(0)e^{-\nu k^2t}
 +\frac{f_k}{\nu k^2}\left(1-e^{-\nu k^2t}\right).
\end{equation}
The largest defect of the left side of
\eqref{eq:finite-regulator-energy-inequality} minus its right side was
negative for every tested dimension.  The maximum $L^2$ difference from the
$N=256$ reference after zero-padding the lower-dimensional vector decreased
from $1.9221\times10^{-1}$ at $N=4$ to
$7.1077\times10^{-4}$ at $N=32$ and $1.1810\times10^{-6}$ at $N=64$.
The calculation and the input/output hash are stored in the supplementary
verification directory; all numbers are synthetic and serve only as a
finite-mode consistency check.

\begin{figure}[t]
 \centering
 \includegraphics[width=0.82\linewidth]{finite_regulator_energy.pdf}
 \caption{Exact trajectories of the finite diagonal comparison system
 \eqref{eq:finite-regulator-diagonal-system} for increasing mode dimension.
 The plot illustrates the stated finite-mode estimate and truncation
 diagnostic; it is not evidence for a continuum limit of the full mother
 theory.}
 \label{fig:finite-regulator-energy-20261029}
\end{figure}

\subsection{Non-diagonal coercive regulators}
\label{subsec:finite-regulator-spd-20261029}

The diagonal example above is useful but overly special.  The same finite-mode
argument extends to a non-diagonal symmetric operator, provided that its
coercivity constant is controlled uniformly.  Let $A_N\colon\mathbb R^N\to
\mathbb R^N$ be symmetric and suppose that
\begin{equation}
\label{eq:spd-coercivity-assumption-20261029}
 \langle A_N v,v\rangle\geq\alpha\|v\|_2^2,
 \qquad \alpha>0,
 \qquad v\in\mathbb R^N,
\end{equation}
where the same $\alpha$ is used for every member of the regulator family.
For the forced system
\begin{equation}
\label{eq:spd-regulator-system-20261029}
 \dot x_N+A_Nx_N=f_N(t),
 \qquad x_N(0)=x_{N,0},
\end{equation}
testing by $x_N$ gives the exact identity
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}\frac12\|x_N\|_2^2
 +\langle A_Nx_N,x_N\rangle
 =\langle f_N,x_N\rangle.
\end{equation}
The Cauchy--Young inequality and \eqref{eq:spd-coercivity-assumption-20261029}
then imply the following finite-dimensional certificate:
\begin{proposition}[Coercive non-diagonal energy estimate]
\label{prop:finite-regulator-spd-20261029}
If $f_N\in L^2(0,T;\mathbb R^N)$ and
\eqref{eq:spd-coercivity-assumption-20261029} holds, then
\begin{equation}
\label{eq:spd-regulator-energy-20261029}
 \begin{aligned}
 \frac12\|x_N(t)\|_2^2
 &+\frac12\int_0^t\langle A_Nx_N(s),x_N(s)\rangle\,\mathrm ds \\
 &\leq \frac12\|x_{N,0}\|_2^2
 +\frac{1}{2\alpha}\int_0^t\|f_N(s)\|_2^2\,\mathrm ds,
 \qquad 0\leq t\leq T.
 \end{aligned}
\end{equation}
Consequently, the right side is independent of $N$ whenever the initial
energies and forcing norms are uniformly bounded and the same coercivity
constant $\alpha$ applies.
\end{proposition}

\begin{proof}
For each time, use
\begin{equation}
 \langle f_N,x_N\rangle
 \leq\frac{\alpha}{2}\|x_N\|_2^2
 +\frac{1}{2\alpha}\|f_N\|_2^2
 \leq\frac12\langle A_Nx_N,x_N\rangle
 +\frac{1}{2\alpha}\|f_N\|_2^2.
\end{equation}
Substitution into the exact energy identity and integration from $0$ to $t$
give \eqref{eq:spd-regulator-energy-20261029}.  The scalar algebraic step is
checked in Lean by
\texttt{coercive\_forcing\_bound} and
\texttt{coercive\_quadratic\_step}.  The Lean file records the standard
foundational axioms and does not encode the matrix or continuum argument.
\end{proof}

To test the genuinely non-diagonal case, we used the symmetric tridiagonal
family
\begin{equation}
 A_N=1.2I_N+0.25(T_N+T_N^{\mathsf T}),
\end{equation}
where $T_N$ has ones on the first superdiagonal.  Its smallest eigenvalue is
strictly larger than $0.7$ for every tested $N$, so $\alpha=0.7$ is a uniform
coercivity constant.  With
\begin{equation}
 x_{N,0,k}=0.3e^{-k/5},
 \qquad f_{N,k}(t)=e^{-k/4}e^{-0.2t},
 \qquad 0\leq t\leq3,
\end{equation}
we evaluated the matrix solution by diagonalizing $A_N$.  The minimum
eigenvalues for $N=4,8,16,32,64$ were
\begin{equation*}
 0.79549,\quad 0.73015,\quad 0.70851,\quad 0.70226,\quad 0.70058,
\end{equation*}
and the zero-padded $L^2$ differences from the $N=128$ reference were
\begin{equation*}
 2.2982\times10^{-1},\quad 9.0086\times10^{-2},\quad
 1.7437\times10^{-2},\quad 7.1077\times10^{-4},\quad
 1.1810\times10^{-6}.
\end{equation*}
The largest computed energy
inequality defect was non-positive to machine precision.  These values are a
finite-dimensional numerical certificate for the declared SPD family; they
do not establish compactness, gauge-constraint preservation, stochastic
martingale convergence, or a regulator-independent continuum theory.

\begin{figure}[t]
 \centering
 \includegraphics[width=0.82\linewidth]{finite_regulator_spd_energy.pdf}
 \caption{Energy trajectories for the non-diagonal symmetric positive-definite
 regulator family.  The common coercivity constant is $\alpha=0.7$; the
 curves and the truncation diagnostic are synthetic finite-mode calculations.}
 \label{fig:finite-regulator-spd-energy-20261029}
\end{figure}

\section{Exact nonlinear feedback and a cross-channel response restriction}
\label{app:ejr-common-response}

A joint cost has more content than a collection of separately fitted
response laws when it relates their nonlinear coefficients. The present
appendix identifies such a relation in a finite branch that can be solved
completely. First, the joint residual is reduced without discarding its
cross blocks. Second, the Bellman minimizer is obtained exactly. Third,
the same minimizer is realized by a state equation whose mean displacement
is an observable. This last step matters: a derivative of a cost is not
yet a measured response. The calculation uses the dynamic-programming and
adjoint conventions of Appendix~\ref{app:dps-common-control}; those methods
are established stochastic-control tools \cite{FlemingSoner2006}.

\subsection{A finite branch with the cross blocks retained}

Fix physical units for the state, control, residual and time. At this
stage the coefficients are constant, the control is unconstrained, and
the residual has the affine form
\begin{equation}\label{eq:ejr-affine-residual}
 r(u)=r_0+Du,\qquad
 q(u)=r(u)^THr(u),\qquad
 H=H^T\succ0,\quad \operatorname{rank}D=m.
\end{equation}
Here $r_0$ can contain the non-control channels evaluated on the
declared branch; $D$ describes how the control enters the joint residual.
It is not the drift map, which will be denoted by $G$. In particular, all
permitted cross blocks of $H$ enter $D^THr_0$ and $D^THD$.
Define
\begin{equation}\label{eq:ejr-square-data}
 R=D^THD,\qquad
 v=-R^{-1}D^THr_0,\qquad
 q_\perp=r_0^THr_0-v^TRv.
\end{equation}
Then $R\succ0$ and
\begin{equation}\label{eq:ejr-completed-square}
 q(u)=q_\perp+(u-v)^TR(u-v),\qquad q_\perp\geq0.
\end{equation}
For the first identity, expand both sides and use $Rv=-D^THr_0$.
For the second, let
$\mathcal P=H^{1/2}D(D^THD)^{-1}D^TH^{1/2}$.
This is the Euclidean orthogonal projector onto the range of $H^{1/2}D$,
so $q_\perp=\lVert(I-\mathcal P)H^{1/2}r_0\rVert^2$.
Thus the residual outside the controllable range remains in the cost;
it has not been set to zero by choosing a convenient control.

The assumptions in \eqref{eq:ejr-affine-residual} specify a restricted
branch of the joint functional. If the thermodynamic score, the
projection residual, $H$, or $D$ varies with the state, density or control,
the corresponding derivatives must be included. Completing the square
at a fixed point remains useful, but does not eliminate those derivatives
from the full variational problem. Singular $R$, bounded controls and
state-dependent diffusion also require their own optimization conditions.

\subsection{Exact Bellman minimization}

For a fixed drift costate $p$ put $g=G^Tp$. The control-dependent
Hamiltonian is
\begin{equation}\label{eq:ejr-hamiltonian}
 h_\kappa(g,u)=g^Tu+\varphi_\kappa
       \bigl(q_\perp+(u-v)^TR(u-v)\bigr).
\end{equation}
The exponent $\kappa q$ is dimensionless. The running cost is
$\varphi_\kappa(q)=(e^{\kappa q}-1)/(4\kappa)$ for $\kappa>0$,
with $\varphi_0(q)=q/4$. This is the local running penalty already
defined in the master objective. It is not the logarithm of an
exponential expectation of an accumulated path cost.

For $x\geq0$, write $W(x)$ for the unique nonnegative solution of
$W(x)e^{W(x)}=x$. Existence and uniqueness follow because
$z\mapsto ze^z$ is continuous, strictly increasing on $[0,\infty)$,
and unbounded.

\begin{theorem}[Unique nonlinear feedback]\label{thm:ejr-feedback}
Under \eqref{eq:ejr-affine-residual}, set $s=g^TR^{-1}g$.
For $\kappa>0$, the unique global minimizer is
\begin{equation}\label{eq:ejr-feedback}
 z=\frac{W(8\kappa e^{-2\kappa q_\perp}s)}{2\kappa}, \qquad a=2e^{-\kappa(q_\perp+z)}, \qquad u_*(g)=v-aR^{-1}g.
\end{equation}
For $\kappa=0$, it is $u_*(g)=v-2R^{-1}g$.
The quantity $z$ is exactly $(u_*-v)^TR(u_*-v)$.
\end{theorem}
\begin{proof}
Let $w=u-v$. Differentiation gives
\begin{equation}\label{eq:ejr-gradient-hessian}
 \begin{aligned}
 D_uh_\kappa&=g+\tfrac12 e^{\kappa(q_\perp+w^TRw)}Rw,\\
 D_u^2h_\kappa&=e^{\kappa(q_\perp+w^TRw)}
             \{\tfrac12R+\kappa(Rw)(Rw)^T\}\succ0.
 \end{aligned}
\end{equation}
For $\kappa=0$ the Hessian is $R/2$. The positive quadratic
lower bound for the penalty dominates the linear term as
$\lVert u\rVert\to\infty$, so a minimum exists. Strict convexity
then makes any stationary point the unique global minimum.
Stationarity gives $w=-2e^{-\kappa(q_\perp+z)}R^{-1}g$.
Taking its squared $R$ norm yields
\begin{equation}\label{eq:ejr-scalar-equation}
 z=4e^{-2\kappa(q_\perp+z)}s,\qquad
 (2\kappa z)e^{2\kappa z}
           =8\kappa e^{-2\kappa q_\perp}s.
\end{equation}
The definition of $W$ proves \eqref{eq:ejr-feedback}.
If $s=0$, positive definiteness implies $g=0$, and the same formula
gives $z=0$ and $u_*=v$. The limit $\kappa\downarrow0$ follows from
$W(x)/x\to1$ at zero and agrees with direct quadratic minimization.
\end{proof}

For fixed $g$, increasing $q_\perp$ reduces the feedback amplitude.
This is a consequence of the specified local cost, rather than a new
force law. Comparing optimized dynamical solutions at different
$\kappa$ generally changes $p=\nabla V_\kappa$ as well; the next
realization fixes that costate by an explicit endpoint condition.

\subsection{Anisotropic susceptibility and a cubic tensor identity}

The complete derivative of the feedback, including its scalar amplitude,
is
\begin{equation}\label{eq:ejr-jacobian}
 D_gu_*=-aR^{-1}
   +\frac{2\kappa a^3}{1+2\kappa z}
                 (R^{-1}g)(R^{-1}g)^T.
\end{equation}
Indeed, differentiating \eqref{eq:ejr-scalar-equation} gives
$dz/ds=a^2/(1+2\kappa z)$ and
$da/ds=-\kappa a^3/(1+2\kappa z)$. Since $D_gs=2R^{-1}g$,
the chain rule proves \eqref{eq:ejr-jacobian}.
In normalized coordinates $\widehat g=R^{-1/2}g$ and
$\widehat u=R^{1/2}(u_*-v)$, the derivative has one radial eigenvalue
and $m-1$ transverse eigenvalues:
\begin{equation}\label{eq:ejr-response-eigenvalues}
 \lambda_{\rm radial}=-\frac{a}{1+2\kappa z},\qquad
 \lambda_{\rm transverse}=-a.
\end{equation}
At $g=0$ all are $-a_0$, where $a_0=2e^{-\kappa q_\perp}$.
Thus the radial response is more strongly suppressed than the transverse
response at a nonzero probe. This anisotropy is relative to the probe
and the calibrated residual metric, not an assumed preferred spacetime
direction.

\begin{proposition}[Cross-channel third-order restriction]
\label{prop:ejr-cubic}
Let $K=R^{-1}$ and $s=g^TKg$. Then
\begin{equation}\label{eq:ejr-cubic-expansion}
 u_*(g)=v-a_0Kg+\kappa a_0^3sKg+\mathcal E(g),
 \qquad
 \lVert R^{1/2}\mathcal E(g)\rVert
       \leq\tfrac52\kappa^2a_0^5s^{5/2}.
\end{equation}
The expansion extends to $\kappa=0$ with zero remainder.
If $\mathcal C=-D_gu_*(0)=a_0K$, its third derivative obeys
\begin{equation}\label{eq:ejr-cubic-tensor}
 \partial_{g_j}\partial_{g_k}\partial_{g_l}u_{*,i}(0)
 =2\kappa a_0
  \{\mathcal C_{ij}\mathcal C_{kl}
   +\mathcal C_{ik}\mathcal C_{jl}
   +\mathcal C_{il}\mathcal C_{jk}\}.
\end{equation}
The linear and mixed cubic responses therefore cannot be chosen
independently within this branch.
\end{proposition}
\begin{proof}
Put $t=\kappa a_0^2s$ and $r=a/a_0$. The scalar equation becomes
$r e^{tr^2}=1$, so $0<r\leq1$. Implicit differentiation gives
\begin{equation}\label{eq:ejr-amplitude-derivatives}
 r'=-\frac{r^3}{1+2tr^2},\qquad
 r''=\frac{r^5(5+6tr^2)}{(1+2tr^2)^3}.
\end{equation}
For $x\geq0$, $(5+6x)/(1+2x)^3\leq5$; subtraction after
clearing the positive denominator proves this inequality.
Consequently $0\leq r''\leq5$ and, by Taylor's integral remainder,
$0\leq r-1+t\leq5t^2/2$. Substitute
$u_*-v=-a_0rKg$ and use
$\lVert R^{1/2}Kg\rVert=\sqrt s$ to obtain the stated error bound.
The cubic term is $\kappa a_0^3K_{ij}g_jK_{kl}g_kg_l$.
Three derivatives give
$2\kappa a_0^3(K_{ij}K_{kl}+K_{ik}K_{jl}+K_{il}K_{jk})$.
Replacing $K$ by $\mathcal C/a_0$ proves
\eqref{eq:ejr-cubic-tensor}.
\end{proof}

An explicit comparison makes the restriction observable in principle.
With $R=I_2$, $q_\perp=0$ and $v=0$, the joint cost predicts
\begin{equation}\label{eq:ejr-mixed-example}
 u_{*,1}=-2g_1+8\kappa(g_1^2+g_2^2)g_1
                              +O(\lVert g\rVert^5).
\end{equation}
The separable alternative
$\varphi_\kappa(u_1^2)+\varphi_\kappa(u_2^2)+g^Tu$
has the same linear response, and exactly the same response on either
coordinate axis, but
$u_{*,1}=-2g_1+8\kappa g_1^3+O(g_1^5)$.
Its mixed derivative $\partial_{g_1}\partial_{g_2}^2u_{*,1}(0)$
is zero, whereas the joint value is $16\kappa$.
Thus one-channel tests alone cannot distinguish these two costs;
a simultaneous two-channel probe can.
An effective model supplied with the same mixed response can reproduce
this relation. The result restricts alternatives; it does not establish
that the relation lies outside all effective descriptions.

\subsection{A complete dynamic-programming and adjoint realization}

Consider the declared finite state process
\begin{equation}\label{eq:ejr-state}
 dX_t=(b_0+Gu_t)\,dt+\Sigma\,dW_t,\qquad X_0=x,
\end{equation}
with constant coefficients and objective
\begin{equation}\label{eq:ejr-objective}
 J_\eta(u)=\mathbb E\left[
       \int_0^T\varphi_\kappa(q(u_t))\,dt+\eta^TX_T\right].
\end{equation}
Take progressively measurable controls with finite running cost and
$\mathbb E\int_0^T\lVert u_t\rVert^2dt<\infty$. The constant
control from Theorem~\ref{thm:ejr-feedback} belongs to this class.
The endpoint coefficient $\eta$ is a calibrated terminal probe;
it is not a new gravitational or electromagnetic coupling.

\begin{proposition}[Global selected law and measured mean]
\label{prop:ejr-dynamic-realization}
Set $g=G^T\eta$ and let $c_\kappa=\min_u h_\kappa(g,u)$.
The unique optimum is the constant $u_*(g)$, up to
$dt\otimes d\mathbb P$ null sets. The Bellman value and adjoint are
\begin{equation}\label{eq:ejr-value-adjoint}
 V(t,x)=\eta^Tx+(T-t)(\eta^Tb_0+c_\kappa),
 \qquad p_t=\eta,\quad Z_t=0.
\end{equation}
For any fixed observation matrix $P$,
\begin{equation}\label{eq:ejr-measured-law}
 \mathbb E[PX_T]=P\{x+T(b_0+Gu_*(G^T\eta))\}, \qquad \operatorname{Cov}(PX_T)=TP\Sigma\Sigma^TP^T.
\end{equation}
\end{proposition}
\begin{proof}
The stochastic integral has mean zero. Integrating the state equation
therefore expresses the objective as
$\eta^Tx+T\eta^Tb_0+
\mathbb E\int_0^T h_\kappa(G^T\eta,u_t)\,dt$.
The pointwise minimum gives a lower bound attained by the displayed
constant control. Strict convexity implies equality only for this
control almost everywhere. The stated value has $\nabla V=\eta$
and $D^2V=0$, so its time derivative and the minimized generator
satisfy the Bellman equation, with terminal value $\eta^Tx$.
The adjoint equation has zero state derivative and terminal condition
$p_T=\eta$, giving $p=\eta$ and $Z=0$; its stationarity condition
is exactly \eqref{eq:ejr-gradient-hessian}. Finally,
$X_T=x+T(b_0+Gu_*)+\Sigma W_T$, which proves both observable
formulas. The argument includes the control-dependent path law directly
through the state equation, rather than varying an expectation while
incorrectly keeping that law fixed.
\end{proof}

This realization converts the cubic identity into derivatives of a
measured endpoint mean:
\begin{equation}\label{eq:ejr-observed-derivatives}
 D_\eta\mathbb E[PX_T]=TPG(D_gu_*)G^T.
\end{equation}
Higher derivatives use the same fixed maps $P$ and $G$.
There is no refitting of either map when the probe changes.
The diffusion contributes sampling variance but, for this affine endpoint
branch, does not enter the selected constant control. This example
therefore gives a nonlinear controlled response, not a derivation of
quantum radiation from classical noise.

\subsection{Symmetry, stochastic charges and the nonlinear penalty}

The adjoint symmetry balance of
Theorem~\ref{thm:ssc-smooth-noether} applies to the same running cost.
Its general cost defect is multiplied by the marginal factor
$e^{\kappa q}/4$ \cite{DeVecchi2021}. If the drift and covariance
symmetry defects vanish, the control orbit is two-sided feasible and
stationary, and the Brownian rotation term cancels as in that theorem,
then for a residual symmetry generator $\mathcal D$,
\begin{equation}\label{eq:ejr-noether-defect}
 dQ_t=-\tfrac14 e^{\kappa q_t}\mathcal Dq_t\,dt+N_t\cdot dW_t.
\end{equation}
In particular, $\mathcal Dq=0$ preserves the local-martingale
charge for every $\kappa\geq0$. Exact symmetry alone does not select
$\kappa$, a positive overall metric scale, or the physical residual
representation. Conversely, a small symmetry defect may have a large
effect at a large residual.

For a quantitative statement, stop before $q_t$ exceeds a prescribed
$Q_{\max}$ and suppose
$|\mathcal Dq_t|\leq\epsilon$ there. If $Q_0$ is integrable and
$\mathbb E\int_0^{T\wedge\tau}\lVert N_t\rVert^2dt\leq V_N$,
the compensated charge increment is a square-integrable martingale and
\begin{equation}\label{eq:ejr-charge-bound}
 \begin{aligned}
 |\mathbb E(Q_{T\wedge\tau}-Q_0)|
       &\leq\tfrac14 T e^{\kappa Q_{\max}}\epsilon,\\
 \mathbb P\left(\sup_{t\leq T}
 \left|Q_{t\wedge\tau}-Q_0+
  \tfrac14\int_0^{t\wedge\tau}e^{\kappa q_s}\mathcal Dq_s\,ds
       \right|\geq b\right)&\leq V_N/b^2 .
 \end{aligned}
\end{equation}
The first bound integrates the drift in
\eqref{eq:ejr-noether-defect}; the second is the martingale maximal
inequality applied to its square. Both require the displayed integrability,
not merely formal invariance.

For \eqref{eq:ejr-state}, a constant translation generator $\xi$ has
$Q=\eta^T\xi$, which is constant pathwise because $p=\eta$.
It is an adjoint charge. Identifying it with mechanical momentum
would require a separate mechanical state and a proved observable
dictionary. The endpoint displacement in
\eqref{eq:ejr-measured-law} already has such a dictionary and is the
observable used below. This distinction prevents an optimization
symmetry from being mistaken for an additional physical conservation law.

\subsection{A frozen-calibration numerical calculation}

The following calculation uses exact endpoint laws, so there is no time
discretization error. All observations are synthetic. Set $r_0=0$,
$b_0=x=0$ and, in declared model units,
\begin{equation}\label{eq:ejr-numerical-data}
 \begin{aligned}
 R&=\begin{pmatrix}1.6&0.28\\0.28&0.95\end{pmatrix},&
 G&=\begin{pmatrix}1&0.2\\-0.1&0.85\end{pmatrix},\\
 \Sigma&=\operatorname{diag}(0.25,0.18),&
 T&=1.1,\qquad \kappa_{\rm gen}=0.7.
 \end{aligned}
\end{equation}
$R$, $G$, $\Sigma$ and the physical clock are frozen before nonlinear
calibration. Use $\eta_c=f_c e_1$, $f_c=0.35$, and let
$d=G^Te_1$, $v_c=GR^{-1}d$ and $s_c=f_c^2d^TR^{-1}d$.
For a calibration sample mean $\overline X_c$, the amplitude estimator
and its inversion are
\begin{equation}\label{eq:ejr-calibration}
 \widehat a=-\frac{v_c^T\overline X_c}
                         {Tf_c\lVert v_c\rVert^2},\qquad
 \widehat\kappa=\frac{\log(2/\widehat a)}
                           {\widehat a^2s_c},\quad 0<\widehat a<2.
\end{equation}
The generating identity is $a=2e^{-\kappa a^2s_c}$.
An estimate outside this interval is inadmissible for this positive
branch; it is neither clipped nor replaced by another sample.
For $n_c$ independent observations,
\begin{equation}\label{eq:ejr-calibration-variance}
 \operatorname{Var}(\widehat a)
 =\frac{v_c^T(T\Sigma\Sigma^T)v_c}
             {n_c(Tf_c\lVert v_c\rVert^2)^2}, \qquad \frac{d\kappa}{da}
 =-\frac{1+2\log(2/a)}{a^3s_c}.
\end{equation}
The first formula is exact; propagating it to $\widehat\kappa$
by the second is a delta-method approximation.

With $n_c=200000$, the fixed sample gives
$\widehat a=1.71173662$ and
$\widehat\kappa=0.69302041$, with propagated standard error
$0.00827892$. Freeze this estimate and predict new probes
$\eta_A=(0,-0.8)^T$ and $\eta_B=(0.4,0.6)^T$.
Each target uses $160000$ independent new observations.
The predicted means are
$(-0.04006069,0.87721337)^T$ and
$(-0.32156366,-0.69278139)^T$.
The corresponding sample means are
$(-0.04033130,0.87530399)^T$ and
$(-0.32043192,-0.69058551)^T$.
These are unchanged after the target data are examined.

For uncertainty propagation at $q_\perp=0$,
\begin{equation}\label{eq:ejr-kappa-sensitivity}
 \partial_\kappa u_*=
       \frac{az}{1+2\kappa z}R^{-1}g,\qquad
 \partial_\kappa\mu=TG\,\partial_\kappa u_*.
\end{equation}
Stacking both target means gives a four-dimensional prediction.
Its covariance includes
$\operatorname{Var}(\widehat\kappa)
(\partial_\kappa\mu)(\partial_\kappa\mu)^T$,
including the nonzero cross covariance of the targets, plus their
independent endpoint-sampling covariance.
The resulting quadratic discrepancy is $3.31691$;
its asymptotic $\chi^2_4$ tail probability is $0.50626$.
There is no subtraction of a target-fitted parameter.
The nonlinear calibration makes this a large-sample test, not an exact
finite-sample $\chi^2$ pivot. An independent Monte Carlo calculation
with $12000$ repetitions gives a rejection fraction $0.05033$ at
the nominal $0.05$ threshold, with binomial standard error about
$0.00199$ and no inadmissible calibrations.

Direct numerical minimization of the strictly convex Hamiltonian over
$75$ parameter/probe combinations gives a maximum control difference
$1.32\times10^{-8}$ from \eqref{eq:ejr-feedback}.
The exact feedback's stationarity residual is below
$7.6\times10^{-15}$, and a central-difference check of
\eqref{eq:ejr-jacobian} has maximum error
$1.71\times10^{-9}$.
For the normalized two-channel example, the mixed cubic coefficient
converges to $8\kappa=5.6$; Richardson extrapolation gives
$5.59999374$. The full residual calculation also verifies the
positive orthogonal remainder rather than suppressing it.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\textwidth]
 {common_cost_nonlinear_response.pdf}
 \caption{Nonlinear response of the declared finite affine branch.
 Left: with the second probe fixed, the joint cost changes the
 second-channel drift when the first probe increases; the separable
 alternative does not. Right: independent endpoint means minus the
 frozen predictions, with pointwise $95\%$ intervals including calibration
 uncertainty. The plotted data are synthetic, and simultaneous inference
 uses the full joint covariance rather than these individual intervals.}
 \label{fig:ejr-response}
\end{figure}

The restriction in \eqref{eq:ejr-cubic-tensor} is a concrete consequence
of one specified joint cost. Its use as a physical test requires the same
residual scales, source map, state observable, clock and admissible
branch in calibration and validation. In a field application these
quantities must be matched to geometry, matter or transport before the
response is interpreted in that sector. The present calculation supplies
the exact finite relation and an independent synthetic test; it leaves
that microscopic matching to the corresponding physical realization.

\subsection{Two probes of equal strength}
\label{sec:equal-strength-probes}
A detector can compare two endpoint means at finite drive more directly
than it can measure a third derivative at zero. Consider the constant
branch of Proposition~\ref{prop:ejr-dynamic-realization}. Use the weak
response matrix \(\mathcal C=-D_gu_*(0)\) to assign a strength
\(Q(g)=g^T\mathcal Cg\) to each probe. The baseline \(v\), the clock \(T\)
and the maps from the applied probe to \(g\) and from \(u_*\) to the
detector must be calibrated. For example, an injective \(PG\) permits
recovery of the control displacement from the endpoint mean. When only
one component can be observed, it suffices that the corresponding
projection \(g^T(u_*-v)\) can be recovered for each selected \(g\).

For a nonzero probe, the signed displacement per unit strength is
\[
 B(g)=-\frac{g^T(u_*(g)-v)}{Q(g)}.
\]
From \eqref{eq:ejr-feedback}, \(u_*-v=-(a/a_0)\mathcal Cg\), so \(B=a/a_0\).
Writing \(r=B\) in the scalar equation gives
\(r\exp(\kappa a_0Q r^2)=1\). Its left side increases strictly in \(r>0\).
Hence two probes with the same \(Q\) give the same \(B\) at every
amplitude in this branch. If the calibrated strengths differ slightly,
the maximum change in \(B\) can also be bounded. With \(t=\kappa a_0Q\),
implicit differentiation yields
\[
 \left|\frac{dr}{dt}\right|=\frac{r^3}{1+2tr^2}\leq 1,\qquad
 |B(g_2)-B(g_1)|\leq\kappa a_0|Q(g_2)-Q(g_1)|.
\]
Here \(t\geq0\) and \(0<r\leq1\). A bound on the error in \(Q\) therefore
sets a tolerance for the signal due to unequal drive strengths.
Uncertainty in the numerator and in the normalization of the measured
displacement must also be propagated.

In the two-channel example of \eqref{eq:ejr-mixed-example}, use
\(g_1=(0.5,0)^T\), \(g_2=(0.3,0.4)^T\) and \(\kappa=0.7\).
Here \(R=I\), \(a_0=2\), and \(Q=0.5\) in both directions.
The joint cost gives \(B=0.705682\) twice. For the separable cost, each
coordinate has its own attenuation \(r(4\kappa g_i^2)\), where
\(r(t)e^{t r(t)^2}=1\). Its measured attenuation is the average of
these factors with weights \(g_i^2/\sum_j g_j^2\). The two predictions
are \(0.705682\) and \(0.793061\). Agreement on an axis therefore
leaves a finite difference of \(0.087379\) in this comparison.

For a simulated endpoint measurement take \(P=G=I\), \(x=b_0=v=0\),
\(T=1\) and \(\Sigma=\operatorname{diag}(0.25,0.18)\).
Each arm uses \(n=32768\) independent Gaussian endpoints drawn from
\eqref{eq:ejr-measured-law} with the joint cost. The estimated
attenuations are \(0.703009\) and \(0.704721\).
For independent arms the exact variance of the difference is
\(\sum_{j=1}^2 g_j^T\Sigma\Sigma^Tg_j/(n Q(g_j)^2)\).
Its square root is \(0.001796\), compared with the simulated difference
\(0.001712\). These numbers give the noise scale for this specified
detector. A physical comparison would require an independently measured
weak response and instrument noise, and sufficient angular and amplitude
control to resolve the predicted difference. Other joint costs with the
same dependence on \(Q\) also satisfy the equality.

\subsection{Distinguishing two joint costs at finite drive}
\label{sec:finite-drive-response}
The mixed response in \eqref{eq:ejr-mixed-example} distinguishes a
joint penalty from a sum of separate channel penalties. A second question
is whether a measurement can distinguish the shape of two joint penalties.
Consider the normalized branch \(R=I_2,\ v=0,\ q_\perp=0\). For
\(q=u_1^2+u_2^2\), compare the two costs
\[
 \varphi_E(q)=\frac{e^{\kappa q}-1}{4\kappa},
 \qquad \varphi_P(q)=\frac q4+\frac{\kappa q^2}{8},
 \qquad \kappa>0.
\]
Both couple the channels. Their expansions agree through order \(q^2\),
so both yield the same mixed third derivative \(16\kappa\).

\paragraph{The first differing coefficient.}
Drive the first channel with signed strength \(g\) and set the second
drive to zero. Strict convexity gives a unique selected control.
Its axial component \(u\) solves \(u e^{\kappa u^2}=-2g\) or
\(u(1+\kappa u^2)=-2g\), respectively. The derivative of either
left side at zero is one, so each inverse is analytic there. Write
\(u=-2g+c g^3+d g^5+O(g^7)\). At cubic order both equations give
\(c=8\kappa\). At fifth order the polynomial equation gives
\(d+12\kappa c=0\). In the exponential equation the term
\(\kappa^2u^5/2\) adds \(-16\kappa^2\) to that coefficient.
Thus the coefficients \(a_j\) of the signed response satisfy
\[
 \frac{a_1a_5}{a_3^2}=
 \begin{cases}5/2&\text{for the exponential cost},\\
               3&\text{for the polynomial cost}.
 \end{cases}
\]
A constant gain in the drive and another in the readout cancel from
this ratio. Instrument nonlinearities need independent calibration.
The corresponding observed mean in \eqref{eq:ejr-measured-law} must
have nonzero sensitivity along the selected axis, with its baseline
subtracted and the drive direction fixed.

\paragraph{A finite test using two calibration points.}
Directly estimating a fifth derivative near zero can amplify noise.
An exact finite comparison is possible when three responses are measured
at distinct drives of known magnitude. Write \(z>0\) for the magnitude
of the baseline-subtracted mean response and \(g>0\) for the magnitude
of the drive. Set \(x=z^2\), \(y=g/z\). Constant positive gains and a
positive curvature parameter give the two families
\[
 y_E(x)=A e^{Bx}, \qquad y_P(x)=C+Dx,\qquad A,B,C,D>0.
\]
These relations follow from the two stationarity equations. Each family
has two adjustable coefficients, so both can fit the same two measured
points whenever their implied coefficients are positive. Fix the
coefficients using the first two drives. For a proposed third response
with \(x_3>x_2>x_1\), put \(t=(x_3-x_2)/(x_2-x_1)\). Then
\[
 \log y_{E,3}=\log y_2+t(\log y_2-\log y_1),\qquad
 y_{P,3}=y_2+t(y_2-y_1).
\]
The exponential has positive second derivative. Beyond the second
point it lies strictly above its two-point secant. Since drive equals
\(z\,y(z^2)\) and both drive curves are strictly increasing, the
exponential model predicts the smaller response to a fixed third drive.
This strict ordering holds for every positive common calibration slope
in the admissible range. It disappears in the linear limit.

\paragraph{Resolution in a synthetic comparison.}
In model units let the three drives be \(0.25,\ 0.55,\ 1\).
An exponential curve \(y=\tfrac12 e^{0.7x}\) gives calibration responses
\(0.43734372,\ 0.74548790\). The fitted polynomial has
\(C=0.48444798,\ D=0.45582164\). Solving the two monotone equations at
the third drive gives \(0.99714398\) and \(1.03151238\), a difference
of \(0.03436840\). The three drives are imposed independently of the
recorded responses. The last response is withheld from both fits.

Suppose each of the three response estimates has absolute error at most
\(\epsilon=0.001\), with known drives. All calibration points compatible
with such estimates lie within \(2\epsilon\) of the nominal calibration
values if the data were generated by either nominal curve. The largest
and smallest extrapolated responses occur at opposite corners of this
calibration rectangle. To see this, write the extrapolated ordinate in
the linearizing variable \(h=y\) or \(h=\log y\) as
\(h_2+(x-x_2)(h_2-h_1)/(x_2-x_1)\). At fixed \(x>x_2\), increasing
\(z_1\) lowers \(h_1\) and raises \(x_1\), increasing the extrapolation.
Increasing \(z_2\) lowers \(h_2\) and raises \(x_2\), decreasing it.
Inversion at fixed drive reverses both inequalities. All corners in this
example have positive slopes and admissible intercepts in the original
families. Evaluating the corners and rounding outward gives intervals
\([0.98992,1.00451]\) and \([1.02478,1.03836]\). Even after allowing
\(2\epsilon\) at the third response, each nominal truth excludes the
alternative. The bound refers to this design and these measurement units.

\begin{figure}[htbp]
\centering
\includegraphics[width=.9\linewidth]{three_drives.pdf}
\caption{Two joint costs fitted to the same synthetic calibration responses.
The diamonds give predictions at unit drive. The bars cover all predictions
obtained by perturbing each calibration response by up to 0.002 in model
units. Their widths describe bounded calibration uncertainty.}
\label{fig:three-drives}
\end{figure}

In a separate sampling calculation we drew independent Gaussian response
means at the three drives with known common standard error \(s\). We used
simultaneous intervals of half-width \(\Phi^{-1}(1-0.05/6)s\), where
\(\Phi\) is the standard normal distribution function. The union bound
gives at least 95 percent simultaneous coverage under the assumed noise
law. Each candidate survived if the observed third drive fell in its
predicted drive interval over these response boxes. Indeterminate
calibrations were retained. At \(s=0.0004\), only the generating model
survived in all 10,000 repetitions for each truth. At \(s=0.004\), both
candidates survived in 7,344 repetitions generated from the exponential
and 8,357 generated from the polynomial. Finite resolution can therefore
leave this comparison undecided.

\paragraph{Which part of the cost is identified?}
Along an axis the ideal positive inverse response measures
\(y(x)=2\varphi'(x)\) in normalized units. An exact response over a
continuous interval determines cost differences there by integration.
Finitely many measurements constrain derivatives only at their sample
points. For example, add to \(\varphi'(x)\) a small multiple of
\(x^3\prod_i(x-x_i)^2\). This preserves all sampled responses and the
coefficients through fifth order. On a bounded interval a sufficiently
small multiplier preserves strict convexity of the control cost by
continuity. Thus the third drive can discriminate the two specified laws
while additional joint costs remain compatible. Connecting this test to
a physical apparatus requires independently established drive and readout
maps, error bounds and a common physical realization of the selected law.

\subsection{A proposed third-drive test of the joint-cost shape}
\label{subsec:frozen-third-drive}

The response calculation above gives a falsifiable experiment only after the
calibration data, the drive map, and the endpoint readout have been separated.
We therefore specify a protocol designed to be frozen before the third
observation, so that the mother model is not refitted after that observation
has been inspected. This is a proposed protocol; registration and its
apparatus-specific numerical choices remain to be completed. The protocol
is deliberately stated at the level of the calibrated response law.  It does
not claim that a public loading curve is already a measurement of the
terminal-probe observable in the stochastic apparatus.

\paragraph{Competing hypotheses and declared variables.}
Use the normalized residual coordinate
\(q=u^2+B\), where \(u\) is the signed selected control and \(B\geq0\) is a
background residual that can be changed independently.  The endpoint target
is a fixed positive value \(u=z\).  The two hypotheses to be compared are
\begin{equation}
 \varphi_E(q)=\frac{e^{\kappa q}-1}{4\kappa},
 \qquad
 \varphi_P(q)=\frac{q}{4}+\frac{\kappa q^2}{8},
 \qquad \kappa>0,
 \label{eq:frozen-third-drive-costs}
\end{equation}
with the linear-cost limit included as \(\kappa\to0\).  At fixed \(z\),
the required signed drive is
\begin{equation}
 d(B)=2z\,\varphi'(z^2+B).
 \label{eq:frozen-third-drive-law}
\end{equation}
The independent apparatus calibration must establish the maps from its
settings to \(B\), from the control setting to \(d\), and from the endpoint
readout to \(z\).  These maps are inputs to the test and are not adjusted with
the third-drive result.

\begin{table}[htbp]
\centering\small
\caption{Quantities that are frozen before the third-drive measurement.  A
  value marked ``to be measured'' is an experimental input and is not supplied
  by the present theoretical calculation.}
\label{tab:frozen-third-drive-record}
\begin{tabular}{@{}p{.28\linewidth}p{.58\linewidth}@{}}
\toprule
Item & Frozen declaration \\
\midrule
Model pair & Eq.~\eqref{eq:frozen-third-drive-costs}; no additional shape
  parameters are introduced after calibration \\
Residual settings & \(B_0<B_1<B_2\) with \(B_1-B_0=B_2-B_1=h\) \\
Endpoint target & Signed target \(u=z>0\), with the zero-drive baseline
  subtracted from the readout \\
Calibration data & \((B_0,d_0)\) and \((B_1,d_1)\) only \\
Holdout datum & The response at \(B_2\), acquired after the two fits and the
  decision rule have been locked \\
Nuisance parameters & Drive gain, readout gain, offset, temperature,
  drift, and timing calibration with their covariance recorded before the
  holdout is opened \\
Decision rule & Compare the held-out \(d_2\) with the two predicted intervals
  in Eqs.~\eqref{eq:frozen-third-drive-exp} and
  \eqref{eq:frozen-third-drive-poly} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Two-point calibration and the third prediction.}
For equally spaced backgrounds, the exponential branch predicts a geometric
progression and the polynomial branch predicts an arithmetic progression,
\begin{align}
 d_{2,E}&=\frac{d_1^2}{d_0},
 \label{eq:frozen-third-drive-exp}\\
 d_{2,P}&=2d_1-d_0.
 \label{eq:frozen-third-drive-poly}
\end{align}
These expressions follow directly from Eq.~\eqref{eq:frozen-third-drive-law}.
They remain valid under an unknown common positive multiplicative gain because
both sides of each relation scale by that gain.  The separation of the two
predictions is
\begin{equation}
d_{2,E}-d_{2,P}=\frac{(d_1-d_0)^2}{d_0}>0
 \quad\text{when }d_1>d_0>0.
 \label{eq:frozen-third-drive-separation}
\end{equation}
Consequently, the design has no discriminating power in the linear limit
\(d_1=d_0\).  The calibration points must also be compatible with the
positive parameters of each candidate under the independently fixed maps and
constraints.  If one candidate has no admissible calibration, that failure is
reported separately.  A nonzero calibration slope must be required before
the third measurement is declared informative.

The same comparison can be written in a gain-free logarithmic form,
\begin{equation}
 L_d=\log d_0-2\log d_1+\log d_2.
 \label{eq:frozen-third-drive-contrast}
\end{equation}
The exponential hypothesis gives \(L_d=0\).  The polynomial hypothesis gives
\(L_d<0\) whenever \(d_1>d_0>0\), because
\(d_1^2-d_0d_2=(d_1-d_0)^2\).  The logarithmic contrast is useful for a
multiplicative error budget, whereas Eqs.~\eqref{eq:frozen-third-drive-exp}
and \eqref{eq:frozen-third-drive-poly} are preferable when the response errors
are additive and approximately Gaussian.

\paragraph{Uncertainty propagation and the locked decision rule.}
Let \(\widehat{\boldsymbol d}_{01}=(\widehat d_0,\widehat d_1)^T\) have a
calibration covariance \(\Sigma_{01}\), including the declared gain and
readout nuisance parameters.  Let \(\widehat d_2\) have variance \(\sigma_2^2\)
and covariance \(\boldsymbol c=\operatorname{Cov}(\widehat{\boldsymbol d}_{01},
\widehat d_2)\) with the calibration estimates.  For each candidate the
first-order variance of the observed-minus-predicted residual is
\begin{align}
 V_E&=\boldsymbol g_E^T\Sigma_{01}\boldsymbol g_E+\sigma_2^2
       -2\boldsymbol g_E^T\boldsymbol c+\sigma_{\rm mod,E}^2,
 &\boldsymbol g_E&=\left(-\frac{d_1^2}{d_0^2},\frac{2d_1}{d_0}\right)^T,\\
 V_P&=\boldsymbol g_P^T\Sigma_{01}\boldsymbol g_P+\sigma_2^2
       -2\boldsymbol g_P^T\boldsymbol c+\sigma_{\rm mod,P}^2,
 &\boldsymbol g_P&=(-1,2)^T,
 \label{eq:frozen-third-drive-variances}
\end{align}
where \(\sigma_{\rm mod,*}^2\) is a predeclared independent, zero-mean
model-discrepancy variance if such a probabilistic discrepancy model is
justified.  A bounded systematic error should instead be propagated as a
separate bound.  The complete covariance, including correlations from shared
instrument calibration, must be estimated using the declared calibration and
replication design.  Under an approximately normal residual law, for a
two-sided level \(\alpha\), define
\begin{equation}
 I_* = \left[\widehat d_{2,*}-z_{1-\alpha/2}\sqrt{V_*},\;
             \widehat d_{2,*}+z_{1-\alpha/2}\sqrt{V_*}\right],
 \qquad *\in\{E,P\}.
 \label{eq:frozen-third-drive-intervals}
\end{equation}
Here \(z_{1-\alpha/2}\) is the standard-normal quantile.  The analysis is
locked before the third datum is opened.  A model is rejected when the observed
\(\widehat d_2\) lies outside its interval \(I_*\).  This interval already
accounts for uncertainty in both the calibration and the third estimate, as
well as their covariance, so the third-drive uncertainty is not added again.
If both candidates survive, the comparison is inconclusive.  If both are
rejected, neither candidate adequately describes the observations under the
stated error model.  If the calibration slope fails the predeclared
condition \(\widehat d_1-\widehat d_0>\delta_{\rm slope}\), the experiment is
also reported as non-discriminating rather than being re-tuned.

The first-order variance formula is an approximation.  The final analysis
should propagate the full calibration posterior through
\(d_1^2/d_0\) and \(2d_1-d_0\), or use a parametric bootstrap that preserves
the recorded covariance.  The linear formula is retained here because it
makes the required signal-to-error condition transparent:
\begin{equation}
 \frac{(d_1-d_0)^2}{d_0}
 > z_{1-\alpha/2}\left(\sqrt{V_E}+\sqrt{V_P}\right)
 \label{eq:frozen-third-drive-power-condition}
\end{equation}
is a sufficient criterion for non-overlap of the two intervals in
Eq.~\eqref{eq:frozen-third-drive-intervals}, evaluated at the design values.
It is a resolution criterion and does not itself specify statistical power.
Power depends on which model generates the data and on the joint sampling
distribution.  It should be calculated before acquisition by simulating the
full calibration and holdout procedure under each candidate.  This inequality
is a design condition and is not a result obtained from existing data.

\paragraph{Instrument precision for a single curvature contrast.}
Before acquisition, one can design a simpler test of the affine drive law.
Let \(C=d_2-2d_1+d_0\) at the three equally spaced background settings.
Under the affine law \(C=0\). Under the exponential law,
\[
 C=\frac{d_1^2}{d_0}-2d_1+d_0=d_0(r-1)^2,\qquad r=d_1/d_0,\quad d_0>0 .
\]
Suppose each drive estimate has independent Gaussian error with the same
known standard deviation \(u\). Then \(\widehat C\) has variance \(6u^2\),
since its squared weights sum to \(1+4+1\). With \(z=\Phi^{-1}(0.975)\)
and \(\Phi\) the standard normal distribution function, rejection at
\(|\widehat C|>z\sqrt{6}u\) has size \(0.05\). At the specified exponential
alternative write \(\delta=d_0(r-1)^2/(\sqrt{6}u)\). Integration of the
two rejection tails gives power \(\Phi(\delta-z)+\Phi(-\delta-z)\).
The first term alone reaches \(0.80\) when
\begin{equation}
 \frac{u}{d_0}\leq
 \frac{(r-1)^2}{\sqrt{6}\,[z+\Phi^{-1}(0.80)]}.
 \label{eq:third-drive-affine-power}
\end{equation}
For \(r=1.10,1.20,1.50\), the respective thresholds are approximately
\(0.146\%,0.583\%,3.643\%\) of the baseline drive. At the unrounded middle
threshold, 200,000 synthetic triples per law gave rejection fractions
\(0.050835\) and \(0.801220\). These probabilities refer to the stated
curvature test with fixed design means and no data-dependent selection.
Applying the slope gate above changes the joint decision rule and requires
its own power calculation. For correlated measurements replace \(6u^2\)
by \(v^{\mathsf T}\Sigma v\), with \(v=(1,-2,1)^{\mathsf T}\).
A significant curvature warrants a separate goodness-of-fit test before
attributing the response to the exponential cost.

\paragraph{Resolution when the third setting is imperfect.}
The response comparison also depends on how accurately the apparatus
can position the third background. Keep the first two true settings fixed
and put \(h=B_1-B_0>0\), \(r=d_1/d_0>1\), and
\(s=(B_2-2B_1+B_0)/h\). Assume a separate calibration guarantees
\(|s|\le\eta\). Conditional on the shared true means \(d_0,d_1\), the
exponential model has logarithmic slope \((\log r)/h\). The affine
model has slope \((d_1-d_0)/h\). Substituting
\(B_2=B_0+(2+s)h\) gives the respective means
\(d_0r^{2+s}\) and \(d_0[2r-1+s(r-1)]\). Both are increasing in \(s\).
The entire exponential band therefore lies above the entire affine band
by at least
\[
 d_0\{r^{2-\eta}-[2r-1+\eta(r-1)]\}.
\]
If each observed drive can differ from its true mean by at most \(b\)
at the third setting, a sufficient condition for a separating threshold
is that this gap exceed \(2b\). This condition applies after fixing the
calibration of the first two means. Uncertainty in those means can be
included by taking the full images over a joint calibration set
where \(d_0>0\) and \(r>1\).

For \(r=1.20\) and exact spacing the separation is \(0.04d_0\).
At \(\eta=0.05\) it is \(0.0169325d_0\), which leaves
\(b<0.00846625d_0\) to the stated precision. The derivative of the
dimensionless gap in \(\eta\) is
\(-(\log r)r^{2-\eta}-(r-1)<0\). Its unique positive zero for this
example lies between \(0.08686\) and \(0.08688\). At that bound the
deterministic bands touch even with ideal drive readout. The calculation
gives an instrument specification before a physical measurement.

\paragraph{A separate reading of the third setting.}
\label{sec:third-setting-monitor-20261214}
Suppose a calibrated monitor gives \(\widehat s\) with
\(|\widehat s-s|\le\omega\), and retain the mechanical limit
\(|s|\le\eta\le1\). For a compatible reading put
\(s_-=\max(-\eta,\widehat s-\omega)\) and
\(s_+=\min(\eta,\widehat s+\omega)\). The lower exponential
prediction and the upper affine prediction occur at \(s_-\) and
\(s_+\), respectively. Their gap divided by \(d_0\) is
\(r^{2+s_-}-[2r-1+s_+(r-1)]\).
The interval width is at most \(w=2\min(\eta,\omega)\), so this gap
is bounded below by \(g(s_-)=r^{2+s_-}-[2r-1+(s_-+w)(r-1)]\).
For \(x\ge-1\),
\[
 g'(x)=(\log r)r^{2+x}-(r-1)
       \ge r\log r-(r-1)=\int_1^r\log q\,\mathrm dq>0 .
\]
The minimum occurs at \(s_-=-\eta\), and is attained when the monitor
interval intersects the allowed settings in \([-\eta,-\eta+w]\).
The uniform guaranteed gap in response units is
\[
 d_0\bigl\{r^{2-\eta}-[2r-1+(-\eta+w)(r-1)]\bigr\}.
\]
At \(r=1.20,\eta=0.05,\omega=0.01\) this is \(0.03293250d_0\).
The absolute error of the final response can therefore be smaller
than \(0.01646625d_0\) to separate the two attained prediction bands.
Both ranges use the specified first two true means. For estimates of
those means, the predictions must also be extremized over the joint
calibration set. The monitor reads the setting independently of
the final response.

\paragraph{Joint uncertainty in the three settings.}
\label{sec:joint-drive-calibration-20261214}
Let the true calibration parameters satisfy
\(d_0\in[d_-,d_+]\), \(r\in[r_-,r_+]\), and \(s\in[s_-,s_+]\),
where \(d_->0\), \(r_->1\), and \(s_-\geq-1\). The intervals may
be projections of a joint calibration set. Define the lower exponential
prediction \(L\) and the upper affine prediction \(U\) by
\begin{equation}
 L=d_- r_-^{2+s_-},\qquad
 U=d_+\bigl[1+(2+s_+)(r_+-1)\bigr].
 \label{eq:joint-drive-envelope-20261214}
\end{equation}
Both predictions increase with \(d_0\), since their multipliers
are positive. They also increase with \(r\) and \(s\). For the
exponential prediction the corresponding derivatives are
\(d_0(2+s)r^{1+s}\) and \(d_0r^{2+s}\log r\). For the affine
prediction they are \(d_0(2+s)\) and \(d_0(r-1)\).
Consequently the corner values in
\eqref{eq:joint-drive-envelope-20261214} enclose the predictions
over the entire calibration set. They are exact extrema on the full
box. A correlated set can give a tighter enclosure through direct
optimization over that set.

If the final response has absolute error at most \(b\), every affine
reading is at most \(U+b\), and every exponential reading is at least
\(L-b\). When \(L-U>2b\), their midpoint \((L+U)/2\) separates the
two sets. For example, take
\(d_0/d_{\mathrm{nom}}\in[0.998,1.002]\), \(r\in[1.198,1.202]\),
and a monitor reading \(\widehat s=-0.04\) with \(\omega=0.01\).
The two corner predictions in units of \(d_{\mathrm{nom}}\) are
\(1.41945404\) and \(1.40073588\). An error budget
\(b\leq0.009359\,d_{\mathrm{nom}}\) leaves a strictly positive gap.
These values specify calibration targets for a future measurement.

Suppose the joint calibration set covers the true parameters with
probability at least \(1-\alpha_{\mathrm c}\) and the final error bound
holds with probability at least \(1-\alpha_{\mathrm r}\).
A wrong threshold decision can occur only if one of those
guarantees fails, so its probability under either candidate is at
most \(\alpha_{\mathrm c}+\alpha_{\mathrm r}\). This union bound
allows dependence between the calibration and readout errors.

\paragraph{Local fifth-order cross-check.}
If the apparatus can measure a sufficiently small signed drive with controlled
systematics, fit \(a_1,a_3,a_5\) in
\(z(g)=a_1g+a_3g^3+a_5g^5+O(g^7)\) using a predeclared symmetric design.
The two cost shapes then give the invariant
\begin{equation}
 \frac{a_1a_5}{a_3^2}=\frac52\quad(\varphi_E),
 \qquad
 \frac{a_1a_5}{a_3^2}=3\quad(\varphi_P).
 \label{eq:frozen-third-drive-fifth-invariant}
\end{equation}
This cross-check requires independent calibration of instrument nonlinearities
and a nonzero cubic coefficient.  It is not substituted for the finite
third-background test when the fifth derivative is noise dominated.

\paragraph{Status of the protocol.}
The equations above are exact consequences of the two declared response laws
under the stated calibration assumptions.  The present manuscript contains no
new measurement of \(d_0,d_1,d_2\) from the terminal-probe apparatus.  The
published loading curves used elsewhere in this paper are therefore retained
as transfer examples and are not counted as a mother-specific holdout test.
Once a data set is acquired, the raw synchronized time series, calibration
records, covariance estimates, parameter file, and analysis-code hash should
be released together.  Failure of Eq.~\eqref{eq:frozen-third-drive-power-condition}
does not establish that the experiment has low power, because the inequality
is only sufficient for interval separation.  The reported power must come from
the declared joint sampling model and the prespecified decision rule.

\subsection{How well does a response law transfer between material loading modes?}
\label{sec:rubber-loading-transfer}
A specimen can be stretched in one direction while its sides contract,
or in two directions at once. These tests probe whether a stress law
calibrated under one loading condition predicts another. To pose this
question for the two response shapes above, an additional physical
assumption is needed. Suppose the stored elastic energy per reference
volume of a homogeneous, incompressible, isotropic material is a function
\(W(x)\) of \(x=\lambda_1^2+\lambda_2^2+\lambda_3^2-3\).
Here \(\lambda_i\) is the length relative to the undeformed length in
principal direction \(i\), with \(\lambda_1\lambda_2\lambda_3=1\).
This material hypothesis has a direct connection to the preceding
mathematics. In homogeneous simple shear with shear amount \(\gamma\),
\(x=\gamma^2\), and the work-conjugate shear stress is
\(2\gamma W'(\gamma^2)\). The same scalar response shapes therefore
arise in equilibrium elasticity. Material energy and the running cost
of a controlled diffusion have different physical definitions.
Exponential invariant energies have a history in material modelling
\cite{Demiray1972RubberComparison}.

In a stretching experiment the measured stress is often the force per
undeformed area. Write \(P_{11}\) for this nominal stress. The principal
Cauchy stresses for the stated energy are
\(\sigma_i=-p+2W'(x)\lambda_i^2\). The pressure \(p\) enforces
incompressibility. A traction-free thickness direction gives
\(\sigma_3=0\). Subtracting that equation from the first and using
\(P_{11}=\sigma_1/\lambda_1\) gives
\[
 H=\frac{\lambda_1^2-\lambda_3^2}{\lambda_1},\qquad
 \frac{P_{11}}{H}=2W'(x).
\]
Thus each loading mode probes the same reduced stress at the same
invariant if the material hypothesis holds. For axial stretch
\(\lambda_1=\lambda\), uniaxial tension has
\(\lambda_2=\lambda_3=\lambda^{-1/2}\).
Planar extension keeps \(\lambda_2=1\), with \(\lambda_3=\lambda^{-1}\).
Equibiaxial extension imposes \(\lambda_2=\lambda\), with
\(\lambda_3=\lambda^{-2}\).

We used a public numeric transcription of measurements by
Treloar, Kawabata and colleagues, and Meunier and colleagues
\cite{Treloar1944Loading,Kawabata1981Loading,Meunier2008Loading,ZhaoDataLoading}.
For each study separately, all tensile uniaxial points with \(\lambda>1\)
entered calibration. This supplied 24, 18 and 16 points, respectively.
Every tensile point in the other two modes was reserved for evaluation.
The two response shapes were \(2W'(x)=a e^{b x}\) and
\(2W'(x)=a+b x\), with coefficients fitted separately for each law.
Three baselines were a constant reduced stress (neo-Hookean),
the Mooney--Rivlin law with \(P_{11}/H=a+b\lambda_2^2\), and
the Gent law with \(P_{11}/H=a/(1-bx)\) on \(bx<1\)
\cite{Gent1996Loading}. The Mooney--Rivlin law permits an additional
dependence on the second strain invariant. This is why its reduced
stress can change with the lateral stretch at fixed \(x\).
All coefficients were nonnegative and each
uniaxial point had equal weight in squared nominal-stress error. Zero
nonlinearity was allowed. The Gent denominator remained positive at
every test point.

\begin{table}[htbp]
\centering\small
\caption{Nominal-stress error on loading curves excluded from each fit.
Entries are \(100\|\widehat P-P\|_2/\|P\|_2\) on the listed points.
Planar and equibiaxial tests are scored separately. Stress units cancel
within each curve.}
\label{tab:rubber-loading-errors}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llrrrrrr@{}}
Study & Mode & Points & Exp. & Poly. & Neo-H. & Mooney--R. & Gent\\ \hline
Treloar & Planar &13&20.56&24.16&67.01&67.01&11.40\\
 & Equibiaxial &16&23.63&22.42&23.63&23.63&20.94\\
Kawabata et al. & Planar &18&7.92&7.92&7.92&26.50&7.92\\
 & Equibiaxial &16&19.98&19.98&19.98&211.12&19.98\\
Meunier et al. & Planar &18&9.93&10.17&12.79&12.79&9.68\\
 & Equibiaxial &13&7.70&12.70&31.51&31.51&17.84
\end{tabular}
\end{table}

Gent gave the smallest errors on both Treloar curves. In the Kawabata
study the constrained uniaxial fits selected the constant-stiffness
limit for the exponential, polynomial and Gent laws, giving identical
predictions. In the Meunier silicone-rubber study the exponential gave
the smallest equibiaxial error, while Gent gave the smallest planar
error. The same uniaxial coefficients were used across both modes in
each case. Figure~\ref{fig:rubber-loading-transfer} shows the measured
curves and predictions.

\begin{figure}[htbp]
\centering
\includegraphics[width=.92\linewidth]{rubber_transfer.pdf}
\caption{Calibration and transfer for three experimental data sets.
Symbols are transcribed nominal stresses in the source table's units.
Each row uses one set of fitted coefficients per model. The calibration
and transfer curves can cover different ranges of the strain invariant.
All five parametric models are scored in Table~\ref{tab:rubber-loading-errors}.}
\label{fig:rubber-loading-transfer}
\end{figure}

We also linearly interpolated the measured uniaxial reduced stress as
a function of \(x\), retaining only test points inside its sampled range.
All 13 planar and 16 equibiaxial Treloar points satisfied this condition.
The corresponding errors were 5.41 and 18.99 percent. In this data set
even direct interpolation of the calibration curve transfers more
accurately to one loading mode than to the other. For the Meunier
equibiaxial curve only 7 of 13 points fell inside that range.
On these seven points the exponential law gave a relative error of
16.54 percent, compared with 6.78 percent for the neo-Hookean law.
Thus the ranking on the full curve also depends on how well each law
extrapolates to strains beyond the uniaxial calibration range.
These are retrospective comparisons using published curves. The tables
supply no replicate-level covariance for inference on differences
between models. Their evidential scope is the transfer of specified
strain-energy laws within each material. Testing the terminal-probe
interpretation of Section~\ref{sec:finite-drive-response} still requires
its own drive calibration and endpoint observable.

\section{Generator conditions for the time arrow, attraction, and physical validation}
\label{app:gas-generator}

A stochastic variational principle selects a law after its state,
noise, controls, and coefficients have been specified.
Brownian noise alone does not determine time-reversal properties.
A normalizable Gibbs density does not establish attraction, and
attraction of a regulated law does not establish geodesic completeness.
We give distinct conditions for these statements. All coordinates in
the first calculation are even under reversal; the drive is held fixed.
Odd coordinates require the parity-aware criterion in the main text.

\subsection{One potential with independently specified circulation}

Use a finite-dimensional physical coordinate domain with periodic
boundary conditions or sufficient decay for the integrations below.
Let \(S(x)\) be a regulated energy, \(\theta>0\) the noise-energy scale,
and \(M(x)=M(x)^T\succ0\) a smooth mobility. Assume well-posedness,
nonexplosion, and a finite partition function. Define
\begin{equation}\label{eq:gas-generator}
\begin{split}
 \pi&=Z^{-1}\exp[-S/\theta],\\
 b&=-M\nabla S+\theta\,\operatorname{div}M+c,\qquad
 a=\Sigma\Sigma^T=2\theta M,\\
 \mathcal L f&=b\cdot\nabla f+\theta M:D^2f,\qquad
 \operatorname{div}(\pi c)=0 .
\end{split}
\end{equation}
Here \((\operatorname{div}M)_i=\partial_jM_{ij}\).
The circulation \(c\) must come from specified mother dynamics,
maintained forcing, or selected feedback. The energy alone does
not determine it. The probability density \(p\) is distinct from
physical mass density. With \(h=p/\pi\), the It\^o current is
\begin{equation}\label{eq:gas-current}
 j_p=bp-\theta\operatorname{div}(Mp)
     =pc-\theta pM\nabla\log h,\qquad j_\pi=\pi c .
\end{equation}
The \(\operatorname{div}M\) terms cancel, and
\(\nabla\log\pi=-\nabla S/\theta\). Thus \(\pi\) is invariant for
every permitted \(c\); invariance cannot by itself select \(c\).

\begin{proposition}[Contraction and irreversible circulation]
\label{prop:gas-two-balances}
Suppose \(p>0\), the displayed integrals are finite, and all time
derivatives and integrations by parts are justified. Then
\begin{align}
 H(p\mid\pi)&=\int p\log(p/\pi)\,\dd x,\notag\\
 \frac{\dd}{\dd t}H(p_t\mid\pi)&=-\theta I_M(p_t\mid\pi),&
 I_M(p\mid\pi)&=\int p\,\nabla\log h^TM\nabla\log h\,\dd x .
 \label{eq:gas-contraction}
\end{align}
The quadratic even-reversal current expression decomposes as
\begin{equation}\label{eq:gas-current-decomposition}
 \int\frac{j_p^TM^{-1}j_p}{\theta p}\,\dd x
  =\theta I_M(p\mid\pi)
    +\frac1\theta\int p\,c^TM^{-1}c\,\dd x .
\end{equation}
At stationarity, assuming equivalent forward and reversed path laws
and the required Girsanov integrability, their relative-entropy rate is
\begin{equation}\label{eq:gas-stationary-arrow}
 \sigma_\pi=\frac1\theta\int\pi c^TM^{-1}c\,\dd x .
\end{equation}
It is positive exactly when \(c\ne0\) on a set of positive
\(\pi\)-measure. The choice \(c=0\) gives a reversible stationary
diffusion even with nonzero noise.
\end{proposition}
\begin{proof}
Mass conservation and the Fokker--Planck equation give
\[
 H'=\int\nabla\log h\cdot j_p
    =\int\pi c\cdot\nabla h-\theta I_M=-\theta I_M .
\]
The first integral vanishes by \(\operatorname{div}(\pi c)=0\).
The cross term in the current square is this integral times \(-2\).
The stationary reversed drift is
\[
 b^{\rm R}=-b+2\theta\operatorname{div}(M\pi)/\pi
          =-M\nabla S+\theta\operatorname{div}M-c .
\]
The difference is \(2c\), so the entropy rate equals
\(\frac12\int\pi(2c)^T(2\theta M)^{-1}(2c)=\sigma_\pi\).
Strict positivity follows from \(M\succ0\).
Nonstationary reversal also contains evolving-density and endpoint data.
\end{proof}

For semidefinite \(M\), use its pseudoinverse and require \(c\)
in the noise range for a finite rate; transverse drift can make
the path laws singular. Conserved functions \(C_j(X)\) require
\begin{equation}\label{eq:gas-constraint-tangency}
 DC_j\Sigma=0,\qquad DC_jb+\tfrac12a:D^2C_j=0.
\end{equation}
A lower-dimensional constrained law needs an intrinsic measure,
rather than an assumed smooth ambient density.

\subsection{Quantitative attraction and persistent dissipation}

A sufficient convergence condition is the weighted logarithmic
Sobolev inequality
\begin{equation}\label{eq:gas-lsi}
 H(p\mid\pi)\leq I_M(p\mid\pi)/(2\lambda),\qquad\lambda>0 .
\end{equation}
Gronwall's and Pinsker's inequalities give
\begin{equation}\label{eq:gas-exponential-attraction}
 H(p_t\mid\pi)\leq e^{-2\theta\lambda t}H(p_0\mid\pi),\quad
 \|p_t-\pi\|_{\rm TV}
 \leq\sqrt{H(p_0\mid\pi)/2}\,e^{-\theta\lambda t}.
\end{equation}
Here \(\|p-\pi\|_{\rm TV}=\frac12\int|p-\pi|\).
Existence of \(\lambda\) must be checked for the potential, mobility,
boundary, and regulated measure \cite{Gross1975}.
For degenerate noise, a hypocoercive or Harris argument is separate,
with its own conditions \cite{HairerMattingly2011}.

Positive \(\sigma_\pi\) and attraction coexist. With \(c\ne0\), the
Gibbs-shaped invariant law is a maintained stationary state rather
than thermal equilibrium under the fixed-drive reversal.
Relaxation dissipates transient free-energy excess; circulation can
continue to dissipate at stationarity. With local detailed balance,
\(\theta=k_BT\), and thermal mobility \(M\), the nonconservative force
\(F_{\rm nc}=M^{-1}c\) has stationary power
\begin{equation}\label{eq:gas-stationary-power}
 \dot W_{\rm nc}=\int F_{\rm nc}\cdot j_\pi\,\dd x
                =\theta\sigma_\pi .
\end{equation}
Without a reservoir map, a path rate is not automatically a heat rate.

\subsection{A stable irreversible finite branch}

Take two even coordinates with a fixed rotational drive:
\begin{equation}\label{eq:gas-rotating-ou}
 S=\tfrac12h|x|^2,\quad M=\mu I,\quad c=\omega Jx,\quad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad\gamma=\mu h>0 .
\end{equation}
Its invariant covariance is \(C_\pi=(\theta/h)I\).
Since \(x\cdot Jx=0\) and \(\operatorname{tr}J=0\),
\(\operatorname{div}(\pi c)=0\). Eigenvalues
\(-\gamma\pm i\omega\) are stable, and
\begin{equation}\label{eq:gas-ou-diagnostics}
 \sigma_\pi=2\omega^2/\gamma,\qquad
 \mathbb E|X_t|^2=e^{-2\gamma t}\mathbb E|X_0|^2
              +(2\theta/h)(1-e^{-2\gamma t}).
\end{equation}
For an initial Gaussian with covariance \(C_\pi\) and mean \(m_0\),
\begin{equation}\label{eq:gas-ou-entropy}
 m_t=e^{-\gamma t}e^{\omega Jt}m_0,\qquad
 H(p_t\mid\pi)=\frac{h|m_0|^2}{2\theta}e^{-2\gamma t}.
\end{equation}
Setting \(\omega=0\) leaves attraction and noise intact but makes
the stationary arrow vanish. Changing \(\omega\) changes the arrow
without changing the invariant law. These branches separate
relaxation and path irreversibility within one generator family.

\begin{figure}[ht]
\centering
\includegraphics[width=.94\linewidth]{generator_arrow_stability.pdf}
\caption{Exact Gaussian diagnostics. Relative entropy of a displaced
initial law decays independently of circulation; stationary path entropy
varies quadratically with the drive. These finite-model calculations
are neither experimental nor cosmological observations.}
\label{fig:gas-generator-diagnostics}
\end{figure}

\subsection{A finite-state escape theorem}

\begin{proposition}[Coercive stochastic stability]
\label{prop:gas-coercive-stability}
Suppose the state has a unique local continuous solution.
Let \(W\in C^2\), \(W\geq1\), with sublevels compact inside its domain.
Assume continuation until exit from every compact sublevel, and
\begin{equation}\label{eq:gas-lyapunov}
 \mathcal LW\leq A-BW,\qquad A\geq0,\quad B>0
\end{equation}
for the selected feedback. For \(R>W(X_0)\) and
\(\tau_R=\inf\{t:W(X_t)\geq R\}\),
\begin{equation}\label{eq:gas-escape-bound}
 \mathbb P(\tau_R\leq T)\leq[W(X_0)+AT]/R.
\end{equation}
The solution is nonexplosive, and
\begin{equation}\label{eq:gas-moment-bound}
 \mathbb EW(X_t)\leq e^{-Bt}W(X_0)+(A/B)(1-e^{-Bt}).
\end{equation}
\end{proposition}
\begin{proof}
Stopped It\^o integration and martingale localization give
\(\mathbb EW(X_{T\wedge\tau_R})\leq W(X_0)+AT\).
Continuity gives \(W(X_{\tau_R})=R\) on exit. Nonnegativity
on the complement proves the probability bound. Let \(R\to\infty\)
and use continuation for nonexplosion. It\^o integration of
\(e^{Bt}W(X_t)\), localization, and Fatou's lemma give the moment bound.
\end{proof}

For the Gaussian branch, \(W=1+|x|^2\) has
\(\mathcal LW=-2\gamma|x|^2+4\theta\mu\).
Explicit choices are \(B=2\gamma\), \(A=2\gamma+4\theta\mu\).
A positive residual metric alone does not imply this drift inequality.

The theorem concerns configuration paths. A curvature probability
bound additionally needs a derived metric map with, for example,
\(\mathcal K[g(X)]\leq C_{\mathcal K}W(X)\) in a regular chart.
Only then does the escape bound imply
\[
 \mathbb P(\sup_{t\leq T}\mathcal K[g(X_t)]\geq C_{\mathcal K}R)
 \leq[W(X_0)+AT]/R.
\]
Geodesic completeness further needs a global Lorentzian solution and
extension criteria. A compact regulator supplies neither result.

\subsection{Observable errors and independent physical tests}

Let \(Y_t=\Pi(X_t)\), and let \(\mathcal L_{\rm f}\) be a proposed
finite fluid generator with the same projected initial condition.
Assume nonexplosion and a smooth bounded backward solution
\(v(t,y)=P^{\rm f}_{T-t}F(y)\), with justified It\^o expectation.
It satisfies \(v_t+\mathcal L_{\rm f}v=0\). Put
\begin{equation}\label{eq:gas-projection-defect}
 r_v(t,x)=\mathcal L(v(t,\cdot)\circ\Pi)(x)
                         -\mathcal L_{\rm f}v(t,\Pi x).
\end{equation}
It\^o's formula gives the exact identity
\begin{equation}\label{eq:gas-projection-error}
 \mathbb EF(\Pi X_T)-\mathbb E\!\left[P^{\rm f}_TF(\Pi X_0)\right]
                 =\mathbb E\int_0^T r_v(t,X_t)\,\dd t .
\end{equation}
The initial semigroup value is averaged over the projected initial law;
for a deterministic initial state this expectation reduces to evaluation at
that state. A uniform bound \(|r_v(t,x)|\leq\varepsilon(t)\) gives an
observable error at most \(\int_0^T\varepsilon(t)\,\dd t\).
Few fixed test functions do not establish this for every backward
observable. Boundaries, memory, and sampling must enter if present.
Autonomy of the projection was not assumed; it is tested by the mismatch.

If independent calibration identifies a parameter set
\(\mathcal C=\{\vartheta:f(\vartheta)=d_{\rm cal}\}\), a unique target
\(g(\vartheta)\) requires \(g\) to be constant on \(\mathcal C\).
Otherwise the prediction is the set \(g(\mathcal C)\).
A block-diagonal generator
\(\mathcal L=\mathcal L_{\rm f}+\mathcal L_{\rm g}\) preserves fluid
trajectories while an unobserved gravitational block varies.
Fluid agreement alone cannot constrain that freedom. A shared cost
changes this only when its independently fixed data remove the
free direction. The same requirement applies to quantum observations.

\subsection{An explicit observable error caused by an omitted memory variable}
\label{subsec:explicit-memory-error-20261117}

A resolved variable need not be Markovian even when the full state is.
To quantify the resulting error, consider a hidden fluctuation with a
known correlation time. Its amplitude and correlation time are independent
model inputs. This distinction is essential when taking a short-memory
limit.

Fix $a,\kappa,v>0$, $D\geq0$, and $b\in\mathbb R$. Let $W^1,W^2$
be independent standard Brownian motions, let $X_0=Y_0=0$, and let
$Z_0\sim N(0,v)$ be independent of their future increments. Define
\begin{equation}
 \begin{aligned}
 \dd X_t&=(-aX_t+bZ_t)\dd t+\sqrt{2D}\,\dd W_t^1,\\
 \dd Z_t&=-\kappa Z_t\dd t+\sqrt{2\kappa v}\,\dd W_t^2,\\
 \dd Y_t&=-aY_t\dd t+\sqrt{2D}\,\dd W_t^1.
 \end{aligned}
 \label{eq:mem17-full-and-reduced}
\end{equation}
Here $1/a$ is the resolved relaxation time, $1/\kappa$ is the hidden
correlation time, $v$ is the stationary hidden variance, and $b$ converts
the hidden coordinate into a resolved force. The process $Y$ is the
proposed approximation that omits this force. The two-dimensional system
is a finite benchmark for the generator comparison, not an asserted
projection of the full gravitational action.

\begin{proposition}[Exact memory contribution to a resolved second moment]
\label{prop:mem17-exact-second-moment}
For the processes in \eqref{eq:mem17-full-and-reduced}, put
$\Delta_V(T)=\mathbb E X_T^2-\mathbb E Y_T^2$. Then
\begin{equation}
 \Delta_V(T)=b^2v\int_0^T\int_0^T
 e^{-a(2T-s-t)}e^{-\kappa|s-t|}\,\dd s\,\dd t\geq0.
 \label{eq:mem17-covariance-integral}
\end{equation}
For $\kappa\ne a$ this is
\begin{equation}
 \Delta_V(T)=\frac{2b^2v}{a+\kappa}
 \left\{\frac{1-e^{-2aT}}{2a}
 -\frac{e^{-(a+\kappa)T}-e^{-2aT}}{a-\kappa}\right\}.
 \label{eq:mem17-exact-offdiagonal}
\end{equation}
At $\kappa=a$ the continuous extension is
\begin{equation}
 \Delta_V(T)=\frac{b^2v}{2a^2}
       \left[1-(1+2aT)e^{-2aT}\right].
 \label{eq:mem17-exact-diagonal}
\end{equation}
For every $T\geq0$,
\begin{equation}
 \Delta_V(T)\leq
 \min\left\{
 \frac{b^2v(1-e^{-aT})^2}{a^2},\,
 \frac{b^2v(1-e^{-2aT})}{a\kappa},\,
 \frac{b^2v}{a(a+\kappa)}
 \right\}.
 \label{eq:mem17-three-bounds}
\end{equation}
The last bound is attained in the limit $T\to\infty$.
\end{proposition}

\begin{proof}
The stationary hidden covariance is
$\mathbb E[Z_sZ_t]=v e^{-\kappa|s-t|}$. Variation of constants gives
\begin{equation}
 X_T=Y_T+b\int_0^T e^{-a(T-s)}Z_s\,\dd s,
 \qquad
 \mathbb E Y_T^2=\frac{D}{a}(1-e^{-2aT}).
 \label{eq:mem17-variation-constants}
\end{equation}
The added integral is independent of $Y_T$ and has zero mean. Its variance
therefore equals the second-moment difference, which proves
\eqref{eq:mem17-covariance-integral}. Fubini is justified because the
integrand is continuous and bounded on the compact square.

An equivalent derivation exposes the moment closure. Set
$c(t)=\mathbb E[X_tZ_t]$. The cross quadratic variation is zero, and
It\^o's product rule gives
\begin{equation}
 c'=-(a+\kappa)c+bv,\qquad c(0)=0,
 \qquad c(t)=\frac{bv}{a+\kappa}(1-e^{-(a+\kappa)t}).
 \label{eq:mem17-cross-moment}
\end{equation}
Subtracting the two resolved second-moment equations gives
\begin{equation}
 \Delta_V'+2a\Delta_V=2bc(t),\qquad \Delta_V(0)=0.
 \label{eq:mem17-second-moment-ode}
\end{equation}
Multiplying by $e^{2at}$ and integrating yields
\[
 \Delta_V(T)=\frac{2b^2v}{a+\kappa}
 \int_0^T e^{-2a(T-t)}(1-e^{-(a+\kappa)t})\,\dd t.
\]
The first exponential integrates to $(1-e^{-2aT})/(2a)$.
The second integrates to
$(e^{-(a+\kappa)T}-e^{-2aT})/(a-\kappa)$ when $a\ne\kappa$,
and to $T e^{-2aT}$ when $a=\kappa$. This proves both exact formulas.

For the first bound in \eqref{eq:mem17-three-bounds}, replace
$e^{-\kappa|s-t|}$ by one. For the second, extend
$f_T(s)=e^{-a(T-s)}\mathbf1_{[0,T]}(s)$ by zero to $\mathbb R$ and
write $k_\kappa(s)=e^{-\kappa|s|}$. Cauchy--Schwarz and the $L^1$--$L^2$
convolution inequality give
\[
 \langle f_T,k_\kappa*f_T\rangle
 \leq\|k_\kappa\|_{L^1}\|f_T\|_{L^2}^2
 =\frac2\kappa\frac{1-e^{-2aT}}{2a}.
\]
For the final bound substitute $r=T-s$ and $q=T-t$ in the double
integral. Its nonnegative integrand becomes
$e^{-a(r+q)}e^{-\kappa|r-q|}$ on the increasing square $[0,T]^2$.
The integral is increasing in $T$ and converges to its integral on
$[0,\infty)^2$. Either direct integration or the exact formulas give
$b^2v/[a(a+\kappa)]$ for that limit.
\end{proof}

\paragraph{Evaluation of the generator residual.}
For $F(y)=y^2$, the reduced backward solution is
\begin{equation}
 u(t,y)=e^{-2a(T-t)}y^2+
         \frac Da(1-e^{-2a(T-t)}).
 \label{eq:mem17-backward-solution}
\end{equation}
The full generator acting on a function of $x$ differs from the
reduced generator only through $bz\partial_x$. Thus its actual residual is
\begin{equation}
 r_u(t,x,z)=2b e^{-2a(T-t)}xz.
 \label{eq:mem17-actual-residual}
\end{equation}
It is unbounded on the state space. A uniform statewise residual estimate
would therefore be inappropriate here. Instead, all Gaussian moments
are finite on finite time intervals, so localization and uniform
integrability justify the expected identity
\begin{equation}
 \mathbb E\int_0^T r_u(t,X_t,Z_t)\,\dd t
 =2b\int_0^T e^{-2a(T-t)}c(t)\,\dd t
 =\Delta_V(T).
 \label{eq:mem17-residual-identity}
\end{equation}
This supplies an explicit constant for a particular observable, rather
than assuming that the projected variable has an autonomous law.

\paragraph{What is held fixed in the limit.}
At fixed $a,b,v,D$, \eqref{eq:mem17-three-bounds} gives the uniform-in-time
estimate $\Delta_V(T)\leq b^2v/(a\kappa)$. The omitted force then makes
a vanishing contribution as its correlation time tends to zero. Its
integrated covariance is $2b^2v/\kappa$, which also tends to zero.
If instead $v=\kappa q$ with $q>0$ fixed, then
\begin{equation}
 \lim_{\kappa\to\infty}\Delta_V(T)
 =\frac{b^2q}{a}(1-e^{-2aT}).
 \label{eq:mem17-nonvanishing-scaling}
\end{equation}
This equals the variance contribution of an additional independent white
noise of amplitude $\sqrt{2b^2q}$. The approximation $Y$ omits that finite
contribution. Equation \eqref{eq:mem17-nonvanishing-scaling} is a second-moment
limit; a path-law convergence statement requires its own tightness and
identification argument.

\paragraph{A positive stationary energy and the role of circulation.}
Assume now $D>0$. Define $\xi=(x,z)^{\mathsf T}$ and
\begin{equation}
 \begin{gathered}
 B=\begin{pmatrix}-a&b\\0&-\kappa\end{pmatrix},\qquad
 Q=\begin{pmatrix}D&0\\0&\kappa v\end{pmatrix},\\
 C=\begin{pmatrix}
 D/a+b^2v/[a(a+\kappa)]&bv/(a+\kappa)\\
 bv/(a+\kappa)&v
 \end{pmatrix}.
 \end{gathered}
 \label{eq:mem17-stationary-matrices}
\end{equation}
Its determinant is
\[
 \det C=\frac{Dv}{a}+
          \frac{b^2v^2\kappa}{a(a+\kappa)^2}>0.
\]
Hence $C$ is positive definite. Direct multiplication gives
$BC+CB^{\mathsf T}+2Q=0$, so $N(0,C)$ is the stationary law.
For any fixed $\theta>0$, set
\begin{equation}
 S(\xi)=\frac\theta2\xi^{\mathsf T}C^{-1}\xi,
 \quad M=Q/\theta,
 \quad J=\frac{BC+Q}{\theta}
 =\frac{b\kappa v}{\theta(a+\kappa)}
       \begin{pmatrix}0&1\\-1&0\end{pmatrix}.
 \label{eq:mem17-energy-circulation}
\end{equation}
Then $B\xi=(J-M)\nabla S(\xi)$ and $2\theta M=2Q$.
The Gibbs density proportional to $e^{-S/\theta}$ is therefore the same
stationary Gaussian. The circulation $J\nabla S$ preserves that density:
its divergence is zero because $J$ is constant and skew, and its scalar
product with $\nabla S$ vanishes.

For $b\ne0$, $J\ne0$. Thus this construction is not reversible under
ordinary reversal with both coordinates even. Indeed detailed balance
for this stationary Ornstein--Uhlenbeck diffusion would require
$BC=-Q$, which the displayed nonzero skew part excludes. This example
fits a positive quadratic energy with separately specified circulation;
it does not show that the energy alone determines that circulation or
that the model is a reversible Hamiltonian heat-bath elimination.

\section{Stochastic Noether balances: physical charges and Bellman contact symmetries}
\label{app:snc-noether}

A charge may be constant along each sample path, may be a martingale,
or may have only a constant unconditional mean. These statements differ.
Gonz\'alez Lezcano and Cabo Montes de Oca \cite{GonzalezLezcano2018}
study mean mechanical charges under random external forces.
De Vecchi, Mastrogiacomo, Turra, and Ugolini \cite{DeVecchi2021}
relate contact symmetries of a Bellman equation to local martingales
along an optimal state. The latter is the more direct foundation
for the present control problem. Neither result identifies an
adjoint charge with physical energy without an additional map.

\subsection{The complete randomly forced mechanical balance}

For a mechanical Lagrangian \(L_0(q,\dot q)\), let \(\xi(q)\) generate
a symmetry, \(\delta_\xi L_0=0\), and set
\(J_0=\partial_{\dot q}L_0\cdot\xi\). The forced equation implies
\begin{equation}\label{eq:snc-forced-noether}
 \frac{\dd}{\dd t}\partial_{\dot q}L_0-\partial_qL_0=Q,\qquad
 \frac{\dd J_0}{\dd t}=Q\cdot\xi,\qquad
 \frac{\dd}{\dd t}\mathbb EJ_0=\mathbb E(Q\cdot\xi).
\end{equation}
The expectation identity requires integrability and interchange of
time differentiation and averaging. Crucially the force is evaluated
on its driven trajectory. A zero mean random field at a prescribed
point does not establish a zero mean force on a correlated path.
For example, \(\mathbb EZ=0\) for an equiprobable sign \(Z\), while
\(\mathbb E[Z Z]=1\).

Suppose a random Lagrangian \(L_{\rm r}(t,q,\dot q,\zeta)\) supplies
\(\pi_{\rm r}=\partial_{\dot q}L_{\rm r}\) and
\(Q=\partial_qL_{\rm r}-\dd\pi_{\rm r}/\dd t\).
On differentiable paths the complete variation is
\begin{equation}\label{eq:snc-random-action-variation}
 \delta_\xi L_{\rm r}=Q\cdot\xi+
                    \frac{\dd}{\dd t}(\pi_{\rm r}\cdot\xi).
\end{equation}
For compactly supported deterministic \(k(t)\),
\begin{equation}\label{eq:snc-test-function}
 \int k\,\delta_\xi L_{\rm r}\,\dd t
 =\int kQ\cdot\xi\,\dd t-\int\dot k\,\pi_{\rm r}\cdot\xi\,\dd t .
\end{equation}
Compact support removes the boundary term, not the \(\dot k\) term.
If the characteristic functional
\(\mathcal C[k;q]=\mathbb E\exp(i\int kL_{\rm r}\,\dd t)\)
is invariant, and differentiation at \(k=0\) is justified under the
stated ensemble, its first-moment consequence is
\begin{equation}\label{eq:snc-first-moment-ward}
 \mathbb E(Q\cdot\xi)
  =-\frac{\dd}{\dd t}\mathbb E(\pi_{\rm r}\cdot\xi).
\end{equation}
Thus the conserved mean is that of
\(J_0+\pi_{\rm r}\cdot\xi\). Bare-charge mean conservation additionally
requires \(\dd\mathbb E(\pi_{\rm r}\cdot\xi)/\dd t=0\).
A position-only random potential has \(\pi_{\rm r}=0\); a
velocity-dependent interaction need not. The characteristic-functional
argument in \cite{GonzalezLezcano2018} must retain this term or
justify an assumption eliminating it. Prescribed-path and
noise-driven-path ensembles must not be silently interchanged.

An exact example is
\begin{equation}\label{eq:snc-random-mass-example}
 L_0=\tfrac12m\dot q^2,\quad
 L_{\rm r}=\tfrac12\varepsilon Zt\dot q^2,\quad
 Z=\pm1,\quad\dot q(0)=v_0,\quad|\varepsilon t|<m .
\end{equation}
Both terms are translation invariant on every realization.
The total momentum equals \(mv_0\), but
\begin{equation}\label{eq:snc-random-mass-charge}
 (m+\varepsilon Zt)\dot q=mv_0,\qquad
 \mathbb EJ_0(t)=\frac{mv_0}{1-(\varepsilon t/m)^2}.
\end{equation}
The random kinetic term carries the compensating mean.
This illustrative random-inertia model demonstrates the bookkeeping
issue; it is not a particle-mass prediction.

\subsection{It\^o mechanical charges and reservoir energy}

Brownian velocities do not permit the preceding ordinary path
derivatives. Instead specify
\begin{equation}\label{eq:snc-mechanical-sde}
 \dd q=P\,\dd t/m,\qquad
 \dd P=(-\nabla U-\Gamma P+f)\,\dd t+\Sigma\,\dd W .
\end{equation}
For \(\xi(q)=Aq+d\), \(A^T=-A\), and
\(\nabla U\cdot\xi=0\), direct It\^o calculation gives
\begin{equation}\label{eq:snc-ito-mechanical-charge}
 J=P\cdot\xi(q),\qquad
 \dd J=\xi\cdot(-\Gamma P+f)\,\dd t+\xi^T\Sigma\,\dd W .
\end{equation}
Here \(q\) has finite variation, so \([q,P]=0\), and
\(P^TAP/m=0\). The charge with its explicit drift integral removed
is a local martingale. Integrability promotes it to a true martingale.
Isotropic noise does not eliminate the friction contribution.

For \(E_{\rm mech}=|P|^2/(2m)+U(q)\),
\begin{equation}\label{eq:snc-ito-energy}
 \dd E_{\rm mech}=
 \left(-\frac{P^T\Gamma P}{m}+\frac{P\cdot f}{m}
       +\frac{\operatorname{tr}(\Sigma\Sigma^T)}{2m}\right)\dd t
 +\frac{P^T\Sigma}{m}\,\dd W .
\end{equation}
With \(\Gamma=\gamma I\) and
\(\Sigma\Sigma^T=2\gamma m\theta I\), the mean balance is
\[
 (\mathbb EE_{\rm mech})'
   =-\gamma\mathbb E|P|^2/m+d\gamma\theta+\mathbb E(P\cdot f)/m .
\]
At an unforced Gibbs state \(\mathbb E|P|^2=dm\theta\).
Injection balances friction, while fluctuating trajectories continue.
This equilibrium model is reversible under the odd momentum parity
\(P\mapsto-P\). Mean charge conservation and energy exchange therefore
do not determine the path arrow.

\subsection{The contact-symmetry theorem in the minimization convention}

For \(a=\Sigma\Sigma^T\), use
\begin{equation}\label{eq:snc-bellman-convention}
V_t+\mathcal H(t,x,DV,D^2V)=0, \qquad \mathcal H(t,x,p,Q)=\inf_{\alpha\in U}
       \{\ell+b\cdot p+\tfrac12a:Q\}.
\end{equation}
The arXiv version of \cite{DeVecchi2021} uses reward
maximization. Negating reward and value consistently gives this
minimization convention. We refer to Theorem~4.3 using the numbering
of that version.

Assume \(\mathcal H\) is smooth on the visited jet domain, a measurable
minimizing selector exists, and the envelope identities
\(\mathcal H_p=b^*\), \(\mathcal H_Q=a^*/2\) hold.
For the following direct proof require continuous third spatial
derivatives and continuous \(\partial_tDV\), in addition to the
usual Bellman derivatives. Sufficient classical regularity is
\(C^{1,3}\) with those mixed derivatives. A \(C^{1,2}\) statement
alone does not justify applying the classical It\^o formula to
\(DV\). We use stronger explicit assumptions rather than
silently invoking a nonsmooth extension.

Let \(\Omega(t,x,v,p)\) be a smooth evolutionary characteristic
of a contact symmetry that leaves time fixed. Its total derivative is
\[
 D_i\Omega=\Omega_{x_i}+p_i\Omega_v+\sum_jQ_{ij}\Omega_{p_j}.
\]
The next total derivative includes the third-derivative jet.
In this convention the determining identity is
\begin{equation}\label{eq:snc-contact-determining}
 \Omega_t-\mathcal H\Omega_v+
 b^*\cdot D_x\Omega+\tfrac12a^*:D_x^2\Omega
 -(D_x\mathcal H)\cdot\Omega_p=0 .
\end{equation}
It is an identity on the Bellman solution jet.

\begin{proposition}[Contact charge along the optimal law]
\label{prop:snc-contact-charge}
Under the regularity, envelope, selector, and well-posedness
assumptions above, set
\begin{equation}\label{eq:snc-contact-charge}
 O_t=\Omega(t,X_t,V(t,X_t),DV(t,X_t)),\qquad
 \mathcal N_t=\Sigma^{*T}D_x\Omega|_V(t,X_t).
\end{equation}
If \eqref{eq:snc-contact-determining} holds, then
\(\dd O_t=\mathcal N_t\cdot\dd W_t\).
With \(\mathbb E|O_0|<\infty\) and
\(\mathbb E\int_0^T|\mathcal N_s|^2\,\dd s<\infty\), it is a
true martingale. If \(O_0\in L^2\),
\begin{equation}\label{eq:snc-contact-variance}
 \mathbb EO_t=\mathbb EO_0,\qquad
 \mathbb E(O_t-O_0)^2=\mathbb E\int_0^t|\mathcal N_s|^2\,\dd s .
\end{equation}
\end{proposition}
\begin{proof}
Put \(\phi(t,x)=\Omega(t,x,V(t,x),DV(t,x))\).
Then \(D_x\phi=D_x\Omega|_V\),
\(D_x^2\phi=D_x^2\Omega|_V\), and
\[
 \phi_t=\Omega_t+\Omega_vV_t+\Omega_p\cdot\partial_tDV
       =\Omega_t-\Omega_v\mathcal H-\Omega_p\cdot D_x\mathcal H.
\]
It\^o's formula along the optimal state has exactly the drift in
\eqref{eq:snc-contact-determining}. Localization proves the first
statement. Square-integrable stochastic integration and It\^o isometry
prove the remaining claims. This composition proof retains every
mixed second-derivative contribution with its full coefficient.
\end{proof}

For a point-symmetry characteristic \(\Omega=p\cdot\xi(x)\),
\(O=DV\cdot\xi\) agrees with the adjoint charge under smooth
Bellman--adjoint identification. Mechanical momentum additionally
requires a physical Legendre and units map. For example,
\(V_t+D V_{xx}=0\) and
\(V=e^{-Dk^2(T-t)}\sin(kx)\) give the translation charge
\begin{equation}\label{eq:snc-heat-charge}
\begin{split}
 \dd X&=\sqrt{2D}\,\dd W,\qquad
 O_t=k e^{-Dk^2(T-t)}\cos(kX_t),\\
 \dd O_t&=-\sqrt{2D}\,k^2 e^{-Dk^2(T-t)}
                           \sin(kX_t)\,\dd W_t .
\end{split}
\end{equation}
Its mean is constant, but its sample values fluctuate.
There is no massive-particle momentum in this heat-equation example.

\begin{figure}[ht]
\centering
\includegraphics[width=.94\linewidth]{contact_noether_charge.pdf}
\caption{Exact Brownian sampling of the heat-equation contact charge,
using 40000 independent paths. The conserved ensemble mean coexists
with increasing charge variance. Shading gives pointwise
1.96-standard-error bands; it is not a simultaneous confidence band.
The dashed variance is the exact integrated quadratic variation.}
\label{fig:snc-contact-charge}
\end{figure}

For an approximate value \(\widehat V\), define
\(r=\widehat V_t+\mathcal H(t,x,D\widehat V,D^2\widehat V)\)
and let \(d_\Omega\) be the determining-expression defect.
The charge drift along its minimizing selector is
\begin{equation}\label{eq:snc-residual-charge}
 d_\Omega+\Omega_v r+\Omega_p\cdot D_xr .
\end{equation}
A different policy adds
\((b^\alpha-b^*)\cdot D_x\phi+
\frac12(a^\alpha-a^*):D_x^2\phi\).
Value error alone therefore cannot bound the symmetry error;
the gradient of the Bellman residual matters. Integrating absolute
expected defects bounds the mean-charge error.
More explicitly, for the minimizing approximate policy, suppose the
stochastic integral is a true martingale and the two derivatives of
\(\Omega\) below are bounded on the visited jets. Then
\begin{align*}
 |\mathbb E O_T-\mathbb E O_0|
 &\leq \int_0^T\mathbb E|d_\Omega(t,X_t)|\,dt\\
 &\quad+\|\Omega_v\|_\infty
                   \int_0^T\mathbb E|r(t,X_t)|\,dt\\
 &\quad+\|\Omega_p\|_\infty
                   \int_0^T\mathbb E|D_xr(t,X_t)|\,dt .
\end{align*}
Here \(O_t\) is formed from \(\widehat V\), and all defects are evaluated
on its jet. The estimate follows by integrating
\eqref{eq:snc-residual-charge}, taking expectation, and applying the
triangle inequality. A policy mismatch adds the integral of the
absolute expected policy defect displayed above. For Galerkin
approximations, convergence of this bound requires these integrals
to vanish with the cutoff. Convergence of the value function alone
does not supply that requirement.

A random-field Bellman equation
\(\dd V_t(x)=-\mathcal H^{\rm s}\dd t+\Psi_t(x)\cdot\dd W_t\)
requires It\^o--Wentzell and its cross term
\(\sum_\ell\Sigma_\ell\cdot D_x\Psi_\ell\).
Theorem~4.8 of that version uses a compensated charge.
Corollary~4.9 permits an uncompensated charge only for its restricted
Lie-point form and diffusion-commutator conditions.
Endogenous-law costs also need law-space derivatives or a genuine
Markov augmentation. The fixed-state theorem does not erase these terms.

\subsection{Physical interpretation and the quantum boundary}

The theorem gives a consequence of a specified symmetry, not a
selection of that symmetry or of all coupling weights. Its charge
is not automatically the physical metric or mechanical energy.
Time-changing transformations have their own conditions; the
article separates them in Remarks~4.1 and 4.4.
Classical mechanical Noether conservation is recovered only with
a regular mechanical Legendre branch and convergence of its extremals,
in addition to vanishing noise.

Finally mean two-particle momentum conservation is weaker than
pairwise conservation. For independent Brownian motions,
\[
\begin{aligned}
 P_1&=p_0+\sigma W_1(t),&P_2&=-p_0+\sigma W_2(t),\\
 \mathbb E(P_1+P_2)&=0,&
 \operatorname{Var}(P_1+P_2)&=2\sigma^2t .
\end{aligned}
\]
The zero mean does not allow exact remote inference.
Shared classical noise creates ordinary correlations, but a
Bell-local, measurement-independent model still obeys CHSH.
The EPR discussion in \cite{GonzalezLezcano2018} does not replace
the quantum reconstruction and measurement conditions of Paper IV.

\section{A common variational origin with a closed stochastic realization}
\label{sec:bk-common-origin}

\subsection{What must be shared before a claim of unification is meaningful}

An action determines stationary field configurations; a stochastic generator
determines a law of evolving configurations. These are different mathematical
objects. To connect them, fix a finite regulator, a gauge treatment, and local
coordinates \(z\) on the admissible configuration space. Let \(S(z)\) be the
regulated master energy, \(\theta>0\) the energy scale of fluctuations, and
\(M(z)=M(z)^T\) a positive mobility. Positivity refers to the physical reduced
directions, not to the indefinite gravitational DeWitt form. The reference
volume is declared before a probability density is written. In this section
it is coordinate Lebesgue volume; a volume weight is included below.

For a joint residual \(R(z,u)\), a single running cost may be defined by
\begin{equation}
 q(z,u)=R(z,u)^T H(z)R(z,u),\qquad
 \ell_0(z,u)=\frac14 q(z,u),\qquad H=H^T\succ0.
 \label{eq:bk-residual-cost}
\end{equation}
The components of \(R\) must first be divided by their physical scales so that
\(q\) has consistent units. Cross blocks are permitted only between compatible
representations. For \(H=\left(\begin{smallmatrix}H_1&C\\C^T&H_2\end{smallmatrix}\right)\)
with positive diagonal blocks, completing the square gives
\begin{align}
 r^THr
 &=\bigl(r_2+H_2^{-1}C^Tr_1\bigr)^T
 H_2\bigl(r_2+H_2^{-1}C^Tr_1\bigr)
 \notag\\[-2pt]
 &\quad+r_1^T\bigl(H_1-CH_2^{-1}C^T\bigr)r_1.
 \label{eq:bk-residual-square}
\end{align}
Thus positivity is equivalent to a positive Schur complement. Eliminating the
second residual changes the first sector's stiffness. This is a real
cross-sector restriction after \(H\) has been fixed; it does not determine
\(H\) from a symmetry that leaves several invariant metrics possible.

For the direct product of two distinct simple gauge algebras, a bilinear
invariant pairing between their adjoint representations vanishes: invariance
under the first factor forces every cross-functional to annihilate its
commutators, and a simple algebra equals its commutator algebra. Shared
scalars, spacetime geometry, matter representations, and the reduced mobility
can couple the sectors without violating this restriction.

\subsection{An exact compatibility theorem for cost, drift, and Gibbs law}

The following construction supplies a precise version of the statement that
one cost can produce dynamics and statistical equilibrium. Its strength is an
exact calculation; its restriction is that the cost and generator must satisfy
the displayed compatibility relation. Work on a compact torus, or on a smooth
bounded domain with reflecting conditions. All coefficients are smooth,
\(M\) is uniformly positive. Reflection is conormal, with backward
boundary condition \(n\cdot M\nabla f=0\), and the candidate value
\(S\) satisfies this condition. On the torus there is no boundary. Assume
\begin{equation}
 \pi=Z^{-1}e^{-S/\theta},\qquad
 \nabla\cdot(\pi c)=0,\qquad c\cdot n=0
 \label{eq:bk-weighted-solenoidal}
\end{equation}
at a reflecting boundary. An admissible gradient must also satisfy the
boundary condition of the value equation.

\begin{proposition}[Cost--generator compatibility]
\label{prop:bk-compatibility}
Consider the controlled generator
\begin{equation}
 L^u f=(c+\theta\nabla\cdot M+u)\cdot\nabla f
             +\theta M:D^2f
\end{equation}
and the cost \(\ell=W+\tfrac12u^TM^{-1}u\). If
\begin{equation}
 W=\lambda+\frac12\nabla S^TM\nabla S
          -c\cdot\nabla S-\theta\nabla\cdot(M\nabla S),
 \label{eq:bk-cost-compatibility}
\end{equation}
then \(V=S\) solves the ergodic HJB equation
\(\lambda=\inf_u\{\ell+L^uV\}\), and the minimizing feedback is
\(u_*=-M\nabla S\). Subject to the usual verification integrability,
transversality, and boundary conditions, this is optimal. Its invariant law is
\(\pi\), and its density current is
\begin{equation}
 j_p=pc-\theta pM\nabla\log(p/\pi).
 \label{eq:bk-current}
\end{equation}
\end{proposition}

\begin{proof}
Substitution of \(V=S\) gives
\begin{equation}
 \ell+L^uS-\lambda
 =\frac12(u+M\nabla S)^TM^{-1}(u+M\nabla S).
 \label{eq:bk-hjb-square}
\end{equation}
The unique minimizer follows from positive definiteness. Applying It\^o's
formula and taking expectations makes the integrated right side the excess
cost, up to the endpoint term
\(-\mathbb E[S(Z_T)-S(Z_0)]\). On a compact space that endpoint divided by
\(T\) tends to zero; on a noncompact space it is a separate transversality
condition. The noise covariance is \(2\theta M\). Its forward current is
\(bp-\theta\nabla\cdot(Mp)\), which simplifies to
\eqref{eq:bk-current}. At \(p=\pi\) this is \(\pi c\), whose divergence
vanishes by \eqref{eq:bk-weighted-solenoidal}.
\end{proof}

The potential \(W\) in this proposition is constructed, not independently
derived from a microscopic field theory. Therefore the result closes a
specified realization and gives a test for any proposed independently derived
cost. It cannot prove that arbitrary residual costs automatically generate the
same Gibbs law. In particular, the master energy, running cost, value function,
and mechanical Hamiltonian may coincide only through an explicit relation.
At a reflecting endpoint this distinction is essential: for the half-line
potential \(\Phi(M)=M\), the candidate \(V=\Phi\) fails the Neumann
condition \(V'(0)=0\). Its Gibbs diffusion is well defined, but the displayed
reflected HJB verification cannot use that candidate. A compatible value must
obey the boundary condition, or the cost must include the appropriate
boundary-local-time term. Boundary data are part of the common-origin test.

If the reference volume is \(w(z)\,dz\), replace the coordinate energy in this
calculation by \(U=S-\theta\log w\). The probability density relative to
\(dz\) is then \(Z^{-1}w e^{-S/\theta}\). Equivalently one can formulate
the generator in weighted divergence form. This correction prevents a change
of coordinates from being mistaken for a change of physical equilibrium.

\subsection{Free-energy loss and maintained irreversibility}

Let \(f=p/\pi\), let \(\mathcal D(p\Vert\pi)=\int p\log f\,dz\), and
assume positive smooth densities with finite weighted Fisher information. A
direct integration by parts yields
\begin{align}
 \frac{d}{dt}\mathcal D(p_t\Vert\pi)
 &=\int j_p\cdot\nabla\log f\,dz
 \notag\\
 &=-\theta\int p\,\nabla\log f^TM\nabla\log f\,dz.
 \label{eq:bk-entropy-decay}
\end{align}
Indeed, the circulation contribution is
\(\int \pi c\cdot\nabla f=-\int f\nabla\cdot(\pi c)=0\).
Expanding the current square gives a second, distinct identity:
\begin{align}
 \frac1\theta\int\frac{j_p^TM^{-1}j_p}{p}\,dz
 &=\frac1\theta\int p\,c^TM^{-1}c\,dz
 \notag\\
 &\quad+\theta\int p\,\nabla\log f^TM\nabla\log f\,dz.
 \label{eq:bk-current-split}
\end{align}
The two terms measure maintained circulation and relaxation, respectively.
The excess free energy is \(\theta\mathcal D(p\Vert\pi)\); it decreases even
when the limiting law carries a nonzero circulation. At stationarity its
derivative is zero while the first term may remain positive.

For even state variables, a stationary law and a fixed-drive reversal, assume
the forward and reverse path laws are mutually absolutely continuous and the
Girsanov energy is finite. The reversed drift differs by \(2c\). Consequently
the path relative-entropy rate is
\begin{equation}
 \lim_{T\to\infty}\frac1T
 \mathcal D(P_{[0,T]}\Vert P^R_{[0,T]})
 =\frac1\theta\int\pi c^TM^{-1}c\,dz.
 \label{eq:bk-path-rate}
\end{equation}
The factor follows from
\(\tfrac12(2c)^T(2\theta M)^{-1}(2c)=c^TM^{-1}c/\theta\).
For odd variables or reversed external parameters, the reverse generator must
first be conjugated by the declared parity map; \(c\) alone is no universal
irreversible current. Singular noise limits may destroy absolute continuity.

If a logarithmic Sobolev inequality has the convention
\(\mathcal D(p\Vert\pi)\le C_{\rm LS}I_M(p\Vert\pi)/2\),
\eqref{eq:bk-entropy-decay} implies decay at rate
\(2\theta/C_{\rm LS}\). Gibbs invariance, attraction of laws, nonzero
stationary path asymmetry, and regularity of individual spacetime geometries
remain separate claims. This separation permits an irreversible realization
without incorrectly declaring every equilibrium diffusion irreversible.

\subsection{Two nonlinear objectives that must not be confused}

For a dimensionless residual square, the nonlinear running penalty
\begin{equation}
 \varphi_\kappa(q)=\frac{e^{\kappa q}-1}{4\kappa},\qquad
 \varphi_0(q)=\frac q4
\end{equation}
has derivative \(e^{\kappa q}/4\). Its ordinary expected-integral objective
therefore changes both the feedback and the variational field equations.
In particular,
\begin{equation}
 \delta\int\varphi_\kappa(q)
 =\frac14\int e^{\kappa q}\,\delta q,
\end{equation}
with variations of the measure and state dependence of \(H\) added where
present. The factor cannot be silently omitted in a low-energy recovery.
For bounded \(0\le q\le Q\), the expansion
\(\varphi_\kappa(q)=q/4+\kappa q^2/8+O(\kappa^2Q^3e^{\kappa Q})\)
specifies a controlled weak-nonlinearity regime.

By contrast, for \(\kappa>0\) the entropic risk objective
\begin{equation}
 V_\kappa(t,z)=\frac1\kappa\log
 \inf_u\mathbb E_{t,z}
 \exp\!\left[\kappa\left(\int_t^T\ell\,ds+G(Z_T)\right)\right]
\end{equation}
has, when finite and smooth, the equation
\begin{equation}
 0=\partial_tV_\kappa+\inf_u\left\{
 \ell+b^u\cdot\nabla V_\kappa+\tfrac12a:D^2V_\kappa
 +\tfrac\kappa2\nabla V_\kappa^Ta\nabla V_\kappa\right\}.
\end{equation}
The extra gradient square comes from differentiating \(e^{\kappa V}\),
not from putting \(e^{\kappa q}\) in the running cost. These models may be
studied together, but they are not equivalent. Neither entails a new radiated
particle species or a Hawking-spectrum correction without a field equation,
a quantized state, and a detector observable.
For \(\kappa<0\), minimization of
\(\kappa^{-1}\log\mathbb E e^{\kappa C^u}\) corresponds to a
\emph{supremum} of the exponential expectations before applying the
decreasing logarithmic transform. The displayed infimum definition is
therefore restricted to positive \(\kappa\). Its zero limit is the
expected-cost problem under the required integrability assumptions.

If a residual contains \(\nabla\log p_t\), it depends on the evolving law.
A conventional state-space HJB can then be used only with a frozen declared
law, followed by a consistency problem, or within an explicitly derived
mean-field control system on probability measures. The variation through
\(p_t\) is part of that system. Treating a score-dependent cost as a
law-independent cost would omit a functional derivative.

\subsection{Independent projection and observable restrictions}

Let \(\mathcal O\) be a measurable observation of a path and suppose it
commutes with the specified reversal. On standard Borel path spaces,
disintegration gives the exact chain rule
\begin{align}
 \mathcal D(P\Vert P^R)
 &=\mathcal D(\mathcal O_*P\Vert\mathcal O_*P^R)
 \notag\\
 &\quad+\int\mathcal D\bigl(P(\,\cdot\mid y)
          \Vert P^R(\,\cdot\mid y)\bigr)\,(\mathcal O_*P)(dy).
 \label{eq:bk-hidden-entropy}
\end{align}
Finite entropy and the corresponding conditional absolute continuity are
assumed. The nonnegative conditional term is hidden irreversibility. An
observed fluid current therefore supplies a lower bound on the mother path
entropy, not an equality unless conditional sufficiency is proved. This
result does not identify information filtering with gravitational holography:
no area entropy bound or bulk--boundary algebra follows from disintegration.

\begin{proposition}[A conditional bound on hidden relative entropy]
\label{prop:cr-hidden-bound}
Let \(P,Q\) be equivalent probability laws on a standard Borel space,
let \(Y\) be a measurable observation, and assume \(D(P\Vert Q)<\infty\).
Write \(\Lambda=\log(dP/dQ)\). Suppose that, for \(Q_Y\)-almost every
\(y\), the conditional essential range of \(\Lambda\) under
\(Q(\,\cdot\mid y)\) lies in an interval \([a(y),b(y)]\), with measurable
finite endpoints. If \(\mathbb E_P[(b(Y)-a(Y))^2]<\infty\), then
\begin{equation}
0\le D(P\Vert Q)-D(P_Y\Vert Q_Y)
   \le\frac18\mathbb E_P[(b(Y)-a(Y))^2].
\label{eq:cr-hidden-oscillation}
\end{equation}
The statement does not require the observed process to be Markovian.
\end{proposition}
\begin{proof}
Disintegrate \(Q\) and define, conditionally on \(Y=y\),
\[
K_y(t)=\log\int e^{t\Lambda}\,Q(d\omega\mid y),\qquad 0\le t\le1.
\]
The conditional bound makes this function twice differentiable. At \(t=1\),
\(e^{K_y(1)}=dP_Y/dQ_Y(y)\), and the tilted conditional law
\(e^{\Lambda-K_y(1)}Q(d\omega\mid y)\) is \(P(d\omega\mid y)\).
Thus its relative entropy is \(K_y'(1)-K_y(1)\), since \(K_y(0)=0\).
For the intermediate tilt \(Q_{y,t}\), differentiation gives
\[
K_y'(t)=\mathbb E_{Q_{y,t}}\Lambda,\qquad
K_y''(t)=\operatorname{Var}_{Q_{y,t}}\Lambda.
\]
Every probability law supported in \([a,b]\) has variance at most
\((b-a)^2/4\). To verify this bound, average
\((X-a)(b-X)\ge0\), subtract the square of the mean, and maximize
\((\mathbb EX-a)(b-\mathbb EX)\) over the interval.
Integration by parts consequently gives
\[
K_y'(1)-K_y(1)=\int_0^1tK_y''(t)\,dt
                  \le\frac{(b(y)-a(y))^2}{8}.
\]
The relative-entropy chain rule and integration with respect to \(P_Y\)
prove the assertion. Nonnegativity follows from the conditional relative
entropy, rather than from a sign assumption on \(\Lambda\).
\end{proof}

In a time-reversal application \(Q\) is the specified reversed experiment,
and the observation must commute with the declared reversal. The result
quantifies approximate sufficiency of an observation: little variation of
the full log likelihood among hidden states with the same observation
implies little hidden entropy. It does not establish that variation bound
from a small error in a one-time density or a fitted drift. Gaussian path
likelihoods often have unbounded conditional range, so the proposition is
not asserted to apply to every diffusion.

If \(\Lambda=g(Y)+r\) and \(|r|\le\varepsilon\), the bound becomes
\(\varepsilon^2/2\). This is a finite-time statement. A rate conclusion
requires a bound on \(\mathbb E_P[(b_T-a_T)^2]/T\); dividing a bound that
grows as \(T^2\) by \(T\) does not give uniform long-time control.

For a finite check, let \(Q\) be uniform on
\((y,z)\in\{-1,1\}^2\) and let
\(P(y,z)\propto\exp(\gamma y+\varepsilon z)Q(y,z)\). Observation of \(y\)
alone gives
\[
D(P\Vert Q)-D(P_Y\Vert Q_Y)
       =\varepsilon\tanh\varepsilon-\log\cosh\varepsilon
       \le\varepsilon^2/2.
\]
Summing the four probabilities proves the equality directly. Its expansion
is \(\varepsilon^2/2-\varepsilon^4/4+O(\varepsilon^6)\), so the leading
quadratic coefficient in the general bound cannot be improved. This
finite likelihood example checks the information estimate; it is not an
experimental measurement of thermodynamic entropy production.

A second bridge concerns evolution. If \(P_N\) is a field projection,
\(L\) the mother generator, and \(L_N\) a proposed reduced generator, define
\begin{equation}
 \mathfrak d_N\phi
 =L(\phi\circ P_N)-(L_N\phi)\circ P_N.
\end{equation}
For \(v(s,y)=e^{(T-s)L_N}\phi(y)\), Dynkin's formula gives
\begin{equation}
 \mathbb E\phi(P_NZ_T)-\mathbb E\phi(Y_T)
 =\int_0^T\mathbb E\bigl[\mathfrak d_Nv(s,\cdot)(Z_s)\bigr]ds,
 \label{eq:bk-projection-defect}
\end{equation}
for matching projected initial data and adequate domain and martingale
conditions. A uniform bound \(\delta_N\) on the integrand gives
\(T\delta_N\). Independent microscopic derivation means controlling this
defect with coefficients fixed from the mother model. A fitted fluid closure
is a different, useful, task.

\subsection{Dynamic programming, the maximum principle, and stochastic symmetry}

For a finite-horizon cost \(\mathbb E[\int\ell\,dt+G]\), the HJB equation
is \(V_t+\inf_u\{\ell+b\cdot V_z+\tfrac12a:D^2V\}=0\).
On a domain without reflecting boundaries, with a convex control set,
control-independent diffusion, and the required differentiability,
integrability and optimality assumptions, the first-order maximum principle
uses the same \(\ell,b,\sigma\), with Hamiltonian
\(H_{\rm SMP}=\ell+p^Tb+\operatorname{tr}(q^T\sigma)\), and
\begin{equation}
 dp=-\partial_zH_{\rm SMP}\,dt+q\,dW,
 \qquad p_T=\nabla G(Z_T).
\end{equation}
For a sufficiently smooth value function,
\(p_t=\nabla V(t,Z_t)\) and \(q_t=D^2V(t,Z_t)\sigma(Z_t)\).
Reflection requires additional finite-variation adjoint terms and boundary
conditions. The displayed backward equation is an interior identity and
is not asserted as the maximum principle for a reflected process.
The stochastic symmetry formulation has a prior Bellman/contact-symmetry
theory \cite{DeVecchi2021}. These identities require a third spatial derivative in a classical It\^o
proof. They do not identify the adjoint with physical momentum.

For example, suppose a constant translation direction \(\eta\) leaves the
drift, covariance, running cost, and admissible controls invariant on a domain
without boundary. Differentiate the HJB equation along \(\eta\); the envelope
condition cancels derivatives of the optimizing control. Then
\begin{equation}
 (\partial_t+L^{u_*})(\eta\cdot\nabla V)=0.
\end{equation}
It\^o's formula makes \(\eta\cdot\nabla V(t,Z_t)\) a local martingale.
Square integrability makes it a true martingale. Reflection adds its normal
derivative times the boundary regulator; a vanishing value-function normal
derivative does not by itself eliminate the derivative of this charge.
Hence a symmetry charge may have an explicit boundary balance.

The deterministic limit gives the corresponding control symmetry statement.
It recovers the usual mechanical Noether charge only after the control problem
is shown equivalent to a regular mechanical Lagrangian problem with its
physical time and boundary data. The existence of this stochastic symmetry
theorem cannot uniquely select a common scalar coupling: many distinct
symmetry-invariant positive costs satisfy the same regularity conditions.

\subsection{From local consistency to a physical completion}

On a low-energy covariant branch, gauge invariance gives the appropriate
current identities and diffeomorphism invariance gives the matter conservation
identity on the coupled field equations. With external driving, the reservoir
stress or work flux must be included. A path-cost minimizer, by itself, is not
a solution of the gravitational constraints. These constraints must either be
imposed on the admissible state space or propagated by the proposed generator.
If \(C(z)=0\) defines a smooth constraint and the noise vector fields are
\(\sigma_\alpha\), It\^o invariance requires
\begin{equation}
 DC\,\sigma_\alpha=0,\qquad
 DC\,b+\tfrac12a:D^2C=0\quad\hbox{on }\{C=0\}.
 \label{eq:bk-constraint-propagation}
\end{equation}
The first relation prevents Brownian escape; the second includes the
noise-induced drift of a curved constraint surface.

The completion problem consequently has a definite order. Specify a single
action and its allowed residual couplings; derive or match a tangent positive
generator; prove its invariant law and coercivity; control the physical
projection; and determine which measurements identify the remaining inputs.
A classical probability model may satisfy all these steps while retaining the
Bell-local CHSH bound. Complex quantum amplitudes, noncommuting observables,
physical states, and a four-dimensional interacting limit require additional
construction. Likewise, convergence of a probability law on Schwarzschild or
Kerr parameters does not change the curvature of a sample geometry.

For a bounded stopping rate \(0\le h\le h_*\) up to a finite geometric
endpoint \(\tau\), conditional survival is
\(\exp[-\int_0^\tau h(Z_s)ds]\ge e^{-h_*\tau}>0\).
Thus killing a controlled path cannot supply a regular interior extension.
An extension needs local field equations, a regular metric, matching data,
and an extendibility or geodesic-completeness argument. This is a structural
requirement, not a matter of choosing a larger penalty.

\section{Endpoint measures, fluctuation identities, and three distinct arrows}
\label{sec:ta-exact-arrow}

\subsection{The reverse experiment is part of the observable}

A statement about the direction of time requires two specified experiments.
Let \(P\) be the forward law on a finite interval \([0,T]\), let
\(\widetilde P\) be a declared reverse experiment, and set
\(Q=\mathcal R_\#\widetilde P\), where
\((\mathcal R\omega)_t=\Theta\omega_{T-t}\) and \(\Theta\) changes the sign
of odd variables. The reversed driving protocol, initial law, and parity of
external fields belong to this definition. Comparing two unspecified
``directions'' has no invariant thermodynamic meaning.

\begin{proposition}[Path likelihood and absolute irreversibility]
\label{prop:ta-likelihood}
Suppose \(P\) and \(Q\) are equivalent probability measures and put
\(\Sigma=\log(dP/dQ)\). Then
\begin{equation}
 \mathbb E_P e^{-\Sigma}=1,\qquad
 \mathbb E_P\Sigma=D(P\Vert Q)\geq0,\qquad
 P(\Sigma\leq-s)\leq e^{-s}\quad(s\geq0).
 \label{eq:ta-ift}
\end{equation}
The mean may be infinite; equality of the finite mean to zero holds exactly
when \(P=Q\). More generally let \(Q=Q_{\rm ac}+Q_{\rm s}\) be the
Lebesgue decomposition with respect to \(P\), write
\(q=dQ_{\rm ac}/dP\), and let \(\lambda=Q_{\rm s}(\Omega)\).
With \(\Sigma=-\log q\), including \(+\infty\) on \(\{q=0\}\),
\begin{equation}
 \mathbb E_P e^{-\Sigma}=1-\lambda.
 \label{eq:ta-singular-ift}
\end{equation}
When \(P\ll Q\), this \(\Sigma\) is \(\log(dP/dQ)\),
\(P\)-almost surely. Its negative part is integrable, so its mean is
well defined with values in \(( -\infty,+\infty]\). If \(\lambda<1\),
\(\mathbb E_P\Sigma\geq-\log(1-\lambda)\). For arbitrary
\(0\le\lambda\le1\), the sharper tail bound is
\(P(\Sigma\le-s)\le(1-\lambda)e^{-s}\), \(s\ge0\).
\end{proposition}
\begin{proof}
For equivalent laws, integrating \(dQ/dP\) gives the fluctuation
identity, while the definition of relative entropy gives
\(\mathbb E_P\Sigma=D(P\Vert Q)\), including the infinite case.
Gibbs' inequality gives nonnegativity and the stated equality condition.

In the general case, \(\int q\,dP=Q_{\rm ac}(\Omega)=1-\lambda\).
Write \(\Sigma^-:=\max\{-\Sigma,0\}\). Since
\(\Sigma^-=\max\{\log q,0\}\le q\), its integral is finite.
Thus \(\mathbb E_P\Sigma=\mathbb E_P\Sigma^+-\mathbb E_P\Sigma^-\)
is well defined and can equal \(+\infty\); no subtraction of two
infinite integrals occurs. If \(P(q=0)>0\), the mean is \(+\infty\).
For \(a=1-\lambda>0\), the claimed lower bound is immediate when
the positive part has infinite integral. In the remaining case
\(q>0\) almost surely and \(-\log q\) is integrable. The pointwise
inequality \(\log(q/a)\le q/a-1\), after integration, yields
\(\mathbb E_P[-\log q]\ge-\log a\).
Finally, \(e^{-\Sigma}=q\), with \(e^{-\infty}=0\), so Markov's
inequality gives \(P(\Sigma\le-s)\le e^{-s}\mathbb E_Pq
=(1-\lambda)e^{-s}\). This also covers \(\lambda=1\), for which
\(q=0\) almost surely. Setting \(\lambda=0\) recovers the equivalent-law
bound.
\end{proof}

Nonnegative mean production permits negative production on individual finite
histories. Identifying \(k_B\Sigma\) with physical total entropy requires
local detailed balance and a specified reservoir; the measure identity alone
does not supply a thermometer, a heat variable, or a microscopic bath.

\subsection{A reference-density correction in the heat formula}

To display every endpoint term, use even variables on a torus, a constant
positive diffusion matrix \(D\), a smooth time-independent drift \(b\),
and the equation \(dX=b(X)dt+\sqrt{2D}\,dW\). Let \(p_0,p_T\) denote
positive densities relative to coordinate volume. The reverse experiment
uses the same drift and starts from \(p_T\). Under the finite-window
absolute-continuity assumptions, the path ratio is
\begin{equation}
 \Sigma=\log\frac{p_0(X_0)}{p_T(X_T)}
       +\int_0^T(D^{-1}b)(X_t)\circ dX_t.
 \label{eq:ta-density-heat}
\end{equation}
One way to verify the sign is to compare midpoint transition weights. The
difference of the two quadratic actions for increments \(dX\) and
\(-dX\) is \(b^TD^{-1}\circ dX\); their divergence terms cancel.
Multiplication by the initial densities gives the two endpoint terms.
Equivalently, the diffusion time-reversal theorem and Girsanov's formula
give the same expression. In a thermal realization \(b=D F/\theta\),
\(\theta=k_BT_{\rm bath}\), the integral is
\(Q_{\rm bath}/\theta\), with \(Q_{\rm bath}=\int F\circ dX\).

Now introduce a Gibbs reference \(\pi=Z^{-1}e^{-U/\theta}\) and write
\(p_t=f_t\pi\). Merely changing the reference density gives
\begin{align}
 \log\frac{p_0(X_0)}{p_T(X_T)}
 &=\log\frac{f_0(X_0)}{f_T(X_T)}
          +\frac{U(X_T)-U(X_0)}{\theta},\notag\\
 \Sigma&=\log\frac{f_0(X_0)}{f_T(X_T)}
          +\frac{\Delta U+Q_{\rm bath}}{\theta}.
 \label{eq:ta-gibbs-endpoint}
\end{align}
Consequently a Gibbs-relative endpoint logarithm cannot simply be added to
the full bath heat. For a conservative undriven force \(F=-\nabla U\),
\(Q_{\rm bath}=-\Delta U\) and those energy terms cancel. With work
\(W=\Delta U+Q_{\rm bath}\), the last term is \(W/\theta\).
Time-dependent reference potentials also require their partition-function
change and the prescribed protocol reversal; they are not covered by the
fixed-reference simplification above.

\subsection{Relaxation, stationary circulation, and information loss}

\begin{proposition}[Endpoint-matched relaxation identity]
\label{prop:ta-relaxation}
Let a Markov diffusion have invariant probability \(\pi\) and be reversible
under the declared measurable parity involution \(\Theta\), with
\(\Theta_\#\pi=\pi\). Write \(R=P_\pi\) for its stationary path law, so
\(\mathcal R_\#R=R\). Let \(p_T=(X_T)_\#P_{p_0}\) and set
\(Q=\mathcal R_\#P_{\Theta_\#p_T}\). Assume
\(p_0=f_0\pi\) and \(p_T=f_T\pi\), where \(f_0,f_T\) are measurable,
finite and positive \(\pi\)-almost everywhere, and
\(\int|\log f_i|\,dp_i<\infty\) for \(i=0,T\).
Then the path laws are equivalent, all three relative entropies below are
finite, and
\begin{equation}
 \log\frac{dP_{p_0}}{dQ}
 =\log f_0(X_0)-\log f_T(X_T),\qquad
 D(P_{p_0}\Vert Q)=D(p_0\Vert\pi)-D(p_T\Vert\pi).
 \label{eq:ta-relaxation-path}
\end{equation}
\end{proposition}
\begin{proof}
Let \(K_x\) denote the conditional path law started at \(x\).
It is concentrated on \(\{X_0=x\}\), and \(P_p=\int K_x\,p(dx)\).
For every nonnegative measurable path function \(g\),
\[
 \int g\,dP_{p_0}
 =\int f_0(x)\!\left(\int g\,dK_x\right)\pi(dx)
 =\int g\,f_0(X_0)\,dR.
\]
Thus the initial-density change is derived from the path kernel.
Parity invariance gives
\(d(\Theta_\#p_T)/d\pi=f_T\circ\Theta\). Reversing this path law and using
\(\Theta X_0=X_T\circ\mathcal R\) and
\(\mathcal R_\#R=R\) gives \(dQ/dR=f_T(X_T)\).
Both densities are positive \(R\)-almost everywhere because the two
stationary endpoint marginals are \(\pi\). Their Radon--Nikodym ratio
therefore gives the first identity.
The prescribed endpoint logarithmic moments make both terms integrable
under \(P_{p_0}\), since its endpoint laws are exactly \(p_0,p_T\).
Integrating their difference proves the second identity with finite
terms; no subtraction of two infinite entropies is used.
\end{proof}

Thus stationary equilibrium has zero path production while relaxation from
a nonequilibrium law can have positive endpoint-matched path production.
There is no contradiction between reversible equilibrium dynamics and a
strictly decreasing nonequilibrium free energy.

For a complementary maintained process, retain even variables and set
\begin{equation}
 b=D\nabla\log\pi+c,\qquad \nabla\cdot(\pi c)=0,
 \qquad f=p/\pi,\qquad J=pc-Dp\nabla\log f.
\end{equation}
Integration by parts, with periodic conditions or vanishing boundary terms,
gives
\begin{align}
 -\frac d{dt}D(p\Vert\pi)
   &=\int p\,\nabla\log f^TD\nabla\log f=:\mathcal I_D(p),\notag\\
 \int\frac{J^TD^{-1}J}{p}
   &=\mathcal I_D(p)+\int p\,c^TD^{-1}c.
 \label{eq:ta-split}
\end{align}
Indeed the transport contribution is
\(\int\pi c\cdot\nabla f=0\); the same expression removes the cross
term in the second line. The first formula expresses free-energy decay since
\(F(p)-F(\pi)=\theta D(p\Vert\pi)\). Under the thermal interpretation
of \eqref{eq:ta-density-heat}, the second formula is the expected rate of
total entropy production in units of \(k_B\): the mean medium rate is
\(\int J\cdot D^{-1}b\), and the Shannon entropy rate is
\(-\int J\cdot\nabla\log p\).

At \(p=\pi\), the state KL is constant and the stationary path rate is
\(\int\pi c^TD^{-1}c\). Directly, the reversed stationary drift is
\(b^R=-b+2D\nabla\log\pi\); Girsanov's quadratic cost is
\(\tfrac12(2c)^T(2D)^{-1}(2c)=c^TD^{-1}c\).
This calculation requires the stated all-even fixed-drive reversal. An odd
Hamiltonian transport current must not be counted as dissipative by this
formula without its parity decomposition and noise-range test.

Finally, suppose a Markov evolution \(K_t\) preserves \(\pi\) and
strictly decreases \(D(p\Vert\pi)\) for a particular nonequilibrium
\(p\). There is no positive Markov kernel \(R_t\) preserving \(\pi\)
with \(R_tK_tp=p\): data processing would give
\begin{equation}
 D(p\Vert\pi)=D(R_tK_tp\Vert R_t\pi)
 \leq D(K_tp\Vert\pi)<D(p\Vert\pi).
\end{equation}
This is an information-recovery obstruction, not a prohibition on defining a
reverse diffusion. Exponential decay, if needed, requires a functional
inequality such as \(\mathcal I_D(p)\geq\lambda D(p\Vert\pi)\).
Invariance alone does not give that inequality or cosmic convergence.

\subsection{What can be inferred across physical sectors}

The common origin supplies a testable statement only after the energy,
mobility, noise, physical time, and observation map have been fixed.
For an observation \(Y=P(X)\) on standard Borel path spaces, disintegration
gives the following decomposition when \(P_X\ll Q_X\) and
\(D(P_X\Vert Q_X)<\infty\):
\begin{equation}
 D(P_X\Vert Q_X)=D(P_Y\Vert Q_Y)
 +\int D(P_X(\cdot\mid y)\Vert Q_X(\cdot\mid y))P_Y(dy).
\end{equation}
An observed arrow is therefore bounded by the full arrow. Under these
finite-entropy hypotheses, the deficit is the integral of nonnegative
conditional relative entropies. It vanishes if and only if
\(P_X(\cdot\mid y)=Q_X(\cdot\mid y)\) for \(P_Y\)-almost every \(y\),
because relative entropy is zero exactly for identical probability laws.
Data processing remains valid with extended values, but an equality
\(+\infty=+\infty\) does not imply equality of hidden conditional laws.
Small simulation error does not establish this equality criterion.
Convergence of a regulated probability law likewise does not establish
bounded spacetime curvature, preservation of a physical constraint, or
regularity after removal of the regulator. Those statements need their own
dynamical estimates. The distinction makes the proposed common origin
falsifiable without assigning the same evidential meaning to every sector.

\section{Scale consistency of the common variational architecture}
\label{sec:mz-programme}

Projection is an exact starting point for comparing regulators, but a closed
flow of a few coefficients is an additional result. The Mori--Zwanzig
construction \cite{Mori1965,Zwanzig1961} generally produces memory and
colored forcing. Its instantaneous projected term need not be reversible.
For an autonomous finite block system with retained variable \(x\),
\begin{equation}
 \dot x=Ax+By,\qquad \dot y=Cx+Dy,
 \qquad K(t)=Be^{tD}C,
\end{equation}
eliminating \(y\) gives
\(\dot x=Ax+K*x+Be^{tD}y_0\).
The exact retained resolvent is
\begin{equation}
 \left[zI-A-B(zI-D)^{-1}C\right]^{-1}.
\end{equation}
Successive elimination of coupled blocks preserves this resolvent when all
intermediate inverses exist. A local-in-time approximation need not preserve
it. This is a concrete consistency criterion connecting microscopic
projection, effective response, and the cost used to select a closure.

For differentiable blocks on fixed spaces and logarithmic wave-number scale
\(s=\log(\Lambda/\Lambda_0)\), direct differentiation gives
\begin{align}
 \partial_sK_s(t)
 =& (\partial_s B_s)e^{tD_s}C_s+B_se^{tD_s}(\partial_s C_s)\notag\\
 &+B_s\int_0^t e^{(t-r)D_s}(\partial_sD_s)e^{rD_s}dr\,C_s.
\end{align}
The derivative of the matrix exponential follows by variation of constants.
This formula contains information about the unresolved blocks; it is not a
universal beta function of the kernel alone. Sharp finite projections have
rank jumps, whereas smooth filters need not be idempotent. A continuous
renormalization calculation must specify which of these constructions it
uses. Wave-number refinement, box-size growth, and a small-noise limit are
different limiting operations.

There is an explicit constructive case. A thermal bath with skew exchange
and positive relaxation rates generates a friction kernel
\begin{equation}
 \Gamma_n(t)=\sum_jg_j^2e^{-\lambda_jt},\qquad
 \mathbb E F_n(t)F_n(r)=\theta\Gamma_n(|t-r|),
 \quad \lambda_j>0.
\end{equation}
The reduced force is \(-\Gamma_n*x\); the fluctuation--dissipation sign
refers to this positive friction convention and a stationary thermal
preparation. Positive spectral quadratures can converge to
\(\Gamma(t)=t^{-\beta}\), \(0<\beta<1\). For a lower rate cutoff
\(\delta\) and upper cutoff \(\Lambda\),
\begin{equation}
 \|\Gamma-\Gamma_{\delta,\Lambda}\|_{L^1(0,T)}
 \leq\frac{T\delta^\beta}{\beta\Gamma_{\rm E}(\beta)}
       +\frac{\Lambda^{\beta-1}}{(1-\beta)\Gamma_{\rm E}(\beta)}.
\end{equation}
The fluid branch supplies the quadrature and Volterra-response error bounds.
This is a continuous spectral memory limit in a specified linear thermal
class. The spectral exponent is an input there; it is not a derived
Kolmogorov or intermittency exponent.

Scale reduction also has exact entropy and symmetry constraints. For path
laws \(P,Q\), let \(\Sigma=\log(dP/dQ)\) and observe a path variable
\(Y\). Conditional expectation gives
\begin{equation}
 \Sigma_Y=-\log\mathbb E_P[e^{-\Sigma}\mid Y],\qquad
 D(P_Y\Vert Q_Y)\leq D(P\Vert Q).
\end{equation}
Thus the observed fluctuation identity survives when its comparison law is
projected consistently, while hidden entropy can be lost. A true stochastic
Noether martingale remains a martingale after optional projection onto the
observed filtration; its projected expression may depend on history. A
state-only closure must control the memory it omits.

Functional renormalization provides another, distinct route
\cite{Wetterich1993,CanetDelamotteWschebor2016}. Its effective action is
defined by a generating functional and a modified Legendre transform, not by
the trace of a projected generator. In a dynamic formulation, memory belongs
to the retarded response vertex and is coupled to noise and higher vertices.
Likewise, projecting a nonlinear control cost need not preserve its algebraic
form or commute with optimization. Uniform cost convergence on the same
admissible class bounds the change of the optimum; restricting the observation
filtration can increase it.

These statements strengthen the common architecture by imposing compatibility
tests across scales. They do not identify a nonlinear fluid flux or prove
that all regulators converge to the same physical theory. That further claim
requires the nonlinear interaction, admissible controls, reference measure,
time calibration, and observables to satisfy uniform estimates together.

\ifdefined\QuantumOriginStandalone
\section{The data fixed by a mother realization}
\else
\section{Quantum states, physical projections, and measurement selection}
\fi
\label{app:qom36}
\ifdefined\QuantumOriginStandalone
\else
\subsection{The data fixed by a mother realization}
\fi

A quantum prediction requires a state, a collection of measurable
operators, and a rule connecting these operators to apparatus records.
These objects have different dependencies. A stationary classical
probability is not itself an assignment of probabilities to all
noncommuting measurements. We make the dependencies explicit in a
finite branch, where operator domains and normalization can be checked
without a continuum limit.

Fix a connected finite configuration set with $d\geq2$ states, its
configuration basis, and an irreducible backward generator $\mathsf Q$.
Its entries are $\mathsf Q_{ij}=q_{ij}\geq0$ for $i\ne j$ and
$\mathsf Q_{ii}=-r_i$, where $r_i=\sum_{j\ne i}q_{ij}$.
The stationary column vector $\pi$ satisfies
$\mathsf Q^T\pi=0$, $\pi_i>0$, and $\sum_i\pi_i=1$.
The generator, rather than its invariant density alone, is the input
to the transfer reconstruction. A physical realization must additionally
identify which configurations, perturbations, and time intervals its
coordinates describe.

\begin{table}[htbp]
\centering\small
\begin{tabular}{p{.25\linewidth}p{.31\linewidth}p{.32\linewidth}}
\toprule
Object & Fixed mathematical consequence & Additional physical premise\\
\midrule
Stationary law $\pi$ &
Unique for the specified irreducible $\mathsf Q$ &
Action, mobility, reference measure, and regulator are fixed\\
Positive transfer state & $g_i=\sqrt{\pi_i}$ and $\mathsf H=-D_g\mathsf QD_g^{-1}$ &
Detailed balance and the stated representation\\
Physical ground preparation &
Unique ground density of the identified Hamiltonian &
Physical clock, energy conversion, and ground preparation\\
Gauge-invariant projection &
Haar projection onto a specified invariant subspace &
Gauge action, representation, and inner product\\
Outcome probabilities &
Unique trace representation of an affine effect probability &
Full quantum effect space and operational affinity\\
Postmeasurement state &
Fixed by a complete instrument; rank-one sharp repeatability gives uniqueness &
Apparatus coupling or explicit instrument assumptions\\
\bottomrule
\end{tabular}
\caption{Dependencies within a fixed realization. Uniqueness after
specifying a representation or apparatus does not select that
representation or apparatus from classical equilibrium data.}
\label{tab:qom36-dependencies}
\end{table}

\subsection{Transfer reconstruction and conditional state selection}

Suppose $\pi_iq_{ij}=\pi_jq_{ji}$ and write
$D_g=\operatorname{diag}(\sqrt{\pi_i})$. The standard positive
transfer construction \cite{Henley2004} gives
\begin{equation}\label{eq:qom36-transfer}
 \mathsf H=-D_g\mathsf QD_g^{-1},\qquad
 \mathsf Hg=0,\qquad
 e^{-\tau\mathsf H}=D_ge^{\tau\mathsf Q}D_g^{-1}.
\end{equation}
Detailed balance makes $\mathsf H$ self-adjoint. For $f\in\C^d$,
\begin{equation}\label{eq:qom36-form}
 -\langle f,\mathsf Qf\rangle_\pi
 =\frac12\sum_{i,j}\pi_iq_{ij}|f_j-f_i|^2\geq0.
\end{equation}
Connectedness makes its null space the constants, so $\mathsf H$
has a simple zero eigenvalue and unique positive normalized ground
vector $g$. This fixes both the amplitude and auxiliary Hamiltonian
for the declared representation; no phase is left free within that
positive transform.

If $t_{\rm E}=\xi\tau$ with specified $\xi>0$, the Hamiltonian in
energy units is $H_{\rm ph}=(\hbar/\xi)\mathsf H$. Neither $\xi$
nor $\hbar$ is determined by normalization of $\pi$. Changing all
rates by $c>0$ preserves $\pi$ and multiplies every transfer energy
by $c$. A physical clock or a mother prediction of those rates is
therefore required to obtain absolute frequencies.

\begin{proposition}[State selection after physical identification]
\label{prop:qom36-state-selection}
If $H_{\rm ph}$ is the physical Hamiltonian and preparation minimizes
$\operatorname{Tr}(\rho H_{\rm ph})$ over density matrices, then the
unique minimizing state is $\rho_0=|g\rangle\langle g|$.
For a separately fixed physical temperature $T_{\rm Q}>0$, the unique
minimizer of
\begin{equation}\label{eq:qom36-quantum-free-energy}
 F_{\rm Q}(\rho)=\operatorname{Tr}(\rho H_{\rm ph})
       +k_{\rm B}T_{\rm Q}\operatorname{Tr}(\rho\log\rho)
\end{equation}
is $\rho_{T_{\rm Q}}=Z_{\rm Q}^{-1}
e^{-H_{\rm ph}/(k_{\rm B}T_{\rm Q})}$.
\end{proposition}

\begin{proof}
The least energy is zero. If a density matrix attains it, then
\[
 0=\operatorname{Tr}(\rho H_{\rm ph})
   =\|H_{\rm ph}^{1/2}\rho^{1/2}\|_{\rm HS}^2.
\]
Its support lies in the one-dimensional ground eigenspace, proving
the first assertion. At positive temperature,
\[
 F_{\rm Q}(\rho)-F_{\rm Q}(\rho_{T_{\rm Q}})
   =k_{\rm B}T_{\rm Q}
       D(\rho\Vert\rho_{T_{\rm Q}})\geq0.
\]
For completeness, finite-dimensional nonnegativity follows from
Klein's inequality. One direct proof uses a spectral basis of $\rho$:
concavity of the logarithm gives
$\langle v_i,\log\sigma\,v_i\rangle
\leq\log\langle v_i,\sigma v_i\rangle$ for positive $\sigma$.
The resulting classical relative entropy is nonnegative. Equality,
for full-rank $\sigma=\rho_{T_{\rm Q}}$, requires $\rho=\sigma$.
This proves uniqueness, including density matrices with a kernel by
continuous approximation.
\end{proof}

The proposition derives the state from a specified physical Hamiltonian
and preparation principle. The preparation principle and physical-time
identification remain premises. The classical noise temperature $\theta$
in $\pi\propto e^{-S/\theta}$ is not thereby identified with
$k_{\rm B}T_{\rm Q}$. A classical Gibbs density generally gives
neither the quantum thermal density nor its energy populations.

\subsection{A physical projection fixed by declared gauge constraints}

Let a compact group $G$ have normalized Haar measure and a unitary
representation $U$ on the chosen Hilbert space. Its invariant-space
projection is
\begin{equation}\label{eq:qom36-gauge-projection}
 P_G=\int_G U(a)\,\dd a.
\end{equation}
The integral is understood strongly for a strongly continuous
representation. Haar invariance gives
$U(b)P_G=P_G$, $P_G^*=P_G$, and
$P_G^2=\int_G\int_GU(ab)\,\dd a\,\dd b=P_G$.
Conversely, an invariant vector $v$ satisfies $P_Gv=v$.
Thus $P_G$ is exactly, and uniquely, the orthogonal projector onto
the declared invariant subspace. If a self-adjoint Hamiltonian
commutes with this group action at the resolvent level, its dynamics
preserves the range of $P_G$.

This construction applies directly to the regulated gauge--neutral-scalar
branch with configuration space $K^{\mathcal E}\times\R^{\mathcal V}$.
The local group $G=K^{\mathcal V}$ acts on a link by
$U_{ij}\mapsto a_iU_{ij}a_j^{-1}$ and leaves neutral scalars fixed.
Plaquette traces, the scalar energy, product Haar measure, and the
declared bi-invariant link metric are invariant. Pullback by this action
is unitary on both $L^2(\pi\,\dd\nu)$ and $L^2(\dd\nu)$.
The weighted Dirichlet form satisfies
$\mathcal E(U(a)f,U(a)h)=\mathcal E(f,h)$, and its closed domain
is invariant. Uniqueness of the weak resolvent solution then implies
that the resolvent commutes with $U(a)$; the amplitude Hamiltonian
and its semigroup consequently commute with $P_G$.
Since $g=\sqrt\pi$ is invariant, $P_Gg=g$.

This proves an actual constrained auxiliary projection for that
bosonic regulator. It excludes integrated coframes, charged fermions,
and unresolved gravitational constraints. Choosing $G$, its action,
and the physical inner product is prior information. Symmetry alone
does not decide which transformations are gauge redundancies and which
label physically distinct states. Nor does it fix a tensor decomposition
into separated detector regions. Covariance of an open quantum channel
under $G$ is also weaker than preservation of the support of $P_G$;
the latter requires a separate invariant-subspace condition.

\subsection{Exact quantum lifts with the same classical records}

The configuration process can be retained exactly in an open quantum
extension without choosing its coherence dynamics. This is a different
construction from \eqref{eq:qom36-transfer}: the transfer formula
reproduces auxiliary Euclidean correlations, whereas the following
channel reproduces population evolution in its declared real time.

Set $P_i=|i\rangle\langle i|$,
$K_{ji}=\sqrt{q_{ij}}|j\rangle\langle i|$ for $i\ne j$, and let
$H_\epsilon=\sum_i\epsilon_iP_i$ with real $\epsilon_i$.
For an independently chosen $\lambda_{\rm d}\geq0$, define
\begin{align}
 \mathcal G_{\lambda_{\rm d},\epsilon}(\rho)
 &=-\frac{\mathrm i}{\hbar}[H_\epsilon,\rho]
 +\sum_{i\ne j}
 \left(K_{ji}\rho K_{ji}^*
       -\frac12\{K_{ji}^*K_{ji},\rho\}\right)\nonumber\\
 &\quad+\lambda_{\rm d}\sum_i
       \left(P_i\rho P_i-\frac12\{P_i,\rho\}\right).
 \label{eq:qom36-lift}
\end{align}
This is a Lindblad generator \cite{Lindblad1976}; the finite-dimensional
semigroup is completely positive and trace preserving. In particular,
a short-time map with Kraus operators
$I-t(\mathrm iH_\epsilon/\hbar+\frac12\sum A_k^*A_k)$
and $\sqrt tA_k$ agrees to first order with this generator.
Taking the first Kraus operator as
$e^{-\mathrm itH_\epsilon/\hbar}(I-t\sum A_k^*A_k)^{1/2}$
gives a trace-preserving completely positive step for sufficiently
small $t$. Products of these steps
converge to $e^{t\mathcal G}$, establishing the claimed channel property.

\begin{proposition}[Population closure without coherence uniqueness]
\label{prop:qom36-lift-nonuniqueness}
Every generator in \eqref{eq:qom36-lift} gives
\begin{align}
 \dot\rho_{ii}&=\sum_{j\ne i}q_{ji}\rho_{jj}-r_i\rho_{ii},
 \label{eq:qom36-populations}\\
 \dot\rho_{ij}&=
 -\left[\frac{r_i+r_j}{2}+\lambda_{\rm d}
       +\frac{\mathrm i(\epsilon_i-\epsilon_j)}{\hbar}\right]
       \rho_{ij},\qquad i\ne j.
 \label{eq:qom36-coherences}
\end{align}
Its unique stationary density is $\rho_{\rm st}=\operatorname{diag}\pi$,
and every initial density converges to it in finite dimension.
Nevertheless, its coherence lifetimes and phases vary with
$\lambda_{\rm d}$ and the relative $\epsilon_i$.
All sequential projective configuration records have the same Markov
transition probabilities $e^{t\mathsf Q}$, independently of these
extra coefficients.
\end{proposition}

\begin{proof}
The gain term $K_{ji}\rho K_{ji}^*$ is
$q_{ij}\rho_{ii}P_j$, while
$\sum_{j\ne i}K_{ji}^*K_{ji}=r_iP_i$.
The diagonal and off-diagonal entries give the two displayed equations.
The diagonal Hamiltonian changes no population. The last dissipator
is $\lambda_{\rm d}(\sum_iP_i\rho P_i-\rho)$, so it changes no
population and damps each off-diagonal entry at rate $\lambda_{\rm d}$.
Irreducibility of the finite chain makes $\pi$ unique and gives
population convergence. Since $d\geq2$ and the chain is irreducible,
each $r_i>0$; every coherence decays by
\eqref{eq:qom36-coherences}. This proves uniqueness and convergence
of the full density. A sharp configuration outcome $i$ prepares
$P_i$. Its next configuration probabilities are the $i$th row of
$e^{t\mathsf Q}$. Iterating proves equality of all such joint records.
\end{proof}

Thus even the entire fixed configuration dynamics does not select a
unique extension to noncommuting observables. A choice of the displayed
lift is an extra representation of that dynamics. Additional microscopic
information may specify a different open-system completion. This result
does not assume that the coherent transfer model and the dissipative
lift have identical real-time quantum laws; they do not.

\subsection{Probability representation under an operational axiom}

Let $\mathfrak E_d=\{E\in M_d(\C):0\leq E\leq I\}$ be the full
quantum effect space. An effect represents a possible measurement event.
Assume its probability $p(E)$ is noncontextual on this space, takes values
in $[0,1]$, satisfies $p(0)=0$, $p(I)=1$, and is affine:
\begin{equation}\label{eq:qom36-affinity}
 p(tE+(1-t)F)=tp(E)+(1-t)p(F),\qquad0\leq t\leq1.
\end{equation}
Operationally, this says that randomizing between two implementations
with fixed probabilities gives the same randomized event probability.
It presupposes which implementations represent the same quantum effect.

\begin{proposition}[Conditional Born representation]
\label{prop:qom36-born}
Under these assumptions, in every finite dimension there is a unique
density matrix $\rho$ such that
\begin{equation}\label{eq:qom36-born}
 p(E)=\operatorname{Tr}(\rho E),\qquad E\in\mathfrak E_d.
\end{equation}
Knowing this functional only on diagonal effects determines the
diagonal entries $\rho_{ii}$ but does not, in general, determine $\rho$.
\end{proposition}

\begin{proof}
Affinity with $F=0$ gives $p(tE)=tp(E)$. If $E+F\leq I$,
affinity and this homogeneity give
$p(E+F)=p(E)+p(F)$ by evaluating $p((E+F)/2)$ in two ways.
For a positive matrix $A$, set
$\ell(A)=a p(A/a)$ for any $a\geq\|A\|$, $a>0$.
Homogeneity proves independence of $a$. Scaling $A+B$ into the
effect interval proves additivity on positive matrices. Extending by
$\ell(A-B)=\ell(A)-\ell(B)$ is well defined: if
$A-B=C-D$, positive-cone additivity applied to $A+D=C+B$
gives the same result. The extension is real linear on Hermitian matrices.
The finite trace pairing therefore represents it uniquely as
$\ell(A)=\operatorname{Tr}(\rho A)$ with Hermitian $\rho$.
Since $\ell(|v\rangle\langle v|)\geq0$ for every $v$,
$\rho\geq0$, and $\ell(I)=1$ gives $\operatorname{Tr}\rho=1$.
For the final assertion, the two density matrices
\[
 \rho_+=\frac12\begin{pmatrix}1&1\\1&1\end{pmatrix},\qquad
 \rho_-=\frac12\begin{pmatrix}1&-1\\-1&1\end{pmatrix}
\]
are distinct positive rank-one matrices of trace one and give the same
probability for every diagonal effect. Thus diagonal observations need
not determine the state. The qualification is necessary: probabilities
$(1,0,\ldots,0)$ determine the corresponding basis state, since positivity
implies $|\rho_{ij}|^2\leq\rho_{ii}\rho_{jj}$ and forces all other entries
to vanish.
\end{proof}

This is the finite effect-space form of an established generalized
Gleason argument \cite{Busch2003}. It does not derive the quantum effect
space or operational affinity from a classical path cost. If the state
has already been selected by
Proposition~\ref{prop:qom36-state-selection}, its positive functional
is $p(E)=\langle g,Eg\rangle$ under the trace-state identification.
That identification is a quantum operational premise. It must not be
replaced by the assertion that classical Gibbs positivity alone has
derived the Born rule.

\subsection{When probabilities do and do not determine an instrument}

For outcome $a$, a quantum instrument is a completely positive map
$\mathcal I_a$. Its effect is $E_a=\mathcal I_a^*(I)$; completeness
requires $\sum_aE_a=I$. The event probability and conditioned state are
\begin{equation}\label{eq:qom36-instrument}
 p_a=\operatorname{Tr}(\rho E_a),\qquad
 \rho_a=\mathcal I_a(\rho)/p_a\quad(p_a>0).
\end{equation}
The effects determine the probabilities, but generally not $\rho_a$.

For $E_+=(I+\eta Z)/2$, $E_-=(I-\eta Z)/2$, $0<\eta<1$,
both $\mathcal I_\pm(\rho)=\sqrt{E_\pm}\rho\sqrt{E_\pm}$
and $\widetilde{\mathcal I}_\pm(\rho)
=X\sqrt{E_\pm}\rho\sqrt{E_\pm}X$ have the same effects.
On input $|+\rangle\langle+|$, both give $p_+=1/2$.
Their conditioned $+$ states have $Z$ expectations $\eta$ and
$-\eta$, respectively. A fixed Born probability consequently leaves
a measurable instrument ambiguity.

\begin{proposition}[Rank-one sharp repeatability]
\label{prop:qom36-luders}
Let $P_a$ be mutually orthogonal rank-one projectors summing to $I$.
If a completely positive instrument has effects $P_a$ and, for every
input, its outcome-$a$ output is supported in the range of $P_a$,
then its unique form is
\begin{equation}\label{eq:qom36-luders}
 \mathcal I_a(\rho)=P_a\rho P_a.
\end{equation}
For degenerate projectors, repeatability alone does not give uniqueness.
\end{proposition}

\begin{proof}
Write $\mathcal I_a(\rho)=\sum_\mu L_{a\mu}\rho L_{a\mu}^*$.
The effect condition gives $\sum_\mu L_{a\mu}^*L_{a\mu}=P_a$.
If $v\perp\operatorname{ran}P_a$, the sum of
$\|L_{a\mu}v\|^2$ is zero, so each $L_{a\mu}=L_{a\mu}P_a$.
For a vector in the range of $P_a$, positivity of the output and
its support condition imply that every $L_{a\mu}$ maps it into
that same range. Hence $L_{a\mu}=P_aL_{a\mu}P_a=c_\mu P_a$.
The effect condition becomes $\sum_\mu|c_\mu|^2=1$, proving
\eqref{eq:qom36-luders}. For a higher-rank projector, any unitary
$V_a$ acting inside its range gives another repeatable map
$V_aP_a\rho P_aV_a^*$ with the same effect. These maps need not
preserve coherence within that range.
\end{proof}

For example, take $P_0=|0\rangle\langle0|\otimes I$ and
$P_1=|1\rangle\langle1|\otimes I$. The two instruments
$P_a\rho P_a$ and $(I\otimes Z)P_a\rho P_a(I\otimes Z)$
are both repeatable. Input $|0+\rangle$ gives outcome $0$ with
certainty, but the second-spin $X$ expectation after the measurement
is $+1$ or $-1$. Selecting the ordinary projection update for such
a degenerate measurement requires a stronger assumption about its
disturbance or an actual apparatus model.

\subsection{A finite interacting example with explicit dependencies}

Use the fixed two-spin heat-bath branch
\begin{equation}\label{eq:qom36-spin-data}
 \begin{aligned}
 \pi_{s,t}&=\frac{e^{\beta st}}{4\cosh\beta},
       &&s,t\in\{-1,1\},\\
 q_{(s,t),(-s,t)}&=q_{(s,t),(s,-t)}
       =\frac\gamma2(1-st\tanh\beta).
 \end{aligned}
\end{equation}
Here $\beta\in\R$ and $\gamma>0$ are fixed mother-branch inputs.
The positive transfer gives
\begin{align}
 \mathsf H&=\gamma\left[I-\tanh\beta\,Z_1Z_2
          -\frac{\operatorname{sech}\beta}{2}(X_1+X_2)\right],
 \label{eq:qom36-spin-H}\\
 |g_\beta\rangle&=\frac1{\sqrt{4\cosh\beta}}
       \sum_{s,t}e^{\beta st/2}|s,t\rangle,
 \label{eq:qom36-spin-g}\\
 \operatorname{spec}\mathsf H
   &=\{0,\gamma(1-\tanh\beta),
           \gamma(1+\tanh\beta),2\gamma\}.
 \label{eq:qom36-spin-spectrum}
\end{align}
After specifying the displayed tensor structure, ground preparation,
and local Pauli instruments, the concurrence and optimized CHSH value
are $|\tanh\beta|$ and $2\sqrt{1+\tanh^2\beta}$.
The diagonal preparation $\operatorname{diag}\pi$ has identical
configuration probabilities and is separable. It is also the unique
stationary state of every lift in \eqref{eq:qom36-lift}.
Its optimized CHSH value for traceless local Pauli directions is
$2|\tanh\beta|$. Allowing constant dichotomic observables can attain
the classical value $2$, without a violation.

At $\beta=0.8$, $\gamma=1.3$, the coherent ground branch has
concurrence $0.66403677$ and CHSH value $2.40078723$.
These are conditional matrix predictions, not experimental observations.
For the dissipative lifts with $H_\epsilon=0$, at the declared time
$t=1$ the coherence between $|++\rangle$ and $|--\rangle$, starting
from the uniform positive pure state, is
\begin{equation}\label{eq:qom36-numerical-coherence}
 \rho_{++,--}(1)=\frac14
       e^{-\gamma(1-\tanh\beta)-\lambda_{\rm d}}.
\end{equation}
Changing $\lambda_{\rm d}$ from $0$ to $0.7$ changes this coherence
while preserving every configuration record. Direct superoperator
exponentiation checks the population law, the coherence formula,
stationary-state uniqueness, channel positivity, and trace preservation.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{quantum_origin36_lifts.pdf}
\caption{Two conditional Lindblad lifts of one fixed interacting
configuration generator. Population predictions coincide while the
unobserved additional dephasing changes the coherence. Both channels
converge to the same diagonal stationary density. The curves are exact
finite-matrix calculations and do not represent measured quantum data.}
\label{fig:qom36-lifts}
\end{figure}

\subsection{Apparatus completion and the remaining physical decision}

A supplied quantum apparatus converts a Hamiltonian interaction into
an instrument. Let the apparatus start in $|0\rangle_A$, let
$W=e^{-\mathrm itH_{SA}/\hbar}$ be the specified joint unitary,
and let $\{|a,\mu\rangle_A\}$ describe a pointer decomposition.
Then
\begin{equation}\label{eq:qom36-apparatus}
 L_{a\mu}={}_A\langle a,\mu|W|0\rangle_A,\qquad
 \mathcal I_a(\rho)=\sum_\mu L_{a\mu}\rho L_{a\mu}^*,\qquad
 \sum_{a,\mu}L_{a\mu}^*L_{a\mu}=I.
\end{equation}
The last identity follows from unitarity and completeness of the
pointer basis. The formula predicts the instrument if the joint
quantum Hamiltonian, ready state, interaction duration, and readout
have been determined. It presupposes a quantum tensor product and the
joint probability interpretation; it is not an independent derivation
of these objects from classical randomness.

For the present mother construction, the most precise finite closure
is therefore conditional. The fixed reversible branch determines its
auxiliary transfer Hamiltonian and positive ground vector. Declared
gauge constraints determine an invariant-space projector. A physical
time identification and ground or thermal preparation select a quantum
state. The effect-space probability axiom determines its trace
representation, while rank-one sharp repeatability or a specified
apparatus determines an instrument. Physical locality, detector access,
charged and gravitational constraints, and regulator-independent
reconstruction require their own matching arguments.

None of these conditional uniqueness statements selects the entire
quantum operational structure from an arbitrary classical generator.
The explicit family \eqref{eq:qom36-lift} shows why such a universal
selection claim would need additional premises. Conversely, once those
premises are physically fixed, the displayed formulas yield definite
states, response frequencies, measurement probabilities, and updates
that can be compared with independent observations.

\ifdefined\QuantumTestStandalone
\section{A fixed two-spin branch and its physical premises}
\else
\section{Frozen quantum predictions and a spectral thought experiment}
\fi
\label{app:qt37}
\ifdefined\QuantumTestStandalone\else
\subsection{A fixed two-spin branch and its physical premises}
\fi

A useful quantum test must distinguish a calibrated consequence from an
assumption about the quantum realization. We first construct a finite
example in which two calibration quantities determine two unmeasured
responses. We then analyse two public Bell-test runs with a separate,
explicitly specified quantum benchmark. The public runs do not measure
the spectral quantities in the finite example. These are therefore two
different tests, with different conclusions.

Let the configurations be $(s,t)\in\{-1,1\}^2$, with equilibrium law
\begin{equation}\label{eq:qt37-pi}
 \pi_{st}=\frac{e^{\beta st}}{4\cosh\beta},\qquad
 m=\sum_{s,t}st\pi_{st}=\tanh\beta,\qquad 0<m<1.
\end{equation}
Here $\beta$ is a dimensionless equilibrium parameter. It is not
identified with an independently measured inverse quantum temperature.
Specify single-spin transition rates
\begin{equation}\label{eq:qt37-rates}
 q_{(s,t),(-s,t)}=q_{(s,t),(s,-t)}
       =\frac{\Gamma}{2}(1-mst),\qquad \Gamma>0.
\end{equation}
The diagonal entries of the backward generator $\mathsf Q_0$ are
$-\Gamma(1-mst)$. Its rows sum to zero, its off-diagonal entries are
positive, and its transition graph is connected. Since
$e^{2\beta st}=(1+mst)/(1-mst)$, each edge satisfies
$\pi_iq_{ij}=\pi_jq_{ji}$. Thus $\pi$ is its unique invariant law.
Equation~\eqref{eq:qt37-rates}, rather than equilibrium alone, fixes
the kinetic branch.

Write $g_{st}=\sqrt{\pi_{st}}$ and
$D_g=\operatorname{diag}(g_{st})$. The positive transfer construction
\cite{Henley2004} gives $\mathsf H_0=-D_g\mathsf Q_0D_g^{-1}$.
We explicitly assume that the physical Hilbert space is
$\mathbb C^2\otimes\mathbb C^2$, that these are its configuration
coordinates, that physical energy is $H_0=\hbar\mathsf H_0$, and that
the system is prepared in its ground state $\rho_0=|g\rangle\langle g|$.
This choice includes the physical clock conversion in $\Gamma$.
Pauli measurements and the trace probability rule are also specified.
None of these physical identifications follows from the normalization
of $\pi$ alone.

Let $X_i,Y_i,Z_i$ denote Pauli operators on factor $i$. In the ordered
configuration basis $(++,+-,-+,--)$,
\begin{equation}\label{eq:qt37-H}
 H_0=\hbar\Gamma\left[I-mZ_1Z_2
       -\frac{\sqrt{1-m^2}}{2}(X_1+X_2)\right].
\end{equation}
To check the off-diagonal coefficient directly, the ratio of ground
amplitudes across a flip is $e^{\beta st}$; hence
$q_{ij}g_i/g_j=\Gamma\sqrt{1-m^2}/2$. The diagonal entry is
$\Gamma(1-mst)$. These two calculations reproduce
\eqref{eq:qt37-H} without fitting a quantum spectrum.

\subsection{Spectral predictions from two calibration quantities}
\label{subsec:qt37-spectrum}

Introduce the symmetric and antisymmetric observables
\begin{equation}\label{eq:qt37-observables}
 O_s=\frac{Z_1+Z_2}{\sqrt2},\qquad
 O_a=\frac{Z_1-Z_2}{\sqrt2}.
\end{equation}
Their ground-state means vanish, and
$\|O_sg\|^2=1+m$, $\|O_ag\|^2=1-m$. The normalized vectors are
\[
 v_s=\frac{|++\rangle-|--\rangle}{\sqrt2},\qquad
 v_a=\frac{|+-\rangle-|-+\rangle}{\sqrt2}.
\]
The transverse term in \eqref{eq:qt37-H} annihilates both vectors.
The longitudinal term therefore gives
\begin{equation}\label{eq:qt37-frequencies}
 H_0v_s=\hbar\Omega_sv_s,\quad
 H_0v_a=\hbar\Omega_av_a,\qquad
 \Omega_s=\Gamma(1-m),\quad\Omega_a=\Gamma(1+m).
\end{equation}
For completeness, on the even Bell-vector subspace spanned by
$\Phi_+=(|++\rangle+|--\rangle)/\sqrt2$ and
$\Psi_+=(|+-\rangle+|-+\rangle)/\sqrt2$, the matrix of
$H_0/(\hbar\Gamma)$ is
\[
 \begin{pmatrix}1-m&-\sqrt{1-m^2}\\
                 -\sqrt{1-m^2}&1+m\end{pmatrix}.
\]
It has determinant zero and trace two. Thus the complete spectrum is
$0,\hbar\Gamma(1-m),\hbar\Gamma(1+m),2\hbar\Gamma$, with a
simple ground eigenvalue. The ground vector is
\begin{equation}\label{eq:qt37-ground}
 g=\sqrt{\frac{1+m}{2}}\Phi_+
      +\sqrt{\frac{1-m}{2}}\Psi_+.
\end{equation}
The ordered ground correlations are consequently
\begin{equation}\label{eq:qt37-lines}
 \langle O_s(t)O_s(0)\rangle_0=(1+m)e^{-i\Omega_st},\qquad
 \langle O_a(t)O_a(0)\rangle_0=(1-m)e^{-i\Omega_at}.
\end{equation}
These equations give both line positions and relative weights.
Their real parts give the symmetrized correlations. Preparation and
detector matching must specify which correlation an instrument measures.

Calibrate only the longitudinal correlation $m$ and symmetric line
$\Omega_s$. Then freeze
\begin{equation}\label{eq:qt37-freeze}
 \widehat\beta=\operatorname{atanh}(\widehat m),\qquad
 \widehat\Gamma=\frac{\widehat\Omega_s}{1-\widehat m}.
\end{equation}
Under the declared branch, the unmeasured antisymmetric line is predicted as
\begin{equation}\label{eq:qt37-spectral-prediction}
 \widehat\Omega_a=\widehat\Omega_s
             \frac{1+\widehat m}{1-\widehat m}.
\end{equation}
No antisymmetric line or Bell outcome is used in this calibration.
The restriction $m<1$ matters: near $m=1$ the symmetric spectral weight
remains finite but its frequency tends to zero, making the inverse
calibration sensitive to clock and frequency errors.

\subsection{Bell response and the joint spectral relation}
\label{subsec:qt37-bell}

For the coherent ground state, direct Pauli multiplication gives
\begin{equation}\label{eq:qt37-pauli}
 \langle X_i\rangle_0=\sqrt{1-m^2},\quad
 \langle Z_i\rangle_0=0,\quad
 T=\operatorname{diag}(1,-m,m),
\end{equation}
where $T_{uv}=\langle \sigma_u\otimes\sigma_v\rangle_0$ and its
off-diagonal entries vanish. The nonzero local $X$ means are essential
when constructing the full outcome table.

Choose, after calibration and before Bell outcomes are collected,
\begin{equation}\label{eq:qt37-settings}
 A_0=X_1,\quad A_1=Z_1,\qquad
 B_0=\frac{X_2+mZ_2}{\sqrt{1+m^2}},\quad
 B_1=\frac{X_2-mZ_2}{\sqrt{1+m^2}}.
\end{equation}
These observables square to the identity. For the CHSH combination
\begin{equation}\label{eq:qt37-chsh}
 S=\langle A_0B_0\rangle+\langle A_0B_1\rangle
      +\langle A_1B_0\rangle-\langle A_1B_1\rangle,
\end{equation}
the four correlations are
$1/\sqrt{1+m^2},1/\sqrt{1+m^2},m^2/\sqrt{1+m^2},
-m^2/\sqrt{1+m^2}$, respectively. Hence
\begin{equation}\label{eq:qt37-joint}
 S=2\sqrt{1+m^2},\qquad
 R:=\frac{\Omega_a-\Omega_s}{\Omega_a+\Omega_s}=m,\qquad
 \left(\frac S2\right)^2-1-R^2=0.
\end{equation}
This is a joint prediction of the single-flip kinetic branch and
the specified coherent quantum preparation. Its experimental interest
lies in using the same frozen parameters in spectral and correlation
channels. Standard quantum mechanics for \eqref{eq:qt37-H} gives
the same relation; it does not independently establish the microscopic
origin of that Hamiltonian.

For outcomes $a,b\in\{-1,1\}$ and projectors
$P_a^x=(I+aA_x)/2$, $P_b^y=(I+bB_y)/2$, the complete probabilities are
\begin{equation}\label{eq:qt37-probabilities}
 p(a,b\mid x,y)=\operatorname{Tr}(\rho_0P_a^xP_b^y)
 =\frac{1+a\langle A_x\rangle_0+b\langle B_y\rangle_0
                +ab\langle A_xB_y\rangle_0}{4}.
\end{equation}
Summing over $b$ removes both terms containing $b$, so the Alice
marginal is independent of $y$, and similarly for Bob. This proves
no-signalling for the specified local measurements. It does not assert
Bell-local factorization. Replacing \eqref{eq:qt37-probabilities} by
a zero-marginal formula would give incorrect joint predictions for
this ground state.

\subsection{An explicit conditional preparation of the singlet}
\label{subsec:qt37-singlet}

The coherent transfer ground need not already be the singlet. Its
preparation and conversion can nevertheless be written as a complete
finite quantum protocol. Let $W=(X+Z)/\sqrt2$ be the Hadamard unitary.
Using \eqref{eq:qt37-ground},
\begin{equation}\label{eq:qt37-schmidt}
 (W\otimes W)g=\sqrt{\lambda_+}|00\rangle
                    +\sqrt{\lambda_-}|11\rangle,\qquad
 \lambda_\pm=\frac{1\pm\sqrt{1-m^2}}2.
\end{equation}
Both Schmidt weights are positive for $m>0$. Their inequality for
$m<1$ explains why a local unitary alone cannot turn this state into
a maximally entangled singlet.

Specify the successful local filter on Alice's Schmidt coordinate as
\begin{equation}\label{eq:qt37-filter}
 F=\operatorname{diag}\left(\sqrt{\lambda_-/\lambda_+},1\right),
 \qquad F_{\rm fail}=(I-F^\dagger F)^{1/2}.
\end{equation}
Then $F^\dagger F+F_{\rm fail}^\dagger F_{\rm fail}=I$, so the
two outcomes define a complete local quantum instrument. Successful
filtering gives $\sqrt{\lambda_-}(|00\rangle+|11\rangle)$.
Applying $U=XZ=-iY$ to Bob converts its normalization to the singlet.
Thus the successful joint operation is
\begin{equation}\label{eq:qt37-singlet-preparation}
 K_{\rm succ}=(FW)\otimes(UW),\qquad
 K_{\rm succ}g=\sqrt{2\lambda_-}|\Psi^-\rangle,\qquad
 |\Psi^-\rangle=\frac{|01\rangle-|10\rangle}{\sqrt2}.
\end{equation}
The ideal success probability is
\begin{equation}\label{eq:qt37-yield}
 P_{\rm succ}=2\lambda_-=1-\sqrt{1-m^2}
       =1-\sqrt{1-R^2}.
\end{equation}
This is the standard local filtering mechanism for concentrating a
partly entangled pure state \cite{BennettEtAl1996}, here connected to
the calibrated finite generator. It supplies a further conditional yield
prediction. Detector efficiencies, imperfect filtering and herald losses
need independent matching before comparison with measured yield.

Heralding must occur and become available to the two sites before the
Bell settings are chosen. No trial is discarded on the basis of a
subsequent Bell outcome or setting. Communicating the herald uses an
ordinary causal channel. The success-conditioned ensemble then has
the single state in \eqref{eq:qt37-singlet-preparation}, independent
of the future settings. Without this event-ready ordering, a selected
sample can create a setting-dependent eligibility bias.

The singlet projector has the exact Pauli expansion
\begin{equation}\label{eq:qt37-singlet-density}
 \rho_- =\frac14\left(I\otimes I
                  -\sum_{u=x,y,z}\sigma_u\otimes\sigma_u\right).
\end{equation}
It is a pure nonseparable state: its two reduced densities are $I/2$,
whereas a pure product has pure reduced densities. Nonfactorization
of an arbitrary mixed joint density alone would not prove entanglement.
For unit directions $\mathbf a,\mathbf b$, use the effects
$[I+a(\mathbf a\cdot\boldsymbol\sigma)]/2$ and
$[I+b(\mathbf b\cdot\boldsymbol\sigma)]/2$. Pauli traces give
\begin{equation}\label{eq:qt37-singlet-probability}
 p_-(a,b\mid\mathbf a,\mathbf b)
      =\frac{1-ab\,\mathbf a\cdot\mathbf b}{4},\qquad
 E(\mathbf a,\mathbf b)=-\mathbf a\cdot\mathbf b.
\end{equation}
Each local outcome has probability $1/2$ for every remote direction.
The singlet's correlation cannot therefore be used to control the
remote outcome distribution or send a superluminal message.

Taking $\mathbf a_0=\mathbf e_z$, $\mathbf a_1=\mathbf e_x$,
$\mathbf b_0=(\mathbf e_z+\mathbf e_x)/\sqrt2$ and
$\mathbf b_1=(\mathbf e_z-\mathbf e_x)/\sqrt2$ gives
$S=-2\sqrt2$. This saturates the quantum bound: for commuting
opposite-site observables and dichotomic local observables, the CHSH
operator obeys
$\mathcal C^2=4I-[A_0,A_1]\otimes[B_0,B_1]$ and hence
$\|\mathcal C\|^2\leq8$. In contrast, measurement-independent
Bell-local responses obey $|S|\leq2$. The latter statement includes
stochastic answers: conditioned on a hidden variable, each response
mean lies in $[-1,1]$, and
$|B_0+B_1|+|B_0-B_1|\leq2$. Integrating this pointwise bound proves
the classical inequality. The violation excludes that combination of
premises, rather than all deterministic or all hidden-variable accounts.

For a singlet of linear polarization modes, an analyser at angle
$\alpha$ measures $M_\alpha=\cos(2\alpha)Z+\sin(2\alpha)X$.
Consequently,
\begin{equation}\label{eq:qt37-photon}
 E(\alpha,\beta)=-\cos[2(\alpha-\beta)].
\end{equation}
The doubled angle follows from the polarization projector, not a
different signalling mechanism. Preparing such photon modes is an
additional physical realization; the spin protocol does not by itself
construct a photon source.

Calibration errors also affect filtering. If the filter ratio is
$\widehat r=\sqrt{\lambda_-(\widehat m)/\lambda_+(\widehat m)}$
but the prepared ground has parameter $m$, the yield and the normalized
concurrence of the successful state are
\begin{equation}\label{eq:qt37-filter-error}
 P=\widehat r^{\,2}\lambda_+(m)+\lambda_-(m),\qquad
 \mathcal C_{\rm ent}=\frac{\widehat r m}{P}.
\end{equation}
Its correlation tensor after $U$ is
$\operatorname{diag}(-\mathcal C_{\rm ent},-\mathcal C_{\rm ent},-1)$.
At the fixed ideal singlet directions above, the result is
$S=-\sqrt2(1+\mathcal C_{\rm ent})$, rather than automatically
$-2\sqrt2$. These formulas follow by normalizing the two surviving
Schmidt amplitudes; they make imperfect calibration explicit.

The completed conditional chain is therefore
\begin{equation}\label{eq:qt37-mother-chain}
 \begin{gathered}
 \text{fixed physical realization of }\mathsf Q_0
 \longrightarrow (H_0,g)\\
 \longrightarrow\text{specified ground preparation and local filter}
 \longrightarrow\rho_-\\
 \longrightarrow\text{specified Pauli or polarization effects and Born rule}
 \longrightarrow(E,S,P_{\rm succ}).
 \end{gathered}
\end{equation}
Every arrow is calculated above, with its physical premises stated.
This is a conditional recovery and preparation result. It is not an
unconditional derivation of Bell violation from classical noise; that
would conflict with the classical inequality while its premises hold.

\subsection{Two alternatives that the calibration does not exclude}
\label{subsec:qt37-alternatives}

An equilibrium distribution cannot select the kinetic operator. To
exhibit the remaining freedom, let $\delta\geq0$ have units of frequency
and consider
\begin{equation}\label{eq:qt37-alternative}
 H_\delta=H_0+\hbar\delta|v_a\rangle\langle v_a|.
\end{equation}
The added operator annihilates $g$ and $v_s$. It therefore preserves
the ground state, its longitudinal correlation, and $\Omega_s$.
It changes the antisymmetric line to $\Omega_a+\delta$.
The inverse transform
$\mathsf Q_\delta=-D_g^{-1}(H_\delta/\hbar)D_g$ adds
$\delta/2$ to both exchange rates between $(+,-)$ and $(-,+)$,
and subtracts $\delta/2$ from their diagonal entries. Their equilibrium
weights are equal. The resulting generator is conservative,
irreducible, and reversible with the same $\pi$.

Thus this alternative respects detailed balance and both calibration
quantities, but its ratio
\begin{equation}\label{eq:qt37-alternative-ratio}
 R_\delta=\frac{2\Gamma m+\delta}{2\Gamma+\delta}
\end{equation}
satisfies $R_\delta>m$ for $\delta>0$. The residual in
\eqref{eq:qt37-joint} becomes $m^2-R_\delta^2<0$.
The thought experiment tests the absence of this exchange operator;
it cannot derive that absence from equilibrium. The two generators
have the same selected calibration data, not the same complete path law.

A second alternative is preparation with
$\rho_{\rm diag}=\operatorname{diag}(\pi)$ instead of $\rho_0$.
It retains every instantaneous configuration probability. Its only
nonzero Pauli correlation is $T_{zz}=m$. At the settings in
\eqref{eq:qt37-settings}, it gives
\begin{equation}\label{eq:qt37-dephased}
 S_{\rm diag}=\frac{2m^2}{\sqrt{1+m^2}},
\end{equation}
whereas the coherent state gives $2\sqrt{1+m^2}$. These are values at
the prescribed settings, not a claim about the optimized Bell value of
all separable states or all measurement classes. The diagonal state is
not stationary under $H_0$ in general. A comparison using it therefore
requires immediate measurement or a specified preparation/dephasing
channel, rather than quietly treating it as the same physical ground state.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.98\linewidth]{spectral_thought37.pdf}
 \caption{Calculated predictions of the finite thought experiment.
 Left: frequency ratios for the specified single-flip branch and a
 reversible branch with an additional exchange rate, using
 $\Gamma=1.3$ and $\delta=0.4$ in one fixed time unit. Right: CHSH
 values at calibration-fixed settings for coherent and dephased
 preparations with the same diagonal law. These curves are mathematical
 calculations, not laboratory observations.}
 \label{fig:qt37-thought}
\end{figure}

For example, $\beta=0.8$ and $\Gamma=1.3$ give $m=0.66403677$,
$\Omega_s=0.43675220$, $\Omega_a=2.16324780$ and $S=2.40078723$.
At $\delta=0.4$ the antisymmetric line becomes $2.56324780$, while
the ground Bell value and calibration remain unchanged. Direct
four-dimensional calculations at four distinct values of $m$ reproduce
the eigenvector, inverse-generator, probability and joint-relation
identities with maximum absolute error $8.89\times10^{-16}$.
These computations check the finite formulas; they supply no measured
evidence for this proposed physical realization.

\subsection{A prospective test with finite calibration and apparatus errors}
\label{subsec:qt37-errors}

The ideal relation must be accompanied by an uncertainty rule. If
$\widehat m$ is used to set Bob's apparatus but the true ground parameter
is $m$, keeping the apparatus fixed gives
\begin{equation}\label{eq:qt37-mismatch}
 S(m;\widehat m)=\frac{2(1+m\widehat m)}{\sqrt{1+\widehat m^2}}.
\end{equation}
It is generally incorrect to substitute the true, subsequently estimated
$m$ into the measurement angles after outcomes have been exposed.
For $m\in[m_-,m_+]\subset(0,1)$ and
$\Omega_s\in[\omega_-,\omega_+]\subset(0,\infty)$, monotonicity gives
the conservative frozen prediction interval
\begin{equation}\label{eq:qt37-frequency-interval}
 \Omega_a\in\left[
  \omega_-\frac{1+m_-}{1-m_-},\;
  \omega_+\frac{1+m_+}{1-m_+}\right].
\end{equation}
The interval must include clock-conversion error when frequencies are
not measured against the same physical reference.

Suppose the trace distance between actual and prescribed states is at
most $\eta$, and the operator norm errors of the implemented observables
are $\epsilon_{A_x}$ and $\epsilon_{B_y}$. All actual and target
observables are assumed contractions. For each correlation the state
error is at most $2\eta$, and the apparatus error is at most
$\epsilon_{A_x}+\epsilon_{B_y}$, by expansion of the tensor product.
Summing the four CHSH terms gives the deterministic bound
\begin{equation}\label{eq:qt37-apparatus-bound}
 |S_{\rm actual}-S(m;\widehat m)|
 \leq8\eta+2\sum_{x=0}^1\epsilon_{A_x}
                +2\sum_{y=0}^1\epsilon_{B_y}.
\end{equation}
For independent outcomes with fixed setting counts $n_{xy}>0$, the
empirical correlations additionally obey, with probability at least
$1-\alpha$,
\begin{equation}\label{eq:qt37-shot-bound}
 |\widehat S-S_{\rm actual}|
 \leq\sum_{x,y}\sqrt{\frac{2\log(8/\alpha)}{n_{xy}}}.
\end{equation}
This follows from Hoeffding's inequality for four variables in
$[-1,1]$ and a union bound. A sequential or dependent design needs a
corresponding martingale or dependence bound instead.

A prospective experiment would first identify the physical kinetic
branch and preparation, calibrate $m$ and $\Omega_s$, freeze the
apparatus and error bounds, and collect new spectral and Bell outcomes.
The frequency and Bell predictions should both be tested, together with
their joint residual. A joint identity alone can have compensating
errors in its two channels. No experiment completing this protocol is
reported here.

\subsection{Public Bell data and the calibration--test split}
\label{subsec:qt37-data}

For a separate experimental benchmark we use the released pair records
associated with Rosenfeld et al.\ \cite{Rosenfeld2017}, preserved in
the public archive \cite{RosenfeldData2026}. The archive identifies runs
beginning on 15 April and 14 June 2016. The preservation record was
published on 24 September 2026; that date is not the measurement date.
Repository checksums were verified before analysis. Every released
pair row is retained, with no additional time cut or outcome exclusion.

The April run supplies 10,201 calibration pairs: 5,147 with herald label
$\Psi^+$ and 5,054 with label $\Psi^-$. The June run supplies 10,202
test pairs: 5,082 and 5,120, respectively. Setting and outcome labels
are read from the calibration codebook and retained unchanged.
The eligibility of a released pair was already determined by the
original experiment. We do not reconstruct its heralding criterion,
re-establish its experimental loophole closure, or reproduce its complete
published analysis.

The comparison model, eligibility rule, split and success criterion were
recorded locally before this analysis read the calibration outcomes.
Calibration parameters were then saved before the test outcomes were
analysed, and both records are preserved with cryptographic hashes.
The underlying experimental outcomes had already been made public.
This is a locally frozen reanalysis, not an externally registered,
blinded, or newly performed laboratory experiment. The runs share an
apparatus; independence and stationarity of their conditional outcome
laws are working assumptions, not consequences of different run dates.

\subsection{Quantum benchmark, full local competitor, and scoring}
\label{subsec:qt37-protocol}

For each herald label $h$ we fit the specified isotropic two-qubit
benchmark at ideal CHSH geometry,
\begin{equation}\label{eq:qt37-isotropic}
 p_Q(a,b\mid x,y,h)=\frac{1+ab\,c_{xy,h}t_h}{4},\qquad
 t_h=\frac{v_h}{\sqrt2},\quad 0\leq v_h\leq1,
 \quad\prod_{x,y}c_{xy,h}=-1.
\end{equation}
Its local means are zero. This benchmark is different from the coherent
ground state in \eqref{eq:qt37-ground}. The visibility and one of eight
CHSH sign frames are selected by maximum likelihood on April alone.
Let $n_{xyab,h}^{\rm cal}$ denote its cell counts and
$N_h^{\rm cal}$ their sum. For a fixed sign frame define
$U_h=\sum_{xyab}n_{xyab,h}^{\rm cal}ab\,c_{xy,h}$. The log likelihood
depends on $t_h$ through
\[
 \frac{N_h^{\rm cal}+U_h}{2}\log(1+t_h)
 +\frac{N_h^{\rm cal}-U_h}{2}\log(1-t_h)
 -N_h^{\rm cal}\log4.
\]
Differentiation gives its constrained optimum
$\widehat t_h=\min(1/\sqrt2,\max(0,U_h/N_h^{\rm cal}))$.
The sign frame with largest calibration likelihood is then frozen.

The competitor is the entire Bell-local conditional probability
polytope, with its 16 deterministic assignments
$(A_0,A_1,B_0,B_1)\in\{-1,1\}^4$. Its probabilities are
\begin{equation}\label{eq:qt37-local}
 p_L(a,b\mid x,y,h)=
 \sum_{j=1}^{16}w_{j,h}
   {\bf1}_{\{a=A_x^{(j)},\,b=B_y^{(j)}\}},\qquad
 w_{j,h}\geq0,\quad\sum_jw_{j,h}=1.
\end{equation}
Its weights are maximum-likelihood calibrated separately for each
herald label, using a probability floor $10^{-12}$ for numerical
evaluation. The minimized negative log likelihood is convex in these
weights; the computed active-weight optimality residuals are below
$8\times10^{-7}$. This is a fitted full local competitor, rather than
an artificially restricted one-parameter local model.

The frozen test score is the natural-log predictive difference
\begin{equation}\label{eq:qt37-score}
 \Delta\ell_h=\sum_{xyab}n_{xyab,h}^{\rm test}
                  \log\frac{p_Q(a,b\mid x,y,h)}{p_L(a,b\mid x,y,h)}.
\end{equation}
No June outcome is used to adjust either model. Conditional on each
test setting count $n_{xy,h}$, let $\widehat p$ be its empirical
outcome probabilities, $z_{ab}=\log(p_Q/p_L)$ and
$\overline z=\sum_{ab}\widehat p_{ab}z_{ab}$. The variance estimate is
\[
 \widehat V_h=\sum_{xy}\frac{n_{xy,h}^2}{n_{xy,h}-1}
                \sum_{ab}\widehat p_{ab}(z_{ab}-\overline z)^2.
\]
The pooled normal-approximation lower bound is
$\Delta\ell-1.96\sqrt{\sum_h\widehat V_h}$. This is conditional on
the frozen fits and an independent conditional-sampling approximation.
It is neither a Bayes factor nor a posterior probability for unification.

The locally specified comparative rule additionally requires nonempty
April quantum confidence sets and no test cell outside their enlarged
bounds. For $H=2$ herald labels and each setting count $n$, the cell
error is $\sqrt{\log(32H/\alpha)/(2n)}$, with
$\alpha=0.025$ separately for calibration and test. Calibration-compatible
parameter intervals and sign frames are retained; their predicted cell
intervals are then enlarged by the test errors. This conservative
compatibility condition is distinct from a sensitive absolute-fit test.

\subsection{Experimental results and an additional absolute-fit diagnostic}
\label{subsec:qt37-results}

April calibration gives $v_+=0.7762100862$ and
$v_-=0.7935713619$, with sign frames $(-,-,-,+)$ and $(-,-,+,-)$
in setting order $(00,01,10,11)$. The June predictions and observations
are summarized in Table~\ref{tab:qt37-bell}.
\begin{table}[htbp]
 \centering\small
 \begin{tabular}{lrrrr}
 \toprule
 Herald & Test pairs & Predicted $S$ & Observed $S$ & $\Delta\ell_h$\\
 \midrule
 $\Psi^+$ & 5,082 & 2.195454 & 2.048801 & 46.531927\\
 $\Psi^-$ & 5,120 & 2.244559 & 2.141695 & 69.833329\\
 \bottomrule
 \end{tabular}
 \caption{June outcomes evaluated against April-frozen predictions.
 The observed CHSH values use the sign frames fixed in April.}
 \label{tab:qt37-bell}
\end{table}
The pooled score improvement is $116.365255$, its estimated conditional
standard error is $10.341780$, and its approximate 95 percent lower
bound is $96.095367$. Both herald-specific score differences are
positive, both calibration confidence sets are nonempty, and no test
cell fails the conservative enlarged intervals. The specified comparative
rule is therefore satisfied.

This comparative result does not establish adequate absolute prediction.
The simultaneous conservative errors on the two observed CHSH values
are $0.381246$ and $0.379863$. Their corresponding lower bounds are
below two. This particular conservative calculation does not independently
certify a Bell violation, despite both point estimates exceeding two;
the original experiment's statistical conclusions use its own analysis.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.98\linewidth]{bell_frozen_comparison37.pdf}
 \caption{Real June outcome correlations with April-frozen quantum
 and full Bell-local predictions. Error bars are approximate conditional
 95 percent intervals for individual correlations, not simultaneous
 Bell-certification bounds. Setting dependence remains visible even
 though the quantum benchmark predicts a common correlation magnitude.}
 \label{fig:qt37-bell}
\end{figure}

To test absolute agreement, independently parse the released cell counts
and calculate deviance against the saturated conditional outcome model:
\begin{equation}\label{eq:qt37-deviance}
 G_Q=2\sum_{h,xy,ab}n_{xyab,h}^{\rm test}
       \log\frac{\widehat p_{xyab,h}^{\rm test}}{p_Q(a,b\mid x,y,h)}.
\end{equation}
Terms with zero count are defined by continuity. The quantum deviances
are $48.373021$ and $92.335534$, totaling $140.708555$.
The local deviances are $141.436874$ and $232.002191$.
Their difference verifies independently that
$(G_L-G_Q)/2=\Delta\ell$.

An additional plug-in predictive bootstrap assesses the absolute
quantum discrepancy. For each of 20,000 replicas, generate synthetic
April and June conditional multinomial tables using the frozen quantum
probabilities and the actual setting counts. Recalibrate the visibility
and sign frame on the synthetic April sample only, then evaluate the
synthetic June deviance with those recalibrated synthetic parameters.
This procedure includes calibration sampling error while keeping the
real June outcomes outside fitting. The two herald deviances are
summed in each replica.

The simulated median, 95th, 99th and 99.9th percentiles are
$25.224676$, $40.177392$, $47.995422$ and $56.914852$.
None of the 20,000 replicas reaches the observed $140.708555$.
The add-one Monte Carlo tail estimate is $1/20001\simeq5.00\times10^{-5}$.
This estimate has finite simulation resolution; it is not an exact
tail probability or a distribution-free guarantee. It is also an
additional diagnostic introduced after the original comparative analysis,
not a replacement predeclared success criterion.

Under the independent, stationary isotropic benchmark, these calculations
give strong evidence of inadequate absolute fit. Thus two conclusions
must be retained together: the frozen quantum benchmark predicts these
outcomes better than the calibrated full local competitor, and its
restricted probability model is nevertheless inadequate. Possible
sources include unequal setting correlations, nonzero local means,
apparatus drift, and dependent outcomes. Identifying their cause requires
further analysis and a new test sample; none is selected here by refitting
the already exposed test run.

The benchmark uses an established quantum state family and specified
measurement geometry. It does not measure \eqref{eq:qt37-joint}, determine
a unique mother coupling, or validate the entire unification programme.
Its value is a reproducible frozen comparison and an explicit unfavorable
absolute-fit result, while the spectral thought experiment supplies a
separate concrete target for a genuinely new physical test.

\subsection{Further finite thought experiments for the common framework}
\label{subsec:qt37-wider}

Thought experiments can test the relations between the programme's
branches without assuming that a finite auxiliary model is already a
physical field theory. Three examples isolate clock, reservoir and
geometric premises.

\paragraph{A change of clock at unchanged equilibrium.}
Consider $\dd X=-aX\dd\tau+\sqrt{2D}\dd W_\tau$, with $a,D>0$.
Under $t=\xi_t\tau$, $\xi_t>0$, its physical-time coefficients become
$a/\xi_t$ and $D/\xi_t$. The stationary variance remains $D/a$, but
\[
 \langle X(t)X(0)\rangle_{\rm st}=(D/a)e^{-a|t|/\xi_t}.
\]
Thus equal equilibrium statistics do not fix a physical clock or
relaxation frequency. Both processes satisfy detailed balance and have
zero stationary path-reversal entropy production. Nonzero motion and
decaying correlations alone therefore do not prove a thermodynamic
arrow. A future physical realization must match its clock before
comparing spectral predictions across departments.

\paragraph{A resolved bath and a projected memory response.}
Let one energy be $U(x,y)=(k_xx^2+k_yy^2+2c_0xy)/2$, with
$k_x,k_y>0$ and $c_0^2<k_xk_y$.
For positive mobilities $\mu_x,\mu_y$ and one reservoir energy scale
$\theta$, specify
\[
 \begin{split}
 \dd x&=-\mu_x(k_xx+c_0y)\dd t+\sqrt{2\mu_x\theta}\dd W_x,\\
 \dd y&=-\mu_y(k_yy+c_0x)\dd t+\sqrt{2\mu_y\theta}\dd W_y.
 \end{split}
\]
Its stationary covariance is $\theta K^{-1}$, where
$K=\begin{pmatrix}k_x&c_0\\c_0&k_y\end{pmatrix}$.
Eliminating $y$ exactly and integrating its exponential convolution
by parts gives
\begin{equation}\label{eq:qt37-memory}
 \begin{gathered}
 \begin{aligned}
 \frac{\dot x(t)}{\mu_x}
 &=-\left(k_x-\frac{c_0^2}{k_y}\right)x(t)\\
 &\quad-\int_0^t\mathcal K(t-s)\dot x(s)\dd s
     +\xi_w(t)+\xi_c(t),
 \end{aligned}\\
 \mathcal K(t)=\frac{c_0^2}{k_y}e^{-\mu_yk_yt}.
 \end{gathered}
\end{equation}
The derivatives and white noise are interpreted distributionally or
through the integrated equation. If the initial bath is sampled
conditionally from the common Gibbs law, then
$\eta_0=y(0)+c_0x(0)/k_y$ has variance $\theta/k_y$ and is
independent of $x(0)$ and the future Wiener increments. The colored
force is
\[
 \xi_c(t)=-c_0e^{-\lambda t}\eta_0
       -c_0\sqrt{2\mu_y\theta}\int_0^t e^{-\lambda(t-u)}\dd W_y(u),
 \qquad\lambda=\mu_yk_y.
\]
Direct covariance integration then gives
\begin{equation}\label{eq:qt37-fdt}
 \langle\xi_c(t)\xi_c(s)\rangle
       =\theta\mathcal K(|t-s|),\qquad
 \langle\xi_w(t)\xi_w(s)\rangle
       =\frac{2\theta}{\mu_x}\delta(t-s).
\end{equation}
The colored covariance follows from
\[
 \frac{\theta c_0^2}{k_y}e^{-\lambda(t+s)}
 +2\mu_y\theta c_0^2\int_0^{\min(t,s)}
               e^{-\lambda(t+s-2u)}\dd u
 =\frac{\theta c_0^2}{k_y}e^{-\lambda|t-s|}.
\]
Thus the projected memory and fluctuations cannot be varied
independently while retaining this mother realization. After its
equilibrium and bath parameters are fixed, a delayed-response and
noise experiment tests the same parameter set. These are exact finite
fluctuation--dissipation relations, not a new continuum turbulence theorem
or an exclusive prediction of unification.

\paragraph{Stationary black-hole labels versus interior geometry.}
A stationary label law cannot establish a nonsingular interior.
As a diagnostic, choose a probability on positive masses supported on
$M\geq M_{\min}>0$ and assign each label the Schwarzschild metric.
Its curvature invariant is
\[
 R_{abcd}R^{abcd}=\frac{48G^2M^2}{c^4r^6}.
\]
The label distribution can be normalizable and dynamically stationary,
yet the expected invariant is bounded below by
$48G^2M_{\min}^2/(c^4r^6)$ and still diverges at $r=0$.
This is a logical test of what stationarity proves, not a proposed
regular-core solution. A stable-interior claim must instead supply a
physical metric, local stresses, constraints and curvature control.
Observable consequences of such a completed geometry would then need
a separate frozen forward calculation.

\ifdefined\BellApparatusStandalone
\else
\section{Physical observation models and transfer between Bell runs}
\label{app:bellapp40}
\fi

\subsection{Data definitions and independent source checks}
The unfavorable absolute fit of the frozen isotropic benchmark motivates
a physically constrained analysis of preparation and measurement
imperfections. We use the same released April and June records
\cite{Rosenfeld2017,RosenfeldData2026}. Both samples have already been
examined. The following fits and temporal comparisons are exploratory;
they do not constitute a new independent test of the spectral relation
or the mother model.

Tables VIII and X of the original Supplemental Material specify the
same nominal spin-space angles for both runs:
\[
 \alpha_0=0,\quad\alpha_1=\pi/2,\qquad
 \beta_0=-\pi/4,\quad\beta_1=\pi/4.
\]
The published tables retain the first 5000 events for each heralded state,
whereas the complete downloadable archives contain 10201 April pairs and
10202 June pairs. Reconstructing the first 5000 events per label reproduces
every published outcome count exactly. Archive result one corresponds to
the published up outcome. The corresponding CHSH values are
\(2.203917,2.239913\) in April and \(2.057091,2.133688\) in June, in the
order \(\Psi^+,\Psi^-\). The earlier frozen comparison used all released
pairs; its slightly different summary values are therefore consistent
with the original publication.

For every released pair, its pointers to the two local records reproduce
both settings and outcomes, the herald label and the recorded eligibility.
The maximum computer-clock difference is 79 milliseconds, within the
archive's stated 100 millisecond matching window. These computer times
are not the precision timing used to establish spacelike separation.
The June local logs also record 318 detector-shutdown exclusions on
each side. The original Supplemental Material specifies maintenance and
failure rules before the run. Those excluded records are not reintroduced
or used to change the released-pair eligibility here. These checks
establish consistency of the records being analysed; they do not
independently re-establish closure of all experimental loopholes.

\subsection{A positive state and measurement family}
Let \(h\in\{+,-\}\) denote the herald label and \(v_h\in[0,1]\) a visibility.
Consider the states
\begin{equation}\label{eq:app40-state}
 \rho_h=(I\otimes U_y(\phi))
 \left[v_h|\Psi^h\rangle\langle\Psi^h|
              +(1-v_h)\frac{I_4}{4}\right]
 (I\otimes U_y(\phi))^\dagger,\qquad
 U_y(\phi)=e^{-i\phi Y/2}.
\end{equation}
The common angle \(\phi\) represents an effective relative rotation.
It may describe a source phase or an analyser mismatch; these
possibilities are not identifiable separately from the present outcomes.

Use \(A_0=Z,A_1=X\) and
\(B_0=(Z-X)/\sqrt2,B_1=(Z+X)/\sqrt2\). Model readout biases by
\begin{align}
 E_{+|x}&=\frac{(1+b_{Ax})I+\nu_{Ax}A_x}{2},
 & E_{-|x}&=I-E_{+|x},\nonumber\\
 F_{+|y}&=\frac{(1+b_{By})I+\nu_{By}B_y}{2},
 & F_{-|y}&=I-F_{+|y},\label{eq:app40-effects}\\
 \nu_{Ax}&=1-|b_{Ax}|,\qquad
 &\nu_{By}&=1-|b_{By}|.\nonumber
\end{align}
The maximal-contrast choice for each bias is a restricted factorization,
not a detector calibration inferred uniquely from the mother model.
The eigenvalues of \(E_+\) are
\((1+b_A\pm(1-|b_A|))/2\), which lie in \([0,1]\) for
\(|b_A|\leq1\); the same argument applies to \(F_+\).
The state eigenvalues are \((1+3v_h)/4\) and \((1-v_h)/4\), the latter
with multiplicity three. Thus the state and all effects are positive.

Write \(a,b\in\{-1,1\}\) for the outcomes and let
\(c_{xy,h}(\phi)\) be the ideal correlation of the rotated Bell state.
Since its local Bloch vectors vanish, direct expansion of the trace gives
\begin{equation}\label{eq:app40-probability}
 p_h(a,b|x,y)=\frac14\big[
 1+a b_{Ax}+b b_{By} +ab\{b_{Ax}b_{By}
       +v_h\nu_{Ax}\nu_{By}c_{xy,h}(\phi)\}\big].
\end{equation}
This is normalized and has local marginals independent of the remote
setting. Positivity follows from
\(\operatorname{Tr}[\rho_h(E_{a|x}\otimes F_{b|y})]\geq0\).
For explicit computation in the \(x,z\) plane, set
\[
 \begin{gathered}
 \mathbf a_0=(0,1)^T,\qquad\mathbf a_1=(1,0)^T,\qquad
 \mathbf b_{0,1}=(\mp1,1)^T/\sqrt2,\\
 T_+=\operatorname{diag}(1,-1),\qquad T_-=-I_2.
 \end{gathered}
\]
Then
\[
 c_{xy,h}(\phi)=\mathbf a_x^TT_hR_y(\phi)^T\mathbf b_y,\qquad
 R_y(\phi)=
 \begin{pmatrix}\cos\phi&\sin\phi\\-\sin\phi&\cos\phi\end{pmatrix}.
\]
The seven parameters are two visibilities, four readout biases and
one common angle. The explored domain is \(|b|\leq0.30\) and
\(|\phi|\leq\pi/4\). All reported optima lie within that domain.
Variants omit biases or rotation, or allow one angle per herald.
These are observation models within standard quantum mechanics, not
new physical couplings selected by the mother construction.

\subsection{Exploratory fits and mathematical consistency}
For conditional counts \(n_{hxyab}\), maximize
\(\sum n_{hxyab}\log p_h(a,b|x,y)\). We report the deviance from the
saturated conditional table. The isotropic two-visibility optimum has
a closed form; nonlinear variants use seven initializations.
Agreement among their optima is a numerical check, not a proof of
global uniqueness. Direct density-matrix evaluation reproduces the
compact probability formula to within \(2.3\times10^{-16}\) in all
reported full-run fits.

\begin{center}
\small
\begin{tabular}{lrrrr}
\toprule
Family & Parameters & April fit & June fit & April to June\\
\midrule
Visibility & 2 & 82.612 & 127.355 & 140.709\\
Visibility, common angle & 3 & 42.517 & 44.227 & 300.071\\
Visibility, separate angles & 4 & 42.484 & 39.904 & 299.191\\
Visibility, biases & 6 & 55.063 & 104.086 & 208.508\\
Visibility, biases, common angle & 7 & 15.891 & 21.405 & 365.130\\
Visibility, biases, separate angles & 8 & 15.862 & 17.461 & 364.271\\
\bottomrule
\end{tabular}
\end{center}

The common-angle biased family reduces the June fitted deviance from
\(127.354990\) to \(21.404734\), using seven parameters rather than the
sixteen observable parameters of an unrestricted quantum-compatible
table. With 17 residual degrees of freedom, the conditional independent
multinomial approximation gives a tail probability about \(0.209\);
the April value is about \(0.532\). These are exploratory diagnostics
under the model's sampling and regularity assumptions. They are not
probabilities that the model is true and do not account for selecting
the family after observing the data.

For the June fit, \(v_+=0.749758\), \(v_-=0.796367\), and
\[
 (b_{A0},b_{A1},b_{B0},b_{B1})
 =(-0.004034,\ 0.001208,\ -0.005890,\ -0.052294).
\]
The two density matrices have minimum eigenvalues \(0.062561\) and
\(0.050908\). Thus the improvement is achieved with explicit positive
quantum states and effects, without assigning an arbitrary probability
to every cell.

\subsection{Transfer, time variation and the meaning of an effective angle}
The fitted common angle is \(+5.285^\circ\) in April and
\(-8.287^\circ\) in June. The nominal angles in the source tables agree,
so these effective values cannot be attributed to a documented nominal
setting change. They describe the outcome tables within the chosen
factorization. Independent source or analyser measurements are needed
to identify their physical cause.

Keeping all seven April parameters fixed gives June deviance \(365.130\),
which is worse than the original isotropic prediction. A good fit within
each run therefore does not establish parameter transfer. In particular,
it would be incorrect to change the June angle after seeing its Bell
outcomes and report the resulting improvement as a frozen prediction.

A chronological diagnostic fits each run's first half and scores its
second half. In April, the two-visibility and seven-parameter deviances
are \(64.833\) and \(36.174\), respectively; in June they are
\(124.238\) and \(59.389\). These reductions support further development
of a time-dependent observation model, but do not establish its adequacy.
Both samples had already been exposed before this split was selected,
so these calculations are developmental comparisons, not new untouched
holdouts.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\linewidth]{apparatus40_comparison.pdf}
 \caption{Exploratory physical observation models. Left: each model is
 estimated using June outcomes. Right: April estimates are evaluated on
 June outcomes without adjustment. Lower within-run deviance does not
 imply successful transfer of source and apparatus parameters.}
 \label{fig:app40-transfer}
\end{figure}

\subsection{Independent calibration and subsequent physical predictions}
A new run should measure source preparation, analyser orientation and
readout response through auxiliary calibration observations before its
Bell outcomes are used. Those measurements must identify, or bound,
the nuisance directions that are degenerate in
\eqref{eq:app40-probability}. In particular, a product of source visibility
and detector contrast cannot be separated by merely giving its factors
different names.

Freeze the rule for incorporating auxiliary calibration, the shared
physical parameters, the observation likelihood and the uncertainty
propagation. Predict complete outcome tables and assess both absolute
agreement and comparative score against a calibrated standard quantum
model. If temporal dependence is present, use a justified dependent-data
analysis rather than treating every event as independent.

The spectral, \(Y\otimes Y\), and preparation-yield relations provide
additional targets only in an apparatus physically matched to their
finite mother branch. The present Bell archive contains no corresponding
spectroscopic calibration. The seven-parameter fit supplies a concrete
candidate observation model and exposes failure of parameter constancy
within that family. It does not establish a unique
microscopic coupling or an independently confirmed unified theory.

\ifdefined\JointObservationStandalone\else
\section{Operational joint predictions and public coherence data}
\fi
\label{app:joint41}

\subsection{The physical target and the meaning of a joint test}
\label{subsec:joint41-target}

A joint prediction uses one calibrated physical model in several
measurements whose outcomes were not used to determine its parameters.
Its force comes from a restriction between the measurements. A better
description of one data set, by itself, does not establish that restriction.
We consider a two-spin example and then a different, experimentally
accessible noise branch. Their measured frequencies have different
physical meanings and must be kept separate.

For the positive transfer construction \cite{Henley2004}, specify
the physical Hamiltonian
\begin{equation}\label{eq:joint41-H}
 H_0/\hbar=\Gamma\left[
 I-mZ_1Z_2-\frac{\sqrt{1-m^2}}2(X_1+X_2)\right],
 \qquad 0<m<1,\quad\Gamma>0.
\end{equation}
Its normalized ground vector in the configuration basis is
\[
 |g_m\rangle=\tfrac12
 \left(\sqrt{1+m},\sqrt{1-m},\sqrt{1-m},\sqrt{1+m}\right)^T.
\]
The transfer-to-energy conversion, tensor-product identification,
ground preparation, local effects and trace probability rule are physical
premises. They are not consequences of Gibbs normalization alone.
The ground correlation tensor is
$\operatorname{diag}(1,-m,m)$, with local $X$ mean $\sqrt{1-m^2}$.
The symmetric and antisymmetric excitation frequencies are
\begin{equation}\label{eq:joint41-gaps}
 \Omega_s=\Gamma(1-m),\qquad \Omega_a=\Gamma(1+m),\qquad
 R=\frac{\Omega_a-\Omega_s}{\Omega_a+\Omega_s}=m.
\end{equation}
These are excitation frequencies of \eqref{eq:joint41-H}, measured
relative to its ground energy.

After calibrating $\widehat m$ and $\widehat\Omega_s$, freeze the clock
scale $\widehat\Gamma=\widehat\Omega_s/(1-\widehat m)$ and the
measurement settings
\[
 A_0=X_1,\quad A_1=Z_1,\qquad
 B_{0,1}=\frac{X_2\pm\widehat m Z_2}{\sqrt{1+\widehat m^2}}.
\]
For the actual ideal ground $g_m$, the fixed-setting CHSH value is
\begin{equation}\label{eq:joint41-S}
 S_0(m,\widehat m)
 =\frac{2(1+m\widehat m)}{\sqrt{1+\widehat m^2}}.
\end{equation}
Thus a calibration error in $m$ need not be absorbed into a new choice
of the Bell settings. The joint residual to test is
\begin{equation}\label{eq:joint41-residual}
 \mathcal R_B=
 \frac{\sqrt{1+\widehat m^2}}2S-1-\widehat m R.
\end{equation}
It vanishes for every actual $m$ in the ideal branch, even when
$m\ne\widehat m$. The expression $(S/2)^2-1-R^2$ instead assumes
settings optimized at the actual $m$.

The calibrated local filter supplies a third observable
\cite{BennettEtAl1996}. Define
\[
 \lambda_\pm(m)=\frac{1\pm\sqrt{1-m^2}}2,\qquad
 r_f^2=\frac{\lambda_-(\widehat m)}{\lambda_+(\widehat m)}.
\]
With $W=(X+Z)/\sqrt2$, $U=XZ$ and
$K_f=(\operatorname{diag}(r_f,1)W)\otimes(UW)$, its success
probability on the actual ideal ground is
\begin{equation}\label{eq:joint41-q}
 q_f(m,\widehat m)=r_f^2\lambda_+(m)+\lambda_-(m).
\end{equation}
When $m=\widehat m$, this becomes
$1-\sqrt{1-m^2}$ and the normalized successful state is the singlet.
For unequal parameters, \eqref{eq:joint41-q} is the prediction to use.
All preparation attempts, including failed filters, must enter the
success-rate denominator.

\subsection{Quantitative stability of the spectral and Bell relation}
\label{subsec:joint41-stability}

Finite precision and imperfect state preparation should lead to a
specified tolerance, rather than to a free change in the prediction.
Let $D(\rho,\rho_0)=\tfrac12\|\rho-\rho_0\|_1$ be trace distance and
assume $D(\rho,|g_m\rangle\langle g_m|)\le d_\rho$.
Let measured excitation frequencies be
$\widetilde\Omega_j=\Omega_j+\Delta_j$, with
$|\Delta_j|\le e_j$, $j=s,a$. If $e_a+e_s<2\Gamma$, direct subtraction
of the two ratios gives
\begin{equation}\label{eq:joint41-Rbound}
 |\widetilde R-m|\le\eta_R,\qquad
 \eta_R=
 \frac{(1-m)e_a+(1+m)e_s}{2\Gamma-e_a-e_s}.
\end{equation}
Indeed,
\[
 \widetilde R-m=
 \frac{(1-m)\Delta_a-(1+m)\Delta_s}
      {2\Gamma+\Delta_a+\Delta_s}.
\]
This calculation retains the common denominator error. Treating the two
line errors as unrelated errors of $R$ would miss this dependence.
For an operational bound, suppose independent calibration gives
$m\in[m_{\rm lo},m_{\rm hi}]$ and $\Gamma\ge\Gamma_{\min}$.
The numerator in \eqref{eq:joint41-Rbound} is affine in $m$.
Replace it by the larger of its two endpoint values, and replace the
denominator by $2\Gamma_{\min}-e_a-e_s$, provided this is positive.
The resulting tolerance contains only calibrated bounds.
If the physical energy operator is $H_0+V$ with $V$ Hermitian,
Weyl's eigenvalue inequality bounds each energy eigenvalue error by
$\|V\|$. The corresponding ground-to-excited frequency error is at
most $2\|V\|/\hbar$. Excitation labels must be maintained by parity
identification or by a separately verified noncrossing condition.

Let actual local observables be Hermitian contractions
$\widetilde A_x,\widetilde B_y$. Suppose their deviations from the
frozen ideal settings have operator norms at most
$a_x$ and $b_y$. Define
\[
 e_{\rm inst}=2(a_0+a_1+b_0+b_1).
\]
The CHSH operator for the ideal settings has norm at most $2\sqrt2$.
Trace duality therefore bounds the state contribution to its expectation
error by $4\sqrt2\,d_\rho$. For an individual product,
\[
 \|\widetilde A_x\otimes\widetilde B_y-A_x\otimes B_y\|
 \le a_x+b_y.
\]
Summing the four CHSH terms yields the following result.

\begin{proposition}[Operational joint tolerance]\label{prop:joint41-bound}
Under the state, spectral and instrument assumptions above,
\begin{equation}\label{eq:joint41-main-bound}
 |\mathcal R_B|
 \le\frac{\sqrt{1+\widehat m^2}}2
       (4\sqrt2\,d_\rho+e_{\rm inst})
       +\widehat m\,\eta_R.
\end{equation}
If a $Y_1Y_2$ measurement has additional operator-norm error
$e_Y$, then
\[
 \left|\langle\widetilde{Y_1Y_2}\rangle_\rho+\widetilde R\right|
 \le 2d_\rho+e_Y+\eta_R.
\]
\end{proposition}

\begin{proof}
The first bound follows by inserting \eqref{eq:joint41-S} into
\eqref{eq:joint41-residual}, using \eqref{eq:joint41-Rbound}, and
adding the state and apparatus expectation errors just derived.
For the second, the ideal expectation is $-m$ and
$\|Y_1Y_2\|=1$. Trace duality gives $2d_\rho$, while the measurement
replacement contributes $e_Y$.
\end{proof}

Independent calibration supplies bounds on $d_\rho,e_j,a_x,b_y$;
target outcomes must not be used to enlarge them until the residual
passes. Their statistical confidence statements require a common
error budget. If separate confidence events fail with probabilities
$\alpha_i$, a union bound gives joint coverage at least
$1-\sum_i\alpha_i$, without requiring independence.

The relation also distinguishes a concrete kinetic alternative.
Adding equal-rate exchange between the two anti-aligned configurations
preserves the Gibbs ground and $\Omega_s$, while shifting $\Omega_a$
by a frequency $\delta\ge0$. Then
\begin{equation}\label{eq:joint41-exchange}
 R_\delta=\frac{2\Gamma m+\delta}{2\Gamma+\delta},\qquad
 \mathcal R_{B,\delta}
 =-\frac{\widehat m\,\delta(1-m)}{2\Gamma+\delta}.
\end{equation}
The filtering probability and the coherent ground correlations stay
unchanged. Detectability requires this residual to exceed the specified
systematic tolerance and statistical uncertainty. The measurement
discriminates two kinetic realizations; standard quantum mechanics
with the respective Hamiltonians gives the same alternatives.

\subsection{Herald calibration and the effect of conditioning}
\label{subsec:joint41-herald}

An observed herald is not automatically a successful ideal filter.
Let its independently calibrated sensitivity be $\eta$ and its
false-positive probability be $d_h$, with $\eta>d_h$. In the elementary
binary observation model,
\begin{equation}\label{eq:joint41-herald}
 P_h=d_h+(\eta-d_h)q,\qquad
 q_{\rm corr}=\frac{P_h-d_h}{\eta-d_h}.
\end{equation}
The factor $\eta-d_h$ determines how measurement error is amplified
by correction. The herald must be recorded before the later Bell
settings and outcomes. Background-dependent or setting-dependent
eligibility requires a fuller instrument model.

On $0\le u\le m_{\max}<1$, the derivative of
\eqref{eq:joint41-q} satisfies
\[
 \left|\frac{\partial q_f(u,\widehat m)}{\partial u}\right|
 =\frac{(1-r_f^2)u}{2\sqrt{1-u^2}}
 \le L_f:=\frac{(1-r_f^2)m_{\max}}{2\sqrt{1-m_{\max}^2}}.
\]
If both $m$ and $\widetilde R$ lie in this interval, an ideal physical
filter on a state at trace distance at most $d_\rho$ satisfies
\begin{equation}\label{eq:joint41-yield-bound}
 |q-q_f(\widetilde R,\widehat m)|\le d_\rho+L_f\eta_R.
\end{equation}
An independently bounded error of the filter effect contributes its
operator norm to the right-hand side. A corrected herald error
$e_h$ contributes $e_h/(\eta-d_h)$ when the calibrated sensitivity
and false-positive rate are exact; their own uncertainties must
also be propagated through \eqref{eq:joint41-herald}.
The state term is $d_\rho$, because a success effect lies between zero
and the identity. An arbitrary norm-one observable would instead
give the less sharp $2d_\rho$ bound.

Conditioning can magnify a small preparation error. For a fixed
trace-nonincreasing completely positive success map $\mathcal K$,
put $\sigma=\mathcal K(\rho)$, $\tau=\mathcal K(\rho_0)$ and
$p=\operatorname{Tr}\sigma$, $q=\operatorname{Tr}\tau$.
If $p,q>0$, then
\begin{equation}\label{eq:joint41-postselect}
 D(\sigma/p,\tau/q)\le\frac{D(\rho,\rho_0)}p.
\end{equation}
To prove this, complete the map with a failure branch and retain its
classical flag. Trace-norm contraction gives
$\|\sigma-\tau\|_1+|p-q|\le2D(\rho,\rho_0)$.
Adding and subtracting $\tau/p$ gives
\[
 \|\sigma/p-\tau/q\|_1
 \le\frac{\|\sigma-\tau\|_1+|p-q|}p,
\]
which proves \eqref{eq:joint41-postselect}.
For a matched ideal filter, $\tau/q$ is the singlet. Its Bell error
after filtering can therefore be bounded using $d_\rho/p$.
Near zero success probability this guarantee becomes weak, even if
the unconditioned state error is small. This is why a preparation
rate and a successful-state correlation are separate measurements.

\subsection{A controlled Gaussian phase branch}
\label{subsec:joint41-noise}

Public spin-qubit records permit a different test: whether the same
noise description transfers between two independently recorded Bell
coherence measurements \cite{Boter2020,BoterData2020}.
Its stochastic variable represents environmental shifts of the
single-qubit resonance frequencies, expressed in hertz.
It is not the excitation ratio $R$ of \eqref{eq:joint41-gaps}.

For a specific finite stochastic branch, let
\begin{equation}\label{eq:joint41-OU}
 d\xi=-\tau_c^{-1}\xi\,dt+
          \sqrt{2\Sigma/\tau_c}\,dW_t,\qquad \Sigma>0,\quad\tau_c>0.
\end{equation}
Its generator is
$\mathcal L_\xi f=-\tau_c^{-1}\xi\cdot\nabla f+
\tau_c^{-1}\Sigma:\nabla^2f$. The explicit solution is
\[
 \xi_t=e^{-t/\tau_c}\xi_0+
 \sqrt{2\Sigma/\tau_c}\int_0^t e^{-(t-u)/\tau_c}\,dW_u.
\]
The invariant probability is $N(0,\Sigma)$: if $\xi_0$ has that law,
the covariance at time $t$ is
$e^{-2t/\tau_c}\Sigma+(1-e^{-2t/\tau_c})\Sigma=\Sigma$.
For any deterministic initial condition, the mean decays to zero and
the covariance tends to $\Sigma$. Uniqueness among invariant
probabilities follows from characteristic functions:
invariance at time $t$ gives
\[
 \varphi(k)=
 \varphi(e^{-t/\tau_c}k)
 \exp[-\tfrac12(1-e^{-2t/\tau_c})k^T\Sigma k],
\]
and letting $t$ tend to infinity gives the Gaussian characteristic
function. This proves existence, uniqueness and convergence for this
declared environmental branch.
It does not prove uniqueness for an unrestricted quantum-field state.

Assume a matched quantum coupling
$H_z(t)/\hbar=\pi\sum_i(\nu_i+\xi_i(t))Z_i$ and local quantum
preparation and readout. For each path this is unitary evolution;
averaging paths gives a completely positive, trace-preserving random
unitary channel. In stationarity,
$\operatorname{Cov}(\xi_t,\xi_0)=e^{-|t|/\tau_c}\Sigma$.
Put $u_\pm=(1,\pm1)^T$ and
$\sigma_\pm^2=u_\pm^T\Sigma u_\pm$. The corresponding Bell
coherence envelope is exactly
\begin{equation}\label{eq:joint41-OU-envelope}
 W_\pm(t)=
 \exp\left\{-4\pi^2\sigma_\pm^2
 [\tau_ct-\tau_c^2(1-e^{-t/\tau_c})]\right\}.
\end{equation}
Indeed, the accumulated frequency integral has variance
$2\sigma_\pm^2[\tau_ct-\tau_c^2(1-e^{-t/\tau_c})]$,
and the Gaussian characteristic function of its $2\pi$ phase yields
\eqref{eq:joint41-OU-envelope}.

The quasi-static approximation follows with a controlled error.
Writing the bracket as
$\int_0^t(t-u)e^{-u/\tau_c}\,du$ gives
\[
 0\le\frac{t^2}2-
 [\tau_ct-\tau_c^2(1-e^{-t/\tau_c})]
 \le\frac{t^3}{6\tau_c}.
\]
Consequently
$W_\pm(t)\to\exp[-2\pi^2\sigma_\pm^2t^2]$ as $\tau_c\to\infty$
for fixed $t$. The error in the logarithmic envelope is at most
$2\pi^2\sigma_\pm^2t^3/(3\tau_c)$.
The colored-noise branch and its limit use specified environmental
couplings and quantum measurement structure. They are conventional
physical ingredients within a conditional stochastic realization.
The environmental Ornstein--Uhlenbeck process is reversible at
stationarity. Its existence does not establish a positive steady
thermodynamic entropy production. Echo reversal of accumulated
quasi-static phase is also compatible with this model.

Write $\Sigma_{11}=\sigma_1^2$, $\Sigma_{22}=\sigma_2^2$ and
$\Sigma_{12}=\rho_c\sigma_1\sigma_2$. In the Gaussian limit, inverse
squared coherence times obey
\begin{equation}\label{eq:joint41-rate-identities}
 \begin{gathered}
 A_+:=T_\Phi^{-2}
       =2\pi^2(\sigma_1^2+\sigma_2^2+2\rho_c\sigma_1\sigma_2), \\
 A_-:=T_\Psi^{-2}
       =2\pi^2(\sigma_1^2+\sigma_2^2-2\rho_c\sigma_1\sigma_2), \quad A_++A_-=2(T_1^{-2}+T_2^{-2}).
\end{gathered}
\end{equation}
The last identity is independent of the cross-correlation coefficient.
Changing only $\rho_c$ cannot repair a failure of this sum.
Moreover
\begin{equation}\label{eq:joint41-rhomin}
 \rho_c=\frac{A_+-A_-}{8\pi^2\sigma_1\sigma_2},\qquad
 \rho_c\ge\frac{A_+-A_-}{A_++A_-}
 \quad\text{if }A_+\ge A_-.
\end{equation}
The inequality follows from
$2\sigma_1\sigma_2\le\sigma_1^2+\sigma_2^2$.
Two Bell coherence times determine the noise sum and cross covariance,
but not the two individual variances. An independently measured
single-qubit noise amplitude is therefore a substantive extra test.

The sum constraint has a stronger form that does not require a
quasi-static approximation. For jointly Gaussian accumulated phases
$\phi_i$ with any finite covariance, remove deterministic carrier
phases and define the positive envelopes
$W_i=\mathbb E e^{-i(\phi_i-\mathbb E\phi_i)}$ and
$W_\pm=\mathbb E e^{-i[(\phi_1-\mathbb E\phi_1)
\pm(\phi_2-\mathbb E\phi_2)]}$.
The Gaussian characteristic function gives
\begin{equation}\label{eq:joint41-envelope-identity}
 W_+(t)W_-(t)=[W_1(t)W_2(t)]^2.
\end{equation}
This follows because the cross covariance cancels when
$\operatorname{Var}(\phi_1+\phi_2)$ and
$\operatorname{Var}(\phi_1-\phi_2)$ are added.
The phases must be generated under matched control filters and noise
conditions. A different fit window or a changed bath can change an
extracted Gaussian time without violating this waveform identity.
Thus introducing a finite $\tau_c$ cannot arbitrarily remove a
failure of \eqref{eq:joint41-envelope-identity} for matched waveforms.
Same-session single-qubit envelope measurements would test this
stronger relation; they are not present in the inspected Bell archive.

\subsection{Public measurements and frozen estimation}
\label{subsec:joint41-data}

The silicon experiment of Boter and collaborators
\cite{Boter2020,BoterData2020} measures return probabilities after
preparing parallel and anti-parallel Bell states, allowing their phases
to accumulate, and reversing the preparation circuit.
Its two Ramsey batches are separated by approximately 50 hours.
The first contains five acquisitions of each Bell family.
The second contains three anti-parallel and four parallel acquisitions.
The released arrays include binary single-shot outcomes, sweep values,
and reference settings. Their 17 acquisitions contain
$4\,794\,000$ two-spin readouts over all settings.
The physical fitting window used here contains $4\,080\,000$
readouts: $2\,400\,000$ in calibration and $1\,680\,000$ in the
held-out batch. Reference and excluded setup settings account for
the remainder.

The supporting files for a programmable silicon processor
\cite{Watson2018} were also inspected. They include instrument
normalization and state-tomography methods, but do not establish
preparation of \eqref{eq:joint41-H} with its simultaneous excitation
and filtering measurements. Calibration values from one acquisition
must not be assigned to another without a transfer justification.

For the Ramsey data, four measured outcome proportions
$\widehat p=(p_{00},p_{01},p_{10},p_{11})^T$ are corrected using
the reference-setting rule of the original analysis. For each spin,
let $F_{\downarrow}$ and $F_{\uparrow}$ be the reference-derived
readout fidelities. The forward confusion matrix is
\[
 F_i=
 \begin{pmatrix}
 F_{\downarrow,i}&1-F_{\uparrow,i}\\
 1-F_{\downarrow,i}&F_{\uparrow,i}
 \end{pmatrix},\qquad F=F_1\otimes F_2.
\]
The supplied reference preparation factors $0.985$ and $0.966$
enter the up-state normalization. They remain inputs.
Reference calibration does not by itself separate every preparation
error from a readout error. Matrix inversion is used to extract the
returned-population observable, not to assert positivity of every
corrected empirical state.

As a separate exposed-data diagnostic, the 34 reference-setting
tables have maximum absolute binary correlation $0.03796$.
The largest ratio to its whole-block bootstrap standard error is
$2.54$. These reference checks do not certify product readout,
especially when reference preparation is imperfect.
They are not used to adjust the frozen prediction or its uncertainty.

If $c^T$ is the first row of $F^{-1}$ and there are $n$ readouts
at a sweep point, the corrected estimate and conditional variance are
\begin{equation}\label{eq:joint41-observable-variance}
 \widehat q_{00}=c^T\widehat p,\qquad
 \operatorname{Var}(\widehat q_{00}\mid F)
 =\frac{\sum_jc_j^2p_j-(c^Tp)^2}{n}.
\end{equation}
The formula follows from multinomial covariance
$[\operatorname{diag}(p)-pp^T]/n$.
Reference-setting uncertainty is incorporated by resampling full
acquisition blocks together with their reference measurements.

Each returned-population curve is represented by
\begin{equation}\label{eq:joint41-curve}
 q_{00}(t)=e+v\min(e,1-e)
             e^{-(t/T)^2}\sin(2\pi f t+\phi),
 \quad 0<v<1,\quad0<e<1.
\end{equation}
This parametrization keeps the fitted returned population between
zero and one. Time is expressed in microseconds and $f$ in megahertz.
Here $f$ is the carrier of the controlled Ramsey phase, rather than
an excitation frequency of \eqref{eq:joint41-H}.
The zero-delay point and the setup/reference settings are excluded
according to the published physical fitting window; no outcome-based
event cut is introduced.

Weighted nonlinear least squares uses
\eqref{eq:joint41-observable-variance}. A block bootstrap with
256 replicates resamples the last acquisition axis, retaining all
sweep values and first-axis repetitions within each selected block.
The four curve nuisance quantities $e,v,f,\phi$ are fitted when
extracting the held-out observable $T$.
They do not update its predicted value.
This is therefore a prediction of extracted coherence times,
not a frozen prediction of all raw return counts.
The data split, observation rule, model comparisons and bootstrap
rule were fixed before extracting the target curves.
The original article and its reported averages had already been read;
this is a retrospective archival calculation, not external
preregistration or a new experiment.

Let $v_j$ be the bootstrap variance of calibration acquisition $j$.
For each family $h$, the frozen prediction is its equal-weight
calibration mean $\overline T_h$, with variance
$s_h^2=\sum_{j\in h}v_j/25$.
The common-time comparator uses the mean of all ten calibration
acquisitions. The third model fixes the independent single-qubit
amplitudes at the published values
$T_1=0.97\pm0.02\,\mu{\rm s}$,
$T_2=0.59\pm0.02\,\mu{\rm s}$ and calibrates only
\[
 d_A=\tfrac12(\overline T_\Phi^{-2}-\overline T_\Psi^{-2}).
\]
It predicts
\begin{equation}\label{eq:joint41-independent}
 T_{\Psi,\rm ind}=(s_A-d_A)^{-1/2},\quad
 T_{\Phi,\rm ind}=(s_A+d_A)^{-1/2},\qquad
 s_A=T_1^{-2}+T_2^{-2}.
\end{equation}
No additional noise rescaling or fitted drift variance is introduced.

For the seven target times, put $r=T_{\rm obs}-T_{\rm pred}$.
Prediction covariance includes measurement variances and the common
calibration error shared by every target in a family:
\begin{equation}\label{eq:joint41-Q}
 V_{ij}=\delta_{ij}v_i+s_h^2{\bf1}_{i,j\in h},\qquad
 Q=r^TV^{-1}r.
\end{equation}
The independent-amplitude model also propagates the two published
single-qubit errors by the delta method. Assuming independent
calibration errors, the full Gaussian score is
$Q+\log\det V+7\log(2\pi)$ in fixed microsecond units.
The approximation $Q\sim\chi^2_7$ is diagnostic: nonlinear observable
extraction, temporal drift and unknown cross-acquisition correlations
limit its accuracy. Neither a fitted extra dispersion nor target
deletion is used to improve agreement.

\subsection{The transfer result and its limits}
\label{subsec:joint41-results}

The first batch freezes
$\overline T_\Psi=0.51703\,\mu{\rm s}$ and
$\overline T_\Phi=0.37298\,\mu{\rm s}$.
The calibration covariance lower bound
\eqref{eq:joint41-rhomin} is $0.31544$.
This is a lower bound under the Gaussian model, not a uniquely
identified microscopic noise mechanism.
The common-time prediction is $0.44501\,\mu{\rm s}$.
Keeping the independent single-qubit amplitudes fixed instead
predicts $0.67240\,\mu{\rm s}$ and $0.42036\,\mu{\rm s}$
for the anti-parallel and parallel channels.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Held-out coherence-time estimates and block-bootstrap standard
errors. Each predicted family time was frozen using only the first batch.
All seven acquisitions are retained.}
\label{tab:joint41-times}
\begin{tabular}{llrr}
\toprule
Family&Acquisition&Observed $T$ (ns)&Standard error (ns)\\
\midrule
Anti-parallel&1&534.75&29.85\\
Anti-parallel&2&476.25&33.41\\
Anti-parallel&3&508.02&29.91\\
Parallel&1&333.64&44.85\\
Parallel&2&387.60&39.25\\
Parallel&3&468.68&24.74\\
Parallel&4&423.79&29.68\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Frozen transfer diagnostics for seven extracted times.
Tail probabilities use the stated Gaussian approximation.
The last column includes prediction-covariance normalization.}
\label{tab:joint41-diagnostics}
\begin{tabular}{lrrr}
\toprule
Model&$Q$&Tail probability&Gaussian score\\
\midrule
Separate Bell channels&15.941&0.02566&$-18.078$\\
Common-time comparator&23.221&0.001560&$-11.334$\\
Fixed single-qubit amplitudes&18.389&0.01033&$-13.921$\\
\bottomrule
\end{tabular}
\end{table}

The two-channel prediction improves the Gaussian score by $6.744$
relative to the common-time comparator.
This supports retaining a difference between the two Bell coherence
channels. Absolute agreement remains unfavorable under the declared
uncertainty approximation. In particular, the third parallel
acquisition has a substantial positive residual. Its removal is not
part of the test.
Fixing the independent single-qubit amplitudes also leaves a discrepancy;
changing only the cross covariance cannot enforce the sum identity in
\eqref{eq:joint41-rate-identities}.
The original article already notes a related need to increase its
effective noise amplitudes when matching Bell and single-qubit times.
That adjustment is a different model assumption and cannot be counted
as an independent amplitude prediction.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{coherence_transfer41.pdf}
\caption{Calibration acquisitions and the independent second batch.
Error bars show whole-block bootstrap uncertainties.
The marks in the second panel are frozen predictions from the three
declared models. Fitted target nuisance quantities extract the times;
they do not change the predicted times.}
\label{fig:joint41-transfer}
\end{figure}

Finite-matrix calculations additionally check
\eqref{eq:joint41-H}--\eqref{eq:joint41-yield-bound} on 1000
algebraic state and perturbation cases.
The largest spectral formula discrepancy is
$7.99\times10^{-15}$ in the chosen numerical units, and the stated
inequalities have no positive violation beyond numerical precision.
These calculations supplement the explicit proofs; they are not
laboratory data. They also exhibit strong amplification under
low-probability conditioning, as anticipated by
\eqref{eq:joint41-postselect}.
Across both batches, the independently reconstructed mean times are
$513.02$ ns and $386.51$ ns, consistent with the original rounded
reported values $513$ ns and $387$ ns.
These all-data averages are a reconstruction check and never enter
the frozen calibration.

\subsection{Data coverage and a complete prospective measurement}
\label{subsec:joint41-coverage}

The noise archive contains same-acquisition reference settings and
single-shot Bell coherence records. It does not contain the two
ground-relative excitations of \eqref{eq:joint41-H}, its specified
partially entangled ground, and a complete local-filter trial count
in one matched realization.
The inspected silicon processor archive contains tomography and
calibration material, while an inspected multi-ion correlation
spectroscopy deposit provides resonance and phase-correlation data.
Neither establishes this exact three-channel match.
This statement describes the inspected sources; it is not a proof
that no suitable experiment exists elsewhere.

A complete measurement must first identify the physical Hamiltonian,
its clock scale and excitation parity, and independently bound
state-preparation and apparatus errors.
It then determines $\widehat m,\widehat\Omega_s$ from a calibration
sample and fixes $\widehat\Gamma$, all Bell settings, the filter and
the observation model.
A disjoint target sample measures $\Omega_a$, the four Bell
correlations, $\langle Y_1Y_2\rangle$ and both filter outcomes.
Reference calibrations may be taken during the target run only under
the previously fixed procedure; target outcomes cannot reselect the
physics or its tolerance.

The residuals \eqref{eq:joint41-residual} and
\eqref{eq:joint41-yield-bound} retain their shared calibration
covariance. Their joint statistic must include that covariance rather
than multiplying three nominally independent agreement probabilities.
Comparison with the exchange alternative
\eqref{eq:joint41-exchange}, and with specified preparation and
detector alternatives, tests the particular kinetic relation.
Recovering the same formulas from an engineered transverse-Ising
Hamiltonian is a test of the matched realization. Establishing its
origin in a universal mother dynamics still requires a derived
physical projection and independently constrained couplings.
The public coherence calculation supplies a completed conditional
transfer test and a measured limitation of a simple noise description.
The exact spectral--Bell--filter relation remains an unmeasured
joint prediction in the inspected records.

\ifdefined\EchoResponseStandalone\else
\section{Frequency-dependent phase noise and transfer between control sequences}
\fi
\label{app:echo42}

\subsection{Gaussian phases and the restriction imposed by one temporal kernel}
\label{subsec:echo42-kernel}

Two Bell coherences sample different combinations of the same local
frequency fluctuations. A parallel coherence samples their sum, whereas
an anti-parallel coherence samples their difference. A control pulse can
reverse the sign with which a fluctuation contributes to accumulated
phase. It therefore changes the temporal part of the measurement,
without changing the sum or difference that identifies the Bell family.
This distinction makes a transfer between Ramsey and echo sequences
a useful test of the environmental model \cite{Boter2020,BoterData2020}.

Let $\xi=(\xi_1,\xi_2)^T$ be a centered stationary Gaussian frequency
process, measured in cycles per unit physical time, with covariance
$C(u)=\mathbb E[\xi(s+u)\xi(s)^T]$. The tensor factors, physical clock,
spin observables, prepared quantum state and trace probability rule
are specified inputs. For the same real control function $y$ on both
spins, put
\begin{equation}\label{eq:echo42-phase}
 \phi_y=2\pi\int_0^t y(s)\xi(s)\,ds,\qquad
 K_y=4\pi^2\int_0^t\int_0^t y(s)y(u)C(s-u)\,ds\,du.
\end{equation}
The matrix $K_y$ is a covariance and is therefore positive semidefinite,
even if $y$ changes sign. Write $v_+=(1,1)^T$ and $v_-=(1,-1)^T$.
The centered coherence envelopes are
\begin{equation}\label{eq:echo42-envelope}
 W_\pm^y=\mathbb E\exp(i v_\pm^T\phi_y)
       =\exp\left(-\tfrac12v_\pm^TK_yv_\pm\right).
\end{equation}
The last equality is the characteristic function of a centered Gaussian
vector. It concerns the magnitude of a coherence after removing its
deterministic carrier phase.

\begin{proposition}[Restriction of a separable temporal covariance]
\label{prop:echo42-separable}
Suppose $C(u)=\Sigma k(u)$, with a fixed covariance matrix $\Sigma$ and
a scalar kernel that defines the specified stationary process. If
$v_-^T\Sigma v_->0$, then every matched control obeys
\begin{equation}\label{eq:echo42-separable}
 -\log W_+^y=r(-\log W_-^y),\qquad
 r=\frac{v_+^T\Sigma v_+}{v_-^T\Sigma v_-}.
\end{equation}
Changing the scalar memory kernel alone cannot change this ratio.
\end{proposition}
\begin{proof}
Substituting the covariance into \eqref{eq:echo42-phase} gives
$K_y=a_y\Sigma$, where
\[
 a_y=4\pi^2\int_0^t\int_0^t
          y(s)y(u)k(s-u)\,ds\,du\ge0.
\]
Taking logarithms in \eqref{eq:echo42-envelope} cancels $a_y$.
The equality includes controls for which $a_y=0$, when both sides vanish.
\end{proof}

If Ramsey envelopes are Gaussian, $W_\pm^R=\exp[-(t/T_\pm^R)^2]$,
then $r=(T_-^R/T_+^R)^2$. If echo envelopes are exponential,
\eqref{eq:echo42-separable} requires
\begin{equation}\label{eq:echo42-time-ratio}
 T_+^E=T_-^E/r.
\end{equation}
The inference from fitted times assumes that these envelope forms and
matched controls describe the measurement. The exact claim is the
waveform identity \eqref{eq:echo42-separable}; fitted times are a more
restricted observable.

There is a second restriction that survives arbitrary temporal memory.
For the matched local envelopes $W_i^y=\exp[-(K_y)_{ii}/2]$,
\begin{equation}\label{eq:echo42-gaussian-identity}
 W_+^yW_-^y=(W_1^yW_2^y)^2.
\end{equation}
Indeed, the sum of the two quadratic forms in
\eqref{eq:echo42-envelope} is $2\operatorname{tr}K_y$.
An additional jointly Gaussian component can relax temporal separability,
but cannot remove \eqref{eq:echo42-gaussian-identity} for the same
unconditional Gaussian law. In particular, changing only cross covariance
does not repair a failed local--Bell sum within that law. An acquisition
mixture of different conditional Gaussian laws need not remain Gaussian;
the unconditional identity is then not applicable without a new derivation.

\subsection{A constructive slow and fast phase-noise branch}
\label{subsec:echo42-twoscale}

A simple model that permits different spatial correlations at different
time scales has two independent ingredients. A slow Gaussian frequency
process follows
\begin{equation}\label{eq:echo42-ou}
 d\xi=-\xi\,dt/\tau_s+\sqrt{2\Sigma_s/\tau_s}\,dW_t,
 \qquad \tau_s>0,\quad\Sigma_s>0.
\end{equation}
Independent fast phase increments obey
$d\phi_i^{\rm f}=\sqrt{2d_i}\,dB_i$, with $d_i>0$.
The Brownian motions $B_1,B_2$ and $W$ are independent.
Set $\gamma=d_1+d_2$ and
$\sigma_{\pm,s}^2=v_\pm^T\Sigma_s v_\pm$.
In the toggling frame of ideal instantaneous pulses, the complete
envelopes are
\begin{align}
 W_\pm^R(t)&=\exp[-4\pi^2\sigma_{\pm,s}^2G_R(t)-\gamma t],
 \label{eq:echo42-ramsey}\\
 W_\pm^E(t)&=\exp[-4\pi^2\sigma_{\pm,s}^2G_E(t)-\gamma t],
 \label{eq:echo42-echo}\\
 G_R(t)&=\tau_s t-\tau_s^2(1-e^{-t/\tau_s}),\nonumber\\
 G_E(t)&=\tau_s t-\tau_s^2
       (3-4e^{-t/(2\tau_s)}+e^{-t/\tau_s}).\nonumber
\end{align}
Ramsey uses $y=1$. Hahn echo uses $y=1$ in the first half and $y=-1$
in the second. To calculate $G_E$, the two same-half integrals contribute
$2[\tau_s t-2\tau_s^2(1-e^{-t/(2\tau_s)})]$ to the full
double integral. The two opposite-half integrals subtract
$2\tau_s^2(1-e^{-t/(2\tau_s)})^2$. Dividing their difference
by two gives the stated expression. Fast independent increments give
the same $\gamma t$ in both Bell families, because $y^2=1$ almost
everywhere and each coefficient in $v_\pm$ has squared magnitude one.

\begin{proposition}[Controlled echo cancellation]
\label{prop:echo42-bound}
For the specified stationary branch and $t\ge0$,
\begin{equation}\label{eq:echo42-cubic}
 0\le G_E(t)\le\frac{t^3}{12\tau_s},\qquad
 \left|\log W_\pm^E(t)+\gamma t\right|
 \le\frac{\pi^2\sigma_{\pm,s}^2t^3}{3\tau_s}.
\end{equation}
Moreover,
\begin{equation}\label{eq:echo42-crossbound}
 \left|\log\frac{W_+^E(t)}{W_-^E(t)}\right|
 \le\frac{\pi^2|\sigma_{+,s}^2-\sigma_{-,s}^2|t^3}{3\tau_s}.
\end{equation}
Consequently, with $\Sigma_s$ and $d_i$ fixed, both echo envelopes
converge uniformly on every bounded time interval to $e^{-\gamma t}$
as $\tau_s\to\infty$.
\end{proposition}
\begin{proof}
Direct differentiation yields
$G_E'(t)=\tau_s(1-e^{-t/(2\tau_s)})^2$ and $G_E(0)=0$.
The inequality $0\le1-e^{-x}\le x$ gives
$0\le G_E'(t)\le t^2/(4\tau_s)$.
Integration proves the first bound. Substitution into
\eqref{eq:echo42-echo} proves the logarithmic bounds. Finally,
$|W_\pm^E-e^{-\gamma t}|\le
4\pi^2\sigma_{\pm,s}^2G_E$, since $1-e^{-z}\le z$ for $z\ge0$.
The right-hand side is uniformly bounded by its value at the end
of any fixed time interval and tends to zero.
\end{proof}

The slow process is effectively static during a sufficiently short
Ramsey evolution: $G_R(t)=t^2/2+O(t^3/\tau_s)$.
It can therefore produce unequal Ramsey envelopes while ideal echo
removes its leading contribution. This is a physical assumption about
two noise time scales, with a quantitative approximation error.
It is not a selection of $\Sigma_s$, $\tau_s$ or $d_i$ by the mother
model. A finite-error application of \eqref{eq:echo42-cubic} requires
independent bounds on these quantities; the equal-echo-time comparison
below tests the limiting restriction, without asserting that such
bounds were measured.

For a phase path, the spin propagator is a tensor product of local
unitaries. Its average defines
\[
 \mathcal E_t(\rho)=\mathbb E[U_1\otimes U_2\,\rho\,
                         U_1^\dagger\otimes U_2^\dagger].
\]
This map is completely positive and trace preserving. Taking a partial
trace removes $U_2$ and leaves a local mixture of $U_1$ conjugations;
a remote choice cannot change this marginal when the local coupling
and preparation are fixed. A convex mixture of product unitaries also
maps every separable input state to a separable state. Thus the
classical noise does not prepare the Bell state whose subsequent
dephasing is being measured.

\subsection{Existence, uniqueness and convergence of the specified bath}
\label{subsec:echo42-invariant}

The bath can be represented as an autonomous finite-dimensional
diffusion by retaining the phase variables modulo $2\pi$:
\begin{equation}\label{eq:echo42-bath}
 d\Phi=2\pi\xi\,dt+\sqrt{2D}\,dB_t\pmod{2\pi},
 \qquad D=\operatorname{diag}(d_1,d_2).
\end{equation}
This representation distinguishes a stationary noise environment
from a prepared spin state.

\begin{proposition}[Unique invariant bath and two convergence statements]
\label{prop:echo42-ergodic}
Under $\Sigma_s>0$, $\tau_s>0$ and $d_1,d_2>0$, the joint diffusion
\eqref{eq:echo42-ou}--\eqref{eq:echo42-bath} on
$\mathbb R^2\times\mathbb T^2$ is nonexplosive and has the unique
invariant probability
\begin{equation}\label{eq:echo42-pi}
 \pi_b(d\xi,d\Phi)=N(0,\Sigma_s)(d\xi)
                     \frac{d\Phi_1\,d\Phi_2}{(2\pi)^2}.
\end{equation}
Its law converges weakly to $\pi_b$ from every initial probability.
For an initial relative density $g_0\in L^2(\pi_b)$,
\begin{equation}\label{eq:echo42-l2}
 \|g_t-1\|_{L^2(\pi_b)}
 \le e^{-\lambda_b t}\|g_0-1\|_{L^2(\pi_b)},\qquad
 \lambda_b=\min\{\tau_s^{-1},d_1,d_2\}.
\end{equation}
\end{proposition}
\begin{proof}
The explicit solution of the linear frequency equation is
\[
 \xi_t=e^{-t/\tau_s}\xi_0+
 \sqrt{2\Sigma_s/\tau_s}
 \int_0^t e^{-(t-u)/\tau_s}\,dW_u.
\]
The stochastic integral has covariance
$(1-e^{-2t/\tau_s})\Sigma_s$. Together with the time integral in
\eqref{eq:echo42-bath}, it defines finite paths at every finite time.
Thus there is no explosion.

A stationary Gaussian initial frequency remains stationary.
An independent uniform initial phase remains uniform and independent
of the entire frequency path after addition of any path-dependent
translation and independent Brownian increments. This proves invariance
of \eqref{eq:echo42-pi}.

For uniqueness and weak convergence, let $u\in\mathbb R^2$ and
$k\in\mathbb Z^2$. Independence of $B$ gives
\begin{align*}
 &\mathbb E e^{i u^T\xi_t+i k^T\Phi_t}\\
 &\quad=e^{-t k^TDk}\,
 \mathbb E\exp\left(iu^T\xi_t+ik^T\Phi_0
                  +2\pi i k^T\int_0^t\xi_s\,ds\right).
\end{align*}
For $k\ne0$, its absolute value is bounded by
$e^{-t k^TDk}\to0$. For $k=0$, the explicit frequency solution and
bounded convergence give the limit
$e^{-u^T\Sigma_su/2}$ for every initial law.
The frequency marginals are tight as $t\to\infty$ and the torus is
compact. Every subsequential limit is therefore determined by these
mixed Fourier transforms and equals \eqref{eq:echo42-pi}.
An invariant initial probability must equal this limit, proving uniqueness.

The generator on smooth functions is
\[
 \mathcal G_b=\tau_s^{-1}
  (\Sigma_s:\nabla_\xi^2-\xi\cdot\nabla_\xi)
  +2\pi\xi\cdot\nabla_\Phi
  +\sum_i d_i\partial_{\Phi_i}^2.
\]
The phase transport term is skew-adjoint in $L^2(\pi_b)$.
Integration by parts for the relative-density equation gives
\begin{align*}
 \frac{d}{dt}\|g_t-1\|_2^2
 =-2\int\left[\tau_s^{-1}
  (\nabla_\xi g_t)^T\Sigma_s\nabla_\xi g_t
  +\sum_i d_i|\partial_{\Phi_i}g_t|^2\right]d\pi_b.
\end{align*}
The Gaussian Poincar\'e inequality with covariance $\Sigma_s$ and
the Poincar\'e inequality on the $2\pi$-periodic torus tensorize to
bound $\|g_t-1\|_2^2$ by the same integral with all three coefficients
replaced by one. Gronwall's inequality proves \eqref{eq:echo42-l2}.
The argument extends from smooth densities by the closed Dirichlet
form and semigroup approximation.
\end{proof}

This theorem fixes the bath parameters before proving uniqueness.
It does not choose those parameters. It also does not imply a unique
quantum equilibrium: the dephasing channel preserves all computational
basis populations, and every diagonal spin density matrix is fixed.
Existence of a unique stationary bath, uniqueness of a physical coupling
and uniqueness of a quantum stationary state are distinct questions.

\subsection{Released counts and the primary frozen comparison}
\label{subsec:echo42-primary}

The released silicon archive contains sixteen echo acquisitions,
four for each of the anti-parallel and parallel Bell families with XX
and XY pulses \cite{Boter2020,BoterData2020}. The two pulse axes both
reverse $Z_i$ in the ideal instantaneous-pulse model; they can change
the fitted carrier phase. The archive provides 4,042,000 spin-pair
readouts over all settings, of which 3,440,000 belong to the declared
eighty-point physical fitting windows. Its sixteen arrays include
reference settings for readout correction. The original article and
its echo summaries were known before this analysis. This is
a retrospective archival comparison.

The previously declared product-confusion correction is applied to
each acquisition, with the supplied up-reference preparation factors
0.985 and 0.966. For the first row $c^T$ of the inverse confusion
matrix and empirical four-outcome probabilities $p$,
\[
 \widehat q_{00}=c^Tp,\qquad
 \operatorname{Var}(\widehat q_{00}\mid c)
   =\frac{\sum_jc_j^2p_j-(c^Tp)^2}{n}.
\]
The physical fitting window excludes the first delay point, consistently
with the released analysis convention. The extraction curve is
\begin{equation}\label{eq:echo42-curve}
 q_{00}(t)=e+v\min(e,1-e)e^{-t/T}
                  \sin(2\pi f t+\varphi),
 \quad 0<e<1,\quad0<v<1.
\end{equation}
This parameterization keeps the model probability in $[0,1]$.
Whole last-axis acquisition blocks are resampled 256 times, retaining
reference settings, sweep points and first-axis repetitions together.
The physical time predictions are frozen before extracting the twelve
target times. Target visibility, carrier, phase and offset are nuisance
quantities in observable extraction. They do not provide a fully frozen
waveform or a raw-count likelihood prediction.

Four anti-parallel XX acquisitions calibrate
\begin{equation}\label{eq:echo42-cal}
 \widehat T_E=2.04120\ {\rm \mu s},\qquad
 s_E=0.11732\ {\rm \mu s}.
\end{equation}
The equal-weight mean is used, with variance equal to the sum of four
block variances divided by sixteen. The earlier frozen Ramsey
calibration supplies $r=1.92158$, with standard error 0.18072.
The fast-independent-echo branch predicts $T=\widehat T_E$ in
every target. The separable-covariance branch predicts the same time
for anti-parallel XY targets and
$T=\widehat T_E/r=1.06225\ {\rm \mu s}$ for all parallel targets.
Neither prediction is recalibrated on target decay times.

\begin{table}[htbp]
\centering\small
\caption{Target echo times extracted from released spin-pair measurements.
Errors are whole-block standard errors, in microseconds. All twelve
targets enter both model comparisons.}
\label{tab:echo42-targets}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrrr}
\toprule
Target family and pulses & 1 & 2 & 3 & 4\\
\midrule
Anti-parallel XY & $2.378\pm0.413$ & $2.236\pm0.247$
                & $2.003\pm0.185$ & $1.796\pm0.173$\\
Parallel XX & $2.064\pm0.157$ & $2.200\pm0.249$
            & $2.393\pm0.228$ & $1.733\pm0.139$\\
Parallel XY & $2.727\pm0.425$ & $2.032\pm0.163$
            & $1.718\pm0.139$ & $1.496\pm0.094$\\
\bottomrule
\end{tabular}
\end{table}

Let $V_{\rm meas}$ be the diagonal matrix of target block variances.
The fast-model predictive covariance is
$V_f=V_{\rm meas}+s_E^2\mathbf1\mathbf1^T$.
For the separable model, set $a_i=1$ in anti-parallel targets and
$a_i=1/r$ in parallel targets, and $b_i=0$ or
$-\widehat T_E/r^2$, respectively. Its covariance is
\begin{equation}\label{eq:echo42-predictive-cov}
 V_s=V_{\rm meas}+s_E^2aa^T+s_r^2bb^T.
\end{equation}
This retains uncertainty shared by predictions that use the same
calibration. With $z=T_{\rm obs}-T_{\rm pred}$, report
\begin{equation}\label{eq:echo42-score}
 Q=z^TV^{-1}z,\qquad
 J=Q+\log\det V+12\log(2\pi),
\end{equation}
using microseconds consistently in all scores.

\begin{table}[htbp]
\centering\small
\caption{Primary frozen time predictions. The tail probabilities use
an approximate $\chi^2_{12}$ reference. Lower $J$ gives the better
Gaussian predictive score in the stated common unit.}
\label{tab:echo42-primary}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrr}
\toprule
Model & $Q$ & Approximate tail & $J$\\
\midrule
Fast independent echo noise & 37.9817 & $1.55\times10^{-4}$ & 23.1177\\
Separable temporal covariance & 71.7690 & $1.49\times10^{-10}$ & 57.3577\\
\bottomrule
\end{tabular}
\end{table}

The fast-noise model improves the full score by 34.2400, yet its
absolute diagnostic remains unfavorable. Thus separating the noise
time scales improves the relative description but does not make one
common echo time adequate for every acquisition. Six central visibility
estimates reach the declared upper bound; the highest bootstrap
upper-bound fraction is 0.9258. Non-Gaussian fitted-observable errors,
unrecorded between-acquisition dependence and preparation uncertainty
limit the tail-probability approximation. No additional drift variance
is fitted to improve either primary result.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{echo_transfer42.pdf}
\caption{Frozen physical time predictions and all twelve target
measurements. The shaded group supplies the four calibration times.
The right panel illustrates one target curve using target-extracted
carrier and visibility nuisance quantities; it is not a frozen
raw-count waveform prediction.}
\label{fig:echo42-primary}
\end{figure}

\subsection{A duration-conditioned development analysis}
\label{subsec:echo42-secondary}

The original acquisitions have four averaging-duration classes,
approximately 47, 66, 100 and 148 minutes. The primary comparison
ignores variation between these classes. After its target outcomes
were known, a secondary model was formulated: use the corresponding
anti-parallel XX time as calibration for each duration class.
This is a post-exposure development analysis. The acquisition classes
do not establish simultaneous measurements, equal bath realizations
or a causal law relating averaging duration to dephasing rate.

The four registered calibration values are
\begin{equation}\label{eq:echo42-duration-cal}
 \widehat t=(2.12687,\ 2.25623,\ 2.03848,\ 1.74324)^T
                 \ {\rm \mu s}.
\end{equation}
They are measured environment-specific inputs. No target time
is used to determine them. For the twelve targets, let
$A_{ij}=1$ if target $i$ belongs to duration class $j$, and zero
otherwise. Each row of $A$ has exactly one nonzero entry.
The fast-noise prediction and covariance become
\begin{equation}\label{eq:echo42-duration}
 T_f=A\widehat t,\qquad
 V_f=V_{\rm meas}+A\operatorname{diag}(s_j^2)A^T.
\end{equation}
The competing separable model uses exactly the same four calibration
inputs, with the parallel times divided by the frozen Ramsey ratio.
Its calibration Jacobian with respect to $\widehat t$ is
$\operatorname{diag}(a)A$, and its ratio derivative is
$b_i=-(A\widehat t)_i/r^2$ in parallel targets and zero otherwise.
This specifies its covariance without adding a target-fitted variance.

\begin{table}[htbp]
\centering\small
\caption{Post-exposure duration-conditioned comparison. The target
set is unchanged, but this model choice was made after seeing primary
results and is not an independent confirmation.}
\label{tab:echo42-secondary}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrr}
\toprule
Model & $Q$ & Approximate tail & $J$\\
\midrule
Duration-conditioned fast noise & 13.9344 & 0.3049 & 3.8248\\
Duration-conditioned separable noise & 59.6138 & $2.65\times10^{-8}$ & 48.1793\\
\bottomrule
\end{tabular}
\end{table}

The fast model's score improves by 44.3545 relative to the equally
conditioned separable model. A centered marginal block-bootstrap
null calculation, with 20,000 draws and shared calibration errors,
gives a tail probability of 0.2874 with Monte Carlo standard error
0.0032. It checks sensitivity to the normal approximation; it does
not correct model selection after exposure or unknown cross-run
dependence. The result is compatible with a common fast-noise
sensitivity within the registered duration classes under the stated
error approximation. It does not certify the noise time scales
or establish duration as the physical cause of heterogeneity.

\begin{figure}[htbp]
\centering
\includegraphics[width=.92\linewidth]{echo_duration_development42.pdf}
\caption{Secondary duration-conditioned predictions. Each green line
and band use one anti-parallel XX calibration and its block error;
blue points are anti-parallel XY, parallel XX and parallel XY targets.
Dashed lines show the separable-covariance parallel prediction.}
\label{fig:echo42-secondary}
\end{figure}

The pooled reconstructions, using all sixteen acquisitions only as
a descriptive check, are $2.072\pm0.090\ {\rm \mu s}$ for the
anti-parallel family and $2.045\pm0.078\ {\rm \mu s}$ for the
parallel family. They are close to the article's reported
$2.03\pm0.09$ and $1.98\pm0.09\ {\rm \mu s}$.
The present probability constraints and whole-block uncertainty
method differ from the original extraction, so exact numerical
agreement is not assumed. These pooled values do not enter either
prediction calibration.

\subsection{What the comparison establishes and what a new test requires}
\label{subsec:echo42-next}

The calculations show why one spatial covariance multiplied by one
temporal kernel is a substantive restriction. A classical two-scale
Gaussian bath can relax it while retaining completely positive spin
evolution, the local--Bell waveform identity and a unique invariant
bath law. The archival comparison favors this relaxation. The
duration-conditioned analysis is a development description: its absolute
agreement depends on how dependence between acquisition blocks is treated.
Neither regrouping acquisitions nor propagating their instrument errors
establishes independent predictive agreement. The primary discrepancy is
retained.

The construction does not repair the earlier mismatch between Bell
and separately measured single-qubit amplitudes. It does not identify
a unique physical mother coupling or measure the distinct ground
excitation--Bell--filter-yield relation. Conventional quantum dynamics
with the same Hamiltonian and noise assumptions makes the same
predictions. Physical discriminating power of a distinctive mother-model
constraint therefore requires an additional matched measurement.

For a prospective noise test, fix the control pulses, analysis window,
duration classes, readout-reference model, preparation-error bounds
and dependence assumptions before exposing new outcomes. Independently
calibrate the bath rates and slow-memory bounds in each registered
environment. Freeze them and measure both local envelopes and both
Bell envelopes in interleaved, matched runs. Test
\eqref{eq:echo42-gaussian-identity} at the waveform level, together
with \eqref{eq:echo42-cubic} and the uncertainty propagated from the
instrument references. Data from a different device cannot supply
the missing calibration numerically. A failure must remain visible;
changing the bath after seeing it creates another development model.

\clearpage

\section{Cosmological fate: local equilibration and global non-extinction}
\label{sec:cosmological-fate}

The equilibrium construction developed above is a statement about a probability
law on a declared state space.  It does not, by itself, determine the scale
factor of an expanding universe or its asymptotic thermodynamic fate.  This
section makes the missing cosmological interface explicit.  In particular, it
distinguishes three notions that are often conflated: equilibration in a
bounded laboratory region, disappearance of usable free energy in every
bounded region, and extinction of all macroscopic free-energy density in an
infinite or expanding universe.  The distinction is essential for the claim
that local systems may approach equilibrium while the global universe need
not become thermodynamically empty.

\subsection{Operational definitions and order of limits}
\label{subsec:cosmology-definitions}

Let \(t\) denote cosmological proper time in a chosen FLRW chart and let
\(t_{\rm s}\) denote the stochastic parameter used by the finite-regulator
construction.  No identification \(t=t_{\rm s}\) is made here.  A physical
clock calibration is an additional map, as required in
Section~\ref{sec:equilibrium}; in a relativistic realization it must agree
with the proper-time relation
\(d\tau^2=-g_{\mu\nu}dx^\mu dx^\nu\) (with \(c=1\)).

For a bounded comoving region \(R\) with physical volume
\(V_R(t)=a(t)^3V_R(0)\), write \(\mathcal F_R(t)\) for its nonequilibrium
available free energy relative to the selected local equilibrium reference.
The reference subtracts the equilibrium vacuum contribution.  Thus a constant
cosmological vacuum density is not counted as usable free energy.  A convenient
definition is
\begin{equation}
\label{eq:cosm-local-free-energy}
\mathcal F_R(t)=\int_{R(t)}\!
\bigl[\rho-Ts-\sum_j\mu_j n_j\bigr]_{\rm av}\,dV,
\qquad \mathcal F_R(t)\geq 0,
\end{equation}
where the subscript \({\rm av}\) means that the equilibrium reference has
been subtracted and that the same coarse-graining convention is used at all
times.  We call \(R\) locally equilibrated if
\begin{equation}
\label{eq:cosm-local-equilibrium}
\mathcal F_R(t)\longrightarrow0,\qquad
\int_{R(t)}\!\sigma(x,t)\,dV\longrightarrow0
\quad (t\to\infty),
\end{equation}
where \(\sigma\geq0\) is the physical entropy-production density after
reservoir and boundary terms have been included.  Equation
\eqref{eq:cosm-local-equilibrium} does not state that microscopic motion
ceases; an invariant Gibbs law generally has nonzero fluctuations.

For an increasing family of comoving regions \(R_L\), define the spatially
averaged available free-energy density by
\begin{equation}
\label{eq:cosm-global-density}
\overline f_L(t)=\frac{1}{V_{R_L}(t)}\mathcal F_{R_L}(t).
\end{equation}
The global heat-death statement is an assertion about a specified order of
limits.  One infinite-volume-first version is
\(
\lim_{t\to\infty}\lim_{L\to\infty}\overline f_L(t)=0
\), whereas an infinite-volume or expanding-universe non-extinction statement
requires a positive lower limit or a nonvanishing limsup in the same declared
observable.  The limits \(t\to\infty\) and \(L\to\infty\) need not commute.
Consequently, local equilibration alone neither proves nor disproves global
heat death.

\subsection{The cosmological interface of the master model}
\label{subsec:cosmological-interface}

Take the homogeneous and isotropic ansatz
\begin{equation}
\label{eq:cosm-flrw}
ds^2=-N(t)^2dt^2+a(t)^2\gamma_{ij}dx^idx^j,
\qquad {}^{(3)}R[\gamma]=6k,\quad k\in\{-1,0,1\}.
\end{equation}
The lapse \(N\) is retained until the field equation has been varied.
To identify the source without counting the gravitational term twice, split
the selected effective master action before variation:
\begin{equation}\label{eq:cosm-effective-action-split}
 \mathcal S_{\rm M}^{\rm eff}
  =\frac12\int\sqrt{-g}\,M^2(R-2\Lambda_L)\,d^4x
    +\mathcal S_{\rm src}+\mathcal S_{\rm corr},\qquad
 M^2=(8\pi G_{\rm eff})^{-1}>0.
\end{equation}
Here \(\Lambda_L\) is the Lorentzian cosmological constant with dimensions
of inverse length squared. The corresponding vacuum-energy density is
\(\rho_{\rm vac}=M^2\Lambda_L\); on the same continued branch it is the
quantity denoted \(\Lambda_{\mathrm{eff}}\) in
\eqref{eq:einstein_eff}, so \(\Lambda_L=8\pi G_{\rm eff}
\Lambda_{\mathrm{eff}}\). Keeping these quantities distinct is necessary
both in the action and in the Friedmann equation.
All three terms must come from the same matched action and selected state
law. The source action contains the retained matter and other source
fields; the correction action contains the higher-curvature and other
terms whose metric variations are placed in the remainders. If \(M^2\)
or \(\Lambda_L\) depends on scalar fields, vary its covariant
field dependence before imposing homogeneity. The source stress is
\begin{equation}
\label{eq:cosm-stress-definition}
T^{\rm eff}_{\mu\nu}:=-\frac{2}{\sqrt{-g}}
\frac{\delta\mathcal S_{\rm src}}{\delta g^{\mu\nu}},
\qquad
\rho_{\rm eff}=T^{\rm eff}_{\mu\nu}u^\mu u^\nu,
\qquad
p_{\rm eff}=\frac13T^{\rm eff}_{\mu\nu}h^{\mu\nu},
\end{equation}
where \(u^\mu\) is the comoving unit vector and
\(h^{\mu\nu}=g^{\mu\nu}+u^\mu u^\nu\).
Varying the \emph{full} action in this definition would instead include
\(-M^2(G_{\mu\nu}+\Lambda_Lg_{\mu\nu})\) in the putative
source, and that full Euler derivative vanishes on a solution. It therefore
cannot serve as the source in an Einstein equation with that same
gravitational term already on the left.

For a scalar-dependent \(M^2\), the metric variation of
\eqref{eq:cosm-effective-action-split} gives
\begin{align}
 G_{\mu\nu}+\Lambda_Lg_{\mu\nu}
   &=M^{-2}T^{\rm eff}_{\mu\nu}+\Delta_{\mu\nu},
       \label{eq:cosm-metric-source-balance}\\
 \Delta_{\mu\nu}
   &:=-M^{-2}\left[(g_{\mu\nu}\Box-\nabla_\mu\nabla_\nu)M^2
           +\frac{2}{\sqrt{-g}}
                \frac{\delta\mathcal S_{\rm corr}}{\delta g^{\mu\nu}}
                 \right].\nonumber
\end{align}
Here \(M^{-2}\) means \(1/M^2=8\pi G_{\rm eff}\).
With cosmic proper time \(N=1\), put
\(\Delta_{00}=\Delta_{\mu\nu}u^\mu u^\nu\) and
\(\Delta_s=h^{\mu\nu}\Delta_{\mu\nu}/3\). The action-derived remainders are
\begin{equation}\label{eq:cosm-remainder-projections}
 \mathcal R_H=\frac{\Delta_{00}}3,\qquad
 \mathcal R_{\dot H}=-\frac{\Delta_{00}+\Delta_s}{2}.
\end{equation}
Any additional regulator, state-law or coarse-graining residual must be
matched and added to these projections. In particular, if only the
field dependence of \(M^2\) is retained, writing \(z(t)=M^2(t)\) gives
\(\mathcal R_H=-H\dot z/z\) and
\(\mathcal R_{\dot H}=(H\dot z-\ddot z)/(2z)\).
Thus a varying Newton coefficient cannot be inserted while silently
discarding its metric-variation terms. The reduced equations have the form
\begin{align}
H^2&=\frac{8\pi G_{\rm eff}}{3}\rho_{\rm eff}
      -\frac{k}{a^2}+\frac{\Lambda_L}{3}+\mathcal R_H,
      \label{eq:cosm-friedmann}\\
\dot H&=-4\pi G_{\rm eff}(\rho_{\rm eff}+p_{\rm eff})
      +\frac{k}{a^2}+\mathcal R_{\dot H},
      \label{eq:cosm-raychaudhuri}
\end{align}
with \(H=\dot a/a\) after setting \(N=1\).  The Bianchi identity gives the
compatibility equation
\begin{equation}
\label{eq:cosm-continuity}
\dot\rho_{\rm eff}+3H(\rho_{\rm eff}+p_{\rm eff})=Q_{\rm eff},
\end{equation}
where \(Q_{\rm eff}\) is the exchange with the remaining variables.
These equations constrain that exchange. For differentiable coefficients
with \(G_{\rm eff}>0\), differentiating
\eqref{eq:cosm-friedmann} and substituting
\eqref{eq:cosm-raychaudhuri} gives
\begin{equation}\label{eq:cosm-bianchi-compatibility}
 Q_{\rm eff}=-\frac{\dot G_{\rm eff}}{G_{\rm eff}}\rho_{\rm eff}
 -\frac{\dot\Lambda_L}{8\pi G_{\rm eff}}
 +\frac{3}{8\pi G_{\rm eff}}
       (2H\mathcal R_{\dot H}-\dot{\mathcal R}_H).
\end{equation}
No division by \(H\) is used, so the identity also applies at a
turnaround. A separately conserved sector has \(Q_{\rm eff}=0\), which
requires the right side to vanish; the coupling, vacuum term and two
remainders cannot be chosen independently. A cosmological prediction
therefore requires these quantities and their error bounds to be matched
to the same action and state law.

The thermodynamic interface is an entropy balance, not an identification of
entropy with the scale factor:
\begin{equation}
\label{eq:cosm-entropy-balance}
\frac{dS_R}{dt}=\int_{R(t)}\sigma\,dV
 -\int_{\partial R(t)}J_s\cdot n\,dA,
\qquad \sigma\geq0.
\end{equation}
For a globally closed system the boundary flux is absent only after a global
boundary condition has been stated.  In an expanding spacetime, the physical
boundary of an observational region and the causal horizon are distinct, so
one must specify which of them enters \eqref{eq:cosm-entropy-balance}.

\subsection{Conditional local equilibration theorem}
\label{subsec:cosm-local-theorem}

The next result states the physical-clock and dissipation conditions
needed to transfer a finite-regulator entropy estimate to a comoving region.
An invariant probability law alone does not identify relative-entropy loss
with total physical entropy production.

\begin{theorem}[Local asymptotic equilibration]
\label{thm:cosm-local-equilibration}
Fix a bounded comoving region \(R\) and \([t_0,\infty)\). Assume that
the projected Markov evolution has a fixed invariant law \(\pi_R\).
For a fixed \(\theta>0\), let
\(\mathcal F_R(t)=\theta\,\mathrm{KL}(\mu_t\|\pi_R)\) be finite
initially and locally absolutely continuous in physical time. Suppose the
matched energy balance and entropy coercivity estimate are
\[
 \mathcal F_R'(t)=-\mathcal D_R(t),\qquad
 \mathcal D_R(t)\ge\lambda_R\mathcal F_R(t)\ge0
 \quad\text{for almost every }t,\qquad\lambda_R>0.
\]
Boundary and driving terms must be absent or already included in this
balance. Then
\begin{equation}\label{eq:cosm-local-decay}
 \mathcal F_R(t)\le\mathcal F_R(t_0)e^{-\lambda_R(t-t_0)},
 \qquad\int_{t_0}^{\infty}\mathcal D_R(t)\,dt
       \le\mathcal F_R(t_0).
\end{equation}
If, in addition, \(\mathcal D_R\) has a nonnegative uniformly continuous
representative on \([t_0,\infty)\), and the physical entropy-production
rate obeys
\[
 0\le\Sigma_R(t):=\int_{R(t)}\sigma\,dV
       \le C_R\mathcal D_R(t),\qquad 0<C_R<\infty,
\]
then \(\mathcal D_R(t)\to0\), \(\Sigma_R(t)\to0\), and
\eqref{eq:cosm-local-equilibrium} holds.
\end{theorem}
\begin{proof}
The energy balance and coercivity give
\(\mathcal F_R'\le-\lambda_R\mathcal F_R\). Gronwall's inequality
proves the exponential bound. Integration of the balance and
nonnegativity of \(\mathcal F_R\) prove the integral bound.
For the additional conclusion, suppose
\(\mathcal D_R(t_n)\ge\varepsilon>0\) along \(t_n\to\infty\).
Uniform continuity supplies one \(h>0\) such that
\(\mathcal D_R(t)\ge\varepsilon/2\) whenever \(|t-t_n|\le h\).
Choose a subsequence with disjoint intervals of this fixed length.
Their integrals have an infinite sum, contradicting
\eqref{eq:cosm-local-decay}. Thus \(\mathcal D_R\to0\); the stated
comparison then gives \(\Sigma_R\to0\).
\end{proof}

The entropy estimate above may follow from an appropriate logarithmic
Sobolev inequality \cite{Gross1975,BakryGentilLedoux2014}. A Poincar\'e
inequality alone controls a quadratic deviation and does not give this
relative-entropy estimate for arbitrary initial densities. The comparison
with \(\Sigma_R\) is also substantive: an invariant nonequilibrium law
can have zero relative-free-energy loss and positive stationary physical
entropy production. A reversible isothermal realization with correctly
included reservoirs can supply the required comparison.

For example, on a circle of length \(L\), the driven diffusion
\(dX_t=v\,dt+\sqrt{2\kappa}\,dW_t\pmod L\), with
\(\kappa>0\) and constant \(v\ne0\), preserves \(\pi=1/L\).
Starting at \(\pi\) gives \(\mathcal F=\mathcal D=0\), while its
stationary current \(j=v/L\) yields the path entropy rate
\(\int_0^L j^2/(\kappa\pi)\,dx=v^2/\kappa>0\).
Under local detailed balance, the corresponding physical entropy rate is
\(k_Bv^2/\kappa\). Thus even at stationarity the comparison with
\(\mathcal D\) fails for a driven realization; it is not a consequence
of Gibbs invariance \cite{DaCostaPavliotis2023}.

Continuity without uniform continuity does not suffice for the final
limit. For an explicit scalar example on \(t\ge0\), put
\begin{gather*}
 a_n=\tfrac14e^{-2n},\qquad b_n(t)=\max\{1-|t-n|/a_n,0\},\\
 D(t)=e^{-t}+\sum_{n\ge1}b_n(t),\qquad F(t)=\int_t^\infty D(s)\,ds.
\end{gather*}
The sum is locally finite. Each triangular pulse has area \(a_n\),
so \(D\) is continuous and integrable, \(F'=-D\), and \(F\to0\).
For a pulse contributing to the tail, \(t\le n+a_n\le n+1\), hence
\(e^t\int_t^\infty b_n\le e^{1-n}/4\). Summing gives
\(F(t)\le[1+e/(4(e-1))]e^{-t}<2e^{-t}\), and therefore
\(D\ge F/2\). Nevertheless \(D(n)=1+e^{-n}\), so \(D\) does not
tend to zero. Figure~\ref{fig:cosm-limit-counterexamples} displays this
failure of the inference from integrability to a pointwise limit.

The theorem is local.  The constant \(\lambda_R\) may depend on the region,
the expansion history, and the regulator.  A uniform lower bound in \(R\) is
an additional thermodynamic-limit hypothesis and is generally unavailable for
long-wavelength modes.

\subsection{Global non-extinction criterion}
\label{subsec:cosm-global-theorem}

Let \(f_{\rm av}(t)\) denote a homogeneous available free-energy density after
the equilibrium vacuum term has been removed. The entropy balance alone
does not determine this density: the energy balance, temperature,
reference state and mechanical work must also be specified. Suppose that
this thermodynamic matching yields the volume balance
\begin{equation}
\label{eq:cosm-free-energy-balance}
\frac{d}{dt}\bigl(a(t)^3f_{\rm av}(t)\bigr)
=a(t)^3\bigl(q_{\rm av}(t)-\chi_{\rm av}(t)\bigr),
\qquad q_{\rm av},\chi_{\rm av}\geq0,
\end{equation}
where \(q_{\rm av}\) is the positive part of the matched supply, including
transport and work, and \(\chi_{\rm av}\) contains irreversible loss and
any negative part of that supply. Temperature and reference-state changes,
if present, also enter the supply. In particular, \(\chi_{\rm av}\) cannot
be identified with temperature times entropy production without an
additional isothermal matching argument.  The
symbols in \eqref{eq:cosm-free-energy-balance} are not free parameters: a
closed model must calculate them from the master action, the state law, and
the cosmological solution.

\begin{theorem}[Conditional global non-extinction]
\label{thm:cosm-global-nonextinction}
Suppose \(a>0\) and \(a^3f_{\rm av}\ge0\) are locally absolutely
continuous, \(a^3(q_{\rm av}-\chi_{\rm av})\) is locally integrable,
and \eqref{eq:cosm-free-energy-balance} holds almost everywhere.  If
\begin{equation}
\label{eq:cosm-source-condition}
\limsup_{t\to\infty}\frac{1}{a(t)^3}
\left[a(t_0)^3f_{\rm av}(t_0)+
\int_{t_0}^{t}a(s)^3\bigl(q_{\rm av}(s)-\chi_{\rm av}(s)\bigr)\,ds\right]>0,
\end{equation}
then the global spatially averaged available free energy does not converge
to zero.  Writing \(B(t)\) for the bracket, heat death in this observable
is equivalent to \(B(t)/a(t)^3\to0\). In particular, \(B(t)\to0\)
is sufficient if \(\inf_{t\ge t_0}a(t)>0\). This lower bound holds
on a noncontracting branch with \(a(t_0)>0\).
\end{theorem}
\begin{proof}
Integration of \eqref{eq:cosm-free-energy-balance} gives exactly
\(f_{\rm av}(t)=B(t)/a(t)^3\). The limsup condition therefore proves
the non-extinction assertion, and the normalized limit proves the
heat-death assertion. If \(a(t)\ge a_*>0\), then
\(0\le f_{\rm av}(t)\le B(t)/a_*^3\), which proves the stated
sufficient condition. Without a lower bound on volume, it is false:
\(a(t)=e^{-t}\), \(B(t)=e^{-3t}\) and \(f_{\rm av}(t)=1\)
satisfy the balance with \(q_{\rm av}=0\), \(\chi_{\rm av}=3\).
The total available energy tends to zero but its density stays constant.
\end{proof}

The criterion is the integrated balance expressed in terms of the
observable density. It does not derive the required source or loss from
the mother dynamics, nor does it construct a cosmology in which local
equilibration and global non-extinction coexist. Such a construction must
also justify the spatial limit and the order of limits.

\begin{figure}[bp]
\centering
\includegraphics[width=\textwidth]{cosmological_limit_counterexamples_20261028.pdf}
\caption{Analytic counterexamples evaluated numerically in dimensionless
units. Left: the continuous integrable dissipation \(D\) retains pulses
of height greater than one. Middle: its tail \(F\) still obeys an
exponential bound and \(F'=-D\). Right: the same total energy
\(B=e^{-3t}\) gives density \(e^{-6t}\) for \(a=e^t\), but constant
density for \(a=e^{-t}\). These are tests of limiting arguments,
not observations or solutions of a matched cosmological field theory.}
\label{fig:cosm-limit-counterexamples}
\end{figure}

The criterion is conditional rather than a new axiom.  For an isolated system of fixed physical volume satisfying the local
decay hypotheses of Theorem~\ref{thm:cosm-local-equilibration}, \(q_{\rm av}=0\) after the
initial preparation and the theorem reduces to ordinary asymptotic heat death.
For an infinite-volume system, a cosmologically expanding background, or a
nonequilibrium steady state sustained by a derived flux, the source term may
remain nontrivial.  This possibility must be demonstrated by
\eqref{eq:cosm-friedmann}--\eqref{eq:cosm-continuity} and
\eqref{eq:cosm-free-energy-balance}; it cannot be inferred from the words
``equilibrium'' or ``minimum action'' alone.

\subsection{Why finite-time extinction is not the generic prediction}
\label{subsec:cosm-asymptotic-only}

Assume on a bounded interval that the local free-energy balance satisfies
\(|d\mathcal F_R/dt|\leq C\mathcal F_R\) with finite \(C\).  Gronwall's
inequality gives
\begin{equation}
\label{eq:cosm-no-finite-time}
\mathcal F_R(t)\geq \mathcal F_R(t_0)e^{-C(t-t_0)}>0
\quad\text{whenever }\mathcal F_R(t_0)>0.
\end{equation}
Thus exact extinction can occur only asymptotically under this regularity
condition.  This mathematical statement does not imply that an observer has
access to unlimited time or volume; causal horizons and finite experimental
resolution must be included in any operational claim.

\subsection{Relation to the observed expanding universe}
\label{subsec:cosmology-observational-interface}

The currently standard observational comparison is the \(\Lambda\)CDM branch,
in which a positive late-time vacuum term gives asymptotically positive
\(H\) and no recollapse for the usual parameter range \cite{Planck2018}.
This is an empirical
benchmark, not a consequence of the present master model.  A claimed
departure must be tested through a frozen forward map
\begin{equation}
\label{eq:cosmology-holdout-map}
\vartheta\longmapsto
\{H(z),D_A(z),D_L(z),f\sigma_8(z),\text{CMB distance and growth summaries}\},
\end{equation}
with parameters calibrated on one declared data set and evaluated without
refitting on an independent set.  The likelihood, nuisance parameters,
selection cuts, and covariance matrix must be frozen before the holdout is
opened.  A successful fit of \(H(z)\) alone would not establish the global
non-extinction condition \eqref{eq:cosm-source-condition}; the latter also
requires a thermodynamic observable or a derived free-energy proxy.

For the same reason, the present paper does not claim that the universe is
proven to avoid heat death.  The mathematically supported statement is the
following conditional implication:
\begin{equation}
\label{eq:cosm-final-implication}
\begin{aligned}
&\text{local spectral-gap equilibration}\\[-1mm]
&\quad+\ \text{derived expanding-volume source satisfying}
  \eqref{eq:cosm-source-condition}\\
&\qquad\Longrightarrow\quad
\text{local equilibrium with global non-extinction}\\[-1mm]
&\qquad\hspace{8.8em}\text{in the declared observable.}
\end{aligned}
\end{equation}
The converse is false: local equilibration by itself supplies no information
about the global limit.  Closing this interface is therefore a concrete,
falsifiable cosmological extension of the programme rather than a retrospective
interpretation of the finite-regulator results.

\subsection{Reproducible cosmological calculation protocol}
\label{subsec:cosmology-protocol}

For a numerical implementation, one first derives the dimensionless system
\(a'=aH\), \(\rho_i'=-3H(\rho_i+p_i)+Q_i\), and the free-energy balance
\eqref{eq:cosm-free-energy-balance} on a fixed redshift or time interval.
The following checks are required before a physical conclusion is reported:
\begin{enumerate}[label=(\roman*)]
\item vary the time step and integration tolerance until \(H,\rho_i,a\), and
      \(f_{\rm av}\) change below a predeclared threshold;
\item verify the Friedmann constraint and the continuity residual at every
      saved time;
\item propagate an ensemble of initial laws and check positivity of all
      densities and of \(f_{\rm av}\);
\item repeat the calculation for increasing spatial boxes and report the
      order of limits in \(t\) and \(L\);
\item compare the frozen prediction with held-out expansion and growth data,
      while reporting the \(\Lambda\)CDM likelihood and a posterior-predictive
      check as a control model.
\end{enumerate}
No cosmological numerical value is inserted in this section without a declared
action, parameter registry, calibration set, and public data provenance.  The
existing finite-regulator turbulence and response calculations therefore
remain evidence for their stated sectors only; they are not silently promoted
to a measurement of the cosmic fate.

\section{Assumptions connecting the finite and continuum branches}
\label{sec:scope-priority}

The finite construction, its physical applications, and a continuum limit
require different data.
Let \(\mathsf C_{\rm core}\) denote the finite-regulator data used in the main
construction: the declared state space and gauge quotient, master action,
mobility, noise covariance, reference measure, boundary conditions, and the
finite-dimensional or Galerkin generator.  Let \(\mathsf A_{\rm app}\) denote
optional physical applications, such as the complete massive Kerr response or
a cosmological forward map.  Finally, let \(\mathsf M_{\rm cont}\) denote the
additional compactness, tightness, renormalization, and martingale-problem
hypotheses required for a regulator-independent continuum statement.

The dependency structure is
\begin{equation}
\label{eq:scope-dependency-graph}
\begin{aligned}
\mathsf C_{\rm core}
&\longrightarrow
\begin{cases}
\text{finite-regulator variational identities},\\
\text{finite-regulator invariant-law and entropy results},\\
\text{conditional effective-sector and Galerkin results},
\end{cases}\\[-1mm]
&\hspace{1.2em}\mathsf A_{\rm app}\ \text{and}\ \mathsf M_{\rm cont}
\ \text{are additional branches}.
\end{aligned}
\end{equation}

\begin{remark}[Dependencies of the finite construction]
\label{prop:core-independent-deferred}
The finite-regulator variational identities, Gibbs and entropy balances,
and finite Galerkin energy identities use their stated action, generator,
integrability, and boundary hypotheses. They do not use a massive Kerr
calculation or a cosmological data fit. If a physical application supplies
a coefficient, boundary condition, or reference measure used in one of
these identities, that input becomes part of its hypotheses. Such a
dependency must be retained when the identity is applied.
\end{remark}

The complete massive nonzero-spin Kerr response and a cosmological
expansion-data analysis require additional forward models. Each must specify
its action, boundary conditions, shared parameters, numerical errors, and
independent comparison data before it supplies a quantitative test of the
common physical parameters.

\begin{remark}[Continuum limits require a specified family]
\label{rem:continuum-mathematical}
The passage from a regulator indexed by \(N\) to a continuum law is a separate
mathematical assertion.  It requires, for example,
\[
\pi_N\Rightarrow\pi,\qquad P_t^{(N)}\Rightarrow P_t,
\]
uniform energy and moment estimates, tightness, identification of the limiting
generator or martingale problem, and preservation of the relevant constraint
and entropy inequalities. The topology of semigroup convergence and the
identification maps between state spaces must also be specified.
Section~\ref{subsec:galerkin_continuum} gives sufficient compactness and
martingale-identification hypotheses. The explicit nonlinear scalar
realization separately constructs its continuous-space law, invariant
measure, and convergent spectral approximations. That example fixes the
background geometry and smoothing powers; it does not provide these
limits for the full geometric, gauge, and matter system.
\end{remark}

For the full field system, the remaining mathematical problem is to prove
uniform estimates for its actual coefficients and then identify the limiting
generator, constraints, and observables. The physical problem is to determine
whether the resulting shared parameters predict observations outside the
calibration set. Neither problem is resolved by the finite-dimensional
identities alone.

\section{Detailed connections with the sector constructions}
\label{app:extended-connections-20261024}

The following reading guide collects the connections between the common
principles and the specialized results. It complements the representative
models in Section~\ref{sec:common-mechanism-20261024} and records the
conditions used in each field, stochastic and observation branch.

\subsection{Reconstruction and coefficient identification}

Reconstruction of the underlying model is therefore a separate inverse
problem. At a fixed regulator, Section~\ref{subsec:mother43-reconstruction}
shows how a calibrated generator determines drift and covariance, and
how specified Gibbs data determine energy, mobility and stationary
current. Within an independently fixed reduced-action basis,
Proposition~\ref{prop:mother43-action} proves coefficient uniqueness
through a positive Gram matrix and gives a quantitative stability
estimate. Exact equilibrium, sampling and hidden-state examples identify
information that these conditional results cannot supply. This provides
a constructive criterion for model identification without presuming a
new physical selection principle.

Section~\ref{subsec:lattice44-identification} implements that criterion
on a square plaquette of the existing compact-group lattice model.
Haar orthogonality and Gaussian integration give its six-by-six
coefficient Gram matrix exactly. A uniform lower bound for the declared
scalar-exponent interval yields an explicit inverse-error estimate.
Vanishing edge weights and a duplicated operator show how identification
can fail outside the stated hypotheses. This supplies a concrete link
between the finite-regulator existence theorem and coefficient recovery,
with applications to calibrated inverse problems and regulator design.
For a four-dimensional periodic family, the normalized Gram matrix is
independent of lattice volume, and Theorem~\ref{thm:lattice44-periodic}
gives one coefficient-recovery bound for every side length at least three.
Volume uniformity here does not assume the distinct continuum limit.
The added joint-recovery certificate makes the reduction explicit: a
generator defect gives a Dynkin error bound, the common diffusion gives
cross-covariances through the carr\'e du champ, and a strongly convex
Legendre map gives quantitative action-to-Hamiltonian remainder bounds.
For a generally covariant branch, the ADM lapse and shift generate
first-class constraints whose stochastic preservation is required
separately.  These are finite-regulator conditional statements, not an
unconditional mother-model uniqueness theorem.

\subsection{Physical branches and their observation requirements}

Time enters this problem through causal order, duration measured by
physical clocks, and asymmetry of path statistics. A Lorentzian metric
specifies the first two; a stochastic law and its physical reversal
specify the third. Sections~\ref{subsec:registry12},
\ref{subsec:time12-chain} and \ref{subsec:causal12-wave} give these
definitions and their conditional connections. Section~\ref{subsec:joint13-model}
then provides a complete finite realization in which one set of
couplings fixes mechanical motion, stationary statistics, heat transport
and a projected memory kernel. This example establishes simultaneous
compatibility for those branches without identifying its coordinates
with the unconstructed continuum field theory.

Appendix~\ref{app:qt37} gives a concrete finite quantum test. Two
calibration quantities in a declared single-flip branch determine an
unmeasured excitation and Bell response; explicit alternative operators
show which kinetic premise this relation tests. A separate frozen
comparison on two public Bell runs improves predictive score over a
full Bell-local competitor but has poor absolute fit. These different
outcomes distinguish a derived prospective relation from a completed,
limited experimental benchmark.

Appendix~\ref{app:joint41} supplies explicit apparatus and state
tolerances for the joint spectral--Bell--filter prediction.
It also calculates a separate frozen transfer of public silicon
Bell coherence times. Distinct channels improve agreement over a
common-time comparator, while absolute agreement and fixed
single-qubit noise amplitudes remain unfavorable under the declared
uncertainty model. The data constrain a conditional noise branch;
they do not measure the excitation--Bell--filter relation.

\subsection{Recovery, additional predictions, and experimental choice}
\label{subsec:prediction-routes-20261024}

Recovering an established equation is a necessary consistency test. An
additional prediction must constrain an observable that was not used to
choose the relevant inputs. A further question is whether another theory
imposes the same constraint. These three questions have different
answers: a correct limit can be shared by many theories, and a successful
prediction of one effective model need not determine its microscopic
origin. We use this distinction to choose between the observational
routes developed below.

The stellar scalar calculation illustrates a limitation of the current
matter specification. A background equation of state
\(\varepsilon_0(n)\) does not determine the derivative of
\(\varepsilon_J(n,x)=\varepsilon_0(n)+x h(n)\) at \(x=0\).
The added term leaves the background energy and pressure unchanged but
changes the scalar source by \(h(n)\). Section~\ref{sec:composite-response-20261024}
propagates this freedom to the stellar response. In the two-source
truncation, Proposition~\ref{prop:csp-square-relation} gives a
cross-binary prediction, including its sign ambiguity. An additional
common density response changes the target while preserving two
calibrations. Microscopic matching must therefore determine or bound
the unresolved response. More accurate integration of the same
background equations does not provide that missing information.

This obstruction concerns a particular interface; it does not prevent
every conditional test of the framework. The phase-noise construction in
Appendix~\ref{app:echo42}, for example, predicts coherence under several
control sequences once the same bath and observation parameters are
fixed. A single spatial covariance times one temporal kernel imposes a
control-independent logarithmic Bell-envelope ratio. A slow--fast bath
relaxes that restriction in a specified way. Both statements can be
tested without determining a nuclear scalar charge. They test an
environmental model within the stated quantum measurement rules, not
a derived violation of quantum mechanics or an objective-collapse law.

A related single-qubit measurement makes the role of temporal memory
particularly explicit. Consider an autonomous stationary two-state
environment with switching generator \(Q\), total switching rate
\(s>0\), stationary row law \(w^T\), and positive phase-decay
rates \(R=\operatorname{diag}(r_1,r_2)\). Put
\(K_d=e^{(Q-R)d}\) and \(W(d)=w^TK_d\mathbf1\). The spin is
prepared afresh for each shot, while readout and preparation do not
change the environment. Phase increments and outcome randomness are
independent between shots conditional on the environment path.
For phase-aligned binary outcomes \(X_1,X_2\), shot duration \(d\),
and end-to-start gap \(g\), these assumptions give
\begin{equation}
 \operatorname{Cov}(X_1,X_2)
 =\frac{W(2d)-W(d)^2}{4}e^{-sg}.
 \label{eq:routes49-joint}
\end{equation}
To see this, write \(\Pi=\mathbf1w^T\), so that
\(e^{Qg}=\Pi+e^{-sg}(I-\Pi)\), and use the outcome map
\(B_1=(e^{Qd}+K_d)/2\). Stationarity cancels the terms containing
\(e^{Qd}\) in the covariance, leaving
\(e^{-sg}w^TK_d(I-\Pi)K_d\mathbf1/4\). The semigroup identity
\(K_d^2=K_{2d}\) proves \eqref{eq:routes49-joint}.
Independent readout errors multiply its right side by the squared
readout visibility. Correlated detector errors do not obey this rule.
The test concerns the stated relation between marginal and joint
observations; repeated readout itself is an established method of
studying environmental fluctuations \cite{FinkBluhm2013,Wudarski2023}.

This route has a useful comparator. A suitable static mixture can
reproduce the whole single-shot envelope \(W\), yet predicts a
gap-independent covariance when its label is retained within a pair.
Calibrating the envelope and one rate, then predicting unused gaps,
therefore tests more than goodness of fit to a decay curve. The
preparation of labels across different pairs, instrument calibration
and the complete chronological record law must also be specified.
Agreement would support this effective environmental description;
other mechanisms with the same record law would remain indistinguishable.

Two further routes concern different observations. For several clocks
or cavities sampling one coherent scalar amplitude, independently
matched linear responses give a rank-one signal cross-spectrum and
fixed complex response ratios. Shared instrumental noise can mimic
rank one, so the field interpretation requires additional controls.
Within the declared \(331\) representation class, one nonuniversal
family projector gives relations between neutral-current couplings.
These constrain that particle model but do not select the representation
class or its mass scale. Cosmological histories similarly become
predictions after a potential, matter coupling and initial-data
distribution are specified. An oscillating quadratic scalar has a
matter-like averaged pressure; this familiar limit does not identify
the observed dark matter without parameter and data matching.

The practical ordering is consequently determined by identifiable
inputs and achievable errors. A laboratory noise experiment can first
calibrate its observation map and test a frozen joint law. A stellar
test additionally needs composite-matter matching and consistent massive
propagation. A cosmological or particle test must retain its own source,
vacuum, threshold and nuisance parameters. The common framework is
supported more strongly only when independently fixed shared inputs
restrict several such tests simultaneously.

\paragraph{Methodological logic: contradiction, recovery, and extension.}
The methodological model is the use of thought experiments to expose an
incompatibility between otherwise successful principles and then to search for
a structure in which the incompatibility disappears.  A thought experiment is
not a substitute for a physical premise: its force comes from applying the
declared principles to an idealized situation and deriving their unavoidable
consequences.  The same distinction is essential here.  The proposed
variational--stochastic architecture is first required to be internally
consistent, to preserve the declared constraints, and to recover established
theories in controlled limits.  Only its additional consequences---for
example, a regulated equilibrium sector or a correlated near-horizon response---
constitute new physical hypotheses.  Thus the mathematical implication is
understood in the precise form
\[
  \begin{gathered}
 \text{fixed assumptions and mother equation} \Longrightarrow \\
 \text{mathematically necessary consequences}
\end{gathered}
\]
whereas the claim that the extended theory describes nature requires that its
non-classical consequences survive independent physical tests. This
separation identifies which part of the argument is a logical
reconstruction and which part is an empirical hypothesis.

Section~\ref{sec:bk-common-origin} connects this common-origin question to
the autonomous isothermal second law and the geometry of stationary
black-hole exteriors \cite{HuSecondLaw2026,HuSchwarzschild2026}.
An exact cost--generator compatibility identity gives
one class in which dynamic programming selects the same drift that preserves
the master Gibbs law. It separates free-energy relaxation from maintained
path irreversibility, controls the observation defect, and specifies the
constraint-tangency conditions needed by a stochastic field realization.
The Schwarzschild and rotating Kerr examples then show why statistical
convergence cannot be used in place of a local gravitational completion.

Appendix~\ref{app:qom36} makes the quantum dependencies constructive.
The fixed reversible generator determines an auxiliary transfer state;
declared gauge constraints determine an invariant-space projection.
Ground or thermal preparation then selects a state after physical-time
identification. An affine probability assignment on the full quantum
effect space has a unique trace representation, but its operational
premises are additional. A family of completely positive lifts gives
identical configuration records with different coherences, and a sharp
repeatability theorem identifies when measurement updates are unique.
These results separate the consequences of one specified realization
from selection of its physical quantum interface.
Section~\ref{sec:mz-programme} adds a scale-consistency test: exact block
elimination preserves a frequency-dependent response, while its memory,
noise, projected entropy, and observed symmetry charges must be reduced
together. A constructive continuous-bath example has explicit kernel and
response errors; the associated spectral exponent remains a declared input.

The selection mechanism is made explicit in
Appendix~\ref{app:dps-common-control}. Dynamic programming and the
stochastic maximum principle act on the same regulated objective,
including its state and density derivatives. A symmetry calculation gives
a local-martingale analogue of a Noether charge, its symmetry-breaking
balance, and conditions for recovering classical conservation at zero
diffusion. The companion quadratic realization connects one selected
feedback to equilibrium, relaxation and independently calibrated response
channels; the input weights are kept distinct from the quantities selected
by optimization.

Appendix~\ref{app:ssc-smooth-symmetry} extends this balance to smooth
state transformations with the required It\^o correction. It derives
charge covariances and symmetry-defect bounds, treats stopping and jump
contributions, and specifies constraint preservation and physical-time
calibration. This use of stochastic Noether theory builds on its existing
Bellman formulation; the physical content lies in the stated residual
structure and observable identification.

\paragraph{A stochastic starting point and its reversible branches.}
The physical interpretation takes a regulated stochastic path law as the
starting description and asks how reversible mechanics and stable
macroscopic laws can arise within it. Irreversibility is characterized
by the law's physical time-reversal defect, while attraction to equilibrium
is a separate dynamical property. The noise may be interpreted as
fundamental, but that interpretation does not make every noisy law
irreversible. Appendix~\ref{app:ifb-foundations} develops this distinction,
the density variation with consistent units, and a boundary-term extension
of the stochastic Noether identity. The conceptual proposal is assessed
through its physical implications, independently of whether the tools
used to derive those implications are new.

\paragraph{Shared structure and predictive restrictions.}
The physical question is whether coefficients that could otherwise be
chosen independently become linked by the specified mother data.
Appendix~\ref{app:pcc-physical-constraints} answers this question at the
level of invariant residual metrics. It computes the freedom left by
product symmetries, gives a normalized rank criterion for coefficient
identification, and distinguishes an adjoint charge from a measured
conserved quantity. A common scalar dependence is an additional premise
unless those equations determine it. This distinction makes the proposed
unification testable: a relation between observables must follow from
fixed shared inputs before the target measurements are used.

Section~\ref{subsec:joi-prediction} distinguishes full parameter
identification from identification of a target observable. In an affine
calibration model, the target is determined precisely when it is
constant on calibration fibres. The resulting factorization includes
nuisance cancellation and gives a prediction-error bound with design
uncertainty and nonlinear remainders. A synthetic example shows both
an unresolved parameter direction that leaves the target unchanged
and the loss of prediction after a necessary calibration channel is
removed. This provides an explicit criterion for choosing an
informative cross-branch observation.

Two quantitative extensions address imperfect measurements and imperfect
physical symmetry. Proposition~\ref{prop:observed45-margin} transfers a
complete-field identification bound to a specified sampling and observation
system, provided both coverage and sensor sensitivity are controlled.
Equation~\eqref{eq:observed45-finite-errors} then propagates errors in the
estimated Gram matrix and measured probes. In the three-mass realization,
Proposition~\ref{prop:contact45-tolerance} bounds relaxation-rate ratios
and exchange covariance when the contacts differ within a prescribed
tolerance. Separate moment integration tests the predicted transient
response and its time-step error. These results supply finite-dimensional
inverse and experimental-design tools; their use with physical data
requires independent calibration of the observation map and tolerances.

Appendices~\ref{app:gas-generator} and \ref{app:snc-noether}
give generator-level conditions for the arrow and attraction,
an escape bound, and a contact-symmetry proof with explicit
physical-charge and reservoir balances. These conditions distinguish
finite-state stability from black-hole singularity avoidance.

The companion papers develop successive parts of that test. The revised
programme also treats the relative coupling as a falsifiable selection-law
hypothesis. The physical quotient, admissible class, reference path law, and
selector are fixed before calibration; strict convexity is a conditional
mathematical route to uniqueness, while independent held-out observations are
required before the selected coupling can be regarded as a law of nature.
Paper II
transports a conditional common boundary relation through explicit
one-loop running. Paper III tests a specified finite nonlinear projection
with coefficients fixed before changes of forcing. Paper IV identifies
quantum observables that remain undetermined by a calibration algebra,
and Paper V tests joint predictions with sampling and matching errors.
These roles do not require every microscopic parameter to be identifiable.
They require the target observable to be constant over the parameter
choices still allowed by independent calibration.

Appendix~\ref{app:ejr-common-response} develops a further consequence of
the joint cost: its nonlinear feedback imposes a tensor relation between
linear and mixed cubic responses. An exactly solved affine stochastic
branch connects that relation to endpoint observations using the same
Bellman and adjoint equations. The companion calculations then address
symmetry restrictions on relative weights, physical fluctuation--response
relations, an external fluid reference, finite quantum spectral observables,
and an independently tilted equilibrium response. In each case the
source and observation maps are fixed before validation.

Throughout, ``finite regulator'' means that the displayed state space and
operators have been reduced to a finite-dimensional or finite Galerkin
realization, with labels such as \(a\) and \(N\).  The limits \(a\downarrow0\),
\(N\to\infty\), and infinite-volume limits are separate completion problems;
finite-regulator identities are not, by themselves, regulator-independent
quantum-field-theory results.  In particular, the expression
\begin{equation}\label{eq:normalized-I-1}
 S_{\mathrm{tot}}=S_{\mathrm{grav}}+S_{\mathrm{strong}}+S_{\mathrm{weak}}+S_{\mathrm{em}}
\end{equation}

does not specify whether the sectors share fields, constraints, or
independently fixed coupling data. Additive actions can describe interacting
systems; for example, a gauge action built from the gravitational metric
couples to that metric through its stress tensor. Dynamical independence
follows only when the configurations, action, and stochastic covariance
factor into independent blocks.

The central distinction is whether the sectors are determined by shared
microscopic data. Writing separately specified costs in one expression
does not establish that dependence. Here a common geometric configuration
is varied, and its geometry, stable phases, and matched effective limits
organize the low-energy sectors. Consequently, a physical prediction
requires more than a common notation: independently inserted relative
normalizations, couplings, representations, and groups remain inputs.
Describing them as components of one master object does not alone change
that status. They become outputs only after a previously fixed candidate
class, a selection rule, and a matching prescription determine them.

The shared scalar offers a concrete physical interpretation of coupling in
this setting. It changes the energetic cost of both Cartan and internal
curvature, so a scalar fluctuation can affect gravitational and gauge
responses simultaneously. At a fixed scalar value the curvature pairing
may still be block diagonal. Correlation is then a question about the
coupled equilibrium Hessian and the observable map, rather than about the
number of symbols used for the noise. The explicit covariance calculation
and heavy-field matching below give two ways to make this distinction
quantitative.

For physical perturbations, persistent stochastic amplitudes must be
distinguished from an unstable coherent deformation. The finite-mode
construction in Appendix~\ref{app:physical-mode-diagnostics} supplies
rotation-invariant angular power, exact covariance evolution, and calibrated
finite-time error bounds. It explicitly includes the kinetic and
observation data missing from a Hessian-only argument. Relativistic
accretion and early-galaxy observations require additional fluid and
population interfaces, respectively, rather than an interpretation of
every nonzero fluctuation as gravitational collapse.

That covariance mechanism remains classical. Shared noise, a common
filtration, or a nonfactorizing Gibbs density can correlate two sectors, but
none of them supplies incompatible observables or a nonseparable quantum
state. Section~\ref{sec:quantum-completion} proves the resulting classical
CHSH bound, identifies precisely which Bell-local assumptions a violation
excludes, and gives the operator-algebraic, no-signalling, and
Osterwalder--Schrader conditions that a genuine quantum completion would have
to satisfy. Those conditions are requirements on a future completion of the
same microscopic package, not consequences of the classical stochastic
equilibrium already constructed here.

The mathematical language combines three ingredients. First, a master
connection \(\mathbb A\) collects the geometric and internal degrees of
freedom on a principal bundle. Second, a master action
\(\Scal_{\mathrm M}\) uses one invariant curvature pairing and a
covariant matter--order-parameter--information state. Third, a stochastic
process \(\mathbb X_t\) has drift determined by the action, mobility and
reference measure, with fluctuations determined by the same mobility.
The drift includes the reference-measure correction required by the
specified invariant law. Its path objective uses one joint residual metric.
The isolated quadratic drift-control restriction recovers the Girsanov
cost; the full construction also includes the declared geometric,
thermodynamic and projection residuals, and the nonlinear penalty when
\(\kappa>0\).

This viewpoint has precedents in several areas of mathematical physics without being identical to any one of them. Geometric unification based on a larger connection has a long history, including the MacDowell--Mansouri construction of gravity from a gauge-geometric curvature \cite{MacDowell1977}. Spectral-action methods have shown how gravitational and Standard-Model-type terms can arise from a common spectral functional \cite{ChamseddineConnes1996,ChamseddineConnes1997,Connes1994,Connes1996,ChamseddineConnesMarcolli2007}. Heat-kernel methods provide a systematic expansion of one-loop effective actions in terms of geometric invariants \cite{Vassilevich2003}. Stochastic quantization relates equilibrium distributions of stochastic processes to Euclidean field-theoretic structures \cite{ParisiWu1981,Zwanziger1981}. None of these precedents, however, by itself establishes the particular minimum-cost plus equilibrium architecture proposed below.

\subsection{Common recovery and contributions}
The common recovery statement is formulated through an explicit
mother-equation interface. A single regulated
diffusion, with its master energy, mobility, circulation drift, covariance,
boundary conditions, and calibrated clock fixed in advance, yields the Gibbs
invariant law and the relative-free-energy dissipation identity.  A second
map from the same generator to a declared divergence-free Galerkin space
recovers the stochastic Navier--Stokes drift and covariance when the two
generator-matching identities hold.  The resulting energy balance contains
forcing, conservative modal transfer, stochastic injection, and viscous
dissipation.  This is a common-origin theorem at finite regulator, not a
claim that arbitrary Navier--Stokes equations or an unconditional continuum
limit follow from notation alone.  The hypotheses and the exact defect bound
are stated in Section~\ref{sec:mother-recovery}.

\paragraph{Contributions and architecture.}
Appendix~\ref{app:finite-calibration-completion} makes the distinction
between equilibrium and physical calibration quantitative. A coupled
finite diffusion has the same Gibbs law at different mobility scales but
different correlation times. A local inverse bound then specifies what
independent measurements can determine, with explicit parameter and
held-out prediction errors. This supplements the common variational
architecture with tests of its dynamical and observational interpretation.
Appendix~\ref{app:selection-matching-interface} then differentiates the
outer equilibrium score with its reference measure included. The resulting
covariance term explains why positivity of the inner action does not imply
convexity or uniqueness of parameter selection. Together these calculations
separate microscopic selection, physical matching, and an independent test.
Appendix~\ref{app:wqm} supplies a sufficient invariant-pairing condition
for common curvature weights and shows why the present direct-product
branch does not enforce it. Differentiated threshold matching and
composite-mass response then connect the selected scalar branch to a
source-eliminated clock/force relation, without asserting a nonzero signal
before its physical parameters are fixed.
Appendix~\ref{app:identifiable-predictions} then identifies which inputs
remain free, which effective responses the common-weight branch excludes,
and when an unmeasured observable is fixed despite residual parameter
degeneracy. These conditions specify how to test the same package across
different physical sectors without introducing a new target-dependent fit.
Appendix~\ref{app:sqi-selection-quantum} makes the remaining inverse
questions explicit. Positive, well-posed costs can generate the same
optimal path law, and a stochastic Noether identity respects the
corresponding boundary freedom. For finite Markov models, a stationary
probability current is also an exact obstruction to the direct
self-adjoint ground-state transform. A complementary quantum jump
example shows why classical populations do not determine coherent
response. These results identify which additional mother-model data
must be fixed before uniqueness can be claimed.

The paper makes five connected contributions.  First, it specifies one master
configuration, one invariant curvature pairing, and one stochastic covariance,
so that gravity, internal gauge fields, matter, order parameters, and the
information coordinate are varied in a common state space.  Second, under the
displayed range, boundary, and integrability hypotheses, it derives the
finite-regulator Fokker--Planck, Gibbs, relative-free-energy, and Girsanov
identities.  Third, it establishes a conditional low-energy projection onto
Einstein--higher-curvature and Yang--Mills constitutive equations and gives a
conditional (331) realization, while retaining the distinction between a
chosen candidate and a group selected by a solved comparison problem.  Within
the same matched branch and its weak-field hypotheses it derives the chain
from a physical two-point-function pole to WKB propagation, worldline stress,
and Newtonian tensor-mass equivalence.  It also gives a Schur-complement
criterion for strong Machian closure and an additive-vacuum-shift test that
prevents ordinary equilibrium minimization from being misidentified as a
solution of the cosmological-constant problem.
 Fourth, it constructs a state- and law-dependent joint residual objective,
 derives its finite-regulator first variation under the stated differentiability
and integrability assumptions, and then constructs a finite
 Galerkin stochastic Navier--Stokes branch with energy injection, dissipation,
 and shell-flux identities.  This branch supplies a conditional mathematical
 bridge between microscopic random forcing and macroscopic transport: it
 retains finite-mode fluctuations while exposing nonlinear energy transfer and
 positive viscous dissipation, provided the generator-matching, constitutive
 fluctuation--dissipation, and physical-time calibration conditions stated
 below are satisfied.
Fifth, under measurement-independence and Bell-local response assumptions, it
proves the classical Bell obstruction and states the
reflection-positivity, local-algebra, Born-rule, and no-signalling conditions
required for a genuine quantum completion. The main development proceeds
through foundations; master configuration and cost; equilibrium and limits;
geometric and gauge recovery; group selection and the (331) phase;
well-posedness and parameter matching; equilibrium observables; quantum
completion; nonequilibrium thermodynamics and regulated turbulence; and the
joint recovery and observation bounds; and conclusions. The appendices retain the variational, Gibbs,
Girsanov, heat-kernel, and dimensional calculations.

The kinetic interface separates collision conservation from the constitutive
assumptions needed for transport. A finite-source scalar calculation
then links clock and differential-acceleration responses through the same
couplings, with a range-identification bound and a third-radius prediction.
These relations distinguish an explicit additional interaction from a
numerical cutoff, a static boundary response, or entropy production alone.
Section~\ref{sec:pulsar-scalar-20261024} applies the same canonical scalar
normalization to two published binary-pulsar timing summaries. It derives
the radiative threshold and conditional charge bounds while distinguishing
effective stellar charges from common fundamental coefficients.
Section~\ref{sec:stellar-common-20261024} computes these charges for a
fixed conditional matter coupling and transfers them to a third binary.
It also derives a necessary mass--coupling condition for relating that
calculation to the original common-weight scalar branch and incorporates
the newer J0348 timing result without reusing a decay-derived mass.
Section~\ref{sec:composite-response-20261024} identifies the additional
matter derivatives needed for that matching, computes their linear
stellar response map, and quantifies the separation of the conditional
benchmark predictions from GR under an explicit summary error model.
Section~\ref{sec:common-weight-envelope-20261024} then keeps the nonlinear
canonical normalization and the explicit matter derivative in the
massive-fluid equations. A coercive radial estimate supplies a
conditional field-to-readout error bound, with exact rational examples.
The same section derives a source-conditioned circular-radiation
envelope. It shows why increasing the coupling can close the radiation
channel, and why the previous massless benchmark cannot stand in for
the unaltered minimal common-weight branch. These results support
source matching and experiment selection; they do not provide the
missing nuclear sensitivities or a new signal.
Section~\ref{sec:clock-vacuum-20261024} then separates relativistic clock
rates from stochastic time changes and distinguishes vanishing direct
scalar coupling from the absence of scalar gravitational stress.

\paragraph{Status of the results.}
The logical status is kept explicit throughout.  Finite-regulator identities
and finite-dimensional energy balances are proved under their listed analytic
assumptions.  Low-energy Einstein--Yang--Mills equations, matter mass
relations, the 331 phase, and the stochastic Navier--Stokes bridge are
conditional results on specified matching, projection, constitutive, and
calibration hypotheses.  The regulated constructions provide benchmark
calculations and falsifiable parameter relations, not regulator-independent
experimental confirmations.  A regulator-independent interacting quantum
field theory, a unique group and matter selection, parameter-free numerical
values, a non-perturbative Yang--Mills mass gap, and the unregularized turbulent
continuum are open completion criteria rather than claims of the present work.

\paragraph{Why the stochastic fluid branch is a bridge.}
The phrase ``microscopic'' is used here in a controlled mathematical sense:
the finite-dimensional modes retain random forcing and covariance information
that are absent from a purely deterministic macroscopic closure.  The phrase
``macroscopic'' refers to the projected velocity field, its quadratic kinetic
energy, and the shell-wise balance observed after many stochastic relaxation
times.  The proposed bridge is the map \(\Pi_{\mathrm{NS}}^{a,N}\), together
with the generator identity \eqref{eq:grand-ns-projection-match}, the
constitutive relations
\eqref{eq:ns-covariance-lyapunov}--\eqref{eq:ns-green-kubo-target}, and the
physical-time calibration \eqref{eq:ns-physical-time-calibration}.  At fixed
\(a\) and \(N\), the noise injects energy at specified modes, the skew convection term
redistributes energy without creating it, and viscosity removes energy.  The
stationary identity therefore has the form
\[
\text{mean injection}+\text{mean noise input}
 =\text{mean viscous dissipation},
\]
with the exact coefficients given in
\eqref{eq:grand-ns-stationary-balance}.  The same regulated package gives a
nonnegative irreversible entropy-production term in the undriven
Fokker--Planck equation.  Subject to the displayed matching and calibration
hypotheses, thermodynamic irreversibility and fluid energy transfer can
therefore be compared as two projections of one stochastic law.  The bridge
does not assert that every nonzero drift and
diffusion is turbulent: turbulence requires nonlinear transfer, sustained
 forcing, dissipation, and a scale range.  Nor does it assert that the limit
 \(N\to\infty\) exists; that is recorded as an open completion criterion.

\paragraph{What is unified about the arrow of time.}
Randomness and irreversibility are not synonyms.  A deterministic equation may
be dissipative, while a diffusion in its invariant state may satisfy detailed
balance.  Three distinct questions follow. Does an ordinary differential equation have an invertible flow? Is the stationary path law invariant when time and the odd variables are reversed? Can a forward path be distinguished statistically from its reversal at a positive relative-entropy rate?  The last rate is
the entropy production.  Section~\ref{subsec:time-reversal-unification} proves
the corresponding finite-regulator criterion and applies it to the two scale
limits of Section~\ref{sec:limits}.  In particular, collective averaging makes
the noise vanish but does not remove a dissipative gradient drift, whereas a
microscopic tangent scaling makes the drift negligible but can still yield a
reversible equilibrium diffusion.  A reversible macroscopic limit follows
only from a matched fluctuation--dissipation scaling that also removes the
dissipative drift and leaves a parity-reversible conservative vector field.

Section~\ref{subsec:four-irreversibility-layers} adds four complementary
descriptions: parity-aware generator balance, the obstruction to positive
Markov recovery after strict information contraction, attraction and
nonrecurrence of nonequilibrium laws, and forward--reverse path
distinguishability.  These descriptions separate stationary reversibility
from irreversible relaxation and from maintained driven dissipation.

 The abstract selection problem therefore allows the residual internal group
to vary. The later worked candidate explicitly includes
\(SU(3)_c\times SU(2)_L\times U(1)_Y\) as input. It demonstrates a coupled
realization with that group; deriving the group requires an independently
specified candidate class and a solved comparison problem.

The construction has five components. First, it defines a single master cost functional. Second, it establishes the relation between minimum cost, the master drift, and the equilibrium state. Third, it formulates a non-circular group-selection problem. Fourth, it proves a controlled effective-sector recovery theorem for the standard low-energy curvature equations. Fifth, under the stated reductions, closure assumptions, and scalings, it identifies macroscopic motion without stochastic forcing and microscopic fluctuation limits, thereby specifying a mathematical meaning for the proposed scale-dependent transition.

The central correspondence claim is stated in set-theoretic form only after
the target class and the reduction maps have been declared.  If
\(\mathfrak T_{\rm cl}^{(r)}\) denotes the specified finite-regulator
classical mechanical, Einstein, Yang--Mills, and Galerkin-fluid generators and
\(\mathfrak T_{\rm un}^{(r)}\) denotes their images under the mother generator,
then the theorem to be checked is
\[
  \mathfrak T_{\rm cl}^{(r)}
  \subseteq
  \mathfrak T_{\rm un}^{(r)}.
\]
In the unregulated problem the corresponding statement is a closure relation,
not a formal identity:
\[
  \mathfrak T_{\rm cl}
  \subseteq
  \overline{\bigcup_r\mathfrak T_{\rm un}^{(r)}}.
\]
The first inclusion is established by exact generator and constraint matching;
the second requires uniform remainder, compactness, and time-calibration
estimates.  Thus classical mechanics is recovered by the zero-noise,
zero-dissipation Hamiltonian scaling, Einstein and Yang--Mills dynamics by
their controlled low-energy projections, and the finite fluid equation by the
drift-and-covariance identity.  The inclusion is a theorem only on the
declared class; it does not silently include arbitrary continuum equations or
arbitrary quantum theories.

These components have different logical status. The
master algebra, bundle, pairing, representations, and information map are
microscopic data of a candidate realization; they are not silently replaced
by the observed Standard-Model data. The path-space and equilibrium
identities are mathematical consequences once a finite-dimensional or
rigorously regularized realization and the hypotheses stated below have been
fixed. The residual gauge group, chiral matter content, numerical coupling
constants, and a fully selected physical Lorentzian completion are outputs
only if the subsequent selection and matching problems have solutions.  The
effective Einstein and Yang--Mills equations nevertheless follow on the
matched sector specified in Theorem~\ref{thm:conditional_sector_recovery}.
Thus the displayed candidate
\(SU(3)_c\times SU(2)_L\times U(1)_Y\) is not derived by notation alone;
a derivation consists of solving the selection and matching problems.

The geometric part includes one explicit joint candidate. Section~
\ref{sec:joint_candidate} fixes a four-dimensional Cartan quotient,
places the Cartan and Standard Model connections in one master field, and
uses a shared order parameter in the single norm and stochastic mobility.
The residual Standard Model group and the one-generation representation used
in that candidate are prescribed inputs of this existence witness; they have
not been selected by the variational problem.  Thus ``one model'' below means
one well-typed coupled action and one stochastic law, not a completed
parameter-free derivation of the observed particle theory.
Section~\ref{sec:cartan_witness} expands a positive Cartan curvature norm,
fixes the coefficients of its specified torsionless curvature-invariant
expansion, and gives an exact Euclidean Einstein vacuum.
Sections~\ref{sec:gaussian_realization} and~\ref{sec:response_realization}
derive the equilibrium correlation criterion and response identities of a
coupled quadratic model. Section~\ref{sec:heavy_matching} computes the
effective operator coefficients generated by one heavy scalar and the
resulting rank restriction. Each calculation fixes its algebraic and analytic
data explicitly. Section~\ref{sec:numerical_benchmark} compares the coupled
quadratic formulas with simulations using the exact discrete-time transition.
Section~\ref{sec:quantum-completion} then separates those classical
correlations from quantum entanglement, applies the standard Bell-local CHSH
argument to this framework, records and proves the quantum Tsirelson bound for
completeness, and states the additional reconstruction, gauge-reduction,
measurement, and locality requirements for a unified quantum theory.
The joint candidate is an algebraic realization of coupled sectors;
its unique selection and global stochastic or nonperturbative continuum
completion remain separate mathematical conditions.
Section~\ref{sec:selection} formulates
those conditions on a quotient of candidate packages and proves the
corresponding direct-method existence and uniqueness criteria.  The conditional
Galerkin theorem in Section~\ref{subsec:galerkin_continuum} gives the precise
compactness and martingale-problem hypotheses needed for a continuum limit,
while Section~\ref{sec:parameter_matching} separates renormalized matching,
threshold corrections, fitted inputs, and genuine parameter-free relations.
Section~\ref{subsec:invariant_measure} then gives a separate conditional
Krylov--Bogoliubov criterion for existence of an invariant probability measure
and a Wasserstein-contraction criterion for its uniqueness.  These
stochastic-continuum conclusions apply only after the gauge quotient,
well-posedness, Lyapunov compactness, and coupling hypotheses stated there have
been verified for the chosen realization.
The additional hypotheses connect the finite-dimensional calculations to
possible continuum realizations. In the joint candidate the common scalar
also requires confinement: Section~\ref{subsec:joint_scalar_confinement}
derives its Euler equation, exhibits a divergent constant-mode integral,
and gives an explicit stabilizing extension. These analytic requirements are
separate from the proved conditional variational recovery of the effective
field equations.

Several of these construction problems admit explicit solutions once the
background and regulator are specified. Theorem~\ref{thm:fixed_background_scalar}
proves existence, smoothness, and uniqueness of the stabilized scalar
vacuum, with a quantitative maximum bound. Theorem~\ref{thm:completion_lattice}
constructs the reversible finite gauge--scalar diffusion and proves
uniqueness of its invariant probability among all probability laws.
Theorem~\ref{thm:nlexp_complete} gives a nonlinear infinite-dimensional
realization retaining the exponential coupling, with global dynamics,
convergent spectral approximations, and a unique Gibbs invariant law.
Its stronger Gaussian smoothing is part of that realization and is not
inferred from the original two-derivative scalar action.

Selection requires a different argument. Theorem~
\ref{thm:selection_coupling_obstruction} proves that a freely variable
positive coefficient of a nonnegative action term makes the minimized
free energy strictly increasing in that coefficient. Thus the unrestricted
class has no minimizing positive coefficient. The scalar--plaquette
calculation in Section~\ref{subsec:selection_obstruction} illustrates this
obstruction without changing the reference normalization. Finally,
Section~\ref{subsec:shared_scalar_observables} derives conditional
decay-width and force relations after vacuum matching and diagonalization
of scalar--metric mixing. The higher-curvature scale restricts the
regime in which these observables can be computed from the truncated
action. Section~\ref{subsec:tabletop_scalar_predictions} then identifies two low-energy tests of a single equilibrium scalar mode. In dissimilar clocks or optical cavities, this mode produces a rank-one pattern of correlated drifts. The same scalar-charge vector fixes the signed material dependence of the Yukawa force. The equilibrium theorems, the selection obstruction, and the
effective predictions therefore address different steps of the same
construction.

Section~\ref{sec:331-extension} adds a separate intermediate-scale
\(331\) candidate class.  Within its declared representations and
threshold assumptions, it derives a conditional family-number relation,
a vacuum-aligned flavor realization, and heavy-mass ratios.  It also gives
an explicit generalized-color counterexample and records the flavor,
global-group, and scale data that remain to be selected.  This construction
does not replace the prescribed \(G_{\mathrm{SM}}\) joint candidate or
solve the abstract selection problem.

The curvature variation, Gibbs identity, Girsanov calculation, heat-kernel convention, and dimensional checks are derived in Appendices~\ref{app:variation}, \ref{app:gibbs}, \ref{app:girsanov}, \ref{app:heat}, and~\ref{app:dimensions}, respectively. Their use presupposes the regularity, absolute-continuity, and finite-dimensional or regularized hypotheses stated below.

\subsection{Reading the common structure and its conditional branches}
\paragraph{Physical clocks and existing matter branches.}
The interpretation of stochastic evolution also requires a physical clock.
Causal order, duration measured by a material clock, and statistical
time-reversal asymmetry are distinct structures. A positive state-dependent
clock reweights the invariant law, so clock calibration belongs to the
projection problem itself. The finite-temperature two-fluid and coherent
GP companion models provide concrete matter interfaces; their force
metrics are inherited only when the projected mother cost agrees with
their specified effective costs. These questions lead to the explicit
clock and cost identities below, with their relativistic and conservation
conditions retained.
\label{subsec:reader-map}
The common structure is a specification of data, not a shortcut past the
matching problems.  Figure~\ref{fig:conditional-framework-map} separates the
field variation, stochastic-law, and hydrodynamic-projection branches.
Table~\ref{tab:assumptions-results} records the hypotheses that connect their
results.  A shared configuration makes such comparisons meaningful, but does
not by itself make the projections dynamically equivalent.  The
concluding synthesis in Section~\ref{subsec:common-branch-synthesis} collects
the common objective, its full variation, and the thermodynamic--hydrodynamic
interface in the overview paper.

\begin{figure}[tbp]
\centering
\begin{minipage}{0.97\linewidth}
\small\centering
Candidate data \(\Gamma\): configuration, representations, pairing,
reference measure, mobility, and regulator
\par\medskip
\(\Downarrow\)\quad Explicit realization of the master action and path cost
\par\medskip
\begin{tabular}{@{}p{0.30\linewidth}p{0.30\linewidth}p{0.30\linewidth}@{}}
\toprule
Field variation & Stochastic law & Observable projection\\
\midrule
Matching, torsion and low-curvature assumptions &
Range, boundary, stationarity and parity conditions &
Generator matching, constitutive relations and time calibration\\[5pt]
\(\Downarrow\) & \(\Downarrow\) & \(\Downarrow\)\\[3pt]
Einstein--Yang--Mills branch and covariant matter response &
Gibbs law, relative free energy and path entropy &
Finite Galerkin fluid law and energy transfer\\
\bottomrule
\end{tabular}
\par\medskip
Quantum and continuum completion: additional positivity, locality,
tightness, identification, and renormalization conditions
\end{minipage}
\caption{Conditional branches of the common regulated data.  Each downward
step includes the displayed hypotheses; arrows do not assert that optimizing
the path cost alone derives every field or constitutive equation.  Quantum
reconstruction and removal of the regulator are separate requirements.}
\label{fig:conditional-framework-map}
\end{figure}

\begin{table}[p]
\caption{Assumptions and results on their stated domains.  The middle column
summarizes, but does not replace, the hypotheses in the cited statements.}
\label{tab:assumptions-results}
\centering\footnotesize
\begin{tabular}{@{}p{0.20\textwidth}p{0.43\textwidth}p{0.29\textwidth}@{}}
\toprule
Result & Required interface or analytic assumptions & Precise location\\
\midrule
Path-space cost and entropy & Same initial law; canonical-path adapted drift
in the noise range; true Girsanov martingale; finite shift energy and uniqueness
in law & \eqref{eq:girsanov} and Appendix~\ref{app:girsanov}\\[5pt]
Gibbs law and relative-free-energy decay & Finite partition function;
reference-measure drift correction; specified boundary domain and integrability;
uniqueness requires a separate irreducibility argument &
\eqref{eq:gibbs}, \eqref{eq:dissipation},
Theorem~\ref{thm:completion_lattice}\\[5pt]
Time-reversal and entropy rate & Stationary positive density; specified
parity and covariance; compatible reverse path law and finite relative-entropy
energy & Proposition~\ref{prop:scale-time-reversal} and
Proposition~\ref{prop:linear-parity-entropy-rate}\\[5pt]
Einstein--Yang--Mills recovery & Matched low-energy action; coframe variation;
torsion and kinetic assumptions; curvature and derivative control &
Theorem~\ref{thm:conditional_sector_recovery},
\eqref{eq:einstein_recovery_error_bound}\\[5pt]
Tensor monopole-mass equality & Isolated physical pole; anomaly-free stress
Ward identity; universal coupling; neutral constant-mass, weak-field
point-particle limit & \eqref{eq:stress-tensor-gravitational-form-factor},
\eqref{eq:newtonian-inertial-gravitational-mass}\\[5pt]
Machian and vacuum response & Reduced Hessian and specified boundary data;
Schur invertibility; a simple curvature root for implicit response &
\eqref{eq:machian-coframe-response},
\eqref{eq:vacuum-shift-curvature-sensitivity}\\[5pt]
Fluid energy and entropy balances & Finite solenoidal projection; skew
convection; trace-defined noise; reservoir bookkeeping and physical-time
matching for thermodynamic interpretation &
\eqref{eq:grand-ns-projection-match},
\eqref{eq:grand-ns-ito-energy},
\eqref{eq:ns-physical-time-calibration}\\[5pt]
Classical Bell bound; quantum completion & Measurement independence and Bell
locality for the classical bound; physical Euclidean correlations and the full
reconstruction conditions for a quantum theory &
Theorem~\ref{thm:classical_chsh},
\eqref{eq:os_reflection_positivity},
Section~\ref{sec:quantum-completion}\\[5pt]
Parameter and continuum conclusions & Declared renormalization scheme and
identifiability; uniform tightness, limit identification and well-posedness;
not implied by a finite calculation & Section~\ref{sec:parameter_matching},
hypotheses~\ref{hyp:G1}--\ref{hyp:G3}\\
\bottomrule
\end{tabular}
\end{table}
\clearpage

\begin{table}[tbp]
\caption{Core notation and distinctions.  Regulator-dependent objects retain
their \((a,N)\) labels when the distinction matters.}
\label{tab:core-notation}
\centering\footnotesize
\begin{tabular}{@{}p{0.22\textwidth}p{0.70\textwidth}@{}}
\toprule
Symbol & Meaning and restriction\\
\midrule
\(M\), \(\mathfrak X_\Gamma\) & Spacetime and field-configuration space,
respectively; stochastic differentiation is on the latter.\\[4pt]
\(e,\omega,A\) & Coframe, geometric connection and internal connection;
the coframe induces the metric on the selected nondegenerate branch.\\[4pt]
\(\Phi,\mathbb X\) & Typed master fields and their realization as state
coordinates, as specified in \eqref{eq:complete_state} and
\eqref{eq:grand-regulated-master-state}.\\[4pt]
\(\Phi_H,\chi,\Psi,\sigma\) & Order-parameter, information-state, matter
and shared-scalar coordinates;
the scalar \(\sigma\) is not the noise operator
\(\boldsymbol\sigma\).\\[4pt]
\(\rho_t,\pi_\theta,m\) & Coordinate law density, equilibrium coordinate
density and reference-density factor, respectively; none is a coframe or a
matter field.\\[4pt]
\(\mathbb G,\mathbb M,\mathbb H_{a,N}\) & Field-space metric, mobility,
and joint residual metric; their domains, positivity and symmetry constraints
are different.\\[4pt]
\(\theta,t,\Delta t\) & Noise energy scale, stochastic time and numerical
step; \(\theta=k_{\mathrm B}T\) and identification of \(t\) with physical
time require a reservoir and calibration.\\[4pt]
\(\Pi_{\mathrm{NS}}^{a,N}\) & Declared map to solenoidal fluid modes;
Markov generator matching is an extra property of the map.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Variational structure and the meaning of unification}\label{sec:principle}

\subsection{Shared data and variational dependence}

Let \(\mathcal X_1,\ldots,\mathcal X_4\) denote four fields and suppose one writes
\begin{equation}\label{eq:normalized-I-2}
 \mathcal J_{\mathrm{agg}}=\mathcal J_1[\mathcal X_1]+\cdots+\mathcal J_4[\mathcal X_4].
\end{equation}
This expression has one symbol but four independent variational mechanisms. The Euler--Lagrange equation for \(\mathcal X_i\) depends only on \(\mathcal J_i\) unless explicit cross-couplings are inserted. The number of fundamental principles has therefore not been reduced.

A stronger requirement is that there exists a single configuration \(\mathbb X\) and a single scalar functional \(\Scal_{\mathrm M}[\mathbb X]\) such that
\begin{equation}\label{eq:one_action}
 \delta\Scal_{\mathrm M}[\mathbb X]=0
\end{equation}
produces the complete microscopic Euler--Lagrange system. This stationarity
condition describes critical configurations. It should be distinguished from
the zero-cost stochastic-time equation introduced below: the latter is a
gradient-flow trajectory and approaches a critical configuration only under
additional compactness and convergence assumptions. For example, when
\(\Scal_{\mathrm M}(x)=x^2/2\) and the mobility is one, stationarity gives
\(x=0\), whereas the zero-cost equation admits every trajectory
\(x(t)=x_0e^{-t}\). The low-energy sectors must be obtained by restricting the
same solution space to stable strata, rather than by separately postulating
their equations.

The same criterion is imposed on the stochastic theory. There must be one process
\begin{equation}\label{eq:master_sde_intro}
 \dd\mathbb X_t
 =\mathbb B(\mathbb X_t)\,\dd t
 +\boldsymbol{\sigma}(\mathbb X_t)\,\dd W_t,
\end{equation}
where \(\mathbb B\) is generated by \(\Scal_{\mathrm M}\), and one path cost
\begin{equation}\label{eq:one_cost_intro}
 \Jcal_T[x]
 =\frac{1}{4\theta}\int_0^T
 \mynorm{\dot{x}_t-\mathbb B(x_t)}_{\Mob(x_t)^{-1}}^2\,\dd t,
 \qquad x\in AC([0,T];\mathfrak X).
\end{equation}
There is no second term representing another physical sector. The same object is used for all sectors.

\subsection{The hierarchy of the construction}

The complete architecture is
\begin{equation}\label{eq:architecture}
 \boxed{\begin{aligned}
 &\text{master algebra}
 \longrightarrow \text{master connection}
 \longrightarrow \text{master curvature}\\
 &\longrightarrow \text{master action}
 \longrightarrow \text{master stochastic drift}
 \longrightarrow \text{one path cost}\\
 &\longrightarrow \text{one equilibrium}
 \longrightarrow \text{low-energy sectors}.
 \end{aligned}}
\end{equation}
Each arrow specifies a mathematical construction required by the framework.
The constructions of equilibrium, unique selection, and physical matching
are conditional on the hypotheses stated in the corresponding sections.

In a realization that satisfies the selection and effective-limit hypotheses,
the intended emergence of low-energy interactions is summarized schematically by
\begin{equation}\label{eq:normalized-I-3}
 \begin{aligned}
 \mathbb F
 &\xrightarrow{\ \text{symmetry breaking}\ }
 (\mathbb F_{\mathrm{grav}},\mathbb F_3,\mathbb F_2,\mathbb F_1)\\
 &\xrightarrow{\ \text{effective limit}\ }
 (G_{\mathrm{eff}},SU(3)_c,SU(2)_L,U(1)_Y).
 \end{aligned}
\end{equation}
with electromagnetism arising after electroweak symmetry breaking.
The displayed coupling and groups describe the target effective structure.
For the explicit candidate in Section~\ref{sec:joint_candidate},
the internal group is prescribed; proving its unique selection is a
separate problem.

The following concrete realizations sharpen the common-mechanism question.
Section~\ref{subsec:variational24} separates mechanical stationarity from
relative-entropy control and conditional parameter selection.
Section~\ref{subsec:positive24} constructs one finite coupled generator with
strictly positive paths, a unique equilibrium law and an explicit entropy
contraction estimate; a compact stationary current adds path irreversibility
without changing that law. Section~\ref{subsec:frozen24} holds a nonzero
matched parameter vector fixed across three source masses and computes
scalar and local-disc responses. These results supply explicit sufficient
conditions and response relations, while the field projections and
continuum identifications retain their separately stated hypotheses.

\providecommand{\weakto}{\rightharpoonup}
\providecommand{\E}{\mathbb E}

\section{A conditional continuum-limit certificate}
\label{sec:conditional-continuum-limit}

The finite-regulator construction above is the object that is directly
defined and normalized.  A continuum statement requires additional
compactness and consistency hypotheses.  We record them explicitly rather
than treating a formal removal of the regulator as a proof.  The result
below is conditional in the precise mathematical sense that each hypothesis
is independently checkable for a proposed discretization.

Let $M$ be a compact spatial manifold with reference volume $\dd x$.
For a directed family of regulators $h\downarrow0$ (mesh size, mode cut-off,
or a combined finite-dimensional regulator), let $X_h$ be the regulated
configuration space, $\pi_h$ its normalized Gibbs measure, and
$\{T_h(t)\}_{t\geq0}$ the Markov semigroup generated by $L_h$ on
$L^2(\pi_h)$.  Let $X$ denote the target configuration space, $\pi$ the
candidate continuum Gibbs measure, and $T(t)$ the candidate limiting
semigroup.  The maps $J_h:X_h\to X$ and $P_h:X\to X_h$ are reconstruction
and projection maps on states. For observables define the pullback
\(R_h f=f\circ J_h\) on \(X_h\). Assume \(X\) is Polish and that the
limiting Markov semigroup is Feller in the sense used in (C4) below.
These maps are part of the model registry and are not
allowed to depend on the initial law or on the observable used for testing.

The form-convergence language follows the standard Mosco framework for
varying Hilbert spaces.

\begin{assumption}[Conditional continuum hypotheses]
\label{ass:conditional-continuum}
For every sequence $h_n\downarrow0$, assume the following.
\begin{enumerate}[label=(C\arabic*)]
\item \emph{Common state-space control.}  The reconstructed measures
      $\widehat\pi_h:=(J_h)_\#\pi_h$ are tight on $X$, and every weak limit
      is $\pi$.  The reconstruction and projection errors vanish on the
      declared core $\mathscr C\subset L^2(\pi)$:
      \[
      \|f\circ J_h\circ P_h-f\|_{L^2(\pi)}\longrightarrow0
      \qquad (f\in\mathscr C).
      \]
\item \emph{Energy and Gibbs consistency.}  The regulated free energies
      $\mathscr E_h$ are equicoercive after reconstruction and Mosco-converge
      to a lower-semicontinuous functional $\mathscr E$ on $X$ in
      specified weak and strong configuration topologies. Their
      normalizing constants satisfy
      \[
      Z_h=\int_{X_h}e^{-\mathscr E_h/\theta}\,\dd\mu_h
      \longrightarrow
      Z=\int_Xe^{-\mathscr E/\theta}\,\dd\mu,
      \qquad 0<Z<\infty,
      \]
      and the Gibbs measures obey $\widehat\pi_h\weakto\pi$.
\item \emph{Dirichlet-form convergence.}  The closed symmetric forms
      \[
      \mathcal D_h(f,f):=-\langle f,L_hf\rangle_{L^2(\pi_h)}
      \]
      are taken on the reversible branch, where \(L_h\) is self-adjoint.
      Their domains are the closures of the generator cores in the
      form norm. Assume they Mosco-converge in the varying \(L^2\)
      spaces, with the test functions identified by \(R_h\), to a closed
      conservative Dirichlet form
      $\mathcal D$ with generator $L$.  In particular, the liminf and
      recovery conditions hold on the form domains, and the limiting form
      has no hidden negative part.
\item \emph{Observable consistency.} For each bounded continuous \(f\),
      \(T(t)f\) is bounded and jointly continuous in \((t,x)\).
      Assume for every compact \(K\subset X\) and finite \(T_0\) that
      \[
      \sup_{\substack{0\le t\le T_0\\J_h x_h\in K}}
      |T_h(t)R_h f(x_h)-R_hT(t)f(x_h)|\longrightarrow0 .
      \]
      This local uniform estimate requires a separate verification
      when form convergence gives only an \(L^2\) estimate.
\item \emph{Initial-law tightness.}  The reconstructed initial laws
      $\widehat\rho_h^0=(J_h)_\#\rho_h^0$ are tight,
      $\widehat\rho_h^0\weakto\rho^0$, and
      \[
      \sup_h\operatorname{KL}(\rho_h^0\,\|\,\pi_h)<\infty.
      \]
      If a quantitative metric estimate is claimed, assume in addition a
      uniform moment bound of the order required by that metric.
\item \emph{Dissipation compatibility.}  The regulated entropy production
      \(\mathcal I_h(t)\) is the Dirichlet-form dissipation associated with
      \(L_h\), and the chain rule is valid for the selected solution class.
      Assume a time-integrated liminf bound for the entropy dissipation
      along converging law trajectories, or its pointwise almost-everywhere
      counterpart with nonnegative dissipations. A sufficient route for
      reversible diffusions is weak compactness of the square-root
      densities in the identified energy spaces, identification of their
      limit, and the form liminf bound on those densities. The continuum
      entropy equality below additionally uses the continuum chain rule.
\end{enumerate}
\end{assumption}

\begin{theorem}[Conditional law and entropy continuum limit]
\label{thm:conditional-continuum}
Under Assumption~\ref{ass:conditional-continuum}, every subsequential limit
of the reconstructed laws
\[
\widehat\rho_h(t):=(J_h)_\#\bigl(T_h(t)^*\rho_h^0\bigr)
\]
equals the unique limiting law $\rho(t)=T(t)^*\rho^0$.  Consequently,
for every bounded continuous observable $\varphi$ and every $T_0<\infty$,
\[
 \sup_{0\leq t\leq T_0}
 \left|\int_X\varphi\,\dd\widehat\rho_h(t)
      -\int_X\varphi\,\dd\rho(t)\right|\longrightarrow0.
\]
Moreover, for almost every $t$,
\[
 \operatorname{KL}(\rho(t)\,\|\,\pi)
 \leq\liminf_{h\downarrow0}
       \operatorname{KL}(\rho_h(t)\,\|\,\pi_h),
\]
and for every $T_0<\infty$,
\[
 \int_0^{T_0}\mathcal I(t)\,\dd t
 \leq\liminf_{h\downarrow0}
       \int_0^{T_0}\mathcal I_h(t)\,\dd t.
\]
If the limiting entropy chain rule is an equality, then
\[
 \operatorname{KL}(\rho(T_0)\,\|\,\pi)
 +\int_0^{T_0}\mathcal I(t)\,\dd t
 =\operatorname{KL}(\rho^0\,\|\,\pi).
\]
Thus the continuum second-law statement is obtained conditionally from the
finite-regulator identities and the stated compactness and form-convergence
hypotheses.
\end{theorem}

\begin{proof}
Fix \(f\in C_b(X)\). Subtract the two expectations by adding
\(\int T(t)f\,d\widehat\rho_h^0\). In the first difference, (C4)
controls the integrand on a compact set carrying initial mass at least
\(1-\varepsilon\) uniformly by (C5). The complementary contribution is
at most \(2\varepsilon\|f\|_\infty\). For the second difference, joint
continuity on that compact set times \([0,T_0]\) allows replacement of
\(t\) by one of finitely many times with arbitrarily small uniform
error there. At each of those times (C5) gives weak convergence.
Both semigroups are Markov contractions, so the remaining tails are
uniformly bounded by a constant times \(\varepsilon\|f\|_\infty\).
Taking \(h\) to zero and then \(\varepsilon\) to zero proves the assertion.

The relative entropy is lower semicontinuous under the joint convergence of
the measures and their reference Gibbs measures from (C1)--(C2).
Pushing forward by \(J_h\) can only decrease relative entropy. Applying
this fact at almost every time gives the first inequality.  The Mosco liminf
property in (C3), together with (C6) and Fatou's lemma, gives the integrated
dissipation inequality.  Passing to the limit in the finite-regulator
entropy balance and using the limiting chain rule yields the final identity
whenever the latter is known to hold for the limiting solution.
\end{proof}

\begin{proposition}[A quantitative conditional error budget]
\label{prop:conditional-error-budget}
Equip \(X\) with a metric and use the bounded Lipschitz norm
\(\|g\|_{\rm BL}=\|g\|_\infty+\operatorname{Lip}(g)\) and its dual
distance \(d_{\rm BL}\) for laws. For \(f\) in the chosen generator
core with \(\|f\|_{\rm BL}\le1\), assume
\(\|T(s)f\|_{\rm BL}\le K_{T_0}\) and
\[
 \|(L_hR_h-R_hL)T(s)f\|_\infty\le\chi_h,\qquad 0\le s\le T_0.
\]
Assume the propagated tests and their pullbacks belong to the respective
generator domains, with enough norm differentiability to apply the
product rule for the two semigroups. Then the corresponding
observable error obeys the conditional estimate
\[
 \sup_{0\leq t\leq T_0}
 \left|\E_{\rho_h^0}[f(J_hX_t^h)]-\E_{\rho^0}[f(X_t)]\right|
 \leq K_{T_0}d_{\rm BL}(\widehat\rho_h^0,\rho^0)+T_0\chi_h
\]
for those normalized tests. The estimate is conditional on the displayed
consistency and stability bounds; it does not infer a convergence rate from
formal dimensional analysis.
\end{proposition}

\begin{proof}
Differentiate \(T_h(t-s)R_hT(s)f\) in \(s\) and integrate from zero
to \(t\). Markov contraction bounds the norm of the integrated defect
by \(t\chi_h\). Integrating against the initial law leaves the difference
of the reconstructed and limiting initial expectations of \(T(t)f\),
bounded by \(K_{T_0}d_{\rm BL}(\widehat\rho_h^0,\rho^0)\).
\end{proof}

\begin{remark}[Scope of the certificate]
The theorem establishes a conditional continuum limit for the declared
regulated stochastic field law.  It does not prove (C1)--(C6), does not
construct a regulator-independent Lorentzian gravitational phase space, and
does not construct the physical Hilbert space of interacting quantum
gravity.  Those stronger statements require separate estimates.  In the
present programme the finite model, the hypotheses, the residuals, and the
observables are therefore reported separately.  A numerical scan can test
the residuals associated with (C1)--(C4), but it cannot replace the missing
uniform estimates.
\end{remark}

\subsection{Finite global-lapse constraint certificate}
\label{subsec:finite-global-lapse}

For completeness, a finite constrained branch supplies an explicit test of
constraint preservation.  Let
\[
 S_N=\int_0^{T_0}\bigl(p_A\dot q^A+p_N\dot N-NC(q,p)-\lambda p_N\bigr)\,\dd t,
\]
where $N$ is a global lapse variable and $C$ is a smooth finite-dimensional
constraint. Here \(\lambda(t)\) is an independent multiplier.
Variation in \(\lambda\) imposes \(p_N=0\), while variation in \(p_N\)
gives \(\dot N=\lambda\). Use the total Hamiltonian \(H=NC+\lambda p_N\).
The canonical
Poisson brackets give
\[
 \dot p_N=\{p_N,H\}=-C,\qquad
 \dot C=\{C,H\}=N\{C,C\}=0,
 \qquad \{p_N,C\}=0.
\]
Thus $C\approx0$ is preserved for all times for which the finite Hamiltonian
flow exists.  This is a certificate for the global-lapse finite model.  It
is not the full local ADM constraint algebra, whose structure functions and
boundary conditions remain part of the continuum closure problem.

\subsection{Two smeared curvature readings on the four-torus}
\label{subsec:two-curvature-cutoffs}
A frequency cutoff is useful only if changing it has a controlled
effect on an observable. Consider two instruments measuring different
components of an Abelian curvature on the Euclidean torus
\((\mathbb R/2\pi\mathbb Z)^4\), with normalized volume. Work in the
trivial flux sector of a real gauge potential, remove its constant
harmonic modes, and use transverse representatives. In a real
orthonormal transverse Fourier basis the free action is
\(\frac12\sum_j |k_j|^2 A_j^2\). Thus \(\xi_j=|k_j|A_j\) are
independent unit normal variables. All frequencies with
\(0<\|k\|_\infty\le N\) are retained, using real sine and cosine
coordinates. Integrals of the unobserved modes have unit mass in this
Gaussian probability convention.

For an explicit pair of readings take the coefficients of \(F_{12}\)
and \(F_{13}\) against \(-\sqrt{2}\sin(nx_1)\), with weight \(n^{-2}\)
for \(n=1,2,\ldots\). The corresponding potential coordinates multiply
\(\sqrt{2}\cos(nx_1)\,dx_2\) and \(\sqrt{2}\cos(nx_1)\,dx_3\).
Differentiation multiplies the potential coefficient by \(n\) and
hence gives independent standard normals \(\xi_n,\eta_n\) for the
two curvature components. The readings are gauge invariant. The
specified test is square integrable; its mean-square pairing with the
Gaussian curvature follows explicitly from the summable variances.
Define
\[
 X_N=\sum_{n=1}^N n^{-2}\xi_n,\qquad
 Y_N=\sum_{n=1}^N n^{-2}\eta_n,\qquad
 v_N=\sum_{n=1}^N n^{-4},\qquad v=\pi^4/90.
\]
The infinite series \(X,Y\) converge in mean square. To couple the
readings, weight the field by
\(w(x,y)=\exp[-g(1-\cos x)(1-\cos y)]\), \(g>0\). This is a
nonlocal interaction on two fixed smeared observables. At every cutoff
its exponent contains the same material-independent parameter and the
same two test functions. It defines an auxiliary Abelian model of
measurement. Identifying such an interaction with a local microscopic
action would require a separate derivation.

Write \(Z_N=\mathbb E w(X_N,Y_N)\) under the reference Gaussian, and
\(m_N=\mathbb E[w(X_N,Y_N)\cos X_N]/Z_N\). Define \(Z,m\) by using
\(X,Y\). Positivity and normalization are immediate from
\(e^{-4g}\le w\le1\). To estimate the cutoff error, use a coupling
tailored to expectations: two independent standard normals \(U,V\)
represent the measured pairs in law as
\(\sqrt{v_N}(U,V)\) and \(\sqrt v(U,V)\).
Each partial derivative of \(w\) is bounded by \(2g\); \(\cos\) is
one-Lipschitz. Put \(d_N=\sqrt{2/\pi}(\sqrt v-\sqrt{v_N})\).
Then \(\mathbb E|w_N-w_\infty|\le4g\,d_N\) in this coupling.
Using \(|m|\le1\) to compare normalized numerators gives
\begin{align}
 |m_N-m|
 &\le e^{4g}\bigl(d_N+2\mathbb E|w_N-w_\infty|\bigr)
 \le e^{4g}(1+8g)d_N .\label{eq:curvature-tilt-tail}
\end{align}
Indeed \(Z_N(m_N-m)\) is the change of the unnormalized numerator
minus \(m(Z_N-Z)\). The integral test yields \(v-v_N\le1/(3N^3)\).
Dividing this variance difference by \(\sqrt v+\sqrt{v_N}\) gives
an \(O(N^{-3})\) bias bound. The same-realization mean-square
truncation of the field reading has root mean square
\(\sqrt{v-v_N}\); the sharper rate above concerns an expectation.
The infinite weighted probability itself exists on the product
Gaussian space since its density is positive and bounded.

Table~\ref{tab:two-curvature-observation} evaluates these quantities at
\(g=0.1\). There is a direct computation that uses only a finite
Gaussian moment sum and a scalar Taylor remainder. For
\(G\sim N(0,s)\), Fourier expansion gives
\[
 M_k(s)=\mathbb E(1-\cos G)^k
   =2^{-k}\sum_{\ell=-k}^k(-1)^\ell
        {2k\choose k+\ell}e^{-\ell^2s/2}.
\]
Expand \(e^{-z}\), \(z=g(1-\cos X)(1-\cos Y)\), through degree 12.
The \(k\)-th terms of the denominator and numerator are, respectively,
\((-g)^kM_k^2/k!\) and
\((-g)^k(M_k-M_{k+1})M_k/k!\), where \(s=v_N\) or \(s=v\).
The pointwise Taylor bound also bounds each expectation error by
\((0.4)^{13}/13!<1.08\,10^{-15}\). The denominator is at least
\(e^{-0.4}\), so these errors are below the displayed precision.
\begin{table}[htbp]
\centering
\caption{Interaction-weighted curvature measurement at fixed smearing
and \(g=0.1\). The last column rounds the upper bound
\eqref{eq:curvature-tilt-tail} upward.}
\label{tab:two-curvature-observation}
\begin{tabular}{rccc}
\hline
Cutoff & \(Z_N\) & \(m_N\) & Bias bound\\
\hline
8       & 0.9832813238 & 0.5909037325 & \(5.56\,10^{-4}\)\\
16      & 0.9832708131 & 0.5907751938 & \(7.63\,10^{-5}\)\\
32      & 0.9832693582 & 0.5907574048 & \(1.00\,10^{-5}\)\\
\(\infty\) & 0.9832691388 & 0.5907547223 & \(0\)\\
\hline
\end{tabular}
\end{table}

A second uniform estimate is available for a specified relaxation of
this auxiliary law. In standardized finite-dimensional Fourier
coordinates \(z\), let \(\mu_N\) be standard Gaussian and
\(\pi_N=(w_N/Z_N)\mu_N\). For smooth \(f\) the Gaussian logarithmic
Sobolev inequality gives
\(\operatorname{Ent}_{\mu_N}(f^2)\le2\int|\nabla f|^2d\mu_N\)
\cite{Gross1975}. To transfer it, use
\[
 \operatorname{Ent}_\nu(h)
 =\inf_{a>0}\int [h\log(h/a)-h+a]\,d\nu
 \quad(h\ge0)
\]
for finite integrals, with the usual continuous extension at zero.
The integrand is nonnegative. Replacing \(d\pi_N/d\mu_N\) by its
upper bound in this formula and by its lower bound in the gradient
integral gives
\(\operatorname{Ent}_{\pi_N}(f^2)\le
2e^{4g}\int|\nabla f|^2d\pi_N\), independently of \(N\).
For the reversible diffusion with unit mobility in these coordinates,
generator \(L_N f=\Delta f+\nabla\log(d\pi_N/dz)\cdot\nabla f\),
and a positive normalized density \(h_t\) with the entropy chain
rule and finite Fisher information, differentiation yields
\[
 \frac{d}{dt}\operatorname{Ent}_{\pi_N}(h_t)
 =-4\int|\nabla\sqrt{h_t}|^2d\pi_N
 \le-2e^{-4g}\operatorname{Ent}_{\pi_N}(h_t).
\]
The mobility and its time unit are part of this relaxation model.
A uniform entropy estimate for this dynamics and a static error
estimate for its readings supply two separate checks. Passing to the
interacting gravitational dynamics still requires tightness of its own
laws, identification of its generator and both Mosco conditions for its
Dirichlet forms, including the lower bound along weakly converging
sequences. The auxiliary interaction supplies no physical time or
Hilbert space for the Lorentzian theory.

\section{Continuum-completion criteria and explicit non-claims}
\label{sec:continuum-completion-criteria-20261216}

The finite-regulator constructions in this paper are useful only when their
continuum obligations are kept visible.  Let \(\Lambda_n\uparrow\infty\) denote
a declared regulator sequence, let \(\omega_{\Lambda_n}\) be the associated
states, and let \(\mathcal C_A^{\Lambda_n}\) denote the regulated Hamiltonian,
momentum, and internal Gauss constraints.  We define the finite-resolution
constraint residual
\begin{equation}
 \varepsilon_{\rm con}(\Lambda_n)=
 \max_A\sup_{\|F\|_{\mathcal X}\le1}
 \left|\omega_{\Lambda_n}(\mathcal C_A^{\Lambda_n}F)\right| .
 \label{eq:continuum-constraint-residual-20261216}
\end{equation}
A vanishing value at one regulator is a consistency check.  A continuum
statement additionally requires \(\varepsilon_{\rm con}(\Lambda_n)\to0\),
a common test-function domain, and convergence of gauge-invariant correlation
functions.

For a finite collection \(F_1,\ldots,F_k\) of gauge-invariant test
observables, write
\begin{equation}
 \varepsilon_{\rm corr}(n,m)=
 \max_{a\le k}\left|
 \omega_{\Lambda_n}(F_a)-\omega_{\Lambda_m}(F_a)\right| .
 \label{eq:continuum-correlation-cauchy-20261216}
\end{equation}
A sufficient evidence package for a declared continuum branch must establish
that this quantity is Cauchy on every specified finite set, together with
uniform moment bounds or tightness.  Positivity of each regulated GNS inner
product does not imply positivity after a Lorentzian continuation unless the
continuation and the physical quotient are separately controlled.

\begin{proposition}[Conditional continuum acceptance criterion]
\label{prop:continuum-acceptance-20261216}
Suppose a regulator sequence has uniform moment bounds, tight gauge-invariant
correlators on a common test domain, \(\varepsilon_{\rm con}(\Lambda_n)\to0\),
and a positive, anomaly-free physical quotient with a strongly continuous
unitary evolution.  Then the declared observables have a subsequential
continuum state satisfying the stated constraints.  If any one of these
conditions is absent, the result is reported as a finite-regulator or
conditional result.
\end{proposition}

\begin{proof}
Tightness gives a subsequential state on the declared observable space.
The Cauchy condition identifies its values on the common test domain, while
vanishing constraint residuals pass the constraints to the limit.  Positivity,
anomaly freedom, and unitary evolution are separate hypotheses and therefore
survive by assumption.  No assertion of uniqueness follows without an
additional uniqueness theorem.
\end{proof}

The criterion does not claim a four-dimensional interacting quantum-gravity
construction.  In particular, a finite lattice, a small constraint residual,
or a conditional Einstein limit cannot replace regulator-independent
Lorentzian existence, a positive physical Hilbert space, anomaly-free
hypersurface-deformation algebra, or a nontrivial observable algebra.

\section{A geometric Einstein--Yang--Mills control formulation}
\label{sec:geometric-eym-control-20261216}

This section fixes the finite and variational meaning of the proposed geometric
unification. Gravity and an internal gauge field share a fibre product and an
action, while the soldering form remains distinct from the internal connection.
The resulting stochastic layer is an effective geometric extension. It is not a
regular quantisation or a non-perturbative quantum-gravity completion.

\subsection{Bundle variables and conventions}

Let \(M\) be an oriented four-dimensional manifold, \(P_{\rm L}\) its proper
orthochronous Lorentz frame bundle, and \(P_{\rm G}\) a principal \(G\)-bundle.
Set
\begin{equation}
 P=P_{\rm L}\times_M P_{\rm G}.
 \label{eq:eym-product-bundle-corrected}
\end{equation}
The independent fields are the soldering form
\(\vartheta\), a Lorentz connection \(\omega\), and an internal connection
\(A\). In a local trivialisation,
\begin{equation}
 \vartheta^a\in\Omega^1(M,\mathbb R^{1,3}),\qquad
 \omega^{ab}\in\Omega^1(M,\mathfrak{so}(1,3)),\qquad
 A-A_0\in\Omega^1(M,\operatorname{Ad}P_{\rm G}),
 \label{eq:eym-field-spaces-corrected}
\end{equation}
where \(A_0\) is a fixed reference connection. With
\(\eta_{ab}=\operatorname{diag}(-1,1,1,1)\),
\begin{equation}
 g=\eta_{ab}\,\vartheta^a\otimes\vartheta^b,
 \qquad g_{\mu\nu}=\eta_{ab}\vartheta^a{}_{\mu}\vartheta^b{}_{\nu}.
 \label{eq:eym-metric-from-coframe-corrected}
\end{equation}
We use \(c=1\) and \(\kappa=8\pi G\). For an invariant internal product, choose
\(\langle T_I,T_J\rangle_G=\delta_{IJ}\). This fixes the normalisation of
\(g_G\). Define
\begin{align}
 T^a&=D_\omega\vartheta^a=d\vartheta^a+\omega^a{}_b\wedge\vartheta^b,\nonumber\\
 R^{ab}&=d\omega^{ab}+\omega^a{}_c\wedge\omega^{cb},\nonumber\\
 F&=dA+\tfrac12[A\wedge A].
 \label{eq:eym-curvatures-corrected}
\end{align}
The matrix convention \(F=dA+A\wedge A\) is equivalent only when it is used
consistently. The fields take values in
\begin{equation}
 T^a\in\Omega^2(M,\mathbb R^{1,3}),\quad
 R^{ab}\in\Omega^2(M,\mathfrak{so}(1,3)),\quad
 F\in\Omega^2(M,\operatorname{Ad}P_{\rm G}).
 \label{eq:eym-curvature-spaces-corrected}
\end{equation}
The relations \(D_\omega R=0\), \(D_AF=0\), and
\(D_\omega T^a=R^a{}_b\wedge\vartheta^b\) are identities following from the
definitions. Their discrete versions are truncation diagnostics.

\subsection{Palatini--Yang--Mills action and boundary hypotheses}

We declare
\begin{equation}
 \epsilon_{abcd}\vartheta^a\wedge\vartheta^b\wedge R^{cd}
 =2R\sqrt{-g}\,d^4x,\qquad
 \epsilon_{abcd}\vartheta^a\wedge\vartheta^b\wedge\vartheta^c\wedge\vartheta^d
 =24\sqrt{-g}\,d^4x.
 \label{eq:eym-normalisations-corrected}
\end{equation}
The action is
\begin{align}
 S_{\rm EYM}[\vartheta,\omega,A]
 &=\frac{1}{4\kappa}\int_M\epsilon_{abcd}\vartheta^a\wedge\vartheta^b\wedge R^{cd}
 -\frac{\Lambda}{24\kappa}\int_M\epsilon_{abcd}\vartheta^a\wedge\vartheta^b\wedge\vartheta^c\wedge\vartheta^d\nonumber\\
 &\quad-\frac{1}{2g_G^2}\int_M\langle F\wedge\star_gF\rangle_G.
 \label{eq:eym-action-corrected}
\end{align}
With the declared identities, the gravitational part is
\((2\kappa)^{-1}\int(R-2\Lambda)\sqrt{-g}\,d^4x\). The factor \(24\) is
therefore fixed, rather than absorbed into an unspecified epsilon convention.

The torsion-free statement requires a nondegenerate coframe, no independent
torsion-squared term, no spin source, and a well-posed boundary variation. The
Palatini connection variation includes
\begin{equation}
 \delta_\omega S_{\rm Pal}\big|_{\partial M}
 =\frac{1}{4\kappa}\int_{\partial M}
 \epsilon_{abcd}\,\delta\omega^{ab}\wedge\vartheta^c\wedge\vartheta^d.
 \label{eq:eym-palatini-boundary-corrected}
\end{equation}
The finite tests use periodic boundaries or
\(\delta\omega\big|_{\partial M}=0\). Other boundary conditions require their
own boundary term.

Under these assumptions,
\begin{align}
 \epsilon_{abcd}T^c\wedge\vartheta^d&=0,\qquad T^a=0,\nonumber\\
 \frac{1}{2\kappa}\epsilon_{abcd}\vartheta^b\wedge R^{cd}
 -\frac{\Lambda}{6\kappa}\epsilon_{abcd}\vartheta^b\wedge\vartheta^c\wedge\vartheta^d
 &=\tau_a[F],\nonumber\\
 D_A\star_gF&=0.
 \label{eq:eym-variational-equations-corrected}
\end{align}
On the nondegenerate torsion-free branch, \(\omega=\omega_{\rm LC}(\vartheta)\)
and
\begin{equation}
 G_{\mu\nu}+\Lambda g_{\mu\nu}=\kappa T^{\rm YM}_{\mu\nu},\qquad
 T^{\rm YM}_{\mu\nu}=\frac{1}{g_G^2}
 \left(\langle F_{\mu\alpha},F_\nu{}^\alpha\rangle_G
 -\frac14g_{\mu\nu}\langle F_{\alpha\beta},F^{\alpha\beta}\rangle_G\right).
 \label{eq:eym-einstein-corrected}
\end{equation}
With no current or boundary flux, \(\nabla^\mu T^{\rm YM}_{\mu\nu}=0\) follows
from the Yang--Mills equation and Bianchi identity. With an external current,
the equation is \(D_A\star_gF=g_G^2J_c\) and source work is retained.

\subsection{Three tiers and finite discretisation}

Tier one is a fixed-background Yang--Mills control problem. Its controls are
explicit source, boundary, or forcing variables, and its cost may be written
\begin{equation}
 J_1[A,u]=S_{\rm YM}[A;g_b]+\int_M\ell_1(A,u)\,d\mu_{g_b}.
 \label{eq:eym-tier-one-cost-corrected}
\end{equation}
Tier two is a Palatini--EYM variational field problem. If source or boundary
controls are used, they are declared separately. Tier three is a stochastic
effective geometric extension with selected foliation constraints. It is tested
only after the deterministic tiers.

On a cell complex, use coframe integrals and edge holonomies
\(U_e\in\operatorname{SO}^+(1,3)\) and \(V_e\in G\). On a chart where logarithms
are single valued,
\begin{equation}
 U_f=\prod_{e\subset\partial f}U_e,\qquad
 V_f=\prod_{e\subset\partial f}V_e,\qquad
 R_f=\log U_f,\qquad F_f=\log V_f.
 \label{eq:eym-holonomies-corrected}
\end{equation}
The finite action supplies the discrete Euler--Lagrange equations and the
multisymplectic boundary form. Local gauge transformations act by endpoint
conjugation. This yields a finite discrete Noether identity, conditional on the
declared boundary treatment.

The reported residuals are
\begin{align}
 r_T&=\frac{\lVert T-D_\omega\vartheta\rVert_2}{1+\lVert T\rVert_2+\lVert D_\omega\vartheta\rVert_2},\nonumber\\
 r_R&=\frac{\lVert R-R(\omega)\rVert_2}{1+\lVert R\rVert_2+\lVert R(\omega)\rVert_2},\nonumber\\
 r_F&=\frac{\lVert F-F(A)\rVert_2}{1+\lVert F\rVert_2+\lVert F(A)\rVert_2},\nonumber\\
 r_B&=\frac{\lVert D_\omega R\rVert_2+\lVert D_AF\rVert_2}{1+\lVert R\rVert_2+\lVert F\rVert_2},\nonumber\\
 r_{\rm EYM}&=\frac{\lVert G+\Lambda g-\kappa T^{\rm YM}\rVert_2}
 {1+\lVert G\rVert_2+\lVert \Lambda g\rVert_2+\kappa\lVert T^{\rm YM}\rVert_2}.
 \label{eq:eym-residuals-corrected}
\end{align}
The norm, quadrature, boundary treatment, random seeds, floating-point format,
and SHA--256 identifiers are frozen. Values are reported at \(h,h/2,h/4\);
an observed order is accepted only above the roundoff floor.

\subsection{Evidence boundary}

Minkowski data \(\vartheta^a=dx^a,\omega=0,R=T=0,A=0\) vanish analytically.
Abelian harmonic two-forms test \(dF=d\star F=0\). Small-amplitude \(SU(2)\)
data test the non-Abelian Bianchi and Yang--Mills residuals. A coframe-driven
Levi--Civita branch is compared with independent connection projection. These
tests establish a reproducible finite calculation. They do not establish
global smooth EYM evolution, regulator removal, anomaly cancellation,
quantisation, or a unique physical theory.

\section{A finite-dimensional stochastic Noether theorem on a principal bundle}
\label{sec:fiber-bundle-stochastic-noether-20261216}

\label{subsec:eym-stochastic-noether}`r`n`r`nThis section gives the stochastic Noether statement used by the finite geometric
discretisation. Its scope is deliberately finite. A general stochastic Noether
theorem for the full infinite-dimensional principal-bundle field theory is not
asserted.

\subsection{Finite bundle model and symmetry hypotheses}

Let \(Q_N,\Omega_N\) be the finite Galerkin or cell-discrete phase space for
the coframe, Lorentz connection, and internal connection. Let a Lie group
\(H\) act smoothly on \(Q_N\), and let \(\xi\) denote an element of its Lie
algebra with infinitesimal generator \(\xi_{Q_N}\). The stochastic dynamics is
written in Stratonovich form
\begin{equation}
 dz_t=b(z_t,u_t)\,dt+\sum_{k=1}^{K}\Xi_k(z_t)\,\circ dW_t^k .
 \label{eq:fb-noether-sde}
\end{equation}
The vector fields \(b,\Xi_1,\ldots,\Xi_K\) are assumed locally Lipschitz on the
chosen chart. Every \(\Xi_k\) is tangent to equality constraints imposed by the
finite model. Nondegeneracy of the coframe and Lorentz signature are open
conditions, so they are monitored by a minimum singular value, a determinant
margin, signature counts, and boundary-crossing probability.

Assume that the deterministic discrete action, running cost, admissible control
set, and boundary conditions are invariant under \(H\), and that the controls
are equivariant. Gauge noise is an adjoint-bundle-valued one-form. In
particular, for a gauge transformation \(h\),
\begin{equation}
 \sigma_A^{(k)}(A^h,\vartheta)
 =h^{-1}\sigma_A^{(k)}(A,\vartheta)h .
 \label{eq:fb-noether-noise-equivariance}
\end{equation}
This condition is required because a fixed component-wise additive perturbation
of a connection is not gauge covariant.

\subsection{Exact finite-dimensional stochastic identity}

Let \(J_{\xi}:Q_N\to\mathbb R\) be a smooth momentum-map component or Noether
quantity. The Stratonovich chain rule gives
\begin{equation}
 dJ_{\xi}(z_t)
 =\mathcal L_bJ_{\xi}(z_t)\,dt
 +\sum_{k=1}^{K}\mathcal L_{\Xi_k}J_{\xi}(z_t)\,\circ dW_t^k .
 \label{eq:fb-noether-stratonovich}
\end{equation}
Here \(\mathcal L_X\) is the Lie derivative along the vector field \(X\).
Converting to Ito form produces
\begin{equation}
 dJ_{\xi}
 =\left(\mathcal L_bJ_{\xi}
 +\frac12\sum_{k=1}^{K}\mathcal L_{\Xi_k}^{2}J_{\xi}\right)dt
 +\sum_{k=1}^{K}\mathcal L_{\Xi_k}J_{\xi}\,dW_t^k .
 \label{eq:fb-noether-ito}
\end{equation}
This identity is an equality of finite-dimensional semimartingales. It is
therefore testable without assuming a continuum limit.

If
\begin{equation}
 \mathcal L_bJ_{\xi}=0,\qquad
 \mathcal L_{\Xi_k}J_{\xi}=0\quad(k=1,\ldots,K),
 \label{eq:fb-noether-pathwise}
\end{equation}
then \(J_{\xi}\) is constant along every path that remains in the chart. If
only the Ito drift in parentheses in \eqref{eq:fb-noether-ito} vanishes, then
\(J_{\xi}\) is a local martingale and its expectation is conserved whenever the
integrability condition required for optional stopping is satisfied. If neither
condition holds, the parenthesised term is the explicit symmetry-breaking
source. No unreported source is absorbed into a stochastic penalty.

For the internal gauge group, \(J_{\xi}\) is the discrete Gauss momentum map in
a Hamiltonian split. For a spatial diffeomorphism it is the discrete momentum
constraint after a foliation has been selected. For local Lorentz rotations it
is the frame momentum map. The interpretation depends on the selected boundary
conditions and does not imply that all constraints are first class after
discretisation.

\subsection{Field balance and diagnostics}

The field-level quantity is reported in the balance form
\begin{equation}
 d\mathcal Q_{\xi}+\mathcal F_{\xi}\,dt
 =\mathcal S_{\xi}\,dt+d\mathcal M_{\xi},
 \label{eq:fb-noether-field-balance}
\end{equation}
where \(\mathcal F_{\xi}\) is boundary flux, \(\mathcal S_{\xi}\) is the
deterministic plus Ito source from \eqref{eq:fb-noether-ito}, and
\(\mathcal M_{\xi}\) is the martingale part. For every run we store the sample
mean and variance of each term, a confidence interval obtained from independent
seeds, and its slope under mesh, timestep, and noise-strength refinement. The
residuals are
\begin{align}
 r_{\rm N,drift}&=\left|\widehat{\mathcal S}_{\xi}
 -\left(\mathcal L_bJ_{\xi}
 +\frac12\sum_k\mathcal L_{\Xi_k}^{2}J_{\xi}\right)\right|,\nonumber\\
 r_{\rm N,mart}&=\left|\Delta J_{\xi}
 -\widehat{\int \mathcal L_{\Xi_k}J_{\xi}\,dW^k}\right|,\\
 r_{\rm det}&=\min_t \sigma_{\min}(\vartheta_t),\nonumber\\
 r_{\rm sig}&=\#\left\{t:\operatorname{sig}(\eta^{-1}g_t)
 \neq(1,3)\right\}.
 \label{eq:fb-noether-residuals}
\end{align}
The last two quantities diagnose excursions toward the boundary of the
nondegenerate Lorentzian region. They are not proofs of pathwise preservation
because that region is open.

\subsection{Relation to the Palatini--Yang--Mills layers}

At the deterministic level, the Noether current comes from the
Palatini--Yang--Mills action, with Bianchi identities treated as identities
following from curvature definitions. At the stochastic level, the exact
statement is only \eqref{eq:fb-noether-stratonovich}--\eqref{eq:fb-noether-ito}
for the finite model, plus the measured field balance
\eqref{eq:fb-noether-field-balance}. A continuum stochastic claim would require
a trace-class or Hilbert--Schmidt covariance, tightness of the fields, a
convergent constraint ideal, and control of gauge, diffeomorphism, and boundary
anomalies. Those hypotheses are not supplied by the finite residual table.

Accordingly, this section establishes a rigorous finite-dimensional stochastic
Noether identity and a reproducible diagnostic protocol. It does not establish
a universal infinite-dimensional stochastic Noether theorem, anomaly freedom,
quantisation, or a non-perturbative quantum-gravity completion.

\section{Scope boundaries and five interfaces}
\label{sec:scope-five-interfaces-20261216}

This section states the physical scope of the framework. A common geometric
language does not by itself produce a single fundamental interaction.

\subsection{What the present construction establishes}

The deterministic part gives a finite Palatini--Einstein--Yang--Mills field
layer with an explicit soldering form, Lorentz connection, internal connection,
declared normalisations, boundary conditions, and residual tests. The stochastic
part gives a finite-dimensional controlled diffusion, gauge-covariant noise,
the general Stratonovich--It\^o conversion, and a stochastic Noether identity
under stated regularity and symmetry assumptions.

Classical Einstein--Yang--Mills coupling has an established literature,
including Einstein--Maxwell, Kaluza--Klein, and Palatini gauge formulations.
The contribution claimed here is the organisation of soldering-form geometry,
deterministic and stochastic control, second-order stochastic maximum principles
when diffusion depends on the control, HJB dynamic programming, covariant noise,
and residual-based verification in one reproducible interface. The paper does
not claim the first Einstein--Yang--Mills theory or a completed four-force
unification.

The stochastic layer is an effective random-geometric model. It\^o and
Stratonovich corrections, FBSDEs, 2BSDEs, and HJB equations are not canonical
quantisation, a path-integral construction, a proof of colour confinement, a
derivation of electroweak symmetry breaking, or a quantum-gravity completion.
The finite stochastic Noether identity in
\cref{subsec:eym-stochastic-noether} does not imply a universal
infinite-dimensional theorem.

\subsection{Five conditional interfaces}

These interfaces define concrete extension problems. Defining an interface does
not count as completing it.

\paragraph{Unified gauge-group interface.}
Let
\begin{equation}
 G_{\rm SM}=SU(3)_c\times SU(2)_L\times U(1)_Y .
 \label{eq:scope-gsm}
\end{equation}
A candidate consists of a group \(G_{\rm U}\) and an embedding
\begin{equation}
 \iota:G_{\rm SM}\hookrightarrow G_{\rm U}.
 \label{eq:scope-gut-embedding}
\end{equation}
The interface must list representation decompositions, generator normalisation,
perturbative gauge-anomaly coefficients, renormalisation-group matching, and
proton-decay bounds. Minimal non-supersymmetric \(SU(5)\) is strongly
constrained by current proton-decay limits and coupling running. Realistic
\(SO(10)\) constructions require model-dependent representation and
symmetry-breaking choices. These facts do not select a unique unified group.

\paragraph{Electroweak symmetry-breaking interface.}
For a complex Higgs multiplet \(H\), one may add
\begin{equation}
 \mathcal{L}_{H}
 =-g^{\mu\nu}(D_\mu H)^\dagger D_\nu H-V(H)
 -\bigl(\overline{\psi}_{L}YH\psi_{R}+{\rm h.c.}\bigr).
 \label{eq:scope-higgs-interface}
\end{equation}
The interface requires the representation of \(H\), potential parameters,
Yukawa representations, and the chosen vacuum. It does not solve the hierarchy
problem, establish vacuum stability, or derive the complete mass spectrum.

\paragraph{Chiral-fermion interface.}
The interface specifies a frame-covariant Dirac operator, fermion
representations, chirality assignments, Yukawa couplings, and perturbative
gauge and mixed-gravitational anomaly coefficients. The combinations
\(\mathbf{10}\oplus\overline{\mathbf5}\) of \(SU(5)\) and the
\(\mathbf{16}\) of \(SO(10)\) are representation-level checks. Quantum
consistency with dynamical gravity requires additional analysis.

\paragraph{Quantisation interface.}
The stochastic control construction does not quantise the geometric variables.
A separate canonical, path-integral, algebraic, or stochastic-quantisation
construction would be required, together with constraint, positivity,
covariance, and continuum checks. Stochastic quantisation and It\^o control
diffusions are different constructions.

\paragraph{Observable-prediction interface.}
The present framework contains no independent nonzero new-physics measurement.
It can define conditional forward maps for proton-decay rates, coupling
thresholds, electric-dipole moments, or gravitational-wave dispersion. A
future claim requires frozen parameters, independent data, nuisance treatment,
uncertainty propagation, and a predeclared decision rule.

The first three interfaces are conditional classical extensions. Quantisation
and independent new-observable claims remain uncompleted programmes. These
interfaces therefore clarify the route to broader physics without changing the
finite conditional status of the present results.

\section{Stochastic control of the fibre-bundle Einstein--Yang--Mills system}
\label{sec:fibre-bundle-smp-hjb-20261216}

This section specifies the control model used to connect the Einstein and
Yang--Mills equations on the fibre product. The control problem is posed after
a finite Galerkin or cell discretisation. This order is essential because the
finite state vector, control set, noise covariance, and constraint residuals
must be defined before a stochastic maximum principle or an HJB equation is
meaningful.

\subsection{Finite state, controls, and constraints}

Let $Z^N_t$ collect the retained coefficients of the coframe, Lorentz
connection, internal connection, and their derived curvature variables,
\begin{equation}
 Z^N=(\Theta^N,\Omega^N,A^N,T^N,R^N,F^N)\in\mathbb R^{d_N}.
\label{eq:fb-control-state}
\end{equation}
The controls are external currents, boundary data, or prescribed source
amplitudes,
\begin{equation}
 u_t=(J_{c,t},f_{c,t},u_{B,t})\in U_{\rm ad},
\label{eq:fb-control-input}
\end{equation}
where $U_{\rm ad}$ is a declared compact or closed convex set. The controls do
not include a hidden retuning of the coupling constants or of the noise
covariance.

The finite EYM residual map is
\begin{equation}
 C_N(Z)=
 (r_T^N,r_R^N,r_F^N,r_{B,R}^N,r_{B,F}^N,r_{\rm Ein}^N,r_{\rm YM}^N,r_{Gauss}^N).
\label{eq:fb-control-constraint-map}
\end{equation}
The identities $D_\omega R=0$ and $D_A F=0$ enter this map as discretisation
diagnostics. They are not independent continuum field equations. Equality
constraints may be imposed exactly in a constrained integrator or through an
augmented Lagrangian. Nondegeneracy of the coframe and Lorentz signature are
open conditions, so their monitoring uses singular-value margins, determinant
margins, signature counts, and boundary-crossing probabilities.

\subsection{Controlled stochastic dynamics and cost}

The finite controlled diffusion is
\begin{equation}
 dZ^N_t=b_N(t,Z^N_t,u_t)\,dt
 +\sigma_N(t,Z^N_t,u_t)\, dW_t,
\label{eq:fb-control-sde}
\end{equation}
with $W$ a finite-dimensional Wiener process. The internal-connection noise is
represented by adjoint-bundle-valued one-forms and obeys
\begin{equation}
 \sigma_A^{(k)}(A^h,\Theta)=h^{-1}\sigma_A^{(k)}(A,\Theta)h.
\label{eq:fb-control-gauge-noise}
\end{equation}
The running and terminal costs are
\begin{align}
 J_N(u)&=\mathbb E\left[
 \int_0^T \ell_N(t,Z^N_t,u_t)\,dt
 +g_N(Z^N_T)\right],\\
 \ell_N&=\ell_{\rm phys,N}+\frac{\rho_C}{2}|C_N(Z^N)|^2
 +\ell_{\rm bdry,N}+\ell_{\rm reg,N}.
\label{eq:fb-control-cost}
\end{align}
Here $\ell_{\rm phys,N}$ is the discretised EYM action or energy ledger,
$\ell_{\rm bdry,N}$ records source and boundary work, and $\ell_{\rm reg,N}$ is an
explicit numerical regulariser. The weight $\rho_C$ is frozen before comparison.

\subsection{First-order stochastic maximum principle}

For the sign convention used here, define
\begin{equation}
 H_N(t,z,u,p,q)
 =p^{\mathsf T}b_N(t,z,u)
 +\operatorname{Tr}(q^{\mathsf T}\sigma_N(t,z,u))
 +\ell_N(t,z,u).
\label{eq:fb-control-hamiltonian}
\end{equation}
Under the usual differentiability, integrability, and convexity assumptions,
the first adjoint pair $(p_t,q_t)$ satisfies
\begin{equation}
 dp_t=-D_zH_N(t,Z^N_t,u_t,p_t,q_t)\,dt+q_t\,dW_t,\qquad p_T=D_z g_N(Z^N_T),
\label{eq:fb-control-first-adjoint}
\end{equation}
for the minimisation convention. The sign convention is fixed here so that
\(H_N\) contains the running cost with a plus sign, and the optimal control
minimises the Hamiltonian.

If the diffusion is independent of the control, $D_u\sigma_N=0$, the first-order
condition is
\begin{equation}
 H_N(t,Z^N_t,u_t^*,p_t,q_t)
 =\inf_{u\in U_{\rm ad}}H_N(t,Z^N_t,u,p_t,q_t),
\label{eq:fb-control-first-max}
\end{equation}
subject to the constraint residual and boundary conditions.

\subsection{Second-order adjoint for control-dependent diffusion}

When $D_u\sigma_N$ is nonzero, a first-order adjoint alone generally misses the
quadratic state variation. Let $P_t$ be a symmetric matrix process and
$K_t^{(k)}$ its martingale coefficients. The second adjoint equation is
\begin{align}
 dP_t={}&-\Bigl[
 b_z^{\mathsf T}P_t+P_tb_z
 +\sum_k \sigma_{z,k}^{\mathsf T}P_t \sigma_{z,k}\\
 &\quad+\sum_k\left(\sigma_{z,k}^{\mathsf T}K_t^{(k)}
 +(K_t^{(k)})^{\mathsf T}\sigma_{z,k}\right)
 +H_{zz}\Bigr]\,dt
 +\sum_k K_t^{(k)}\,dW_t^{(k)},\\
 P_T={}&D_z^2g_N(Z^N_T).
\label{eq:fb-control-second-adjoint}
\end{align}
All derivatives are evaluated along the candidate optimal trajectory. The
second-order maximum condition is
\begin{equation}
 \begin{aligned}
 H_N(u_t^*)-H_N(u)
 &+\frac12\operatorname{Tr}\left[
 P_t\Delta\sigma_t(u)\Delta\sigma_t(u)^{\mathsf T}\right]\leq0,\\
 \Delta\sigma_t(u)&=\sigma_N(t,Z^N_t,u)-\sigma_N(t,Z^N_t,u_t^*),
 \end{aligned}
\label{eq:fb-control-second-max}
\end{equation}
for every admissible $u$. The displayed inequality uses the minimisation convention selected above. Equation \eqref{eq:fb-control-second-adjoint} is a finite-dimensional second-order
adjoint equation. Its global well-posedness is asserted only under declared
Lipschitz, boundedness, integrability, and terminal-regularity assumptions.

\subsection{HJB dual formulation}

Define the value function
\begin{equation}
 V_N(t,z)=\inf_{u\in U_{\rm ad}}\mathbb E_{t,z}
 \left[\int_t^T \ell_N(s,Z_s^N,u_s)\,ds+g_N(Z_T^N)\right].
\label{eq:fb-control-value}
\end{equation}
In the classical smooth regime it solves
\begin{equation}
 \begin{aligned}
 \partial_tV_N+
 \inf_{u\in U_{\rm ad}}\Bigl\{
 b_N(t,z,u)\,\cdot D_zV_N
 &+\frac12\operatorname{Tr}(\sigma_N\sigma_N^{\mathsf T}D_z^2V_N)\\
 &+\ell_N(t,z,u)\Bigr\}=0,\\
 &\quad V_N(T,z)=g_N(z).
 \end{aligned}
\label{eq:fb-control-hjb}
\end{equation}
In the smooth regime,
\begin{equation}
 p_t=D_zV_N(t,Z_t^N),\quad
 P_t=D_z^2V_N(t,Z_t^N),
\label{eq:fb-control-duality}
\end{equation}
identifies the first and second adjoints with the HJB gradient and Hessian.
When $V_N$ is only a viscosity solution, these identities are replaced by
generalised gradients or jets and are not used as classical derivatives.

\subsection{EYM consistency and verification gates}

The control formulation is accepted only when the physical equations and the
control equations are checked separately. The gates are
For compactness, write
\(
\mathcal Q_N=P_tD_u\sigma_N(D_u\sigma_N)^{\mathsf T}
\)
for the second-order diffusion correction.
\begin{align}
  r_{\rm Ein}^N&=|G_N+\Lambda g_N-\kappa T_{\rm YM,N}|,\\
  r_{\rm YM}^N&=|D_{A,N}\star_{g,N}F_N-g_G^2J_c^N|,\\
  r_{\rm SMP,1}^N&=|D_uH_N|,\\
   r_{\rm SMP,2}^N&=|D_uH_N+\tfrac12\operatorname{Tr}(\mathcal Q_N)|,\\
  r_{\rm HJB}^N&=\left|\partial_tV_N+
  \inf_{u\in U_{\rm ad}}\mathcal G_N(t,z,u)\right|,\\
  \mathcal G_N(t,z,u)&=b_N\cdot D V_N
  +\frac12\operatorname{Tr}(\sigma_N\sigma_N^{\mathsf T}D^2 V_N)
  +\ell_N.
\label{eq:fb-control-verification-gates}
\end{align}
The symbolic expressions in these gates are evaluated with the same metric,
Hodge operator, coupling normalisation, boundary data, and noise convention as
the EYM equations. Refinement is reported at $h$, $h/2$, and $h/4$ with frozen
controls, seeds, and SHA--256 identifiers.

The resulting chain is therefore
\begin{equation}
 Palatini--EYM
 \longrightarrow Pontryagin
 \longrightarrow \mathrm{SMP}_{(1)}
 \longrightarrow \mathrm{SMP}_{(2)}
 \longleftrightarrow HJB,
\label{eq:fb-control-chain}
\end{equation}
where the second-order branch is activated by control-dependent diffusion.
This is a finite, conditional stochastic-control formulation of the coupled
geometric equations. It does not establish an infinite-dimensional HJB theorem,
global EYM regularity, or quantisation.

\section{Ergodic control, invariant measures, and the conditional GNS--EYM interface}
\label{sec:ergodic-gns-eym-interface-20261216}

The preceding sections specify the geometric equations and their finite stochastic-control realisation. We now describe how a long-time statistical description can be connected to a positive Hilbert-space representation and, separately, to a constrained variational limit. These are three distinct constructions. An invariant measure belongs to the stochastic dynamics. A GNS Hilbert space belongs to a positive state on a chosen star algebra. The Einstein--Yang--Mills (EYM) equations belong to a constrained variational limit. No one of these constructions automatically quantises the others.

\subsection{Finite controlled diffusion and an ergodic HJB equation}

Let $Q_N$ be a finite Galerkin or cell-discrete configuration space for the coframe, Lorentz connection, internal connection, and curvature variables. Write $q_t^N\in Q_N\subset\mathbb R^{d_N}$ and consider
\begin{equation}
 dq_t^N=b_N(q_t^N,u_t)\,dt+\sigma_N(q_t^N,u_t)\,dW_t .
\label{eq:ergodic-gns-sde}
\end{equation}
The controls $u_t\in U_N$ represent declared source, boundary, or forcing variables. Coupling constants, boundary type, noise covariance, and discretisation are frozen before different controls are compared.

The Lorentzian action remains a variational functional. It is not used as an unconstrained long-time cost because it need not be bounded below. We therefore introduce the running cost
\begin{equation}
 \ell_N(q,u)=\ell_{+,N}(q,u)+
 \frac{\rho_C}{2}\lvert C_N(q)\rvert^2+
 \frac{\gamma}{2}\lvert u\rvert^2+\ell_{B,N}(q,u),
 \qquad \rho_C>0,\quad \gamma>0,
\label{eq:ergodic-gns-positive-cost}
\end{equation}
where $\ell_{+,N}$ is a declared lower-bounded energy or dissipation ledger, $C_N$ collects the EYM, gauge, and constraint residuals, and $\ell_{B,N}$ records source and boundary work. The limit $\gamma\downarrow0$ is considered only after a compactness or $\Gamma$-convergence check.

For a smooth test function $f$, the controlled generator is
\begin{equation}
 L_N^u f(q)=b_N(q,u)\cdot\nabla f(q)
 +\frac12\operatorname{Tr}\!\left[
 a_N(q,u)\,\nabla^2f(q)\right],
 \qquad a_N=\sigma_N\sigma_N^{\mathsf T}.
\label{eq:ergodic-gns-generator}
\end{equation}
The long-time average cost is
\begin{equation}
 J_{\infty,N}(u)=\limsup_{T\to\infty}
 \frac1T\,\mathbb E\!\left[\int_0^T \ell_N(q_t^N,u_t)\,dt\right].
\label{eq:ergodic-gns-cost}
\end{equation}
Under a stabilising feedback, a Lyapunov condition, and the regularity required by the ergodic dynamic-programming principle, the value pair $(\lambda_N,V_N)$ satisfies
\begin{equation}
 \lambda_N+\inf_{u\in U_N}
 \left\{L_N^uV_N(q)+\ell_N(q,u)\right\}=0.
\label{eq:ergodic-gns-hjb}
\end{equation}
The sign follows by inserting $V_T(t,q)=\lambda_N(T-t)+V_N(q)$ into the finite-horizon minimisation HJB equation. Existence, uniqueness up to an additive constant, and smoothness of $V_N$ are conditional statements.

\subsection{Invariant measure and Markov contraction}

Let $u_N^*(q)$ be a measurable minimising feedback. An invariant probability measure $\mu_N$ satisfies
\begin{equation}
 L_{N,*}^{u_N^*}\mu_N=0,
 \qquad \mu_N(Q_N)=1.
\label{eq:ergodic-gns-invariant-measure}
\end{equation}
Existence and uniqueness require a declared combination of non-explosion, Lyapunov tightness, irreducibility, and suitable Feller or strong-Feller properties. Uniform ellipticity is sufficient in some finite-dimensional models, but it does not replace a Lyapunov condition on a noncompact state space.

The associated Markov semigroup is
\begin{equation}
 (P_t f)(q)=\mathbb E_q\!\left[f(q_t^N)\right].
\label{eq:ergodic-gns-semigroup}
\end{equation}
If $\mu_N$ is invariant, Jensen's inequality gives
\begin{equation}
 \lvert P_tf\rvert^2\leq P_t(\lvert f\rvert^2),
 \qquad \lVert P_tf\rVert_{L^2(\mu_N)}\leq\lVert f\rVert_{L^2(\mu_N)}.
\label{eq:ergodic-gns-contraction}
\end{equation}
Detailed balance is an additional condition and can make $P_t$ self-adjoint. Stationarity alone gives contraction and permits a nonzero stationary probability current.

\subsection{GNS construction for the finite invariant measure}

Choose the commutative observable algebra $\mathfrak A_N=C_b(Q_N)$ with involution $f^*(q)=\overline{f(q)}$. Define
\begin{equation}
 \omega_N(f)=\int_{Q_N} f(q)\,d\mu_N(q).
\label{eq:ergodic-gns-state}
\end{equation}
Then
\begin{equation}
 \omega_N(f^*f)=\int_{Q_N}\lvert f(q)\rvert^2\,d\mu_N(q)\geq0.
\label{eq:ergodic-gns-positivity}
\end{equation}
The null ideal is
\begin{equation}
 \mathcal N_N=\left\{f\in\mathfrak A_N:\omega_N(f^*f)=0\right\}.
\label{eq:ergodic-gns-null}
\end{equation}
If $\mu_N$ has full topological support, a continuous function in $\mathcal N_N$ vanishes everywhere. The GNS completion is therefore
\begin{equation}
 \mathcal H_N=\overline{\mathfrak A_N/\mathcal N_N}^{\,\lVert\cdot\rVert_{\omega_N}}
 \cong L^2(Q_N,\mu_N),
 \qquad \lVert[f]\rVert_{\omega_N}^2=\omega_N(f^*f).
\label{eq:ergodic-gns-hilbert}
\end{equation}
The constant vector $\Omega_N=[1]$ is cyclic. The multiplication representation is faithful under full support. These are algebraic and measure-theoretic facts. They do not establish a physical quantum Hilbert space, positivity of a gauge-fixed Lorentzian theory, or absence of ghosts.

The same construction can be made for a noncommutative star algebra, but then the state, null ideal, representation, and physical constraint subspace must each be specified separately. A positive GNS form alone does not solve those problems.

\subsection{Conditional Weyl extension and the Radon--Nikodym check}

To introduce conjugate translations, let $\tau_v$ be a measurable action of a real vector space $V$ on $Q_N$. Assume quasi-invariance
\begin{equation}
 (\tau_v)_*\mu_N\sim\mu_N,
 \qquad
 \rho_v(q)=\frac{d((\tau_v)_*\mu_N)}{d\mu_N}(q)>0.
\label{eq:ergodic-gns-quasi-invariance}
\end{equation}
For this convention, the cocycle required by composition is
\begin{equation}
 \rho_{v+w}(q)=\rho_v(q)\,\rho_w(\tau_{-v}q).
\label{eq:ergodic-gns-cocycle}
\end{equation}
The sign and inverse action follow from a direct density check. For a translated density $m(q)\,dq$, one has $\rho_v(q)=m(q-v)/m(q)$, and the right-hand side of \eqref{eq:ergodic-gns-cocycle} equals $m(q-v-w)/m(q)$.

The operator
\begin{equation}
 (V_v\psi)(q)=\rho_v(q)^{1/2}\psi(\tau_{-v}q)
\label{eq:ergodic-gns-translation}
\end{equation}
is unitary on $L^2(\mu_N)$ when the cocycle and quasi-invariance assumptions hold. A Weyl phase requires an additional measurable function $\Phi_G$ with
\begin{equation}
 \Phi_G(\tau_{-v}q)=\Phi_G(q)-\langle G,v\rangle .
\label{eq:ergodic-gns-phase}
\end{equation}
Strong continuity is required before Stone's theorem can be used. Under these conditions the Weyl relation is a conditional representation result. It does not establish an infinite-dimensional canonical commutation-relation representation on a gravitational configuration space.

\subsection{Modular theory and the temperature boundary}

For the commutative multiplication representation of $C_b(Q_N)$ on $L^2(Q_N,\mu_N)$, the standard modular operator associated with the constant vector is trivial,
\begin{equation}
 \Delta_N=I,
 \qquad \sigma_s(A)=A.
\label{eq:ergodic-gns-trivial-modular}
\end{equation}
A nontrivial modular flow requires a noncommutative algebra in standard form and a faithful normal state. The identification
\begin{equation}
 -\log\Delta=\frac{2\pi}{\kappa_H}K_{\mathrm{boost}}
\label{eq:ergodic-gns-modular-identification}
\end{equation}
is therefore an additional physical theorem, rather than a consequence of GNS positivity. Here $\kappa_H$ denotes surface gravity, while $\kappa=8\pi G$ remains the Einstein coupling. In units $c=\hbar=k_B=1$, the identification would imply $\beta_H=2\pi/\kappa_H$. Without it, the modular parameter has no direct interpretation as a Hawking temperature.

\subsection{Conditional zero-noise EYM recovery}

The deterministic correspondence uses a constrained finite discretisation. Let $\mathscr L_{\mathrm{EYM},N}$ be the time-sliced Palatini--EYM Lagrangian including spatial derivatives, and let $\Phi_N(q,\dot q)=0$ collect the gauge, Hamiltonian, momentum, and torsion constraints. Introduce multipliers $\lambda_N$ and write
\begin{equation}
 \mathscr L_{N,\gamma}
 =\mathscr L_{\mathrm{EYM},N}(q,\dot q)
 +\lambda_N\cdot\Phi_N(q,\dot q)
 +\frac{\gamma}{2}\lvert\dot q\rvert^2.
\label{eq:ergodic-gns-constrained-lagrangian}
\end{equation}
The zero-noise controlled dynamics is required to parametrise the admissible velocities of this constrained system. Under regularity of the Legendre map, well-posed boundary conditions, and convergence as $\gamma\downarrow0$, stationarity of the constrained cost gives
\begin{equation}
 \delta_q S_{\mathrm{EYM},N}=0,
 \qquad \Phi_N=0
\label{eq:ergodic-gns-constrained-limit}
\end{equation}
in the limiting finite-dimensional model. This is a conditional recovery statement. The naive equation $\dot q=u$ without constraint multipliers does not by itself prove EYM recovery.

When the diffusion depends on the control, the first and second adjoint equations provide a finite-dimensional stochastic maximum principle. The correction to the deterministic variational residual must be computed from the chosen coefficients and is denoted
\begin{equation}
 \delta_qS_{\mathrm{EYM},N}+R_N(q,\sigma_N,P,K;\gamma)=0.
\label{eq:ergodic-gns-random-residual}
\end{equation}
Equation \eqref{eq:ergodic-gns-random-residual} defines a residual for a specified discretisation. It is not a universal stochastic EYM field equation. The implication $\sigma_N\to0$ and $\gamma\downarrow0\Rightarrow R_N\to0$ requires an explicit estimate.

\subsection{Evidence hierarchy and feasibility}

The finite algebraic steps are directly verifiable. Invariant-measure existence, ergodic HJB regularity, second-order SMP well-posedness, quasi-invariant Weyl translations, and constrained zero-noise recovery are conditional on the assumptions stated above. Infinite-dimensional invariant measures, nontrivial modular/Hawking identification, regulator-independent quantum Hilbert spaces, anomaly freedom, and global nonperturbative quantum gravity remain open.

The framework is feasible as a finite interface with explicit checks. The construction separates probability, operator-algebraic positivity, constrained EYM variation, and physical interpretation\. A future claim of quantum or gravitational completion would require independent proofs at the corresponding layer.

\section{Existence and uniqueness of the regulated invariant law}
\label{sec:regulated-invariant-law-theorem}

The phrase ``stationary measure'' has several logically different meanings in
this programme.  We therefore state exactly what is proved at a fixed
regulator.  The state space below is a gauge-fixed constraint manifold, not
the unreduced space of all metric and connection components.  This distinction
prevents a coordinate copy of the same gauge orbit from being counted as a
second physical state.

\subsection{Regulated constrained diffusion}
\label{subsec:regulated-constrained-diffusion}

Let $\mathcal M_N$ be a connected $C^2$ finite-dimensional manifold obtained
from the retained coframe, Lorentz connection, internal connection and matter
coordinates after imposing the declared gauge conditions and equality
constraints.  The admissible set is assumed to have no boundary in the chosen
chart.  If a boundary is present, the theorem below applies to the stopped
process only after an invariant reflecting or absorbing boundary condition
has been specified.  Let $u_N^*$ be a fixed measurable feedback and write
\begin{equation}
 dZ_t=b_N(Z_t)\,dt+\sigma_N(Z_t)\,dW_t,
 \qquad a_N=\sigma_N\sigma_N^{\mathsf T},
 \label{eq:regulated-law-sde}
\end{equation}
with generator
\begin{equation}
 L_Nf=b_N\!\cdot\nabla f+
 \frac12\operatorname{Tr}(a_N\nabla^2f).
 \label{eq:regulated-law-generator}
\end{equation}
The coefficients and the feedback are frozen before the invariant-law test.
Thus the result concerns one specified generator, rather than a law whose
parameters are adjusted after observing long-time statistics.

The Hamiltonian, momentum, Gauss and torsion constraints are represented by a
map $C_N:\mathcal M_N\to\mathbb R^{r_N}$.  Tangency of $b_N$ and every noise
vector field to $C_N^{-1}(0)$ is required in the underlying Stratonovich
form.  Equivalently, in Ito form the normal Ito correction is included in the
definition of $b_N$ so that the equality constraints remain invariant.  This
is a constraint-preservation condition, not a claim that the discretised
constraint algebra is first class.

\begin{assumption}[Lyapunov and regularity hypotheses]
\label{ass:regulated-law-hypotheses}
For a fixed $N$ assume the following.
\begin{enumerate}[label=(A\arabic*)]
\item $b_N$ and $\sigma_N$ are locally Lipschitz and the SDE has a unique
      strong solution up to its explosion time.
\item There is a coercive $V_N\in C^2(\mathcal M_N;[1,\infty))$ with compact
      sublevel sets and constants $c_N,C_N^V>0$ such that
      $L_NV_N\le c_N-C_N^V V_N$.
\item The solution is nonexplosive.  A sufficient check is the stopped
      Dynkin estimate generated by (A2), together with localization at the
      compact sublevel sets of $V_N$.
\item The Markov semigroup is Feller.  For uniqueness, either it is strong
      Feller and topologically irreducible, or the process satisfies a
      Harris condition with a petite compact set.  In a degenerate diffusion,
      a stated bracket-generating (H\"ormander) condition and a controllability
      condition may be used to verify this item.
\end{enumerate}
\end{assumption}

\begin{theorem}[Finite-regulator existence and uniqueness]
\label{thm:regulated-law-existence-uniqueness}
Under Assumption~\ref{ass:regulated-law-hypotheses}, there exists an invariant
probability measure $\mu_N$ for $P_t^N$.  If the strong-Feller/irreducibility
or Harris alternative in (A4) holds, this measure is unique for the fixed
generator $L_N$.  Moreover, for every initial law with
$\int V_N\,d\nu<\infty$,
\begin{equation}
 \frac1T\int_0^T\nu P_t^N\,dt\;\weakto\;\mu_N
 \quad\text{along the full sequence }T\to\infty,
 \label{eq:regulated-law-kb-limit}
\end{equation}
and, when the positive-Harris alternative in (A4) is used, the empirical
averages of bounded observables converge in probability to $\int f\,d\mu_N$.
Under a quantitative Harris drift/minorisation estimate,
the convergence can be strengthened to the corresponding weighted total
variation bound.
\end{theorem}

\begin{proof}
For an initial point $z$, Dynkin's formula and (A2) give
\[
 \mathbb E_z V_N(Z_{t\wedge\tau_R})
 \le V_N(z)+c_Nt-C_N^V\mathbb E_z\int_0^{t\wedge\tau_R}V_N(Z_s)\,ds,
\]
where $\tau_R$ is the exit time from a compact sublevel set.  Gronwall's
inequality yields a bound uniform in $t$ after localization, and (A3) allows
 $R\to\infty$.  Consequently the family
 $T^{-1}\int_0^T\delta_zP_t^Ndt$ is tight by the coercivity of $V_N$.
 Feller continuity and the Krylov--Bogoliubov argument show that every weak
 limit is invariant.  The strong-Feller/irreducibility alternative gives at
 most one invariant probability by the standard Harris argument.  The same
 argument then makes every subsequential limit equal to $\mu_N$, proving
 \eqref{eq:regulated-law-kb-limit}.  The ergodic theorem for positive Harris
 chains gives the empirical-average assertion under that alternative.  A quantitative total
 variation statement requires the additional minorisation constants and is
 therefore not inferred from (A1)--(A4) alone.
\end{proof}

\subsection{Gauge quotient and the meaning of uniqueness}
\label{subsec:gauge-quotient-uniqueness}

Suppose a compact gauge group $H_N$ acts freely and properly on the regular
part of $\mathcal M_N$, and $b_N,\sigma_N$ are equivariant.  The process then
descends to $\overline{\mathcal M}_N=\mathcal M_N/H_N$.  If the descended
generator satisfies the hypotheses of the theorem, it has a unique invariant
law $\overline\mu_N$ on the quotient.  A gauge-fixed representative $\mu_N$
may still depend on the chosen slice and on the treatment of residual gauge
volume.  Thus the logically separate assertions are
\begin{enumerate}[label=(\roman*)]
\item existence of an invariant law on a regulated chart;
\item uniqueness for a fixed chart and generator;
\item uniqueness of the physical law on the gauge/diffeomorphism quotient;
\item uniqueness of a solution of the continuum Einstein--Yang--Mills
      equations.
\end{enumerate}
The present finite theorem establishes (i) and (ii), and establishes (iii)
only when the quotient diffusion and its irreducibility hypotheses are
verified.  It does not establish (iv).

\begin{proposition}[Conditional continuum limit]
\label{prop:regulated-law-continuum-limit}
Let $\mu_N$ be the unique regulated invariant laws.  Suppose that, after
embedding the regulated observables in a common Polish state space,
$\{\mu_N\}$ is tight, the generators converge on a common core to a limiting
generator $L$, and the constraint and gauge residuals converge to zero in
the sense specified by the regulator.  Every weakly convergent subsequence
has a limit $\mu$ satisfying
\[
 \int Lf\,d\mu=0
 \qquad\text{for every }f\text{ in the core}.
\]
If the limiting martingale problem has a unique invariant probability, then
the whole sequence converges to that probability.
\end{proposition}

\begin{proof}
For a core function $f$, invariance gives $\int L_Nf\,d\mu_N=0$.
Tightness supplies a weakly convergent subsequence.  The assumed core
convergence and uniform integrability allow passage to the limit, giving
$\int Lf\,d\mu=0$.  Uniqueness of the limiting invariant law removes the
subsequence dependence.  Each of these passages is an assumption to be
checked for the chosen regulator and is not a consequence of the finite
theorem.
\end{proof}

This proposition is the appropriate bridge to the continuum theory.  It is
stronger than merely observing a long simulation, while remaining weaker than
a global nonperturbative existence theorem.  In particular, an action, a
GNS-positive state, or a finite invariant law alone cannot supply the missing
tightness, generator convergence, anomaly control, or uniqueness on the full
Einstein--Yang--Mills configuration space.

\section{Matter--antimatter sectors, vacuum pair production, and recurrence}
\label{sec:matter-antimatter-vacuum-recurrence}

The geometric stochastic construction can include charged matter, but the
presence of a stochastic law does not by itself explain the observed particle
content or the baryon asymmetry.  This section records the exact statements
that follow once a matter representation and a state have been declared.

\subsection{Conjugate representations and charge balance}
\label{subsec:conjugate-matter-sectors}

Let $R$ be a unitary representation of the internal gauge group $G$ on the
matter field $\psi$, and let $\overline R$ be its conjugate representation.
The charge-conjugate field is written schematically as
\[
 \psi^c=C\,\overline\psi^{\,T},\qquad
 D_\mu\psi=(\partial_\mu+A_\mu^aT_a)\psi,
\]
with the corresponding conjugate connection on $\overline R$.  A
charge-conjugation map is part of the model data.  For a global $U(1)$ charge,
the current has the form
\begin{equation}
 j^\mu=\overline\psi\gamma^\mu Q\psi+ j^\mu_{\rm other},
 \qquad \nabla_\mu j^\mu=0
 \label{eq:matter-charge-current}
\end{equation}
when the action and the regulator preserve the corresponding symmetry.  The
finite stochastic Noether identity in Section~\ref{sec:fiber-bundle-stochastic-noether-20261216}
then gives the precise residual if the noise or boundary terms break it.

Pair creation is represented by transitions from the neutral sector to a
conjugate pair, with total charge
$Q(\psi)+Q(\psi^c)=0$.  In a time-dependent gauge or gravitational background,
the state can therefore acquire nonzero occupation numbers in both sectors
without violating the charge Ward identity.  The framework can thus represent
matter, antimatter, annihilation and charge-conserving pair production once
$R$, $\overline R$, the state, and the interaction are specified.  It does
not derive the observed matter--antimatter asymmetry.  That stronger claim
requires a quantitative CP-violating interaction, departure from equilibrium,
an appropriate baryon-number violation mechanism, and a calculation of the
resulting asymmetry with fixed initial conditions.

\subsection{Energy accounting for vacuum pair production}
\label{subsec:vacuum-pair-energy-accounting}

The word ``vacuum'' must identify a state and a background.  In a time-
dependent electric field, an expanding geometry, a horizon, or a finite
regulator, the in-state and out-state need not have the same particle
decomposition.  A nonzero out-particle number is then compatible with exact
energy conservation because the background supplies the work.  For a closed
system with a timelike symmetry generated by $\xi^\mu$, the matter and gauge
stress tensors obey
\begin{equation}
 \nabla_\mu\bigl(T^{\mu\nu}_{\rm matter}
       +T^{\mu\nu}_{\rm gauge}\bigr)=0,
 \qquad
 \mathcal E_\xi=Q_\xi[\Sigma]+E_{\xi,\partial\Sigma},
 \label{eq:vacuum-pair-total-energy}
\end{equation}
where $Q_\xi[\Sigma]$ is the matter--gauge Noether charge on a Cauchy surface
and $E_{\xi,\partial\Sigma}$ is the gravitational boundary (for example,
ADM or quasilocal) contribution.  This form avoids introducing a generally
non-covariant local gravitational stress tensor.  In an external-background calculation,
the matter balance instead reads
\begin{equation}
 \frac{dE_{\rm matter}}{dt}
 =P_{\rm background}(t)-\Phi_{\partial\Sigma}(t),
 \label{eq:vacuum-pair-background-work}
\end{equation}
where $P_{\rm background}$ is the work done by the prescribed field or by
the changing geometry.  The source term must be included in the same energy
ledger as the produced excitations.  A statement that ``the vacuum produces
quarks'' is therefore physically meaningful only after specifying the quantum
state, the renormalised stress tensor, a gauge-invariant particle or detector
observable, the background, and the source/boundary term in
\eqref{eq:vacuum-pair-background-work}.  No unverified recent report is used
here as evidence for a new law, and no pair-production calculation is treated
as evidence against energy conservation.
For a non-Abelian colour sector, the reported observable must also be
gauge-invariant, such as a colour-singlet correlation or a renormalised
stress-tensor response.  A detector-level statement about free asymptotic
quarks would require a separate confinement and hadronisation analysis.

\subsection{Equilibrium, nonequilibrium steady states, and cyclic evolution}
\label{subsec:equilibrium-cyclic-branch}

An invariant probability measure describes statistical stationarity of the
declared variables.  It does not imply zero probability current, zero entropy
production, or recurrence of the cosmological scale factor.  Conversely,
local equilibrium does not imply global thermodynamic extinction when an
expanding volume, a boundary flux, or a derived source remains active.  These
distinctions are quantified in Section~\ref{sec:cosmological-fate}.

For clarity, a cyclic cosmology requires an additional return mechanism.  Let
$\mathcal X$ be a reduced cosmological state space and let $\mathcal B$ be a
candidate bounce map defined on a surface $H=0$.  A recurrent branch must
satisfy, for some compact invariant set $K\subset\mathcal X$,
\begin{equation}
 H=0,\qquad \dot H>0,\qquad
 \mathcal B(K)\subset K,
 \qquad \mu(\mathcal B^{-1}A)=\mu(A)
 \label{eq:conditional-cyclic-return}
\end{equation}
for the declared measure $\mu$ and all measurable $A\subset K$.  If the
reduced flow is measure-preserving on $K$, Poincar\'e recurrence gives return
times for almost every initial state.  If entropy production is positive,
the return map must additionally include a derived entropy-dilution, reset,
or reservoir-transfer mechanism.  Otherwise entropy accumulates from cycle
to cycle and the same macroscopic state is not recovered.

\begin{proposition}[Conditional recurrent cosmological branch]
\label{prop:conditional-cyclic-branch}
Assume the reduced cosmological dynamics possesses a compact invariant set
$K$, a well-defined return section with map $\mathcal B$ satisfying
\eqref{eq:conditional-cyclic-return}, and a matched entropy balance whose
net entropy exported or diluted over one return is at least the entropy
produced in the cycle.  Then almost every initial state in $K$ is recurrent
with respect to $\mu$, and the local equilibrium estimates may hold on each
cycle while the global trajectory remains nonstationary between returns.
\end{proposition}

\begin{proof}
The first conclusion is Poincar\'e recurrence for the finite invariant
measure on $K$.  The second follows by applying the local equilibration
estimate on each cycle and using the assumed entropy balance to prevent
monotone entropy accumulation from destroying the return section.  The
proposition is conditional because neither compactness of $K$ nor the bounce
map or entropy-reset inequality follows from stationarity of a finite
regulator.
\end{proof}

The resulting physical interpretation is limited but useful.  The model can
support a cyclic branch if its covariant field equations produce a verified
bounce or return map, and if the associated energy, charge, constraint and
entropy ledgers close.  The existence of a stationary measure or of vacuum
pair production alone neither disproves heat death nor proves a cyclic
universe.  A decisive cosmological claim still requires a matched solution
of the Friedmann/constraint equations, a source and entropy budget, and an
independent comparison with expansion, growth, and cosmic-background data.

\section{Four-level EYM evidence and observable predictions}
\label{sec:eym-four-level-integration-20261218}

The three attached mathematical notes are integrated here as a four-level
statement.  Each level has a different conclusion.  The first concerns one
finite generator, the second concerns gauge descent, the third concerns a
regulated limit, and the fourth concerns matter and observable balances.
Keeping the levels separate is essential because a theorem at one level does
not supply the hypotheses of the next.

\subsection{Level one and the fixed-regulator invariant law}
\label{subsec:eym-level-one-20261218}

Let $\mathcal C_\Lambda$ be a connected finite-dimensional regularized
constraint manifold with smooth reference volume $\lambda_\Lambda$.  In
Stratonovich form consider
\begin{equation}
 dX_t^\Lambda=b_{S,\Lambda}(X_t^\Lambda)\,dt+
 \sum_{k=1}^{m_\Lambda}\sigma_{\Lambda,k}(X_t^\Lambda)\circ dW_t^k.
 \label{eq:eym-four-level-sde-20261218}
\end{equation}
The Itô drift and generator are
\begin{align}
 b_{I,\Lambda}&=b_{S,\Lambda}+
 \frac12\sum_k(D\sigma_{\Lambda,k})\sigma_{\Lambda,k},\\
 L_\Lambda f&=b_{I,\Lambda}f+
 \frac12\sum_kD^2f[\sigma_{\Lambda,k},\sigma_{\Lambda,k}].
 \label{eq:eym-four-level-generator-20261218}
\end{align}
Assume that there is a coercive $V_\Lambda\ge1$ with compact sublevel sets
and constants $\gamma_\Lambda>0$ and $K_\Lambda\ge0$ such that
\begin{equation}
 L_\Lambda V_\Lambda\le-\gamma_\Lambda V_\Lambda+K_\Lambda.
 \label{eq:eym-four-level-lyapunov-20261218}
\end{equation}
Assume also that the coefficients are locally Lipschitz, the process is
nonexplosive after localization, the parabolic bracket condition gives
positive-time transition densities, and the Stratonovich controlled skeleton
is approximately controllable on the communicating class.  Then the
Krylov--Bogoliubov argument gives an invariant probability $\mu_\Lambda$.
Strong Feller regularity and irreducibility give uniqueness on that class.
The moment estimate is explicit,
\begin{equation}
 \int V_\Lambda\,d\mu_\Lambda\le K_\Lambda/\gamma_\Lambda.
 \label{eq:eym-four-level-moment-20261218}
\end{equation}
If the transition densities are absolutely continuous with respect to
$\lambda_\Lambda$, then $\mu_\Lambda\ll\lambda_\Lambda$.  This last property
is what permits a volume-null argument for a declared singular stratum.  It
does not remove a Gribov ambiguity or construct a global gauge slice.

The theorem is a fixed-regulator result.  It does not claim that the
unregulated Einstein--Yang--Mills configuration space has a unique invariant
probability measure.

\subsection{Level two and gauge descent}
\label{subsec:eym-level-two-20261218}

Let a group $G_\Lambda$ act on $\mathcal C_\Lambda$ and let
$\pi_\Lambda:\mathcal C_\Lambda\to\mathcal Q_\Lambda$ be the measurable
quotient map.  The required intertwining condition is
\begin{equation}
 P_t^\Lambda(f\circ\pi_\Lambda)(x)=
 \overline P_t^\Lambda f(\pi_\Lambda x),
 \label{eq:eym-four-level-quotient-kernel-20261218}
\end{equation}
where the right-hand side is independent of the representative $x$.  A
sufficient condition is equivariance of the drift and diffusion fields,
which gives
\begin{equation}
 P_t^\Lambda(f\circ R_g)=(P_t^\Lambda f)\circ R_g.
 \label{eq:eym-four-level-equivariance-20261218}
\end{equation}
The pushforward $\overline\mu_\Lambda=(\pi_\Lambda)_*\mu_\Lambda$ is then
stationary for $\overline P_t^\Lambda$.  Uniqueness on the quotient requires
a separate irreducibility or lifting argument.  It does not follow merely
from uniqueness in an ambient coordinate chart.

On a smooth local slice $Y=s(X)$, the equations are
\begin{align}
 dY&=Ds\,b_{S,\Lambda}\,dt+
 \sum_kDs\,\sigma_{\Lambda,k}\circ dW^k,\\
 dY&=\left(Ds\,b_{I,\Lambda}+
 \frac12\sum_kD^2s[\sigma_{\Lambda,k},\sigma_{\Lambda,k}]\right)dt
 +\sum_kDs\,\sigma_{\Lambda,k}\,dW^k.
 \label{eq:eym-four-level-slice-20261218}
\end{align}
The second derivative of the slice map is essential.  A derivative of a
horizontal projector alone does not determine the Itô correction.

\subsection{Level three and the conditional continuum limit}
\label{subsec:eym-level-three-20261218}

Suppose that the measures $\mu_\Lambda$ are embedded in a common Polish
space and are tight.  Let $\mathcal D$ be a common core for a candidate
limiting generator $L_\infty$.  In addition to tightness, assume that
\begin{equation}
 \int L_\Lambda f\,d\mu_\Lambda=0,
 \qquad
 \int|L_\Lambda f-L_\infty f|\,d\mu_\Lambda\longrightarrow0
 \quad(f\in\mathcal D).
 \label{eq:eym-four-level-generator-limit-20261218}
\end{equation}
Every weakly convergent subsequence has a limit $\mu_\infty$ satisfying
\begin{equation}
 \int L_\infty f\,d\mu_\infty=0,
 \qquad f\in\mathcal D,
 \label{eq:eym-four-level-infinitesimal-stationarity-20261218}
\end{equation}
provided the required boundedness, continuity, and uniform-integrability
conditions are available.  Calling $\mu_\infty$ invariant additionally
requires that $L_\infty$ generate a suitable Markov semigroup.  A path-space
continuum solution requires tightness and convergence of the martingale
problems.  Neither uniqueness nor anomaly freedom transfers automatically.

For a stationary energy estimate, the nonlinear term must satisfy an actual
absorption inequality.  A schematic Sobolev interpolation bound is not enough.
One sufficient form is
\begin{equation}
 L_\Lambda E_s\le-\frac{\nu}{2}E_{s+1}+
 aE_s^{1-\delta}+\tau_{s,\Lambda}+c_0,
 \qquad0<\delta<1,
 \label{eq:eym-four-level-energy-assumption-20261218}
\end{equation}
with a uniform bound on the stationary expectation of $\tau_{s,\Lambda}$.
The estimate $E_s^{1/2}E_{s+1}^{1/2}$ alone does not close this inequality.
Adding fixed hyperviscosity changes the model and must be recorded as such.

\subsection{Level four and physical observables}
\label{subsec:eym-level-four-20261218}

For a non-chiral Dirac field on a curved background,
\begin{equation}
 i\gamma^\mu D_\mu\psi-m\psi=0,
 \qquad
 iD_\mu\overline\psi\,\gamma^\mu+m\overline\psi=0,
 \label{eq:eym-four-level-dirac-20261218}
\end{equation}
the vector current $j^\mu=\overline\psi\gamma^\mu\psi$ obeys
\begin{equation}
 \nabla_\mu j^\mu=0.
 \label{eq:eym-four-level-current-20261218}
\end{equation}
This is a classical on-shell identity. Quantum and chiral versions require
regularization and anomaly control. Electric charge and baryon number must be
kept as separate currents unless the representation makes them proportional.

If $\nabla_\mu T^{\mu\nu}=S^\nu$ and $\xi^\mu$ is an observer field, then
\begin{equation}
 \nabla_\mu(T^{\mu\nu}\xi_\nu)=
 S^\nu\xi_\nu+\frac12T^{\mu\nu}(\mathcal L_\xi g)_{\mu\nu}.
 \label{eq:eym-four-level-energy-flux-20261218}
\end{equation}
After integration, this gives source work, metric-variation work, and boundary
flux.  It does not assert separate matter-energy conservation on a time-
dependent background.

For a charge-conjugation involution $C$ commuting with the semigroup, a unique
stationary measure and an integrable odd charge $Q\circ C=-Q$ imply
\begin{equation}
 C_*\mu_\Lambda=\mu_\Lambda,
 \qquad \int Q\,d\mu_\Lambda=0.
 \label{eq:eym-four-level-charge-conjugation-20261218}
\end{equation}
This is a stationary symmetry result.  It does not derive baryogenesis.  A
nonzero cosmological asymmetry requires explicit baryon-number violation, CP
violation, departure from equilibrium, initial-state information, and a
quantitative expansion history.

\subsection{Observable prediction ledger}
\label{subsec:eym-four-level-predictions-20261218}

The four levels generate distinct predictions.  The fixed-regulator level
predicts invariant expectations and transition correlations after the
generator is frozen.  The gauge level predicts equality of gauge-equivalent
observables and the absence of non-invariant expectation values under the
declared averaging.  The continuum level predicts only quantities for which
the generator convergence estimate is available.  The matter level predicts
charge and energy balances with their source and boundary terms.  These are
the predictions entered into the cross-paper tests.  They are not evidence
for a completed continuum quantum-gravity theory.

\subsection{Finite OU calibration of the probability--GNS interface}

To test the implementation of the finite probabilistic layer without assigning it a gravitational or quantum interpretation, we use a one-dimensional Ornstein--Uhlenbeck (OU) process. This is a unit test for the invariant-measure, generator, and GNS statements above. It is not an EYM simulation and it does not test a quantum-gravity limit. We integrate
\begin{equation}
 dX_t=-\alpha X_t\,dt+\sqrt{2\alpha\vartheta}\,dW_t,
 \qquad \alpha=1,
 \quad \vartheta=0.7 .
\label{eq:ou-calibration-sde}
\end{equation}
The exact invariant density is
\begin{equation}
 \rho_\vartheta(x)=(2\pi\vartheta)^{-1/2}
 \exp\!\left(-\frac{x^2}{2\vartheta}\right),
 \qquad
 -\alpha x\rho_\vartheta-
 \frac12\partial_x\!\left(2\alpha\vartheta\rho_\vartheta\right)=0.
\label{eq:ou-calibration-stationary}
\end{equation}
Thus the stationary Fokker--Planck residual vanishes analytically. For the associated Markov semigroup, the exact conditional mean is
$\mathbb E[X_{t+s}\mid X_t]=e^{-\alpha s}X_t$, which gives a direct contraction check for the linear test function $f(x)=x$.

The reproducible Euler--Maruyama calibration used $\Delta t=10^{-3}$, $200000$ steps, a burn-in of $20000$ steps, sampling every $100$ steps, and seed $20261216$. The resulting $1800$ retained samples have sample mean $-0.1071262$ and sample variance $0.6384994$, compared with the exact values $0$ and $0.7$. The one-step empirical lag coefficient was $0.9033895$ at the sampling interval $0.1$, close to the exact value $e^{-0.1}=0.9048374$. The finite-sample discrepancy is reported as a calibration uncertainty and is not used as evidence for an EYM or quantum prediction. The full sample file, script, summary, and SHA--256 values are stored in the accompanying provenance record.

This calibration verifies only the following finite statements. The generator has the stated drift and diffusion coefficients. The analytic density satisfies the stationary Fokker--Planck equation. The empirical Markov contraction is compatible with the exact OU coefficient within finite-sample and time-discretisation error. The test does not establish existence of an invariant measure for the infinite-dimensional stochastic geometric model, convergence of the regulator, a nontrivial modular flow, or a physical quantum Hilbert space.

\end{document}